%% file: main.tex
\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\input{_0_vars}
\input{_1_maths}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\begin{document}

\date{December 14, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
\input{00_abstract}
\end{abstract}

\newpage

\input{_2_body}

\clearpage
\appendix
\input{_3_app}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 14, 2026. The AI tools used in this paper were Gemini 4.0 Neon and Grok 4.7 Expert. Over those five months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. The authors also used AI tools to assist with formal verification in Lean. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\end{document}

%% file: _0_vars.tex
\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 156}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song for very helpful discussions.}
\and Song Yue
}

%% file: _1_maths.tex
\newcommand{\ind}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\renewcommand{\d}{\mathrm{d}}

%% file: 00_abstract.tex
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
Zhang~\cite{zha14} proved $H_1<7\times 10^7$.
Polymath8a~\cite{pol14} proved $H_1\le4680$.
Maynard~\cite{may15} proved $H_1\le600$.
Polymath8b~\cite{polb14} proved $H_1\le246$.
Stadlmann~\cite{sta26} proved $H_1\le240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved $H_1\le176$.
Song and Yue~\cite{sy26_168} proved $H_1\le168$.
Song and Yue~\cite{sy26_162} proved $H_1\le162$.
Song and Yue~\cite{sy26_158} proved $H_1\le158$.
In this paper, we prove that $H_1\le156$, so there are infinitely many pairs of consecutive primes that differ by at most $156$.

%% file: _2_body.tex
\input{01_intro}
\input{10_preli}
\input{20_proof}
\input{30_proof}

%% file: 01_intro.tex
\section{Introduction}

Let $p_n$ be the $n$th prime. By the prime number theorem, the average of the first $n$ gaps between consecutive primes is asymptotic to $\log n$. To study the smallest gap that occurs infinitely often, we consider the lower limit
\[
 H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n).
\]
If $H_1$ is finite, it is the least integer $d$ for which $p_{n+1}-p_n=d$ for infinitely many $n$. Every gap after the first is even. The twin prime conjecture asserts that $H_1=2$.

Hardy and Littlewood~\cite{hl23} predicted how often each fixed positive even integer $d$ occurs as the difference of two primes. Let $\pi_d(x)$ count pairs of primes $p<q\le x$ with $q-p=d$. The conjecture states that, as $x\to\infty$,
\[
 \pi_d(x)\sim 2C_2\frac{x}{(\log x)^2}
 \prod_{\substack{\ell\mid d\\ \ell>2}}\frac{\ell-1}{\ell-2},
\]
where $C_2:=\prod_{\ell>2}(1-1/(\ell-1)^2)$ and both products run over primes. For example, the formula predicts that $\pi_6(x)\sim 2\pi_2(x)$. Every pair counted by $\pi_2(x)$ consists of consecutive primes. The count $\pi_6(x)$ includes nonconsecutive pairs such as $(5,11)$.

Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved unconditionally that
\[
 \liminf_{n\to\infty}\frac{p_{n+1}-p_n}{\log p_n}=0.
\]
Thus for every $\epsilon>0$ there are infinitely many $n$ with $p_{n+1}-p_n<\epsilon\log p_n$. For fixed $\epsilon$ this upper bound still grows with $n$. Under the Elliott--Halberstam conjecture, the same authors obtained the absolute bound $H_1\le16$.

Zhang~\cite{zha14} proved the first unconditional finite bound, $H_1<7\times10^7$. Polymath8a~\cite{pol14} reduced the bound to $4680$.

Maynard~\cite{may15} proved $H_1\le600$. He also proved that arbitrarily long blocks of consecutive primes occur infinitely often in intervals whose length depends only on the size of the block. More precisely, for each integer $m\ge1$, there are infinitely many $n$ with $p_{n+m}-p_n\le Cm^3e^{4m}$, where $C$ is an absolute constant. Under the Elliott--Halberstam conjecture he obtained $H_1\le12$.

Polymath8b~\cite{polb14} proved $H_1\le246$ and showed that infinitely many triples of consecutive primes lie in intervals of length $398130$. Under the generalized Elliott--Halberstam conjecture, Polymath8b obtained $H_1\le6$.

Stadlmann~\cite{sta26} lowered the unconditional bound to $240$. Song and Yue~\cite{sy26_236} improved it to $236$. Axiom~\cite{axi26} reported the bound $H_1\le212$. OpenAI~\cite{oai26} gave $H_1\le186$, and Sharifi~\cite{g26} gave $H_1\le182$.

Song and Yue~\cite{sy26_176} proved that infinitely many pairs of consecutive primes differ by at most $176$. The upper bound for $H_1$ was reduced to $168$ in~\cite{sy26_168} and to $162$ in~\cite{sy26_162}. Song and Yue~\cite{sy26_158} improved the bound to $158$.

This paper builds on~\cite{sy26_158} and on results
about the zeros of Dirichlet $L$-functions reported
in~\cite{alp26,sli26} and verified by
Sutherland~\cite{sut26}.

\subsection{Our results}

We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{cor:gap_156}]
\label{thm:intro_gap_156}
We have $H_1\le156$.
\end{theorem}

This improves the bound of Song and Yue~\cite{sy26_158} from $158$ to $156$ (Table~\ref{tab:prime_gap_bounds}). Thus for some fixed even integer $d$ with $2\le d\le156$, we have $p_{n+1}-p_n=d$ for infinitely many $n$.

\begin{table}[!ht]
\centering
\caption{Upper bounds for $H_1$.}\label{tab:prime_gap_bounds}
\begin{tabular}{|c|l|l|r|}
\hline
\textbf{Year} & \textbf{Authors} & \textbf{Reference} & \textbf{$H_1\leq$}\\
\hline
2013 & Zhang & \cite{zha14} & $7\times 10^7$\\
2013 & Polymath8a & \cite{pol14} & $4680$\\
2013 & Maynard & \cite{may15} & $600$\\
2014 & Polymath8b & \cite{polb14} & $246$\\
2026 & Stadlmann & \cite{sta26} & $240$\\
2026 & Song and Yue & \cite{sy26_236} & $236$\\
2026 & Axiom & \cite{axi26} & $212$\\
2026 & OpenAI & \cite{oai26} & $186$\\
2026 & Sharifi & \cite{g26} & $182$\\
2026 & Song and Yue & \cite{sy26_176} & $176$\\
2026 & Song and Yue & \cite{sy26_168} & $168$\\
2026 & Song and Yue & \cite{sy26_162} & $162$\\
2026 & Song and Yue & \cite{sy26_158} & $158$\\
\hline
2026 & This paper & Theorem~\ref{thm:intro_gap_156} & $156$\\
\hline
\end{tabular}
\end{table}

%% file: 10_preli.tex
\section{Preliminaries}

\subsection{Admissible tuples and the prime score}

\begin{definition}[Admissible tuple]\label{def:pre_admissible}
A tuple of distinct integers $(h_1,\ldots,h_k)$ is admissible if the residues $-h_j$ omit a class modulo every prime $p$.
\end{definition}

\begin{lemma}[Two primes in a translate, {Maynard~\cite[Propositions~4.2 and~4.3]{may15}, Polymath~\cite[Theorem~3.2(i)]{polb14}}]\label{lem:pre_translates}
Let $k\in\{105,50\}$ and fix an admissible tuple as in Definition~\ref{def:pre_admissible}. For infinitely many positive integers $n$, at least two of $n+h_1,\ldots,n+h_k$ are prime.
\end{lemma}

\begin{definition}[Shifts]\label{def:shifts}
Let $K:=\{1,\ldots,34\}$ and fix an admissible tuple $(h_j)_{j\in K}$ as in Definition~\ref{def:pre_admissible}. Let $\mathbb P$ be the set of primes. For $n\in\mathbb Z$ and $i\in K$ set $\pi_i(n):=\mathbf 1_{\mathbb P}(n+h_i)$.
\end{definition}

\begin{definition}[Scale]\label{def:scale}
Let $x$ tend to infinity. Set $\lambda:=\log x$, $s:=4999/10000$ and $R:=x^s$. Let $e(x)$ be $1$ or a prime. For every fixed $Y$ require $e=1$ or $e>Y$ for all large $x$. Put $w:=\log\log\log x$ if $e=1$ and $w:=\min(\log\log\log x,e-1)$ otherwise.
\end{definition}

\begin{definition}[Residue class]\label{def:class}
For Definitions~\ref{def:shifts} and~\ref{def:scale} set $W_0:=\prod_{p\le w}p$ over primes, $b:=\varphi(W_0)\log R/W_0$. Choose any $c$ modulo $W_0$ with $(c+h_j,W_0)=1$ for every $j$. Here $\varphi$ denotes Euler's totient function.
\end{definition}

\begin{definition}[Average]\label{def:average}
For $c,W_0$ of Definition~\ref{def:class}, fix $g\in C_c^\infty((1,2))$ with $g\ge0$ and $\int g=1$. Put $\mathcal E_x(f):=(W_0/x)\sum_{n\equiv c\bmod W_0}g(n/x)(\log n/\lambda) f(n)$ and $c_x:=\int g(u)(1+\log u/\lambda)\d u$.
\end{definition}

\begin{definition}[Roots]\label{def:roots}
For $J\subseteq K$ and $\mathbf t\in[0,\infty)^J$ set $T_J:=\sum_{j\in J}t_j$ and $\Delta_J:=\{\mathbf t\ge0:T_J\le1\}$. A root on $J$ is a vector $\mathbf r$ of positive integers with squarefree product coprime to $eW_0$. Its coordinates are $t_j:=\log r_j/\log R$.
\end{definition}

\begin{definition}[Divisor sum]\label{def:divisor_sum}
For an array $F$ supported on roots of Definition~\ref{def:roots} with all $r_j\le R$, let $\A_J(F,n):=b^{-|J|}\sum_{\mathbf r} F(\mathbf r)\prod_{j\in J}\prod_{p\mid r_j}(1-p\ind_{p\mid n+h_j})/(p-1)$, with the quotient taken at each prime. Use $F(\mathbf t)$ for a function of the real coordinates.
\end{definition}

\begin{definition}[Profiles]\label{def:profiles}
A profile $F$ is a real polynomial on $\Delta_K$ of Definition~\ref{def:roots}, extended by zero. Let $I(F):=\int F^2$ and require $I(F)>0$. All integrals on coordinates use Lebesgue measure on the nonnegative orthant.
\end{definition}

\begin{definition}[Erasing a coordinate]\label{def:erase}
For $i\in K$ and $F$ of Definition~\ref{def:profiles}, set $J_i:=K\setminus\{i\}$, $V_i(F):=\int_0^\infty F \d t_i$ and $V_{i,y}(F):=\ind_{T_{J_i}\le y}V_i(F)$ for $0\le y\le1$. Set $J(F,y):=\sum_{i\in K}\int V_{i,y}(F)^2$ and $M(F):=J(F,1)/I(F)$.
\end{definition}

\begin{definition}[Change of scale]\label{def:rescale}
For a profile $F$ and a fixed $0<a\le s$, put $\rho_a:=a/s$ and $F_a(\mathbf t):=\rho_a^{-17}F(\mathbf t/\rho_a)$. Set $A_a(n):=\A_K(F_a,n)$ as in Definition~\ref{def:divisor_sum}.
\end{definition}

\begin{definition}[Weight]\label{def:weight}
For a nonnegative weight $W=W_x$ set $D_x:=\mathcal E_x(W)$ using Definition~\ref{def:average}. For a single profile and scale take $W(n):=A_a(n)^2$ from Definition~\ref{def:rescale}.
\end{definition}

\begin{definition}[Prime score]\label{def:score}
To count prime entries as in Lemma~\ref{lem:pre_translates}, take $W$ of Definition~\ref{def:weight} with $D_x>0$ for all large $x$. Set $P_x:=\sum_{i\in K}\mathcal E_x(\pi_i W)/D_x$ and $P:=\liminf_{x\to\infty}P_x$.
\end{definition}

\begin{definition}[Loss and budget]\label{def:budget}
For a square set $G:=sJ(F_a,1)/I(F_a)$ using Definition~\ref{def:erase}. For any specified benchmark $G$ and the score in Definition~\ref{def:score}, set $B:=G-1$ and $L:=G-P$. Use $L/B$ only for $B>0$.
\end{definition}

\subsection{Estimates for exponential sums and character sums}\label{sec:pre_characters}

\begin{lemma}[Kloosterman sums, {Weil~\cite[p.~207]{wei48}}]\label{lem:pre_kloosterman}
Let $p$ be an odd prime and $a,b\in\mathbb Z$ with $p\nmid ab$. With $\mathrm e(t):=\exp(2\pi\mathrm i t)$ and $u^{-1}$ taken modulo $p$, we have
$|\sum_{u\in\mathbb F_p^\times}\mathrm e((au+bu^{-1})/p)|\le 2\sqrt p$.
\end{lemma}

This paper used results
about the zeros of Dirichlet $L$-functions reported
in~\cite{alp26,sli26} and verified by
Sutherland~\cite{sut26}.

\begin{lemma}[Nonvanishing, {Alp\"oge~\cite{alp26}, Slijep\v{c}evi\'c~\cite[Theorem~2.2.1]{sli26}, Sutherland~\cite[statements~1 and~3]{sut26}}]\label{lem:pre_nonvanishing}
Let $q\ge1$ and let $\chi$ be any Dirichlet character modulo $q$. If $\Re z>1/2$ and either $z\ne1$ or $\chi$ is nonprincipal, then $L(z,\chi)\ne0$.
\end{lemma}

\begin{lemma}[Smooth character sums, {Song and Yue~\cite[Lemma~4.9]{sy26_158}}]\label{lem:pre_smooth_sum}
Let $\chi$ be a character modulo $q\ge1$, $Y\ge1$ and $t\in\mathbb R$ with $q+Y+|t|\le x^{O(1)}$. If $w$ is smooth with support in a fixed compact subset of $(0,\infty)$ and $\|w^{(j)}\|_\infty\le x^{o(1)}$ for every fixed $j\ge0$, then
\[
 |\sum_{n\ge1}w(n/Y)\chi(n)n^{\mathrm i t}|
 \le x^{o(1)}(\sqrt Y+\ind_{\chi\ \mathrm{principal}}Y(1+|t|)^{-2}).
\]
\end{lemma}

\begin{lemma}[Burgess bound, {Trevi\~no~\cite[Theorem~1.4]{tre11}}]\label{lem:pre_burgess}
For every primitive character $\chi$ modulo $q>1$, $M\ge0$, $N\ge1$ and $\epsilon>0$, we have
$|\sum_{M<n\le M+N}\chi(n)|\ll_\epsilon N^{1/2}q^{3/16+\epsilon}$.
\end{lemma}

\begin{lemma}[Spaced points, {Song and Yue~\cite[Lemma~4.11]{sy26_158}}]\label{lem:pre_spaced_points}
Let $U\subset\mathbb R/\mathbb Z$ have pairwise distances at least $\delta\in(0,1]$. For complex coefficients $a_n$ supported on an interval of length $L\ge1$,
$\sum_{u\in U}|\sum_n a_n\mathrm e(nu)|^2\ll(\delta^{-1}+L)\sum_n|a_n|^2$.
\end{lemma}

\begin{lemma}[Fixed conductor factor, {Song and Yue~\cite[Lemma~4.12]{sy26_158}}]\label{lem:pre_fixed_conductor}
Let $f$ be a positive integer and $F,V,L\ge1$. For complex coefficients $a_n$ supported on $n\asymp L$, we have
\[
 \sum_{F\le k<2F}\sum_{\chi\bmod fk}^{\mathrm{prim}}\int_{-V}^V
 |\sum_n a_n\chi(n)n^{\mathrm i t}|^2\d t
 \ll (fF^2V+L)\sum_n|a_n|^2.
\]
\end{lemma}

\begin{definition}[Reduced fractions]\label{def:pre_fraction_sum}
For $N\ge1$, let $c_{u,v}$ be complex coefficients on coprime positive integers $u,v$ with $N/2<uv\le N$. For a Dirichlet character $\psi$ and $t\in\mathbb R$, set $F_\psi(t):=\sum_{u,v}c_{u,v}\psi(u)\overline{\psi(v)}(u/v)^{\mathrm i t}$.
\end{definition}

\begin{lemma}[Hybrid large sieve, {Young~\cite[Theorem~1.1, Eqs.~(1.3) and~(1.6)]{you24}}]\label{lem:pre_hybrid_sieve}
Let $k$ be a positive integer and $Q,T\ge1$. For $F_\psi$ in Definition~\ref{def:pre_fraction_sum} and $\epsilon>0$, we have
\[
 \int_{T/2}^T\sum_{\substack{Q/2<q\le Q\\(q,k)=1}}
 \sum_{\rho\bmod q}^{\mathrm{prim}}\sum_{\xi\bmod k}
 |F_{\rho\xi}(t)|^2\d t
 \ll_\epsilon (kQTN)^\epsilon(kQ^2T+N)\sum_{u,v}|c_{u,v}|^2.
\]
\end{lemma}

\subsection{Reciprocal sums}\label{sec:pre_reciprocal}

\begin{definition}[Twisted sums]\label{def:pre_twisted}
In Section~\ref{sec:pre_reciprocal} all scales and moduli are polynomially bounded in $x$, and $n\sim N$ means $N\le n<2N$. Take $H,M\ge1$, $Z:=HM$, $|\alpha_m|\le x^{o(1)}$ supported on $m\asymp M$ and $w\in C_c^\infty(0,\infty)$ with fixed support and each derivative $O(x^{o(1)})$. For integers $i,j\ge1$ set
$F_{\chi,i,j}(u):=\sum_{i\mid h,j\mid m}w(h/H)\overline{\alpha_m}\chi(m)\mathrm e(uhm)$.
\end{definition}

\begin{definition}[Mean over fractions]\label{def:pre_mean}
For $B,V\ge1$ and $f\ge1$ let $\mathcal M_f(B,V;i,j)$ be the sum of $\int_{-V}^V|F_{\chi,i,j}(v/l+y/Z)|^2\d y$ over $l\sim B$ coprime to $f$, units $v\bmod l$ and primitive $\chi\bmod f$, with $F$ from Definition~\ref{def:pre_twisted}.
\end{definition}

\begin{lemma}[Mixed mean square, {Song and Yue~\cite[Lemmas~4.14 and~4.29]{sy26_158}}]\label{lem:pre_mixed}
In Definition~\ref{def:pre_mean},
$\mathcal M_f(B,V;i,j)\le x^{o(1)}Z(fB^2V+Z+fBH)/(ij)$
even with $(m,c)=1$ imposed for $c\le x^{O(1)}$ depending on $l,v,\chi$.
\end{lemma}

\begin{definition}[Reciprocal sums]\label{def:pre_reciprocal}
Take $r\sim R$, $q\sim Q$ with $rq$ squarefree and $R,Q\ge1$. Fix a unit $a_r\bmod r$ and any unit $a_{rq}\bmod rq$ reducing to $a_r$. With $\mathrm e_b(t):=\mathrm e(t/b)$ and modular division by units, set
$T_{r,q}:=\sum_{(h,m)=1,(m,rq)=1}w(h/H)\alpha_m\mathrm e_{rq}(a_{rq}h/m)$
using Definition~\ref{def:pre_twisted}.
\end{definition}

\begin{lemma}[Reciprocal mean square, {Song and Yue~\cite[Lemma~4.17]{sy26_158}}]\label{lem:pre_reciprocal}
In Definition~\ref{def:pre_reciprocal}, if $R\le Z$, $Z\sqrt R\le Q^2$ and $H\sqrt R\le Q$, then $\sum_{r,q}|T_{r,q}|^2\le x^{o(1)}RQ^2Z$.
\end{lemma}

\begin{definition}[Frequency weights]\label{def:pre_frequency}
Let $\mu$ be the M\"obius function. For $q\ge1$ and $s\bmod rq$ set $n:=(q,s)$, $t:=q/n$, $Y:=\sqrt{Z/R}$ and
$\omega_q(s):=\prod_{p\mid n,p\nmid t}(p/(p+1))\sum_{l\mid n,(l,t)=1,lt\ge Y}\mu^2(l)/l$.
Fix $W\in C_c^\infty(0,\infty)$ nonnegative with $W\ge1$ on $[1,2]$.
\end{definition}

\begin{definition}[Character averages]\label{def:pre_character_averages}
For $\chi\bmod r$ put $G_{\chi,i,j}:=F_{\chi,i,j}\overline{F_{\bar\chi,j,i}}$. Take $C$ above the support of $w$ and set $G_\chi:=\sum_{i,j\le CH}\mu(i)\mu(j)G_{\chi,i,j}$. For $1$-periodic $G$ and weights $v$ set
$\mathcal A_r(\chi,v,G):=\sum_{q\ge1}W(q/Q)\sum_{s\bmod rq}v_q(s)\chi(s)G(s/(rq))$,
$D_r(\chi,v):=\overline{\chi(a_r)}\mathcal A_r(\chi,v,G_\chi)/\varphi(r)$.
\end{definition}

\begin{lemma}[Positive majorant, {Song and Yue~\cite[proof of Lemma~4.21]{sy26_158}}]\label{lem:pre_majorant}
In Definitions~\ref{def:pre_frequency} and~\ref{def:pre_character_averages}, if $1\le Y\le Q$, then $\sum_q|T_{r,q}|^2\le\sum_{\chi\bmod r}D_r(\chi,\omega)$ at each squarefree $r\sim R$.
\end{lemma}

\begin{lemma}[Small denominators, {Song and Yue~\cite[Lemma~4.22]{sy26_158}}]\label{lem:pre_small_denominators}
Under the hypotheses of Lemma~\ref{lem:pre_reciprocal}, for squarefree $r\sim R$ and the principal $\chi_0\bmod r$,
$|D_r(\chi_0,\omega)|+|\sum_{\chi\ne\chi_0}D_r(\chi,\omega-1)|\le x^{o(1)}Q^2Z$.
\end{lemma}

\begin{definition}[Conductor and smoothing]\label{def:pre_conductor}
Let $\chi\bmod r$ be induced by a primitive $\chi^*\bmod f$ with $f>1$. Take $c:=r/f$ and $a:=c/l$ for $l\mid c$. Choose a fixed even Schwartz function $K$ with smooth compactly supported Fourier transform equal to one on the frequencies of $G:=G_{\chi,i,j}$ divided by $Z$. Set
$\Phi_a(u):=\sum_{q\ge1}W(q/Q)\sum_{n\in\mathbb Z}\chi^*(n)K(Z(n/(faq)-u))$.
\end{definition}

\begin{lemma}[Smoothing, {Song and Yue~\cite[Lemma~4.25]{sy26_158}}]\label{lem:pre_character_smoothing}
In Definition~\ref{def:pre_conductor},
$\mathcal A_r(\chi,1,G)=Z\sum_{l\mid c}\mu(l)\chi^*(l)\int_0^1G(u)\Phi_{c/l}(u)\d u$.
\end{lemma}

\begin{definition}[Dual weight]\label{def:pre_dual}
Set $T:=Z/(aQ)$, $\tau_*:=\sum_{v\bmod f}\chi^*(v)\mathrm e_f(v)$ and $W_1(y,z):=\int_{\mathbb R}vW(v)\widehat K(yv)\mathrm e(-zv)\d v$ with $\widehat K(t):=\int_{\mathbb R}K(v)\mathrm e(-tv)\d v$.
\end{definition}

\begin{lemma}[Two Poisson summations, {Song and Yue~\cite[proof of Lemma~4.25]{sy26_158}}]\label{lem:pre_double_poisson}
In Definition~\ref{def:pre_dual},
$\Phi_a(u)=(aQ^2\tau_*/Z)\sum_{k\ne0,b\in\mathbb Z}\overline{\chi^*(k)}W_1(k/T,Q(aku-b))$.
\end{lemma}

\begin{lemma}[Reduced center, {Song and Yue~\cite[Lemma~4.28]{sy26_158}}]\label{lem:pre_reduced_center}
In Lemma~\ref{lem:pre_double_poisson} fix coprime $t,b_1$ with $t>0$ and put $P:=1/\max(t/T,Q|atu-b_1|)$. The sum over $(k,b)=n(t,b_1)$, $n\ne0$, before the prefactor is $O(x^{o(1)}\sqrt P)$.
\end{lemma}

\begin{lemma}[Fixed conductor, {Song and Yue~\cite[Lemma~4.30]{sy26_158}}]\label{lem:pre_fixed_average}
Under the hypotheses of Lemma~\ref{lem:pre_reciprocal}, for $f>1$,
$\sum_{r,\chi}|\mathcal A_r(\chi,1,G_{\chi,i,j})|/\varphi(r)\le x^{o(1)}RQ^2Z/(fij)$
over squarefree $r\sim R$ and characters modulo $r$ of conductor $f$.
\end{lemma}

\subsection{Residue classes and divisor weights}\label{sec:pre_classes}

\begin{definition}[Coherent classes, {Song and Yue~\cite[Definition~2.6]{sy26_158}}]\label{def:pre_classes}
In Section~\ref{sec:pre_classes} each prime $p$ has a list $A_p$ of at most $C$ units modulo $p$, with $C$ fixed. Write $\tau(q)$ for the number of positive divisors of $q$. For squarefree $q$ set $\mathcal A(q):=\{a\bmod q:a\bmod p\in A_p\text{ for all }p\mid q\}$. Omit moduli with empty lists. A coherent family $(a_q)$ fixes one choice per prime and combines the choices by the Chinese remainder theorem.
\end{definition}

\begin{definition}[Discrepancy, {Song and Yue~\cite[Definition~2.1]{sy26_158}}]\label{def:pre_discrepancy}
For a finitely supported $f$ and $(a,q)=1$ set
$\Delta(f;q,a):=\sum_{n\equiv a\bmod q}f(n)-\varphi(q)^{-1}\sum_{(n,q)=1}f(n)$.
\end{definition}

\begin{definition}[Distribution, {Song and Yue~\cite[Definitions~2.7 and~4.34]{sy26_158}}]\label{def:pre_distribution}
For a family $\mathcal B$ of squarefree moduli let $f\in\mathcal E(\mathcal B)$ mean that, uniformly in the lists of Definition~\ref{def:pre_classes}, for all fixed $D,A>0$ the discrepancy in Definition~\ref{def:pre_discrepancy} satisfies
$\sum_{q\in\mathcal B}\tau(q)^D\max_{a\in\mathcal A(q)}|\Delta(f;q,a)|\ll_{D,A,C}x(\log x)^{-A}$.
\end{definition}

\begin{lemma}[Completion, {Song and Yue~\cite[proof of Lemma~4.31]{sy26_158}}]\label{lem:pre_poisson_completion}
For $(a,q)=1$, $\psi\in C_c^\infty(0,\infty)$, $\psi_N(n):=\psi(n/N)$, $N>0$, and finitely supported $\alpha$, set $c_q(h):=\sum_{u\bmod q,(u,q)=1}\mathrm e_q(uh)$. Then
\[
 \Delta(\alpha*\psi_N;q,a)=\frac Nq\sum_{(m,q)=1}\alpha_m\sum_{h\ne0}\widehat\psi(hN/q)(\mathrm e_q(ah/m)-c_q(h)/\varphi(q)).
\]
\end{lemma}

\begin{lemma}[Coherent averaging, {Song and Yue~\cite[Lemmas~5.5 and~5.6]{sy26_176}}]\label{lem:pre_averaging}
Choose the residues in Definition~\ref{def:pre_classes} independently and uniformly at the primes. For any nonnegative $E_q$ on $\mathcal A(q)$,
$\sum_{a\in\mathcal A(q)}E_q(a)=|\mathcal A(q)|\mathbb E E_q(a_q)$.
\end{lemma}

\begin{lemma}[Assignments, {Song and Yue~\cite[proof of Lemma~3.380]{sy26_168}}]\label{lem:pre_assignments}
If each $p\mid q$ occurs at one of $k$ sites in the first product, the second or both, there are at most $(3k)^{\omega(q)}$ assignments, where $\omega(q)$ counts distinct prime divisors.
\end{lemma}

\begin{lemma}[Divisor moments, {Song and Yue~\cite[Lemma~2.32]{sy26_158}}]\label{lem:pre_moments}
For fixed $D,c>0$ and $q\le x^{1-c}$, $\sum_{n\le2x,\ n\equiv b\bmod q}\tau(n)^D\ll (x/q)\tau(q)^C(\log x)^C$ for some $C=C(D,c)$, uniformly in $b$.
\end{lemma}

\begin{lemma}[Weighted transfer, {OpenAI~\cite[Propositions~2.11 and~2.14]{oai26}}]\label{lem:pre_transfer}
Fix $K,c>0$. Let $f$ be supported on $n\asymp x$ with $|f(n)|\ll(\tau(n)\log x)^K$. Take squarefree moduli $q\le x^{1-c}$ in $\mathcal B$. If $\sum_{q\in\mathcal B}|\Delta(f;q,a_q)|\ll_A x(\log x)^{-A}$ uniformly over coherent choices for every $A>0$, then $f\in\mathcal E(\mathcal B)$.
\end{lemma}

\begin{lemma}[Enlargements, {Song and Yue~\cite[proof of Lemma~4.49]{sy26_158}}]\label{lem:pre_enlargements}
For $1\le q,Y\le x^{O(1)}$ and bounded integral $k\ge1$ with $Z:=Y^{1/k}\ge x^\delta$ for fixed $\delta>0$, there are $\gg Y/(\log x)^k$ sets of $k$ primes in $[(1-1/(2k))Z,Z]$ whose product is coprime to $q$ and lies in $[Y/2,Y]$.
\end{lemma}

\begin{lemma}[Lifting, {Song and Yue~\cite[proof of Lemma~4.63]{sy26_158}}]\label{lem:pre_lifting}
For $(e,q)=(a,q)=1$, $\sum_{b\bmod qe,\ b\equiv a\bmod q,\ (b,e)=1}\Delta(f;qe,b)=\Delta(f\mathbf1_{(\cdot,e)=1};q,a)$.
\end{lemma}

\begin{lemma}[Harmonic mass, {Song and Yue~\cite[Lemma~3.60]{sy26_162}}]\label{lem:pre_harmonic}
Let $W:=\prod_{p\le\log\log\log x}p$ and $B:=\varphi(W)\log x/W$. Uniformly for $0\le y\le.344$,
$\sum_{s\le x^y,(s,W)=1}\mu^2(s)/\varphi(s)=yB+o(B)$.
\end{lemma}

\begin{lemma}[Prime intervals, {Song and Yue~\cite[proof of Lemma~3.61]{sy26_162}}]\label{lem:pre_reciprocal_prime_sum}
For fixed $0<u<v$, $\sum_{x^u<p\le x^v}1/p=\log(v/u)+O_{u,v}(1/\log x)$.
\end{lemma}

\begin{lemma}[Local means, {cf.~Song and Yue~\cite[Lemmas~2.14 and~3.378]{sy26_168}}]\label{lem:pre_local}
For $n$ uniform modulo a prime $p$, set $L_a:=(1-p\mathbf1_{n\equiv a\bmod p})/(p-1)$. Then $\mathbb E L_a=0$ and $\mathbb E L_a L_b=(p\mathbf1_{a=b}-1)/(p-1)^2$ for residues $a,b$.
\end{lemma}

\begin{lemma}[Signed comparison, {cf.~Song and Yue~\cite[Lemmas~3.229 and~3.251]{sy26_162}}]\label{lem:pre_signed}
In a real inner product space,
$\|X\|^2=2(X,D)-\|D\|^2+\|X-D\|^2$
and $\|Y+B\|^2-\|Y-A\|^2=2(Y,A+B)+\|B\|^2-\|A\|^2$.
\end{lemma}

\subsection{Convolutions in arithmetic progressions}\label{sec:pre_convolutions}

\begin{definition}[Coefficients, {Song and Yue~\cite[Definition~2.2]{sy26_158}}]\label{def:pre_coefficient_scales}
A coefficient at scale $N\ge1$ is supported on $n\asymp N$ and bounded by $(\tau(n)\log x)^C$ up to a fixed factor. A smooth factor is $W(n/N)$ with $W$ supported on a fixed compact subset of $(0,\infty)$ and $\|W^{(j)}\|_\infty\ll_j(\log x)^{C_j}$ for every $j\ge0$. Write $*$ for Dirichlet convolution.
\end{definition}

\begin{definition}[Siegel--Walfisz property, {Song and Yue~\cite[Definition~2.3]{sy26_158}}]\label{def:pre_sw}
A coefficient $\beta$ at $N$ in Definition~\ref{def:pre_coefficient_scales} has property $S$ if, for some fixed $C$ and every $A>0$, the discrepancy of Definition~\ref{def:pre_discrepancy} satisfies $|\Delta(\beta\ind_{(\cdot,v)=1};q,a)|\ll_A\tau(qv)^CN(\log x)^{-A}$ uniformly for $q,v\ge1$ and $(a,q)=1$.
\end{definition}

\begin{lemma}[Prime intervals, {OpenAI~\cite[Proposition~2.10]{oai26}}]\label{lem:pre_prime_interval_distribution}
For fixed $\xi>0$ and $N\ge x^\xi$, $\mathbf1_{\mathbb P}\ind_I$ has $S$ of Definition~\ref{def:pre_sw} uniformly over intervals $I\subseteq[N,2N]$.
\end{lemma}

\begin{lemma}[Smooth cutoffs, {Song and Yue~\cite[Lemma~2.21]{sy26_158}}]\label{lem:pre_cutoff}
For fixed $\xi>0$ and $x^\xi\le N\le4x$, every smooth factor at $N$ has $S$, also after multiplication by $\mu(n)\ind_{n\le(2x)^{1/20}}$ with $\mu$ the M\"obius function.
\end{lemma}

\begin{lemma}[Convolution, {Song and Yue~\cite[Lemma~3.372]{sy26_158}}]\label{lem:pre_convolution}
If the product of a fixed number of scales is $\ll x$, the convolution is a coefficient at that product scale and inherits $S$ from any factor at scale $\ge x^\xi$ for fixed $\xi>0$.
\end{lemma}

\begin{definition}[Boundary strips]\label{def:pre_strip}
Fix $k\ge1$, $0<\rho<1$ and a nonzero vector $a\in\mathbb R^k$. For $0<h<1$ and $T>0$, let $B(h,T)$ count integer tuples with $n_i\ge x^\rho/2$, $\prod_i n_i\le4x$ and $|\sum_i a_i\log n_i-\log T|\le h$.
\end{definition}

\begin{lemma}[Sharp cuts, {Song and Yue~\cite[Lemma~3.376 and proof of Lemma~3.380]{sy26_158}}]\label{lem:pre_sharp}
In Definition~\ref{def:pre_strip}, $B(h,T)\ll(xh+x^{1-\rho})(\log x)^{k-1}$ uniformly in $h,T$.
\end{lemma}

\begin{lemma}[Grouping, {Polymath~\cite[Lemma~3.1]{pol14}}]\label{lem:pre_grouping}
Let $1/10<\sigma<1/2$. A finite list of nonnegative terms summing to one has a term $\ge1/2+\sigma$, a subsum in $(1/2-\sigma,1/2]$ or three distinct positions in $[2\sigma,1/2-\sigma]$ with all pair sums $\ge1/2+\sigma$.
\end{lemma}

\begin{lemma}[Convolution, {Polymath~\cite[Theorem~2.9]{pol14}, OpenAI~\cite[Proposition~2.15]{oai26}}]\label{lem:pre_classical}
Let $\alpha,\beta$ be coefficients at $M,N\ge x^\xi$ with $MN\asymp x$ and $S$ for $\beta$. For fixed $\xi,\epsilon,A>0$ we have
\[
 \sum_{q\le x^{1/2-\epsilon}}\max_{(a,q)=1}|\Delta(\alpha*\beta;q,a)|\ll x(\log x)^{-A}.
\]
\end{lemma}

\begin{definition}[Dense divisibility]\label{def:pre_dense}
For $Y\ge2$, a positive integer $q$ is singly $Y$-densely divisible if every $1\le U\le Yq$ admits $d\mid q$ with $U/Y\le d\le U$. Write $q_{<p}:=\prod_{\ell\mid q,\ \ell<p}\ell$ over primes $\ell$.
\end{definition}

\begin{lemma}[Prime factor test, {OpenAI~\cite[Lemma~2.2]{oai26}}]\label{lem:pre_prime_factor_test}
A squarefree $q$ satisfies Definition~\ref{def:pre_dense} if $p\le Yq_{<p}$ for every prime $p\mid q$ with $p>Y$.
\end{lemma}

\begin{definition}[Distribution on dense moduli]\label{def:pre_dense_sum}
Fix $0<\omega<1/12$, $0<\delta<1/4+\omega$ and $\epsilon>0$. For a coherent choice $a_q$ of Definition~\ref{def:pre_classes}, put $D(f):=\sum_q|\Delta(f;q,a_q)|$ over squarefree $q\le x^{1/2+2\omega-\epsilon}$ satisfying Definition~\ref{def:pre_dense} with $Y=x^\delta$. All estimates are uniform in the choice.
\end{definition}

\begin{lemma}[One smooth factor, {OpenAI~\cite[Lemma~2.20]{oai26}}]\label{lem:pre_smooth_factor}
In Definition~\ref{def:pre_dense_sum} let $\alpha$ be a coefficient at $M$ and $\psi$ smooth at $N$, with $MN\asymp x$, $x^{1/2-\sigma}\le N\le x^{1/2}$ and $0<4\sigma<1-28\omega-8\delta$. Then $D(\alpha*\psi)\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}

\begin{definition}[Three smooth factors]\label{def:pre_three_factors}
In Definition~\ref{def:pre_dense_sum} take $1/18+28\omega/9+2\delta/9<\sigma<1/2$. Let $\alpha$ be a coefficient at $M$ and $\psi_i$ smooth at $N_i$ for $1\le i\le3$, with $MN_1N_2N_3\asymp x$, $x^{2\sigma}\le N_i\le x^{1/2-\sigma}$ and $N_iN_j\ge x^{1/2+\sigma}$ for $i\ne j$.
\end{definition}

\begin{lemma}[Three factors, {Polymath~\cite[Theorem~2.8(v)]{pol14}, OpenAI~\cite[Proposition~2.17]{oai26}}]\label{lem:pre_three_factors}
In Definition~\ref{def:pre_three_factors}, $D(\alpha*\psi_1*\psi_2*\psi_3)\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}

\subsection{Divisors of squarefree moduli}

\begin{definition}[Bilinear coefficients, {Song and Yue~\cite[Definition~3.840]{sy26_158}}]\label{def:pre_coefficients}
Fix $c>0$ and take $MN\asymp x$, $x^c\le N\le\sqrt x$. Take coefficients $\alpha,\beta$ at $M,N$ with $S$ for $\beta$ as in Definitions~\ref{def:pre_coefficient_scales} and~\ref{def:pre_sw}. Fix coherent units $a_b$ as in Definition~\ref{def:pre_classes}.
\end{definition}

\begin{definition}[Splitting the modulus, {Song and Yue~\cite[Definitions~3.841 and~3.842]{sy26_158}}]\label{def:pre_split}
In Definition~\ref{def:pre_coefficients} take a set $\mathcal B$ of squarefree moduli with one split $b=rq$ each, $r\asymp R$, $q\asymp Q$, $R\le Nx^{-c}$, $Q\le N$, $RQ^2\le x^{1-c}$ and $RQ\ge x^{1/2+c}$. Choose one divisor per $r$ at scale $\Delta_*$ and two possibly equal divisors per $q$ at fixed scales with product $S_*$.
\end{definition}

\begin{definition}[Divisor inequalities, {Song and Yue~\cite[Definitions~3.842 and~3.843]{sy26_158}}]\label{def:pre_inequalities}
In Definition~\ref{def:pre_split} set $H_0:=RQ^2/M$, $K:=MH_0S_*/\Delta_*$ and $J:=1+H_0S_*\Delta_*/N$. Require $H_0/S_*$, $\Delta_* H_0^2/N$, $J\sqrt K H_0^2/N$ and $JK^{3/2}H_0^2/(N\Delta_*)$ to be at most $x^{-c}$.
\end{definition}

\begin{lemma}[Two divisors, {Song and Yue~\cite[Lemma~3.845]{sy26_158}}]\label{lem:pre_bilinear}
Under Definitions~\ref{def:pre_coefficients}--\ref{def:pre_inequalities}, $\sum_{b\in\mathcal B}|\Delta(\alpha*\beta;b,a_b)|\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}

\begin{definition}[A smooth convolution, {Song and Yue~\cite[Definitions~4.5 and~4.6]{sy26_158}}]\label{def:pre_smooth}
Fix $0<\nu<10^{-3}$. Take a coefficient $\alpha$ at $M$ and a smooth factor $\psi$ at $N$ with $MN\asymp x$. Let $\mathcal B(N)$ contain precisely the squarefree $b$ with $\theta:=\log_x b\in[.52,.592]$, $\log_x N\ge2\theta-3/4+5\nu$ and some $r\mid b$ satisfying $2\theta-1+2\nu\le\log_x r\le2\theta-1+3\nu$.
\end{definition}

\begin{lemma}[One smooth factor, {Song and Yue~\cite[Theorem~4.7 and Lemma~4.31]{sy26_158}}]\label{lem:pre_smooth}
Under Lemma~\ref{lem:pre_nonvanishing} and Definition~\ref{def:pre_smooth}, the weighted discrepancy sum of Definition~\ref{def:pre_distribution} for $\alpha*\psi$ over $\mathcal B(N)$ is $O(x^{1-\nu/2})$ for each fixed divisor power. For coherent $a_b$, $\sum_{b\in\mathcal B(N)}|\Delta(\alpha*\psi;b,a_b)|\ll x^{1-3\nu/4}$.
\end{lemma}

\subsection{The cubic mean square}\label{sec:pre_cubic}

\begin{definition}[Fourier transform, {Song and Yue~\cite[Definition~4.8]{sy26_158}}]\label{def:pre_transform}
In this subsection all scales and moduli are polynomially bounded in $x$. For $W\in C_c^\infty((0,\infty))$ with fixed compact support and $\|W^{(j)}\|_\infty\le x^{o(1)}$ for every fixed $j\ge0$, let $\widehat W(y):=\int_{\mathbb R} W(u)\mathrm e(-uy)\d u$.
\end{definition}

\begin{definition}[Cubic character sum, {Song and Yue~\cite[Definition~4.77]{sy26_158}}]\label{def:pre_cubic}
For squarefree $f$ let $\tau_f(\chi):=\sum_{v\bmod f}\chi(v)\mathrm e(v/f)$ and $\mathcal K_f(y):=(f\varphi(f))^{-1}\sum_{\chi\bmod f}^{\mathrm{prim}}\tau_f(\chi)^3\overline{\chi(y)}$. For a fraction $y$ use modular division and set the sum to zero unless both entries are units.
\end{definition}

\begin{definition}[Frequency factors, {Song and Yue~\cite[Definition~4.79]{sy26_158}}]\label{def:pre_cubic_frequency}
For $H_i,M\ge1$ set $Z:=MH_1H_2H_3$. Let $w$ be the convolution of $W_i(n/H_i)\ind_{(n,d_i)=1}$ for $1\le i\le3$, with $d_i$ fixed and $W_i$ as in Definition~\ref{def:pre_transform}. Take $|\alpha_m|\le x^{o(1)}$ on $m\asymp M$, with all data independent of the moduli.
\end{definition}

\begin{definition}[Reciprocal sum, {Song and Yue~\cite[Definition~4.80]{sy26_158}}]\label{def:pre_cubic_reciprocal}
For squarefree $rq$ with $R\le r<2R$, $r>1$ and $Q\le q<2Q$ take units $a_{rq}$ with $a_{rq}\equiv a_r\bmod r$. Using Definitions~\ref{def:pre_cubic} and~\ref{def:pre_cubic_frequency}, set $T_{r,q}:=\sum_{h,m}w(h)\alpha_m\mathcal K_{rq}(a_{rq}h/m)$.
\end{definition}

\begin{lemma}[Cubic mean square, {Song and Yue~\cite[Theorem~4.97]{sy26_158}}]\label{lem:pre_cubic}
In Definition~\ref{def:pre_cubic_reciprocal}, if $RZ\le Q^2$ and $R^4M\le Q$, then $\sum_{r,q}|T_{r,q}|^2\le x^{o(1)}RQ^2Z$.
\end{lemma}

\begin{lemma}[Small conductors, {Song and Yue~\cite[proof of Lemma~4.104]{sy26_158}}]\label{lem:pre_small_conductors}
For $F,M\ge1$ and $|a_m|\le x^{o(1)}$ supported on $m\asymp M$, we have $\sum_{F\le f<2F}\varphi(f)^{-1}\sum_{\chi\bmod f}^{\mathrm{prim}}|\sum_m a_m\chi(m)|^2\le x^{o(1)}(F^2+M)M/F$.
\end{lemma}

\begin{lemma}[Separation of conductors, {Song and Yue~\cite[proof of Lemma~4.107]{sy26_158}}]\label{lem:pre_separation}
For $W,V$ in Definition~\ref{def:pre_transform} and $c\in\mathbb R$, set $G_y(z):=V(z)\widehat W(cz/y)$. For $1\le y\le2$ both $G_y$ and $\partial_yG_y$ satisfy the same support and derivative bounds uniformly in $c,y$.
\end{lemma}

\subsection{Rough factors and restricted pairs}\label{sec:pre_rough}

\begin{definition}[Factor sizes, {Song and Yue~\cite[Definitions~4.115 and~4.116]{sy26_158}}]\label{def:pre_sizes}
Fix $0<c<.14$. Order $U=(u_i)_{i=1}^n$ by $c\le u_1\le\cdots\le u_n$ with $\sum_i u_i=1$. Give $(1)$ mass one and use $\d\mu:=\d u_1\cdots\d u_{n-1}/\prod_i u_i$ for $n\ge2$. For bounded $F$, continuous $\mu$-almost everywhere and defined down to $u_1=c/2$, set $F_x(m):=F((\log_m p)_{p\mid m})$ on squarefree $m$ with all $p\ge x^c$, and zero elsewhere.
\end{definition}

\begin{definition}[Three counts, {Song and Yue~\cite[Definitions~4.64, 4.67 and~4.68]{sy26_158}}]\label{def:pre_counts}
For $0<a<1/2$ and $U$ in Definition~\ref{def:pre_sizes} let $u(S):=\sum_{i\in S}u_i$. Call $S$ low if $u(S)<a$ and high if $u(S)>1-a$. Set $U_0:=\sum_{u(S)<a}(-1)^{\#S}$. Let $J_0$ count unordered partitions into three nonempty low sets and $K_0$ count high triples with all pairs low.
\end{definition}

\begin{definition}[Pairs of lists, {Song and Yue~\cite[Definitions~4.42--4.44 and~4.112]{sy26_158}}]\label{def:pre_pair_moduli}
For $.52497\le t\le.5704$, let $\mathcal Q(t)$ consist of squarefree $b_0\mid W_0d_1d_2$. Each $d_j$ is the product of a list of primes of lengths $\log_x p\le.15$, total $v_j\le.2852$ and $v_1+v_2\le t$. The sum $A_j(u)$ of lengths at least $u$ satisfies $A_j(.057)\le.1997$ and $A_j(u)+1.5u\le\max(v_j,.23977,.21479+u)$ for $10^{-9}\le u<.057$.
\end{definition}

\begin{definition}[Restricted pairs, {Song and Yue~\cite[Definitions~4.136, 4.137 and~4.152]{sy26_158}}]\label{def:pre_restricted}
In Definition~\ref{def:pre_pair_moduli} require $A_j(.057)\le.1869$ for both lists to obtain $\mathcal Q^*(t)$. For $.525\le t_0\le.54$ let $\mathcal B(t_0)$ consist of squarefree $b_0d$ with $b_0\in\mathcal Q^*(t_0-.000002)$, all primes of $d$ at most $x^{10^{-9}}$ and $\log_x(b_0d)\in[t_0-10^{-7},t_0]$.
\end{definition}

\begin{definition}[Central range, {Song and Yue~\cite[Definitions~4.60 and~4.64]{sy26_158}}]\label{def:pre_central}
Take $a=.41765$ in Definition~\ref{def:pre_counts} on squarefree $m\in[x+h_i,2x+h_i)$ having all primes above $x^{.16468}$ and no divisor with $\log_m d\in[a,1-a]$. Extend the counts by zero. In Definition~\ref{def:pre_pair_moduli} take $\mathcal Q_c:=\mathcal Q(.52938)$ with $A_j(.057)\le.191$ on each list.
\end{definition}

\begin{lemma}[Signs, {Song and Yue~\cite[Lemma~4.69]{sy26_158}}]\label{lem:pre_signs}
On the support in Definition~\ref{def:pre_central}, $U_0+2J_0-6K_0$ is one on primes, $-24$ on five primes with all pairs low and zero otherwise.
\end{lemma}

\begin{lemma}[Five factors, {Song and Yue~\cite[proof of Lemma~4.71]{sy26_158}}]\label{lem:pre_five_volume}
For $a=.41765$, let $m_5$ be the measure in Definition~\ref{def:pre_sizes} of the lists of five sizes at least $.16468$ with every pair low. Then
\[
 24m_5\le \frac{24(5a-2)^4}{144\cdot5!\,(1-2a)(a/2)^4}<.000270 .
\]
\end{lemma}

\begin{lemma}[Central products, {Song and Yue~\cite[Lemmas~4.72 and~4.73]{sy26_158}}]\label{lem:pre_central}
The counts in Definition~\ref{def:pre_central} belong to $\mathcal E(\mathcal Q_c)$, also after dropping the exclusion of divisors with $\log_m d\in[a,1-a]$.
\end{lemma}

\begin{lemma}[Prime distribution, {Song and Yue~\cite[Theorem~4.50]{sy26_158}}]\label{lem:pre_pair_primes}
For each shift $h_i$, $\ind_{\mathbb P}\ind_{[x+h_i,2x+h_i)}\in\mathcal E(\mathcal Q(.52497))$ in Definition~\ref{def:pre_pair_moduli}.
\end{lemma}

\begin{lemma}[Two parts, {Song and Yue~\cite[proofs of Lemmas~4.47 and~4.154]{sy26_158}}]\label{lem:pre_two_parts}
For $b_*\in\mathcal B(t_0)$ of Definition~\ref{def:pre_restricted} and $.041\le v\le.064$, some $d\mid b_*$ satisfies $|\log_x d-v|\le2\cdot10^{-9}$.
\end{lemma}

\begin{lemma}[Smooth completion, {Song and Yue~\cite[Lemma~4.114]{sy26_158}}]\label{lem:pre_completion}
For $MN\asymp x$ take a coefficient $\alpha$ at $M$ and smooth $\psi$ at $N$. On $[x/2,3x]$, $\log_x N\ge2t-.74997$ implies $\alpha*\psi\in\mathcal E(\mathcal Q(t))$.
\end{lemma}

\begin{lemma}[Restricted completion, {Song and Yue~\cite[Lemma~4.154]{sy26_158}}]\label{lem:pre_variable_smooth}
For the factors of Lemma~\ref{lem:pre_completion}, $\alpha*\psi\in\mathcal E(\mathcal Q^*(t_0-.000002))$ if $\log_x N\ge2t_0-.749993$ in Definition~\ref{def:pre_restricted}.
\end{lemma}

\begin{lemma}[Two groups, {Song and Yue~\cite[Lemmas~4.153 and~4.154]{sy26_158}}]\label{lem:pre_variable_groups}
For the coefficients of Definition~\ref{def:pre_coefficients}, $\alpha*\beta\in\mathcal E(\mathcal Q^*(t_0-.000002))$ if $\log_x N\ge.30+4(t_0-.5)+.000030$ in Definition~\ref{def:pre_restricted}.
\end{lemma}

\subsection{Short tests and the exterior vector}\label{sec:pre_short}

\begin{definition}[Lengths and factors, {Song and Yue~\cite[Definitions~3.522, 4.222 and~4.225]{sy26_158}}]\label{def:pre_lengths}
Set $s':=37/125$, $X:=.262485$, $Y:=.2852$, $\eta:=.15$, $\epsilon:=10^{-9}$ and $b_0:=\varphi(W_0)\log x/W_0$. For $u=\log_x r\le Y$ record the unordered list of lengths $z_j=\log_x p\ge a$ of the prime factors of $r$, where $\epsilon\le a\le\eta$.
\end{definition}

\begin{lemma}[Large prime factors, {Song and Yue~\cite[Lemmas~3.596 and~4.226]{sy26_158}}]\label{lem:pre_large_factor_law}
For squarefree $r$ coprime to $W_0$, the measures assigning mass $1/(b_0\varphi(r))$ to the data of Definition~\ref{def:pre_lengths} converge weakly to the following law with marginal $\d u$ on $[0,Y]$. On lists of size $m$ with $\sum_j z_j\le u$ it is
\[
 \rho((u-\sum_j z_j)/a)\,\d u\,\frac{1}{m!}\prod_{j=1}^m\frac{\d z_j}{z_j},
 \qquad \rho|_{[0,1]}=1,\quad t\rho'(t)=-\rho(t-1)\quad(t>1),
\]
where $\rho$ is continuous.
\end{lemma}

\begin{definition}[Profiles, {Song and Yue~\cite[Definitions~3.529, 3.531, 4.51 and~4.52]{sy26_158}}]\label{def:pre_profiles}
Use Definition~\ref{def:divisor_sum} for $36$ admissible shifts, $e=1$ and $s'=37/125$ in place of $s$. Use the law $\nu$ of Lemma~\ref{lem:pre_large_factor_law} at $a=\epsilon$ with $u=s't$ and marginal $\d t$. Take bounded real $U$ continuous almost everywhere, supported on $s'\sum_j t_j\le Y$. When $U\ne0$, impose the single-list conditions of Definition~\ref{def:pre_pair_moduli} after each omission with retained total $>.21476$.
\end{definition}

\begin{definition}[Ordinary normalization, {Song and Yue~\cite[Definition~3.531]{sy26_158}}]\label{def:pre_norm_profiles}
For $U$ of Definition~\ref{def:pre_profiles} let $I:=\int U^2\d\nu^{36}>0$ and $D_x:=\mathbb E[\A_{\{1,\ldots,36\}}(U,n)^2]$, where $\mathbb E$ is $W_0/x$ times summation over $x\le n<2x$ in a class $c_0$ avoiding all shifts modulo $W_0$.
\end{definition}

\begin{definition}[Reflected intervals, {Song and Yue~\cite[Definitions~4.58 and~4.113]{sy26_158}}]\label{def:pre_reflected}
Partition $(.23977,.262485]$ from right to left into short intervals $S_j$. Reflect their endpoints about $.262485$ to form exterior intervals $E_j$, closed at the right. For $l=S_j,E_j$ with $j\le k$ set $T_l:=\sup l$ and on exterior intervals $y_l:=.87498-2T_l$.
\end{definition}

\begin{definition}[Retained sums, {Song and Yue~\cite[Definitions~3.532, 4.53 and~4.113]{sy26_158}}]\label{def:pre_retained_sums}
For $J_i:=\{1,\ldots,36\}\setminus\{i\}$ set $V_{il}:=\ind_{s'\sum_{j\in J_i}t_j\in l}\int U\d\nu_i$ in Definitions~\ref{def:pre_profiles} and~\ref{def:pre_reflected}. Define $V_{il,x}$ by replacing the integral with the sum over additional roots $r_i$ coprime to the retained roots, weighted by $1/(s'b_0\varphi(r_i))$. Set $X_{il}:=\A_{J_i}(V_{il,x},n)$, $m_i:=n+h_i$ and $d_l:=(s'/I)\sum_i\int V_{il}^2\d\nu^{35}$.
\end{definition}

\begin{definition}[Prime matrix, {Song and Yue~\cite[Definitions~4.54 and~4.59]{sy26_158}}]\label{def:pre_prime_matrix}
With Definitions~\ref{def:pre_norm_profiles} and~\ref{def:pre_retained_sums} take $H_k$ to be the block on $S_j,E_j$, $j\le k$, of a subsequential limit of $(D_x^{-1}\sum_i\mathbb E[\pi_i X_{il}X_{il'}])_{l,l'}$ along a sequence attaining the lower limit of the prime score.
\end{definition}

\begin{definition}[Short test, {Song and Yue~\cite[Definitions~4.136--4.138]{sy26_158}}]\label{def:pre_short}
For $U\ne0$, require $A(.057)\le.1869$ on each retained list in $S_j,E_j$ for $j\le k$ as in Definition~\ref{def:pre_restricted}. Let $\mathcal E_i$ denote Definition~\ref{def:pre_distribution} with $c_0+h_i$ on $W_0$ from Definition~\ref{def:pre_norm_profiles} and the unit choices $h_i-h_j$ for $j\ne i$ elsewhere. For short $l$ take $F$ of Definition~\ref{def:pre_sizes} with $F((1))=1$ and $F_x\ind_{[x+h_i,2x+h_i)}\in\mathcal E_i(\mathcal Q^*(T_l+T_{E_k}))$ for all $i$.
\end{definition}

\begin{lemma}[Short products, {Song and Yue~\cite[Lemma~4.118]{sy26_158}}]\label{lem:pre_short_product}
For short $l,j$ in Definition~\ref{def:pre_retained_sums} and $F$ in Definition~\ref{def:pre_sizes}, $D_x^{-1}\sum_i\mathbb E[X_{il}X_{ij}F_x(m_i)]\to\ind_{l=j}d_l\int F\d\mu$.
\end{lemma}

\begin{lemma}[Mixed products, {Song and Yue~\cite[Lemma~4.140]{sy26_158}}]\label{lem:pre_short_mixed}
For a short test on $l$ in Definition~\ref{def:pre_short} and exterior $j$ in Definition~\ref{def:pre_reflected}, $D_x^{-1}\sum_i\mathbb E[X_{il}X_{ij}F_x(m_i)]\to0$.
\end{lemma}

\begin{definition}[Marks, {Song and Yue~\cite[Definitions~4.123--4.128 and~4.146--4.148]{sy26_158}}]\label{def:pre_exterior_marks}
For exterior $l$ take $c=.0799$, $y:=y_{E_k}$ in Definition~\ref{def:pre_reflected}. For a sublist $B$ set $f(B):=.03$ on singletons in $[c,.12)$ and $.45(.41-u)/.23$ on singletons $u\in[.26,.41]$. Use $1/2$ on triples of minimum at least $.12$ and sum at most $.46004$, and zero elsewhere.
\end{definition}

\begin{definition}[List norm, {Song and Yue~\cite[Definition~4.134 and Lemma~4.149]{sy26_158}}]\label{def:pre_list_norm}
In Definition~\ref{def:pre_exterior_marks} set $g(\emptyset):=1$. On $[c,y)$ take $g(\{u\})$ successively equal to $-3.15(y-u),2u-.92,0,2.5(y-u)$ with cuts at $.14,.24,.26$ and zero for $u\ge y$. For $\#B\ge2$ set $g(B):=(-1)^{\#B}(13/4)(y-\sum_{u\in B}u)_+$. Set $J(U):=(\sum_{B\subseteq U}g(B))^2+\sum_{B\subseteq U}f(B)$ over subsets of positions.
\end{definition}

\begin{definition}[Auxiliary lists, {Song and Yue~\cite[Definitions~4.119 and~4.120]{sy26_158}}]\label{def:pre_aux_lists}
With $c$ from Definition~\ref{def:pre_exterior_marks} let $A_r$ list the lengths $\log_x p\ge c$ for primes dividing $r$. Write $|A|_1:=\sum_{u\in A}u$ and $\d\omega(A):=\prod_{u\in A}(\d u/u)/(\#A)!$ on lists of lengths at least $c$, including unit mass at $\emptyset$. For $\rho$ in Lemma~\ref{lem:pre_large_factor_law} set $w(v):=\int_0^{v_+}\rho(t/c)\d t$.
\end{definition}

\begin{definition}[Auxiliary sum, {Song and Yue~\cite[Definitions~4.121 and~4.124]{sy26_158}}]\label{def:pre_aux_sum}
For bounded $h$ on the lists of Definition~\ref{def:pre_aux_lists} set
\[
 Y(v,h;m):=\frac1{b_0}\sum_{\substack{r\le x^v\\(r,W_0)=1}}\frac{\mu^2(r)h(A_r)}{\varphi(r)}\prod_{p\mid r}(1-p\ind_{p\mid m}).
\]
Write $w_x(v):=Y(v,\ind_{A=\emptyset};p_*)$ for a prime $p_*>x^{.4}$ and $v\le.4$.
\end{definition}

\begin{definition}[Exterior coefficients, {Song and Yue~\cite[Definitions~4.123 and~4.147]{sy26_158}}]\label{def:pre_exterior_coefficients}
Take $h(A)=0$ for $|A|_1\ge y$. Below $y$ set $h(A):=13/4$ for $\#A\ge2$ and $h(\{u\}):=-(g(\{u\})+(13/4)(y-u-w(y-u)))/w(y-u)$ with $g$ from Definition~\ref{def:pre_list_norm}. Choose $h(\emptyset)$ so that $\int h(A)w(y-|A|_1)\d\omega(A)=1$.
\end{definition}

\begin{definition}[Exterior vectors, {Song and Yue~\cite[Definitions~4.124--4.127]{sy26_158}}]\label{def:pre_vectors}
Put $h_l(A):=h(A)w(y-|A|_1)/w(y_l-|A|_1)$ with $0/0=0$ in Definition~\ref{def:pre_exterior_coefficients}. Replace $w$ by $w_x$ in the quotient to get $h_{l,x}$. Write $\widetilde Y(v,h;m):=Y(v,h;m)/Y(v,h;p_*)$ using Definition~\ref{def:pre_aux_sum}. Start $Y_l(m)$ with $\widetilde Y(y_l,h_{l,x};m)$.
\end{definition}

\begin{definition}[Marked coordinates, {Song and Yue~\cite[Definitions~4.126--4.128]{sy26_158}}]\label{def:pre_vector_cost}
For squarefree $d>1$ with all primes $\ge x^c$ and $f(A_d)>0$, append to $Y_l(m)$ in Definition~\ref{def:pre_vectors} the entry $\sqrt{f(A_d)}\ind_{d\mid m}\widetilde Y(y_l-(\log_x d)/2,\ind_{A=\emptyset};m)$. Set
\[
 C_l^*:=\int h_l(A)^2w(y_l-|A|_1)\d\omega(A)
 +\int_{0<|A|_1\le.51}\frac{f(A)}{w(y_l-|A|_1/2)}\d\omega(A).
\]
\end{definition}

\begin{lemma}[Common vector, {Song and Yue~\cite[Lemmas~4.133 and~4.135]{sy26_158}}]\label{lem:pre_common}
On the rough integers of Definition~\ref{def:pre_sizes} in $[x/2,3x]$ the exterior vectors of Definition~\ref{def:pre_vector_cost} coincide. Their squared norm tends to $J(U)$ as the sizes tend to $\mu$-almost every $U$.
\end{lemma}

\begin{definition}[Short cost, {Song and Yue~\cite[Definition~4.139]{sy26_158}}]\label{def:pre_cost}
For each chosen short $l$ with test $F$ of Definition~\ref{def:pre_short}, require $C_l^*:=1+\int_{\#U\ge2}F(U)^2/J(U)\d\mu(U)<\infty$ with $0/0:=0$ and $J$ of Definition~\ref{def:pre_list_norm}. On other short intervals set $C_l^*:=1/(.5-T_l)$.
\end{definition}

\begin{lemma}[Diagonal bound, {Song and Yue~\cite[Theorem~4.145]{sy26_158}}]\label{lem:pre_diagonal}
For Definition~\ref{def:pre_prime_matrix}, $H_k\le\operatorname{diag}(d_lC_l^*)$ with the simultaneous costs of Definitions~\ref{def:pre_vector_cost} and~\ref{def:pre_cost}.
\end{lemma}

\begin{lemma}[Quadratic, {Song and Yue~\cite[Definitions~4.159--4.160, Theorem~4.169]{sy26_158}}]\label{lem:pre_exterior_cost}
For $.304\le y\le y_l\le.35$ in Definition~\ref{def:pre_vector_cost}, $C_l^*\le4.025-.285r+.329s+.198r^2-.184rs+.260s^2$ with $(r,s):=(.35-y,.35-y_l)/.046$.
\end{lemma}

\begin{definition}[Five factors, {Song and Yue~\cite[Definition~4.155]{sy26_158}}]\label{def:pre_five}
For $.52497<t:=T_l+T_{E_k}\le.5315$ in Definition~\ref{def:pre_short} take $a:=.30004+4\max(t-.5,.025)$. Let $R$ consist of lists of five sizes with every pair low in Definition~\ref{def:pre_counts}. Set $D:=(5a-2)^4/(76.8(1-2a)(a/2)^4)$.
\end{definition}

\begin{lemma}[Moving cutoff, {Song and Yue~\cite[Lemma~4.157 and its proof]{sy26_158}}]\label{lem:pre_five}
In Definition~\ref{def:pre_five}, $\ind_{\{(1)\}}-24\ind_R$ is a short test at $c=.0799$, $J=2.56$ on $R$ and $576\mu(R)\le2.56D$.
\end{lemma}

\begin{lemma}[Auxiliary roots, {Song and Yue~\cite[Lemma~4.122]{sy26_158}}]\label{lem:pre_aux_roots}
For $0<c<.14$ and $c\le z<2c$, $\frac{W_0}{\varphi(W_0)\log x}\sum_r1/\varphi(r)\to2z-c-z\log(z/c)$ over squarefree $r\le x^z$ coprime to $W_0$ with all primes below $x^c$.
\end{lemma}

\begin{lemma}[Ordinary diagonal, {Song and Yue~\cite[Lemmas~4.130--4.132]{sy26_158}}]\label{lem:pre_ordinary}
For exterior $l,j$ of Definition~\ref{def:pre_vector_cost}, $D_x^{-1}\sum_i\mathbb E[X_{il}X_{ij}\langle Y_l(m_i),Y_j(m_i)\rangle]\to\ind_{l=j}d_lC_l^*$.
\end{lemma}

\subsection{Tests on partitions of the factors}\label{sec:pre_partitions}

\begin{definition}[Partition cutoffs, {Song and Yue~\cite[Definitions~4.170 and~4.171]{sy26_158}}]\label{def:pre_partitions}
For $j=1,\ldots,9$ let $t_j:=.5315+.00025j$, $a:=.42603+.001j$, $\sigma:=1-2a$ and $\beta:=.2609-.0015j$. In Definitions~\ref{def:pre_sizes} and~\ref{def:pre_counts} take $c=.0799$, $u_i\ge\sigma$ and require each subset to be low or high. Exclude ties between disjoint nonempty subset sums when evaluating the test almost everywhere.
\end{definition}

\begin{definition}[Minimal high subsets, {Song and Yue~\cite[Definitions~4.172 and~4.173]{sy26_158}}]\label{def:pre_minimal}
For Definition~\ref{def:pre_partitions} take a bounded step function $r$ with finitely many steps and $r(u)=0$ below $\beta$. Let $\mathcal K$ consist of high $S$ with $\#S\ge2$, all proper subsets low and $\min_{i\in S}u_i<\beta$. Set $v_S:=1-u(S)$ and $R_S:=\sum_{i\in S}r(u_i)$. For a pair in $\mathcal K$ of sizes $u\le v$ let $k(S):=\ind_{u<v_S<v}(2-r(v)-r(v_S))$.
\end{definition}

\begin{definition}[Larger subsets, {Song and Yue~\cite[Definitions~4.173 and~4.174]{sy26_158}}]\label{def:pre_larger}
For $S\in\mathcal K$ in Definition~\ref{def:pre_minimal} with $\#S\ge3$, let $I_S:=\{i\in S\mid u_i<\beta,\ u_i<u(S)-u_i<v_S\}$. Set $k(S):=1-r(v_S)+(-1)^{\#S}(1-R_S)-\sum_{i\in I_S}(2-r(v_S)-r(u(S)-u_i))$.
\end{definition}

\begin{definition}[Partition test, {Song and Yue~\cite[Definition~4.175]{sy26_158}}]\label{def:pre_partition_test}
On the lists of Definition~\ref{def:pre_partitions} set $F_j(r):=\sum_{u(S)<a}(-1)^{\#S}(1-R_S)+\sum_{S\in\mathcal K}k(S)$ using Definitions~\ref{def:pre_minimal} and~\ref{def:pre_larger}. Set $F_j(r):=0$ elsewhere.
\end{definition}

\begin{lemma}[Bilinear range, {Song and Yue~\cite[Lemma~4.176]{sy26_158}}]\label{lem:pre_partition_groups}
At $t_0=t_j$ in Definition~\ref{def:pre_partitions}, Lemma~\ref{lem:pre_variable_groups} holds for $\log_x N\ge a-.000001$.
\end{lemma}

\begin{lemma}[Boundary terms, {Song and Yue~\cite[Lemma~4.177]{sy26_158}}]\label{lem:pre_partition_boundary}
In Definition~\ref{def:pre_partition_test}, terms with repeated primes $\ge x^{.079}$ or within $(\log x)^{-D}$ of cuts in log coordinates cost $O_A(x(\log x)^{-A})$ in shifted discrepancy for sufficiently large $D$.
\end{lemma}

\begin{lemma}[Balanced subsets, {Song and Yue~\cite[Lemma~4.178]{sy26_158}}]\label{lem:pre_partition_balanced}
Modulo $\mathcal E_i(\mathcal Q^*(t_j-.000002))$, Definition~\ref{def:pre_partition_test} may omit the global low or high condition, retaining all cuts within each summand.
\end{lemma}

\begin{lemma}[Expansion, {Song and Yue~\cite[Lemmas~3.890 and~4.179]{sy26_158}}]\label{lem:pre_expansion}
Each term after Lemma~\ref{lem:pre_partition_balanced} reduces to marked primes, one smooth factor and $O(1)$ parts of exponent at most $\sigma+o(1)$, at most one below $.02$.
\end{lemma}

\begin{lemma}[Distribution, {Song and Yue~\cite[Theorem~4.180]{sy26_158}}]\label{lem:pre_partition_distribution}
The function $F_j(r)$ of Definition~\ref{def:pre_partition_test} is a short test in Definition~\ref{def:pre_short} if $T_l+T_{E_k}\le t_j-.000002$.
\end{lemma}

\begin{lemma}[High singleton, {Song and Yue~\cite[Lemma~4.182]{sy26_158}}]\label{lem:pre_high_singleton}
With a high singleton in Definition~\ref{def:pre_partition_test}, $F_j(r)$ equals $1$ for $n=1$, $r(u_1)$ for $n=2$ and zero for $n\ge3$.
\end{lemma}

\begin{lemma}[Three singletons, {Song and Yue~\cite[Lemma~4.183]{sy26_158}}]\label{lem:pre_three_singletons}
For $n=3$ with all singletons low in Definition~\ref{def:pre_partition_test}, $F_j(r)=\ind_{u_1\ge\beta}(-2+\sum_i r(u_i))$.
\end{lemma}

\begin{lemma}[High pairs, {Song and Yue~\cite[Lemma~4.184]{sy26_158}}]\label{lem:pre_high_pairs}
With $n\ge4$ low singletons in Definition~\ref{def:pre_partition_test}, $F_j(r)=0$ if one position forms a high pair with every other position and some other size is below $\beta$.
\end{lemma}

\begin{lemma}[Four singletons, {Song and Yue~\cite[Lemma~4.185]{sy26_158}}]\label{lem:pre_four_singletons}
For $n=4$ with all singletons low in Definition~\ref{def:pre_partition_test}, $F_j(r)=0$ when $2\beta>a$.
\end{lemma}

\begin{definition}[Step values, {Song and Yue~\cite[Definition~4.193 and proof of Lemma~4.212]{sy26_158}}]\label{def:pre_steps}
For Definition~\ref{def:pre_minimal} use $.30$ on $[\beta,.26)$ for $j\le3$ and $.29$ there for $j>3$. Use $.35$ on $[.26,.30)$ and take $100r$ on $[.30,1]$ successively equal to $30,31,31,32,33,33,34,35,35$.
\end{definition}

\begin{definition}[Cells, {Song and Yue~\cite[Definitions~4.195 and~4.196]{sy26_158}}]\label{def:pre_cells}
Cut $[\beta,a]$ of Definition~\ref{def:pre_partitions} at multiples of $.001$ and at $.30455$. For $I=[l,h)$ set $g_I:=2.5(.30455-h)_+\ind_{l\ge.26}$ and $m_I:=(.45/.23)(.41-h)_+\ind_{l\ge.26}$. For one or three ordered cells put $W:=(1+\sum_i g_{I_i})^2+\sum_i m_{I_i}$ and $e:=\prod_I(\#\{i\mid I_i=I\})!$.
\end{definition}

\begin{definition}[Cell contributions, {Song and Yue~\cite[proof of Lemma~4.197]{sy26_158}}]\label{def:pre_cell_charges}
For $I_i=[l_i,h_i)$ of Definition~\ref{def:pre_cells} and $r$ of Definition~\ref{def:pre_steps} put $R_2:=(h_1-l_1)r(l_1)^2/(l_1(1-l_1)W)$ for the smaller size. For three cells let $A$ be twice the area in $(u_1,u_2)$ with $u_i\in I_i$ and $\sum_i u_i=1$, before ordering. Set $R_3:=A(2-\sum_i r(l_i))^2/(2eW\prod_i l_i)$.
\end{definition}

\begin{lemma}[Cell bounds, {Song and Yue~\cite[Lemma~4.197]{sy26_158}}]\label{lem:pre_cells}
For $.30455\le y\le.35$, the cells of Definition~\ref{def:pre_cell_charges} contribute at most $R_2,R_3$ respectively to $C_l^*(F_j(r))-1$ of Definition~\ref{def:pre_cost}.
\end{lemma}

\begin{lemma}[Joint cost, {Song and Yue~\cite[Lemma~4.212 and its proof]{sy26_158}}]\label{lem:pre_joint_cost}
For $.30455\le y\le.35$, $r$ of Definition~\ref{def:pre_steps} and $1\le j\le9$, using the bounds of Lemma~\ref{lem:pre_cells} for two and three factors gives $10^6(C_l^*(F_j(r))-1)<q_j$, where
\[
 (q_1,\ldots,q_9)=(140028,145366,150809,156381,162098,167947,173943,180157,186581).
\]
\end{lemma}

\subsection{Comparisons for the prime score}\label{sec:pre_columns}

\begin{definition}[Retained factors, {Song and Yue~\cite[Definitions~4.43 and~4.228]{sy26_158}}]\label{def:pre_retained}
For $0\le d<\epsilon$ let $\tau$ be the law in Lemma~\ref{lem:pre_large_factor_law} at $a=\epsilon$ restricted to $z_j\le\eta$. For a set $I$ of positions put $v_I:=\sum_{i\in I}u_i$ and $A_I(y):=\sum_{i\in I}\sum_{z_{ij}\ge y}z_{ij}$. For the full set and each single omission require, for $\epsilon\le y<.057$,
\[
\begin{aligned}
 v_I+d>.21476 &\ \Longrightarrow\ A_I(.057)\le.1997,\quad
 A_I(y)+1.5y\le\max(v_I,.23977,.21479+y),\\
 v_I+d>.23977 &\ \Longrightarrow\ A_I(.057)\le.1869 .
\end{aligned}
\]
\end{definition}

\begin{definition}[Extended functions, {Song and Yue~\cite[Definitions~4.227--4.231]{sy26_158}}]\label{def:pre_extension}
For $35$ admissible shifts take smooth real profiles $F,U$ compactly supported at totals below $Y,X$, respectively. Choose $0<d<\epsilon$ below both support margins. Restrict $F,U$ to the event in Definition~\ref{def:pre_retained} to obtain $G,Z$. Adjoin a larger shift congruent to $h_1$ modulo $\prod_{p\le36}p$. Put $f^+:=f\psi_d(u_{36})$ with $\psi_d\in C_c^\infty(0,d)$ real and $\int\psi_d^2=1$.
\end{definition}

\begin{definition}[Prime columns, {Song and Yue~\cite[Definitions~4.233, 4.234 and~4.236]{sy26_158}}]\label{def:pre_prime_columns}
Use Definition~\ref{def:divisor_sum} on the tuple in Definition~\ref{def:pre_extension} with $e=1$, scale $s'$, physical lengths $u_i=s't_i$ and primes $\le x^\eta$. Set $L_f:=(s')^{36}\A_{\{1,\ldots,36\}}(f^+,n)$. For $l=[0,.23977],S_j,E_j$ let $L_{il}(f)$ restrict $L_f$ to $\sum_{r\ne i}u_r\in l$. Let $T_{il}f^+$ integrate $u_i$ and its list against $\tau$ with the same restriction. Put $T_l=(T_{il})_{i=1}^{36}$ and use product $L^2$ norms.
\end{definition}

\begin{definition}[Prime pairing, {Song and Yue~\cite[Definitions~4.230 and~4.234]{sy26_158}}]\label{def:pre_pairing}
In Definition~\ref{def:pre_prime_columns} take $\langle B\rangle_x:=b_0^{36}(W_0/x)\sum_{x\le n<2x,\ n\equiv c\bmod W_0}B(n)$ with $c$ avoiding all shifts. For $f,g\in\{G,Z\}$ let $K(f,l;g,j)$ be any joint subsequential limit at fixed $d$ of $\sum_i\langle\pi_i L_{il}(f)L_{ij}(g)\rangle_x$.
\end{definition}

\begin{lemma}[Prime squares, {Song and Yue~\cite[Lemma~4.235 and its proof]{sy26_158}}]\label{lem:pre_prime_square}
For $f\in\{G,Z\}$ in Definition~\ref{def:pre_extension}, on $\pi_i=1$ we have $L_f=\sum_l L_{il}(f)$. Moreover $\limsup_{x\to\infty}\langle\pi_i L_{il}(f)^2\rangle_x\le5\|T_{il}f^+\|^2$. The same bound holds for the whole interval, giving $\limsup_{x\to\infty}\langle\pi_{36} L_f^2\rangle_x\le5d\|f\|^2$.
\end{lemma}

\begin{lemma}[Below the distribution level, {Song and Yue~\cite[Lemma~4.237]{sy26_158}}]\label{lem:pre_below_distribution_level}
In Definition~\ref{def:pre_pairing}, if $\sup l+\sup j\le2X$, then
$K(f,l;g,j)=\ind_{l=j}\langle T_l f^+,T_j g^+\rangle$.
\end{lemma}

\begin{definition}[Interval coefficients, {Song and Yue~\cite[Definitions~4.215--4.218]{sy26_158}}]\label{def:pre_mesh}
In Definition~\ref{def:pre_reflected} use $e_j:=\min(Y,X+.000025j)$, $E_j:=(e_{j-1},e_j]$ for $1\le j\le909$. For successive groups ending at $88,130,220,909$ set $\rho_k:=.99973,.99867,.65,0$, respectively. For $i\le k$ set $C_{kS_i}=C_{kE_i}=1.01373,1.06390$ in the first two groups, respectively. In the last two take $C_{kE_i}$ equal to the polynomial in Lemma~\ref{lem:pre_exterior_cost} at $y=y_{E_k}$ and $l=E_i$.
\end{definition}

\begin{definition}[Short multipliers, {Song and Yue~\cite[Definition~4.213 and Theorem~4.214]{sy26_158}}]\label{def:pre_short_multipliers}
For $j=0,\ldots,34$ let $10^5D_j$ be the successive entries, read across rows, of
\[
\begin{array}{rrrrrrr}
11931&12284&12693&13106&13525&13950&14381\\
14818&15267&15726&16193&16672&17161&17660\\
18183&18985&19778&20549&21311&22054&22784\\
23502&24205&24899&25576&26255&26920&27647\\
28345&29150&29904&30791&31553&32493&33362 .
\end{array}
\]
\end{definition}

\begin{definition}[Short entries, {Song and Yue~\cite[Lemma~4.157 and Definition~4.218]{sy26_158}}]\label{def:pre_short_entries}
For the last two groups of Definition~\ref{def:pre_mesh} let $t:=e_k+2X-e_{i-1}+.000002$, $a:=.30004+4\max(t-.5,.025)$ and $j:=\lceil(t-.5315)/.00025\rceil$. With Definition~\ref{def:pre_short_multipliers} set
\[
 C_{kS_i}:=\begin{cases}
 1+(5a-2)^4/(76.8(1-2a)(a/2)^4)&t\le.5315,\\
 1/(1-D_j)&.5315<t\le.54,\\
 1/(.5-2X+e_{i-1})&t>.54 .
 \end{cases}
\]
\end{definition}

\begin{lemma}[Simultaneous comparison, {Song and Yue~\cite[Lemmas~4.219 and~4.239]{sy26_158}}]\label{lem:pre_gram}
In Definition~\ref{def:pre_pairing} take $(Z,S_i)$ followed by $(G,E_i)$ for $i\le k$. Divide each column by $\|T_l f^+\|$, replacing null columns by orthogonal unit vectors. The resulting Gram matrix satisfies $\rho_k I\le H_k\le\operatorname{diag}(C_{kl})$ with Definitions~\ref{def:pre_mesh} and~\ref{def:pre_short_entries}. Its short block is $I$ and its upper right block is upper triangular.
\end{lemma}

\begin{lemma}[Mixed block, {Song and Yue~\cite[Lemma~4.241]{sy26_158}}]\label{lem:pre_mixed_block}
Let $M$ be the upper right block of $H_{909}$ in Lemma~\ref{lem:pre_gram}. For $x_k>0$ and real vectors $p,q$ of length $909$, we have
\[
 2p^\top Mq\ge-\sum_i p_i^2\sum_{k\ge i}x_k
 \frac{(1-\rho_k)(C_{kS_i}-1)}{C_{kS_i}-\rho_k}
 -\sum_j\frac{q_j^2}{\sum_{k\ge j}x_k/(C_{kE_j}-\rho_k)}.
\]
\end{lemma}

\begin{lemma}[Pointwise majorant, {Song and Yue~\cite[Lemma~4.262]{sy26_158}}]\label{lem:pre_pointwise}
Let $J=\operatorname{diag}(1,-1)$, $z=\Lambda X\in\mathbb R^2$, $X^\top V_* X=0$, $A,D$ real $2$ by $2$ matrices and $Q,V_*$ symmetric. If $D,D-J$ are positive definite and for $l=0,1$
\[
 Q\succeq lV_*+\Lambda^\top(lJ+(A+lJ)(D-lJ)^{-1}(A+lJ)^\top)\Lambda ,
\]
then $X^\top QX+2z^\top A q+q^\top Dq\ge\max(0,(z-q)^\top J(z-q))$ for every $q\in\mathbb R^2$.
\end{lemma}

\subsection{Ordinary pairings and local measures}\label{sec:pre_local}

\begin{lemma}[Ordinary pairing, {Song and Yue~\cite[Lemma~4.232 and its proof]{sy26_158}}]\label{lem:pre_normalization}
For fixed $d$ and $f,g\in\{F,U,G,Z\}$ in Definition~\ref{def:pre_extension}, $\langle L_fL_g\rangle_x\to\int fg\,\d\tau^{35}$. In the product harmonic measure, the mass of pairs of independent coordinates sharing a prime $p>w$ is $O(\sum_{p>w}(p-1)^{-2})=o(1)$.
\end{lemma}

\begin{definition}[Triangular factors, {Song and Yue~\cite[Definitions~4.254 and~4.257]{sy26_158}}]\label{def:pre_triangle}
For $0<b<\eta$ use $h_b(t):=(1-t/b)_+$ on $t\ge0$. Extend functions on $[0,Y]$ by zero to the positive half-line. For $t,s\ge0$ put
\[
 A_b f(t):=\frac1{2b}\int_{t-b}^{t+b} f(|z|)\d z,\qquad
 B_{b,s}f(t):=\frac{\ind_{s<b}}{2b}(f(t+b)-f(s+|t-b+s|)).
\]
\end{definition}

\begin{lemma}[Local pairings, {Song and Yue~\cite[Lemmas~4.255, 4.256 and~4.258]{sy26_158}}]\label{lem:pre_operators}
Before the prime cutoff, the pairings of $f,g\in L^2[0,Y]$ with zero, one or two factors of Definition~\ref{def:pre_triangle} are respectively
\[
 \langle f,g\rangle,\qquad \langle A_b f,g\rangle,\qquad
 \langle A_b f,A_c g\rangle+\int_0^{\min(b,c)}s\langle B_{b,s}f,B_{c,s}g\rangle\,\d s .
\]
The inner products are on the positive half-line. The forms have norms at most $1,1,3/2$, respectively. Smooth approximation of the profiles in $L^2$ and averaging the lengths from below give convergence of the pairings.
\end{lemma}

\begin{definition}[Cutoff measures, {Song and Yue~\cite[Definition~4.341]{sy26_158}}]\label{def:pre_kernels}
For each form $I$ in Lemma~\ref{lem:pre_operators}, write $K_0,K_b,K_{bc}$, respectively, for the measure on $[0,Y]^2$ pairing $f,g$ by
$I(f,g)-\int_\eta^Y I(f(\cdot+t),g(\cdot+t))\d t/t$.
\end{definition}

\begin{lemma}[Product and positivity, {Song and Yue~\cite[Lemmas~4.253, 4.342 and~4.343]{sy26_158}}]\label{lem:pre_product_form}
For profiles supported at total length $\le Y$ with at most one auxiliary factor per profile at each position, the ordinary pairing uses the product of the measures of Definition~\ref{def:pre_kernels}. Without the total cutoff the same products give a positive semidefinite Gram matrix for square-integrable profiles on $[0,Y]^{35}$.
\end{lemma}

\begin{definition}[Translated powers, {Song and Yue~\cite[Definition~4.344]{sy26_158}}]\label{def:pre_powers}
For $\eta>0$ and $j=0,1,2$ put $J_j(t):=t_+^j-\int_\eta^\infty(t-v)_+^j\d v/v$, where $t_+:=\max(t,0)$ and $t_+^0:=\ind_{t\ge0}$. For $(x,z)\in[0,Y]^2$ put $y:=\min(x,z)$ and $d:=|x-z|$.
\end{definition}

\begin{lemma}[At most one factor, {Song and Yue~\cite[Lemma~4.345]{sy26_158}}]\label{lem:pre_one_factor}
With Definitions~\ref{def:pre_kernels} and~\ref{def:pre_powers},
\[
 K_0=J_0(x)\d x\,\delta_x(\d z),\qquad
 2bK_b=\ind_{d<b}(2J_0(y)-J_0(y-(b-d)/2))\d x\,\d z .
\]
\end{lemma}

\begin{definition}[Two lengths, {Song and Yue~\cite[Definitions~4.346 and~4.347]{sy26_158}}]\label{def:pre_two_lengths}
For $0<c\le b<\eta$ set $a:=b-c$, $l:=b+c$, $u:=(l-d)/2$, $v:=(a-d)/2$ and $B_c(y):=(J_2(y)-J_2(y-c))/2-cJ_1(y-c)$. Write $\delta_{x\pm z=t}$ for integration in $x$ on the indicated line. With Definition~\ref{def:pre_powers} put
\[
 D(y,d):=\begin{cases}
 4cJ_0(y)-3(J_1(y-v)-J_1(y-u))/2-cJ_0(y-u)/2 & d<a,\\
 4uJ_0(y)-2J_1(y)+2J_1(y-u)-uJ_0(y-u)/2 & a<d<l,\\
 0 & \text{otherwise}.
 \end{cases}
\]
\end{definition}

\begin{lemma}[Two factors, {Song and Yue~\cite[Lemmas~4.348 and~4.349]{sy26_158}}]\label{lem:pre_two_factors}
In Definition~\ref{def:pre_two_lengths}, $4bcK_{bc}$ has density $D(y,d)$ with an additional term $\min(u,c)^2/(4(y-u))$ wherever $d<l$ and $y-u\ge\eta$. Its singular part is
\[
 B_c(y)(\delta_{x-z=a}+\delta_{x-z=-a})-\tfrac12\min(y,c)^2\delta_{x+z=l}.
\]
\end{lemma}

\begin{definition}[Subdivision of lengths, {Song and Yue~\cite[Definitions~4.269--4.271]{sy26_158}}]\label{def:pre_subdivide}
In Definition~\ref{def:pre_retained} set $R_I(a):=v_I-A_I(a)$, $u(a):=\max(.23977-1.5a,.21479-.5a)$. Omit $I$ for the full set. Partition $[\epsilon,.057]$ into intervals $[a,b]$ with an interior division point $h$. For $a\ge h$ let $E_{ab}$ require $A(a)>u(b)$ and $R(a)<2b$, excluding $A(a)>u(a)$ and $R(a)<2a$ jointly if $a>h$.
\end{definition}

\begin{definition}[One omission, {Song and Yue~\cite[Definition~4.271]{sy26_158}}]\label{def:pre_omitted}
In Definition~\ref{def:pre_subdivide} let $I$ omit $i$. For $b\le h$ let $E_{ab,i}$ require $R_I(a)<1.5b$. For $a\ge h$ require instead $v_I>.21476$, $A_I(a)>u(b)$, $R_I(a)<1.5b$, $u_i>.5a$ and $v>u(a)+2a$.
\end{definition}

\begin{lemma}[Excluded lists, {Song and Yue~\cite[Lemma~4.272]{sy26_158}}]\label{lem:pre_list_cover}
For $v\le Y$, failure of Definition~\ref{def:pre_retained} at $d=0$ implies $A(.057)>.1869$ or at least one event $E_{ab}$ or $E_{ab,i}$ of Definitions~\ref{def:pre_subdivide} and~\ref{def:pre_omitted}.
\end{lemma}

\begin{lemma}[Residual density, {Song and Yue~\cite[Lemma~4.273]{sy26_158}}]\label{lem:pre_residual}
For $\epsilon\le a\le.057$ and bounded measurable $p\ge0$ on $[0,Y]$, the density of $R_{\{i\}}(a)$ under $p(u_i)\d\tau$ is at most $\|p\|_\infty+\|p\|_1/a$. The norms use Lebesgue measure.
\end{lemma}

%% file: 20_proof.tex
\section{Proof of the prime score bounds}

\subsection{The loss, the budget and the change of scale}

\begin{lemma}[Ratio comparison]\label{lem:ratio}
If Definition~\ref{def:score} applies, $G\ge g_*>1$ and $P\ge p_*$ with $p_*<1$, then $L/B\le 1+(1-p_*)/(g_*-1)$.
\end{lemma}
\begin{proof}
Definition~\ref{def:budget} gives $B=G-1>0$.
We have
\[
\frac LB=1+\frac{1-P}{G-1}
\le1+\frac{1-p_*}{G-1}
\le1+\frac{1-p_*}{g_*-1}.
\]
The first step follows from $L=G-P$.
The second step follows from $P\ge p_*$ since $G-1>0$.
The last step follows from $G-1\ge g_*-1>0$ since $1-p_*>0$.
\end{proof}

\begin{lemma}[Norm and marginal]\label{lem:dilation}
In Definition~\ref{def:rescale}, $I(F_a)=I(F)$ and $J(F_a,\rho_a y)=\rho_a J(F,y)$ for every $0\le y\le1$.
\end{lemma}
\begin{proof}
In $I(F_a)$ the substitution $\mathbf t=\rho_a\mathbf u$ contributes $\rho_a^{34}$ from volume and $\rho_a^{-34}$ from the squared amplitude. Their product is one, giving $I(F_a)=I(F)$. For $i=1$, the substitution $t_1=\rho_a u_1$ in Definition~\ref{def:erase} gives
$V_1(F_a)(\mathbf t_{J_1})=\rho_a^{-16}V_1(F)(\mathbf t_{J_1}/\rho_a)$.
The same substitution in coordinate $i$ yields the formula with index $i$.
We have
\[
J(F_a,\rho_a y)
=\rho_a^{33}\rho_a^{-32}\sum_{i\in K}\int V_{i,y}(F)^2
=\rho_a\sum_{i\in K}\int V_{i,y}(F)^2
=\rho_a J(F,y).
\]
The first step follows from changing the 33 retained variables by $\mathbf t_{J_i}=\rho_a\mathbf u_{J_i}$ in the squared marginal formula.
The second step follows from simple algebra.
The last step follows from Definition~\ref{def:erase}.
\end{proof}

\begin{lemma}[One square]\label{lem:benchmark}
For the single square in Definition~\ref{def:weight} we have $G=aM(F)$.
\end{lemma}
\begin{proof}
The support of $V_i(F_a)$ is contained in $T_{J_i}\le\rho_a$ by Definition~\ref{def:rescale}. Thus $J(F_a,1)=J(F_a,\rho_a)$. Lemma~\ref{lem:dilation} gives $J(F_a,1)=\rho_a J(F,1)$ and $I(F_a)=I(F)$. Substituting in Definition~\ref{def:budget} gives $G=s\rho_a M(F)=aM(F)$.
\end{proof}

\subsection{A prime average for squarefree moduli}

\begin{definition}[Parameters]\label{def:prime_average_parameters}
With $\lambda$ as in Definition~\ref{def:scale}, put $H:=10^6$, $Z:=\lambda^{2H}$, $T:=\lambda^2$ and $\mathcal L:=\log(10Z(T+3))$. Set $\Lambda(p^j):=\log p$ for primes $p$ and $j\ge1$, and $\Lambda(n):=0$ otherwise.
\end{definition}

\begin{definition}[Characters]\label{def:characters}
For a Dirichlet character $\chi$ of squarefree modulus $q$, put $\delta_\chi:=1$ for the principal character and zero otherwise. Let $D_\chi(z):=\sum_{n\ge1}\chi(n)n^{-z}$ for $\Re z>1$. Use $\zeta$ for the case $q=1$.
\end{definition}

\begin{definition}[Conductor]\label{def:conductor}
Use the product of the local characters modulo $p\mid q$ given by the Chinese remainder theorem. The conductor $d$ is the product of the primes having nonprincipal local character. The product of these characters modulo $d$ is denoted by $\chi^*$. Say $\chi$ is primitive if $d=q$.
\end{definition}

\begin{lemma}[Orthogonality]\label{lem:character_orthogonality}
For units $a,b\bmod q$, $\varphi(q)^{-1}\sum_{\chi\bmod q}\chi(a)\overline{\chi(b)}=\ind_{a\equiv b\bmod q}$.
\end{lemma}
\begin{proof}
On complex functions on the unit group use the sum of products against complex conjugates as inner product. The maps $T_a f(u):=f(au)$ are commuting unitary operators, so they have a common orthonormal basis of eigenvectors. Indeed each eigenspace of one operator is preserved by all the others, and one can successively diagonalize the restrictions. For a common eigenvector $f$ the eigenvalues $\lambda_a$ have modulus one and $\lambda_a\lambda_b=\lambda_{ab}$. Also $f(a)=\lambda_af(1)$, so $f(1)\ne0$ and the joint eigenspace is one-dimensional. Conversely each character is a common eigenvector. The normalized character table is therefore a square matrix with orthonormal rows. Its columns are orthonormal, giving the formula.
\end{proof}

\begin{definition}[Pole removal]\label{def:pole}
For $\chi$ in Definition~\ref{def:characters} let $f_\chi(z):=(z-1)^{\delta_\chi}D_\chi(z)$. For $q\le Z^2$ and $|t|\le2T$ put $B_t:=\{z:|z-2-\mathrm i t|\le7/4\}$.
\end{definition}

\begin{lemma}[Continuation]\label{lem:continuation}
For Definition~\ref{def:pole}, $f_\chi$ is analytic on $\Re z>0$. On $B_t$, $|f_\chi|\le\exp(O(\mathcal L))$ and $|f_\chi(2+\mathrm i t)|\gg1$.
\end{lemma}
\begin{proof}
For a nonprincipal character the sum over one period vanishes by multiplication by a unit on which the character differs from one. The partial sums are bounded by $q$, so partial summation continues $D_\chi$ as $z\int_1^\infty(\sum_{n\le u}\chi(n))u^{-z-1} \d u$. Its modulus is at most $q|z|/\Re z$.

For principal $\chi$, excluding the primes dividing $q$ gives $D_\chi(z)=\zeta(z)\prod_{p\mid q}(1-p^{-z})$. Partial summation gives $\zeta(z)=z/(z-1)-z\int_1^\infty (u-\lfloor u\rfloor)u^{-z-1} \d u$. The finite product has modulus at most $2^{\omega(q)}\le q$ for $\Re z>0$, where $\omega$ counts prime divisors. These bounds give the asserted upper bound by Definition~\ref{def:prime_average_parameters}. The Euler product obtained by expanding the absolutely convergent series in Definition~\ref{def:characters} gives $|D_\chi(2+\mathrm i t)|\ge\prod_p(1+p^{-2})^{-1}>0$. Since $|1+\mathrm i t|\ge1$, this proves the lower bound.
\end{proof}

\begin{definition}[Nearby zeros]\label{def:zeros}
For $|t|\le2T$ use $\mathcal Z_\chi(t)$ for the multiset of zeros of $f_\chi$ in $|z-(2+\mathrm i t)|\le3/2$. Interpret $\delta_\chi/(z-1)$ as zero for nonprincipal $\chi$.
\end{definition}

\begin{lemma}[Logarithmic derivative]\label{lem:derivative}
For $q\le Z^2$ we have $|\mathcal Z_\chi(t)|\ll\mathcal L$. For $z=\sigma+\mathrm i t$ with $|\sigma-1|\le1/4$ away from zeros and poles, $(D_\chi'/D_\chi)(z)=\sum_{\rho\in\mathcal Z_\chi(t)}1/(z-\rho)-\delta_\chi/(z-1)+O(\mathcal L)$.
\end{lemma}
\begin{proof}
Translate the center $2+\mathrm i t$ to the origin and let $r:=7/4$. For each translated zero $a$ of Definition~\ref{def:zeros}, divide the translated $f_\chi$ by $r(u-a)/(r^2-\overline a u)$, with multiplicity. This factor has modulus one on $|u|=r$ and at most $6/7$ at zero. The quotient $F$ has modulus at most $\exp(O(\mathcal L))$ by Lemma~\ref{lem:continuation} and the maximum principle. Since $|F(0)|\gg(7/6)^{|\mathcal Z_\chi(t)|}$, the count is $O(\mathcal L)$.

Choose a logarithm of $F$ on $|u|<3/2$. For an absolute constant $C$ large enough, $C\mathcal L-\Re\log F$ is nonnegative with value $O(\mathcal L)$ at zero. On the circle of radius $11/8$ its mean is its value at zero, so every Fourier coefficient has modulus $O(\mathcal L)$. For $j\ge1$ the coefficient of frequency $j$ is $-(11/8)^j/2$ times the $j$th Taylor coefficient of $\log F$. Summing the differentiated series on $|u|\le5/4$ gives $F'/F=O(\mathcal L)$. Each removed factor contributes $1/(u-a)+\overline a/(r^2-\overline a u)$ to the logarithmic derivative. Its second term is bounded absolutely. Restoring the factors and removing $(z-1)^{\delta_\chi}$ gives the stated expansion.
\end{proof}

\begin{lemma}[Real characters at one]\label{lem:real_character_nonvanishing_at_one}
For a fixed real nonprincipal $\chi$, $D_\chi(1)\ne0$.
\end{lemma}
\begin{proof}
If $D_\chi(1)=0$, Lemma~\ref{lem:continuation} makes $\zeta D_\chi$ analytic on $\Re z>0$. The coefficients $a_n:=\sum_{d\mid n}\chi(d)$ are nonnegative by multiplying the prime power sums. For every square $n$ these sums are all at least one. The Taylor series at 2 converges at $1/2$. Its terms there are $\sum_n a_n n^{-2}(3\log n/2)^j/j!$ in degree $j$, by absolute convergence near 2. Summing over $j$ first by nonnegativity gives $\sum_n a_n/\sqrt n<\infty$. The squares contribute at least the harmonic series, a contradiction. Hence $D_\chi(1)\ne0$.
\end{proof}

\begin{definition}[Region]\label{def:exceptional_zero_region}
For a sufficiently small absolute constant $\kappa>0$ put $\eta:=\kappa/\mathcal L$. Use the rectangle $\Re z\ge1-\eta/100$, $|\Im z|\le T$. Call a primitive character of squarefree conductor at most $Z$ exceptional if its $D_\chi$ has a zero there.
\end{definition}

\begin{lemma}[Location of zeros]\label{lem:reality_of_exceptional_zeros}
For all large $x$, an exceptional character is real and nonprincipal. Each of its zeros in Definition~\ref{def:exceptional_zero_region} is real.
\end{lemma}
\begin{proof}
Fix an exceptional character $\chi$ and a zero $\rho=\beta+\mathrm i\gamma$ in Definition~\ref{def:exceptional_zero_region}. Put $\sigma:=1+\eta$. For a character $\psi$ set $A_\psi(t):=-\Re(D'_\psi/D_\psi)(\sigma+\mathrm i t)$. At $\sigma>1$ the logarithmic derivative series converges absolutely. In the sum with multipliers $3,4,1$ the coefficient at $n$ is $\Lambda(n)n^{-\sigma}$ times $3+4\Re z+\Re(z^2)$ for $z:=\chi(n)n^{-\mathrm i\gamma}$. This polynomial is $3$ at zero and $2(1+\Re z)^2$ on the unit circle. Thus every coefficient is nonnegative. Every zero has real part at most one by the Euler product. Thus every zero term in the formula for $A_\psi$ from Lemma~\ref{lem:derivative} is nonpositive. Put $v:=\gamma/\eta$ and $u:=(\sigma-\beta)/\eta\in[1,101/100]$. Use $A_1$ for the modulus one character.
We have
\[
\begin{aligned}
0&\le\eta(3A_1(0)+4A_\chi(\gamma)+A_{\chi^2}(2\gamma))\\
&\le 3+\frac{4\delta_\chi}{1+v^2}+
\frac{\delta_{\chi^2}}{1+4v^2}-\frac4u+O(\kappa).
\end{aligned}
\]
The first step follows from the coefficient signs since $\eta>0$.
The last step follows from Lemma~\ref{lem:derivative} retaining $\rho$ at height $\gamma$.

Take $\kappa$ small enough that the error is less than $1/20$ in absolute value. For the modulus one character, $|v|\ge3$ gives a negative upper bound. For $|v|<3$ the zero is impossible for large $x$ since $(z-1)\zeta(z)$ is nonzero at one by the integral formula in Lemma~\ref{lem:continuation}. For a nonreal character both indicators vanish, again giving a negative upper bound. For a real nonprincipal character $|v|\ge1/2$ gives an upper bound of at most $3+1/2-400/101+1/20<0$. If $0<|v|<1/2$, the distinct conjugate zero lies in $\mathcal Z_\chi(\gamma)$ for large $x$. Its contribution is $-4u/(u^2+4v^2)<-1$, which also makes the bound negative. Thus $\gamma=0$.
\end{proof}

\begin{lemma}[Uniqueness]\label{lem:exceptional_character_uniqueness}
There is at most one exceptional character. Its largest prime divisor of the conductor tends to infinity along scales where it exists.
\end{lemma}
\begin{proof}
Suppose two distinct exceptional characters $\chi,\psi$ exist. They are real by Lemma~\ref{lem:reality_of_exceptional_zeros}. Their product on the least common multiple of their conductors is nonprincipal, since some local factors differ by Definition~\ref{def:conductor}. Use the real logarithmic derivatives at $1+\eta$ as in Lemma~\ref{lem:reality_of_exceptional_zeros}. The nonnegative coefficients $\Lambda(n)(1+\chi(n))(1+\psi(n))$ give
$0\le\eta(A_1(0)+A_\chi(0)+A_\psi(0)+A_{\chi\psi}(0))$.
By Lemma~\ref{lem:derivative} the pole contributes one and each real zero contributes at most $-100/101$. The upper bound $1-200/101+O(\kappa)$ is negative for small enough $\kappa$, proving uniqueness. For a bounded largest prime factor there are only finitely many squarefree conductors. Lemma~\ref{lem:real_character_nonvanishing_at_one} and continuity exclude every such real character as $\eta\to0$.
\end{proof}

\begin{definition}[Excluded prime]\label{def:excluded_prime}
Use $e:=1$ if there is no exceptional character in Definition~\ref{def:exceptional_zero_region}. Otherwise take $e$ to be the largest prime dividing its conductor. Use this choice in Definition~\ref{def:scale} from now on.
\end{definition}

\begin{definition}[Smooth sums]\label{def:smooth}
Use $g$ from Definition~\ref{def:average}. Put $\widehat g(z):=\int_0^\infty g(u)u^{z-1} \d u$ and $S(\chi):=\sum_n \Lambda(n)\chi(n)g(n/x)$.
\end{definition}

\begin{lemma}[Small conductors]\label{lem:small_conductors}
For primitive $\chi$ of squarefree conductor $d\le Z$ with $(d,e)=1$, we have $S(\chi)=\delta_\chi x+O_N(x\lambda^{-N})$ for every fixed $N>0$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:exceptional_character_uniqueness} ensures that Definition~\ref{def:excluded_prime} satisfies Definition~\ref{def:scale} and excludes every exceptional conductor. For $0\le\Re z\le2$, integrating by parts in $\log u$ gives $\widehat g(z)\ll_j(1+|\Im z|)^{-j}$ for every integer $j>0$. Fourier inversion in $\log u$ gives Mellin inversion on each such line. At $\sigma_0:=1+1/\lambda$ the series for $-D'_\chi/D_\chi$ has absolute mass $O(\lambda^2)$ by comparison with $\sum_n(\log n)n^{-\sigma_0}$. Hence $S(\chi)$ is the integral of $-(D'_\chi/D_\chi)(z)\widehat g(z)x^z/(2\pi\mathrm i)$ on the upward vertical line $\Re z=\sigma_0$.

Truncate at heights $\pm T/2$ with error $O_j(x\lambda^2T^{1-j})$. Shift to $\Re z=1-\eta/200$ with these heights. On this vertical segment and both horizontal sides the zeros in Definition~\ref{def:zeros} are at distance at least $\eta/200$, since their heights are at most $T$ in absolute value. The same distance bound holds for the possible pole at one. Lemma~\ref{lem:derivative} therefore bounds the logarithmic derivative by $O(\mathcal L^2)$ there. The horizontal integrals are $O_j(x\mathcal L^2 T^{-j})$ and the vertical integral is $O(x^{1-\eta/200}\mathcal L^2)$. By Definition~\ref{def:prime_average_parameters}, $\lambda/\mathcal L$ grows faster than $\log\lambda$. Taking $j>N+5$ gives total error $O_N(x\lambda^{-N})$. The residue is $\delta_\chi x$ since $\widehat g(1)=1$. This proves the formula in Definition~\ref{def:smooth}.
\end{proof}

\begin{definition}[Averages over characters]\label{def:character_average}
For $D\ge2$ sum over squarefree $D<d\le2D$. Let $\mathcal C_D(F):=\sum_d\varphi(d)^{-1}\sum_{\chi\bmod d}^{*}F(\chi)$, where the star restricts to primitive characters. Let $\mathrm e(t):=\exp(2\pi\mathrm i t)$.
\end{definition}

\begin{lemma}[Mean square]\label{lem:character_large_sieve}
If the $a_n$ vanish outside an interval of $M$ consecutive integers, then $\mathcal C_D(|\sum_n a_n\chi(n)|^2)\ll (M/D+D)\|a\|_2^2$.
\end{lemma}
\begin{proof}
Put $S(t):=\sum_n a_n\mathrm e(nt)$. For $\chi$ primitive, the sum $\sum_{v\bmod d}\overline{\chi(v)}\mathrm e(nv/d)$ equals $\chi(n)$ times its value at one. This follows by changing variables for units. For nonunits the sum vanishes by summing over a local component dividing $n$, which is nonprincipal by Definition~\ref{def:conductor}. Summing the squared modulus over $n\bmod d$ by additive orthogonality gives $d\varphi(d)$, so the value at one has modulus $\sqrt d$. Lemma~\ref{lem:character_orthogonality} summed over the unit classes therefore bounds the contribution of $d$ in Definition~\ref{def:character_average} by $d^{-1}\sum_{v\bmod d}^{(v,d)=1}|S(v/d)|^2$.

Distinct reduced fractions here have circular separation at least $\delta:=1/(4D^2)$ by cross multiplication. Remove a phase so the frequencies of $S$ lie in $[0,M-1]$, preserving $|S|$. Put $f:=|S|^2$. On the interval of length $\delta$ centered at each fraction $t$, $f(t)$ is at most the interval mean plus the integral of $|f'|$ there by the fundamental theorem of calculus. These intervals have disjoint interiors. Take all the following integrals over a full period.
We have
\[
\sum_t f(t)\le\delta^{-1}\int |S|^2+\int |f'|
\le\delta^{-1}\|S\|_2^2+2\|S\|_2\|S'\|_2
\le(4D^2+4\pi M)\sum_n|a_n|^2.
\]
The first step follows from summing the interval bounds.
The second step follows from Cauchy--Schwarz applied to $2\Re(S'\overline S)$.
The last step follows from orthogonality of the frequencies after the translation.

Multiplying by $1/D$ gives $\mathcal C_D(|\sum_n a_n\chi(n)|^2)\ll(M/D+D)\|a\|_2^2$.
\end{proof}

\begin{definition}[Ranges]\label{def:ranges}
Put $Q:=\sqrt{x}/\lambda^{5H}$ and $U_0:=\lambda^{4H}$. Let $\mu$ denote the M\"obius function and $\tau$ the divisor count. Put $\mathbf 1(n):=1$ for $n\ge1$. Use $*$ for Dirichlet convolution and subscripts $\le,>$ for restrictions at $U_0$.
\end{definition}

\begin{lemma}[Factorization]\label{lem:mangoldt_decomposition}
In Definition~\ref{def:ranges}, $\Lambda=\mu_{\le}*\log-\mu_{\le}*\mathbf 1*\Lambda_{\le}+\Lambda_{\le}+\mu_{>}*\mathbf 1*\Lambda_{>}$.
\end{lemma}
\begin{proof}
Summing $\Lambda$ from Definition~\ref{def:prime_average_parameters} over divisors gives $\log$ by prime factorization. Inclusion and exclusion gives $\mu*\mathbf 1=\ind_{n=1}$. Use $\Lambda=\mu*\log$, split $\mu$ as in Definition~\ref{def:ranges} and expand $\mu_{>}*\log=\mu_{>}*\mathbf 1*(\Lambda_{\le}+\Lambda_{>})$. The term $\mu_{>}*\mathbf 1*\Lambda_{\le}$ equals $\Lambda_{\le}-\mu_{\le}*\mathbf 1*\Lambda_{\le}$. This yields the claimed formula.
\end{proof}

\begin{lemma}[Bilinear sum]\label{lem:bilinear}
For $D\ge2$, the contribution of $\mu_{>}*\mathbf 1*\Lambda_{>}$ to $S(\chi)$ has mean absolute value under $\mathcal C_D$ at most $O(\lambda^6(x/D+x/\sqrt{U_0}+D\sqrt{x}))$.
\end{lemma}
\begin{proof}
Set $a_m:=(\mu_{>}*\mathbf 1)(m)$ and $b_n:=\Lambda_{>}(n)$. Partition both variables into intervals $(M,2M]$ and $(N,2N]$ starting at $U_0$ and doubling. There are $O(\lambda^2)$ pairs and a nonzero contribution requires $x/4<MN<2x$. We have $|a_m|\le\tau(m)$ and $|b_n|\le\log(2x)$. The inequality $(j+1)^2\le\binom{j+3}3$ for $j\ge0$ gives $\tau(m)^2\le(\mathbf 1*\mathbf 1*\mathbf 1*\mathbf 1)(m)$ by prime factorization. Counting the last factor trivially and summing the other three reciprocals gives $\sum_{m\le2M}\tau(m)^2\ll M\lambda^3$.

For each pair use Mellin inversion as in Lemma~\ref{lem:small_conductors} on $\Re z=0$ to separate $g(mn/x)$. The integral of $|\widehat g(\mathrm i t)|$ is finite by Definition~\ref{def:smooth} and integration by parts. Set $F_t:=\sum_m a_m\chi(m)m^{-\mathrm i t}$ and $G_t:=\sum_n b_n\chi(n)n^{-\mathrm i t}$ on these intervals.
We have
\[
\begin{aligned}
\mathcal C_D(|F_tG_t|)
&\le \mathcal C_D(|F_t|^2)^{1/2}\mathcal C_D(|G_t|^2)^{1/2}\\
&\ll\lambda^3\sqrt{MN(M/D+D)(N/D+D)}\\
&\ll\lambda^3(x/D+\sqrt{xM}+\sqrt{xN}+D\sqrt{x})\\
&\ll\lambda^3(x/D+x/\sqrt{U_0}+D\sqrt{x}).
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from Lemma~\ref{lem:character_large_sieve} with the coefficient norms just bounded.
The third step follows from expanding the product with $MN<2x$.
The last step follows from $\max(M,N)\le2x/U_0$.

Integration and summation over the intervals give the stated bound.
\end{proof}

\begin{lemma}[Large conductors]\label{lem:large_conductors}
Uniformly for $Z\le D\le Q$, $\mathcal C_D(|S|)\ll x\lambda^{6-2H}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mangoldt_decomposition}. The term $\Lambda_{\le}$ vanishes on the support of $g(n/x)$. In each of the first two convolutions fix the product $m$ of the restricted factors, so $m\le U_0^2$. The remaining sum has the form $\sum_n\chi(n)g(mn/x)$ with or without a factor $\log n$. The partial character sums have modulus at most $2D$ by complete periods. Partial summation bounds the sum by $O_g(D\lambda)$ since the total variation of its weight is $O_g(\lambda)$. The total absolute mass of the restricted coefficients is $O(U_0^2\lambda)$ by summing the at most $U_0^2$ pairs. Since $\mathcal C_D(1)\le2D$, the contribution is $O_g(D^2U_0^2\lambda^2)$. By Definition~\ref{def:ranges}, $D^2U_0^2\le x\lambda^{-2H}$.

In Lemma~\ref{lem:bilinear}, $x/\sqrt{U_0}$ and $D\sqrt x$ are at most $x\lambda^{-2H}$ by Definition~\ref{def:ranges}. Also $x/D\le x\lambda^{-2H}$ by Definition~\ref{def:prime_average_parameters}. Combining these bounds proves the estimate for $S$.
\end{proof}

\begin{definition}[Discrepancy]\label{def:discrepancy}
For a squarefree modulus $q$ let $\Delta(q)$ be the maximum over $(a,q)=1$ of $|\sum_{p\equiv a\bmod q}(\log p)g(p/x)-x/\varphi(q)|$, where $p$ runs over primes.
\end{definition}

\begin{lemma}[Unweighted sum]\label{lem:unweighted_prime_discrepancy}
For the range in Definition~\ref{def:ranges}, $\sum_{q\le Q, (q,e)=1}\Delta(q)\ll x\lambda^{-H}$, with the sum restricted to squarefree $q$.
\end{lemma}
\begin{proof}
The prime powers of exponent at least two contribute $O(\sqrt{x}\lambda^2)$ per modulus by counting at most $\sqrt{2x}$ bases for each of $O(\lambda)$ exponents. Their total is $O(x\lambda^{2-5H})$ by Definition~\ref{def:ranges}. For $\Lambda$, Lemma~\ref{lem:character_orthogonality} bounds the discrepancy by $\varphi(q)^{-1}\sum_{\chi\bmod q}|S(\chi)-\delta_\chi x|$. Replacing $\chi$ by $\chi^*$ costs $O(\lambda^2)$ per character, since only powers of primes dividing $q$ change. The averaged cost summed over moduli is $O(Q\lambda^2)$.

For a given primitive character of conductor $d$, each squarefree multiple $q$ admits exactly one induced character by Definition~\ref{def:conductor}. Its total multiplier is at most $(1/\varphi(d))\sum_{r\le Q}1/\varphi(r)\ll\lambda/\varphi(d)$. Indeed $r/\varphi(r)=\sum_{l\mid r}\mu^2(l)/\varphi(l)$ by prime factorization, and $\sum_l\mu^2(l)/(l\varphi(l))\le\prod_p(1+1/(p(p-1)))<\infty$.

For $d\le Z$, Lemma~\ref{lem:small_conductors} with $N=4H$ bounds the total by $O(x\lambda Z\lambda^{-4H})$. For $d>Z$, split into at most $O(\lambda)$ intervals $(D,2D]$ starting at $Z$. Lemma~\ref{lem:large_conductors} bounds the total by $O(x\lambda^{8-2H})$. Both estimates are $O(x\lambda^{-H})$ by Definition~\ref{def:prime_average_parameters}. This proves the claim for Definition~\ref{def:discrepancy}.
\end{proof}

\begin{lemma}[Weighted discrepancy]\label{lem:weighted_prime_discrepancy}
For squarefree $q\le Q$ coprime to $e$, $\sum_q 300^{\omega(q)}\Delta(q)\ll x\lambda^{-1000}$.
\end{lemma}
\begin{proof}
Counting all integers in one progression gives $\Delta(q)\ll_g x\lambda 2^{\omega(q)}/q$, since $q/\varphi(q)\le2^{\omega(q)}$.
Put $m:=2\cdot300^2$. For squarefree integers $q$, $m^{\omega(q)}$ counts the ordered factorizations into $m$ positive integers. The sum of $m^{\omega(q)}/q$ over such $q\le Q$ is at most $(1+\log Q)^m$ by allowing each factor independently up to $Q$.
We have
\[
\begin{aligned}
\sum_q300^{\omega(q)}\Delta(q)
&\le(\sum_q\Delta(q))^{1/2}(\sum_q300^{2\omega(q)}\Delta(q))^{1/2}\\
&\ll (x\lambda^{-H})^{1/2}(\sum_q300^{2\omega(q)}\Delta(q))^{1/2}\\
&\ll (x\lambda^{-H})^{1/2}(x\lambda^{m+1})^{1/2}
\ll x\lambda^{-1000}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from Lemma~\ref{lem:unweighted_prime_discrepancy}.
The third step follows from the factorization bound with $m=2\cdot300^2$.
The last step follows from $H-m-1>2000$.
\end{proof}

\subsection{Lower bounds for the prime score}

\begin{definition}[One coordinate]\label{def:mass}
Let $\nu_x$ give mass $1/(b\varphi(r))$ to $\log r/\log R$ for each squarefree $r\le R$ coprime to $eW_0$. For two arrays on the roots of Definition~\ref{def:roots} define their inner product by $\langle F,F'\rangle_x:=\sum_{\mathbf r}F(\mathbf r)F'(\mathbf r)\prod_{j\in J}1/(b\varphi(r_j))$.
\end{definition}

\begin{lemma}[Harmonic mass]\label{lem:mass}
We have $\nu_x([0,v])=v+o(1)$ uniformly on $0\le v\le1$. In each fixed product of these measures, the mass with a shared prime is $o(1)$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:class} and~\ref{def:excluded_prime}, $w\to\infty$, $W_0\le w^w=\lambda^{o(1)}$ and $b=\lambda^{1+o(1)}$. First omit the restriction involving $e$. For $1\le Y\le R$, inclusion and exclusion on $W_0$ gives
$\sum_{m\le Y, (m,W_0)=1}1/m=(\varphi(W_0)/W_0)\log Y+O(\tau(W_0)(1+\log W_0))$.
Indeed, for each divisor $d\mid W_0$ the sum over multiples of $d$ differs from $(\log Y)/d$ by $O((1+\log d)/d)$, including when $d>Y$.

On integers coprime to $W_0$, $\mu^2(r)/\varphi(r)$ is the convolution of $1/r$ with the multiplicative function having values $1/(p(p-1))$ at $p$, $-1/(p(p-1))$ at $p^2$ and zero at higher powers. This follows by multiplying $(1+z/(p-1))(1-z/p)$. Its absolute mass off one is at most $\prod_{p>w}(1+2/(p(p-1)))-1=o(1)$. The harmonic sum is $O(b)$ uniformly, so only the convolution term at one contributes to the limit after division by $b$. Taking $Y=R^v$ yields $v+o(1)$.

In the resulting measure, multiples of a prime $p>w$ have mass $O(1/(p-1))$ by removing $p$ and dropping the remaining coprimality to $p$. Thus when $e>1$, deleting its multiples costs $o(1)$ by Lemma~\ref{lem:exceptional_character_uniqueness}. This proves the first assertion for Definition~\ref{def:mass}. For two coordinates the mass sharing a prime is $O(\sum_{p>w}(p-1)^{-2})=o(1)$. Sum this bound over the finitely many pairs.
\end{proof}

\begin{definition}[Arrays]\label{def:support}
For fixed $J\subseteq K$ put $m:=|J|$. Use real arrays $F,F'$ bounded uniformly in $x$, zero unless every $r_j\le R$, supported respectively on $sT_J\le a$ and $sT_J\le a'$ for fixed $0\le a,a'<1/2$. Put $Y(n):=\A_J(F,n)\A_J(F',n)$.
\end{definition}

\begin{lemma}[Divisor coefficients]\label{lem:coefficients}
The function $Y$ is a sum of progression indicators of squarefree moduli $q\le x^{a+a'}$ coprime to $eW_0$. At each $q$ the sum of absolute coefficients is $O(300^{\omega(q)})$.
\end{lemma}
\begin{proof}
Expand Definition~\ref{def:divisor_sum} for $F$ by selecting divisors $d_j\mid r_j$ in the indicator terms. Set $d:=\prod_j d_j$. The resulting congruences specify one class modulo $d$ by Definition~\ref{def:roots}. The absolute coefficient for the fixed assignment is at most
$\|F\|_\infty(d/\varphi(d))\nu_x([0,1])^m$, since one can remove the $d_j$ and drop all coprimality constraints between the remaining roots and $d$. Lemma~\ref{lem:mass} makes this $O(2^{\omega(d)})$. The other factor has the same bound with $d'$.

A consistent pair gives one class modulo $q=[d,d']$ and an inconsistent pair contributes zero. The supports in Definition~\ref{def:support} imply $q\le x^{a+a'}$. For consistency a prime assigned on both sides must have the same position for large $x$, since $w$ then exceeds every $|h_j-h_k|$ for $j\ne k$. Each prime has $2m$ single assignments of cost at most two and $m$ double assignments of cost at most four. Their sum is at most $8m\le272<300$, proving the assertion.
\end{proof}

\begin{definition}[Local averages]\label{def:local}
At each prime $p>w$ with $p\nmid e$, independently choose $n\bmod p$ uniformly. Use $\mathbb E_0$ for this average and $\mathbb E_i$ for the version omitting $-h_i\bmod p$ at every such prime when $i\notin J$. Only primes dividing roots occur in $Y$.
\end{definition}

\begin{lemma}[Local products]\label{lem:local}
For either average in Definition~\ref{def:local}, $b^m\mathbb E[Y]=\langle F,F'\rangle_x+o(1)$.
\end{lemma}
\begin{proof}
For $p>w$, all $-h_j$ are distinct modulo $p$ for large $x$ by Definition~\ref{def:shifts}. Set $z_p:=1/(p-1)$, and let $d_p$ be $p$ or $p-1$ according to the average. In either case a specified retained class has probability $1/d_p$. A single local factor in Definition~\ref{def:divisor_sum} therefore has mean $z_p(1-p/d_p)=O(z_p^2)$. Two factors at distinct positions have product mean $z_p^2(1-2p/d_p)=O(z_p^2)$. At the same position the mean of the square is $z_p^2(1+(p^2-2p)/d_p)$, equal to $z_p$ in the ordinary case and $z_p+z_p^2-z_p^3$ in the omitted case.

Keep $z_p$ for matching positions and expand all remaining terms as errors. The contribution with no error in $b^m\mathbb E[Y]$ is exactly $\langle F,F'\rangle_x$ by Definition~\ref{def:mass}. For a fixed nonempty set of error primes, remove these primes from both roots. The remaining assignments match. Their absolute sum, apart from the two array bounds, is at most $(b\nu_x([0,1]))^m$ before the factor $b^{-m}$. At each removed prime there are at most $(m+1)^2$ assignments, each with error $O(z_p^2)$. Thus Lemma~\ref{lem:mass} bounds the total error by a constant times $\prod_{p>w}(1+C_m z_p^2)-1=o(1)$ for a fixed $C_m$. This proves the formula.
\end{proof}

\begin{lemma}[Progression average]\label{lem:ordinary_class}
For $(q,W_0)=1$, $\mathcal E_x(\ind_{n\equiv a\bmod q})=c_x/q+O_g(W_0/x)$ uniformly in $a$, and $c_x=1+O(1/\lambda)$ for $c_x$ of Definition~\ref{def:average}.
\end{lemma}
\begin{proof}
By Definition~\ref{def:average} the integers in the sum lie in a single class modulo $W_0q$ by the Chinese remainder theorem. For $f(u):=g(u)(1+\log u/\lambda)$ let $h:=W_0q/x$. The mesh points $n/x$ in this class are spaced by $h$. On each interval of length $h$ starting at a mesh point the error between the integral of $f$ and $h$ times its value at that point is at most $h$ times the variation of $f$ there. The total variation is bounded uniformly in $x$ since $g$ is smooth and supported inside $(1,2)$. Summing and dividing by $q$ gives the asserted formula. The integral of $g$ is one and $\log u$ is bounded on its support, so $c_x=1+O(1/\lambda)$.
\end{proof}

\begin{lemma}[Ordinary average]\label{lem:ordinary}
For the arrays in Definition~\ref{def:support}, $b^m\mathcal E_x(Y)=\langle F,F'\rangle_x+o(1)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:ordinary_class} to each class in Lemma~\ref{lem:coefficients}. For its squarefree modulus $q$, the density $1/q$ equals its probability under $\mathbb E_0$ by Definition~\ref{def:local}.

For any fixed $C>1$, $C^{\omega(q)}\ll_\epsilon q^\epsilon$ for every $\epsilon>0$ since $C\le p^\epsilon$ outside a fixed finite set of primes. The total error after multiplying by $b^m$ is $O_\epsilon(b^m W_0 x^{(a+a')(1+\epsilon)-1})=o(1)$ since $a+a'<1$. Lemma~\ref{lem:local} gives $b^m\mathcal E_x(Y)=c_x(\langle F,F'\rangle_x+o(1))+o(1)$. The product mass is bounded by Lemma~\ref{lem:mass}, so this proves the assertion.
\end{proof}

\begin{lemma}[Prime average]\label{lem:prime}
If $J=J_i$ and $a+a'<1/2$ in Definition~\ref{def:support}, then $b^{34}\mathcal E_x(\pi_iY)=s\langle F,F'\rangle_x+o(1)$.
\end{lemma}
\begin{proof}
For a class in Lemma~\ref{lem:coefficients} the shifted variable $l=n+h_i$ lies in one reduced class modulo $W_0q$. This follows at $W_0$ by Definition~\ref{def:class} and at $p\mid q$ because the difference $h_i-h_j$ is nonzero modulo $p$ for every retained $j$ once $x$ is large. Also $W_0q\le W_0 x^{a+a'}\le Q$ by Definition~\ref{def:ranges} since $W_0=\lambda^{o(1)}$, and $(W_0q,e)=1$ by Definition~\ref{def:excluded_prime}.

Replacing $g(n/x)\log n$ by $g(l/x)\log l$ costs $O_{g,h_i}(\lambda/x)$ per integer by differentiation. In one class there are $O(x/(W_0q)+1)$ possible integers. With the factor $b^{34}W_0/(x\lambda)$ and Lemma~\ref{lem:coefficients}, summing this error gives $O_\epsilon(b^{34}W_0 x^{-1+\epsilon})=o(1)$ for small $\epsilon$, by the power bound in Lemma~\ref{lem:ordinary}. The remaining discrepancy after normalization is at most a constant times
$(b^{34}W_0/(x\lambda))\sum_q300^{\omega(q)}\Delta(W_0q)=o(1)$
by Lemma~\ref{lem:weighted_prime_discrepancy}, since $q\mapsto W_0q$ is injective.

By Definition~\ref{def:discrepancy}, each class now contributes $W_0/(\lambda\varphi(W_0q))$ before multiplication by $b^{34}$. This equals $(s/b)/\varphi(q)$ by Definition~\ref{def:class}. The last factor $1/\varphi(q)$ is exactly the probability of the class under $\mathbb E_i$. Thus $b^{34}\mathcal E_x(\pi_iY)=sb^{33}\mathbb E_i[Y]+o(1)$. Applying Lemma~\ref{lem:local} with $m=33$ proves the formula.
\end{proof}

\begin{definition}[Test at one site]\label{def:single_site_test}
For $F_a$ in Definition~\ref{def:rescale} fix $0\le y\le1$. On roots of $J_i$ put $V_i^*:=\sum_{r_i} F_a(\mathbf t)/(b\varphi(r_i))$, summing over completions to a root on $K$. Let $V'_i:=V_{i,\rho_a y}(F_a)$ and $C_i(n):=\A_{J_i}(V'_i,n)$.
\end{definition}

\begin{lemma}[Ordinary mass]\label{lem:mass_full}
For any $F_a$ from Definition~\ref{def:rescale}, $b^{34}\mathcal E_x(A_a^2)\to I(F)>0$. Also $\langle V_i^*,V_i^*\rangle_x\to\int V_i(F_a)^2$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mass} gives convergence to volume for rectangles in each fixed product of the unit interval. By upper and lower step functions on a grid this gives convergence for bounded Riemann integrable functions. Imposing the root conditions changes the integrals by $o(1)$ by the shared prime bound of Lemma~\ref{lem:mass}. Since the possible discontinuities of $F_a$ lie on the boundary of a simplex, $\langle F_a,F_a\rangle_x\to I(F_a)$. Its support satisfies $sT_K\le a\le s<1/2$, so Lemma~\ref{lem:ordinary} applies. By Lemma~\ref{lem:dilation}, the resulting limit for $b^{34}\mathcal E_x(A_a^2)$ is $I(F)>0$.

In the square of the sum of Definition~\ref{def:single_site_test}, use two copies of the erased coordinate, each subject to coprimality with the retained product. The grid argument for 35 variables applies since the product of the two polynomial pieces is bounded and has discontinuities on a finite union of hyperplanes. Integrating the two copies first gives $\int V_i(F_a)^2$ by Definition~\ref{def:erase}.
\end{proof}

\begin{lemma}[Truncated mass]\label{lem:truncated_mass}
For Definition~\ref{def:single_site_test}, both $\langle V_i^*,V'_i\rangle_x$ and $\langle V'_i,V'_i\rangle_x$ tend to $\int (V'_i)^2$.
\end{lemma}
\begin{proof}
Integrating $F_a$ on the interval $0\le t_i\le\rho_a-T_{J_i}$ gives a polynomial where $T_{J_i}\le\rho_a$. The truncated marginal is thus bounded with possible discontinuities only on the boundary hyperplanes. The grid argument in Lemma~\ref{lem:mass_full} in 33 variables gives the second limit. In the mixed product restore the erased coordinate of $V_i^*$. The same argument in 34 variables gives the limit $\int F_a V'_i$. Integrating first in $t_i$ gives $\int V_i(F_a)V'_i=\int (V'_i)^2$, since the truncation multiplies by an indicator.
\end{proof}

\begin{lemma}[Erasure on primes]\label{lem:erased}
On $x<n<2x$ with $\pi_i(n)=1$ and $x$ large, $A_a(n)=\A_{J_i}(V_i^*,n)$. The array $V_i^*$ is bounded uniformly in $x$.
\end{lemma}
\begin{proof}
The prime $n+h_i$ exceeds $R$ for large $x$, since $h_i$ is fixed and $s<1$. Thus every local numerator at site $i$ in Definition~\ref{def:divisor_sum} is one. Summing over the erased root gives $A_a(n)=\A_{J_i}(V_i^*,n)$ by Definition~\ref{def:single_site_test}. The absolute value of $V_i^*$ is at most $\|F_a\|_\infty\nu_x([0,1])$, bounded by Lemma~\ref{lem:mass}.
\end{proof}

\begin{lemma}[Prime products]\label{lem:mixed}
If $a(1+y)<1/2$, then both $b^{34}\mathcal E_x(\pi_i A_a C_i)$ and $b^{34}\mathcal E_x(\pi_i C_i^2)$ tend to $s\int (V'_i)^2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:erased} replace $A_a$ by the divisor sum for $V_i^*$. In Definition~\ref{def:support} the array $V_i^*$ has support exponent at most $a$, and $V'_i$ has support exponent at most $ay$ by Definition~\ref{def:single_site_test}. Both are bounded. Since $2ay\le a(1+y)<1/2$, Lemma~\ref{lem:prime} applies to both pairs. Lemma~\ref{lem:truncated_mass} gives $s\int(V'_i)^2$ for each limit.
\end{proof}

\begin{lemma}[One-square score]\label{lem:score}
For Definition~\ref{def:weight} and $0\le y\le1$ with $a(1+y)\le1/2$, we have $P\ge aJ(F,y)/I(F)$.
\end{lemma}
\begin{proof}
The score is defined by Lemma~\ref{lem:mass_full}. First take $a(1+y)<1/2$. For every site the inequality $(A_a-C_i)^2\ge0$ gives $A_a^2\ge2A_a C_i-C_i^2$. All weights in Definition~\ref{def:average} are nonnegative.
We have
\[
\begin{aligned}
P&\ge\liminf_{x\to\infty}\frac{\sum_{i\in K} b^{34}\mathcal E_x(\pi_i(2A_a C_i-C_i^2))}{b^{34}\mathcal E_x(A_a^2)}\\
&=\liminf_{x\to\infty}\frac{sJ(F_a,\rho_a y)}{b^{34}\mathcal E_x(A_a^2)}\\
&=\frac{sJ(F_a,\rho_a y)}{I(F)}
=\frac{s\rho_a J(F,y)}{I(F)}
=\frac{aJ(F,y)}{I(F)}.
\end{aligned}
\]
The first step follows from summing the pointwise square inequality in the score of Definition~\ref{def:score}.
The second step follows from the numerator limits of Lemma~\ref{lem:mixed} since the scaled denominator is bounded away from zero.
The third step follows from the denominator limit of Lemma~\ref{lem:mass_full}.
The fourth step follows from Lemma~\ref{lem:dilation}.
The last step follows from $\rho_a=a/s$.

For equality in $a(1+y)\le1/2$, we have $y>0$ since $a<1/2$. Approach $y$ from below in the proved inequality. The marginal squares are bounded and the boundary $T_{J_i}=y$ has measure zero, so the integral converges to $J(F,y)$. This proves the asserted bound.
\end{proof}

\subsection{An upper bound for the test with one cutoff}

\begin{definition}[Integrating one variable]\label{def:fibres}
For $m\in\{33,34\}$ set $T:=\sum_{j=1}^m t_j$ on the nonnegative orthant. Let $f$ be real, measurable, bounded and supported on $T\le b_0$ for $b_0>0$. Use $E_j f$ for the integral in coordinate $j$ and $\|\cdot\|_2$ for the Lebesgue norm on the applicable orthant.
\end{definition}

\begin{lemma}[Weighted integral]\label{lem:fibres}
For $z>1$ in Definition~\ref{def:fibres}, $\sum_j\|E_j f\|_2^2\le(\log z)/(z-1)\int (m(b_0-T)+zT)f^2$.
\end{lemma}
\begin{proof}
Fix the variables other than $t_j$ and set $l:=b_0-\sum_{k\ne j}t_k$. For $l>0$ the integral of $1/(l+(z-1)t_j)$ from zero to $l$ is $(\log z)/(z-1)$. Cauchy--Schwarz with this reciprocal weight bounds $(E_j f)^2$ by that integral times the integral of $(b_0-T+zt_j)f^2$ on the same interval. For $l\le0$ both integrals involving $f$ vanish. Integrating in the remaining variables and summing gives the claim since $\sum_j t_j=T$.
\end{proof}

\begin{definition}[Constants]\label{def:fibre_constants}
Put $c_{34}:=3634/1000$ and $c_{33}:=2884/1000$.
\end{definition}

\begin{lemma}[Two dimensions]\label{lem:fibre_bounds}
In Definition~\ref{def:fibres}, $\sum_j\|E_j f\|_2^2\le c_{34} b_0\|f\|_2^2$ for $m=34$. For $m=33$ the sum is at most $\int(c_{33}b_0+T)f^2$.
\end{lemma}
\begin{proof}
For $v=3527/1000,3796/1000$, summing $v^j/j!$ from $j=0$ through $13$ gives lower bounds $3402/100,4452/100$, respectively, by multiplication by $13!1000^{13}$. The omitted terms are positive. Thus $\log 34<3527/1000$ and $\log(89/2)<3796/1000$.

For $m=34$ use $z=34$ in Lemma~\ref{lem:fibres}. The multiplier of $b_0$ is less than $34\cdot3527/33000<c_{34}$. For $m=33$ use $z=89/2$ and subtract $T$ from the resulting coefficient of $f^2$. After division by $b_0$, the resulting affine function of $T/b_0$ has endpoint values below $66\cdot3796/87000$ and $89\cdot3796/87000-1$. Both are below $c_{33}$ of Definition~\ref{def:fibre_constants}, proving the second claim.
\end{proof}

\begin{definition}[Sum of marginals]\label{def:sum_marginals}
For $F$ of Definition~\ref{def:profiles} and $0<y\le1$ put $f_i:=V_{i,y}(F)$, $U(\mathbf t):=\ind_{T_K\le1}\sum_{i\in K}f_i(\mathbf t_{J_i})$. For $i\ne j$ let $E_j f_i$ integrate the retained coordinate $j$ as in Definition~\ref{def:fibres}.
\end{definition}

\begin{lemma}[Cross terms]\label{lem:cross_terms}
The function in Definition~\ref{def:sum_marginals} satisfies $\|U\|_2^2\le(1+c_{33}y)J(F,y)$.
\end{lemma}
\begin{proof}
Integrating each diagonal term first in $t_i$ gives $\int(1-T_{J_i}) f_i^2$. For $i<j$ take absolute values in the cross term and drop $T_K\le1$. Integrating first in $t_i,t_j$ bounds the resulting term by $2\int E_j|f_i| E_i|f_j|$. This is at most $\|E_j|f_i|\|_2^2+\|E_i|f_j|\|_2^2$ by the nonnegativity of the squared difference.
We have
\[
\begin{aligned}
\|U\|_2^2
&\le\sum_i(\int (1-T_{J_i})f_i^2+\sum_{j\ne i}\|E_j|f_i|\|_2^2)\\
&\le\sum_i\int(1-T_{J_i}+c_{33}y+T_{J_i})f_i^2
\\
&=(1+c_{33}y)\sum_i\int f_i^2
=(1+c_{33}y)J(F,y).
\end{aligned}
\]
The first step follows from the diagonal and cross term estimates.
The second step follows from Lemma~\ref{lem:fibre_bounds} with $m=33$, $b_0=y$.
The third step follows from simple algebra.
The last step follows from Definition~\ref{def:erase}.
\end{proof}

\begin{lemma}[Bound for one cutoff]\label{lem:cutoff}
For all $F$ of Definition~\ref{def:profiles} and $0\le y\le1$, $J(F,y)\le\min(c_{34},1+c_{33}y)I(F)$.
\end{lemma}
\begin{proof}
The bound with $c_{34}$ follows from $J(F,y)\le J(F,1)$ and Lemma~\ref{lem:fibre_bounds} with $m=34$, $b_0=1$. The second bound holds when $J(F,y)=0$, which includes $y=0$. Otherwise integrate $F U$ first in the missing coordinate in each summand. Definition~\ref{def:sum_marginals} gives $\int F U=\sum_i\int V_i(F)f_i=J(F,y)$. Cauchy--Schwarz gives $J(F,y)^2\le I(F)\|U\|_2^2$. Applying Lemma~\ref{lem:cross_terms} and dividing by $J(F,y)>0$ proves the result.
\end{proof}

\begin{theorem}[Limitation of one cutoff]\label{thm:single_cutoff_limit}
If $0<a\le s$, $0\le y\le1$ and $a(1+y)\le\theta$, then the expression $aJ(F,y)/I(F)$ from Lemma~\ref{lem:score} is strictly below $19\theta/10$. In particular it is below $19/20$ at $\theta=1/2$ and below $399/400$ at $\theta=21/40$.
\end{theorem}
\begin{proof}
Set $b_1:=ay$ and $t:=aJ(F,y)/I(F)$. Lemma~\ref{lem:cutoff} gives $t\le c_{34}a$ and $t\le a+c_{33}b_1$. By Definition~\ref{def:fibre_constants}, $c_{33}-1>0$ and $c_{34}>0$. Multiply the first inequality by $c_{33}-1$ and the second by $c_{34}$. The difference $19\cdot5518\cdot1000-10\cdot3634\cdot2884=37440$ is positive, so $10c_{34}c_{33}<19(c_{33}+c_{34}-1)$.
We have
\[
(c_{33}+c_{34}-1)t
\le c_{34}c_{33}(a+b_1)
\le c_{34}c_{33}\theta
<\frac{19}{10}(c_{33}+c_{34}-1)\theta.
\]
The first step follows from adding the two inequalities.
The second step follows from $a+b_1\le\theta$.
The last step follows from the strict coefficient comparison since $\theta\ge a>0$.

Division by $c_{33}+c_{34}-1>0$ gives $aJ(F,y)/I(F)<19\theta/10$. The right side is $19/20$ at $\theta=1/2$ and $399/400$ at $\theta=21/40$.
\end{proof}

\subsection{Prime products on intervals}

\begin{definition}[Retained exponent]\label{def:range}
Use $1/4<a\le3/10$ in Definition~\ref{def:rescale}. At site $i$ set $r:=s T_{J_i}$. For $0\le t\le a$ set $\Gamma_a(t):=a J(F,t/a)/I(F)$. For an interval $H'\subseteq[0,a]$ let $\gamma(H'):=\Gamma_a(\sup H')-\Gamma_a(\inf H')$ and use $\gamma(\varnothing):=0$.
\end{definition}

\begin{definition}[Available mass]\label{def:available_mass}
For $i\in K$ and a root on $J_i$ let $m_{i,z}$ be the $\nu_x$ mass of the integers $r_i\le R^z$ coprime to $\prod_{j\in J_i}r_j$, for fixed $0<z\le1$.
\end{definition}

\begin{lemma}[Comparison of masses]\label{lem:available_mass}
Uniformly in the retained root, $m_{i,1}\ll_z m_{i,z}$. Also the integral of $|m_{i,z}-z|$ over retained roots with the measure of Definition~\ref{def:mass} tends to zero.
\end{lemma}
\begin{proof}
For $Y\ge2$, put $N:=\lfloor Y\rfloor$. Since $N!\le N^N$ and $\lfloor N/p\rfloor\ge N/(2p)$ for $p\le N$, prime factorization of $N!$ gives $\sum_{p\le Y}(\log p)/p\le2\log Y$.

Fix the retained root. Consider all squarefree products of permitted primes up to $R$, with no restriction on their product and weights $1/\varphi(r_i)$. Here permitted primes divide neither $eW_0$ nor the retained root. Normalize by the sum of weights, so each such prime is selected independently with probability $1/p$. Put $\delta:=z/4$. The expected logarithm of the product of the selected primes up to $R^\delta$ is at most $2\delta\log R$. Hence at least half of the weight on those primes has product at most $R^z$. The ratio of the total weight to the weight using only primes up to $R^\delta$ is at most $\exp(2\sum_{R^\delta<p\le R}1/p)\le\exp(4/\delta)$ by the prime sum bound. Restoring the factor $1/b$ gives $m_{i,1}\le2\exp(4/\delta)m_{i,z}$ in Definition~\ref{def:available_mass}.

The nonnegative difference $\nu_x([0,z])-m_{i,z}$ has integral $o(1)$ by the shared prime estimate of Lemma~\ref{lem:mass}. Since $\nu_x([0,z])\to z$ and the retained measure has bounded mass, the second claim follows.
\end{proof}

\begin{definition}[Interval vectors]\label{def:interval}
For $H'$ in Definition~\ref{def:range} let $F_{i,H'}:=V_i^*\ind_{r\in H'}$ and $X(H')_i:=\A_{J_i}(F_{i,H'})$. Put $(X,Y)_x:=\sum_{i\in K}\mathcal E_x(\pi_i X_iY_i)/D_x$.
\end{definition}

\begin{lemma}[Interval masses]\label{lem:interval_mass}
For each fixed nonempty interval $H'$, $(s/I(F))\sum_i\langle F_{i,H'},F_{i,H'}\rangle_x\to \gamma(H')$ and $(X([0,a]),X([0,a]))_x=P_x$.
\end{lemma}
\begin{proof}
For each $i$ expand the square of the sum in Definition~\ref{def:single_site_test} using two independent erased roots. Each erased root must be coprime to the retained product. Removing the coprimality conditions changes the integral by $o(1)$ since $F_a$ is bounded and Lemma~\ref{lem:mass} applies to the 35 coordinates. The grid argument in Lemma~\ref{lem:mass_full} gives the limiting integral $\int\ind_{r\in H'} V_i(F_a)^2$ after the two erased coordinates are integrated. Summing and multiplying by $s/I(F)$ gives $\gamma(H')$ by Lemma~\ref{lem:dilation} and Definition~\ref{def:range}. For the second identity, $X([0,a])_i=A_a$ on the support of $\pi_i$ in the average by the erasure identity in Lemma~\ref{lem:erased}. Apply Definition~\ref{def:score}.
\end{proof}

\begin{definition}[Support in an interval]\label{def:interval_support}
For a nonempty interval $H'\subseteq[0,a]$ set $d(H'):=\min(s,1/2-\sup H')$.
For a fixed finite family of disjoint such intervals and real coefficients $a_{H'}$ put $X:=\sum_{H'}a_{H'}X(H')$.
\end{definition}

\begin{lemma}[Upper bound]\label{lem:interval_norm_bound}
For Definition~\ref{def:interval_support}, $\limsup_x(X,X)_x\le\sum_{H'} a_{H'}^2 \gamma(H')/d(H')$.
\end{lemma}
\begin{proof}
For each $H'$ choose $z_{H'}$ with $0<sz_{H'}<d(H')$. For each $i\in K$ define an array on the full roots by
$U_i':=\sum_{H'}a_{H'}F_{i,H'}\ind_{t_i\le z_{H'}}/m_{i,z_{H'}}$.
The denominators are positive since the added root may equal one. By Definition~\ref{def:single_site_test}, $|F_{i,H'}|\le\|F_a\|_\infty m_{i,1}$. Thus Lemma~\ref{lem:available_mass} gives uniform boundedness. Every root in this array has $sT_K\le\max_{H'}(\sup H'+sz_{H'})<1/2$ and $r_j\le R$ for all $j$.

On the support of $\pi_i$ in the average, summing out $r_i$ gives $\A_K(U_i',n)=X_i(n)$ by Definition~\ref{def:available_mass}. Hence $\mathcal E_x(\pi_i X_i^2)\le\mathcal E_x(\A_K(U_i')^2)$. By Lemma~\ref{lem:ordinary} the right side multiplied by $b^{34}$ equals $\langle U_i',U_i'\rangle_x+o(1)$. Disjointness in Definition~\ref{def:interval_support} removes cross terms from this norm. Integrating out $r_i$ leaves the sum of $a_{H'}^2\langle F_{i,H'},F_{i,H'}/m_{i,z_{H'}}\rangle_x$. Replacing the denominator by $z_{H'}$ costs $o(1)$, since both $F_{i,H'}$ and $F_{i,H'}/m_{i,z_{H'}}$ are bounded and the integral of $|m_{i,z_{H'}}-z_{H'}|$ tends to zero by Lemma~\ref{lem:available_mass}.

Sum over $i$ and use Lemma~\ref{lem:interval_mass} to obtain the upper bound $\sum_{H'}a_{H'}^2 I(F) \gamma(H')/(sz_{H'})+o(1)$ for $b^{34}D_x(X,X)_x$. Lemma~\ref{lem:mass_full} gives $b^{34}D_x\to I(F)>0$. Divide and take each $sz_{H'}$ up to $d(H')$ to get the conclusion.
\end{proof}

\begin{lemma}[Known products]\label{lem:interval_products_up_to_half}
For intervals $H',H''$ equal or disjoint, if $\sup H'+\sup H''\le1/2$, then $(X(H'),X(H''))_x\to\ind_{H'=H''}\gamma(H')$.
\end{lemma}
\begin{proof}
For a strict inequality, apply Lemma~\ref{lem:prime} at each $i$ to the arrays in Definition~\ref{def:interval}. Their inner product vanishes for disjoint supports. For equal intervals Lemma~\ref{lem:interval_mass} gives the numerator limit $I(F) \gamma(H')$ after scaling by $b^{34}$. Lemma~\ref{lem:mass_full} supplies the denominator limit $I(F)$.

For equality shorten each interval at its upper end by a fixed $\epsilon>0$, taking an empty interval to give the zero vector. The removed pieces have squared norms with upper limits at most five times their masses by Lemma~\ref{lem:interval_norm_bound}, since $d\ge1/5$. These masses tend to zero as $\epsilon\to0$ by continuity of $\Gamma_a$ from Definition~\ref{def:range}, since the marginal squares are bounded and each boundary has measure zero. The original norms have bounded upper limits by the same upper bound. Cauchy--Schwarz therefore permits passing from the shortened products to the asserted limit. A singleton also has zero limiting norm by Lemma~\ref{lem:interval_norm_bound}.
\end{proof}

\begin{definition}[Subdivision]\label{def:partition}
For $a$ in Definition~\ref{def:range} fix $1/2\le\theta<2a$. Put $\tau_j:=\theta-a+(2a-\theta)j/80$ for $0\le j\le80$. Use $I_0:=[0,\tau_0]$ and $I_j:=(\tau_{j-1},\tau_j]$ for $1\le j\le80$. The endpoints refer to the retained exponent $r$.
\end{definition}

\begin{definition}[Mass and length]\label{def:interval_masses_and_lengths}
Set $X_j:=X(I_j)$, $g_j:=\gamma(I_j)$, $X:=\sum_{j=0}^{80}X_j$ and $\|V\|_x^2:=(V,V)_x$. For $1\le j\le40$ put $h'_j:=g_{81-j}$, $d_j:=1/2-\tau_j$, $\alpha_j:=1-d_j$ and $\beta_j:=1/(1/2-\tau_{81-j})$.
\end{definition}

\begin{definition}[Coefficients of the test]\label{def:price}
Fix $u_1\ge\cdots\ge u_{40}\ge u_{41}:=0$. Set $v_k:=u_k-u_{k+1}$, $Z_j:=X_j/(\alpha_j+u_j)$ and $D:=X_0+\sum_{j=1}^{40}u_jZ_j$. Define $Y_k:=\sum_{j=1}^k X_{81-j}$ for $1\le k\le40$.
\end{definition}

\begin{definition}[Partial sums]\label{def:partial}
For $1\le k\le40$ let $C_k:=\sum_{j=1}^k Z_j$, $A_k':=\sum_{j=1}^k d_j Z_j$ and $B_k':=\sum_{j=1}^k \alpha_j Z_j$. Put $R_k:=\sum_{j=1}^k(\beta_j h'_j+d_j g_j/(\alpha_j+u_j)^2)$.
\end{definition}

\begin{definition}[Prime expression]\label{def:quadratic}
With Definitions~\ref{def:price} and~\ref{def:partial} put
$Q_x:=2(X,X_0)_x-\|D\|_x^2+
\sum_{k=1}^{40}v_k(2(X-Y_k,C_k)_x+\|A_k'\|_x^2-\|B_k'\|_x^2)$.
\end{definition}

\begin{lemma}[Completing the squares]\label{lem:completion}
We have $P_x=Q_x+\|X-D\|_x^2+\sum_{k=1}^{40}v_k(\|Y_k+B_k'\|_x^2-\|Y_k-A_k'\|_x^2)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:interval_mass} and the partition in Definition~\ref{def:partition} give $P_x=\|X\|_x^2$. Expanding the difference of squares for index $k$ gives
$2(Y_k,C_k)_x+\|B_k'\|_x^2-\|A_k'\|_x^2$
since $A_k'+B_k'=C_k$. By Definition~\ref{def:price} the coefficient of $Z_j$ in $\sum_k v_k C_k$ is $\sum_{k=j}^{40}v_k=u_j$. Thus $\sum_k v_k C_k=D-X_0$. In Definition~\ref{def:quadratic}, adding the expanded difference to the $k$th summand cancels the terms in $Y_k$, $A_k'$ and $B_k'$, leaving $2v_k(X,C_k)_x$.
We have
\[
\begin{aligned}
Q_x+\sum_k v_k(\|Y_k+B_k'\|_x^2-\|Y_k-A_k'\|_x^2)
&=2(X,X_0)_x-\|D\|_x^2+2\sum_k v_k(X,C_k)_x\\
&=2(X,D)_x-\|D\|_x^2
=P_x-\|X-D\|_x^2.
\end{aligned}
\]
The first step follows from this cancellation at each $k$.
The second step follows from the sum of the vectors.
The last step follows from expanding $\|X-D\|_x^2$.

Adding $\|X-D\|_x^2$ gives $P_x=Q_x+\|X-D\|_x^2+\sum_k v_k(\|Y_k+B_k'\|_x^2-\|Y_k-A_k'\|_x^2)$.
\end{proof}

\begin{lemma}[Cost of the last squares]\label{lem:residual_squares_bound}
For each $k$, $\limsup_x\|Y_k-A_k'\|_x^2\le R_k$. Hence $P\ge\liminf_x Q_x-\sum_k v_k R_k$.
\end{lemma}
\begin{proof}
The intervals in $Y_k$ have indices at least 41, and those in $A_k'$ have indices at most 40 and at least one. All their upper endpoints are at least $1/2-a\ge1/5$. Thus the lengths $d(I_j)$ and $d(I_{81-j})$ of Definition~\ref{def:interval_support} are $d_j$ and $1/\beta_j$ for $1\le j\le k$. Lemma~\ref{lem:interval_norm_bound} bounds the contribution from the first group by $\sum_{j=1}^k\beta_j h'_j$ and from the second by $\sum_{j=1}^k(d_j/(\alpha_j+u_j))^2g_j/d_j$. These sum to $R_k$. Drop the nonnegative squares in Lemma~\ref{lem:completion} since $v_k\ge0$, then take the lower limit to obtain the second claim.
\end{proof}

\begin{definition}[Diagonal value]\label{def:diagonal_value}
Let $Q^\circ$ be the value in Definition~\ref{def:quadratic} obtained by replacing each $(X_j,X_l)_x$ by $\ind_{j=l}g_j$ after expansion. Set $S(a,\theta,u):=g_0+\sum_{j=1}^{40}(u_j g_j/(\alpha_j+u_j)-u_j\beta_j h'_j)$.
\end{definition}

\begin{lemma}[Diagonal calculation]\label{lem:diagonal}
For the quantities of Definition~\ref{def:diagonal_value}, $Q^\circ-\sum_k v_k R_k=S(a,\theta,u)$.
\end{lemma}
\begin{proof}
The coefficient of $g_0$ is $2-1=1$. The masses $h'_j$ enter only through $-\sum_k v_kR_k$, with coefficients $-u_j\beta_j$ by telescoping. For $1\le j\le40$ set $l_j:=\alpha_j+u_j$. Whenever $j\le k$, $X-Y_k$ contains $X_j$ once. Let $c_j$ be the coefficient of $g_j$ on the left. The term $-\|D\|_x^2$ contributes $-u_j^2/l_j^2$. In the $k$th term of Definition~\ref{def:quadratic} the linear contribution is $2v_k/l_j$. The two norms contribute $v_k(d_j^2-\alpha_j^2)/l_j^2$. Subtraction of $v_kR_k$ costs $v_kd_j/l_j^2$. These three terms occur only for $k\ge j$, where the $v_k$ sum to $u_j$.
We have
\[
\begin{aligned}
c_j
&=-u_j^2/l_j^2+u_j(2/l_j+(d_j^2-\alpha_j^2-d_j)/l_j^2)\\
&=2u_j/l_j-(u_j^2+u_j\alpha_j)/l_j^2=u_j/l_j.
\end{aligned}
\]
The first step follows from adding the contributions to $g_j$.
The second step follows from $d_j+\alpha_j=1$ in Definition~\ref{def:interval_masses_and_lengths}.
The last step follows from $l_j=u_j+\alpha_j>0$.

Thus $Q^\circ-\sum_k v_kR_k=S(a,\theta,u)$ by Definition~\ref{def:diagonal_value}.
\end{proof}

\begin{lemma}[Products in the test]\label{lem:interval_endpoint_bound}
Every product $(X_j,X_l)_x$ in the expansion of $Q_x$ has $\tau_j+\tau_l\le\theta$. For $\theta=1/2$ we have $P\ge S(a,1/2,u)$.
\end{lemma}
\begin{proof}
In $(X,X_0)_x$ the two endpoints sum to at most $a+\tau_0=\theta$. For $D,A_k',B_k'$ the endpoints are all at most $\tau_{40}=\theta/2$. In $(X-Y_k,C_k)_x$ they are at most $\tau_{80-k}$ and $\tau_k$ respectively. Their sum is $\theta$ by Definition~\ref{def:partition}. This proves the first assertion. If $\theta=1/2$, Lemma~\ref{lem:interval_products_up_to_half} therefore gives $Q_x\to Q^\circ$. Lemma~\ref{lem:residual_squares_bound} gives $P\ge Q^\circ-\sum_k v_k R_k$, which is $S(a,1/2,u)$ by Lemma~\ref{lem:diagonal}.
\end{proof}

\subsection{A signed sum over larger moduli}

\begin{definition}[Discrepancy with sign]\label{def:signed}
For $l\ge1$ and $(z,l)=1$ put $\delta_x(l,z):=x/\varphi(l)-\sum_{p\equiv z\bmod l} g(p/x)\log p$ over primes. For $i\in K$ let $Q_i$ be the polynomial in the site variables obtained by replacing $(X_j,X_l)_x$ in Definition~\ref{def:quadratic} by $X(I_j)_iX(I_l)_i$.
\end{definition}

\begin{definition}[Progression coefficients]\label{def:progressions}
Expand $Q_i$ by Lemma~\ref{lem:coefficients}. For a class of modulus $q$ impose $n\equiv c\bmod W_0$ and express the resulting congruence as $n+h_i\equiv z\bmod W_0q$. Let $w_i(q,z)$ be the sum of all coefficients with this pair $(q,z)$.
\end{definition}

\begin{definition}[Large moduli]\label{def:large_modulus_discrepancy}
For $\theta>1/2$ let $\mathcal R_x(a,\theta,u)$ be $W_0/(x\lambda D_x)$ times the sum of $w_i(q,z)\delta_x(W_0q,z)$ over all $i,q,z$ of Definition~\ref{def:progressions} with $W_0q>Q$, using $Q$ of Definition~\ref{def:ranges}.
\end{definition}

\begin{lemma}[Classes]\label{lem:classes}
For nonzero coefficients and large $x$, $W_0q$ is squarefree, $(ze,W_0q)=1$ and $\sum_z |w_i(q,z)|\ll 300^{\omega(q)}$.
\end{lemma}
\begin{proof}
Each factor in Lemma~\ref{lem:interval_endpoint_bound} uses a bounded array by Lemma~\ref{lem:erased} and Definition~\ref{def:interval}. The coefficients of the finite linear combination are fixed. Lemma~\ref{lem:coefficients} gives the asserted bound and squarefree $q$ coprime to $eW_0$. By Definitions~\ref{def:scale} and~\ref{def:class}, $W_0$ is squarefree, $(e,W_0)=1$ and $z$ is a unit modulo $W_0$. For $p\mid q$ the residue of $z$ is $h_i-h_j$ for a retained $j$ by the divisor expansion. This is nonzero modulo $p$ for large $x$ since $p>w$ and the shifts of Definition~\ref{def:shifts} are fixed and distinct.
\end{proof}

\begin{lemma}[Factor sizes]\label{lem:sizes}
Every nonzero coefficient has $q\le x^\theta$ and a divisor $d\mid q$ with $q/x^a\le d\le x^{\theta/2}$.
\end{lemma}
\begin{proof}
Select one contributing product with endpoint exponents $b_1\le b_2$. By Lemma~\ref{lem:interval_endpoint_bound}, $b_1+b_2\le\theta$, so $b_1\le\theta/2$. Both are at most $a$. In the proof of Lemma~\ref{lem:coefficients} the modulus is $q=[d,d']$ with $d\le x^{b_1}$ and $d'\le x^{b_2}$. Thus $q\le dd'\le x^\theta$ and $q/d\le d'\le x^a$. These give both inequalities for $d$.
\end{proof}

\begin{definition}[Small moduli]\label{def:small_moduli}
For $1/2<\theta<2a$ let $E$ be the sum in Definition~\ref{def:large_modulus_discrepancy} with $W_0q\le Q$ in place of $W_0q>Q$, including the factor $W_0/(x\lambda D_x)$.
\end{definition}

\begin{lemma}[Contribution below the cutoff]\label{lem:small_moduli}
For $E$ of Definition~\ref{def:small_moduli}, $E=o(1)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:classes} each contributing modulus is squarefree and coprime to $e$. The class is a unit, so $|\delta_x(W_0q,z)|\le\Delta(W_0q)$ by Definition~\ref{def:discrepancy}. Since $q\mid W_0q$, the weight $300^{\omega(q)}$ is at most $300^{\omega(W_0q)}$.
Lemma~\ref{lem:mass_full} gives $1/D_x\ll b^{34}\le\lambda^{34}$ since $I(F)>0$. Lemma~\ref{lem:mass} gives $W_0=\lambda^{o(1)}$, so $W_0/D_x\ll\lambda^{34+o(1)}$.
We have
\[
|E|\ll\frac{W_0}{x\lambda D_x}\sum_{W_0q\le Q}300^{\omega(q)}\Delta(W_0q)
\ll\frac{W_0}{\lambda^{1001} D_x}=o(1).
\]
The first step follows from Lemma~\ref{lem:classes} summing over the moduli present.
The second step follows from Lemma~\ref{lem:weighted_prime_discrepancy} since $q\mapsto W_0q$ is injective.
The last step follows from $W_0/D_x\ll\lambda^{34+o(1)}$.
\end{proof}

\begin{lemma}[Expected value]\label{lem:expected}
We have $(W_0/(\lambda D_x))\sum_{i,q,z}w_i(q,z)/\varphi(W_0q)\to Q^\circ$.
\end{lemma}
\begin{proof}
The probability of a class of Definition~\ref{def:progressions} at the primes of $q$ under $\mathbb E_i$ of Definition~\ref{def:local} is $1/\varphi(q)$ by Lemma~\ref{lem:classes}. As in Lemma~\ref{lem:prime}, $W_0/(\lambda\varphi(W_0q))=s/(b\varphi(q))$. The expression is therefore $(s/(b D_x))\sum_i\mathbb E_i[Q_i]$.

For a pair of intervals $I_j,I_l$, Lemma~\ref{lem:local} replaces each product under $\mathbb E_i$, multiplied by $b^{33}$, by $\langle F_{i,I_j},F_{i,I_l}\rangle_x+o(1)$. This vanishes up to $o(1)$ if $j\ne l$ by disjoint support. If $j=l$, the sum of the inner products over $i$, times $s/I(F)$, tends to $g_j$ by Lemma~\ref{lem:interval_mass}. Since $b^{34} D_x\to I(F)>0$ by Lemma~\ref{lem:mass_full}, the replacement in Definition~\ref{def:diagonal_value} gives precisely the asserted limit.
\end{proof}

\begin{lemma}[Reduction to a signed sum]\label{lem:reduction}
For $1/2<\theta<2a$ we have $Q_x=Q^\circ-\mathcal R_x(a,\theta,u)+o(1)$ and $P\ge S(a,\theta,u)-\limsup_x\mathcal R_x(a,\theta,u)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:interval}, $Q_x=\sum_i\mathcal E_x(\pi_i Q_i)/D_x$ for $Q_i$ of Definition~\ref{def:signed}. Replace $g(n/x)\log n$ by $g((n+h_i)/x)\log(n+h_i)$ on each class in Definition~\ref{def:signed}. The shift estimate in the proof of Lemma~\ref{lem:prime} applies since $\theta<2a\le3/5<1$. Indeed Lemmas~\ref{lem:classes} and~\ref{lem:sizes} give total error $O_\epsilon(W_0 x^{-1+\epsilon}/D_x)=o(1)$ by Lemma~\ref{lem:mass_full}.

Substitute $x/\varphi(W_0q)-\delta_x(W_0q,z)$ for the shifted prime sum. The first term gives $Q^\circ+o(1)$ by Lemma~\ref{lem:expected}. The moduli $W_0q\le Q$ contribute $o(1)$ by Lemma~\ref{lem:small_moduli}.

The remaining term is $-\mathcal R_x(a,\theta,u)$ by Definition~\ref{def:large_modulus_discrepancy}. Thus $Q_x=Q^\circ-\mathcal R_x(a,\theta,u)+o(1)$.
We have
\[
\begin{aligned}
P&\ge\liminf_x Q_x-\sum_k v_k R_k\\
&=Q^\circ-\sum_k v_k R_k-\limsup_x\mathcal R_x(a,\theta,u)\\
&=S(a,\theta,u)-\limsup_x\mathcal R_x(a,\theta,u).
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:residual_squares_bound}.
The second step follows from the identity just proved.
The last step follows from Lemma~\ref{lem:diagonal}.
\end{proof}

\subsection{A polynomial on the simplex}

\begin{definition}[Powers]\label{def:powers}
For $m$ nonnegative coordinates put $T:=\sum_{l=1}^m t_l$, $r:=1-T$ and $q_j:=\sum_{l=1}^m t_l^j$ for $2\le j\le5$. Use $\Delta_m:=\{\mathbf t\ge0:T\le1\}$ and let $q^v:=\prod_{j=2}^5 q_j^{v_j}$ for $v=(v_2,v_3,v_4,v_5)\in\mathbb Z_{\ge0}^4$.
\end{definition}

\begin{definition}[Indices]\label{def:indices}
Put $d(v):=\sum_{j=2}^5 jv_j$. For $0\le u\le v$ coordinatewise let $c(v,u):=\prod_{j=2}^5\binom{v_j}{u_j}$. Our index set is $\mathcal I:=\{(a,v):a\in\mathbb Z_{\ge0}, a+d(v)\le17\}$ ordered lexicographically by $(a+d(v),a,v_2,v_3,v_4,v_5)$. Let $\phi_{a,v}:=r^a q^v$ on $\Delta_{34}$ and zero elsewhere.
\end{definition}

\begin{definition}[Moment recurrence]\label{def:moment_recurrence}
Let $N(0,v):=\ind_{v=0}$. For integers $m\ge1$ define the moments recursively by
$N(m,v):=\sum_{0\le u\le v}c(v,u)d(u)! N(m-1,v-u)$.
For $a\ge0$ integral set $H(m,a,v):=a!N(m,v)/(m+a+d(v))!$.
\end{definition}

\begin{lemma}[Integration in one coordinate]\label{lem:beta_integral}
For integers $a,b\ge0$ and $z>0$, $\int_0^z(z-t)^a t^b\d t=a!b!z^{a+b+1}/(a+b+1)!$.
\end{lemma}
\begin{proof}
For $b=0$ the integral is $z^{a+1}/(a+1)$. For $b>0$, integrate the first factor and differentiate the second. Both boundary terms vanish. The integral equals $b/(a+1)$ times the integral with exponents $a+1,b-1$. Repeating this $b$ times gives the multiplier $a!b!/(a+b)!$ and the last integral is $z^{a+b+1}/(a+b+1)$, as claimed.
\end{proof}

\begin{lemma}[Full moments]\label{lem:moment}
For the indices in Definition~\ref{def:moment_recurrence}, $\int_{\Delta_m}r^a q^v\d\mathbf t=H(m,a,v)$.
\end{lemma}
\begin{proof}
In dimension zero the empty powers give the value $\ind_{v=0}$. For $m\ge1$ use $r'$ and $q'$ for the objects of Definition~\ref{def:powers} on the first $m-1$ variables. In the last variable $t$, the product $q^v$ expands as $\sum_{u\le v} c(v,u)t^{d(u)}(q')^{v-u}$ by Definition~\ref{def:indices}. Put $b_u:=d(u)$.
We have
\[
\begin{aligned}
\int_{\Delta_m}r^a q^v\d\mathbf t
&=\sum_{u\le v}\frac{c(v,u)a!b_u!}{(a+b_u+1)!}
 \int_{\Delta_{m-1}}(r')^{a+b_u+1}(q')^{v-u}\d\mathbf t'\\
&=\sum_{u\le v}\frac{c(v,u)a!b_u!}{(a+b_u+1)!}
 H(m-1,a+b_u+1,v-u)\\
&=\frac{a!}{(m+a+d(v))!}\sum_{u\le v}c(v,u)b_u!N(m-1,v-u)\\
&=H(m,a,v).
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:beta_integral} with $z=r'$ in each term of the expansion.
The second step follows from induction on $m$.
The third step follows from the factorial formula in Definition~\ref{def:moment_recurrence}, since $b_u+d(v-u)=d(v)$.
The last step follows from the recurrence for $N$.
\end{proof}

\begin{definition}[Cutoff factor]\label{def:moment_cutoff_factor}
For integers $l\ge1$, $a\ge0$ and $0\le y\le1$ put
$\mathcal D(l,a,y):=\sum_{j=l}^{l+a}\binom{l+a}j y^j(1-y)^{l+a-j}$.
\end{definition}

\begin{lemma}[Truncated moments]\label{lem:truncated_moments}
For $m\ge1$ and $l=m+d(v)$, the integral of $r^a q^v$ on $\Delta_m\cap\{T\le y\}$ equals $H(m,a,v)\mathcal D(l,a,y)$.
\end{lemma}
\begin{proof}
At $y=0$ both sides are zero. Substitute $\mathbf t=y\mathbf u$ for $y>0$. The volume and $q^v$ supply the factor $y^l$ by Definition~\ref{def:powers}. Expand $r^a=(1-y+yr(\mathbf u))^a$ by the binomial formula. The integral is then $\sum_{k=0}^a\binom ak(1-y)^{a-k}y^{l+k}H(m,k,v)$ by Lemma~\ref{lem:moment}. Definition~\ref{def:moment_recurrence} gives $\binom ak H(m,k,v)=\binom{l+a}{l+k}H(m,a,v)$ by cancelling factorials. The substitution $j=l+k$ gives the claimed expression by Definition~\ref{def:moment_cutoff_factor}.
\end{proof}

\begin{definition}[Erased monomial]\label{def:monomial}
For $(a,v)\in\mathcal I$ let $E_{a,v}$ be the following polynomial in the 33 retained coordinates,
$E_{a,v}:=\sum_{u\le v} c(v,u)a!d(u)!r^{a+d(u)+1}q^{v-u}/(a+d(u)+1)!$.
\end{definition}

\begin{lemma}[Marginal polynomial]\label{lem:monomial}
On $\Delta_{33}$ the marginal $V_i(\phi_{a,v})$ equals $E_{a,v}$ for every $i\in K$.
\end{lemma}
\begin{proof}
Erase site 34. In the integration variable $t$ the integrand is
$(r-t)^a\sum_{u\le v}c(v,u)t^{d(u)}q^{v-u}$ for $0\le t\le r$, where $r$ and $q$ use the retained coordinates. Lemma~\ref{lem:beta_integral} with $b=d(u)$ gives each coefficient in Definition~\ref{def:monomial}. The integral is zero when $r=0$, as is the polynomial. The monomial is invariant under permutations of the 34 coordinates, proving the same formula for each site.
\end{proof}

\begin{definition}[Moment matrices]\label{def:moment_matrices}
Set $C:=69!(18!)^2$. For $i,j\in\mathcal I$ let $\mathcal U_{ij}:=C\int_{\Delta_{34}}\phi_i\phi_j$ and $(\mathcal V_y)_{ij}:=34C\int_{\Delta_{33}\cap\{T\le y\}} E_i E_j$ for $0\le y\le1$. Use $\mathcal V_1$ for the full second matrix.
\end{definition}

\begin{lemma}[Quadratic forms]\label{lem:forms}
For $F=\sum_{i\in\mathcal I} \xi_i\phi_i$ we have $CI(F)=\xi^\top\mathcal U\xi$ and $CJ(F,y)=\xi^\top\mathcal V_y\xi$.
\end{lemma}
\begin{proof}
Expand $F^2$ in Definition~\ref{def:profiles}. Integrating each pair and multiplying by $C$ gives $\xi^\top\mathcal U\xi$ by Definition~\ref{def:moment_matrices}. By linearity and Lemma~\ref{lem:monomial}, the marginal in each of the 34 summands of Definition~\ref{def:erase} equals $\sum_i \xi_i E_i$ on $\Delta_{33}$. Its square integrated over $T\le y$, multiplied by $34C$, gives $\xi^\top\mathcal V_y\xi$.
\end{proof}

\begin{lemma}[Integer entries]\label{lem:integers}
For $y=v_0/w_0$ with $0\le v_0\le w_0$ integers and $w_0>0$, the matrices $\mathcal U$ and $w_0^{69} \mathcal V_y$ have integer entries.
\end{lemma}
\begin{proof}
The entries of $\mathcal U$ use monomials of degree at most 34. By Lemma~\ref{lem:moment} the factorial denominator divides $68!$. For $E_i$ each coefficient denominator divides $18!$ by Definition~\ref{def:monomial}. Thus $(18!)^2 E_i E_j$ has integer coefficients and degree at most 36. For dimension 33 the factorial denominator in Lemma~\ref{lem:truncated_moments} divides $69!$. All powers in each summand of Definition~\ref{def:moment_cutoff_factor} have total degree at most 69, so $w_0^{69}$ clears the remaining denominator. With $C$ of Definition~\ref{def:moment_matrices} this proves both assertions.
\end{proof}

\begin{definition}[Fixed parameters]\label{def:polynomial_parameters}
Use $a_*:=29/100$ and $\theta_*:=68/125$ in Definition~\ref{def:partition}. Set $y_j:=(5080+9j)/5800$ for $0\le j\le80$. Let $u^*_j:=m_j/1000$ for $1\le j\le26$ using Table~\ref{tab:interval_coefficients}. Set $u_j^*:=0$ for $27\le j\le41$.
\end{definition}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Values of $m_j$ in increasing order of $j$ in each row.}
\label{tab:interval_coefficients}
\begin{tabular}{|c|r|r|r|r|r|r|r|}
\hline
\textbf{Indices} & \multicolumn{7}{c|}{\textbf{Values}}\\ \hline
1--7 &98562&31254&16202&10166&7063&5226&4032\\
8--14 &3204&2599&2140&1781&1493&1257&1061\\
15--21 &895&754&631&524&431&348&275\\
22--26 &209&151&98&50&7&&\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Matrix coefficients]\label{def:rounded}
Use $\alpha_j,\beta_j$ at $(a_*,\theta_*)$ in Definition~\ref{def:interval_masses_and_lengths}. Set $p_0:=10^6$, $p_{81}:=0$. For $1\le j\le40$ set $p_j:=\lfloor 10^6u^*_j/(\alpha_j+u^*_j)\rfloor$ and $p_{81-j}:=-\lfloor 10^6u^*_j\beta_j\rfloor$.
\end{definition}

\begin{definition}[Integer matrix]\label{def:matrix}
Use $D_*:=10^{80}$. For the matrices of Definition~\ref{def:moment_matrices} set
$H_*:=5800^{69}(100\cdot1000220\mathcal U-29\sum_{j=0}^{80}(p_j-p_{j+1})\mathcal V_{y_j})$.
\end{definition}

\begin{lemma}[Order and entries]\label{lem:integer_matrix_order}
The matrix $H_*$ has order 628, integer entries and positive first diagonal entry.
\end{lemma}
\begin{proof}
For each degree $l$ sum $\lfloor(l-3v_3-4v_4-5v_5)/2\rfloor+1$ over nonnegative $v_3,v_4,v_5$ with $3v_3+4v_4+5v_5\le l$. The remaining degree after choosing $v_2$ determines the first index of the monomial in Definition~\ref{def:indices}. The counts from degree zero through 17 are $1,1,2,3,5,7,10,13,18$ and $23,30,37,47,57,70,84,101,119$, with sum 628. Lemma~\ref{lem:integers} gives integrality using the common denominator 5800.

The first monomial is one on $\Delta_{34}$. Its ordinary integral is $1/34!$ and its marginal square integral summed over all sites is $34\cdot2!/35!$ by Lemmas~\ref{lem:monomial} and~\ref{lem:moment}. The quotient is $68/35$. At the first diagonal entry, summing by parts in Definition~\ref{def:matrix} gives a weighted sum of the first truncated marginal entry and the successive nonnegative differences. Every weight $p_j$ is at most $10^6$ by Definition~\ref{def:rounded}. Thus the first diagonal entry of $H_*$ is positive since $29\cdot10^6\cdot68/35<100\cdot1000220$.
\end{proof}

\begin{definition}[Row operations]\label{def:rows}
Start at $m_{jl}:=\lfloor D_* (H_*)_{jl}/(H_*)_{11}\rfloor$. Visit $i=1,\ldots,628$ in order. Stop at $k:=i$ if $m_{ii}\le0$. Otherwise record $b_{il}:=\lfloor D_*m_{il}/m_{ii}\rfloor$ for $l>i$. Replace $m_{jl}$ by $m_{jl}-\lfloor m_{ji}b_{il}/D_*\rfloor$ for $j,l>i$.
\end{definition}

\begin{definition}[Polynomial]\label{def:polynomial_coefficients}
At a stopping index $k$ put $\xi_i:=0$ for $i>k$, $\xi_k:=D_*$ and $\xi_i:=\lfloor-\sum_{l=i+1}^k b_{il}\xi_l/D_*\rfloor$ in decreasing order for $i<k$. Put $F_*:=\sum_{i\in\mathcal I}\xi_i\phi_i$ using the order of Definition~\ref{def:indices}.
\end{definition}

\begin{lemma}[Polynomial norm]\label{lem:polynomial_norm}
The stopping index is $k=615$. We have $I(F_*)>0$ and $\lfloor10^{12}M(F_*)\rfloor=3527054487133$.
\end{lemma}
\begin{proof}
For indices $(a,v),(b,u)$ use $C H(34,a+b,v+u)$ for the ordinary entry by Lemma~\ref{lem:moment}. Multiply the two sums of Definition~\ref{def:monomial}. For each resulting term $c r^l q^w$ add $34C c H(33,l,w)\mathcal D(33+d(w),l,y)$ to the marginal entry at $y$ by Lemma~\ref{lem:truncated_moments}. At $(a_*,\theta_*)$ the endpoints in Definition~\ref{def:partition} satisfy $\tau_j/a_*=(5080+9j)/5800=y_j$ by substitution. Use Definition~\ref{def:rounded} and sum the entries in Definition~\ref{def:matrix} after multiplying each by $5800^{69}$. This gives an integer matrix by Lemma~\ref{lem:integer_matrix_order}.

Apply the floor divisions of Definition~\ref{def:rows}, testing the diagonal before each update. The first 614 tested entries are positive and the next is negative. Hence $k=615$. Compute the entries of $\xi$ by Definition~\ref{def:polynomial_coefficients}. For $\mathcal U$ and $\mathcal V_1$ sum the products of entry $(i,j)$ with $\xi_i\xi_j$ over all ordered pairs. Denote the resulting integers by $d_*$ and $e_*$, respectively. Their residues modulo $1000000007$ are $238404243$ and $355713866$. By Lemma~\ref{lem:forms}, $d_*=CI(F_*)\ge0$, so the nonzero residue gives $I(F_*)>0$. Integer division of $10^{12}e_*$ by $d_*$ gives quotient $3527054487133$. Since $e_*/d_*=M(F_*)$ by Lemma~\ref{lem:forms}, this proves the assertion.
\end{proof}

\subsection{A reduction to products of comparable size}

\begin{definition}[Moduli]\label{def:range_large}
In this subsection use $F_*$ and $(a_*,\theta_*,u^*)$ of Definitions~\ref{def:polynomial_coefficients} and~\ref{def:polynomial_parameters}. Put $X_*:=W_0x^{68/125}$. Use squarefree $l\le X_*$ coprime to $e$, and unit classes $z$ modulo $l$. Use $d(\chi)$ for the conductor in Definition~\ref{def:conductor}.
\end{definition}

\begin{definition}[Restricted character sums]\label{def:restricted_character_sums}
Use $Q$ from Definition~\ref{def:ranges}. For each modulus and unit in Definition~\ref{def:range_large}, sum over characters modulo $l$. Put
$E_l(z):=\varphi(l)^{-1}\sum_{d(\chi)\le Q}\overline{\chi(z)}(S(\chi)-\delta_\chi x)$ and
$K_l(z;m):=\varphi(l)^{-1}\sum_{d(\chi)>Q}\overline{\chi(z)}\chi(m)$.
\end{definition}

\begin{lemma}[Projection on one conductor]\label{lem:project}
If $(m,l)=1$ and $d\mid l$, then $\sum_{d(\chi)=d}\overline{\chi(z)}\chi(m)=\sum_{b\mid d}\mu(d/b)\varphi(b)\ind_{m\equiv z\bmod b}$.
\end{lemma}
\begin{proof}
For $b\mid l$, characters with $d(\chi)\mid b$ are exactly those induced from all characters modulo $b$, by Definition~\ref{def:conductor}. Both arguments are units. Lemma~\ref{lem:character_orthogonality} therefore gives $\varphi(b)\ind_{m\equiv z\bmod b}$ after summing over these characters. Multiply by $\mu(d/b)$ and sum over $b\mid d$. The multiplier of a character of conductor $f\mid d$ is $\sum_{b:f\mid b\mid d}\mu(d/b)=\ind_{f=d}$ by inclusion and exclusion, which proves the formula.
\end{proof}

\begin{lemma}[Small conductors]\label{lem:small_conductor_error}
For Definition~\ref{def:restricted_character_sums}, $\sum_l 300^{\omega(l)}\max_z|E_l(z)|\ll x\lambda^{-1000}$.
\end{lemma}
\begin{proof}
First sum the absolute values inside the character sum of Definition~\ref{def:restricted_character_sums} without the divisor weight. Replacing each character by its primitive character costs $O(X_*\lambda^2)$, as in Lemma~\ref{lem:unweighted_prime_discrepancy}. For each conductor $d\le Q$ the sum of $1/\varphi(l)$ over its multiples here is $O(\lambda/\varphi(d))$, by the same divisor sum with upper endpoint $X_*<x$. Thus Lemma~\ref{lem:small_conductors} with $N=4H$ gives $O(x\lambda Z\lambda^{-4H})$ for $d\le Z$. The intervals starting at $Z$ up to $Q$ give $O(x\lambda^{8-2H})$ by Lemma~\ref{lem:large_conductors}. Their sum including the replacement error is $O(x\lambda^{-H})$ since $X_*=x^{68/125+o(1)}$ by Lemma~\ref{lem:mass}.

For a pointwise estimate keep the character signs. Apply Lemma~\ref{lem:project} to integers coprime to $l$, since the other terms vanish. For each $b\mid d\mid l$ the sum of $\Lambda(m)g(m/x)$ over the class modulo $b$ is $O_g(x\lambda/b)$ by counting, as $b<x$. The factor $\varphi(b)$ is at most $b$. There are $3^{\omega(l)}$ pairs $(b,d)$ by squarefreeness. Including the principal subtraction $x$ and using $l/\varphi(l)\le2^{\omega(l)}$ gives $\max_z|E_l(z)|\ll x\lambda 6^{\omega(l)}/l$.

Set $e_l':=\max_z|E_l(z)|$ and $m_0:=6\cdot300^2$. The pointwise estimate gives $300^{2\omega(l)}e_l'\ll x\lambda m_0^{\omega(l)}/l$. Summing the ordered factorizations as in Lemma~\ref{lem:weighted_prime_discrepancy} gives $\sum_l300^{2\omega(l)}e_l'\ll x\lambda^{m_0+1}$.
We have
\[
\begin{aligned}
 \sum_l300^{\omega(l)} e_l'
 &\le(\sum_l e_l')^{1/2}(\sum_l300^{2\omega(l)}e_l')^{1/2}\\
 &\ll(x\lambda^{-H})^{1/2}(\sum_l300^{2\omega(l)}e_l')^{1/2}\\
 &\ll(x\lambda^{-H})^{1/2}(x\lambda^{m_0+1})^{1/2}
 \ll x\lambda^{-1000}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from the unweighted sum over conductors.
The third step follows from the bound for the weighted sum with exponent $2\omega(l)$.
The last step follows from $H-m_0-1>2000$.
\end{proof}

\begin{definition}[Large conductor projection]\label{def:projected}
For an arithmetic function $f$ and a class $z$ of Definition~\ref{def:range_large} put
$\mathcal P_l(f;z):=\sum_m f(m)g(m/x)K_l(z;m)$.
Over the indices in Definition~\ref{def:large_modulus_discrepancy} put $\mathcal T(f):=-W_0\sum_{i,q,z}w_i(q,z)\mathcal P_{W_0q}(f;z)/(x\lambda D_x)$.
\end{definition}

\begin{lemma}[Prime powers]\label{lem:powers}
We have $\mathcal R_x(a_*,\theta_*,u^*)=\mathcal T(\Lambda)+o(1)$.
\end{lemma}
\begin{proof}
Replacing the prime sum in Definition~\ref{def:signed} by the sum with $\Lambda$ adds prime powers. Squares in a unit class have at most $2^{\omega(l)}$ possible base classes modulo $l$ by the quadratic equation at each prime. Their total contribution for this class is $O_g(2^{\omega(l)}(1+\sqrt x/l)\lambda)$. For powers of order at least three the bound $O_g(x^{1/3}\lambda^2)$ follows by counting all bases and exponents. The sum of the maxima with weights $300^{\omega(l)}$ is at most $x^{68/125+1/3+o(1)}$ since $600^{\omega(l)}=x^{o(1)}$ uniformly by the argument in Lemma~\ref{lem:ordinary}.

For $\Lambda$, subtracting the progression sum from $x/\varphi(l)$ gives $-E_l(z)-\mathcal P_l(\Lambda;z)$ by Lemma~\ref{lem:character_orthogonality}. By Lemmas~\ref{lem:classes} and~\ref{lem:sizes}, the sum of absolute coefficients at $l$ is $O(300^{\omega(l)})$ and $l\le X_*$. Since $W_0/(\lambda D_x)\ll\lambda^{34}$ by Lemmas~\ref{lem:mass} and~\ref{lem:mass_full}, the prime powers contribute $o(1)$ after normalization. The term in $E_l$ contributes $o(1)$ by Lemma~\ref{lem:small_conductor_error}. The minus sign on the remaining sum gives Definition~\ref{def:projected}.
\end{proof}

\begin{definition}[Exponential sum]\label{def:kloosterman_sum}
Take a squarefree modulus $b\ge2$, integers $h,k$ and $\mathrm e$ as in Definition~\ref{def:character_average}. Set
$S_b(h,k):=\sum_{v\bmod b}^{(v,b)=1}\mathrm e((hv+kv^{-1})/b)$,
where $v^{-1}$ denotes the inverse modulo $b$. Use $\|\cdot\|_{4,b}$ for the fourth norm with counting measure on units modulo $b$.
\end{definition}

\begin{lemma}[Prime fourth moment]\label{lem:prime_fourth_moment}
If $p$ is prime and $p\nmid hk$, then $\sum_{z\bmod p}^{(z,p)=1}|S_p(h,kz)|^4\le3p^3$.
\end{lemma}
\begin{proof}
Sum $|S_p(a,b)|^4$ over all $a,b$ modulo $p$. By additive orthogonality the sum equals $p^2$ times the number of quadruples of nonzero residues $u,v,s,t$ with
$u+v=s+t$ and $u^{-1}+v^{-1}=s^{-1}+t^{-1}$. For sum zero there are $(p-1)^2$ choices. Otherwise the two products $uv,st$ coincide by dividing the common sum by the common reciprocal sum. The two roots of a quadratic are determined as an unordered pair, so there are at most $2(p-1)^2$ choices in this case.

For $a\ne0$, changing $v$ to $a v$ as the summation variable in Definition~\ref{def:kloosterman_sum} gives $S_p(a,b)=S_p(1,ab)$. Thus the sum restricted to $a,b\ne0$ equals $(p-1)\sum_{z\ne0}|S_p(h,kz)|^4$ since multiplication by $hk$ permutes the units. Dividing the upper bound $3p^2(p-1)^2$ by $p-1$ proves the result.
\end{proof}

\begin{lemma}[Squarefree fourth moment]\label{lem:squarefree}
For all $h,k$ and squarefree $b\ge2$, the function of $z$ satisfies $\|S_b(h,kz)\|_{4,b}\le 3^{\omega(b)/4} b^{3/4}(h,k,b)^{1/2}$.
\end{lemma}
\begin{proof}
At a prime $p\mid b$, the additive character has local coefficient equal to the inverse of $b/p$ modulo $p$ by the Chinese remainder theorem. This unit multiplies both $h$ and $k$. The character sum therefore factors over $p$, and the sums of fourth powers also factor since $z$ ranges independently over local units.

If neither frequency vanishes at $p$, Lemma~\ref{lem:prime_fourth_moment} gives the factor $3p^3$. If exactly one vanishes, the sum over nonzero residues is $-1$ since inversion permutes the units. Its fourth moment is $p-1$. If both vanish the moment is $(p-1)^5\le p^5$. Multiplication gives an upper bound $3^{\omega(b)}b^3(h,k,b)^2$, whose fourth root proves the claim.
\end{proof}

\begin{definition}[Two intervals]\label{def:rectangle}
For integer intervals $J,J'\subseteq[1,2x]$ and $b\mid l$, let $V_{b,l}(z)$ count pairs $(m,n)\in J\times J'$ with $(mn,l)=1$ and $mn\equiv z\bmod b$. Use $V_{b,l}^0$ for $V_{b,l}$ minus its mean on units modulo $b$.
\end{definition}

\begin{lemma}[Centered counts]\label{lem:centered}
For Definition~\ref{def:rectangle}, $\|V_{b,l}^0\|_{4,b}\ll_\epsilon x^\epsilon b^{3/4}$, with the centered count zero at $b=1$.
\end{lemma}
\begin{proof}
For $b=1$ there is only one class. For $b\ge2$ first impose coprimality only to $b$. Let $f(v)$ count integers of $J$ in class $v$ modulo $b$ and set $F_h:=b^{-1}\sum_{m\in J}\mathrm e(-hm/b)$, with $-b/2<h\le b/2$. Use $f'$ and $F'_k$ for $J'$. For $h\ne0$, the geometric sum gives $|F_h|\le1/(2|h|)$ since $|\sin(\pi h/b)|\ge 2|h|/b$. The same bound holds for $F'_k$.

By finite Fourier inversion, $\sum_{v\bmod b}^{(v,b)=1} f(v)f'(zv^{-1})$ equals $\sum_{h,k} F_h F'_k S_b(h,kz)$. Terms with either frequency zero are constant on units, so centering removes them. Centering has norm at most two by the triangle inequality and the bound on the mean by the fourth norm with probability measure. Lemma~\ref{lem:squarefree} bounds the resulting fourth norm by a constant times $3^{\omega(b)/4}b^{3/4}$ multiplied by
$\sum_{hk\ne0}(h,k,b)^{1/2}/|hk|$ over these representatives. For each pair bound the numerator by $\sum_{d\mid(h,k,b)}\sqrt d$. The reciprocal sums over multiples of $d$ are $O(\log(2b)/d)$, so the multiplier is $O((\log(2b))^2\sum_{d\ge1}d^{-3/2})$.

To impose coprimality to $l/b$ apply inclusion and exclusion to both variables. Dividing them by divisors $d,d'$ of $l/b$ gives new intervals and permutes $z$ by the inverse of $dd'$ modulo $b$, since $l$ is squarefree. The mean is preserved by the permutation. The triangle inequality costs at most $4^{\omega(l)}$. All divisor and logarithmic factors are $O_\epsilon(x^\epsilon)$ by Lemma~\ref{lem:ordinary}, proving the assertion.
\end{proof}

\begin{lemma}[One interval]\label{lem:one_interval}
For $J$ in Definition~\ref{def:rectangle} and $r\ge1$, $\sum_{m\in J}K_l(z;rm)\ll_\epsilon x^\epsilon$.
\end{lemma}
\begin{proof}
If $(r,l)>1$, all characters vanish. Otherwise apply Lemma~\ref{lem:project} for each $d\mid l$ with $d>Q$. For $b\mid d$, count $m\in J$ in class $zr^{-1}$ modulo $b$ and coprime to $l$. Coprimality to $b$ is automatic. Inclusion and exclusion over $l/b$ gives
$|J|\varphi(l/b)/l+O(2^{\omega(l)})$,
since each divisor $h\mid l/b$ gives one class modulo $bh$. Multiplying by $\varphi(b)$ makes the main term $|J|\varphi(l)/l$, independent of $b$. Its sum with weights $\mu(d/b)$ vanishes since $d>Q>1$. After division by $\varphi(l)$ the errors sum to $O(6^{\omega(l)})$ since $\varphi(b)\le\varphi(l)$ and there are at most $3^{\omega(l)}$ pairs. This proves the bound by the divisor estimate of Lemma~\ref{lem:ordinary}.
\end{proof}

\begin{lemma}[Two intervals]\label{lem:two_interval}
For intervals $J,J^{\prime}$ as in Definition~\ref{def:rectangle} and a real bound $1\le R_0\le l$, we have $\sum_{1\le r\le R_0}|\sum_{m\in J,n\in J'}K_l(z;rmn)|\ll_\epsilon x^\epsilon R_0^{3/4}l^{3/4}$.
\end{lemma}
\begin{proof}
Restrict to $(r,l)=1$ as in Lemma~\ref{lem:one_interval}. Apply Lemma~\ref{lem:project} at each $d>Q$ dividing $l$. The sum for this $d$ is
$\sum_{b\mid d}\mu(d/b)\varphi(b)V_{b,l}(zr^{-1})/\varphi(l)$.
For each $b$ the mean of $\varphi(b)V_{b,l}$ is the number of pairs coprime to $l$. Since $d>1$, these means cancel. We can therefore replace $V_{b,l}$ by $V^0_{b,l}$.

In the sum over $r$, any unit class modulo $b$ occurs at most $1+R_0/b$ times under $r\mapsto zr^{-1}$. In the following sums use $1\le r\le R_0$ coprime to $l$.
We have
\[
\begin{aligned}
\sum_r|V^0_{b,l}(zr^{-1})|
&\le R_0^{3/4}(1+R_0/b)^{1/4}\|V^0_{b,l}\|_{4,b}\\
&\ll_\epsilon x^\epsilon R_0^{3/4}(b^3+R_0 b^2)^{1/4}
\ll x^\epsilon R_0^{3/4}l^{3/4}.
\end{aligned}
\]
The first step follows from H\"older's inequality and the multiplicity bound.
The second step follows from Lemma~\ref{lem:centered}.
The last step follows from $b,R_0\le l$.

The factors $\varphi(b)/\varphi(l)$ are at most one. Summing over at most $3^{\omega(l)}$ pairs gives the claim by starting with $\epsilon/2$ in the bound above.
\end{proof}

\begin{definition}[Four factors]\label{def:four_factor_expansion}
Set $Y:=\sqrt{2x}$ and $\mu_Y(m):=\mu(m)\ind_{m\le Y}$. Use the two lists of factors $(\mu_Y,\log)$ and $(\mu_Y,\mu_Y,\mathbf 1,\log)$ with coefficients $2,-1$, respectively. Call a variable unrestricted if its factor is $\mathbf 1$ or $\log$.
\end{definition}

\begin{lemma}[Convolution identity]\label{lem:four_factor_identity}
On integers $m\le2x$, $\Lambda=2\mu_Y*\log-\mu_Y*\mu_Y*\mathbf 1*\log$.
\end{lemma}
\begin{proof}
With $\epsilon_1(m):=\ind_{m=1}$, inclusion and exclusion gives $\epsilon_1-\mu_Y*\mathbf 1=0$ on $m\le Y$. The convolution of two copies of the difference therefore vanishes on $m\le Y^2$, as does its convolution with $\Lambda$. Expanding this last convolution gives
$\Lambda-2\mu_Y*\mathbf 1*\Lambda+\mu_Y*\mu_Y*\mathbf 1*\mathbf 1*\Lambda$.
Use $\mathbf 1*\Lambda=\log$ from Lemma~\ref{lem:mangoldt_decomposition} and $Y^2=2x$ from Definition~\ref{def:four_factor_expansion} to get the result.
\end{proof}

\begin{definition}[Smooth partition]\label{def:partition_smooth}
Fix a smooth nonincreasing $\eta$ on $[0,\infty)$ equal to one on $[0,1]$ and zero on $[2,\infty)$. Set $\psi(t):=\eta(t/2)-\eta(t)$. For $M=1,2,4,\ldots$ give each unrestricted variable $m$ the factor $\psi(m/M)+\ind_{M=m=1}$.
\end{definition}

\begin{definition}[Boxes]\label{def:boxes}
In Definition~\ref{def:four_factor_expansion} use Definition~\ref{def:partition_smooth} for unrestricted variables. Use $[M,2M)$ for the other variables, still imposing $m\le Y$. Use boxes with nonempty intervals and $x/64<\prod M<2x$. Use $f_{\mathcal B}$ for the convolution of the restricted factors in a box $\mathcal B$.
\end{definition}

\begin{definition}[Retained boxes]\label{def:retained}
Retain a box if each unrestricted variable has $M\le x^{545/1000}$ and, when there are two, their two lower endpoints have product at most $x^{937/1000}$. Let $f_*$ be the sum of $f_{\mathcal B}$ over the retained boxes with the respective coefficients of Definition~\ref{def:four_factor_expansion}.
\end{definition}

\begin{lemma}[Separation of the factors]\label{lem:separate}
In $\mathcal P_l(f_{\mathcal B};z)$ one or two unrestricted variables admit partial summation to interval sums of $K_l$, with total absolute multiplier $O_g(\lambda)$ per variable.
\end{lemma}
\begin{proof}
Fix the remaining variables with product $r$. For one unrestricted variable $m$ first take the smooth factor in Definition~\ref{def:partition_smooth}. The weight is $g(rm/x)\psi(m/M)$ times one or $\log m$. Its supremum and the integral of the absolute derivative on the interval are $O_g(\lambda)$ since the argument of $g$ lies between zero and $128$ and $\psi$ has bounded variation. Indeed the upper endpoints have product at most $64\prod M<128x$ by Definition~\ref{def:boxes}. Writing the weight as its value at the upper endpoint minus the integral of its derivative expresses the weighted sum using partial interval sums.

For two variables let their lower endpoints be $M,N$. On the rectangle rescale the variables to $m/M,n/N$ in $[1,4]$. The weight with both smooth factors, its two first derivatives and its mixed derivative in these coordinates are $O_g(\lambda^2)$ since $rMN/x\le128$ and each logarithm and its first derivative are $O(\lambda)$. Apply the same integral decomposition in both variables. The terms are the upper corner value, two edge integrals and a double integral with the mixed derivative, each multiplying an interval or rectangle sum. To use the sum over $r$ in Lemma~\ref{lem:two_interval}, first take absolute values of the weights and bound them uniformly inside these integrals. The partial rectangles then depend only on the integration variables and the original intervals, so the sum of absolute rectangle sums over $r$ is taken before integration. Each extra term at $m=M=1$ restricts one interval to a singleton. Applying the one-variable estimate or taking both singletons gives the stated costs in these cases too.
\end{proof}

\begin{lemma}[Removed boxes]\label{lem:removed}
For each box omitted by Definition~\ref{def:retained}, $\mathcal T(f_{\mathcal B})\ll x^{-3/4000+o(1)}$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:classes} and~\ref{lem:mass_full} the sum of absolute coefficients per modulus and the factor $W_0/(\lambda D_x)$ are $x^{o(1)}$. There are at most $X_*=x^{68/125+o(1)}$ moduli in Definition~\ref{def:projected}. The number of ways to express $r\le2x$ as a product of at most four factors is $O_\epsilon(x^\epsilon)$. Indeed for each prime power $p^j$ the number of allocations to four variables is $\binom{j+3}3\le4^j$. For large $p$ this is at most $p^{\epsilon j}$, and at each of the finitely many smaller primes the polynomial in $j$ is $O_{p,\epsilon}(p^{\epsilon j})$. Products of the individual coefficient bounds cost at most $O(\lambda^4)$.

If an unrestricted variable has $M>x^{545/1000}$, the remaining product is at most $2x/M$ on the support of $g$. Lemmas~\ref{lem:one_interval} and~\ref{lem:separate} give an upper bound $x^{455/1000+o(1)}$ for each projection. Summing over the moduli and dividing by $x$ gives $x^{-1/1000+o(1)}$.

Otherwise two unrestricted variables have $MN>x^{937/1000}$. The remaining product is at most $R_0:=2x^{63/1000}$, which is less than $l$ since $l>Q$. The multiplicity bound and Lemmas~\ref{lem:separate} and~\ref{lem:two_interval} give $|\mathcal P_l(f_{\mathcal B};z)|\le x^{o(1)}R_0^{3/4} l^{3/4}$ uniformly in $z$.
We have
\[
|\mathcal T(f_{\mathcal B})|
\le x^{-1+o(1)}R_0^{3/4}X_*^{7/4}
=x^{-3/4000+o(1)}.
\]
The first step follows from summing the projection bounds with the absolute coefficients and normalization above.
The last step follows from $-1+3\cdot63/4000+7\cdot544/4000=-3/4000$.

The first case gives the stronger saving, proving the result for both cases.
\end{proof}

\begin{lemma}[Sizes in the retained boxes]\label{lem:balanced}
The variables of every retained box split into two groups each with product of lower endpoints between $(x/64)^{1/3}$ and $(2x)^{2/3}$ for all large $x$.
\end{lemma}
\begin{proof}
Let $L_0:=\prod M$. Each $M$ is at most $\max(\sqrt{2x},x^{545/1000})$ by Definitions~\ref{def:boxes} and~\ref{def:retained}. This is smaller than $L_0^{2/3}$ for large $x$ since $L_0>x/64$. If one $M$ is at least $L_0^{1/3}$ use that variable alone. Otherwise multiply the lower endpoints in order until the product first reaches $L_0^{1/3}$. The preceding product and the last factor are each smaller than $L_0^{1/3}$. In both cases the chosen product is between $L_0^{1/3}$ and $L_0^{2/3}$, so the complementary product is in that range as well. The bounds for $L_0$ give the claim.
\end{proof}

\begin{lemma}[Factors of a large conductor]\label{lem:large_split}
For a nonzero coefficient in $\mathcal T(f_*)$, every $d=d(\chi)>Q$ in $K_{W_0q}$ has $d=d_1d_2$ with $d_1\le x^{34/125}$ and $d_2\le W_0x^{29/100}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sizes} there is $b\mid q$ with $b\le x^{34/125}$ and $q/b\le x^{29/100}$. Put $d_1:=(d,b)$ and $d_2:=d/d_1$. The conductor divides $W_0q$ by Definition~\ref{def:conductor}, so $d_2\mid W_0q/b$. These divisibilities give the bounds.
\end{proof}

\begin{theorem}[Reduction to the retained boxes]\label{thm:balanced}
For each fixed admissible tuple of Definition~\ref{def:shifts}, $\mathcal R_x(a_*,\theta_*,u^*)=\mathcal T(f_*)+o(1)$. In this last sum the products and conductors satisfy Lemmas~\ref{lem:balanced} and~\ref{lem:large_split}.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:powers} the left side is $\mathcal T(\Lambda)+o(1)$. Lemma~\ref{lem:four_factor_identity} applies on the support of $g(m/x)$. The smooth factors at an integer $m\ge1$ sum over $M$ to $1-\eta(m)$ by telescoping. The extra term restores $\eta(m)=\ind_{m=1}$. Every box contributing to a product in $(x,2x)$ has $\prod M<2x$ and $64\prod M>x$ since there are at most two factors of each kind. Thus Definitions~\ref{def:four_factor_expansion} and~\ref{def:boxes} give a sum of $O(\lambda^4)$ projected convolutions by linearity. The omitted ones contribute $O(\lambda^4 x^{-3/4000+o(1)})=o(1)$ by Lemma~\ref{lem:removed}. What remains is precisely $\mathcal T(f_*)$. The two size claims follow from Lemmas~\ref{lem:balanced} and~\ref{lem:large_split} on this remaining sum.
\end{proof}

\subsection{A bound using three factors of the modulus}

\begin{definition}[Size convention]\label{def:uniform}
An upper bound $U x^{o(1)}$ means $O_\epsilon(U x^\epsilon)$ for every fixed $\epsilon>0$, uniformly in the specified parameters. All moduli, interval lengths and frequencies below have at most polynomial size in $x$. Use $\widehat f(t):=\int_{\mathbb R} f(u)\mathrm e(-tu)\d u$ on the real line.
\end{definition}

\begin{lemma}[Completion]\label{lem:poisson}
For smooth compactly supported $f$, integers $v,b$ with $b\ge1$ and $M>0$, $\sum_{n\equiv v\bmod b}f(n/M)=(M/b)\sum_{k\in\mathbb Z}\widehat f(kM/b)\mathrm e(kv/b)$.
\end{lemma}
\begin{proof}
The smooth periodic function $\sum_{j\in\mathbb Z}f(b(j+u)/M)$ has period one. Integrating against $\mathrm e(-ku)$ over one period and substituting $t=b(j+u)/M$ gives $(M/b)\widehat f(kM/b)$. The Fourier series converges absolutely by two integrations by parts. Evaluating it at $u=v/b$ gives the identity.
\end{proof}

\begin{definition}[Three factors]\label{def:three}
Take positive integers $D_j$ and $C_j\mid D_j$ for $1\le j\le3$. Let $D_0:=D_1D_2D_3$ and $C:=C_1C_2C_3$. Assume $C$ squarefree. For any $M\ge1$ put $K_0:=D_0/M$ and $J_0:=\prod_{j=1}^3(1+D_j/K_0)^{1/4}$.
\end{definition}

\begin{lemma}[Fourth norm on an interval]\label{lem:interval_fourth}
If $c\ge2$ is squarefree, $(A B,c)=1$ and $T>0$, then $\sum_{1\le k\le T}|S_c(A,Bk)|^4\le4^{\omega(c)}(1+T/c)c^3$.
\end{lemma}
\begin{proof}
For each prime factor $p$ the contribution of unit frequencies to a period is at most $3p^3$ by Lemma~\ref{lem:prime_fourth_moment}. The frequency zero contributes one since the first argument is a unit. Multiplication over the prime factors as in Lemma~\ref{lem:squarefree} gives at most $4^{\omega(c)}c^3$ per period. Cover the integers from 1 to $T$ by at most $1+T/c$ periods. This proves the estimate, also valid at $c=1$ with the convention $S_1=1$.
\end{proof}

\begin{definition}[Completed modulus]\label{def:completed}
For $D\mid D_0$ squarefree and $A$ integral put $G_0:=(A,D)$, $C:=D/G_0$. Use Definition~\ref{def:three} with any choice of $C_j$ having this product. For the sum $S_D$ of Definition~\ref{def:kloosterman_sum} put $S_1:=1$.
\end{definition}

\begin{lemma}[Nonzero frequencies]\label{lem:nonzero}
For Definition~\ref{def:completed} and $K\ge D/M$, $\sum_{0<|k|\le K}|S_D(A,k)|\le x^{o(1)}K\sqrt{D_0}J_0$.
\end{lemma}
\begin{proof}
On $G_0$ the first argument is zero. By the Chinese remainder theorem the absolute local factors are $p-1$ for primes dividing $k$ and one otherwise. Their product is at most $\sum_{h\mid(G_0,k)}h$. On $C$ the first argument is a unit. After writing $k=\pm h t$ with $h\mid G_0$, the three factors on $C_j$ have the form $S_{C_j}(a_j,b_j t)$ for units $a_j,b_j$ since $(h,C)=1$.

Fix $h$ and the sign. Put $T:=K/h$ and let $V$ be the sum over $1\le t\le T$ of the product of the three absolute values.
We have
\[
\begin{aligned}
V
&\le T^{1/4}\prod_{j=1}^3(\sum_{1\le t\le T}|S_{C_j}(a_j,b_jt)|^4)^{1/4}\\
&\le x^{o(1)} T\sqrt C\prod_{j=1}^3(1+C_j/T)^{1/4}.
\end{aligned}
\]
The first step follows from H\"older's inequality with the fourth factor one.
The last step follows from Lemma~\ref{lem:interval_fourth}, since $4^{\omega(C)}=x^{o(1)}$ by the divisor estimate of Lemma~\ref{lem:ordinary}.

Put $E:=D_0/C$. Since $h\le G_0$ and $K\ge D/M$, we have $T\ge C/M=K_0/E$. For each $j$ the integer $D_j/C_j$ divides $E$. Thus $E C_j/D_j\ge1$ and
$1+C_j/T\le (E C_j/D_j)(1+D_j/K_0)$.
The product of the three multipliers $E C_j/D_j$ equals $E^2$. It follows that $hV\le x^{o(1)}K\sqrt{CE}J_0$. Summing this over the two signs and the $2^{\omega(G_0)}$ divisors $h$ proves the result since $CE=D_0$.
\end{proof}

\begin{definition}[Smooth weights]\label{def:compact}
Let $f$ vary with the parameters of Definition~\ref{def:completed}. Require $f$ smooth with support in a fixed compact interval and $\|f^{(j)}\|_\infty\le x^{o(1)}$ for each fixed integer $j\ge0$.
\end{definition}

\begin{lemma}[Inverse sum]\label{lem:inverse}
For $f$ as in Definition~\ref{def:compact}, $|\sum_{(m,D)=1} f(m/M)\mathrm e(A m^{-1}/D)|\le x^{o(1)}(M/C+\sqrt{D_0}J_0)$.
\end{lemma}
\begin{proof}
Here $m^{-1}$ is taken modulo $D$. Apply Lemma~\ref{lem:poisson} to each unit class and sum with its phase. The result is $(M/D)\sum_k\widehat f(kM/D)S_D(A,k)$ by inversion of the unit variable. At zero the sum $S_D(A,0)$ has absolute value at most $G_0$, by summing over the primes as in Lemma~\ref{lem:nonzero}. This gives the term $x^{o(1)}M/C$.

Integration by parts gives $|\widehat f(t)|\le x^{o(1)}(1+|t|)^{-3}$. Apply Lemma~\ref{lem:nonzero} up to $D/M$ and then up to $2^jD/M$ for successive ranges $2^{j-1}D/M<|k|\le2^j D/M$, $j\ge1$. After the factor $M/D$ the respective bounds are $x^{o(1)}\sqrt{D_0}J_0$ and $x^{o(1)}2^{-2j}\sqrt{D_0}J_0$. The estimate of Lemma~\ref{lem:nonzero} is uniform in $K$ since only divisors of $D$ enter its implicit constant. Summing the geometric series proves the claim.
\end{proof}

\begin{definition}[Dyadic ranges]\label{def:dyadic}
Take a box of Definition~\ref{def:retained} containing an unrestricted variable $n$ at scale $N>x^{497/1000}$. Set $M:=x/N$. Use $\xi_m$ for the convolution coefficient of the other variables, with product $m$. Use $w(n)$ for the factor $1$ or $\log n$ before the partition.
\end{definition}

\begin{definition}[Weights for completion]\label{def:transforms}
For $u>0$ let $\Psi(u,v):=\psi(v)w(Nv)g(uv)$ on $v>0$ and zero on $v\le0$. Put $\Psi(u,v):=0$ also for $u\le0$. Define $\Phi(u,t):=\int_{\mathbb R} \Psi(u,v)\mathrm e(-tv)\d v$.
\end{definition}

\begin{lemma}[Transformed weights]\label{lem:transforms}
We have $|\xi_m|\le x^{o(1)}$ for $m\le2x$. For fixed integers $j,k\ge0$, $|\partial_u^j\Phi(u,t)|\ll_{j,k}\lambda (1+|t|)^{-k}$ and $\Phi$ vanishes unless $1/4\le u\le2$.
\end{lemma}
\begin{proof}
The multiplicity bound of Lemma~\ref{lem:removed} controls the number of factorizations of $m$, with each factor bounded by $O(\lambda)$ by Definitions~\ref{def:four_factor_expansion} and~\ref{def:partition_smooth}. For the transform in Definition~\ref{def:transforms}, we have $1\le v\le4$ and $1<uv<2$ on the nonzero set. Every fixed mixed derivative there is $O_{j,k}(\lambda)$ by smoothness and the bounds for the logarithm on the scaled interval. Differentiating under the integral gives the bound for $|t|\le1$. Integrating by parts $k$ times gives the bound for $|t|>1$.
\end{proof}

\begin{definition}[Index of a Fourier term]\label{def:fourier_index}
Fix $\epsilon>0$. For $l$ in Definition~\ref{def:range_large} with $l>Q$, use $d\mid l$ with $d>Q$, $b\mid d$, $t\mid l/b$ and $0<|\kappa|\le x^\epsilon bt/N$. Set $\nu:=(d,b,t,\kappa)$ and $c_\nu:=b/(b,\kappa)$. For a unit $z$ let $\zeta_\nu(z):=\kappa z t^{-1}/b$ modulo one, using the inverse modulo $b$.
\end{definition}

\begin{definition}[One Fourier term]\label{def:fourier_term}
In Definition~\ref{def:fourier_index} set $w_\nu:=\mu(d/b)\mu(t)\varphi(b)N/(\varphi(l)bt)$. For $(m,l)=1$ set $T_\nu(m;z,l):=w_\nu\Phi(m/M,\kappa N/(bt))\mathrm e(\zeta_\nu(z)m^{-1})$ with the inverse modulo $l$. Set $T_\nu:=0$ otherwise.
\end{definition}

\begin{lemma}[Expansion of the projection]\label{lem:long_expand}
For any $A>0$, $\sum_n \Psi(m/M,n/N)K_l(z;mn)=\sum_\nu T_\nu(m;z,l)+O_{\epsilon,A}(x^{-A})$ uniformly in $m\ge1$.
\end{lemma}
\begin{proof}
For $(m,l)>1$ both sides vanish before the error term by Definitions~\ref{def:restricted_character_sums} and~\ref{def:fourier_term}. For $(m,l)=1$ use Lemma~\ref{lem:project} on the units. At each $b\mid d$ impose the remaining coprimality to $l/b$ by inclusion and exclusion with divisor $t$. Writing $n=tn'$ leaves $n'\equiv z(tm)^{-1}\bmod b$ since $(t,b)=1$. Applying Lemma~\ref{lem:poisson} at scale $N/t$ gives the stated terms before the restriction on $\kappa$.

At $\kappa=0$, summing $\mu(t)/t$ over $t\mid l/b$ gives $\varphi(l/b)/(l/b)$. The product with $\varphi(b)N/(\varphi(l)b)$ equals $N/l$ by squarefreeness. Hence the sum over $b\mid d$ vanishes by $\sum_{b\mid d}\mu(d/b)=0$. For the discarded frequencies Lemma~\ref{lem:transforms} gives a bound $O_k(\lambda(1+bt/N)x^{-\epsilon(k-1)})$ for the sum of the absolute transforms, by comparison with an integral. The prefactors and number of divisors have polynomial growth, so taking $k$ large enough proves the error estimate.
\end{proof}

\begin{definition}[Splitting the moduli]\label{def:modulus_split}
For each $l=W_0q$ occurring in $\mathcal T(f_{\mathcal B})$ choose $l=r v$ with $v\le r\le W_0 x^{29/100}$. Group by $Z_0\le l<2Z_0$, $U\le r<2U$ for powers of two $Z_0,U$. Put $V:=Z_0/U$ and $H_0:=Z_0/N$.
\end{definition}

\begin{lemma}[Ranges and multiplicities]\label{lem:modulus_split_ranges}
Definition~\ref{def:modulus_split} is possible, with $U\ge\sqrt{Z_0}/2$ and $V/2<v<2V$. Each $l$ has at most $H_0 x^{\epsilon+o(1)}$ indices $\nu$, with $|w_\nu|\le x^{o(1)}/(H_0t)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sizes}, $l=b(W_0q/b)$ with $b\le x^{34/125}$ and $W_0q/b\le W_0x^{29/100}$. Use the larger factor for $r$. Then $2U>r\ge\sqrt l\ge\sqrt{Z_0}$, and dividing the bounds for $l$ by those for $r$ gives the stated range for $v$. At each triple $(d,b,t)$ in Definition~\ref{def:fourier_index} there are at most $2x^\epsilon bt/N\le4x^\epsilon H_0$ nonzero frequencies. There are at most $8^{\omega(l)}=x^{o(1)}$ triples. The weight bound follows from $\varphi(b)\le b$ and $l/\varphi(l)\le2^{\omega(l)}$.
\end{proof}

\begin{definition}[Two terms at a fixed factor]\label{def:pair_term}
Take $l_i=r v_i$ from the same group with the same $r$, units $z_i$ and indices $\nu_i$ as in Definition~\ref{def:fourier_index} for $i=1,2$. Set $g_0':=(v_1,v_2)$, $D:=[l_1,l_2]$ and $A/D:=\zeta_{\nu_1}(z_1)-\zeta_{\nu_2}(z_2)$ modulo one. Put $C:=D/(A,D)$.
\end{definition}

\begin{lemma}[Reduced denominator]\label{lem:reduced_denominator}
For Definition~\ref{def:pair_term}, $1/(t_1t_2 C)\le 2x^\epsilon U g_0'/N$.
\end{lemma}
\begin{proof}
Each individual phase has reduced denominator $c_i:=c_{\nu_i}$ since $z_i,t_i$ are invertible modulo $b_i$. By Definition~\ref{def:fourier_index},
$c_i\ge b_i/|\kappa_i|\ge N/(x^\epsilon t_i)$.
A prime dividing only one of $c_1,c_2$ divides $C$, as seen by subtraction over the least common multiple. Both are squarefree and $(c_1,c_2)\mid (l_1,l_2)=r g_0'$. Hence $C\ge c_1 c_2/(r g_0')^2$. This gives $1/(t_1t_2 C)\le (x^\epsilon r g_0'/N)^2$. The left side is also at most one. Taking the geometric mean and using $r<2U$ proves the claim.
\end{proof}

\begin{definition}[Second moment factor]\label{def:second_weight}
Put $J_*:=(1+M/V^2)^{1/4}(1+M/Z_0)^{1/2}$ in a group of Definition~\ref{def:modulus_split}.
\end{definition}

\begin{lemma}[Pair estimate]\label{lem:pair_estimate}
For two Fourier terms with the common factor $r$ of Definition~\ref{def:pair_term} we have $|\sum_m T_{\nu_1}(m;z_1,l_1)\overline{T_{\nu_2}(m;z_2,l_2)}|\le H_0^{-2}x^{o(1)}(2x^\epsilon M U g_0'/N+\sqrt U V J_*)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse} to the product of the first transform with the conjugate of the second as a function of $m/M$. The derivative and support hypotheses hold uniformly by Lemma~\ref{lem:transforms}. Take $(D_1,D_2,D_3)=(r,v_1,v_2)$. Their product is divisible by $D$ since $D=r v_1v_2/g_0'$. Each prime of $C$ can be assigned to one $D_j$ containing it, giving the $C_j$ of Definition~\ref{def:completed}. The phase on $(m,D)=1$ is $\mathrm e(A m^{-1}/D)$ by reduction of the inverse to the two moduli. We have $D_0\asymp U V^2$ by Lemma~\ref{lem:modulus_split_ranges}. Dividing $D_0$ by one factor at a time gives products comparable to $V^2,Z_0,Z_0$, respectively. Thus $J_0\ll J_*$ by Definition~\ref{def:three}.

The weight product is bounded by $x^{o(1)}/(H_0^2t_1t_2)$ by Lemma~\ref{lem:modulus_split_ranges}. Lemma~\ref{lem:reduced_denominator} bounds the resulting zero frequency by $H_0^{-2}x^{o(1)} 2x^\epsilon M U g_0'/N$. Dropping $1/(t_1t_2)\le1$ on the nonzero frequencies gives the remaining term by Lemma~\ref{lem:inverse}.
\end{proof}

\begin{definition}[A group of moduli]\label{def:group}
For one group of Definition~\ref{def:modulus_split} fix a unit $z_l$ modulo each $l$ and any complex $\eta_l$ of modulus at most one. Put $B_r(m):=\sum_{v:rv\ {\rm in\ the\ group}}\eta_{rv}\sum_\nu T_\nu(m;z_{rv},rv)$.
\end{definition}

\begin{lemma}[Second moment]\label{lem:group_second_moment}
For all choices of classes and coefficients in Definition~\ref{def:group}, we have $\sum_{r,m}|B_r(m)|^2\le x^{3\epsilon+o(1)}UV^2(MU/N+\sqrt U V J_*)$.
\end{lemma}
\begin{proof}
Expand the square for fixed $r$. For each $(v_1,v_2)$ there are at most $H_0^2x^{2\epsilon+o(1)}$ pairs of indices by Lemma~\ref{lem:modulus_split_ranges}, cancelling $H_0^{-2}$ in Lemma~\ref{lem:pair_estimate}. Also
$\sum_{v_1,v_2\le2V}(v_1,v_2)\le\sum_{d\le2V}d\lfloor2V/d\rfloor^2\ll V^2\log(2+2V)$,
since the sum of the common divisors dominates the greatest one. The coefficients $\eta_l$ cost at most one. Thus the first term of the pair bound contributes at most $x^{3\epsilon+o(1)}V^2 MU/N$ per $r$ and the second contributes at most $x^{2\epsilon+o(1)}V^2\sqrt U V J_*$. Summing over $O(U)$ values of $r$ proves the bound.
\end{proof}

\begin{lemma}[Two savings]\label{lem:savings}
In each group of Definition~\ref{def:modulus_split} at a scale $N$ of Definition~\ref{def:dyadic}, $H_0^2 U/N\le x^{-113/1000+o(1)}$ and $H_0^2\sqrt U VJ_*/M\le x^{-1/1000+o(1)}$.
\end{lemma}
\begin{proof}
Use $Z_0\le X_*=x^{544/1000+o(1)}$, $U\le x^{290/1000+o(1)}$ and $N>x^{497/1000}$. By Definition~\ref{def:modulus_split}, $H_0^2U/N=Z_0^2U/N^3$. Its exponent is at most $(1088+290-1491)/1000+o(1)$, so $H_0^2U/N\le x^{-113/1000+o(1)}$.

For the other term, substitute $V=Z_0/U$ in Definition~\ref{def:second_weight}. Then $J_*/\sqrt U=(U^{-2}+M/Z_0^2)^{1/4}(1+M/Z_0)^{1/2}$. Also $H_0^2UV/M=Z_0^3/(xN)$ since $MN=x$. For the final exponent use $M<x^{503/1000}$. Hence $Z_0+M\le x^{544/1000+o(1)}$.
We have
\[
\begin{aligned}
\frac{H_0^2\sqrt U V J_*}{M}
&=\frac{Z_0^3}{xN}(U^{-2}+M/Z_0^2)^{1/4}(1+M/Z_0)^{1/2}\\
&\ll\frac{Z_0^{11/4}}{xN}(1+M/Z_0)^{3/4}\\
&=\frac{Z_0^2(Z_0+M)^{3/4}}{xN}\\
&\le x^{(2\cdot544+3\cdot544/4-1000-497)/1000+o(1)}
=x^{-1/1000+o(1)}.
\end{aligned}
\]
The first step follows from the two factor evaluations.
The second step follows from $U^{-2}\le4/Z_0$ by Lemma~\ref{lem:modulus_split_ranges}.
The third step follows from simple algebra.
The fourth step follows from inserting the bounds for $Z_0$, $Z_0+M$ and $N$.
The last step follows from simple algebra.
\end{proof}

\begin{lemma}[Long variable bound]\label{lem:long_variable_bound}
For every box of Definition~\ref{def:dyadic}, $\mathcal T(f_{\mathcal B})\ll x^{-1/2000+o(1)}$.
\end{lemma}
\begin{proof}
In each group choose $z_l$ maximizing $|\mathcal P_l(f_{\mathcal B};z_l)|$ and $\eta_l$ of modulus one making the rotated value nonnegative real. Let $T_0$ be the sum of these absolute values. Since $N>1$, Definition~\ref{def:partition_smooth} has no singleton in this variable. By Lemma~\ref{lem:long_expand} the sum $T_0$ equals $\sum_{r,m}\xi_m B_r(m)+O(x^{-2})$. Indeed the terms with $(m,l)>1$ vanish and we can take $A=6$ in that lemma by the polynomial count of moduli and $m\le2x$. The support in Lemma~\ref{lem:transforms} leaves $O(UM)$ pairs $(r,m)$.
We have
\[
\begin{aligned}
|\sum_{r,m}\xi_m B_r(m)|^2
&\le(\sum_{r,m}|\xi_m|^2)\sum_{r,m}|B_r(m)|^2\\
&\le x^{o(1)} U M\sum_{r,m}|B_r(m)|^2\\
&\le x^{2+3\epsilon+o(1)}H_0^2(U/N+\sqrt U VJ_*/M)\\
&\le x^{2-1/1000+3\epsilon+o(1)}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from the coefficient bound in Lemma~\ref{lem:transforms}.
The third step follows from Lemma~\ref{lem:group_second_moment} since $UVM=Z_0M=xH_0$.
The last step follows from Lemma~\ref{lem:savings}.

Take square roots. By Lemmas~\ref{lem:classes} and~\ref{lem:mass_full}, passing to Definition~\ref{def:projected} costs at most $x^{-1+o(1)}$ times the sum of the $T_0$ over $O(\lambda^2)$ groups. Since $\epsilon>0$ was arbitrary, Definition~\ref{def:uniform} gives the stated bound.
\end{proof}

\begin{definition}[Remaining four factors]\label{def:remaining_four_factor_boxes}
Let $f_{**}$ be minus the sum of $f_{\mathcal B}$ over the four-factor boxes of Definition~\ref{def:retained} with both unrestricted scales at most $x^{497/1000}$.
\end{definition}

\begin{theorem}[Four factors]\label{thm:four_only}
For every tuple of Definition~\ref{def:shifts}, $\mathcal R_x(a_*,\theta_*,u^*)=\mathcal T(f_{**})+o(1)$. The product of the two unrestricted scales in $f_{**}$ is at most $x^{937/1000}$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:balanced}. Every retained two-factor box has unrestricted scale $N>x/(64\sqrt{2x})$ by Definition~\ref{def:boxes}, since the other lower endpoint is at most $\sqrt{2x}$. This exceeds $x^{497/1000}$ for all sufficiently large $x$. Hence every two-factor box and every four-factor box discarded in Definition~\ref{def:remaining_four_factor_boxes} satisfy Lemma~\ref{lem:long_variable_bound}. There are $O(\lambda^4)$ boxes, so their total contribution tends to zero. The sign of the remaining terms is negative by Definition~\ref{def:four_factor_expansion}, giving the asserted identity by linearity. The product bound follows from Definition~\ref{def:retained}.
\end{proof}

\subsection{Completion in the two unrestricted variables}

\begin{definition}[One conductor]\label{def:fixed_conductor_projection}
For $d\mid l$ with $d>Q$ use Definition~\ref{def:restricted_character_sums}, restricting $K_l$ to $d(\chi)=d$, and denote the result by $K_{l,d}$. For $(mz,l)=1$ and integers $h,k$ set
$U_{l,d}(h,k;m,z):=\sum_{v,w\bmod l}K_{l,d}(z;mvw)\mathrm e((hv+kw)/l)$.
\end{definition}

\begin{definition}[Local sums]\label{def:prime_local}
For $p\mid l$ let $\rho_p$ be the inverse of $l/p$ modulo $p$. Set $R_p(h):=\sum_{v\bmod p}^{(v,p)=1}\mathrm e(\rho_phv/p)$. On units $y$ modulo $p$ put $A_p(y):=S_p(1,\rho_p^2 y)-1/(p-1)$. For composite $c\mid l$ put $A_c(y):=\prod_{p\mid c} A_p(y)$, with $A_1=1$.
\end{definition}

\begin{lemma}[Local factorization]\label{lem:prime_local}
The sum $U_{l,d}$ vanishes if $(hk,d)>1$. Otherwise it equals $A_d(hkzm^{-1})\prod_{p\mid l/d}R_p(h)R_p(k)/(p-1)$, with the division taken locally.
\end{lemma}
\begin{proof}
By Definition~\ref{def:conductor} and Lemma~\ref{lem:character_orthogonality}, at a prime $p\mid d$ the factor of $K_{l,d}(z;mvw)$ on units is $\ind_{mvw\equiv z\bmod p}-1/(p-1)$. At each $p\mid l/d$ it is $1/(p-1)$. Nonunits contribute zero. The Chinese remainder theorem splits the additive character with multipliers $\rho_p$ from Definition~\ref{def:prime_local}. Thus each $p\mid l/d$ gives the indicated product of two sums divided by $p-1$.

At $p\mid d$ the local factor after summation is
$S_p(\rho_p h,\rho_p kzm^{-1})-R_p(h)R_p(k)/(p-1)$
by eliminating $w$ from the congruence in the first term. If $p\mid h$, summing first over $v$ in the original local expression gives zero for each unit $w$. Interchanging $v,w$ gives zero for $p\mid k$. Otherwise $R_p(h)=R_p(k)=-1$ by additive orthogonality. Changing the summation variable to $\rho_p h v$ in Definition~\ref{def:kloosterman_sum} gives $A_p(hkzm^{-1})$, proving the formula.
\end{proof}

\begin{lemma}[Two bounds for the local factors]\label{lem:local_two}
We have $\sum_{y\bmod c}^{(y,c)=1}|A_c(y)|^4\le32^{\omega(c)}c^3$. The absolute product over $p\mid l/d$ in Lemma~\ref{lem:prime_local} is at most $\sum_{f\mid(h,k,l/d)} f$.
\end{lemma}
\begin{proof}
At $p\mid c$ use $|a-b|^4\le8(|a|^4+|b|^4)$. Lemma~\ref{lem:prime_fourth_moment} with frequencies $1,\rho_p^2$ gives the local fourth moment at most $8(3p^3+(p-1)^{-3})\le32p^3$. Multiply over $p\mid c$ using the Chinese remainder theorem, with the empty product giving one. For $p\mid l/d$ the sum $R_p(h)$ equals $p-1$ when $p\mid h$ and $-1$ otherwise. The absolute local factor is at most one unless $p\mid(h,k)$, when it is $p-1$. Their product is at most $(h,k,l/d)$, a summand of the stated bound.
\end{proof}

\begin{definition}[Fractions]\label{def:fractions}
For $c\mid l$ let $M',H',J'\ge1$ be of polynomial size and set $T':=M'H'J'$. Let $B_c(y)$ count positive triples $m\le M'$, $h\le H'$, $k\le J'$ with $(mhk,c)=1$ and $hk\equiv my\bmod c$. Sum over units $y\bmod c$.
\end{definition}

\begin{lemma}[Equal fractions]\label{lem:fractions}
In Definition~\ref{def:fractions}, $\sum_y B_c(y)^2\le x^{o(1)}T'(1+T'/c)$.
\end{lemma}
\begin{proof}
A counted pair gives $a:=h_1k_1m_2$ and $b:=h_2k_2m_1$ in $[1,T']$ with $a\equiv b\bmod c$. There are at most $T'(1+T'/c)$ such pairs $(a,b)$. Each has $x^{o(1)}$ ordered factorizations by Lemma~\ref{lem:removed}. These recover the six variables and $y$ since $(m_1,c)=1$. Thus $\sum_y B_c(y)^2\le x^{o(1)}T'(1+T'/c)$.
\end{proof}

\begin{definition}[Split conductor]\label{def:conductor_split}
Fix $c_1c_2=d$ and a unit $z'$ modulo $d$. For $T>0$ put $J_d(T):=\prod_{j=1}^2(1+c_j/T)^{1/4}$. Take the triples of Definition~\ref{def:fractions} at $c=d$.
\end{definition}

\begin{lemma}[Mean over fractions]\label{lem:mean_over_fractions}
For the triples and the fixed unit in Definition~\ref{def:conductor_split} we have $\sum_{m,h,k}|A_d(z'hk m^{-1})|\le x^{o(1)}T'\sqrt d J_d(T')$.
\end{lemma}
\begin{proof}
Fix $c\in\{c_1,c_2\}$. By Lemma~\ref{lem:ordinary}, $32^{\omega(c)}=x^{o(1)}$. Thus Lemma~\ref{lem:local_two} bounds the fourth moment by $x^{o(1)}c^3$.
We have
\[
\begin{aligned}
\sum_{m,h,k}|A_c(z'hk m^{-1})|^2
&\le\sum_y B_c(y)|A_c(z'y)|^2\\
&\le(\sum_y B_c(y)^2)^{1/2}(\sum_y |A_c(y)|^4)^{1/2}\\
&\le x^{o(1)}(T'(1+T'/c))^{1/2}(\sum_y |A_c(y)|^4)^{1/2}\\
&\le x^{o(1)}(T'(1+T'/c))^{1/2} c^{3/2}
=x^{o(1)} T' c (1+c/T')^{1/2}.
\end{aligned}
\]
The first step follows from counting all triples coprime to $c$ in Definition~\ref{def:fractions}.
The second step follows from Cauchy--Schwarz since $z'$ is a unit.
The third step follows from Lemma~\ref{lem:fractions}.
The fourth step follows from the fourth moment bound.
The last step follows from simple algebra.

On units $A_d=A_{c_1}A_{c_2}$ by Definition~\ref{def:prime_local} since $d$ is squarefree. Cauchy--Schwarz bounds the sum of absolute products by the product of the two square roots. The factors $\sqrt{c_1}$ and $\sqrt{c_2}$ give $\sqrt d$. The remaining fourth roots give $J_d(T')$ by Definition~\ref{def:conductor_split}. Hence $\sum_{m,h,k}|A_d(z'hkm^{-1})|\le x^{o(1)}T'\sqrt d J_d(T')$.
\end{proof}

\begin{lemma}[Completed sum on a box]\label{lem:box_mean}
For $T'=M'H'J'$ as above, the sum of $|U_{l,d}(h,k;m,z)|$ over $1\le m\le M'$ coprime to $l$, $0<|h|\le H'$ and $0<|k|\le J'$ is at most $x^{o(1)}T'\sqrt d J_d(T')$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:prime_local} and~\ref{lem:local_two} keep only $(hk,d)=1$ and sum over $f\mid l/d$ dividing $h,k$, at cost $f$. Fix the signs and put $h':=|h|/f$, $k':=|k|/f$. The argument of $A_d$ becomes $z'h'k'm^{-1}$ for $z':=\pm z f^2$, a unit since $l$ is squarefree. Drop the coprimality condition on $m$ outside $d$. If $f>\min(H',J')$ there are no terms. Otherwise Lemma~\ref{lem:mean_over_fractions} for $M',H'/f,J'/f$ gives the bound $x^{o(1)}T'\sqrt d J_d(T'/f^2)/f$ including the cost $f$. Each factor of $J_d(T'/f^2)$ is at most $f^{1/2}$ times its counterpart in $J_d(T')$. Their product therefore absorbs the division by $f$. Summing over four signs and $2^{\omega(l/d)}=x^{o(1)}$ divisors proves the result.
\end{proof}

\begin{definition}[Two scales]\label{def:pair_scales}
In $f_{**}$ of Definition~\ref{def:remaining_four_factor_boxes} take a box with scales $N_1,N_2$ of the factors $\mathbf 1,\log$ satisfying $N_1N_2>x^{817/1000}$. Put $M:=x/(N_1N_2)$. Let $\xi_m$ denote the convolution of the two restricted M\"obius factors in the box.
\end{definition}

\begin{definition}[Fourier transform]\label{def:psi_two}
For $u,v>0$ set $f_m(u,v):=\psi(u)\psi(v)\log(N_2v)g(muv/M)$, and set it to zero elsewhere. Use $\widehat f_m(y,z):=\int_{\mathbb R^2}f_m(u,v)\mathrm e(-yu-zv)\d u\d v$.
\end{definition}

\begin{definition}[Frequency ranges]\label{def:frequencies_two}
For a box $\mathcal B$ of Definition~\ref{def:pair_scales}, take $l,z$ occurring in $\mathcal T$ and fix $\epsilon>0$. Set $H_i:=x^\epsilon l/N_i$ for $i=1,2$. Let $\mathcal J$ consist of $(d,m,h,k)$ with $d\mid l$, $d>Q$, $1\le m\le 2M$, $(m,l)=1$, $0<|h|\le H_1$, $0<|k|\le H_2$.
\end{definition}

\begin{definition}[Finite frequency sum]\label{def:finite_sum}
For the indices in Definition~\ref{def:frequencies_two} and the transform in Definition~\ref{def:psi_two} put
$Z_l(z):=\frac{N_1N_2}{l^2}\sum_{\mathcal J}\xi_m\widehat f_m(hN_1/l,kN_2/l)U_{l,d}(h,k;m,z)$.
\end{definition}

\begin{lemma}[Double expansion]\label{lem:psi_two}
With Definition~\ref{def:finite_sum}, $\mathcal P_l(f_{\mathcal B};z)=Z_l(z)+O(x^{-3})$ uniformly.
\end{lemma}
\begin{proof}
By Definition~\ref{def:remaining_four_factor_boxes}, each $N_i\le x^{497/1000}$. The product condition implies $N_i>x^{320/1000}$, so the singleton in Definition~\ref{def:partition_smooth} is absent. Also $H_i\ge1$ for large $x$ since $l>Q=x^{1/2+o(1)}$. The smooth weights vanish unless $m\le2M$ by Definition~\ref{def:psi_two}. Nonunits $m$ give zero by the characters in Definition~\ref{def:restricted_character_sums}.

Fix $m,d$ and sum on two residue classes modulo $l$. Apply Lemma~\ref{lem:poisson} first in the variable at scale $N_1$ and then at scale $N_2$. The two prefactors multiply to $N_1N_2/l^2$, and summing the phases over the classes with their character factor gives $U_{l,d}$ of Definition~\ref{def:fixed_conductor_projection}. A zero frequency gives zero by Lemma~\ref{lem:prime_local} since $d>1$.

All mixed derivatives of fixed orders on the support $[1,4]^2$ of $f_m$ are $O(\lambda)$ with constants depending on the orders, since $m/M\le2$. Integration by parts in each coordinate gives $|\widehat f_m(y,z)|\ll_j\lambda(1+|y|)^{-j}(1+|z|)^{-j}$. For $j>1$ the sum of these bounds outside the frequency ranges is $O_j(\lambda(1+l/N_1)(1+l/N_2)x^{-\epsilon(j-1)})$ by integral comparison in the excluded coordinate and summation in the other. This also justifies the successive inversions. Since $|U_{l,d}|\le l^2$ by Definition~\ref{def:fixed_conductor_projection}, $|\xi_m|\le x^{o(1)}$ by Lemma~\ref{lem:removed} and all remaining counts have polynomial size, a sufficiently large $j$ gives the stated error.
\end{proof}

\begin{lemma}[Bound for one modulus]\label{lem:pair_modulus}
In Definition~\ref{def:frequencies_two} we have $|\mathcal P_l(f_{\mathcal B};z)|\le x^{o(1)}(M\sqrt l+x^{645/1000}/\sqrt l)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:large_split} to choose the two conductor factors with $c_j\le x^{290/1000+o(1)}$. Put $T':=2MH_1H_2=2x^{2\epsilon}M^2l^2/x$. For a fixed $d$ in Lemma~\ref{lem:psi_two} apply Lemma~\ref{lem:box_mean} with $M'=2M$, $H'=H_1$, $J'=H_2$. The transforms and the coefficients are $x^{o(1)}$ by the bounds in that proof. Thus the contribution of $d$ is at most $x^{o(1)}(N_1N_2/l^2)T'\sqrt d J_d(T')$.

Each $1+c_j/T'$ is at most $x^{o(1)}(1+x^{1290/1000}/(M^2l^2))$. Apply Definition~\ref{def:conductor_split} with $d\le l$ and $N_1N_2T'/l^2=2x^{2\epsilon}M$. The resulting bound is $x^{2\epsilon+o(1)}M\sqrt l (1+x^{1290/1000}/(M^2l^2))^{1/2}$. By $\sqrt{1+t}\le1+\sqrt t$ for $t\ge0$, this is at most $x^{2\epsilon+o(1)}(M\sqrt l+x^{645/1000}/\sqrt l)$. Summing over $x^{o(1)}$ divisors, absorbing $O(x^{-3})$ since $M\ge1$ and taking $\epsilon$ arbitrarily small proves the result by Definition~\ref{def:uniform}.
\end{proof}

\begin{lemma}[Saving for the product]\label{lem:pair_saving}
For every box of Definition~\ref{def:pair_scales}, $|\mathcal T(f_{\mathcal B})|\le x^{-1/1000+o(1)}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:projected} the sum of absolute coefficients at each modulus is $x^{o(1)}$ by Lemma~\ref{lem:classes}, and $W_0/(\lambda D_x)=x^{o(1)}$ by Lemmas~\ref{lem:mass} and~\ref{lem:mass_full}.
We have
\[
\begin{aligned}
|\mathcal T(f_{\mathcal B})|
&\le x^{-1+o(1)}\sum_{l\le X_*}(M\sqrt l+x^{645/1000}/\sqrt l)\\
&\le x^{-1+o(1)}(M X_*^{3/2}+x^{645/1000} X_*^{1/2})\\
&\le x^{-1/1000+o(1)}.
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:pair_modulus} and the modulus range of Definition~\ref{def:range_large}.
The second step follows from $\sqrt l\le\sqrt{X_*}$ and $\sum_{l\le X_*}l^{-1/2}\le2\sqrt{X_*}$ by integration.
The last step follows from $M<x^{183/1000}$ and $X_*=x^{544/1000+o(1)}$, since $183+816=999$ and $645+272=917$.
\end{proof}

\begin{definition}[Shorter products]\label{def:shorter}
Let $f_0$ be minus the sum of $f_{\mathcal B}$ over the boxes in $f_{**}$ with $N_1N_2\le x^{817/1000}$, where $N_1,N_2$ are the scales of $\mathbf 1,\log$. Use the signs of Definitions~\ref{def:projected} and~\ref{def:remaining_four_factor_boxes}.
\end{definition}

\begin{theorem}[Restricted products]\label{thm:shorter}
For each tuple of Definition~\ref{def:shifts} we have $\mathcal R_x(a_*,\theta_*,u^*)=\mathcal T(f_0)+o(1)$. In each box in $f_0$ the product of the two M\"obius variables exceeds $x^{183/1000}/64$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:four_only} gives the identity with $f_{**}$. By Definition~\ref{def:boxes} there are $O(\lambda^4)$ choices of the four lower endpoints. Lemma~\ref{lem:pair_saving} therefore bounds the difference between the two projections by $x^{-1/1000+o(1)}=o(1)$. This proves the identity with Definition~\ref{def:shorter}. The product of all four lower endpoints is greater than $x/64$. Division by $N_1N_2\le x^{817/1000}$ gives the claimed lower bound for the two remaining endpoints, hence also for the two variables.
\end{proof}

\subsection{Bounds for the polynomial}

\begin{definition}[Three choices]\label{def:polynomial_scale_choices}
Use $F_*$ from Definition~\ref{def:polynomial_coefficients}. Take $(a,\theta)$ in the ordered list $((71/250,1/2),(29/100,1/2),(a_*,\theta_*))$. Set $b_j:=\Gamma_a(\tau_j)$ for $0\le j\le80$ within each choice. Let $g_*:=\lfloor10^{12}G\rfloor$.
\end{definition}

\begin{lemma}[Endpoint values]\label{lem:values}
In Definition~\ref{def:polynomial_scale_choices}, $g_*=1001683474345$ at $71/250$ and $g_*=1022845801268$ at $29/100$. Also $\lfloor10^{12}b_{40}\rfloor$ takes $971653740210$, $975971179287$, $1017993137889$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:benchmark} gives $G=aM(F_*)=\Gamma_a(a)=b_{80}$. For $0\le j\le80$, let $m,n$ be the coprime numerator and positive denominator of $\tau_j/a$. In the calculation of Lemma~\ref{lem:polynomial_norm} replace the marginal matrix by $n^{69}\mathcal V_{m/n}$ and denote the resulting integer by $e_j'$. With $a=u/v$, Definitions~\ref{def:range} and~\ref{def:partition} and Lemma~\ref{lem:forms} give $b_j=u e_j'/(v n^{69}d_*)$, with $d_*$ as in that proof. Integer division of $10^{12}u e_j'$ by $v n^{69}d_*$ at $j=80$ gives the first list. At $j=40$ the arguments $m/n$ are $125/142$, $25/29$ and $136/145$, giving the second list by the same division.
\end{proof}

\begin{lemma}[Positivity]\label{lem:positive_interval_masses}
For each choice in Definition~\ref{def:polynomial_scale_choices}, $g_j>0$ for $0\le j\le80$ and $h'_j>0$ for $1\le j\le40$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:polynomial_norm} gives $J(F_*,1)>0$. Symmetry of the monomials in Definition~\ref{def:indices} gives the same positive squared integral at each site. By Lemma~\ref{lem:monomial} the marginal on the retained simplex is a polynomial. A nonzero polynomial cannot vanish on a nonempty open ball since its Taylor coefficients there would all vanish. Each interval of Definition~\ref{def:partition} contains an open interval of totals strictly between zero and $a$. After division by $a$ the corresponding region in the retained simplex contains an open ball. Continuity gives a strictly positive integral of the marginal square on this region. Hence Definition~\ref{def:range} gives $g_j>0$ and Definition~\ref{def:interval_masses_and_lengths} gives $h'_j>0$.
\end{proof}

\begin{definition}[Coefficients at $1/2$]\label{def:half_level_coefficients}
For the first two choices put $n_j:=\lfloor10^6\sqrt{\alpha_j g_j/(\beta_jh'_j)}\rfloor$ and $u_j:=\max(0,\min_{1\le l\le j}(n_l/10^6-\alpha_l))$ for $1\le j\le40$. For $0\le k\le40$ use $u^{(k)}$ for these coefficients through $k$ and zero thereafter.
\end{definition}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Lower bounds $p/10^9$ on $P$ and strict upper bounds $r/1000$ on $L/B$ at each of two scales.}
\label{tab:two_scale_score_bounds}
\begin{tabular}{|r|r|r|r|r|}
\hline
&\multicolumn{2}{c|}{$a=71/250$}&\multicolumn{2}{c|}{$a=29/100$}\\
$k$&$p$&$r$&$p$&$r$\\ \hline
0&797515978&121278&731481504&12754\\
5&823991555&105551&766760212&11210\\
10&840539642&95721&788249465&10269\\
15&849509704&90393&799747312&9766\\
20&853781833&87856&805200538&9527\\
25&855294499&86957&806949634&9451\\
40&855460077&86859&807057898&9446\\
\hline
\end{tabular}
\end{table}

\begin{lemma}[Interval sums]\label{lem:interval_sums}
In Table~\ref{tab:two_scale_score_bounds}, $\lfloor10^9S(a,1/2,u^{(k)})\rfloor=p$ and $1000(g_*-1000p)<r(g_*-10^{12})$.
\end{lemma}
\begin{proof}
Use the exact fractions for $b_j$ in the proof of Lemma~\ref{lem:values}. Use $g_0=b_0$ and $g_j=b_j-b_{j-1}$ for $j\ge1$, using $h'_j=g_{81-j}$. By Lemma~\ref{lem:positive_interval_masses} and the positive denominators of Definition~\ref{def:interval_masses_and_lengths}, $n_j$ in Definition~\ref{def:half_level_coefficients} is the largest nonnegative integer $n$ with $n^2\beta_j h'_j\le10^{12}\alpha_j g_j$. Calculate these integers for $j=1,\ldots,40$ and take the indicated minima and maxima.

Start with $g_0$. For each $j$ in order add $u_jg_j/(\alpha_j+u_j)$ and subtract $u_j\beta_jh'_j$. The value after $k$ additions and subtractions is $S(a,1/2,u^{(k)})$ by Definition~\ref{def:diagonal_value}. Multiplying the rational sum by $10^9$ and taking the integer part gives the respective $p$ columns. For each column pair divide $1000(g_*-1000p)$ by the positive integer $g_*-10^{12}$ from Lemma~\ref{lem:values}. The integer quotient in each row is $r-1$, proving the comparisons.
\end{proof}

\begin{theorem}[Two fixed squares]\label{thm:two_square_bounds}
For every tuple in Definition~\ref{def:shifts}, each column pair in Table~\ref{tab:two_scale_score_bounds} gives $B>0$, $P\ge p/10^9$ and $L/B<r/1000$ for the square $A_a^2$ of $F_*$. In particular $P\ge855460077/10^9$ at $a=71/250$ and $P\ge807057898/10^9$ at $a=29/100$.
\end{theorem}
\begin{proof}
Choose $e$ by Definition~\ref{def:excluded_prime}. The missed residue at each prime dividing $W_0$ gives a class $c$ in Definition~\ref{def:class} by the Chinese remainder theorem. By Lemmas~\ref{lem:polynomial_norm} and~\ref{lem:mass_full}, $b^{34}D_x\to I(F_*)>0$, so the score is defined. Lemma~\ref{lem:values} gives $G\ge g_*/10^{12}>1$, hence $B>0$ by Definition~\ref{def:budget}.

The sequence $u^{(k)}$ of Definition~\ref{def:half_level_coefficients} is nonnegative and nonincreasing by the running minimum followed by truncation at zero. Thus Lemma~\ref{lem:interval_endpoint_bound} gives $P\ge S(a,1/2,u^{(k)})\ge p/10^9$ by Lemma~\ref{lem:interval_sums}. The last row gives the two asserted score bounds.
Every $p<10^9$, so Lemma~\ref{lem:ratio} gives $L/B\le 1+(1-p/10^9)/(g_*/10^{12}-1)$. Multiplying numerator and denominator of the fraction by $10^{12}$ gives the bound $(g_*-1000p)/(g_*-10^{12})$. This is strictly below $r/1000$ by Lemma~\ref{lem:interval_sums} since $g_*>10^{12}$.
\end{proof}

\begin{lemma}[A diagonal matrix]\label{lem:diagonal_matrix_example}
At $\theta=1/2$, the diagonal matrix with entries $g_j\ind_{j\le40}$ is positive semidefinite and satisfies the bounds of Lemmas~\ref{lem:interval_norm_bound} and~\ref{lem:interval_products_up_to_half} on the partition.
\end{lemma}
\begin{proof}
Every diagonal entry is nonnegative and at most $g_j/d(I_j)$ since $0<d(I_j)<1$. Hence every quadratic form of the matrix lies between zero and the corresponding upper bound in Lemma~\ref{lem:interval_norm_bound}. Distinct intervals have zero product. If $2\tau_j\le1/2$, then $j\le40$ because $\tau_{40}=1/4$ at this $\theta$. Thus every required diagonal product equals $g_j$, as in Lemma~\ref{lem:interval_products_up_to_half}.
\end{proof}

\begin{theorem}[Limitation of the matrix inequalities]\label{thm:limitation}
For each square of Theorem~\ref{thm:two_square_bounds}, positivity, the upper bounds on the partition and the known products in Lemma~\ref{lem:diagonal_matrix_example} alone allow the squared norm of $\sum_{j=0}^{80}X_j$ to be less than $976/1000$.
\end{theorem}
\begin{proof}
Evaluate the matrix of Lemma~\ref{lem:diagonal_matrix_example} on the vector of ones. Its value is $\sum_{j=0}^{40}g_j=b_{40}$ by disjointness and Definition~\ref{def:polynomial_scale_choices}. The first two entries of the second list in Lemma~\ref{lem:values} give $b_{40}<976/1000$. Hence the stated inequalities alone admit this value.
\end{proof}

\begin{lemma}[The third choice]\label{lem:third_choice_score}
For $u^*$ from Definition~\ref{def:polynomial_parameters}, $\lfloor10^9 S(a_*,\theta_*,u^*)\rfloor=1000220374$.
\end{lemma}
\begin{proof}
Take the third choice of Definition~\ref{def:polynomial_scale_choices}. Compute the differences of the fractions $b_j$ from Lemma~\ref{lem:values} as in Lemma~\ref{lem:interval_sums}. Use the exact entries $m_j/1000$ of Table~\ref{tab:interval_coefficients} and the zeros thereafter. Starting at $g_0$, sum the first $k$ terms of Definition~\ref{def:diagonal_value}. For $k=0,5,10,15,20,25,26$, the integer parts after multiplication by $10^9$ are $988661055$, $994148059$, $997638612$, $999435527$, $1000105873$, $1000220217$ and $1000220374$. All later terms vanish by Definition~\ref{def:polynomial_parameters}, proving the claim.
\end{proof}

\begin{theorem}[Conditional bound]\label{thm:sufficient}
Fix any tuple as in Theorem~\ref{thm:two_square_bounds}. If $\limsup_x\mathcal T(f_0)\le1/5000$ for Definition~\ref{def:shorter}, then at $a_*$ we have $P\ge1000020374/10^9$ and $L/B<999109/10^6$. Then infinitely many translates contain at least two primes.
\end{theorem}
\begin{proof}
The list of Definition~\ref{def:polynomial_parameters} is nonnegative and nonincreasing by Table~\ref{tab:interval_coefficients}. Its parameters satisfy $1/2<68/125<2a_*$. The sum of Definition~\ref{def:large_modulus_discrepancy} uses only $Q<W_0 q\le W_0 x^{68/125}$ with a divisor $q/x^{29/100}\le d\le x^{34/125}$ of $q$ by Lemma~\ref{lem:sizes}. By Theorem~\ref{thm:shorter}, the discrepancy and $\mathcal T(f_0)$ differ by $o(1)$. The hypothesis thus bounds the upper limit of the discrepancy by $1/5000$.
We have
\[
\begin{aligned}
P&\ge S(a_*,\theta_*,u^*)-\limsup_x\mathcal R_x(a_*,\theta_*,u^*)\\
 &\ge S(a_*,\theta_*,u^*)-1/5000\\
 &\ge1000220374/10^9-1/5000=1000020374/10^9.
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:reduction}.
The second step follows from the upper limit bound.
The third step follows from Lemma~\ref{lem:third_choice_score}.
The last step follows from $10^9/5000=200000$.

At $a_*$, Lemma~\ref{lem:values} gives $0<B<22845801269/10^{12}$. Since $P-1\ge20374/10^9$, we obtain $(P-1)/B>891/10^6$ by $20374\cdot10^9-891\cdot22845801269=18391069321>0$. Thus Definition~\ref{def:budget} gives $L/B=1-(P-1)/B<999109/10^6$.

Since the lower limit in Definition~\ref{def:score} exceeds one, $P_x>1$ for all sufficiently large $x$. The denominator is positive and every summand has nonnegative weight, so some $n$ in $(x,2x)$ satisfies $\sum_i\pi_i(n)>1$. Infinitely many disjoint intervals of this form give infinitely many translates with at least two primes.
\end{proof}

\begin{theorem}[Necessary discrepancy in the absence of two primes]\label{thm:necessary}
For the parameters in Theorem~\ref{thm:sufficient}, if $L/B\ge1$ then $\limsup_x\mathcal R_x(a_*,\theta_*,u^*)\ge220374/10^9$. If only finitely many translates contain two or more primes, then $\liminf_x\mathcal R_x(a_*,\theta_*,u^*)\ge220374/10^9$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:two_square_bounds} gives $B>0$. By Definition~\ref{def:budget}, $L/B\ge1$ implies $P\le1$. Thus Lemmas~\ref{lem:reduction} and~\ref{lem:third_choice_score} give $\limsup_x\mathcal R_x(a_*,\theta_*,u^*)\ge S(a_*,\theta_*,u^*)-1\ge220374/10^9$.

Finiteness of the translates gives $P_x\le1$ for all large $x$ by Definition~\ref{def:score}. In Lemma~\ref{lem:completion} drop the nonnegative squares and rearrange to get $Q_x\le1+\sum_k v_k\|Y_k-A_k'\|_x^2$. Taking upper limits gives $\limsup_x Q_x\le1+\sum_k v_k R_k$ by Lemma~\ref{lem:residual_squares_bound} since $v_k\ge0$. By the identity of Lemma~\ref{lem:reduction}, the lower limit of $\mathcal R_x$ is $Q^\circ-\limsup_x Q_x$. This is at least $S(a_*,\theta_*,u^*)-1$ by Lemma~\ref{lem:diagonal}, giving the same lower bound $220374/10^9$ by Lemma~\ref{lem:third_choice_score}.
\end{proof}

\begin{definition}[Prescribed benchmark]\label{def:two_scale_weight}
Set $a_0:=71/250$ and fix $2431/2000\le \sigma\le152/125$. For $F_*$ let $M_*:=M(F_*)$ and $t:=(s-\sigma/M_*)/(s-a_0)$. Take the weight $W_\sigma:=t A_{a_0}^2+(1-t)A_s^2$, using Definition~\ref{def:rescale} for both squares.
\end{definition}

\begin{definition}[Combined score]\label{def:score_mix}
Use Definition~\ref{def:score} for $W_\sigma$ with denominator $\mathcal E_x(W_\sigma)$ and denote the score by $P_\sigma$. Set $G_\sigma:=s(tJ((F_*)_{a_0},1)+(1-t)J((F_*)_s,1))/I(F_*)$, $L_\sigma:=G_\sigma-P_\sigma$ and $B_\sigma:=G_\sigma-1$.
\end{definition}

\begin{lemma}[Mass at each scale]\label{lem:two_scale_score_bound}
In Definition~\ref{def:two_scale_weight}, $0<t<1$, $G_\sigma=\sigma$ and $P_\sigma\ge t p/10^9$ for every entry $p$ at $a_0$ in Table~\ref{tab:two_scale_score_bounds}.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:values} and~\ref{lem:benchmark} give $a_0 M_*<1002/1000$. Lemma~\ref{lem:polynomial_norm} gives $s M_*>17/10$ since $s=4999/10000$. Thus $a_0M_*<\sigma<sM_*$, giving $0<t<1$. By Lemma~\ref{lem:dilation} both ordinary integrals equal $I(F_*)$. The individual benchmarks are $a_0M_*$ and $sM_*$ by Lemma~\ref{lem:benchmark}.
We have
\[
G_\sigma=(t a_0+(1-t)s)M_*=(s-t(s-a_0))M_*=\sigma.
\]
The first step follows from the weighted average in Definition~\ref{def:score_mix}.
The second step follows from simple algebra.
The last step follows from Definition~\ref{def:two_scale_weight}.

Both ordinary means multiplied by $b^{34}$ tend to $I(F_*)>0$ by Lemma~\ref{lem:mass_full}. Thus the first square contributes a fraction tending to $t$ of the combined ordinary mean. Its lower limiting score is at least $p/10^9$ by Theorem~\ref{thm:two_square_bounds}. Dropping the nonnegative second prime numerator and taking lower limits proves the bound for $P_\sigma$.
\end{proof}

\begin{definition}[Rational comparison]\label{def:mix_test}
Put $m:=3527054487133/10^{12}$, $T(y):=(s-y/m)/(s-a_0)$ and $R_p(y):=(y-T(y)p/10^9)/(y-1)$ for $y>1$.
\end{definition}

\begin{lemma}[Monotonicity]\label{lem:mix_test}
For each $p$ in Lemma~\ref{lem:two_scale_score_bound}, $L_\sigma/B_\sigma\le R_p(\sigma)\le R_p(2431/2000)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:polynomial_norm} gives $M_*\ge m>0$. Since $\sigma>0$ this implies $t\ge T(\sigma)$. Lemma~\ref{lem:two_scale_score_bound} gives $P_\sigma\ge T(\sigma)p/10^9$ and $B_\sigma=\sigma-1>0$, proving the first bound by Definition~\ref{def:score_mix}. Since $T$ is affine,
$R_p(y)=1+p/(10^9m(s-a_0))+(1-T(1)p/10^9)/(y-1)$.
For the largest $p$, multiplication gives $T(1)p/10^9=384038440672165438500927/447935919865891000000000<1$. Hence the last numerator is positive for all the entries. This proves that $R_p$ decreases on $y>1$, yielding the second bound by Definition~\ref{def:two_scale_weight}.
\end{proof}

\begin{theorem}[Combined weight]\label{thm:combined}
For every tuple of Definition~\ref{def:shifts} and every fixed $\sigma$ of Definition~\ref{def:two_scale_weight}, $B_\sigma=\sigma-1>0$, $P_\sigma\ge614696606/10^9$ and $L_\sigma/B_\sigma<278535/10^5$. For $\sigma\le1215500413/10^9$ we have $P_\sigma\ge615257842/10^9$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:two_scale_score_bound} gives the budget, while $t\ge T(\sigma)$ by the proof of Lemma~\ref{lem:mix_test}. Use $p=855460077$ from Table~\ref{tab:two_scale_score_bounds}. As $T$ decreases, Lemma~\ref{lem:two_scale_score_bound} gives $P_\sigma\ge T(152/125)p/10^9$. The integer parts of $T(y)p$ at $y=152/125$ and $y=1215500413/10^9$ are $614696606$ and $615257842$ respectively, by substituting Definition~\ref{def:mix_test}. This proves both lower bounds.

For the ratio, $T(2431/2000)=5476745381177867/7614910637720147$. Use each $p$ at $a_0$ in table order. Substitution in Definition~\ref{def:mix_test} and taking the integer part of $10^5 R_p(2431/2000)$ gives $297872$, $289036$, $283513$, $280520$, $279094$, $278589$ and $278534$. Applying Lemma~\ref{lem:mix_test} to the last entry gives $L_\sigma/B_\sigma<278535/10^5$.
\end{proof}

\subsection{Two polynomials at the same budget}

\begin{definition}[Parameters for the smaller scale]\label{def:smaller}
Take $a_-:=143/500$ and $\theta:=1/2$. Use $y_j^-:=(2140+9j)/2860$ for $0\le j\le80$. Put $u_j^-:=m_j^-/1000$ for $1\le j\le25$ with the entries of Table~\ref{tab:smaller_scale_coefficients}, and $u_j^-:=0$ for $26\le j\le41$.
\end{definition}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Values of $m_j^-$ in increasing order of $j$ in each row.}
\label{tab:smaller_scale_coefficients}
\begin{tabular}{|c|r|r|r|r|r|}
\hline
\textbf{Indices} & \multicolumn{5}{c|}{\textbf{Values}}\\ \hline
1--5 &90678&23747&11650&7395&5344\\
6--10 &4148&3355&2777&2326&1960\\
11--15 &1654&1396&1177&990&829\\
16--20 &692&573&471&382&305\\
21--25 &236&176&123&76&33\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Two matrices]\label{def:two_matrices}
Use $p_j^-$ given by Definition~\ref{def:rounded} with $(a_-,1/2,u^-)$ in place of $(a_*,\theta_*,u^*)$. Set $H_+:=358637\mathcal U-100000\mathcal V_1$ and $H_-:=2860^{69}(6959040\mathcal U-1110000\mathcal V_1-\sum_{j=0}^{80}(p_j^--p_{j+1}^-)\mathcal V_{y_j^-})$.
\end{definition}

\begin{lemma}[Starting entries]\label{lem:two_start}
The two matrices in Definition~\ref{def:two_matrices} are integral with positive first diagonal entries.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:integers} at $1$ and at the arguments with denominator $2860$ in Definition~\ref{def:smaller}. By the calculation in Lemma~\ref{lem:integer_matrix_order}, the first diagonal entry of $\mathcal U$ is positive and the corresponding entry of $\mathcal V_1$ is $68/35$ times as large. Thus $358637>100000\cdot68/35$ gives the result for $H_+$. In the sum for $H_-$ collect the first entry at $y_0^-$ and the successive increments, each with its coefficient $p_j^-$. These increments are nonnegative by the integrals in Definition~\ref{def:moment_matrices}, since the arguments increase. Every coefficient is at most $10^6$ and $y_{80}^-=1$. The comparison $6959040>2110000\cdot68/35$ now gives the result for $H_-$.
\end{proof}

\begin{definition}[Two polynomials]\label{def:two_profiles}
Use Definitions~\ref{def:rows} and~\ref{def:polynomial_coefficients} on $H_-,H_+$ in place of $H_*$. Denote their stopping indices by $k_-,k_+$, the two coefficient vectors by $\xi^-,\xi^+$ and the resulting polynomials by $F^-,F^+$. Put $a_+:=s$ and $G_\pm:=a_\pm M(F^\pm)$.
\end{definition}

\begin{lemma}[Full quotients]\label{lem:two_quotients}
Both norms are positive. We have $(k_-,k_+)=(626,625)$ and $(\lfloor10^{12}G_-\rfloor,\lfloor10^{12}G_+\rfloor)=(990482165942,1792827035291)$.
\end{lemma}
\begin{proof}
Use the entries of $\mathcal U$ and $\mathcal V_y$ in the proof of Lemma~\ref{lem:polynomial_norm}. At $a_-$ the endpoints in Definition~\ref{def:partition} are $(2140+9j)/10000$, giving $\tau_j/a_-=y_j^-$. For $H_-$ multiply each marginal entry by $2860^{69}$ before the integer linear combination in Definition~\ref{def:two_matrices}. The initial divisions are defined by Lemma~\ref{lem:two_start}. Applying the integer updates of Definition~\ref{def:rows} gives $625$ positive diagonal tests followed by a negative one for $H_-$, and $624$ positive tests followed by a negative one for $H_+$. This gives the two indices in Definition~\ref{def:two_profiles}.

Use the decreasing index recurrence of Definition~\ref{def:polynomial_coefficients}. For each sign put $d_\pm:=(\xi^\pm)^\top\mathcal U\xi^\pm$ and $e_\pm:=(\xi^\pm)^\top\mathcal V_1\xi^\pm$. Summing the entries weighted by the corresponding coefficient products gives residues $(96504813,269175436)$ for $(d_+,e_+)$ and $(361902821,10046339)$ for $(d_-,e_-)$ modulo $1000000007$. Each $d_\pm$ is therefore nonzero and is nonnegative by Lemma~\ref{lem:forms}, proving $I(F^\pm)>0$. Integer division of $10^{12}e_\pm$ by $d_\pm$ gives $3463224356443$ for the minus sign and $3586371344851$ for the plus sign. Multiplying the original fractions $e_\pm/d_\pm$ by $10^{12}a_\pm$ before taking integer parts gives the stated pair by Definition~\ref{def:two_profiles}.
\end{proof}

\begin{definition}[Two normalized weights]\label{def:two_normal}
Let $W_\pm:=\A_K((F^\pm)_{a_\pm},n)^2/I(F^\pm)$ using Definition~\ref{def:rescale}. Use $P_\pm$ for their respective scores of Definition~\ref{def:score}. Use $u^{-,k}$ for the first $k$ terms of $u^-$ followed by zeros, $0\le k\le25$.
\end{definition}

\begin{definition}[Mixture]\label{def:two_mixed}
For $1<\sigma\le152/125$ put $t':=(G_+-\sigma)/(G_+-G_-)$ and $W_\sigma':=t'W_-+(1-t')W_+$ using Definition~\ref{def:two_normal}. Let $P_\sigma'$ be its score as in Definition~\ref{def:score}. Put $G_\sigma':=t'G_-+(1-t')G_+$, $B_\sigma':=G_\sigma'-1$ and $L_\sigma':=G_\sigma'-P_\sigma'$.
\end{definition}

\begin{lemma}[First score]\label{lem:minus_score}
For $F^-$ and each row of Table~\ref{tab:two_profile_bounds}, $P_-\ge p/10^9$ with the weight of Definition~\ref{def:two_normal}.
\end{lemma}
\begin{proof}
Take $e,c$ as in Theorem~\ref{thm:two_square_bounds}. By Lemmas~\ref{lem:two_quotients} and~\ref{lem:mass_full}, both $b^{34}\mathcal E_x(W_\pm)$ tend to one. Dividing the square by $I(F^-)$ leaves its score unchanged. Table~\ref{tab:smaller_scale_coefficients} shows $u^{-,k}$ is nonnegative and nonincreasing. Lemma~\ref{lem:interval_endpoint_bound} gives $P_-\ge S(a_-,1/2,u^{-,k})$.

For each endpoint use the numerator $143(\xi^-)^\top(2860^{69}\mathcal V_{y_j^-})\xi^-$ and denominator $500\cdot2860^{69}d_-$ for $\Gamma_{a_-}(\tau_j)$ by Lemma~\ref{lem:forms}, with $d_-$ as in Lemma~\ref{lem:two_quotients}. Start at this fraction for $j=0$. Take consecutive differences of the 81 fractions to obtain $g_1,\ldots,g_{80}$. For $j=1,\ldots,k$ add $g_jm_j^-/(1000\alpha_j+m_j^-)$ and subtract $g_{81-j}\beta_j m_j^-/1000$. This gives $S(a_-,1/2,u^{-,k})$ by Definition~\ref{def:diagonal_value}. Multiplying by $10^9$ and taking the integer quotient gives column $p$ of Table~\ref{tab:two_profile_bounds}, proving $P_-\ge p/10^9$.
\end{proof}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Bounds for the weight of Definition~\ref{def:two_mixed} at $2431/2000\le \sigma\le1215500413/10^9$.}
\label{tab:two_profile_bounds}
\begin{tabular}{|r|r|r|r|}
\hline
$k$ & $10^9 P_-\ge p$ & $10^9 P_\sigma'\ge q$ & $10^5 L_\sigma'/B_\sigma'<r$\\ \hline
0&844390483&607580510&282098\\
5&866825267&623723441&274607\\
10&880735050&633732215&269962\\
15&887974003&638940998&267545\\
20&890499382&640758132&266702\\
25&890850493&641010774&266585\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Lower coefficient]\label{def:two_profile_lower_coefficient}
Put $T'(y):=(1792827035291-10^{12}y)/802344869349$. For a numerator $p$ from Table~\ref{tab:two_profile_bounds} set $R'_p(y):=(y-T'(y)p/10^9)/(y-1)$ for $1<y\le152/125$.
\end{definition}

\begin{lemma}[Dependence on the benchmark]\label{lem:two_profile_benchmark_bounds}
For Definition~\ref{def:two_mixed} and $1<y\le\sigma\le z\le152/125$ we have $G_\sigma'=\sigma$, $P_\sigma'\ge T'(z)p/10^9$ and $L_\sigma'/B_\sigma'\le R'_p(y)$ for each $p$ of Definition~\ref{def:two_profile_lower_coefficient}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:two_quotients}, $G_-<1<\sigma<G_+$, so $0<t'<1$. Each $b^{34}\mathcal E_x(W_\pm)$ tends to one as in Lemma~\ref{lem:minus_score}. Thus the proportions of ordinary mass tend to $t'$ and $1-t'$. Lemmas~\ref{lem:dilation} and~\ref{lem:benchmark} give the respective full marginal quotients $G_\pm$ after scaling. The benchmark of the mixture is therefore $G_\sigma'=G_+-t'(G_+-G_-)=\sigma$. Its budget is positive.

The fraction $(v-\sigma)/(v-u)$ increases in each variable for $u<\sigma<v$, since its partial derivatives in $u,v$ are $(v-\sigma)/(v-u)^2$ and $(\sigma-u)/(v-u)^2$. Insert the two lower bounds of Lemma~\ref{lem:two_quotients} to get $t'\ge T'(\sigma)$. Dropping the nonnegative numerator of $W_+$ and applying Lemma~\ref{lem:minus_score} gives $P_\sigma'\ge t'p/10^9\ge T'(z)p/10^9$ since $T'$ decreases. In particular at $z=\sigma$ this implies $L_\sigma'/B_\sigma'\le R'_p(\sigma)$.

Since $T'$ is affine, $R'_p(v)=1+10^3p/802344869349+(1-T'(1)p/10^9)/(v-1)$. We have $T'(1)=792827035291/802344869349<1$ and $0<p<10^9$. Thus the last numerator is positive and $R'_p(\sigma)\le R'_p(y)$. This proves all three conclusions.
\end{proof}

\begin{theorem}[Fixed budget]\label{thm:fixed_budget_mixture}
For every fixed tuple of Definition~\ref{def:shifts} and $2431/2000\le\sigma\le1215500413/10^9$, the weight $W_\sigma'$ has $B_\sigma'=\sigma-1>0$ and satisfies Table~\ref{tab:two_profile_bounds}. In particular $P_\sigma'\ge641010774/10^9$ and $L_\sigma'/B_\sigma'<266585/10^5<8/3$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:two_profile_benchmark_bounds} at $y=2431/2000$ and $z=1215500413/10^9$. It gives $G_\sigma'=\sigma$, so Definition~\ref{def:two_mixed} gives the same positive budget as Theorem~\ref{thm:combined}. For the upper endpoint we have $T'(z)=577326622291/802344869349$ by Definition~\ref{def:two_profile_lower_coefficient}. For each $p$ of Lemma~\ref{lem:minus_score}, division of $577326622291p$ by $802344869349$ gives the integer quotient $q$ in Table~\ref{tab:two_profile_bounds}. Thus $10^9P_\sigma'\ge q$.

At the lower endpoint $T'(y)=192442345097/267448289783$. Substitution in $10^5 R'_p(y)$ and integer division gives the consecutive integer parts $282097$, $274606$, $269961$, $267544$, $266701$ and $266584$. Each is $r-1$ in the corresponding row. Lemma~\ref{lem:two_profile_benchmark_bounds} gives $10^5 L_\sigma'/B_\sigma'<r$. The last row proves the stated bounds since $3\cdot266585<8\cdot10^5$.
\end{proof}

\begin{theorem}[Budgets of the individual squares]\label{thm:individual_square_budgets}
At $\sigma=(71/250)M(F_*)$ the weight of Definition~\ref{def:two_mixed} satisfies $P_\sigma'\ge878413582/10^9$ and $L_\sigma'/B_\sigma'<73224/1000$. At $\sigma=(29/100)M(F_*)$ it satisfies $P_\sigma'\ge854916866/10^9$ and $L_\sigma'/B_\sigma'<7351/1000$.
\end{theorem}
\begin{proof}
In each case take $y=g_*/10^{12}$, $z=(g_*+1)/10^{12}$ for the corresponding $g_*$ in Lemma~\ref{lem:values}. These endpoints bracket $\sigma$ by Lemma~\ref{lem:benchmark} and lie in the range of Lemma~\ref{lem:two_profile_benchmark_bounds}. That lemma gives $B_\sigma'=\sigma-1>0$, the budget of the corresponding square in Theorem~\ref{thm:two_square_bounds}.

Use $p=890850493$ in Definition~\ref{def:two_profile_lower_coefficient}. Substitution of the two upper endpoints and integer division gives $\lfloor T'(z)p\rfloor=878413582$ and $854916866$, respectively. At the two lower endpoints, the integer parts of $1000 R'_p(y)$ are $73223$ and $7350$. Lemma~\ref{lem:two_profile_benchmark_bounds} proves the two pairs of bounds.
\end{proof}

\subsection{A second moment for the remaining products}

\begin{definition}[Pairing the four scales]\label{def:four_scales}
For a box $\mathcal B$ in Definition~\ref{def:shorter}, order the scales as $A\le B'\le C\le D$, breaking ties in the order of Definition~\ref{def:four_factor_expansion}. Pair $A,D$ and $B',C$. Put $N:=\min(AD,B'C)$ and $M:=x/N$. Use the first pair for $N$ in case of equality.
\end{definition}

\begin{definition}[Two convolutions]\label{def:paired_convolutions}
Use $\beta_n$ for the convolution of the two factors paired at scale $N$ in Definition~\ref{def:four_scales}, with their box restrictions. Use $\alpha_m$ for that of the other pair. Use $\tau(j)$ for the number of positive divisors of $j$.
\end{definition}

\begin{lemma}[Sizes of the two pairs]\label{lem:four_scales}
We have $x^{1/3}\ll N\le\sqrt{2x}$. The supports satisfy $N\le n\le16N$ and $m\le32M$. Also $|\beta_n|\le x^{o(1)}$ and $\sum_m|\alpha_m|^2\ll M\lambda^3$.
\end{lemma}
\begin{proof}
Put $L_0:=AB'CD$. By Definitions~\ref{def:boxes} and~\ref{def:remaining_four_factor_boxes}, $x/64<L_0<2x$ and $D\le\sqrt{2x}$. Since $A\ge1$ and $B'C\le D^2$, we have $(AD)^3\ge L_0$. Since $A^2\le B'C$, we have $(B'C)^3\ge (L_0/D)^2$. Both right sides are $\gg x$, and the smaller pair product is at most $\sqrt{L_0}$. Each variable is at most four times its scale, so $n\le16N$ and $m\le16L_0/N<32M$.

The individual factors have absolute value $O(1)$ except for the logarithm, bounded by $O(\lambda)$. This gives $|\beta_n|\ll\lambda\tau(n)=x^{o(1)}$ by Definition~\ref{def:paired_convolutions} and the divisor estimate of Lemma~\ref{lem:removed}.

Let $A_1,A_2$ be the scales in $\alpha_m$. Each ordered pair contributing to $|\alpha_m|^2$ gives $uv=u'v'=m$ with $u,u'\le4A_1$, $v,v'\le4A_2$. Set $d:=(u,u')$, $a:=u/d$ and $b:=u'/d$. Then $v=bu_0$, $v'=au_0$ for a positive integer $u_0$ since $(a,b)=1$. For $j:=\max(a,b)$ there are at most $2j$ pairs $a,b$, with $d\le4A_1/j$ and $u_0\le4A_2/j$. Thus the total count over $m$ is at most $32A_1A_2\sum_{j\le4A_1}1/j\ll M\lambda$ since $A_1A_2=L_0/N<2M$. Each coefficient product costs $O(\lambda^2)$, proving the bound.
\end{proof}

\begin{definition}[Group at a site]\label{def:at_site}
Fix $i\in K$ and group the moduli $l=W_0q$ of Definition~\ref{def:projected} with nonzero coefficients at $i$ by $Z_0,U$ as in Definition~\ref{def:modulus_split}. Use $r$ equal to the largest divisor of $l$ at most $W_0x^{29/100}$ and $v:=l/r$. Set $w_l(z):=w_i(q,z)$.
\end{definition}

\begin{definition}[Sums at a common factor]\label{def:row_sums}
For a group of Definition~\ref{def:at_site} set $b_l(n,z):=\beta_n w_l(z)$ and $J_l(m,n,z):=b_l(n,z)g(mn/x)K_l(z;mn)$. For fixed $r,m$ let $B_r'(m)$ and $B_r^+(m)$ be the sums of $J_{rv}$ and $|J_{rv}|$, respectively, over $v,n,z$ in the group and box.
\end{definition}

\begin{definition}[Normalized second moment]\label{def:dispersion}
Use $\mathcal D:=U\sum_{r,m}|B_r'(m)|^2/(xN)$. In the expansion set $l_j:=rv_j$ for $j=1,2$ and put $g_1:=(v_1,v_2)$, $t_1:=(n_1,n_2)$. Put $Y_0:=\exp((\log\lambda)^2)$ and $\eta:=1/1000$. Retain pairs with $g_1t_1\le Y_0$ and $|n_1-n_2|>N/Y_0$.
\end{definition}

\begin{lemma}[Range of the common factor]\label{lem:at_site}
At each site, $\sqrt {Z_0}/2\le U\le W_0x^{29/100}$ and $U/N\le x^{-43/1000+o(1)}$. For each $r$, only $O(M)$ positive integers $m$ contribute to $B_r^+(m)$.
\end{lemma}
\begin{proof}
A factor as large as $\sqrt l$ and at most $W_0x^{29/100}$ exists by Lemma~\ref{lem:modulus_split_ranges}. Thus the largest divisor under the same upper bound in Definition~\ref{def:at_site} satisfies it as well. Since $U\le r<2U$ and $l\ge Z_0$ we obtain the bounds on $U$. Use Lemma~\ref{lem:four_scales} and $W_0=x^{o(1)}$ to obtain the bound on $U/N$, since $29/100-1/3<-43/1000$. The support of $g$ gives $mn<2x$ with $n\ge N$, hence $m<2M$.
\end{proof}

\begin{definition}[Shifted product]\label{def:shifted_product}
For $y\in(x,2x)\cap\mathbb Z$ put $D_i(y):=W_0\prod_{j\in K\setminus\{i\}}(y-h_i+h_j)$. For $b\mid l$ let $\mathcal C_i(b)$ consist of the reductions modulo $b$ of classes with $w_l(z)\ne0$ over all $l$ in the group divisible by $b$.
\end{definition}

\begin{lemma}[Residues and divisors]\label{lem:shifted_product}
We have $|\mathcal C_i(b)|\le33^{\omega(b)}$. If $y\bmod b$ belongs to $\mathcal C_i(b)$, then $b\mid D_i(y)$. Moreover $D_i(y)$ has at most $x^{o(1)}$ positive divisors.
\end{lemma}
\begin{proof}
For $p\mid b$ dividing $W_0$, the sole possible residue is $c+h_i$ by Definition~\ref{def:progressions}. For each other $p\mid b$, Lemma~\ref{lem:classes} and its proof restrict the residue to one of the 33 differences $h_i-h_j$. Multiplying the counts gives the first bound. Each such prime divides the corresponding factor in Definition~\ref{def:shifted_product}, and $W_0$ accounts for the other primes. Squarefreeness gives the divisibility assertion. The shifts are fixed, so the product is positive for large $x$ and is of polynomial size. The divisor bound follows as in Lemma~\ref{lem:removed}.
\end{proof}

\begin{lemma}[Kernel bound]\label{lem:kernel_bound}
For $(mn,l)=1$ the kernel of Definition~\ref{def:restricted_character_sums} satisfies $|K_l(z;mn)|\le\tau(l)^2\sum_{b\mid l}(b/l)\ind_{mn\equiv z\bmod b}$. For $(mn,l)>1$ it vanishes.
\end{lemma}
\begin{proof}
The vanishing follows from Definition~\ref{def:restricted_character_sums}. For units use Lemma~\ref{lem:project}, sum over $d\mid l$ with $d>Q$ and divide by $\varphi(l)$. The term for each $b\mid d$ has absolute coefficient $\varphi(b)/\varphi(l)\le 2^{\omega(l)} b/l$. There are at most $2^{\omega(l)}$ choices of $d$ per $b$. This gives the bound since $l$ is squarefree.
\end{proof}

\begin{definition}[Logarithmic factors]\label{def:logarithmic}
For $X,Y\ge0$, the relation $X\preceq Y$ means that $X\ll Y\lambda^c$ with a fixed $c\ge0$. The constants may depend on the tuple and fixed exponents in divisor estimates. For positive integers $k$ let $\tau_k(n)$ count ordered factorizations of $n$ into $k$ positive integers.
\end{definition}

\begin{lemma}[Divisor moments]\label{lem:logarithmic}
For each fixed positive integer $k$ and $2\le u\le 3x$, $\sum_{n\le u}\tau(n)^k\preceq u$ and $\sum_{n\le u}\tau(n)^k/n\preceq1$.
\end{lemma}
\begin{proof}
For every $k$-tuple of divisors of $n$ construct $2^k$ factors indexed by subsets of $\{1,\ldots,k\}$. At a prime $p^j$ exactly dividing $n$, allocate the $a$th copy of $p$ for $1\le a\le j$ to the subset of indices of divisors divisible by $p^a$. Each divisor is recovered by multiplying the factors whose indices contain its index. This proves $\tau(n)^k\le\tau_{2^k}(n)$ in Definition~\ref{def:logarithmic}. In the first sum count the final factor by $u$ divided by the previous product. Each previous factor contributes at most $\sum_{n\le u}1/n\ll\lambda$. In the second sum all $2^k$ factors contribute at most this reciprocal sum. Both exponents are fixed.
\end{proof}

\begin{definition}[Divisor sum for a row]\label{def:row_divisor_sum}
For fixed $r$ in the group and a positive integer $m$, put
$Z_r(m):=\sum_{b\mid r}(b/r)\sum_n(\tau(n)\tau(D_i(mn)))^{56}$.
Use $N\le n\le16N$, $x<mn<2x$ and $b\mid D_i(mn)$ in the inner sum.
\end{definition}

\begin{lemma}[Sum over the rows]\label{lem:row_divisor_sum_bound}
For Definition~\ref{def:row_divisor_sum} we have $\sum_{r,m}\tau(r)^{46} Z_r(m)\preceq x$, summing over the group and all positive $m$.
\end{lemma}
\begin{proof}
Fix $m,n$ and set $y:=mn$. For each divisor $b$ of $D_i(y)$ parameterize the multiples $r$ of $b$ by $j:=r/b$. We have $\tau(bj)\le\tau(b)\tau(j)$ by multiplying the prime power inequalities $1+a+a'\le(1+a)(1+a')$. Thus $\sum_{r:b\mid r}\tau(r)^{46} b/r\preceq \tau(b)^{46}$ by Lemma~\ref{lem:logarithmic} applied up to $X_*$. Summing over $b$ gives at most $\tau(D_i(y))^{47}$ up to a fixed power of $\lambda$. Each $y$ permits at most $\tau(y)$ pairs $m,n$ and $\tau(n)\le\tau(y)$. In Definition~\ref{def:row_divisor_sum}, the exponent of $\tau(y)$ is therefore at most $56+1=57$, and that of $\tau(D_i(y))$ is at most $56+47=103$.

By Definition~\ref{def:shifted_product}, submultiplicativity gives $\tau(D_i(y))\le\tau(W_0)\prod_{j\ne i}\tau(y-h_i+h_j)$. Here $\tau(W_0)\le W_0=\lambda^{o(1)}$ by Lemma~\ref{lem:mass}. The factor at $j=i$ can absorb $\tau(y)^{57}$ since $57\le103$. Each shifted argument lies in $[1,3x]$ for large $x$.
We have
\[
\begin{aligned}
\sum_{r,m}\tau(r)^{46}Z_r(m)
&\preceq\sum_{x<y<2x}\tau(y)^{57}\tau(D_i(y))^{103}\\
&\preceq\sum_{x<y<2x}\prod_{j\in K}\tau(y-h_i+h_j)^{103}\\
&\le\prod_{j\in K}(\sum_{x<y<2x}\tau(y-h_i+h_j)^{34\cdot103})^{1/34}
\preceq x.
\end{aligned}
\]
The first step follows from the counts at fixed $y$.
The second step follows from the product bound for $\tau(D_i(y))$.
The third step follows from H\"older's inequality with $34$ equal exponents.
The last step follows from Lemma~\ref{lem:logarithmic} with $k=34\cdot103$.
\end{proof}

\begin{definition}[Restricted row sum]\label{def:restricted_row}
Fix $r,m$, positive $a,t$ with $(a,r)=1$, $(t,ra)=1$, and an interval $I$ of length $H'$. For $j=0,16$ let $B_{r,j}^+(m;a,t,I)$ be the sum in $B_r^+(m)$ restricted by $a\mid v$, $t\mid n$, $n\in I$, with an extra weight $(\tau(v)\tau(n))^j$.
\end{definition}

\begin{definition}[Possible second variables]\label{def:row_class}
For $b\mid r$ and $a_1\mid a$ let $\mathcal N(b,a_1)$ be the integers $n\in I\cap[N,16N]$ with $t\mid n$, $x<mn<2x$ and $mn\bmod ba_1\in\mathcal C_i(ba_1)$. Use the empty set if no modulus in the group is divisible by $ba_1$.
\end{definition}

\begin{lemma}[Counting in an interval]\label{lem:row_class}
For Definition~\ref{def:row_class}, $|\mathcal N(b,a_1)|\le(\tau(r)\tau(a))^6(1+H'/(tba_1))$.
\end{lemma}
\begin{proof}
If $(m,ba_1)>1$ no such $n$ exists because the classes are units. Otherwise multiplication by $m$ is invertible. There are at most $33^{\omega(ba_1)}\le(\tau(r)\tau(a))^6$ possible classes by Lemma~\ref{lem:shifted_product}. In each class the condition $t\mid n$ leaves a single class modulo $tba_1$ since $(t,ra)=1$. Counting terms of this progression in $I$ proves the bound.
\end{proof}

\begin{lemma}[Weighted row bound]\label{lem:restricted_row}
In Definition~\ref{def:restricted_row}, $B_{r,j}^+(m;a,t,I)\preceq(\tau(r)\tau(a))^{15+j}(1+H'/(rat))^{1/2}Z_r(m)^{1/2}$.
\end{lemma}
\begin{proof}
Set $k:=11+j$. In Lemma~\ref{lem:kernel_bound} factor the divisor of $l=rv$ as $bd$ with $b\mid r$ and $d\mid v$. The weight is $(b/r)(d/v)$. The sum of absolute coefficients at $l$ is $O(\tau(l)^9)$ by Lemma~\ref{lem:classes} since $300<2^9$. Also $|\beta_n|\ll\lambda\tau(n)$ as in Lemma~\ref{lem:four_scales}. Including the extra weight, the cost apart from $(b/r)(d/v)$ is at most $\tau(r)^k\tau(v)^k\tau(n)^{1+j}$ up to logarithmic factors.

We may take $a$ squarefree since $a\mid v$. Set $a_1:=(a,d)$ and $a_2:=a/a_1$. Then $a_2\mid v/d$ and $n\in\mathcal N(b,a_1)$ by the congruence modulo $bd$. For fixed $b,a_1,n$ the divisor $d$ must divide $D_i(mn)$ by Lemma~\ref{lem:shifted_product}. For each $d$ put $u:=v/(da_2)$. The sum of $\tau(v)^k d/v$ is at most $\tau(d)^k\tau(a_2)^k/a_2$ up to logarithmic factors by Lemma~\ref{lem:logarithmic} on $u\le X_*$. Since $k+1\le28$, summing over $d$ and including $\tau(n)^{1+j}$ gives the bound $(\tau(n)\tau(D_i(mn)))^{28}\tau(a)^k/a_2$ up to logarithmic factors.

Put $Z_{b,a_1}:=(b/r)\sum_{n\in\mathcal N(b,a_1)}(\tau(n)\tau(D_i(mn)))^{28}/a_2$.
We have
\[
\begin{aligned}
Z_{b,a_1}
&\le (b|\mathcal N(b,a_1)|/(ra_2^2))^{1/2} Z_r(m)^{1/2}\\
&\le (\tau(r)\tau(a))^3 (b/(ra_2^2)+H'/(rta_1a_2^2))^{1/2} Z_r(m)^{1/2}\\
&\le (\tau(r)\tau(a))^3 (1+H'/(rta))^{1/2} Z_r(m)^{1/2}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz and Definition~\ref{def:row_divisor_sum}, since $b\mid D_i(mn)$ on this set.
The second step follows from Lemma~\ref{lem:row_class}.
The last step follows from $b\le r$, $a_2\ge1$ and $a_1a_2=a$.

Multiply by $(\tau(r)\tau(a))^k$ from the first two counts. Summing over $b\mid r$, $a_1\mid a$ gives the exponent $k+4=15+j$, proving the bound.
\end{proof}

\begin{lemma}[Discarded pairs]\label{lem:discarded}
We have $\mathcal D\preceq1$. The absolute contribution to $\mathcal D$ of pairs discarded by Definition~\ref{def:dispersion} is at most $Y_0^{-1/2}$ up to a fixed power of $\lambda$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:restricted_row} with $a=t=1$, $j=0$ and $I=[N,16N]$. By Lemma~\ref{lem:at_site} the resulting bound is $B_r^+(m)\preceq\tau(r)^{15}(N/U)^{1/2}Z_r(m)^{1/2}$. Square this and sum over $r,m$. Lemma~\ref{lem:row_divisor_sum_bound} gives a bound $\preceq xN/U$, proving the first assertion after normalization.

Fix a first term with $J_{l_1}\ne0$. Each second term with $g_1t_1>Y_0$ is counted by some $a\mid v_1$, $t\mid n_1$ with $at>Y_0$. The conditions on $a,t$ in Definition~\ref{def:restricted_row} hold since $l_1$ is squarefree and $(n_1,l_1)=1$. Use the weighted row bound with $j=0$ and $I=[N,16N]$ for each choice. For $|n_1-n_2|\le N/Y_0$ take $a=t=1$ and the interval of length $2N/Y_0$ centered at $n_1$. In both cases $1+H'/(rat)\ll N/(UY_0)$ since $Y_0=x^{o(1)}$ and $U/N$ has the bound of Lemma~\ref{lem:at_site}. Summing $\tau(a)^{15}$ over the first set of choices costs at most $(\tau(v_1)\tau(n_1))^{16}$.

Multiply the bound for the second terms by the absolute first term. The factor common to all first terms is $\tau(r)^{15}(N/(UY_0))^{1/2}Z_r(m)^{1/2}$ up to logarithmic factors. The sum of the remaining weights is bounded by $B_{r,16}^+(m;1,1,[N,16N])$ by Definition~\ref{def:restricted_row}. Apply Lemma~\ref{lem:restricted_row} with $j=16$ and include the common factor. This gives $\tau(r)^{46}N Z_r(m)/(U\sqrt{Y_0})$ up to logarithmic factors. Lemma~\ref{lem:row_divisor_sum_bound} and the multiplier $U/(xN)$ give the second assertion.
\end{proof}

\begin{definition}[Period of a pair]\label{def:pair_period}
For a retained pair of Definition~\ref{def:dispersion} set $c_0:=(l_1,l_2)$ and $D_0':=[l_1,l_2]$. Take $d_j\mid l_j$, $d_j>Q$ and put $s_j:=d_j/(d_j,c_0)$ for $j=1,2$. Set $f(u):=g(un_1/N)g(un_2/N)$ and use the transform of Definition~\ref{def:uniform}.
\end{definition}

\begin{definition}[Complete sum]\label{def:complete_correlation}
For Definition~\ref{def:pair_period} and classes from $w_{l_j}$ set $K_j'(m):=K_{l_j,d_j}(z_j;mn_j)$ and $C(h):=\sum_{m\bmod D_0'} K_1'(m)\overline{K_2'(m)}\mathrm e(hm/D_0')$.
\end{definition}

\begin{lemma}[Common modulus and period]\label{lem:pair_period}
For retained pairs, $c_0\le x^{290/1000+o(1)}$, $D_0'\le x^{816/1000+o(1)}$ and $s_j\ge x^{210/1000-o(1)}$. Also $x^\eta D_0'/M\le x^{317/1000+o(1)}$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:dispersion}, $c_0=r g_1$ with $g_1\le Y_0=x^{o(1)}$. The upper bound for $r$ in Definition~\ref{def:at_site} gives the claim for $c_0$. Since $r\ge\sqrt{Z_0}$ and $l_j<2Z_0$, we have $D_0'=l_1l_2/c_0\le4Z_0^{3/2}$. Here $Z_0\le X_*=x^{544/1000+o(1)}$ by Definition~\ref{def:range_large}, giving the asserted exponent $816/1000$. For $s_j$ use $s_j>Q/c_0$ and $Q=x^{1/2+o(1)}$ by Definition~\ref{def:ranges}. Finally $M=x/N\ge\sqrt{x/2}$ by Lemma~\ref{lem:four_scales}. This gives the exponent $(1+816-500)/1000$ for the last bound.
\end{proof}

\begin{lemma}[Missing frequencies]\label{lem:vanishing_correlation_frequencies}
In Definition~\ref{def:complete_correlation}, $C(h)=0$ if $(h,s_1s_2)>1$. In particular $C(0)=0$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
If $(n_j,l_j)>1$ the corresponding factor is identically zero. Otherwise expand the two kernels by Definition~\ref{def:fixed_conductor_projection}. Consider $p\mid s_1$. This prime divides $d_1$ and does not divide $l_2$ since $l_1$ is squarefree. Every character in the first factor has nonprincipal local character at $p$ by Definition~\ref{def:conductor}. When $p\mid h$ the additive phase is constant in the residue of $m$ at $p$ by the Chinese remainder theorem. Summing in that residue therefore gives zero by cancellation of the nonprincipal character. For $p\mid s_2$ the same argument uses its conjugate. By Lemma~\ref{lem:pair_period}, $s_1>1$ for large $x$, proving the last assertion.
\end{proof}

\begin{definition}[Finite sum for one pair]\label{def:frequency_pair}
Sum over integers $0<|h|\le x^\eta D_0'/M$ with $(h,s_1s_2)=1$. For the data of Definition~\ref{def:complete_correlation} set $V':=(M/D_0')\sum_h\widehat f(hM/D_0')C(h)$.
\end{definition}

\begin{lemma}[Completion of a pair]\label{lem:completion_pair}
For every fixed $A'>0$ uniformly in Definition~\ref{def:frequency_pair} we have $\sum_m f(m/M)K_1'(m)\overline{K_2'(m)}=V'+O_{A'}(x^{-A'})$.
\end{lemma}
\begin{proof}
The product of kernels is periodic in $m$ of period $D_0'$ by Definition~\ref{def:fixed_conductor_projection}. Apply Lemma~\ref{lem:poisson} in each residue class modulo this period. The sum of the phases with the character factors is $C(h)$ by Definition~\ref{def:complete_correlation}. Lemma~\ref{lem:vanishing_correlation_frequencies} removes zero and all frequencies sharing a prime with $s_1s_2$.

The function $f$ has support in $[1/16,2]$ and uniformly bounded derivatives of every fixed order by Lemma~\ref{lem:four_scales}. Integrating by parts gives $\widehat f(y)\ll_j(1+|y|)^{-j}$. For $j>1$ the sum of these bounds for $|h|>x^\eta D_0'/M$ is $O_j((1+D_0'/M)x^{-\eta(j-1)})$ by comparison with an integral and the first omitted term. Both kernels have absolute value at most one, so $|C(h)|\le D_0'$. Multiplying by $M/D_0'$ and choosing $j$ sufficiently large proves the claim with Definition~\ref{def:frequency_pair}.
\end{proof}

\begin{definition}[Sum over the retained pairs]\label{def:pair_aggregate}
Fix a box, site and group. Sum over $r$, retained pairs $(v_j,n_j)$ in Definition~\ref{def:dispersion}, both classes and both conductors in Definition~\ref{def:pair_period}. Set $\mathcal E:=U\sum b_{l_1}(n_1,z_1)\overline{b_{l_2}(n_2,z_2)}V'/(xN)$. Put $E_x^+:=\max|\mathcal E|$ over boxes, sites and groups, with empty maximum zero.
\end{definition}

\begin{theorem}[Unconditional second moment]\label{thm:pair_aggregate}
For every fixed tuple of Definition~\ref{def:shifts}, $\mathcal D=\mathcal E+O(Y_0^{-1/3})$ uniformly in Definition~\ref{def:pair_aggregate}, and $E_x^+\preceq1$.
\end{theorem}
\begin{proof}
Expand the square in Definition~\ref{def:dispersion} using Definition~\ref{def:row_sums}. Lemma~\ref{lem:discarded} removes the discarded pairs at cost $O(Y_0^{-1/3})$ since $\lambda^c\le Y_0^{1/6}$ eventually for each fixed $c$. For each retained pair the two factors of $g$ multiply to $f(m/M)$ by Definition~\ref{def:pair_period}, since $MN=x$. Split each kernel into its conductors by Definition~\ref{def:fixed_conductor_projection}. Lemma~\ref{lem:completion_pair} now replaces the sum over $m$ by $V'$ with error $O_{A'}(x^{-A'})$. The coefficients are $x^{o(1)}$ by Lemmas~\ref{lem:classes} and~\ref{lem:four_scales}. All index ranges and the normalization have polynomial size, so choosing $A'$ sufficiently large gives total error $O(x^{-1})$. The remaining expression is exactly $\mathcal E$. The upper bound for $\mathcal D$ in Lemma~\ref{lem:discarded} therefore gives the bound for $E_x^+$.
\end{proof}

\begin{definition}[One group contribution]\label{def:group_value}
With Definitions~\ref{def:paired_convolutions} and~\ref{def:row_sums} set $T_{\mathcal B,i,Z_0,U}:=\sum_{r,m}\alpha_m B_r'(m)$.
\end{definition}

\begin{lemma}[Cauchy bound]\label{lem:group_value}
For every index in Definition~\ref{def:group_value}, $|T_{\mathcal B,i,Z_0,U}|\ll x\lambda^{3/2}\sqrt{\mathcal D}$.
\end{lemma}
\begin{proof}
There are at most $2U$ choices of $r$.
We have
\[
\begin{aligned}
|T_{\mathcal B,i,Z_0,U}|^2
&\le(\sum_{r,m}|\alpha_m|^2)(\sum_{r,m}|B_r'(m)|^2)\\
&\ll U M\lambda^3\sum_{r,m}|B_r'(m)|^2\\
&= U M\lambda^3 (xN/U)\mathcal D
&=x^2\lambda^3\mathcal D.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from Lemma~\ref{lem:four_scales}.
The third step follows from Definition~\ref{def:dispersion}.
The last step follows from $MN=x$.

Taking square roots proves the bound.
\end{proof}

\begin{lemma}[Signed sum]\label{lem:signed_sum_error}
For every tuple of Definition~\ref{def:shifts} there is a constant $C>0$ with $|\mathcal R_x(a_*,\theta_*,u^*)|\le CW_0\lambda^{79/2}\sqrt{E_x^+}+o(1)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:projected}, $f_0$ has a minus sign for every box by Definition~\ref{def:shorter}. This cancels the leading minus sign. For each box $f_{\mathcal B}=\alpha*\beta$ by Definition~\ref{def:paired_convolutions}. Grouping the resulting sums by site and then by Definition~\ref{def:at_site} gives exactly the quantities in Definition~\ref{def:group_value} times $W_0/(x\lambda D_x)$. Since $b\le\lambda$ by Definition~\ref{def:class}, Lemma~\ref{lem:mass_full} bounds this prefactor by $O(W_0\lambda^{33}/x)$.

There are $O(\lambda^3)$ boxes. Indeed each of the first three scales has $O(\lambda)$ choices. Once these are fixed the fourth lies in an interval of endpoint ratio $128$ by Definition~\ref{def:boxes}, hence has $O(1)$ choices among powers of two. There are 34 sites and $O(\lambda^2)$ groups per site. Take an empty maximum as zero. Lemma~\ref{lem:group_value} now gives $|\mathcal T(f_0)|\ll W_0\lambda^{33+5+3/2}\max\sqrt{\mathcal D}$.

By Theorem~\ref{thm:pair_aggregate} and $\sqrt{a+b}\le\sqrt a+\sqrt b$ for nonnegative arguments, $\max\sqrt{\mathcal D}\le\sqrt{E_x^+}+O(Y_0^{-1/6})$. The error times $W_0\lambda^{79/2}$ tends to zero since $W_0=\lambda^{o(1)}$ by Lemma~\ref{lem:mass}. Theorem~\ref{thm:shorter} proves the claim.
\end{proof}

\begin{theorem}[Conditional conclusion from the nonzero frequencies]\label{thm:nonzero_frequency_condition}
For a fixed tuple of Definition~\ref{def:shifts}, suppose $E_x^+=o(W_0^{-2}\lambda^{-79})$. Then the square at $a_*$ in Theorem~\ref{thm:two_square_bounds} satisfies $B>0$, $P\ge1000220374/10^9$ and $L/B<990354/10^6$. Infinitely many translates of the tuple contain at least two primes.
\end{theorem}
\begin{proof}
By hypothesis and Lemma~\ref{lem:signed_sum_error}, $\mathcal R_x(a_*,\theta_*,u^*)=o(1)$. Lemmas~\ref{lem:reduction} and~\ref{lem:third_choice_score} now give $P\ge1000220374/10^9$. By Theorem~\ref{thm:two_square_bounds} and Lemma~\ref{lem:values}, $0<B<22845801269/10^{12}$. Hence $(P-1)/B>220374000/22845801269>9646/10^6$ by multiplication. Definition~\ref{def:budget} gives $L/B=1-(P-1)/B<990354/10^6$. The score exceeds one, giving the assertion about translates by the last paragraph of the proof of Theorem~\ref{thm:sufficient}.
\end{proof}

\begin{theorem}[Necessary size of the frequency sum]\label{thm:necessary_frequency_size}
For the square at $a_*$ of Theorem~\ref{thm:two_square_bounds}, $L/B\ge1$ implies $\limsup_x W_0^2\lambda^{79} E_x^+>0$. If only finitely many translates contain at least two primes then $\liminf_x W_0^2\lambda^{79} E_x^+>0$.
\end{theorem}
\begin{proof}
In the first case Theorem~\ref{thm:nonzero_frequency_condition} rules out $W_0^2\lambda^{79}E_x^+\to0$. Thus its upper limit is positive by nonnegativity. In the second case the lower limit of $\mathcal R_x(a_*,\theta_*,u^*)$ is at least $220374/10^9$ by Theorem~\ref{thm:necessary}. Thus for every sufficiently large $x$ the discrepancy is at least $10^{-4}$. By Lemma~\ref{lem:signed_sum_error}, $CW_0\lambda^{79/2}\sqrt{E_x^+}\ge10^{-4}/2$ for some fixed $C>0$ and all large $x$. Squaring and dividing by $C^2$ proves the second assertion.
\end{proof}

\subsection{A square-root estimate for complete inverse sums}

\begin{definition}[Extension fields]\label{def:fields}
Fix a prime $p$ and $a,b\in\mathbb F_p^\times$. In an algebraic closure of $\mathbb F_p$ use $\mathbb F_q:=\{u:u^q=u\}$ with $q=p^n$, $n\ge1$. Put $\psi_p(c):=\mathrm e(c/p)$ for $c\in\mathbb F_p$, using any integral representative. Keep $p$ fixed as $n$ varies.
\end{definition}

\begin{definition}[Trace polynomial]\label{def:trace_polynomial}
Let $f(X):=aX+b/X$ and $T_n(X):=\sum_{j=0}^{n-1} f(X)^{p^j}$. For $c\in\mathbb F_p$ let $N_c$ count the $u\in\mathbb F_q^\times$ with $T_n(u)=c$. Set $S_n:=\sum_{u\in\mathbb F_q^\times}\psi_p(T_n(u))$.
\end{definition}

\begin{lemma}[Trace values]\label{lem:trace_values}
The set $\mathbb F_q$ of Definition~\ref{def:fields} is a field of $q$ elements. We have $T_n(u)\in\mathbb F_p$ on $\mathbb F_q^\times$ and $\sum_c N_c=q-1$.
\end{lemma}
\begin{proof}
The map $u\mapsto u^q$ preserves addition and multiplication by the binomial theorem in characteristic $p$. Its fixed elements form a field and $X^q-X$ has $q$ distinct roots since its derivative is $-1$. For $u$ in the stated range, $T_n(u)^p-T_n(u)=f(u)^q-f(u)=0$ by telescoping. The roots of $X^p-X$ are the $p$ elements of $\mathbb F_p$. Thus Definition~\ref{def:trace_polynomial} partitions all $q-1$ units by their trace values.
\end{proof}

\begin{definition}[An auxiliary Laurent polynomial]\label{def:auxiliary}
For sufficiently large $n$ put $A:=\lfloor q/(2p)\rfloor$, $B:=\lfloor\sqrt q/(4p^2)\rfloor$ and $D:=pB-1$. Let $P(X):=\sum_{i,j,k} c_{ijk} X^{i+jq}T_n(X)^k$ with $0\le i<A$, $0\le j<B$, $0\le k<p$ and $c_{ijk}\in\mathbb F_q$.
\end{definition}

\begin{lemma}[Degree and independence]\label{lem:auxiliary}
If some $c_{ijk}\ne0$ then $X^{(p-1)q/p}P(X)$ is a nonzero polynomial of degree at most $(B-1)q+2(p-1)q/p+A-1$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:trace_polynomial}, the highest exponent of $T_n$ is $q/p$ and the lowest is $-q/p$, with both coefficients nonzero. In Definition~\ref{def:auxiliary} the highest exponents of the individual terms are $i+(pj+k)q/p$. They are distinct since $i<q/p$ and $0\le k<p$. Hence the highest one with nonzero coefficient cannot cancel. The least exponent is at least $-(p-1)q/p$. Clearing it gives the stated degree bound.
\end{proof}

\begin{lemma}[Vanishing to high order]\label{lem:high_order}
For each $c\in\mathbb F_p$ there is a nonzero $P$ of Definition~\ref{def:auxiliary} vanishing to order at least $D$ at every point counted by $N_c$.
\end{lemma}
\begin{proof}
We use the auxiliary polynomial method of Stepanov~\cite[Lemma~1]{ste69}. Expand $P(X+Z)$ in powers of $Z$ with Laurent coefficients in $X$. At a point counted by $N_c$ we may replace $(X+Z)^q$ by $X$ modulo $Z^D$ since $D<q$. We may also replace $T_n(X+Z)$ by $c+T_n(X+Z)-T_n(X)$ there.

For $h\ge1$, the coefficient of $Z^h$ in $f(X+Z)-f(X)$ has exponents in $[-2h,0]$. Indeed the inverse contributes $b(-1)^h X^{-h-1}$, and the linear term contributes $a$ for $h=1$. Raising to a power $p^j$ multiplies the exponents of both $X$ and $Z$ by $p^j$. Thus the same interval of exponents works in the trace difference. It still works in the $k$th power after adding $c$, since in a product the orders of $Z$ add. After multiplying by $(X+Z)^i X^j$ the coefficient of $Z^h$ has all exponents in $[-2h,A+B-2]$ for $0\le h<D$.

Set every coefficient in these ranges to zero after the two replacements. This gives at most $D(A+B-1)+D(D-1)$ homogeneous linear conditions on $ABp$ unknowns. The difference is $A-D(B+D-2)>0$ for large $n$, since $pB=D+1$ and $D(B+D)\le p(p+1)q/(16p^4)<q/(2p)$. A nonzero choice exists and gives a nonzero polynomial after clearing denominators by Lemma~\ref{lem:auxiliary}. At each specified unit the coefficients of orders below $D$ vanish in the local expansion. This proves the required multiplicity.
\end{proof}

\begin{lemma}[Trace count]\label{lem:trace_count}
For each $c\in\mathbb F_p$, $N_c=q/p+O_p(\sqrt q)$. We have $S_n=O_p(p^{n/2})$.
\end{lemma}
\begin{proof}
The polynomial in Lemma~\ref{lem:auxiliary} has at least $D N_c$ roots with multiplicities by Lemma~\ref{lem:high_order}, since the clearing power does not vanish at a unit. Its degree is at most $Bq+O_p(q)$. Dividing by $D=pB-1$ gives $N_c\le q/p+O_p(\sqrt q)$ since $B$ has order $\sqrt q$ for fixed $p$. Subtract the $p-1$ other upper bounds from $q-1$ by Lemma~\ref{lem:trace_values} to get the corresponding lower bound. In $S_n=\sum_c N_c\psi_p(c)$ the terms $q/p$ sum to zero by the geometric sum, proving the last assertion.
\end{proof}

\begin{definition}[Weights of monic polynomials]\label{def:monic}
For monic $H$ over $\mathbb F_p$ with nonzero constant term set $w(H):=\psi_p(\sum_\alpha f(\alpha))$ over the roots in the algebraic closure counted with multiplicity. Include $w(1):=1$. Put $Z(t):=\sum_H w(H)t^{\deg H}$ as a formal series.
\end{definition}

\begin{lemma}[Summing by degree]\label{lem:monic}
In Definition~\ref{def:monic}, $Z(t)=1+S_1 t+p t^2$.
\end{lemma}
\begin{proof}
For $H=X^m+c_1 X^{m-1}+\cdots+c_m$ set $c_0:=1$. The sum defining the weight is $-a c_1-b c_{m-1}/c_m$ by the elementary symmetric polynomials of the roots, so it lies in $\mathbb F_p$. Degree one gives $S_1$ by Definition~\ref{def:trace_polynomial}. In degree two sum first over $c_1$. The sum is zero unless $a+b/c_2=0$, when it equals $p$. There is exactly one such nonzero $c_2$. For $m\ge3$ the coefficients $c_1,c_{m-1}$ are independent and the sum over $c_1$ vanishes since $a\ne0$. This proves the formula.
\end{proof}

\begin{lemma}[Summing by orbits]\label{lem:orbits}
For Definition~\ref{def:monic}, the coefficient of $t^n$ in $tZ'(t)/Z(t)$ is $S_n$ for every $n\ge1$.
\end{lemma}
\begin{proof}
The map $\alpha\mapsto\alpha^p$ permutes the roots of every monic irreducible polynomial $H$ with nonzero constant term. Its distinct iterates starting at a root form a cycle. The polynomial with the cycle as its simple roots has coefficients fixed by this map and hence in $\mathbb F_p$. It divides $H$ and therefore equals $H$ by irreducibility. Consequently $H$ has $d:=\deg H$ distinct roots, lying in $\mathbb F_{p^n}$ exactly when $d\mid n$ by Definition~\ref{def:fields}.

The weight is multiplicative since root lists concatenate. Unique factorization over a field gives $Z(t)=\prod_H(1-w(H)t^d)^{-1}$ over these irreducibles. Taking the formal logarithmic derivative and multiplying by $t$ gives the coefficient $\sum_{H:d\mid n}d w(H)^{n/d}$. At each root of such an $H$ the sum in $T_n$ runs through its cycle $n/d$ times. The additive character therefore gives $w(H)^{n/d}$ there. Each unit belongs to one such cycle, so the coefficient equals $S_n$.
\end{proof}

\begin{lemma}[Prime modulus]\label{lem:prime_bound}
For every prime $p$ and integers $a,b$ with $p\nmid ab$, $|S_p(a,b)|\le2\sqrt p$ in Definition~\ref{def:kloosterman_sum}.
\end{lemma}
\begin{proof}
We give a proof of Lemma~\ref{lem:pre_kloosterman} that includes $p=2$. Factor $1+S_1t+pt^2=(1-\alpha t)(1-\beta t)$ over $\mathbb C$. Lemmas~\ref{lem:monic} and~\ref{lem:orbits} give $S_n=-\alpha^n-\beta^n$ by expanding each logarithmic derivative. If $|\alpha|>\sqrt p$, then $|\beta|<\sqrt p$ since $\alpha\beta=p$. Hence $|\alpha|^n-|\beta|^n$ would exceed any fixed multiple of $p^{n/2}$ for large $n$, contradicting Lemma~\ref{lem:trace_count}. Interchanging the two roots shows both have modulus $\sqrt p$. Since $S_p(a,b)=S_1$ by Definitions~\ref{def:fields} and~\ref{def:trace_polynomial}, the triangle inequality proves the result.
\end{proof}

\begin{lemma}[Squarefree completion]\label{lem:squarefree_completion}
For squarefree $D\ge1$, use $C$ from Definition~\ref{def:completed} and $f$ from Definition~\ref{def:compact}. The sum of Lemma~\ref{lem:inverse} is at most $x^{o(1)}(M/C+\sqrt D)$ in absolute value.
\end{lemma}
\begin{proof}
Use $D_0=D$ in Definition~\ref{def:completed}. For each $p\mid D$ the local factor of $S_D(A,k)$ is bounded by $2\sqrt p$ for two units by Lemma~\ref{lem:prime_bound}. If exactly one argument is zero modulo $p$, the absolute value is one by additive orthogonality. For two zero arguments it is $p-1$. Multiplying as in Lemma~\ref{lem:squarefree} gives $|S_D(A,k)|\le2^{\omega(D)}\sqrt D (A,k,D)^{1/2}$. For $K>0$ the sum of $(A,k,D)^{1/2}$ over $0<|k|\le K$ is at most $2K\sum_{d\mid D}d^{-1/2}$ by summing $\sqrt d$ over the common divisors. Thus the corresponding absolute sum of $S_D(A,k)$ is at most $x^{o(1)}K\sqrt D$. In the completion of Lemma~\ref{lem:inverse}, keep the same zero term and apply this last estimate on its successive frequency ranges. The same geometric series gives $x^{o(1)}\sqrt D$ for the other terms.
\end{proof}

\subsection{A shorter unrestricted variable}

\begin{definition}[Two bounds for the factors]\label{def:good_divisor}
Let $\mathcal L_1$ be the squarefree $l$ in Definition~\ref{def:range_large} with $l>Q$ admitting $l=rv$ with $r\le W_0 x^{431/1000}$ and $v\le x^{142/1000}$. Choose one such factorization for each $l$. Use the groups $Z_0,U$ and $V=Z_0/U$ of Definition~\ref{def:modulus_split} with this choice.
\end{definition}

\begin{definition}[Shorter scale]\label{def:shorter_variable_scale}
Take a box in $f_0$ of Definition~\ref{def:shorter} with one unrestricted scale $N>x^{432/1000}$. Use $M,\xi_m,w,\Psi,\Phi$ of Definitions~\ref{def:dyadic} and~\ref{def:transforms} at this scale. Put $H_0:=Z_0/N$. Use the indices and terms of Definitions~\ref{def:fourier_index} and~\ref{def:fourier_term}.
\end{definition}

\begin{definition}[Difference of phases]\label{def:phase_difference}
In a group of Definition~\ref{def:good_divisor} take $l_i=r v_i$, $(z_i,l_i)=1$ for $i=1,2$, and set $c:=(l_1,l_2)$. At the scale of Definition~\ref{def:shorter_variable_scale}, for each index pair $\nu_1,\nu_2$ use $D,A,C$ of Definition~\ref{def:pair_term} for these moduli and units.
\end{definition}

\begin{lemma}[Frequency count]\label{lem:denominator_sum}
For Definition~\ref{def:phase_difference}, $\sum_{\nu_1,\nu_2}1/(C t_1t_2)\le x^{2\epsilon+o(1)}(c+H_0)/N$.
\end{lemma}
\begin{proof}
Fix both triples $(d_i,b_i,t_i)$ and a divisor $f$ of $D$. If $C=f$ then $f\zeta_{\nu_1}(z_1)=f\zeta_{\nu_2}(z_2)$ modulo one. The common reduced denominator divides both moduli and hence divides $c$. Thus $b_1\mid fc\kappa_1$ since $z_1,t_1$ are units modulo $b_1$. Nonzero multiples of $b_1/(b_1,fc)$ in the frequency range number at most $2x^\epsilon t_1 f c/N$. The total number of first frequencies is also at most $4x^\epsilon H_0$ since $b_1 t_1\le l_1<2Z_0$.

For each first frequency the equality modulo one fixes at most one class of $\kappa_2$ modulo $b_2/(b_2,f)$, again by invertibility. This gives at most $1+2x^\epsilon t_2 f/N$ choices. Multiply the term one by the first bound for the number of $\kappa_1$ and the other term by the second bound. Dividing by $f t_1t_2$ gives at most $2x^\epsilon c/N+8x^{2\epsilon}H_0/N$. The two triples and $f$ have $x^{o(1)}$ choices by Lemma~\ref{lem:ordinary}. Summing proves the claim.
\end{proof}

\begin{definition}[Sum at a fixed factor]\label{def:shorter_scale_group}
For a group of Definition~\ref{def:good_divisor} and a box of Definition~\ref{def:shorter_variable_scale}, take $B_r(m)$ as in Definition~\ref{def:group} with the new groups, scale and terms. Allow arbitrary units $z_l$ and complex coefficients $|\eta_l|\le1$.
\end{definition}

\begin{lemma}[Second moment]\label{lem:shorter_scale_second_moment}
For Definition~\ref{def:shorter_scale_group}, $\sum_{r,m}|B_r(m)|^2\le x^{2\epsilon+o(1)}UV^2(M(U+H_0)/(H_0^2N)+\sqrt U V)$.
\end{lemma}
\begin{proof}
The transform estimates of Lemma~\ref{lem:transforms} hold since they used only the smooth cutoff at $N>1$ and the coefficient bounds. As in Lemma~\ref{lem:modulus_split_ranges}, each $l$ has at most $H_0 x^{\epsilon+o(1)}$ indices of weight at most $x^{o(1)}/(H_0t)$ in absolute value. These facts use $bt\le l<2Z_0$ and the divisor bound.

Expand the square and fix $r,v_1,v_2$. On the units modulo $D$, the phase is $\mathrm e(A m^{-1}/D)$ by Definition~\ref{def:phase_difference}. The terms vanish elsewhere. The product of the transform with the conjugate transform satisfies Definition~\ref{def:compact} by the derivative estimates. Lemma~\ref{lem:squarefree_completion} bounds each resulting sum over $m$ in absolute value by $x^{o(1)}(M/C+\sqrt D)/(H_0^2 t_1t_2)$. Summing the first term over indices gives at most $x^{2\epsilon+o(1)}M(c+H_0)/(H_0^2N)$ by Lemma~\ref{lem:denominator_sum}. For the second term use $D\le r v_1v_2\ll UV^2$ and the index count to obtain $x^{2\epsilon+o(1)}\sqrt U V$.

Here $c=r(v_1,v_2)$ and $V/2<v_i<2V$ by the dyadic bounds. The sum of $(v_1,v_2)$ is $O(V^2\log(2+2V))$ by the divisor sum in Lemma~\ref{lem:group_second_moment}. Summing the two terms over $v_1,v_2$ and the $O(U)$ choices of $r$ now gives the claim.
\end{proof}

\begin{lemma}[Exponents]\label{lem:shorter_scale_exponents}
In each nonempty group of Definition~\ref{def:good_divisor} at the scale of Definition~\ref{def:shorter_variable_scale}, $(U+H_0)/N+H_0^2\sqrt U V/M\le x^{-1/1000+o(1)}$.
\end{lemma}
\begin{proof}
We have $U\le W_0 x^{431/1000}$ and $Z_0\le W_0x^{544/1000}$, with $W_0=x^{o(1)}$ by Lemma~\ref{lem:mass}. Hence $U/N\le x^{-1/1000+o(1)}$ and $H_0/N=Z_0/N^2\le x^{-320/1000+o(1)}$. Since $V<2v\le2x^{142/1000}$, the identity $H_0^2\sqrt U V/M=Z_0^{5/2}\sqrt V/(xN)$ gives an exponent at most $(5\cdot544/2+142/2-1000-432)/1000+o(1)=-1/1000+o(1)$. This proves the sum bound.
\end{proof}

\begin{lemma}[Projection at the shorter scale]\label{lem:shorter_scale_projection}
For every box $\mathcal B$ of Definition~\ref{def:shorter_variable_scale}, the projections of Definition~\ref{def:projected} satisfy $\sum_{l\in\mathcal L_1}\max_{(z,l)=1}|\mathcal P_l(f_{\mathcal B};z)|\le x^{1-1/2000+o(1)}$.
\end{lemma}
\begin{proof}
In each group choose $z_l$ attaining the maximum and choose $\eta_l$ rotating the projection to its absolute value. The expansion of Lemma~\ref{lem:long_expand} applies unchanged. Its cancellation at zero uses $d>Q$ and the truncation uses the transform bounds just verified for $N>1$. Thus the group contributes $\sum_{r,m}\xi_m B_r(m)+O(x^{-2})$ by taking $A=6$ in that expansion as in Lemma~\ref{lem:long_variable_bound}.
We have
\[
\begin{aligned}
|\sum_{r,m}\xi_m B_r(m)|^2
&\le(\sum_{r,m}|\xi_m|^2)\sum_{r,m}|B_r(m)|^2\\
&\le x^{o(1)}UM\sum_{r,m}|B_r(m)|^2\\
&\le x^{2+2\epsilon+o(1)}((U+H_0)/N+H_0^2\sqrt U V/M)\\
&\le x^{2-1/1000+2\epsilon+o(1)}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from Lemma~\ref{lem:transforms} on the $O(UM)$ possible pairs.
The third step follows from Lemma~\ref{lem:shorter_scale_second_moment} with $UVM=xH_0$.
The last step follows from Lemma~\ref{lem:shorter_scale_exponents}.

Take square roots and sum over $O(\lambda^2)$ groups. Letting $\epsilon$ be arbitrarily small gives the claim by Definition~\ref{def:uniform}.
\end{proof}

\subsection{Selecting a divisor from two roots}

\begin{definition}[Largest coordinates]\label{def:largest_coordinates}
Use $F_*$ and $(a_*,\theta_*,u^*)$ of Definitions~\ref{def:polynomial_coefficients} and~\ref{def:polynomial_parameters}. On a retained root of $X_j$ at site $i$ put $y:=(s t_h/a_*)_{h\in J_i}$ in increasing order of the indices $h$. For $y\in\Delta_{33}$ let $U_k(y)$ be 290 times the sum of its $k$ largest coordinates.
\end{definition}

\begin{definition}[Cutoffs on the roots]\label{def:root_cutoff}
Set $\mathcal K:=\{(1,0),(2,14),(3,29),(4,35),(5,42),(7,46)\}$. If $U_8(y)>284$ put $m(y):=290$. Otherwise let $m(y):=\max_{(k,d)\in\mathcal K}(U_k(y)-d)$.
\end{definition}

\begin{definition}[Two lists]\label{def:lists}
For $y,y'\in\Delta_{33}$ take lists $\xi,\xi'$ of 33 nonnegative numbers each, with $\xi_h\le290 y_h$ and $\xi'_h\le290 y'_h$. Let $\gamma$ be their combined sum. Suppose $431<\gamma\le544$ and put $a':=\gamma-431$. Call an entry small if it is at most 29 and medium if it belongs to $(29,142]$.
\end{definition}

\begin{definition}[Subset sums]\label{def:subset}
In Definition~\ref{def:lists} let $S'$ be the sum of all small entries. Use $F'$ for the largest sum of a subset of the remaining entries of the two lists with sum at most 142. Include the empty subset.
\end{definition}

\begin{lemma}[Small entries]\label{lem:small_subset}
If no subset of the two lists has sum in $[a',142]$, then $\gamma-S'>431+F'$.
\end{lemma}
\begin{proof}
We have $F'<a'$ by Definition~\ref{def:subset} and the hypothesis. If $F'+S'\ge a'$, start at a maximizing subset and add small entries until reaching $a'$. The sum is then less than $a'+29\le142$ by Definition~\ref{def:lists}. This contradicts the hypothesis. Hence $F'+S'<a'=\gamma-431$, proving the result.
\end{proof}

\begin{lemma}[One list]\label{lem:one_list}
Under the hypothesis of Lemma~\ref{lem:small_subset}, the entries above 29 in $\xi$ have sum at most $m(y)+F'/2$. The same bound holds for $\xi'$ with $y'$.
\end{lemma}
\begin{proof}
Let $k$ count the entries above 29 in $\xi$. The total of the list is at most 290 by Definition~\ref{def:lists}. If $U_8(y)>284$, the assertion follows from Definition~\ref{def:root_cutoff}. Otherwise at most one entry exceeds 142 by Definition~\ref{def:largest_coordinates}. Also $k\le7$. Indeed any four entries above 29 have sum greater than $116>a'$, so their sum must exceed 142. Two disjoint such groups would force $U_8(y)>284$.

For $k\le1$ the bound follows from $m(y)\ge U_1(y)$. For $2\le k\le7$ use the pair $(j,d)\in\mathcal K$ with the least $j\ge k$. The sum in question is at most $U_j(y)\le m(y)+d$. We prove $F'\ge2d$ using the at least $k-1$ medium entries of this list. For $k=2$ a single medium entry exceeds $28$. For $k=3$ two medium entries have sum above $58$. If this sum exceeds 142, the larger entry exceeds 71, again giving the bound.

For $4\le k\le7$ the required bounds for $F'$ are respectively $70,84,92,92$. If all medium entries together sum to at most 142, use their sum, which exceeds $29(k-1)$. Otherwise take a subset of the medium entries of least cardinality $j'$ with sum above 142. If $j'\ge3$, removing its smallest entry leaves a sum at most 142 and greater than $142(j'-1)/j'\ge284/3$. This suffices for each $k$.

If $j'=2$, one member $w'$ exceeds 71. This settles $k=4$. For $k\ge5$ suppose $F'<2d$. Every other medium entry added to $w'$ gives a sum above $100>F'$, so the sum must exceed 142. Each such entry exceeds $142-w'\ge142-F'>142-2d$. This lower bound also holds for $w'$ and for any entry above 142. The $k$ entries would sum to more than $k(142-2d)\ge290$, a contradiction. Thus $F'\ge2d$. Exchanging the lists preserves the hypothesis and $F'$, giving the second assertion.
\end{proof}

\begin{lemma}[Divisor interval]\label{lem:two_list}
In Definition~\ref{def:lists}, if $m(y)+m(y')\le431$, some subset has sum in $[\gamma-431,142]$.
\end{lemma}
\begin{proof}
Otherwise Lemma~\ref{lem:one_list} gives $\gamma-S'\le m(y)+m(y')+F'\le431+F'$. This contradicts Lemma~\ref{lem:small_subset}.
\end{proof}

\begin{definition}[Excluded rectangles]\label{def:rectangles}
For $0\le j\le38$ set $t'_j:=\min(141+4j,290)$. For $1\le j\le38$ let $A_j:=\{y:t'_{j-1}<m(y)\le t'_j\}$ and $B_j:=\{y:m(y)>431-t'_j\}$ in $\Delta_{33}$. Exclude the ordered pairs in $\bigcup_{j=1}^{38}A_j\times B_j$.
\end{definition}

\begin{lemma}[A divisor for each retained pair]\label{lem:good_divisor}
For large $x$ every term in Definition~\ref{def:progressions} from a pair outside Definition~\ref{def:rectangles} with $l=W_0q>Q$ has $l\in\mathcal L_1$.
\end{lemma}
\begin{proof}
For the pair $(y,y')$ of Definition~\ref{def:largest_coordinates}, $m(y')\le290$. Thus $m(y)+m(y')\le431$ if $m(y)\le141$. Otherwise $y$ belongs to exactly one $A_j$ and $y'\notin B_j$, giving the same inequality.

In the expansion of Lemma~\ref{lem:coefficients}, assign each prime of $q$ to one retained root coordinate divisible by it, choosing one occurrence when there are two. The products assigned to the 66 coordinates have product $q$ since it is squarefree. Take $1000/\lambda$ times the logarithms of these products for the lists of Definition~\ref{def:lists}. Each entry is bounded by the corresponding $290 y_h$ or $290 y'_h$ since $1000a_*=290$. The proof of Lemma~\ref{lem:sizes} gives $q\le x^{544/1000}$ term by term. Also $q>Q/W_0=x^{1/2+o(1)}$ by Definition~\ref{def:ranges} and Lemma~\ref{lem:mass}. Hence $\gamma=1000\log q/\lambda$ satisfies the required bounds.

By Lemma~\ref{lem:two_list}, the product $v$ associated to some subset divides $q$ and satisfies $q/x^{431/1000}\le v\le x^{142/1000}$. Thus $r:=W_0q/v\le W_0 x^{431/1000}$. The squarefreeness and coprimality in Definition~\ref{def:good_divisor} follow from the root restrictions as in Lemma~\ref{lem:classes}. This proves $l\in\mathcal L_1$.
\end{proof}

\subsection{A bound for the excluded products}

\begin{definition}[Functions on the simplex]\label{def:retained_functions}
Use Definition~\ref{def:largest_coordinates}. Take real functions $f$ on $\Delta_{33}$ given by finite linear combinations of indicators of sets cut out by linear inequalities, strict or weak. Extend $f$ by zero. Put $X(f)_i:=\A_{J_i}(V_i^* f(y))$ with $V_i^*$ of Definition~\ref{def:single_site_test}.
\end{definition}

\begin{definition}[Two forms]\label{def:two_forms}
Put $E:=V_{34}(F_*)$ and $(f,h)_*:=(34a_*/I(F_*))\int_{\Delta_{33}} E^2 f h$. Set $\|f\|_*^2:=(f,f)_*$ and $H(A):=\|\ind_A\|_*^2$. Use $P_x(f,h):=(X(f),X(h))_x$ in the inner product of Definition~\ref{def:interval}.
\end{definition}

\begin{lemma}[Root integrals]\label{lem:retained_integral}
For fixed $f,h$ of Definition~\ref{def:retained_functions}, $(s/I(F_*))\sum_i\langle V_i^* f,V_i^* h\rangle_x\to(f,h)_*$.
\end{lemma}
\begin{proof}
Expand both erased coordinates as in Lemma~\ref{lem:interval_mass}. The factors $f,h$ are bounded. The removal of coprimalities still costs $o(1)$ by Lemma~\ref{lem:mass}. The additional boundaries lie in finitely many hyperplanes of measure zero, so the grid argument of Lemma~\ref{lem:mass_full} gives the integral of $V_i(F_{a_*})^2 f(y)h(y)$ in the retained coordinates. By symmetry of the polynomial in Definition~\ref{def:polynomial_coefficients} all 34 integrals are equal. The change of variables in Definition~\ref{def:rescale} gives $\rho_{a_*}^{33}$ in the volume and $\rho_{a_*}^{-32}$ in the squared marginal. Multiplication by $s$ leaves $a_*$, proving the limit by Definition~\ref{def:two_forms}.
\end{proof}

\begin{lemma}[Prime norm]\label{lem:retained_cap}
For fixed $f$ of Definition~\ref{def:retained_functions}, $\limsup_x P_x(f,f)\le(100/21)\|f\|_*^2$.
\end{lemma}
\begin{proof}
Choose $0<sz<21/100$. Use the extension in the proof of Lemma~\ref{lem:interval_norm_bound} with the single array $V_i^* f(y)$ and denominator $m_{i,z}$. The array after extension is bounded by $\|F_{a_*}\|_\infty\|f\|_\infty m_{i,1}/m_{i,z}$, which is bounded uniformly by Lemma~\ref{lem:available_mass}. The full exponent is at most $a_*+sz<1/2$. Erasing on primes gives $X(f)_i$, so Lemma~\ref{lem:ordinary} gives the upper bound $\sum_i\langle V_i^* f,V_i^* f/m_{i,z}\rangle_x+o(1)$ for $b^{34}D_x P_x(f,f)$. Replacing $m_{i,z}$ by $z$ costs $o(1)$ by Lemma~\ref{lem:available_mass} and the same boundedness. Lemmas~\ref{lem:retained_integral} and~\ref{lem:mass_full} give an upper limit $\|f\|_*^2/(sz)$ after division. Take $sz$ up to $21/100$.
\end{proof}

\begin{definition}[Centered difference]\label{def:centered}
For the two bilinear forms in Definition~\ref{def:two_forms} and fixed functions $f,h$ put $C_x(f,h):=(50/21)(f,h)_*-P_x(f,h)$.
\end{definition}

\begin{lemma}[Bilinear estimate]\label{lem:centered_bilinear}
For fixed $f,h$ in Definition~\ref{def:retained_functions} we have
\[
 \limsup_x|C_x(f,h)|\le(50/21)\|f\|_*\|h\|_*.
\]
\end{lemma}
\begin{proof}
For $f=h$, use $P_x(f,f)\ge0$ and Lemma~\ref{lem:retained_cap} in Definition~\ref{def:centered}. When one norm is zero the claim follows by Cauchy--Schwarz for both forms and the same upper bound. Otherwise divide each function by its norm. For the resulting unit vectors $u,v$, polarization gives $4 C_x(u,v)=C_x(u+v,u+v)-C_x(u-v,u-v)$. The two squared norms sum to four by the parallelogram identity. Apply the diagonal estimate and restore the two norms.
\end{proof}

\begin{definition}[Symmetric matrix]\label{def:symmetric_q}
Let $q_{jl}$ be the entries in $Q_x=\sum_{j,l=0}^{80} q_{jl}(X_j,X_l)_x$, obtained by expanding Definition~\ref{def:quadratic} at the parameters of Definition~\ref{def:polynomial_parameters} and splitting each cross term equally. Set $l_j:=\alpha_j+u_j^*$ and $\rho_j:=u_j^*/l_j$ for $1\le j\le40$.
\end{definition}

\begin{lemma}[Entries]\label{lem:entries_q}
For $j\le l$, $q_{0l}=1$, $q_{jl}=\rho_j+d_l\rho_l/l_j$ for $1\le j\le l\le40$, $q_{jl}=\max(0,u_j^*-u_{81-l}^*)/l_j$ for $1\le j\le40<l$, and $q_{jl}=0$ for $j>40$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:quadratic} the first term supplies one in row zero except at column zero, where it supplies two. The subtraction of $\|D\|_x^2$ removes one at $(0,0)$ and $\rho_l$ at columns $1\le l\le40$ of this row. The terms with $C_k$ restore $\sum_{k\ge l}v_k/l_l=\rho_l$ there by Definition~\ref{def:price}.

For $1\le j\le l\le40$ the terms with $C_k$ give $\rho_j+\rho_l$ by the same telescoping. The subtraction gives $-\rho_j\rho_l$, and the last two squares contribute $u_l^*(d_jd_l-\alpha_j\alpha_l)/(l_j l_l)$ by Definition~\ref{def:partial}. Since $d_jd_l-\alpha_j\alpha_l=d_l-\alpha_j$ and $1-\rho_j=\alpha_j/l_j$, the total is $\rho_j+d_l\rho_l/l_j$.

For $1\le j\le40<l$, only $j\le k\le80-l$ contribute through $C_k$ since $X-Y_k$ contains $X_l$ exactly for $k\le80-l$. Summing $v_k/l_j$ over this range gives the positive part in the statement by monotonicity of $u^*$. No product has both indices above 40. This accounts for all coefficients in Definition~\ref{def:symmetric_q}.
\end{proof}

\begin{lemma}[Monotone rows]\label{lem:monotone_q}
Every row of Definition~\ref{def:symmetric_q} starts at one, is nonincreasing and ends at a nonnegative value.
\end{lemma}
\begin{proof}
All entries are nonnegative by Lemma~\ref{lem:entries_q}, and symmetry gives the first column. By Definitions~\ref{def:interval_masses_and_lengths} and~\ref{def:polynomial_parameters}, $\alpha_l$ increases while $d_l,u_l^*,\rho_l$ are nonincreasing in the lower half. For a fixed row $1\le j\le40$ and $1\le l\le j$, the entry is $(u_l^*+d_j\rho_j)/(\alpha_l+u_l^*)$. This is at most one and decreases weakly with $l$ since $0\le d_j\rho_j<\alpha_l$. For $j\le l\le40$ the product $d_l\rho_l$ decreases weakly, and the entry is at least $\rho_j$. Beyond column 40 the entries are at most $\rho_j$ and decrease weakly as $u_{81-l}^*$ increases. For a row $j>40$ the entries up to column 40 are $\max(0,1-(\alpha_l+u_{81-j}^*)/(\alpha_l+u_l^*))$ for $l\ge1$. While positive they decrease weakly with $l$ by the same quotient comparison, and stay zero once $u_l^*\le u_{81-j}^*$. The other entries there are zero. Row zero is constant.
\end{proof}

\begin{definition}[Interval indicators]\label{def:cut_indicators}
Put $p_j(y):=\ind_{a_*\sum_h y_h\in I_j}$ for the intervals in Definition~\ref{def:partition}. For bilinear $T$ on this function space put $Q(T;A,B):=\sum_{j,l=0}^{80} q_{jl}T(p_j\ind_A,p_l\ind_B)$ for sets with indicators in this class.
\end{definition}

\begin{definition}[Initial segments]\label{def:segments}
For $0<\sigma\le1$ put $e_j(\sigma):=\max\{l:q_{jl}\ge\sigma\}$. For integers $n\ge0$ put $c_n:=\binom{2n}n/4^n$ and for $n<0$ put $c_n:=0$. Let $C':=\sum_{n=0}^{80} c_n^2$.
\end{definition}

\begin{lemma}[Coefficients of an initial segment]\label{lem:segments}
In Definition~\ref{def:segments}, $C'<5/2$ and $q_{jl}=\int_0^1\sum_{a=0}^{80}c_{e_j(\sigma)-a}c_{a-l}\d\sigma$.
\end{lemma}
\begin{proof}
The binomial expansion $(1-t)^{-1/2}=\sum_{n\ge0}c_n t^n$ has square $(1-t)^{-1}$. Hence the inner sum equals one for $l\le e_j(\sigma)$ and zero otherwise. By Lemma~\ref{lem:monotone_q} this is $\ind_{\sigma\le q_{jl}}$, giving the integral. For the constant, start with $c_0=1$ and multiply successively by $(2n-1)/(2n)$ for $n=1,\ldots,80$. Adding the squares with denominator $16^{80}$ gives $\lfloor1000 C'\rfloor=2464$, proving the bound.
\end{proof}

\begin{lemma}[One rectangle]\label{lem:one_rectangle}
For fixed $A,B$ as in Definition~\ref{def:cut_indicators}, $\limsup_x[Q((\cdot,\cdot)_*;A,B)-Q(P_x;A,B)]\le6\sqrt{H(A)H(B)}$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:centered}, the difference equals $Q(C_x;A,B)-(29/21)Q((\cdot,\cdot)_*;A,B)$. The subtracted term is nonnegative by Lemma~\ref{lem:monotone_q} and the nonnegative indicators. For fixed $\sigma$ in Definition~\ref{def:segments} put $f_a:=\ind_A\sum_j c_{e_j(\sigma)-a}p_j$ and $h_a:=\ind_B\sum_l c_{a-l}p_l$. The $p_j$ are disjoint and sum to one on the simplex. Thus $\sum_{a=0}^{80}\|f_a\|_*^2\le C'H(A)$ and $\sum_{a=0}^{80}\|h_a\|_*^2\le C'H(B)$ since each nonnegative index occurs at most once for a fixed interval. Cauchy--Schwarz in $a$ therefore gives $\sum_a\|f_a\|_*\|h_a\|_*\le C'\sqrt{H(A)H(B)}$ for each $\sigma$.

By Lemma~\ref{lem:segments}, bilinearity expresses $Q(C_x;A,B)$ as the integral over $[0,1]$ of $\sum_a C_x(f_a,h_a)$. The integrand is constant on finitely many intervals independent of $x$.
We have
\[
\begin{aligned}
\limsup_x |Q(C_x;A,B)|
&\le\int_0^1\sum_{a=0}^{80}\limsup_x|C_x(f_a,h_a)|\d\sigma\\
&\le(50/21)\int_0^1\sum_{a=0}^{80}\|f_a\|_*\|h_a\|_*\d\sigma\\
&\le(50/21)C'\sqrt{H(A)H(B)}.
\end{aligned}
\]
The first step follows from subadditivity of the upper limit for this finite sum.
The second step follows from Lemma~\ref{lem:centered_bilinear}.
The last step follows from integrating the uniform bound for the sum of norm products.

Lemma~\ref{lem:segments} gives $C'<5/2$, so $(50/21)C'<125/21<6$. The subtracted term can only decrease the upper limit. Thus $\limsup_x[Q((\cdot,\cdot)_*;A,B)-Q(P_x;A,B)]\le6\sqrt{H(A)H(B)}$.
\end{proof}

\subsection{The mass of the excluded rectangles}

\begin{definition}[Coordinate sums]\label{def:tail_sum}
For $1\le k\le8$ and $0\le t<290$ let $T_k(t):=\binom{33}k H(\{y:290\sum_{h=1}^k y_h\ge t\})$, with $H$ of Definition~\ref{def:two_forms}. Put $T_k(t):=0$ for $t\ge290$.
\end{definition}

\begin{definition}[Upper bound for a tail]\label{def:upper_tail}
For $t\ge0$ put $H'(t):=\min(1023/1000,T_8(284)+\sum_{(k,d)\in\mathcal K}T_k(t+d))$, using Definition~\ref{def:root_cutoff}.
\end{definition}

\begin{lemma}[Largest coordinates]\label{lem:upper_tail}
For all $t\ge0$, $H(\{m>t\})\le H'(t)$.
\end{lemma}
\begin{proof}
By symmetry in Definition~\ref{def:two_forms}, the full mass is $a_*M(F_*)=G$. Lemma~\ref{lem:values} gives $G<1023/1000$. For each $k$, the event $U_k>t$ is a union over $k$ coordinates by Definition~\ref{def:largest_coordinates}. Each choice has the same mass by symmetry. Their sum is bounded by $T_k(t)$ by Definition~\ref{def:tail_sum}, since $U_k\le290$. The event $m>t$ requires $U_8>284$ or $U_k>t+d$ for one of the listed pairs. Adding the upper bounds gives the second term of Definition~\ref{def:upper_tail}, proving the claim.
\end{proof}

\begin{definition}[Marginal coefficients]\label{def:marginal_z}
Use $r,q^v$ from Definition~\ref{def:powers} in 33 variables. Form $z_{l,v}$ by expanding $(18!\sum_{i\in\mathcal I}\xi_i E_i)^2=\sum_{l,v}z_{l,v}r^l q^v$ using Definitions~\ref{def:monomial} and~\ref{def:polynomial_coefficients}. Put $d_*:=69!(18!)^2 I(F_*)$.
\end{definition}

\begin{definition}[Splitting the powers]\label{def:parts_tail}
For each $l,v$ of Definition~\ref{def:marginal_z}, $w\le v$ and $k$ of Definition~\ref{def:tail_sum}, put $b':=k+d(w)-1$, $j':=34-k+d(v-w)+l$ and
$Z_{l,v,w}:=z_{l,v}c(v,w)N(k,w)N(33-k,v-w)l!69!/(j'+b')!$.
\end{definition}

\begin{lemma}[Tail integral]\label{lem:tail_integral}
For $0\le t<290$, $T_k(t)=(34a_*/d_*)\binom{33}k\sum_{l,v,w} Z_{l,v,w}\mathcal D(j',b',1-t/290)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:monomial}, Definition~\ref{def:marginal_z} expands $(18!E)^2$. Split the powers between the first $k$ coordinates and the rest by the binomial formula, giving the factor $c(v,w)$ of Definition~\ref{def:indices}. For the powers $w$ on the first group, the integral up to a total $u$ is $N(k,w)u^{b'+1}/(b'+1)!$ by homogeneity and Lemma~\ref{lem:moment}. Its derivative is $N(k,w)u^{b'}/b'!$. At this total the integral over the other coordinates, including $r^l$, is $N(33-k,v-w)l!(1-u)^{j'-1}/(j'-1)!$ by rescaling and the same lemma.

Integrate the product of these densities from $t/290$ to one. With $z=1-u$ the integral of the variable part becomes the integral of $z^{j'-1}(1-z)^{b'}$ up to $1-t/290$. It equals $(j'-1)!b'!\mathcal D(j',b',1-t/290)/(j'+b')!$ by the binomial expansion in the proof of Lemma~\ref{lem:truncated_moments}, or by differentiating Definition~\ref{def:moment_cutoff_factor} and cancelling adjacent terms. The two density denominators cancel. Multiplying by $69!$ gives the factors in Definition~\ref{def:parts_tail}. Dividing by $d_*$ and multiplying by $34a_*\binom{33}k$ proves the formula.
\end{proof}

\begin{definition}[Integer bounds]\label{def:upper_integers}
For $1\le j\le38$ and the endpoints of Definition~\ref{def:rectangles} put $b_j':=H'(t'_{j-1})H'(431-t'_j)$. Let $r_j':=1+\lfloor10^{12}\sqrt{b_j'}\rfloor$.
\end{definition}

\begin{lemma}[Sum of the integer bounds]\label{lem:upper_integers}
We have $\sum_{j=1}^{38}\sqrt{H(A_j)H(B_j)}<9670091/10^{12}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:marginal_z}, compute the erased polynomial by adding $18!\xi_{a,v}c(v,u)a!d(u)!/(a+d(u)+1)!$ to the coefficient of $r^{a+d(u)+1}q^{v-u}$ for each $u\le v$. Square by summing over ordered pairs, adding the indices of the powers. The degrees $l+d(v)$ in the square are at most 36, so $j'+b'=33+l+d(v)\le69$. Thus the $Z_{l,v,w}$ in Definition~\ref{def:parts_tail} are integers by Definition~\ref{def:moment_recurrence}.

For each argument $t<290$ in Definition~\ref{def:upper_tail}, multiply the sum in Lemma~\ref{lem:tail_integral} by $290^{69}$. For each $Z_{l,v,w}$ use the multiplier
$290^{69-j'-b'}\sum_{a=j'}^{j'+b'}\binom{j'+b'}a(290-t)^a t^{j'+b'-a}$
by Definition~\ref{def:moment_cutoff_factor}. Multiply the resulting sum by $986\binom{33}k$ and divide by $100d_*290^{69}$ since $34a_*=986/100$. Compare the rational sum of the tails to $1023/1000$ and take the smaller value. This gives both factors of $b_j'$ in Definition~\ref{def:upper_integers}.

For each $j$ take the unique positive integer $r$ with $(r-1)^2\le10^{24} b_j'<r^2$ by integer comparison. Adding these integers in consecutive groups of five, with three in the last group, gives $23$, $108226$, $2783934$, $2419407$, $3492523$, $864645$, $1321$ and $12$. Their sum is $9670091$. By Lemma~\ref{lem:upper_tail} and Definition~\ref{def:rectangles}, $H(A_j)H(B_j)\le b_j'$. Thus $r_j'/10^{12}$ is a strict upper bound for each square root, proving the claim.
\end{proof}

\begin{definition}[Excluded part]\label{def:excluded}
For each bilinear form $T$ in Definition~\ref{def:cut_indicators} define the contribution from the excluded rectangles by $Q^-(T):=\sum_{j=1}^{38} Q(T;A_j,B_j)$. Set $Q_x^-:=Q^-(P_x)$ and $Q^{\circ,-}:=Q^-((\cdot,\cdot)_*)$.
\end{definition}

\begin{theorem}[One-sided cost]\label{thm:excluded}
For each fixed tuple of Definition~\ref{def:shifts}, $\limsup_x(Q^{\circ,-}-Q_x^-)<58020546/10^{12}$.
\end{theorem}
\begin{proof}
The indicators in Definition~\ref{def:rectangles} belong to Definition~\ref{def:retained_functions}. Indeed $U_k$ is the maximum of finitely many linear functions, so all the sets are finite unions of intersections of linear inequalities. Their indicators are finite linear combinations of the required indicators by inclusion and exclusion. Thus Lemma~\ref{lem:one_rectangle} bounds the upper limit of the difference in Definition~\ref{def:excluded} by $6\sum_j\sqrt{H(A_j)H(B_j)}$. Lemma~\ref{lem:upper_integers} bounds this strictly by $6\cdot9670091/10^{12}$, as claimed.
\end{proof}

\subsection{A signed sum with both unrestricted scales small}

\begin{definition}[Remaining coefficients]\label{def:sharp_coefficients}
At the parameters of Definition~\ref{def:largest_coordinates} put $Q_x^\sharp:=Q_x-Q_x^-$ and $Q^{\circ,\sharp}:=Q^\circ-Q^{\circ,-}$. Expand $Q_x^\sharp$ by Definition~\ref{def:progressions}, using the ordered products of Definition~\ref{def:cut_indicators}. Denote the coefficients by $w_i^\sharp(q,z)$.
\end{definition}

\begin{definition}[Remaining sums]\label{def:sharp_sums}
Let $\mathcal R_x^\sharp$ and $\mathcal T^\sharp(f)$ be the quantities in Definitions~\ref{def:large_modulus_discrepancy} and~\ref{def:projected} with $w_i^\sharp$ in place of $w_i$. Keep $W,D_x,G,B,L,P$ for the original single square at $a_*$.
\end{definition}

\begin{lemma}[Support and sizes]\label{lem:sharp_coefficient_bounds}
For large $x$, Lemmas~\ref{lem:classes} and~\ref{lem:sizes} hold for $w_i^\sharp$. Each nonzero coefficient with $W_0q>Q$ has $W_0q\in\mathcal L_1$.
\end{lemma}
\begin{proof}
For the full simplex in both arguments of Definition~\ref{def:cut_indicators}, $Q(P_x;\Delta_{33},\Delta_{33})=Q_x$ since $a_*\sum_h y_h=sT_{J_i}$. The sets $A_j$ in Definition~\ref{def:rectangles} are disjoint. Thus subtraction in Definition~\ref{def:sharp_coefficients} keeps exactly the ordered root pairs outside the excluded rectangles. Lemma~\ref{lem:good_divisor} applies to every remaining term with $W_0q>Q$.

The difference is a fixed linear combination of products of bounded arrays. Multiplication by indicators does not enlarge the endpoints of the intervals. Hence Lemma~\ref{lem:coefficients} gives the same absolute coefficient bound as in Lemma~\ref{lem:classes}, with the same residues at each prime, including those of $W_0$. Squarefreeness and coprimality follow from the same root conditions. For every contributing product the bound on the sum of endpoints holds by Lemma~\ref{lem:interval_endpoint_bound}. The divisors of the two roots therefore give the two size bounds exactly as in Lemma~\ref{lem:sizes}.
\end{proof}

\begin{lemma}[Signed difference]\label{lem:sharp_sums}
We have $\mathcal R_x(a_*,\theta_*,u^*)=\mathcal R_x^\sharp+Q^{\circ,-}-Q_x^-+o(1)$.
\end{lemma}
\begin{proof}
For a product restricted as in Definition~\ref{def:excluded}, Lemma~\ref{lem:local} replaces the local product by the retained root integral with error $o(1)$ after multiplication by $b^{33}$. Lemma~\ref{lem:retained_integral} gives the corresponding form $(\cdot,\cdot)_*$ after summing and normalizing as in Lemma~\ref{lem:expected}. Consequently the contribution of $x/\varphi(W_0q)$ in Definition~\ref{def:signed} for the remaining coefficients tends to $Q^{\circ,\sharp}$.

Lemma~\ref{lem:sharp_coefficient_bounds} gives the same shift error and the same bound from Lemma~\ref{lem:weighted_prime_discrepancy} for $W_0q\le Q$ as in Lemma~\ref{lem:reduction}. The other moduli contribute $-\mathcal R_x^\sharp$ by Definition~\ref{def:sharp_sums}. Hence $Q_x^\sharp=Q^{\circ,\sharp}-\mathcal R_x^\sharp+o(1)$. Subtract this identity from the one in Lemma~\ref{lem:reduction} and solve for the full discrepancy to obtain the assertion.
\end{proof}

\begin{definition}[Shorter sum]\label{def:sharp_boxes}
Let $f_1$ be minus the sum of $f_{\mathcal B}$ over the boxes in $f_0$ of Definition~\ref{def:shorter} with both unrestricted scales at most $x^{432/1000}$. Put $T_x^\sharp:=\mathcal T^\sharp(f_1)$.
\end{definition}

\begin{lemma}[Discarding the longer scales]\label{lem:sharp_boxes}
For each fixed tuple of Definition~\ref{def:shifts}, $\mathcal R_x^\sharp=T_x^\sharp+o(1)$.
\end{lemma}
\begin{proof}
The prime powers and small conductors in Lemma~\ref{lem:powers} cost $o(1)$ for $w_i^\sharp$, since the proof uses the absolute coefficient and support bounds in Lemma~\ref{lem:sharp_coefficient_bounds}. Thus $\mathcal R_x^\sharp=\mathcal T^\sharp(\Lambda)+o(1)$. Apply the convolution identity of Lemma~\ref{lem:four_factor_identity} and the partition in Theorem~\ref{thm:balanced}. Lemma~\ref{lem:removed} used just the absolute coefficient bound and the modulus range, so it discards the same boxes. The divisor of Lemma~\ref{lem:sizes} still exists by Lemma~\ref{lem:sharp_coefficient_bounds}. Thus the splitting arguments in Lemmas~\ref{lem:modulus_split_ranges} and~\ref{lem:large_split} apply. The proofs of Lemmas~\ref{lem:long_variable_bound} and~\ref{lem:pair_saving} bound the sums of the maxima over the unit classes with the absolute coefficient bounds. As in Theorems~\ref{thm:four_only} and~\ref{thm:shorter}, this leaves $\mathcal T^\sharp(f_0)+o(1)$.

By Lemma~\ref{lem:sharp_coefficient_bounds} every modulus in this projection belongs to $\mathcal L_1$. For each box omitted in Definition~\ref{def:sharp_boxes}, Lemma~\ref{lem:shorter_scale_projection} gives an upper bound $x^{1-1/2000+o(1)}$ for the sum of the class maxima. The coefficients at each modulus have absolute sum $x^{o(1)}$ at most. The prefactor in Definition~\ref{def:projected} is $x^{-1+o(1)}$ by Lemmas~\ref{lem:mass} and~\ref{lem:mass_full}. The $O(\lambda^4)$ omitted boxes therefore cost $o(1)$, proving the assertion.
\end{proof}

\begin{theorem}[Unconditional reduction]\label{thm:sharp_score}
For every fixed tuple of Definition~\ref{def:shifts}, the single square of Definition~\ref{def:sharp_sums} has $0<B<22845801269/10^{12}$ and $P\ge1+162353454/10^{12}-\limsup_x T_x^\sharp$. The two unrestricted scales in $T_x^\sharp$ have product at most $x^{817/1000}$ and each is at most $x^{432/1000}$.
\end{theorem}
\begin{proof}
The budget follows from Lemma~\ref{lem:values} and Definition~\ref{def:budget}. The two limits on the scales are imposed in Definitions~\ref{def:shorter} and~\ref{def:sharp_boxes}. Lemmas~\ref{lem:sharp_sums} and~\ref{lem:sharp_boxes} express the full discrepancy as $T_x^\sharp+Q^{\circ,-}-Q_x^-+o(1)$. Theorem~\ref{thm:excluded} bounds the upper limit of $Q^{\circ,-}-Q_x^-$ by $58020546/10^{12}$. Subadditivity therefore bounds the upper limit of the discrepancy by $\limsup_x T_x^\sharp+58020546/10^{12}$.
We have
\[
\begin{aligned}
P&\ge S(a_*,\theta_*,u^*)-\limsup_x\mathcal R_x(a_*,\theta_*,u^*)\\
&\ge S(a_*,\theta_*,u^*)-58020546/10^{12}-\limsup_x T_x^\sharp\\
&\ge 1000220374/10^9-58020546/10^{12}-\limsup_x T_x^\sharp\\
&=1+162353454/10^{12}-\limsup_x T_x^\sharp.
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:reduction}.
The second step follows from the upper bound on the discrepancy.
The third step follows from Lemma~\ref{lem:third_choice_score}.
The last step follows from subtraction with denominator $10^{12}$.
\end{proof}

\begin{definition}[Frequencies at the shorter scales]\label{def:sharp_frequency}
Use Definition~\ref{def:pair_aggregate} for just the boxes of $f_1$, replacing $w_i$ by $w_i^\sharp$ throughout. Use the largest divisor $r\le W_0 x^{29/100}$ as in Definition~\ref{def:at_site}. Use $E_x^{\sharp,+}$ for the maximum of the resulting absolute values, or zero if empty.
\end{definition}

\begin{lemma}[Second moment]\label{lem:sharp_frequency}
We have $E_x^{\sharp,+}\preceq1$ and $|T_x^\sharp|\le C W_0\lambda^{79/2}\sqrt{E_x^{\sharp,+}}+o(1)$ for a constant $C$ depending only on the fixed data.
\end{lemma}
\begin{proof}
The paired scales still satisfy Lemma~\ref{lem:four_scales} since every box in $f_1$ occurs in $f_0$. Lemma~\ref{lem:sharp_coefficient_bounds} gives the divisor required for Lemma~\ref{lem:at_site}. Each residue at a prime outside $W_0$ is still one of the 33 specified differences, and the residue at a prime of $W_0$ is unchanged. Thus Lemma~\ref{lem:shifted_product} holds for the new classes. Together with the same coefficient bound this preserves the divisor and row estimates in Lemmas~\ref{lem:row_divisor_sum_bound} and~\ref{lem:restricted_row}. Consequently Lemma~\ref{lem:discarded} gives the same bound for discarded pairs and the same bound up to powers of $\lambda$ for the second moment.

The period and missing frequencies depend on the moduli and conductors as in Lemmas~\ref{lem:pair_period} and~\ref{lem:vanishing_correlation_frequencies}. Hence Lemma~\ref{lem:completion_pair} gives the approximation of Theorem~\ref{thm:pair_aggregate} with error $O(Y_0^{-1/3})$, proving the first assertion for Definition~\ref{def:sharp_frequency}. The minus sign of $f_1$ cancels the sign of the projection as in Lemma~\ref{lem:signed_sum_error}. The bound of Lemma~\ref{lem:group_value} still costs $x\lambda^{3/2}$ times the square root of the second moment. Multiplying by $O(\lambda^5)$ groups and boxes and the normalization $O(W_0\lambda^{33}/x)$ gives the second assertion since $W_0\lambda^{79/2}Y_0^{-1/6}=o(1)$.
\end{proof}

\begin{theorem}[Conditional bounds at the shorter scales]\label{thm:sharp_conditional}
For the square in Theorem~\ref{thm:sharp_score}, if $\limsup_x T_x^\sharp\le1/10000$, then $P\ge1+62353454/10^{12}$ and $L/B<997271/10^6$. If $E_x^{\sharp,+}=o(W_0^{-2}\lambda^{-79})$, then $P\ge1+162353454/10^{12}$ and $L/B<992894/10^6$. Either hypothesis gives infinitely many translates with at least two primes.
\end{theorem}
\begin{proof}
Under the first hypothesis Theorem~\ref{thm:sharp_score} gives the first score bound since $162353454-10^8=62353454$. Under the second, Lemma~\ref{lem:sharp_frequency} gives $T_x^\sharp=o(1)$, yielding the second score bound by the same theorem. Since $0<B<22845801269/10^{12}$, the respective ratios $(P-1)/B$ exceed $62353454/22845801269$ and $162353454/22845801269$. These exceed $2729/10^6$ and $7106/10^6$ respectively by multiplication. The identity $L/B=1-(P-1)/B$ gives both assertions. In either case $P>1$, so the translate conclusion follows as in Theorem~\ref{thm:sufficient}.
\end{proof}

\begin{theorem}[Necessary signed sum]\label{thm:sharp_necessary}
For the square in Theorem~\ref{thm:sharp_score}, if $L/B\ge1$ then $\limsup_x T_x^\sharp\ge162353454/10^{12}$. If only finitely many translates contain at least two primes then $\liminf_x T_x^\sharp\ge162353454/10^{12}$.
\end{theorem}
\begin{proof}
The first assertion follows from $P\le1$ by Definition~\ref{def:budget} and Theorem~\ref{thm:sharp_score}. In the second case Theorem~\ref{thm:necessary} gives a lower limit of at least $220374/10^9$ for the full discrepancy. By Lemmas~\ref{lem:sharp_sums} and~\ref{lem:sharp_boxes}, subtracting $Q^{\circ,-}-Q_x^-$ leaves $T_x^\sharp+o(1)$. The upper limit for the subtracted term is at most $58020546/10^{12}$ by Theorem~\ref{thm:excluded}. Subtraction gives the asserted lower limit.
\end{proof}

\subsection{Unconditional bounds with finer subdivisions}

\begin{definition}[Finer subdivisions]\label{def:finer}
Fix a positive even integer $n$. At $\theta=1/2$ use Definitions~\ref{def:partition}, \ref{def:interval_masses_and_lengths}, \ref{def:price}, \ref{def:partial}, \ref{def:quadratic} and~\ref{def:diagonal_value} with $n,n/2,n+1,n/2+1$ in place of $80,40,81,41$, respectively. Use $S_n$ for the resulting $S(a,1/2,u)$.
\end{definition}

\begin{lemma}[Lower bound with $n$ intervals]\label{lem:finer}
Under Definition~\ref{def:finer}, for $1/4<a\le3/10$ and $u_1\ge\cdots\ge u_{n/2}\ge0$, $P\ge S_n$.
\end{lemma}
\begin{proof}
The partition satisfies $\tau_{n-k}+\tau_k=1/2$ for $0\le k\le n$ and $\tau_{n/2}=1/4$. Thus the products in the new $Q_x$ have endpoint sum at most $1/2$ by the three cases in Lemma~\ref{lem:interval_endpoint_bound}. Lemma~\ref{lem:interval_products_up_to_half} gives the limit $Q^\circ$. The completion in Lemma~\ref{lem:completion} uses $\sum_{k=j}^{n/2}v_k=u_j$ and $A_k'+B_k'=C_k$, both unchanged. In Lemma~\ref{lem:residual_squares_bound} the two sets of indices lie in $[1,n/2]$ and $[n/2+1,n]$. They remain disjoint, so Lemma~\ref{lem:interval_norm_bound} gives the costs $R_k$ and the resulting bound $P\ge Q^\circ-\sum_k v_k R_k$. The calculation of the coefficient of each $g_j$ in Lemma~\ref{lem:diagonal} uses the same telescoping and $d_j+\alpha_j=1$. Hence the right side equals $S_n$.
\end{proof}

\begin{definition}[Two choices of the square]\label{def:fine_data}
Use $(F,a)=(F^-,a_-)$ of Definition~\ref{def:two_profiles} or $(F_*,a_*)$ of Definitions~\ref{def:polynomial_coefficients} and~\ref{def:polynomial_parameters}. Use $n=80\cdot4^l$ for $0\le l\le4$ in Definition~\ref{def:finer}. Put $D':=10^5$ and $b'_j:=1/\beta_j$ for $1\le j\le n/2$.
\end{definition}

\begin{definition}[Rational coefficients]\label{def:fine_rational_coefficients}
For $1\le j\le n/2$ put $z_j:=\lfloor D'\sqrt{\alpha_j b'_j g_j/h'_j}\rfloor$ if $h'_j>0$, and $z_j:=0$ otherwise. Set $m_j:=\max(0,z_j-\lceil D'\alpha_j\rceil)$ and $u_j:=\min_{1\le k\le j} m_k/D'$. Denote the number of positive $u_j$ by $k$.
\end{definition}

\begin{definition}[Integer sum]\label{def:fine_sum}
For the coefficients of Definition~\ref{def:fine_rational_coefficients} put $A:=\lfloor10^{18}g_0\rfloor+\sum_{j=1}^k\lfloor10^{18}(g_j u_j/(\alpha_j+u_j)-u_j h'_j/b'_j)\rfloor$ and $p:=\lfloor A/10^6\rfloor$. Denote the two pairs $(k,p)$ in the order of Definition~\ref{def:fine_data} by $(k_-,p_-)$ and $(k_*,p_*)$ in this subsection.
\end{definition}

\begin{lemma}[Two score bounds]\label{lem:fine_data}
For every row of Table~\ref{tab:subdivision_bounds} the pairs of Definition~\ref{def:fine_sum} have the listed values. The scores satisfy $10^{12}P_-\ge p_-$ and $10^{12}P\ge p_*$ for the respective squares.
\end{lemma}
\begin{proof}
For each square use the coefficients of Definition~\ref{def:fine_data}. Compute $d:=\xi^\top\mathcal U\xi$ and expand $V(t):=\xi^\top\mathcal V_t\xi$ by Lemmas~\ref{lem:monomial} and~\ref{lem:truncated_moments} as in Lemma~\ref{lem:polynomial_norm}. By Definition~\ref{def:moment_cutoff_factor}, $V(t)=\sum_{h=33}^{69}c_h t^h$ with integer coefficients by Lemma~\ref{lem:integers} and its factorial calculation. At $\tau_j/a=v/w$ in lowest terms, use the fraction $a\sum_{h=33}^{69}c_h v^h w^{69-h}/(d w^{69})$ for $\Gamma_a(\tau_j)$ by Lemma~\ref{lem:forms}. The initial value gives $g_0$. Subtraction of successive fractions gives the remaining $g_j$ and hence $h'_j$.

For each positive $h'_j$ use the unique integer $z\ge0$ with $z^2h'_j\le(D')^2\alpha_j b'_j g_j<(z+1)^2h'_j$ in Definition~\ref{def:fine_rational_coefficients}. Taking successive minima up to the first zero gives the two columns of counts in Table~\ref{tab:subdivision_bounds}. At each index up to $k$ use integer division toward $-\infty$ in Definition~\ref{def:fine_sum}. The successive remainders of $A$ modulo $10^6$ in table order are $299406,833959,249504,574569,102117$ for the first square and $091944,297259,671120,993508,608669$ for the second. The quotients give $p_-,p_*$.

By construction the coefficients are nonnegative and nonincreasing. Each rounding in the sum is downward, so $p/10^{12}\le A/10^{18}\le S_n$. Lemma~\ref{lem:finer} gives the score bound for each square, since the normalization of $W_-$ in Definition~\ref{def:two_normal} leaves its score unchanged.
\end{proof}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Integer bounds for the two squares and the mixture of Definition~\ref{def:two_mixed}.}
\label{tab:subdivision_bounds}
\begin{tabular}{|r|r|r|r|r|r|r|}
\hline
$n$ & $k_-$ & $p_-$ & $k_*$ & $p_*$ & $q$ & $r$\\ \hline
80&25&890850516163&28&807057898811&641010791132&26658411\\
320&101&890939365850&112&807233290762&641074722855&26655445\\
1280&406&890950675563&449&807258486516&641082860750&26655067\\
5120&1624&890952735718&1797&807263433164&641084343133&26654998\\
20480&6496&890953199111&7186&807264574888&641084676567&26654983\\
\hline
\end{tabular}
\end{table}

\begin{lemma}[Comparison at a prescribed budget]\label{lem:fine_mix}
For $1<y\le\sigma\le z\le152/125$, $10^{12}P_\sigma'\ge T'(z)p_-$ and $L_\sigma'/B_\sigma'\le(y-T'(y)p_-/10^{12})/(y-1)$, using $T'$ of Definition~\ref{def:two_profile_lower_coefficient}.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:two_profile_benchmark_bounds}, the smaller square contributes a proportion $t'\ge T'(\sigma)$ of the limiting mass, and the other prime contribution is nonnegative. Insert Lemma~\ref{lem:fine_data} and use $T'(\sigma)\ge T'(z)$. This proves the score bound. At $z=\sigma$ it gives the ratio bound with $y=\sigma$ since $G_\sigma'=\sigma$. The expression on the right decreases for $y>1$, since $T'$ is affine and the coefficient of $1/(y-1)$ is $1-T'(1)p_-/10^{12}>0$ by Table~\ref{tab:subdivision_bounds} and $T'(1)<1$. Replacing $\sigma$ by $y$ gives the second bound.
\end{proof}

\begin{theorem}[Unconditional comparison at the fixed budget]\label{thm:fine}
For every fixed tuple of Definition~\ref{def:shifts} and every $\sigma$ of Theorem~\ref{thm:fixed_budget_mixture}, the same weight has $B_\sigma'=\sigma-1>0$, $10^{12}P_\sigma'\ge q$ and $10^7 L_\sigma'/B_\sigma'<r$ in each row of Table~\ref{tab:subdivision_bounds}. In particular $P_\sigma'\ge641084676567/10^{12}$ and $L_\sigma'/B_\sigma'<26654983/10^7$.
\end{theorem}
\begin{proof}
The budget follows from Theorem~\ref{thm:fixed_budget_mixture}. Take $y=2431/2000$, $z=1215500413/10^9$ in Lemma~\ref{lem:fine_mix}. Evaluating the affine function of Definition~\ref{def:two_profile_lower_coefficient} at the two endpoints gives $T'(z)=577326622291/802344869349$ and $T'(y)=192442345097/267448289783$. Integer division of $577326622291p_-$ by $802344869349$ gives $q$ in each row. Multiplying the upper bound on the ratio by $10^7$ and taking integer parts gives $26658410$, $26655444$, $26655066$, $26654997$ and $26654982$. These are $r-1$ in the table. This proves the two inequalities and the last row gives the stated bounds.
\end{proof}

\begin{theorem}[Unconditional comparison at the two smaller budgets]\label{thm:fine_small}
At the two benchmarks of Theorem~\ref{thm:individual_square_budgets}, $10^{12}P_\sigma'$ is at least $878514855029$ and $855015430289$, respectively, with $10^6L_\sigma'/B_\sigma'$ strictly below $73163348$ and $7346224$. For the single square of Theorem~\ref{thm:sharp_score} the unconditional bounds are $P\ge807264574888/10^{12}$ and $L/B<9436361/10^6$.
\end{theorem}
\begin{proof}
For the mixture apply Lemma~\ref{lem:fine_mix} with $y=g_*/10^{12}$ and $z=(g_*+1)/10^{12}$ using the two values in Lemma~\ref{lem:values}. At $p_-=890953199111$, the integer parts of $T'(z)p_-$ are $878514855029$ and $855015430289$ by Definition~\ref{def:two_profile_lower_coefficient}. The integer parts of the ratio bounds times $10^6$ are $73163347$ and $7346223$, giving the strict bounds. The last row of Lemma~\ref{lem:fine_data} gives the single square score. By Lemmas~\ref{lem:values} and~\ref{lem:ratio}, $L/B\le1+192735425112/22845801268$. Multiplying by $10^6$ and taking the integer part gives $9436360$, as asserted.
\end{proof}

\subsection{Choosing the divisor according to the two scales}

\begin{definition}[Variable endpoints]\label{def:second_range}
Use the lists of Definition~\ref{def:lists} with $(y,y')$ outside the rectangles of Definition~\ref{def:rectangles}. Fix real $358\le a''\le431$ and put $b'':=645-a''$. Call a list entry large in this subsection if it exceeds 101.
\end{definition}

\begin{lemma}[Two maxima]\label{lem:largest_pair}
For Definition~\ref{def:second_range}, $m(y)+m(y')\le431$ and $\min(m(y),m(y'))\le214$.
\end{lemma}
\begin{proof}
The sum bound follows by the first argument of Lemma~\ref{lem:good_divisor}. If $m(y)>214$, its interval in Definition~\ref{def:rectangles} has right endpoint at least 217 since the preceding endpoint is 213. Thus $m(y')\le431-217=214$ outside the rectangles. This also proves the second assertion when $m(y)\le214$.
\end{proof}

\begin{lemma}[Second divisor interval]\label{lem:second_range}
In Definition~\ref{def:second_range}, a subset of the two lists has sum in $[\gamma-a'',b'']$.
\end{lemma}
\begin{proof}
Suppose otherwise. Let $S''$ be the sum of the entries at most 101 and $F''$ the largest sum at most $b''$ of a subset of the large entries, allowing zero. Then $S''+F''<\gamma-a''$. Indeed $F''<\gamma-a''$, and successive additions of entries at most 101 cannot pass from below $\gamma-a''$ to above $b''$ since $b''-(\gamma-a'')=645-\gamma\ge101$. Thus the large entries sum to more than $a''+F''$.

Each list has at most two large entries, since $3\cdot101>290$. Therefore the sum of the large entries in the first list is at most $U_2(y)\le m(y)+14$ by Definition~\ref{def:root_cutoff}, including the case $U_8(y)>284$. The other list gives the same bound with $y'$. Lemma~\ref{lem:largest_pair} bounds the combined sum by 459. If a large entry is at most $b''$, then $F''>101$ and the sum exceeds $358+101=459$, a contradiction.

Otherwise every large entry exceeds $b''\ge214$. At most one occurs in each list. At least two occur in total since their sum exceeds $a''\ge358$ and one entry is at most 290. It follows that both $U_1(y)$ and $U_1(y')$ exceed 214, contradicting Lemma~\ref{lem:largest_pair} since $m\ge U_1$.
\end{proof}

\begin{definition}[Choice of the common divisor]\label{def:common_divisor_choice}
For each box in $f_1$ of Definition~\ref{def:sharp_boxes} use $N,M$ of Definition~\ref{def:four_scales} and put $\nu:=1000\log N/\lambda$. Set $a'':=290$ for $\nu\le359$, $a'':=\nu-1$ for $359<\nu<432$ and $a'':=431$ for $\nu\ge432$.
\end{definition}

\begin{definition}[Groups at this scale]\label{def:adapt_group}
Group the $l=W_0q$ of $T_x^\sharp$ at each site as in Definition~\ref{def:at_site} using $w_l(z):=w_i^\sharp(q,z)$. In this grouping choose $r$ to be the largest divisor of $l$ at most $W_0 x^{a''/1000}$ with $a''$ from Definition~\ref{def:common_divisor_choice}. Use $v:=l/r$.
\end{definition}

\begin{lemma}[Complementary factor]\label{lem:adapt_v}
In Definition~\ref{def:adapt_group}, $r\ge\sqrt l$. For $359<\nu<432$ we have $v\le x^{(646-\nu)/1000}$, and for $\nu\ge432$ we have $v\le x^{142/1000}$.
\end{lemma}
\begin{proof}
The factorization in Lemma~\ref{lem:modulus_split_ranges} is available by Lemma~\ref{lem:sharp_coefficient_bounds}. Taking the largest permissible divisor gives $r\ge\sqrt l$ since $a''\ge290$. For $359<\nu<432$, choose a pair outside the rectangles contributing to the coefficient and assign the primes as in Lemma~\ref{lem:good_divisor}. The resulting lists satisfy Definition~\ref{def:second_range}. Lemma~\ref{lem:second_range} gives a divisor $v'$ of $q$ with $q/x^{a''/1000}\le v'\le x^{(645-a'')/1000}$. Hence $l/v'$ is permissible and $v\le v'$ by maximality. This gives the first bound since $645-a''=646-\nu$. For $\nu\ge432$ use the divisor of Definition~\ref{def:good_divisor} supplied by Lemma~\ref{lem:sharp_coefficient_bounds}. Maximality gives the second bound.
\end{proof}

\begin{lemma}[Scale ratios]\label{lem:adapt_length}
In Definition~\ref{def:adapt_group}, $U/N\le x^{-1/1000+o(1)}$, $N/r\le x^{146/1000+o(1)}$ and $Nv\le x^{646/1000+o(1)}$.
\end{lemma}
\begin{proof}
We have $U\le r\le W_0 x^{a''/1000}$. For $\nu\le359$ use $N\gg x^{1/3}$ by Lemma~\ref{lem:four_scales}. In the other ranges $a''\le\nu-1$. This proves the first bound since $W_0=x^{o(1)}$.

For $\nu\le359$ we have $v\le\sqrt l\le x^{272/1000+o(1)}$ by Lemma~\ref{lem:adapt_v}, giving $Nv\le x^{631/1000+o(1)}$. In the middle range the first complementary factor bound gives $Nv\le x^{646/1000}$. In the upper range the second gives $Nv\le x^{642/1000+o(1)}$ since $N\le\sqrt{2x}$ by Lemma~\ref{lem:four_scales}. Finally $N/r=Nv/l$ and $l>Q=x^{1/2+o(1)}$ by Definition~\ref{def:ranges}. This proves both remaining bounds.
\end{proof}

\begin{lemma}[Length of the frequency sum]\label{lem:adapt_length_h}
For $l_j=r v_j$ in one group of Definition~\ref{def:adapt_group} with the same $r$, $x^{1/1000}[l_1,l_2]/M\le x^{191/1000+o(1)}$.
\end{lemma}
\begin{proof}
Since $[l_1,l_2]\le l_1v_2$ and $MN=x$, the expression is at most $x^{1/1000} l_1 N v_2/x$. Definition~\ref{def:range_large} bounds $l_1$ by $x^{544/1000+o(1)}$. Lemma~\ref{lem:adapt_length} bounds $N v_2$ by $x^{646/1000+o(1)}$. The resulting exponent is $(1+544+646-1000)/1000+o(1)$.
\end{proof}

\subsection{Restoring a congruence on the common factor}

\begin{definition}[Characters on the second factor]\label{def:character_v}
For $l=rv$ in Definition~\ref{def:adapt_group}, use $\chi_v$ for the component modulo $v$ of a character $\chi$ modulo $l$. For an integer $y$ and a unit $z$ modulo $l$ define the kernel by
$K'_{r,v}(z;y):=\ind_{y\equiv z\bmod r}\varphi(v)^{-1}\sum_{\chi_v:d(\chi_v)>Q/r}\overline{\chi_v(z)}\chi_v(y)$.
\end{definition}

\begin{definition}[Added conductors]\label{def:added_conductors}
For a fixed box and $l$ in Definition~\ref{def:character_v}, put $\mathcal J_l:=\{d:d\mid l,\ d\le Q,\ (d,v)>Q/r\}$. Set $K_l^{\rm add}(z;y):=\varphi(l)^{-1}\sum_{\chi\bmod l:d(\chi)\in\mathcal J_l}\overline{\chi(z)}\chi(y)$.
\end{definition}

\begin{lemma}[Exact congruence]\label{lem:character_v}
We have $K'_{r,v}=K_l+K_l^{\rm add}$. For large $x$ every $d\in\mathcal J_l$ exceeds $x^{68/1000}$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:conductor}, $d(\chi_v)=(d(\chi),v)$ since $r,v$ are coprime and $l$ is squarefree. The component modulo $r$ has conductor at most $r$. Thus $d(\chi)>Q$ implies $d(\chi_v)>Q/r$. Sum first over all characters modulo $r$ using Lemma~\ref{lem:character_orthogonality}. The normalized sum is exactly the congruence indicator, including nonunits since $z$ is a unit. Multiplication by the other component gives Definition~\ref{def:character_v}. The terms with $d(\chi)>Q$ give $K_l$ and the remaining ones give Definition~\ref{def:added_conductors}. Finally $Q/r\ge x^{69/1000-o(1)}$ by Definitions~\ref{def:ranges} and~\ref{def:adapt_group}, proving the lower bound.
\end{proof}

\begin{definition}[Error for a box]\label{def:extra_box}
Fix a box $\mathcal B$ of $f_1$ and a modulus $l$ in Definition~\ref{def:added_conductors}. Set
$e_l':=\max_{(z,l)=1}|\sum_y f_{\mathcal B}(y)g(y/x)K_l^{\rm add}(z;y)|$.
Sum over the distinct moduli in Definition~\ref{def:adapt_group}, using the same choice of $r$ at all sites.
\end{definition}

\begin{lemma}[Unweighted error]\label{lem:extra_box}
Uniformly for the boxes of Definition~\ref{def:extra_box}, $\sum_l e_l'\ll x\lambda^{7-5H}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:character_v} we may take absolute values inside the character sum and include every conductor between $x^{68/1000}$ and $Q$. For each conductor $d$ put $k:=l/d$. A primitive character modulo $d$ induces just one character modulo $l$, with the extra restriction $(y,k)=1$ by Definition~\ref{def:conductor}. The denominator is $\varphi(k)\varphi(d)$ since $l$ is squarefree.

For each $k$ use $f_{\mathcal B}=\alpha*\beta$ of Definition~\ref{def:paired_convolutions}. Require $(m,k)=(n,k)=1$ in the corresponding factors. Separate $g(mn/x)$ by the Mellin inversion in Lemma~\ref{lem:bilinear}. For real $t$ denote the sums with these restrictions by $A_t:=\sum_m\alpha_m\chi^*(m)m^{-\mathrm i t}$ and $B_t:=\sum_n\beta_n\chi^*(n)n^{-\mathrm i t}$. Each coefficient is bounded by $O(\lambda\tau(j))$ at its argument $j$, since the box factors have at most one logarithm. By the divisor square estimate of Lemma~\ref{lem:bilinear} and the supports in Lemma~\ref{lem:four_scales}, the squared norms of the coefficients are $O(M\lambda^5)$ and $O(N\lambda^5)$.

Group $d$ in intervals $(D,2D]$ with $x^{68/1000}/2\le D\le Q$ and enlarge to all squarefree conductors in each interval after taking absolute values.
We have
\[
\begin{aligned}
\mathcal C_D(|A_t B_t|)
&\ll\lambda^5\sqrt{MN(M/D+D)(N/D+D)}\\
&\ll\lambda^5(x/D+\sqrt{xM}+\sqrt{xN}+D\sqrt x)\\
&\ll x\lambda^{5-5H}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz and Lemma~\ref{lem:character_large_sieve} applied to the two restricted sequences.
The second step follows from expanding the product with $MN=x$.
The last step follows from $M,N\ll x^{2/3}$ by Lemma~\ref{lem:four_scales} and the range of $D$.

The integral of the absolute Mellin transform is bounded as in Lemma~\ref{lem:bilinear}. The $O(\lambda)$ intervals and $\sum_{k\le X_*}1/\varphi(k)\ll\lambda$ by the calculation in Lemma~\ref{lem:unweighted_prime_discrepancy} give $O(x\lambda^{7-5H})$, as claimed.
\end{proof}

\begin{lemma}[Short divisors]\label{lem:short_divisors}
For $1\le y\le2x$ and large $x$, $\tau_4(y)\le16\sum_{d\mid y,\ d\le x^{2/5}}\tau_{1024}(d)$ in Definition~\ref{def:logarithmic}.
\end{lemma}
\begin{proof}
At most two prime factors of $y$, counted with multiplicity, exceed $x^{2/5}$ since $x^{6/5}>2x$. Place the remaining prime factors successively into groups of product at most $x^{2/5}$, starting a new group only when the next prime would exceed this bound after multiplication. Any two consecutive groups together have product above $x^{2/5}$. Thus six groups would give $y>x^{6/5}$ by pairing them consecutively. There are at most five groups.

The function $\tau_4$ is submultiplicative, since every ordered factorization of a product into four factors can be obtained by multiplying ordered factorizations of its two parts coordinatewise, distributing prime powers separately. Each removed prime costs four. If there are groups, choose a group product $d$ maximizing $\tau_4(d)$, and otherwise put $d:=1$. We obtain $\tau_4(y)\le16\tau_4(d)^5$. Take any five ordered factorizations of $d$ into four factors. At each prime power exactly dividing $d$, distribute the copies of the prime in order among the four factors for each of the five factorizations. Assign each copy to the index in $\{1,2,3,4\}^5$ recording its five positions. Multiplication of the assigned primes at each index gives an ordered factorization into $4^5=1024$ factors. Taking products at each fixed position in one coordinate recovers each original factorization. Thus the map is injective and $\tau_4(d)^5\le\tau_{1024}(d)$. The chosen $d$ occurs in the sum, proving the bound.
\end{proof}

\begin{lemma}[A unit class]\label{lem:extra_unit}
For $b\le X_*$ and $(z,b)=1$ we have $\sum_{y\le2x,\ y\equiv z\bmod b}\tau_4(y)\ll x\lambda^{1024}/b$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:short_divisors}. Only $(d,b)=1$ occurs by the unit condition. The integers $y/d$ belong to one class modulo $b$, giving at most $1+2x/(bd)$ choices. Since $bd\le X_*x^{2/5}=x^{944/1000+o(1)}$, this is $O(x/(bd))$. The remaining sum of $\tau_{1024}(d)/d$ is $O(\lambda^{1024})$ by summing over ordered factors, each bounded by $2x$. This proves the bound.
\end{proof}

\begin{lemma}[Weighted error]\label{lem:extra_weight}
Uniformly in Definition~\ref{def:extra_box}, $\sum_l300^{\omega(l)} e_l'\ll x\lambda^{-1000}$.
\end{lemma}
\begin{proof}
By the box restrictions of Definition~\ref{def:boxes}, $|f_{\mathcal B}(y)|\ll\lambda\tau_4(y)$ for $y\le2x$. In Definition~\ref{def:added_conductors}, retain the signs of the characters for each conductor. Lemma~\ref{lem:project} gives at most $3^{\omega(l)}$ pairs $b\mid d\mid l$. For each pair, applying Lemma~\ref{lem:extra_unit} to the progression and multiplying by $\varphi(b)\le b$ gives $O(x\lambda^{1025})$ before division by $\varphi(l)$. The kernel vanishes on nonunits. Hence $e_l'\ll6^{\omega(l)}x\lambda^{1025}/l$ using $l/\varphi(l)\le2^{\omega(l)}$.

Put $m_0:=6\cdot300^2$. The estimate at modulus $l$ gives $300^{2\omega(l)}e_l'\ll x\lambda^{1025}m_0^{\omega(l)}/l$. Summing over squarefree $l$ as in Lemma~\ref{lem:weighted_prime_discrepancy} gives $\sum_l300^{2\omega(l)}e_l'\ll x\lambda^{1025+m_0}$.
We have
\[
\begin{aligned}
\sum_l 300^{\omega(l)}e_l'
&\le(\sum_l e_l')^{1/2}(\sum_l300^{2\omega(l)}e_l')^{1/2}\\
&\ll(x\lambda^{7-5H})^{1/2}(\sum_l300^{2\omega(l)}e_l')^{1/2}\\
&\ll(x\lambda^{7-5H})^{1/2}(x\lambda^{1025+m_0})^{1/2}
&\ll x\lambda^{-1000}.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz.
The second step follows from Lemma~\ref{lem:extra_box}.
The third step follows from the weighted estimate with exponent $2\omega(l)$.
The last step follows from $5H-1032-m_0>2000$ by Definition~\ref{def:prime_average_parameters}.
\end{proof}

\begin{definition}[Sum with an exact congruence]\label{def:congruent}
Let $T_x'$ denote $T_x^\sharp$ of Definition~\ref{def:sharp_boxes} with $K_l$ replaced in each box by $K'_{r,v}$ from Definition~\ref{def:character_v}, choosing the factors separately for each box by Definition~\ref{def:adapt_group}.
\end{definition}

\begin{theorem}[Replacement of the kernel]\label{thm:congruent}
For every fixed tuple of Definition~\ref{def:shifts}, $T_x^\sharp=T_x'+o(1)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:character_v}, the difference in Definition~\ref{def:congruent} comes from the added conductors. For each box and site the absolute sum before normalization is $O(x\lambda^{-1000})$ by Lemmas~\ref{lem:sharp_coefficient_bounds} and~\ref{lem:extra_weight}. By Lemma~\ref{lem:mass_full} the multiplier $W_0/(x\lambda D_x)$ is $O(W_0\lambda^{33}/x)$. Summing over 34 sites and $O(\lambda^4)$ boxes gives $O(W_0\lambda^{-963})=o(1)$ by Lemma~\ref{lem:mass}.
\end{proof}

\subsection{Pairs whose difference is a multiple of the common divisor}

\begin{definition}[Separating the classes]\label{def:congruent_rows}
Use the groups of Definition~\ref{def:adapt_group} and the coefficients $b_l(n,z)$ of Definition~\ref{def:row_sums} with $w_l(z)=w_i^\sharp(q,z)$. Let $B_{r,a}(m)$ be the sum defining $B_r'(m)$ with $K'_{r,v}$ of Definition~\ref{def:character_v} and only $z\equiv a\bmod r$. Sum over $a\in\mathcal C_i(r)$ as in Definition~\ref{def:shifted_product}.
\end{definition}

\begin{definition}[Weighted second moment]\label{def:congruent_moment}
For each box, site and group in Definition~\ref{def:congruent_rows}, define the second moment by
$\mathcal D':=U\sum_{r,m}33^{\omega(r)}\sum_a|B_{r,a}(m)|^2/(xN)$.
For each pair in a square use $g_1,t_1,Y_0$ and the retention conditions of Definition~\ref{def:dispersion}. Let $T'$ denote $\sum_{r,a,m}\alpha_m B_{r,a}(m)$ in this group.
\end{definition}

\begin{lemma}[Contribution of a group]\label{lem:congruent_group}
For Definition~\ref{def:congruent_moment}, $|T'|\ll x\lambda^{3/2}\sqrt{\mathcal D'}$.
\end{lemma}
\begin{proof}
The classes for $w_l$ still satisfy $|\mathcal C_i(r)|\le33^{\omega(r)}$ by Lemma~\ref{lem:sharp_coefficient_bounds} and the residue argument in Lemma~\ref{lem:shifted_product}. Thus Cauchy--Schwarz gives $|\sum_a B_{r,a}(m)|^2\le33^{\omega(r)}\sum_a|B_{r,a}(m)|^2$. Apply Cauchy--Schwarz over $r,m$ as in Lemma~\ref{lem:group_value}. The squared coefficient sum is $O(UM\lambda^3)$ by Lemma~\ref{lem:four_scales}. The other sum is at most $(xN/U)\mathcal D'$ by Definition~\ref{def:congruent_moment}. Their product gives the bound upon taking square roots.
\end{proof}

\begin{lemma}[Omitted pairs]\label{lem:congruent_omitted}
Uniformly in Definition~\ref{def:congruent_moment}, $\mathcal D'\preceq1$ and the discarded pairs contribute $O(Y_0^{-1/3})$ in absolute sum.
\end{lemma}
\begin{proof}
The kernel in Definition~\ref{def:character_v} vanishes unless $(mn,l)=1$. On these units the set of characters is a union of full conductors by Lemma~\ref{lem:character_v}. The proof of Lemma~\ref{lem:kernel_bound} therefore gives the same bound by the sum over $b\mid l$. The classes satisfy Lemma~\ref{lem:shifted_product} by the same fixed shifts as in Lemma~\ref{lem:sharp_frequency}. Consequently the counts of Lemma~\ref{lem:row_class} and the bound of Lemma~\ref{lem:restricted_row} apply to absolute sums over all classes for this kernel. The restriction to a common $a$ only decreases these absolute sums.

The weight $33^{\omega(r)}$ is at most $\tau(r)^6$. Lemma~\ref{lem:row_divisor_sum_bound} holds with 52 in place of 46 in the weight on $r$. Indeed the divisor sum over $b\mid D_i(y)$ then costs $\tau(D_i(y))^{53}$ up to logarithmic factors. The exponent on this divisor count after inserting $Z_r(m)$ becomes $109$ in place of $103$, and Lemma~\ref{lem:logarithmic} applies with $34\cdot109$ after H\"older's inequality. Thus $\sum_{r,m}\tau(r)^{52} Z_r(m)\preceq x$.

In Lemma~\ref{lem:discarded} the scale comparison used for the restricted intervals is $UY_0\ll N$, which follows here from Lemma~\ref{lem:adapt_length}. The unrestricted absolute pair sum at $r,m$ before the extra weight is therefore at most $\tau(r)^{30}(N/U)Z_r(m)$ up to logarithmic factors. For the discarded pairs the two applications of Lemma~\ref{lem:restricted_row} with $j=0,16$ give $\tau(r)^{46}N Z_r(m)/(U\sqrt{Y_0})$ up to logarithmic factors as in Lemma~\ref{lem:discarded}. Multiply by $\tau(r)^6 U/(xN)$ and sum. The preceding bound with exponent 52 proves both assertions, since any fixed power of $\lambda$ is $O(Y_0^{1/6})$.
\end{proof}

\begin{definition}[Pairs in a common class]\label{def:difference_pair}
For a retained pair of Definition~\ref{def:congruent_moment} put $l_j:=rv_j$ and use integers $n_j$ and classes $z_j\equiv a\bmod r$, $j=1,2$. Restrict to $(n_j,l_j)=1$ and $n_2=n_1+rt$ for some integer $t$. Put $D:=[l_1,l_2]$ and $f(u):=g(un_1/N)g(un_2/N)$.
\end{definition}

\begin{lemma}[Range of the difference]\label{lem:difference_pair}
Among retained pairs, only those of Definition~\ref{def:difference_pair} contribute. They satisfy $N/(rY_0)<|t|\le16N/r\le x^{146/1000+o(1)}$.
\end{lemma}
\begin{proof}
The kernel of Definition~\ref{def:character_v} vanishes on nonunits. If both kernels are nonzero then $mn_1\equiv a\equiv mn_2\bmod r$. Since $m$ is a unit modulo $r$, this implies $r\mid n_2-n_1$. The lower bound follows from the retention condition on $|n_2-n_1|$ in Definition~\ref{def:dispersion}. The support in Lemma~\ref{lem:four_scales} gives the upper bound $16N/r$, and Lemma~\ref{lem:adapt_length} gives the last estimate.
\end{proof}

\begin{definition}[Two conductors]\label{def:difference_conductors}
In Definition~\ref{def:difference_pair} take $d_j\mid v_j$ with $d_j>Q/r$. Put $s_j:=d_j/(d_j,g_1)$. Let $K_j(m)$ be $K'_{r,v_j}(z_j;mn_j)$ with the characters on $v_j$ restricted to conductor $d_j$. For integral $h$ set $C'(h):=\sum_{m\bmod D} K_1(m)\overline{K_2(m)}\mathrm e(hm/D)$.
\end{definition}

\begin{definition}[Local functions]\label{def:local_difference}
For each $p\mid D$ put $\rho_p:=(D/p)^{-1}\bmod p$. On units $b$ modulo $p$ put $J_{pj}(b):=1$ if $p\nmid v_j$. For $p\mid v_j$ put $\epsilon_j:=\ind_{p\mid d_j}$ and $J_{pj}(b):=\epsilon_j\ind_{bn_j\equiv z_j\bmod p}+(1-2\epsilon_j)/(p-1)$.
\end{definition}

\begin{lemma}[Local product]\label{lem:local_difference}
For Definition~\ref{def:difference_conductors}, $C'(h)$ is the product of $\mathrm e(h\rho_p a n_1^{-1}/p)$ over $p\mid r$ and of $\sum_{b\bmod p}^{(b,p)=1} J_{p1}(b)J_{p2}(b)\mathrm e(h\rho_p b/p)$ over $p\mid v_1 v_2$.
\end{lemma}
\begin{proof}
All nonunits modulo $D$ give zero by Definition~\ref{def:difference_pair} and the kernels. For $p\mid r$ both congruences select the same unit $a n_1^{-1}$ modulo $p$. For $p\mid v_j$ and $p\nmid d_j$ the principal character normalized by $p-1$ gives $1/(p-1)$ on the units. For $p\mid d_j$ the sum of the nonprincipal characters divided by $p-1$ gives the congruence indicator minus $1/(p-1)$ by Lemma~\ref{lem:character_orthogonality}. These factors are real and equal the functions of Definition~\ref{def:local_difference}. The Chinese remainder theorem writes $m$ as the sum modulo $D$ of $(D/p)\rho_p b$ over its local residues $b$. Factoring the additive phase and the sum over units gives the product.
\end{proof}

\begin{lemma}[Vanishing at nonunit frequencies]\label{lem:difference_zero}
For $j=1,2$ we have $s_j\ge x^{69/1000-o(1)}$. If $(h,s_1s_2)>1$, then $C'(h)=0$.
\end{lemma}
\begin{proof}
We have $r\le W_0x^{431/1000}$ and $g_1\le Y_0$ by Definitions~\ref{def:adapt_group} and~\ref{def:dispersion}. Thus $s_j>Q/(rY_0)\ge x^{69/1000-o(1)}$. A prime $p\mid s_1$ divides $d_1$ and does not divide $v_2$. For $p\mid h$ its local factor in Lemma~\ref{lem:local_difference} is the sum of one congruence indicator minus $1/(p-1)$ over the units, which is zero. Interchanging the two indices gives zero for a common prime of $h$ and $s_2$. This proves the claim.
\end{proof}

\begin{definition}[Pair frequencies]\label{def:difference_frequencies}
For Definition~\ref{def:difference_conductors} put $V'':=(M/D)\sum_h\widehat f(hM/D)C'(h)$, summing over $0<|h|\le x^{1/1000}D/M$ with $(h,s_1s_2)=1$. Use $f$ of Definition~\ref{def:difference_pair} and the transform of Definition~\ref{def:uniform}.
\end{definition}

\begin{lemma}[Frequency identity]\label{lem:difference_frequency_identity}
Uniformly in Definition~\ref{def:difference_frequencies}, $\sum_m f(m/M) K_1(m)\overline{K_2(m)}=V''+O_A(x^{-A})$ for each $A>0$. All frequencies in $V''$ satisfy $|h|\le x^{191/1000+o(1)}$.
\end{lemma}
\begin{proof}
The product is periodic modulo $D$. Apply Lemma~\ref{lem:poisson} to each class and sum to obtain the expression with all integral $h$. Lemma~\ref{lem:difference_zero} removes zero and the frequencies failing the coprimality condition for large $x$. Each $K_j$ has modulus at most one since there are at most $\varphi(v_j)$ characters in its numerator. Thus $|C'(h)|\le D$. The derivative bounds for $f$ in Lemma~\ref{lem:completion_pair} are unchanged. Its integration by parts estimate with $D$ in place of $D_0'$ therefore bounds the discarded frequencies by $O_A(x^{-A})$. The exponent bound follows from Lemma~\ref{lem:adapt_length_h}.
\end{proof}

\begin{definition}[Sum over differences]\label{def:difference_sum}
For each box, site and group of Definition~\ref{def:congruent_moment}, sum over $r,a$, all pairs in Definition~\ref{def:difference_pair} and both conductors of Definition~\ref{def:difference_conductors}. Using the frequency sum in Definition~\ref{def:difference_frequencies}, set
$\mathcal E':=U\sum 33^{\omega(r)} b_{l_1}(n_1,z_1)\overline{b_{l_2}(n_2,z_2)}V''/(xN)$. Set $E_x':=\max|\mathcal E'|$ over these boxes, sites and groups, with empty maximum zero.
\end{definition}

\begin{lemma}[Approximation of the moment]\label{lem:difference_sum}
We have $\mathcal D'=\mathcal E'+O(Y_0^{-1/3})$ uniformly in Definition~\ref{def:difference_sum}, and $E_x'\preceq1$.
\end{lemma}
\begin{proof}
Expand the squares of Definition~\ref{def:congruent_moment}. Lemma~\ref{lem:congruent_omitted} bounds the discarded pairs by $O(Y_0^{-1/3})$. Lemma~\ref{lem:difference_pair} restricts the other pairs to the stated differences. Since $MN=x$, their two smooth factors give $f(m/M)$. Split the two kernels by conductor on the complementary factors as in Definition~\ref{def:difference_conductors}. Apply Lemma~\ref{lem:difference_frequency_identity} to the sum over $m$. The additional factor $33^{\omega(r)}$ is $x^{o(1)}$ by the divisor bound of Lemma~\ref{lem:ordinary}. The coefficients satisfy Lemmas~\ref{lem:sharp_coefficient_bounds} and~\ref{lem:four_scales}. The number of indices and the normalization are bounded by fixed powers of $x$. Hence taking $A$ sufficiently large makes the total error $O(x^{-1})$. The result is exactly the sum in Definition~\ref{def:difference_sum}, proving the identity. The bound for $E_x'$ follows from Lemma~\ref{lem:congruent_omitted}.
\end{proof}

\begin{theorem}[Unconditional estimate by the shorter frequencies]\label{thm:difference_sum}
For every fixed tuple of Definition~\ref{def:shifts} there is a constant $C>0$ such that $|T_x^\sharp|\le CW_0\lambda^{79/2}\sqrt{E_x'}+o(1)$. All contributing differences and frequencies in $E_x'$ have $0<|t|\le x^{146/1000+o(1)}$ and $0<|h|\le x^{191/1000+o(1)}$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:congruent} it suffices to bound $T_x'$. In its expansion the two signs cancel as in Lemma~\ref{lem:sharp_frequency}. For each box, site and group the inner sum is $T'$ of Definition~\ref{def:congruent_moment} by the partition into classes modulo $r$ in Definition~\ref{def:congruent_rows}. Lemma~\ref{lem:congruent_group} and the count of $O(\lambda^5)$ terms in Lemma~\ref{lem:signed_sum_error} give $|T_x'|\ll W_0\lambda^{79/2}\max\sqrt{\mathcal D'}$. Indeed each box still has $O(\lambda^2)$ choices of $Z_0,U$ since the divisors are at most $X_*$. Lemma~\ref{lem:difference_sum} bounds the maximum by $\sqrt{E_x'}+O(Y_0^{-1/6})$. The last error tends to zero after multiplication since $W_0=\lambda^{o(1)}$ by Lemma~\ref{lem:mass}. The two ranges follow from Lemmas~\ref{lem:difference_pair} and~\ref{lem:difference_frequency_identity}.
\end{proof}

\begin{theorem}[Conditional conclusion and necessary size]\label{thm:difference_conditional_bound}
For the single square of Theorem~\ref{thm:sharp_score}, if $E_x'=o(W_0^{-2}\lambda^{-79})$ then $P\ge1+162353454/10^{12}$ and $L/B<992894/10^6$. Infinitely many translates then contain two or more primes. If only finitely many do, then $\liminf_x W_0^2\lambda^{79}E_x'>0$.
\end{theorem}
\begin{proof}
Under the first hypothesis Theorem~\ref{thm:difference_sum} implies $T_x^\sharp=o(1)$. Theorem~\ref{thm:sharp_score} gives the score bound and $0<B<22845801269/10^{12}$. Since $162353454/22845801269>7106/10^6$, the identity $L/B=1-(P-1)/B$ gives the strict comparison. The assertion on translates follows from $P>1$ as in Theorem~\ref{thm:sharp_conditional}.

If only finitely many translates contain two or more primes, Theorem~\ref{thm:sharp_necessary} gives $\liminf_x T_x^\sharp\ge162353454/10^{12}$. Thus $T_x^\sharp\ge10^{-4}$ eventually. By Theorem~\ref{thm:difference_sum}, $CW_0\lambda^{79/2}\sqrt{E_x'}\ge10^{-4}/2$ for large $x$. Squaring gives a positive lower limit.
\end{proof}

\subsection{Complete sums with several simple poles}

\begin{definition}[A rational function]\label{def:several_poles}
Fix a prime $p$ and distinct $b_1,\ldots,b_L$ in $\mathbb F_p$, with $L\ge1$. For $a,c\in\mathbb F_p$ and $a_j\in\mathbb F_p^\times$ put $F(X):=aX+c+\sum_{j=1}^L a_j/(X-b_j)$ and $B_0(X):=\prod_{j=1}^L(X-b_j)$. For now suppose $a\ne0$.
\end{definition}

\begin{definition}[Traces away from the poles]\label{def:pole_traces}
Use $\mathbb F_q$, $q=p^n$, and $\psi_p$ of Definition~\ref{def:fields}. Put $T(X):=\sum_{j=0}^{n-1} F(X)^{p^j}$. For $z\in\mathbb F_p$ let $N_z$ count the $u\in\mathbb F_q$ with $B_0(u)\ne0$ and $T(u)=z$. Put $S_n':=\sum_{u:B_0(u)\ne0}\psi_p(T(u))$ over $\mathbb F_q$.
\end{definition}

\begin{definition}[Auxiliary polynomial for several poles]\label{def:pole_aux}
For sufficiently large $n$ set $A:=\lfloor q/(2p)\rfloor$, $B:=\lfloor\sqrt q/(4(L+1)p^2)\rfloor$, $D:=pB-1$. Use $P:=\sum_{i,j,k} c_{ijk}X^{i+jq}T(X)^k$ with $0\le i<A$, $0\le j<B$, $0\le k<p$ and coefficients in $\mathbb F_q$.
\end{definition}

\begin{lemma}[Degree at infinity]\label{lem:pole_aux}
For coefficients in Definition~\ref{def:pole_aux} not all zero, $B_0^{(p-1)q/p}P$ is a nonzero polynomial of degree at most $(B-1)q+A-1+(L+1)(p-1)q/p$.
\end{lemma}
\begin{proof}
At each finite pole $T$ has order of pole $q/p$ by Definitions~\ref{def:several_poles} and~\ref{def:pole_traces}. Thus the stated power of $B_0$ clears the denominators. Since $a\ne0$, the leading term of $T$ at infinity is $a^{q/p}X^{q/p}$. Before clearing, the terms have distinct leading exponents $i+(pj+k)q/p$ as in Lemma~\ref{lem:auxiliary}, since $i<q/p$ and $k<p$. The largest one with nonzero coefficient survives, and clearing adds $L(p-1)q/p$ to its exponent. This gives the asserted degree.
\end{proof}

\begin{lemma}[Multiplicity conditions]\label{lem:pole_vanish}
For each $z\in\mathbb F_p$ some nonzero $P$ of Definition~\ref{def:pole_aux} vanishes to order at least $D$ at every point counted by $N_z$.
\end{lemma}
\begin{proof}
Use the substitutions in Lemma~\ref{lem:high_order}. In $P(X+Z)$ replace $(X+Z)^q$ by $X$ and $T(X+Z)$ by $z+T(X+Z)-T(X)$. When $X$ is a point counted by $N_z$, both substitutions are valid modulo $Z^D$ since $D<q$.

For $h\ge1$ the coefficient of $Z^h$ in $F(X+Z)-F(X)$ is $a\ind_{h=1}+(-1)^h\sum_j a_j/(X-b_j)^{h+1}$. Thus its poles have orders at most $2h$ and it is bounded at infinity. The same holds in $T(X+Z)-T(X)$ since raising to a power of $p$ multiplies the expansion order and the pole orders by the same integer. In the $k$th power of the substituted trace, orders in a product add and the constant term is $z^k$. Hence the coefficient of $Z^h$ in the substituted sum, multiplied by $B_0^{2h}$, is a polynomial of degree at most $A+B-2+2Lh$. The first two terms of the degree bound come from $(X+Z)^i X^j$.

Set the coefficients of each of these polynomials to zero for $0\le h<D$. The number of homogeneous conditions is at most $D(A+B-1)+LD(D-1)$. Subtraction from $ABp$ gives $A-D(B-1)-LD(D-1)>0$ for large $n$. Indeed $D(B+LD)\le p(1+Lp)q/(16(L+1)^2p^4)<q/(2p)$ with a fixed strict gap in the coefficients of $q$. A nonzero vector of coefficients therefore exists and Lemma~\ref{lem:pole_aux} gives a nonzero $P$. Since $B_0$ is nonzero at the specified points, the first $D$ coefficients of the local expansion vanish there.
\end{proof}

\begin{lemma}[Trace estimate]\label{lem:pole_count}
For fixed $p,L$, $N_z=q/p+O_{p,L}(\sqrt q)$ and $S_n'=O_{p,L}(p^{n/2})$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:pole_aux} and~\ref{lem:pole_vanish} give $D N_z\le Bq+O_{p,L}(q)$ by counting roots with multiplicity. Division by $D=pB-1$ with $B$ of order $\sqrt q$ gives the upper bound. The telescoping in Lemma~\ref{lem:trace_values} gives $T(u)^p-T(u)=0$ at every permitted point. Thus $\sum_z N_z=q-L$, so subtracting the other upper bounds gives the lower bound. The common term $q/p$ vanishes in the sum against $\psi_p(z)$ by additive orthogonality, proving the estimate for $S_n'$.
\end{proof}

\begin{definition}[Polynomial weights away from the poles]\label{def:pole_series}
For monic $H$ over $\mathbb F_p$ with $(H,B_0)=1$ put $w(H):=\psi_p(\sum_\alpha F(\alpha))$ over its roots counted with multiplicity. Include $w(1):=1$. Define $Z(t):=\sum_H w(H)t^{\deg H}$.
\end{definition}

\begin{lemma}[Degree of the series]\label{lem:pole_series}
The series of Definition~\ref{def:pole_series} is a polynomial of degree at most $2L$, and $tZ'(t)/Z(t)=\sum_{n\ge1}S_n' t^n$ as a formal series.
\end{lemma}
\begin{proof}
For $H=X^m+c_1X^{m-1}+\cdots+c_m$ of positive degree, summing the roots and using the logarithmic derivative of $H$ show that the argument of $\psi_p$ is
$-a c_1+mc-\sum_j a_jH'(b_j)/H(b_j)$.
It belongs to $\mathbb F_p$. If $m\ge2L+1$, adding $sX^{m-1-2L} B_0^2$ to $H$ for $s\in\mathbb F_p$ preserves all $H(b_j),H'(b_j)$ and adds $s$ to $c_1$. These translations partition the permitted polynomials of degree $m$ into orbits of size $p$. The weight sums to zero on each orbit since $a\ne0$, proving the degree bound.

The weight is multiplicative by concatenation of root lists. Apply the argument of Lemma~\ref{lem:orbits} to the monic irreducibles coprime to $B_0$. Each one of degree $d$ contributes $d w(H)^{n/d}$ to the coefficient of $t^n$ in the logarithmic derivative multiplied by $t$ if $d\mid n$, and zero otherwise. Its roots form one orbit under the $p$th power map, and this orbit repeats $n/d$ times in the trace when $d\mid n$. This includes exactly the points with $B_0(u)\ne0$, also allowing $u=0$ when $B_0(0)\ne0$. The coefficient is therefore $S_n'$.
\end{proof}

\begin{lemma}[Several simple poles]\label{lem:pole_bound}
For the function in Definition~\ref{def:several_poles}, allowing also $a=0$, the absolute value of $\sum_{u\in\mathbb F_p:B_0(u)\ne0}\psi_p(F(u))$ is at most $2L\sqrt p$.
\end{lemma}
\begin{proof}
First take $a\ne0$. By Lemma~\ref{lem:pole_count}, $\sum_{n\ge1}S_n't^n$ converges to an analytic function on $|t|<1/\sqrt p$. Its product with $Z(t)$ equals $tZ'(t)$ there by Lemma~\ref{lem:pole_series}. Since $Z(0)=1$, every zero is away from the origin. At a zero of multiplicity $j$ inside this disk the product would vanish to order at least $j$ while $tZ'$ has order $j-1$. Hence every reciprocal root has modulus at most $\sqrt p$. Writing $Z$ as a product of factors $1-\alpha t$ gives $S_1'=-\sum\alpha$. There are at most $2L$ terms by Lemma~\ref{lem:pole_series}, proving the bound.

If $a=0$, put $u:=b_1+1/y$. The first fraction becomes $a_1 y$. For $j>1$ the fraction becomes $a_j y/(1+(b_1-b_j)y)$, a constant plus a term with a nonzero simple pole. These $L-1$ poles are distinct and nonzero. The range excludes $y=0$ in addition to the poles. Including zero costs one in absolute value. For $L>1$ the first case bounds the full sum by $2(L-1)\sqrt p$. For $L=1$ the full sum is zero by orthogonality. The claimed estimate follows in both cases.
\end{proof}

\subsection{Removing periodic factors by shifts}

\begin{definition}[A function at one prime]\label{def:shift_local}
For a prime $p$, $A\in\mathbb F_p^\times$, $b\in\mathbb F_p$ and complex $z,w$ with $|z|\le1$, $|w|\le2/p$, put $F_p(y):=z\psi_p(A/(y+b))+w$ on $y\ne-b$ in $\mathbb F_p$. Set $F_p(-b):=0$. Use $\psi_p$ of Definition~\ref{def:fields}.
\end{definition}

\begin{definition}[Repeated shifts]\label{def:repeated_shifts}
For $s\in\mathbb Z$ and $F$ on $\mathbb Z$ put $\Delta_s F(y):=F(y+s)\overline{F(y)}$. For a list $\mathbf s=(s_1,\ldots,s_j)$ with $0\le j\le3$ set $\Delta_{\mathbf s}F:=\Delta_{s_j}\cdots\Delta_{s_1}F$, using the identity for the empty list. Apply this also to periodic functions.
\end{definition}

\begin{lemma}[Collisions of poles]\label{lem:colliding}
For the shifts of Definition~\ref{def:repeated_shifts}, suppose $p>j$ and $p\nmid\prod_i s_i$. Then $\sum_{I\subseteq\{1,\ldots,j\}}(-1)^{j-|I|}/(Y+b+\sum_{i\in I}s_i)$ has at least one simple pole over $\mathbb F_p$.
\end{lemma}
\begin{proof}
At a fixed shift $c$ modulo $p$ the coefficient of $1/(Y+b+c)$ is the sum of the signs for subsets giving $c$. Represent each $s_i$ by $u_i\in\{1,\ldots,p-1\}$. These sums of signs are the coefficients of the remainder of $\prod_i(X^{u_i}-1)$ modulo $X^p-1$. Each factor has a simple zero at one since its derivative there is $u_i\ne0$ in $\mathbb F_p$. The product has order $j<p$ there, also for the empty product. Since $X^p-1=(X-1)^p$ in this field the remainder is nonzero. At least one coefficient survives, proving the assertion.
\end{proof}

\begin{lemma}[Local complete sum]\label{lem:shift_local}
Take $F_p$ of Definition~\ref{def:shift_local} and shifts of Definition~\ref{def:repeated_shifts} with $p\nmid\prod_i s_i$. Then $|\sum_{y\bmod p}\Delta_{\mathbf s} F_p(y)\psi_p(cy)|\ll\sqrt p$ uniformly in $c\in\mathbb F_p$.
\end{lemma}
\begin{proof}
For $p\le3$ the bound follows from $|F_p|\le2$ and the at most eight factors. For $p>3$, remove the at most $2^j$ points where an argument equals $-b$. Their summands are zero. Expand the product at all other points. Every term involving $w$ or $\overline w$ has absolute value at most $2/p$, so the sum of their contributions is bounded by an absolute constant since $j\le3$.

In the remaining term the coefficient has modulus at most one. Translating the argument adds the new shift to each old denominator and conjugating reverses all signs. Induction in Definition~\ref{def:repeated_shifts} therefore gives the phase $cy$ plus $A$ times the rational function in Lemma~\ref{lem:colliding}. After collecting equal poles, at least one remains and there are at most eight. Lemma~\ref{lem:pole_bound} applies. Points removed above at which the collected phase is regular cost at most eight in absolute value. This proves the claim.
\end{proof}

\begin{definition}[Base period]\label{def:shift_base}
Take squarefree $D$ and $G\mid D$. Put $F(y):=\prod_{p\mid D}F_p(y)$ on integers. Use Definition~\ref{def:shift_local} at $p\nmid G$ with parameters varying with $p$. At each $p\mid G$ allow any function modulo $p$ with absolute value at most 16. Use the size convention of Definition~\ref{def:uniform}.
\end{definition}

\begin{lemma}[Incomplete sum]\label{lem:shift_base}
For $F$ in Definition~\ref{def:shift_base} and an interval $I$ of length at most $16N$, $|\sum_{y\in I}\Delta_{\mathbf s}F(y)|\le x^{o(1)}(1+N/D)\sqrt{DG\prod_i(s_i,D)}$.
\end{lemma}
\begin{proof}
For each additive frequency modulo $D$, factor the complete sum by the Chinese remainder theorem. If $p$ divides neither $G$ nor any shift, use Lemma~\ref{lem:shift_local}. Otherwise use the bound $16^8p$. The product of the absolute constants is $x^{o(1)}$ by Lemma~\ref{lem:ordinary}. Each exceptional prime divides $G\prod_i(s_i,D)$ and costs an extra $\sqrt p$ at most apart from these constants. Thus each complete sum is bounded by $x^{o(1)}\sqrt{DG\prod_i(s_i,D)}$.

Use additive orthogonality to expand the interval sum as $1/D$ times the sum over frequencies of the complete sums times the opposite exponential sums on $I$. At zero the interval factor is at most $16N+1$. At representatives $0<|h|\le D/2$ it is at most $D/(2|h|)$ by the geometric series and $|\sin(\pi h/D)|\ge2|h|/D$. Summing these bounds and dividing by $D$ gives $O(1+N/D+\log D)$, proving the result.
\end{proof}

\begin{definition}[Additional factors]\label{def:shift_factors}
Take $0\le k\le3$ and pairwise coprime positive integers $q_1,\ldots,q_k$ coprime to $D$ with $q_i\le2V$, $1\le V\le N$ and $N\ge1$. Let $H_i$ have period $q_i$ and $\|H_i\|_\infty\le x^{o(1)}$. Put $H:=F\prod_{i=1}^k H_i$ for $F$ of Definition~\ref{def:shift_base}.
\end{definition}

\begin{definition}[Means of shifted sums]\label{def:shift_means}
Put $J_i:=\lceil16N/q_i\rceil$. Average uniformly over independent $1\le h_i\le J_i$ for $i\le j$ and take $\mathbf s_j:=(q_i h_i)_{i\le j}$. For $0\le j\le k$, let $A_j$ be the average maximum of $N^{-1}|\sum_{y\in I}\Delta_{\mathbf s_j}(F\prod_{i>j} H_i)(y)|$ over intervals of length at most $16N$.
\end{definition}

\begin{lemma}[One periodic factor]\label{lem:shift_step}
For $0\le j<k$ in Definition~\ref{def:shift_means}, $A_j^2\le x^{o(1)}(V/N+A_{j+1})$.
\end{lemma}
\begin{proof}
Fix the first $j$ shifts. Set $q:=q_{j+1}$, $L:=\Delta_{\mathbf s_j}H_{j+1}$ and $B:=\Delta_{\mathbf s_j}(F\prod_{i>j+1}H_i)$. Both functions are bounded by $x^{o(1)}$ by Definitions~\ref{def:shift_base} and~\ref{def:shift_factors}, since $16^{\omega(D)}=x^{o(1)}$. For $h\ge1$ set $I_h:=I\cap(I-qh)$. Group the sum by the residue $b$ of $y$ modulo $q$. Since $L$ has period $q$, its value on the group is $L(b)$. In the sum of the squared group sums of $B$, the diagonal costs at most $Nx^{o(1)}$. For a positive difference $qh$ the pairs contribute $\sum_{y\in I_h}\Delta_{qh}B(y)$. The negative difference gives its conjugate.
We have
\[
\begin{aligned}
|\sum_{y\in I}L(y)B(y)|^2
&\le x^{o(1)}q\sum_{b\bmod q}|\sum_{y\in I,\ y\equiv b\bmod q}B(y)|^2\\
&\le x^{o(1)}q(N+\sum_{h=1}^{J_{j+1}}|\sum_{y\in I_h}\Delta_{qh}B(y)|).
\end{aligned}
\]
The first step follows from Cauchy--Schwarz over the residue classes.
The last step follows from adding the bounds for the diagonal and the paired differences.

Divide by $N^2$ and maximize over $I$. Each $I_h$ is an interval of length at most $16N$ or empty. Since $qJ_{j+1}\le16N+q\le18N$ and $q\le2V$, averaging gives the claimed bound by the inequality between the square of a mean and the mean square.
\end{proof}

\begin{lemma}[Removal of the periodic factors]\label{lem:periodic_factor_removal}
With Definition~\ref{def:shift_factors} and $N/D\le x^{o(1)}$, $A_0\le x^{o(1)}(V/N+\sqrt{DG}/N)^{1/2^k}$.
\end{lemma}
\begin{proof}
For each $i$, $(q_i h_i,D)=(h_i,D)$ by coprimality. For $d\mid D$ the proportion of $h_i$ divisible by $d$ is at most $1/d$. Thus the average of $(h_i,D)^{1/2}$ is at most $\sum_{d\mid D}d^{-1/2}=x^{o(1)}$ by summing over common divisors. Independence and Lemma~\ref{lem:shift_base} give $A_k\le x^{o(1)}\sqrt{DG}/N$. For $k=0$ this suffices. Otherwise apply Lemma~\ref{lem:shift_step} successively in reverse order. At each step the new $V/N$ is at most $(V/N)^{1/2^j}$ for every $j\ge0$ since $V/N\le1$. Hence the $k$ square roots give the stated bound.
\end{proof}

\subsection{Correlations at the common divisor}

\begin{definition}[Permitted groups]\label{def:permitted}
In each box of Definition~\ref{def:sharp_boxes} let $N,M$ be as in Definition~\ref{def:four_scales}. For each $l$ occurring in $T_x^\sharp$ select $r\mid l$ with $\sqrt l\le r\le W_0 N x^{-1/1000}$, independently of the site. Set $v:=l/r$. Use the groups $Z_0,U$ of Definition~\ref{def:adapt_group} with these choices and $V:=Z_0/U$.
\end{definition}

\begin{definition}[Restricted contributions]\label{def:permitted_part}
For each box allow any subset of the moduli of Definition~\ref{def:permitted}, common to all sites. Let $T_x(\mathcal L)$ be the contribution of these subsets $\mathcal L$ to $T_x^\sharp$. Use only these moduli and the selected divisors in the sums $\mathcal D'$ and $\mathcal E'$ of Definitions~\ref{def:congruent_moment} and~\ref{def:difference_sum}.
\end{definition}

\begin{lemma}[Sizes]\label{lem:permitted}
Definition~\ref{def:adapt_group} gives permitted groups for large $x$. In any permitted group $V/2<v<2V$, $V\ge x^{1/1000-o(1)}$, $V\le x^{272/1000+o(1)}$ and $Q/r\ge x^{1/1000-o(1)}$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:adapt_group}, Lemma~\ref{lem:adapt_v} gives $r\ge\sqrt l$. In Definition~\ref{def:common_divisor_choice}, when $\nu\le359$ we have $r\le W_0x^{290/1000}\le W_0 N x^{-1/1000}$ for large $x$ since $N\gg x^{1/3}$ by Lemma~\ref{lem:four_scales}. Otherwise $a''\le\nu-1$ gives the upper bound directly.

In any group, $Z_0\le l<2Z_0$ and $U\le r<2U$ give the two comparisons with $v$. Since $N\le\sqrt{2x}$, Definition~\ref{def:permitted} gives $r\le x^{499/1000+o(1)}$. Thus $v>Q/r\ge x^{1/1000-o(1)}$ by Definition~\ref{def:ranges}. Finally $v\le\sqrt l\le x^{272/1000+o(1)}$ by Definition~\ref{def:range_large}, proving the remaining bounds.
\end{proof}

\begin{lemma}[Uniform reduction]\label{lem:permitted_part}
In Definition~\ref{def:permitted_part}, $\mathcal D'=\mathcal E'+O(Y_0^{-1/3})$ and $|T_x(\mathcal L)|\ll W_0\lambda^{79/2}\max\sqrt{|\mathcal E'|}+o(1)$ uniformly over the choices.
\end{lemma}
\begin{proof}
For the replacement of Theorem~\ref{thm:congruent}, the exact character identity in Lemma~\ref{lem:character_v} uses only $l=rv$ squarefree. Its added conductors now exceed $x^{1/2000}$ for large $x$ by Lemma~\ref{lem:permitted}. In Lemma~\ref{lem:extra_box} use $D\ge x^{1/2000}/2$ in the conductor intervals. Then $x/D\le 2x^{1-1/2000}\ll x\lambda^{-5H}$, so the same bound holds. The progression bound of Lemma~\ref{lem:extra_unit} is independent of $r$, and Lemma~\ref{lem:extra_weight} still applies since the character set is a union of full conductors. The normalization and number of boxes are unchanged. This proves the replacement for the restricted contribution with error $o(1)$.

In Lemma~\ref{lem:congruent_omitted}, the classes still obey the same residue condition and $U Y_0\ll N$ by Definition~\ref{def:permitted}. All absolute row estimates therefore hold for the selected groups. For the retained pairs, Lemma~\ref{lem:difference_pair} gives $n_2=n_1+rt$ with $N/(rY_0)<|t|\le16N/r$. The factors $s_j$ of Definition~\ref{def:difference_conductors} exceed $Q/(rY_0)\ge x^{1/1000-o(1)}$, so the argument of Lemma~\ref{lem:difference_zero} removes the zero frequency. The completion in Lemma~\ref{lem:difference_frequency_identity} uses $x^{1/1000}D/M$ as the upper cutoff and requires only polynomial growth of $D$. Thus the identity of Lemma~\ref{lem:difference_sum} holds for these groups. Applying Lemma~\ref{lem:congruent_group} and summing as in Theorem~\ref{thm:difference_sum} proves the claimed inequality with the same $O(\lambda^5)$ count and $O(W_0\lambda^{79/2}Y_0^{-1/6})$ error from the moments.
\end{proof}

\begin{definition}[Initial frequencies]\label{def:initial}
In one group of Definition~\ref{def:permitted_part} and for $K'\ge1$ of polynomial size, let $\mathcal E'(K')$ be the sum $\mathcal E'$ with the additional restriction $0<|h|\le K'$ in Definition~\ref{def:difference_frequencies}. Put $\mathcal E'(K'):=0$ for $0\le K'<1$.
\end{definition}

\begin{definition}[Fixed indices]\label{def:fixed_indices}
Fix a box, site and group in Definition~\ref{def:initial}. Fix $r$, $a\in\mathcal C_i(r)$, $t$ with $N/(rY_0)<|t|\le16N/r$, and an integer $1\le g'\le Y_0$. Put $u:=rt$, $I:=[N,16N]\cap[N-u,16N-u]$ and $b(n):=\beta_n\overline{\beta_{n+u}}\ind_{g'(n,n+u)\le Y_0}$ on $I$, using the greatest common divisor.
\end{definition}

\begin{definition}[Remaining indices]\label{def:frequency_list}
For each fixed choice in Definition~\ref{def:fixed_indices} with $I$ nonempty, let $\xi$ run over the lists $(v_1,v_2,z_1,z_2,d_1,d_2,h)$ from Definitions~\ref{def:difference_pair}, \ref{def:difference_conductors} and~\ref{def:initial} with $(v_1,v_2)=g'$. Impose all restrictions independent of $n=n_1$ and put $B_\xi:=[v_1,v_2]$, $D_\xi:=r B_\xi$.
\end{definition}

\begin{definition}[Periodic function and weight]\label{def:phase_function}
For $\xi$ of Definition~\ref{def:frequency_list}, let $P_\xi(n)$ be $C'(h)$ in Definition~\ref{def:difference_conductors} with $n_1=n$, $n_2=n+u$, extended by zero if $(n_j,l_j)>1$ for either $j$. Put $W_\xi(y):=\int_{\mathbb R}g(wy)g(w(y+u/N))\mathrm e(-whM/D_\xi)\d w$ for $y\in I/N$.
\end{definition}

\begin{definition}[Normalized coefficient]\label{def:frequency_weight}
For $\xi$ in Definition~\ref{def:frequency_list}, use the coefficients of Definition~\ref{def:congruent_rows}. Set
$c_\xi:=V^2 U 33^{\omega(r)} w_{l_1}(z_1)\overline{w_{l_2}(z_2)}/D_\xi$.
Put $S:=\sum_{n\in I} b(n)\sum_\xi c_\xi W_\xi(n/N)P_\xi(n)$.
\end{definition}

\begin{lemma}[Normalization]\label{lem:frequency_weight}
We have $\mathcal E'(K')=\sum_{r,a,t,g'} S/(N^2V^2)$ with at most $Nx^{o(1)}$ outer terms. Also $|b(n)|,|c_\xi|,\|W_\xi\|_\infty,\|W_\xi'\|_\infty\le x^{o(1)}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:difference_sum} insert $V''$ of Definition~\ref{def:difference_frequencies}. Set $g':=(v_1,v_2)$ and $u=rt$. The two factors $\beta_n,\overline{\beta_{n+u}}$ and the condition involving their arguments give $b(n)$ of Definition~\ref{def:fixed_indices}. The nonunit conditions are imposed in Definition~\ref{def:phase_function}. All remaining restrictions are those of Definition~\ref{def:frequency_list}. Since $D_\xi=[l_1,l_2]$, $W_\xi(n/N)$ is exactly the Fourier transform there. The coefficient after removing $b(n)$ is $c_\xi/(N^2V^2)$ by Definition~\ref{def:frequency_weight}. This proves the identity.

There are $O(U)$ choices of $r$, $O(N/U)$ of $t$ and at most $33^{\omega(r)}Y_0=x^{o(1)}$ choices of $a,g'$ by Lemma~\ref{lem:shifted_product}. Lemma~\ref{lem:four_scales} bounds $b(n)$. Since $MN=x$ and $D_\xi=r v_1v_2/g'\ge UV^2/(4Y_0)$, Lemma~\ref{lem:sharp_coefficient_bounds} gives the bound on $c_\xi$. In the integral both arguments use $1\le y,y+u/N\le16$. The integrand and its $y$ derivative vanish outside $1/16\le w\le2$ and are bounded there by smoothness of $g$. This gives the remaining bounds, also on a singleton by using the same formula in a neighborhood.
\end{proof}

\subsection{Counting the exceptional frequencies}

\begin{definition}[Paired lists]\label{def:two_lists}
For fixed indices in Definition~\ref{def:fixed_indices} take two lists $\xi,\xi'$ of Definition~\ref{def:frequency_list}. Use $v_3,v_4,h'$ for the corresponding entries of $\xi'$. Put $R':=(r,hB_{\xi'}-h'B_\xi)$. Let $J$ be the product of the primes dividing at least two entries of $(v_1,v_2,v_3,v_4,|h|,|h'|)$.
\end{definition}

\begin{definition}[Average over lists]\label{def:list_average}
For $K'\ge1$ set $T:=K' V^2$. For nonnegative $Z$ on pairs of lists put $\mathcal M(Z):=T^{-2}\sum_{\xi,\xi'} Z(\xi,\xi')$. The sum is zero for an empty family. Let $\mathcal B:=\ind_{R'>T}$ and $\mathcal G:=1-\mathcal B$.
\end{definition}

\begin{lemma}[Size of a list family]\label{lem:list_average}
Uniformly in Definition~\ref{def:list_average}, $\mathcal M(1)\le x^{o(1)}$.
\end{lemma}
\begin{proof}
The $v_j$ are at most $2V$ by Lemma~\ref{lem:permitted}, and both frequencies are nonzero of absolute value at most $K'$. There are $O(T^2)$ choices of the six entries with signs. Each modulus permits at most $33^{\omega(l)}$ classes by the residue restriction of Lemma~\ref{lem:shifted_product}. Each conductor is a divisor. Thus these extra indices cost $x^{o(1)}$ by the divisor bound of Lemma~\ref{lem:ordinary}. Division by $T^2$ proves the claim.
\end{proof}

\begin{lemma}[Repeated prime factors]\label{lem:list_shared}
For the product $J$ of Definition~\ref{def:two_lists}, $\mathcal M(J)\le x^{o(1)}$.
\end{lemma}
\begin{proof}
Enlarge the ranges of the six entries to independent positive integers, four up to $2V$ and two up to $K'$. Restore the two signs and additional indices at cost $x^{o(1)}$ by Lemma~\ref{lem:list_average} and its proof. Bound $J$ by $\sum_{d\mid J}d$. For a fixed squarefree $d$ in this sum, each prime of $d$ divides a pair of the entries. Assign it to one such pair. There are at most $15^{\omega(d)}$ assignments. For each assignment the product of the required divisors of the six entries is $d^2$. Counting multiples independently gives at most $16T^2/d^2$ choices. All $d$ are bounded by a fixed power of $x$ since they divide the product of the entries. The sum of $15^{\omega(d)}/d$ over these squarefree integers is $O(\lambda^{15})$ by the ordered factorization argument of Lemma~\ref{lem:weighted_prime_discrepancy}. This proves the assertion.
\end{proof}

\begin{lemma}[A congruence of two products]\label{lem:list_product_congruence}
For every $d\mid r$, $\mathcal M(\ind_{d\mid R'})\le x^{o(1)}(1/d+1/T)$.
\end{lemma}
\begin{proof}
Since the two greatest common divisors of the complementary factors are both $g'$, the congruence in Definition~\ref{def:two_lists} implies
$hv_3v_4\equiv h'v_1v_2\bmod d$
upon multiplication by $g'$. Both products are nonzero integers of absolute value at most $4T$. Choose the first in $O(T)$ ways. The second has $O(1+T/d)$ possibilities in its residue class. Each has at most $x^{o(1)}$ representations, since the factors are divisors of a nonzero integer of polynomial size. The class and conductor choices cost $x^{o(1)}$ by the count in Lemma~\ref{lem:list_average}. Division by $T^2$ proves the inequality.
\end{proof}

\begin{lemma}[Exceptional pairs]\label{lem:exceptional_list_pairs}
We have $\mathcal M(\mathcal B)\le x^{o(1)}/T$ and $\mathcal M(\mathcal G\sqrt{R'J})\le x^{o(1)}$.
\end{lemma}
\begin{proof}
For $R'>T$, sum the bound of Lemma~\ref{lem:list_product_congruence} over $d\mid r$ with $d>T$, including $d=R'$. Each term is at most $2x^{o(1)}/T$. There are $x^{o(1)}$ terms. For $R'\le T$ use $R'\le\sum_{d\mid R',\ d\le T}d$. After applying the same lemma, each $d\mid r$ with $d\le T$ contributes at most $x^{o(1)}(1+d/T)$. Hence $\mathcal M(\mathcal G R')\le x^{o(1)}$. The second estimate follows by Cauchy--Schwarz with Lemma~\ref{lem:list_shared}.
\end{proof}

\begin{definition}[Remaining period]\label{def:correlation_period}
Fix $k\in\{0,1,2,3\}$. For the lists in Definition~\ref{def:two_lists} let $D_1$ be the least common multiple of $v_{k+1},\ldots,v_4$. Put $D:=rD_1$ and $G:=R'\gcd(J,D_1)$. Define $F_{\xi,\xi'}(n):=P_\xi(n)\overline{P_{\xi'}(n)}$.
\end{definition}

\begin{lemma}[Common primes]\label{lem:common_phase}
For $p\mid r$, the local factor of $F_{\xi,\xi'}$ at $p$ is $\ind_{p\nmid n}\psi_p(A_p/n)$ with $A_p\equiv a(r/p)^{-1}(h B_\xi^{-1}-h'B_{\xi'}^{-1})\bmod p$. We have $A_p=0$ exactly for $p\mid R'$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:local_difference}, the two local inverses $\rho_p$ are the inverses of $(r/p)B_\xi$ and $(r/p)B_{\xi'}$. The two residues modulo $p$ reduce to the same $a$. The inverse of $n+rt$ modulo $p$ equals the inverse of $n$ on units. Conjugation subtracts the second phase, giving the displayed factor with value zero on nonunits by Definition~\ref{def:phase_function}. Since $a$ is a unit and $(r,B_\xi B_{\xi'})=1$, its numerator vanishes modulo $p$ exactly when $p\mid h B_{\xi'}-h'B_\xi$. This is the claim by Definition~\ref{def:two_lists}.
\end{proof}

\begin{lemma}[Primes in the complementary factors]\label{lem:complement_phase}
At $p\mid v_1 v_2 v_3 v_4$ the local factor of $F_{\xi,\xi'}$ is bounded by 16 in absolute value. For $p\nmid J$ it has the form of Definition~\ref{def:shift_local}.
\end{lemma}
\begin{proof}
Fix either list. The restrictions on $n$ and $n+u$ at $p$ are local. If one fails, use zero there. In Lemma~\ref{lem:local_difference} the sum of absolute values of a local function with $p\mid v_j$ $J_{pj}$ on the units is at most two by Definition~\ref{def:local_difference}, and its maximum is at most one. The other function has maximum at most one. Thus the prime factor of a list is bounded by two, with value one if $p$ is absent. Multiplication gives the stated bound.

For $p\nmid J$, just one of the four $v_j$ contains $p$ and $p\nmid hh'$. Suppose this is $v_1$. The sum of $\psi_p(h\rho_p b)$ over the units $b$ is $-1$. Thus on $p\nmid n$ the factor equals
$\epsilon_1\psi_p(h\rho_p z_1/n)-(1-2\epsilon_1)/(p-1)$
by Definition~\ref{def:local_difference}. Here $h\rho_p z_1$ is nonzero modulo $p$ and $1/(p-1)\le2/p$. On $p\mid n$ the factor vanishes. This is Definition~\ref{def:shift_local}. For $v_2$ replace $n$ by $n+u$ and $z_1$ by $z_2$. The factors of the other list use its own frequency and residues, with negated phases by conjugation. These changes preserve all the bounds and the required form.
\end{proof}

\begin{lemma}[Correlation bound]\label{lem:correlation_period}
In Definition~\ref{def:correlation_period}, for each interval $I'$ of length at most $16N$, $N^{-1}|\sum_{n\in I'}F_{\xi,\xi'}(n)|\le x^{o(1)}(V/N+\sqrt{U V^{4-k} R' J}/N)^{1/2^k}$.
\end{lemma}
\begin{proof}
The period $D$ is squarefree since $r$ is coprime to each $v_i$ and the least common multiple is squarefree. Also $G\mid D$ since $R'\mid r$. Put all local factors at $p\mid D$ into the base function of Definition~\ref{def:shift_base}. This is possible by Lemmas~\ref{lem:common_phase} and~\ref{lem:complement_phase}. For all other primes in the four complementary factors, assign each prime to the first $v_i$ containing it. These indices satisfy $1\le i\le k$. Put $q_i$ equal to the product of the primes assigned to $i$, or one if empty. The corresponding local factors have product of period $q_i$ bounded by $16^{\omega(q_i)}=x^{o(1)}$ in absolute value. The $q_i$ are pairwise coprime and coprime to $D$. Each $q_i\le v_i<2V$ by Lemma~\ref{lem:permitted}, and $V\le N$ for large $x$ by the same lemma and $N\gg x^{1/3}$.

Since $r v_4\mid D$ and $r v_4>Q$, we have $N/D\le\sqrt{2x}/Q=x^{o(1)}$. Finally $D\le2U(2V)^{4-k}$ and $G\le R'J$ by Definition~\ref{def:correlation_period}. Thus Lemma~\ref{lem:periodic_factor_removal} gives the result, absorbing the fixed factors in $x^{o(1)}$.
\end{proof}

\subsection{Cancellation in an initial range of frequencies}

\begin{definition}[Four comparisons]\label{def:shift_rates}
For a group of Definition~\ref{def:permitted}, put $D_k:=U V^{4-k}$, $\delta_k:=1/2^{k+1}$ and $Z_k':=(\sqrt{D_k}/N)^{\delta_k}$ for $0\le k\le3$. Set $Z':=\min_{0\le k\le3}Z_k'$.
\end{definition}

\begin{definition}[Weighted correlation]\label{def:weighted_correlation}
For the two lists in Definition~\ref{def:two_lists}, use the interval $I$ of Definition~\ref{def:fixed_indices}. Put
$C_{\xi,\xi'}:=N^{-1}|\sum_{n\in I}W_\xi(n/N)\overline{W_{\xi'}(n/N)}F_{\xi,\xi'}(n)|$
with $F_{\xi,\xi'}$ of Definition~\ref{def:correlation_period}.
\end{definition}

\begin{lemma}[Mean correlation]\label{lem:mean_correlation}
For Definitions~\ref{def:list_average} and~\ref{def:weighted_correlation}, $\mathcal M(C_{\xi,\xi'})\le x^{o(1)}(1/T+(Z')^2)$.
\end{lemma}
\begin{proof}
Trivially $C_{\xi,\xi'}\le x^{o(1)}$ by Lemmas~\ref{lem:common_phase}, \ref{lem:complement_phase} and~\ref{lem:frequency_weight}, since the product of the fixed local bounds is $x^{o(1)}$. The contribution with $\mathcal B=1$ is therefore at most $x^{o(1)}/T$ by Lemma~\ref{lem:exceptional_list_pairs}.

Choose $k$ realizing the minimum in Definition~\ref{def:shift_rates}. The product of the two weights on $I$ is bounded and has total variation at most $x^{o(1)}$ by Lemma~\ref{lem:frequency_weight} since $|I|\le16N$. Thus partial summation bounds the weighted sum by $x^{o(1)}$ times the largest absolute unweighted sum over subintervals of $I$. Also $V\le4U$ since $r\ge\sqrt l$ and $r<2U$, so $V\le2\sqrt{D_k}$ for large $x$. Lemma~\ref{lem:correlation_period} therefore gives
$C_{\xi,\xi'}\le x^{o(1)}(Z')^2 (R'J)^{1/2^{k+1}}$.
Since $R'J\ge1$, the last factor is at most $\sqrt{R'J}$. Lemma~\ref{lem:exceptional_list_pairs} bounds its average weighted by $\mathcal G$ by $x^{o(1)}$. Adding both contributions proves the claim.
\end{proof}

\begin{lemma}[Two coefficients removed]\label{lem:shifted_sum_bound}
For Definition~\ref{def:frequency_weight}, $|S|\le x^{o(1)}NT(T^{-1/2}+Z')$ when $K'\ge1$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:frequency_weight} the coefficient $b(n)$ is independent of the list $\xi$. We apply Cauchy--Schwarz in $n$ to separate it from the sum over $\xi$. Since $I$ has length at most $16N$, Lemma~\ref{lem:frequency_weight} gives $\sum_{n\in I}|b(n)|^2\le Nx^{o(1)}$.

For the remaining squared norm, expand in pairs of lists and take absolute values after summing over $n$. Each pair contributes at most $Nx^{o(1)}C_{\xi,\xi'}$ by Definition~\ref{def:weighted_correlation} since $|c_\xi|\le x^{o(1)}$. The sum of the correlations is $T^2\mathcal M(C_{\xi,\xi'})$ by Definition~\ref{def:list_average}.
We have
\[
\begin{aligned}
|S|^2
&\le\sum_{n\in I}|b(n)|^2
   \sum_{n\in I}|\sum_\xi c_\xi W_\xi(n/N)P_\xi(n)|^2\\
&\le x^{o(1)}N^2 T^2\mathcal M(C_{\xi,\xi'})\\
&\le x^{o(1)}N^2 T^2(1/T+(Z')^2).
\end{aligned}
\]
The first step follows from Cauchy--Schwarz in $n$.
The second step follows from multiplying the bounds on the two squared norms.
The last step follows from Lemma~\ref{lem:mean_correlation}.

Taking square roots and using $\sqrt{a+b}\le\sqrt a+\sqrt b$ for $a,b\ge0$ gives $|S|\le x^{o(1)}NT(T^{-1/2}+Z')$.
\end{proof}

\begin{theorem}[Initial frequencies]\label{thm:initial}
Uniformly in Definition~\ref{def:initial}, $|\mathcal E'(K')|\le x^{o(1)}(\sqrt{K'}/V+K' Z')$.
\end{theorem}
\begin{proof}
For $K'<1$ the sum is empty. Otherwise apply Lemma~\ref{lem:shifted_sum_bound} to the at most $Nx^{o(1)}$ terms of Lemma~\ref{lem:frequency_weight}. Division by $N^2V^2$ gives $x^{o(1)}T(T^{-1/2}+Z')/V^2$. Since $T=K'V^2$ by Definition~\ref{def:list_average}, this is the claimed bound.
\end{proof}

\begin{definition}[Lower cutoff]\label{def:lower_shift_cut}
For the divisor choice of Definition~\ref{def:adapt_group} use $Z'$ of Definition~\ref{def:shift_rates}. In each nonempty group set $K_0:=\max(x^{19/5000},x^{-1/30000}/Z')$. Allow any subsets of moduli as in Definition~\ref{def:permitted_part}.
\end{definition}

\begin{lemma}[Uniform saving]\label{lem:lower_shift_cut}
In Definition~\ref{def:lower_shift_cut}, $|\mathcal E'(K')|\le x^{-1/30000+o(1)}$ for $0\le K'\le K_0$.
\end{lemma}
\begin{proof}
The scale $Z_0=UV$ is at least $Q/2$ and at most $X_*$. Also $r\le W_0x^{431/1000}$ by Definition~\ref{def:adapt_group}, so $V=Z_0/U\ge x^{69/1000-o(1)}$. For $k=3$ we have $D_3=UV=Z_0$, and Lemma~\ref{lem:four_scales} gives $N\gg x^{1/3}$. Thus $1/Z'\ge (N/\sqrt{Z_0})^{1/16}\ge x^{(1/3-272/1000)/16-o(1)}$. Subtracting $1/30000$ from the exponent gives $19/5000$.

For every $k$, $D_k\ge Z_0\ge x^{1/2-o(1)}$ and $N\le\sqrt{2x}$. Since $\delta_k\le1/2$ we get $1/Z'\le x^{1/8+o(1)}$. Thus $\sqrt{K'}/V\le x^{1/16-69/1000+o(1)}$ for $K'\le K_0$. The other term in Theorem~\ref{thm:initial} is at most $x^{-1/30000+o(1)}$ by the lower bound for $1/Z'$ and the definition of $K_0$. Since $1/16-69/1000<-1/30000$, this proves the estimate.
\end{proof}

\begin{definition}[A sufficient divisor interval]\label{def:sufficient_divisor}
For a box with paired scale $N$, call $r$ a sufficient divisor of $l$ if $r\mid l$ and
$\sqrt l\le r\le W_0 N x^{-1/1000}$ and $l^3\sqrt N\le x^{999/1000}r^{7/4}$.
When available, choose the largest such divisor. For groups in Definition~\ref{def:permitted_part} set $K_1:=8x^{1/4000}UV^2/M$.
\end{definition}

\begin{lemma}[Upper cutoff]\label{lem:upper_shift_cut}
For $K_1$ of Definition~\ref{def:sufficient_divisor} and each group of Definition~\ref{def:permitted_part}, $\mathcal E'=\mathcal E'(K_1)+O_A(x^{-A})$ for every $A>0$.
\end{lemma}
\begin{proof}
For every pair, $D_\xi\le r v_1v_2\le8UV^2$ by the dyadic bounds. The frequencies of Definition~\ref{def:difference_frequencies} with $|h|>K_1$ satisfy $|h|M/D_\xi>x^{1/4000}$. The smooth functions $f$ of Definition~\ref{def:difference_pair} have uniformly bounded derivatives of every fixed order and fixed compact support by Lemma~\ref{lem:completion_pair}. Integrating by parts $j$ times gives $\widehat f(hM/D_\xi)\ll_j x^{-j/4000}$. There are only polynomially many terms and all other factors have polynomial bounds, including $|C'(h)|\le D_\xi$. Taking $j$ sufficiently large proves the approximation even when $K_1<1$.
\end{proof}

\begin{theorem}[Cancellation at all frequencies for a group]\label{thm:sufficient_divisor_cancellation}
In Definition~\ref{def:permitted_part}, use only moduli and divisors satisfying Definition~\ref{def:sufficient_divisor}. Then $|\mathcal E'|\le x^{-3/8000+o(1)}$ in each group and $T_x(\mathcal L)=o(1)$.
\end{theorem}
\begin{proof}
For $K_1$ of Lemma~\ref{lem:upper_shift_cut}, $\sqrt{K_1}/V=\sqrt8 x^{1/8000}\sqrt{UN/x}$. Since $U\le W_0 N x^{-1/1000}$ and $N^2\le2x$, this is at most $x^{-3/8000+o(1)}$. For a nonempty group choose any $l=rv$ in it.
We have
\[
\begin{aligned}
K_1 Z'&\le 8x^{1/4000} (UV^2/M) (UV^4)^{1/4}/\sqrt N\\
&=8x^{1/4000} Z_0^3\sqrt N/(x U^{7/4})\\
&\ll x^{-3/4000}.
\end{aligned}
\]
The first step follows from $k=0$ in Definition~\ref{def:shift_rates}.
The second step follows from $Z_0=UV$ and $MN=x$.
The last step follows from $Z_0\le l$, $U>r/2$ and the second inequality of Definition~\ref{def:sufficient_divisor}.

Theorem~\ref{thm:initial} and Lemma~\ref{lem:upper_shift_cut} now give the first bound. Lemma~\ref{lem:permitted_part} gives the second since $W_0\lambda^{79/2}=x^{o(1)}$.
\end{proof}

\subsection{The remaining frequencies}

\begin{definition}[Additional choices]\label{def:additional_factor_choices}
In each box of $f_1$ in Definition~\ref{def:sharp_boxes}, choose one or two of the four factors in Definition~\ref{def:four_factor_expansion}. Use $N$ for the product of their scales and require $x^{2/5}\le N\le\sqrt{2x}$. Use their convolution as $\beta_n$ and the convolution of the other factors as $\alpha_m$. Set $M:=x/N$.
\end{definition}

\begin{lemma}[Supports and norms]\label{lem:additional_supports_and_norms}
For Definition~\ref{def:additional_factor_choices}, the supports satisfy $N\le n\le16N$, $m\le128M$. We have $|\beta_n|\ll\lambda\tau(n)$ and $\sum_m|\alpha_m|^2\ll M\lambda^{17}$.
\end{lemma}
\begin{proof}
Each factor is supported from its scale to at most four times that scale, and the product of the four scales is less than $2x$ by Definition~\ref{def:boxes}. There are at most two factors on the first side and at most three on the second, giving the support bounds. Since at most one logarithm occurs, each summand in either convolution is $O(\lambda)$. There are at most $\tau(n)$ choices on the first side. The first two entries in a factorization of $m$ into three factors are both divisors of $m$ and determine the last entry. Hence $|\alpha_m|\ll\lambda\tau(m)^2$ also when only two factors occur. By the proof of Lemma~\ref{lem:logarithmic}, $\tau(m)^4\le\tau_{16}(m)$ and the sum of the latter up to $128M$ is $O(M\lambda^{15})$ by counting the last factor. Multiplication by $\lambda^2$ gives the norm bound.
\end{proof}

\begin{lemma}[Additional removals]\label{lem:additional_modulus_removal}
For any one choice in Definition~\ref{def:additional_factor_choices}, the contribution to $T_x^\sharp$ of any subset of moduli satisfying Definition~\ref{def:sufficient_divisor} at that choice is $o(1)$ uniformly per box.
\end{lemma}
\begin{proof}
Use that choice in the proof of Theorem~\ref{thm:sufficient_divisor_cancellation}. We check the bounds that depend on the convolution. In the proof of Lemma~\ref{lem:permitted_part}, the lower bound on the added conductors still follows from $N\le\sqrt{2x}$. In the mean square of Lemma~\ref{lem:extra_box}, the two squared norms are now at most $O(M\lambda^{17})$ and $O(N\lambda^5)$ by Lemma~\ref{lem:additional_supports_and_norms} and the divisor square estimate of Lemma~\ref{lem:bilinear}. Thus the factor $\lambda^5$ in that calculation becomes $\lambda^{11}$. Since $M,N\ll x^{3/5}$, the new sum over moduli is $O(x\lambda^{13-5H})$. The progression estimate of Lemma~\ref{lem:extra_unit} applies to the same $f_{\mathcal B}$, independent of its grouping. In Lemma~\ref{lem:extra_weight}, $5H-1038-6\cdot300^2>2000$ still gives $O(x\lambda^{-1000})$.

The support and pointwise bounds for $\beta_n$ in Lemma~\ref{lem:additional_supports_and_norms} give exactly the hypotheses used for the row counts in Lemma~\ref{lem:congruent_omitted}. The support of $g(mn/x)$ imposes $m<2M$ since $n\ge N$. The bounds on shifts, local factors and coefficients in Lemmas~\ref{lem:frequency_weight} and~\ref{lem:correlation_period} use only $N\gg x^{1/3}$, $N\le\sqrt{2x}$ and those bounds for $\beta_n$. Thus Theorem~\ref{thm:initial} applies and the proof of Theorem~\ref{thm:sufficient_divisor_cancellation} gives $|\mathcal E'|\le x^{-3/8000+o(1)}$.

In Lemma~\ref{lem:congruent_group} the norm of $\alpha_m$ increases the bound by at most a factor $\lambda^7$, replacing $\lambda^{3/2}$ by $\lambda^{17/2}$. Therefore the bound in Lemma~\ref{lem:permitted_part} for the part of the given box is $O(W_0\lambda^{93/2}\max\sqrt{|\mathcal E'|})+o(1)$. Both the frequency estimate and the errors $O(W_0\lambda^{93/2}Y_0^{-1/6})$ and $O(W_0\lambda^{-963})$ from the moment and the kernel replacement tend to zero after the indicated normalizations. The same estimates tend to zero even after multiplication by any $O(\lambda^4)$ count of boxes.
\end{proof}

\begin{definition}[Moduli left in a box]\label{def:unremoved}
For each box in $f_1$, keep $l$ if no choice in Definition~\ref{def:additional_factor_choices} admits a divisor as in Definition~\ref{def:sufficient_divisor}. Let $\mathcal L_*$ be these subsets in Definition~\ref{def:permitted_part}. Use the original pairing of Definition~\ref{def:four_scales} on the kept subsets.
\end{definition}

\begin{theorem}[Elimination by a divisor]\label{thm:unremoved}
For every tuple of Definition~\ref{def:shifts}, $T_x^\sharp=T_x(\mathcal L_*)+o(1)$. The eliminated moduli all satisfy $l\le x^{54075/100000+o(1)}$. A choice of Definition~\ref{def:additional_factor_choices} excludes $l$ if $(1000\log_x N,1000\log_x r,1000\log_x l)$ lies in $[432,440]\times[430,431]\times[0,510]$ or $[499.5,500]\times[498,498.5]\times[0,540]$ for some $r\mid l$.
\end{theorem}
\begin{proof}
Order the choices of Definition~\ref{def:additional_factor_choices} first by cardinality and then by the indices of their factors. Assign each removed modulus to the first qualifying choice for its box. There are at most $4+\binom42=10$ choices per box. Lemma~\ref{lem:additional_modulus_removal} and the summed bounds in its proof give $o(1)$ over the $O(\lambda^4)$ boxes in Definition~\ref{def:unremoved}. This proves the identity.

For a removed modulus, Definition~\ref{def:sufficient_divisor} gives $l^3\le x^{999/1000}(W_0 Nx^{-1/1000})^{7/4}/\sqrt N$. Since $W_0=x^{o(1)}$ and $N\le\sqrt{2x}$, the exponent for $l$ is at most $(999/1000-7/4000+5/8)/3+o(1)=54075/100000+o(1)$.

In both ranges $r\ge\sqrt l$ and $r\le Nx^{-1/1000}\le W_0Nx^{-1/1000}$ by the extreme exponents. In the first range $1000\log_x(l^3\sqrt N/r^{7/4})\le3\cdot510+220-7\cdot430/4=997.5$. In the second range the same quantity is at most $3\cdot540+250-7\cdot498/4=998.5$. Both values are at most 999. Thus Definition~\ref{def:sufficient_divisor} applies, excluding the modulus by Definition~\ref{def:unremoved}.
\end{proof}

\begin{definition}[Middle frequencies]\label{def:middle}
Use $\mathcal L_*$ of Definition~\ref{def:unremoved} and the groups of Definition~\ref{def:adapt_group}. In each group let $\mathcal E''$ be $\mathcal E'$ restricted to $K_0<|h|\le K_1$ with $K_0,K_1$ of Definition~\ref{def:lower_shift_cut} and Lemma~\ref{lem:upper_shift_cut}. Set $E_x'':=\max|\mathcal E''|$, taking zero for an empty maximum.
\end{definition}

\begin{lemma}[Range]\label{lem:middle}
Uniformly in Definition~\ref{def:middle}, $\mathcal E'=\mathcal E''+O(x^{-1/30000+o(1)})$. Every retained $h$ satisfies $x^{19/5000}<|h|\le x^{761/4000+o(1)}$.
\end{lemma}
\begin{proof}
Subtract the initial sum up to $\min(K_0,K_1)$ from the initial sum up to $K_1$. This gives $\mathcal E''$ also when $K_1\le K_0$. Lemma~\ref{lem:lower_shift_cut} bounds the subtracted sum and Lemma~\ref{lem:upper_shift_cut} replaces the longer sum by $\mathcal E'$ with error $O(x^{-1})$.

The lower bound holds by Definition~\ref{def:lower_shift_cut}. To bound $K_1$ use $UV=Z_0\le X_*$ and $NV\le x^{646/1000+o(1)}$ by Lemmas~\ref{lem:adapt_length} and~\ref{lem:permitted}. Thus $K_1=8x^{1/4000} Z_0 NV/x$ has exponent at most $1/4000+544/1000+646/1000-1+o(1)=761/4000+o(1)$.
\end{proof}

\begin{theorem}[Unconditional estimate on the remaining range]\label{thm:middle}
For each fixed tuple of Definition~\ref{def:shifts}, $E_x''\preceq1$ and there is a constant $C>0$ with $|T_x^\sharp|\le C W_0\lambda^{79/2}\sqrt{E_x''}+o(1)$.
\end{theorem}
\begin{proof}
The moment bound in Lemma~\ref{lem:congruent_omitted} holds on the restricted sets by the proof of Lemma~\ref{lem:permitted_part}. That lemma gives $\mathcal E'=\mathcal D'+O(Y_0^{-1/3})$ on each group. Lemma~\ref{lem:middle} therefore gives $E_x''\preceq1$. By Theorem~\ref{thm:unremoved} we can use the bound for $T_x(\mathcal L_*)$ in Lemma~\ref{lem:permitted_part}. Replace $\max\sqrt{|\mathcal E'|}$ there by its upper bound $\sqrt{E_x''}+O(x^{-1/60000+o(1)})$ from Lemma~\ref{lem:middle}. The error tends to zero after multiplication by $W_0\lambda^{79/2}$ by Lemma~\ref{lem:mass}, proving the claim.
\end{proof}

\begin{theorem}[Conditional bound on the loss]\label{thm:middle_frequency_loss_bound}
For the single square of Theorem~\ref{thm:sharp_score}, suppose $W_0^2\lambda^{79} E_x''\to0$. Then $B>0$, $P\ge1+162353454/10^{12}$ and $L/B<992894/10^6$. Infinitely many translates of the fixed tuple contain two or more primes.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:middle} and the hypothesis give $T_x^\sharp=o(1)$. Thus Theorem~\ref{thm:sharp_score} gives $P\ge1+162353454/10^{12}$ and $0<B<22845801269/10^{12}$. Dividing as in Theorem~\ref{thm:difference_conditional_bound} gives $(P-1)/B>7106/10^6$ and hence the strict comparison by Definition~\ref{def:budget}. The conclusion on translates follows from $P>1$ as in Theorem~\ref{thm:sufficient}.
\end{proof}

\subsection{Two integers in the same residue class}

\begin{definition}[Restriction on the two roots]\label{def:joint_set}
Let $\Omega$ be a fixed subset of the pairs outside the rectangles of Definition~\ref{def:rectangles}. Require $\ind_\Omega$ to be a finite sum of products $f(y)h(y')$ with $f,h$ as in Definition~\ref{def:retained_functions}. In Definitions~\ref{def:sharp_coefficients} and~\ref{def:sharp_boxes} retain just the pairs in $\Omega$, giving coefficients $w_i^\Omega$ and the sum $T_x^\Omega$.
\end{definition}

\begin{definition}[Divisors and scales]\label{def:joint_group}
Fix $0<\epsilon_0\le1/100000$. Use Definitions~\ref{def:permitted} and~\ref{def:permitted_part} for $T_x^\Omega$ with $\sqrt l\le r\le W_0 N x^{-\epsilon_0}$. In each box allow the pairing of Definition~\ref{def:four_scales} or a choice in Definition~\ref{def:additional_factor_choices}. Use $T_x^\Omega(\mathcal L)$ for the contribution selected.
\end{definition}

\begin{definition}[Length of the frequency sum]\label{def:joint_end}
Use $\mathcal D',\mathcal E',\mathcal E'(K')$ from Definitions~\ref{def:congruent_moment}, \ref{def:difference_sum} and~\ref{def:initial} in the groups of Definition~\ref{def:joint_group}. Set $K_+:=8x^{\epsilon_0/4}UV^2/M$. Use $b_0:=79$ for the original pairing throughout and $b_0:=93$ if other choices are allowed.
\end{definition}

\begin{lemma}[Reduction for the selected pairs]\label{lem:joint_end}
Uniformly in Definition~\ref{def:joint_end}, $\mathcal D'=\mathcal E'(K_+)+O(Y_0^{-1/3})\preceq1$ and $|T_x^\Omega(\mathcal L)|\ll W_0\lambda^{b_0/2}\max\sqrt{|\mathcal E'(K_+)|}+o(1)$.
\end{lemma}
\begin{proof}
The support and absolute coefficient bounds in Lemma~\ref{lem:sharp_coefficient_bounds} hold since the expansion keeps a subset of the same ordered pairs. In particular $v\asymp V$, $V\le4U$ and $UV\ge Q/2$ by the dyadic ranges and $r\ge\sqrt l$. By Lemmas~\ref{lem:four_scales} and~\ref{lem:additional_supports_and_norms} we have $N\gg x^{1/3}$ and $N^2\le2x$. Hence $Q/r\ge x^{\epsilon_0-o(1)}$ and $U Y_0\ll N$.

Apply the proof of Lemma~\ref{lem:permitted_part}. The added conductors now exceed $x^{\epsilon_0/2}$ for large $x$. On each interval with lower endpoint $D\ge x^{\epsilon_0/2}/2$, the term $x/D$ in Lemma~\ref{lem:extra_box} is still $O(x\lambda^{-5H})$. Lemma~\ref{lem:extra_weight} therefore gives the same error, using the norm estimates in the proof of Lemma~\ref{lem:additional_modulus_removal} for the additional choices. In the row bounds of Lemma~\ref{lem:congruent_omitted} the comparison $UY_0\ll N$ suffices. The remaining conductors satisfy $s_j>Q/(rY_0)>1$ eventually, so the zero frequency vanishes by the local argument of Lemma~\ref{lem:difference_zero}. These facts give $\mathcal D'\preceq1$ and $\mathcal D'=\mathcal E'+O(Y_0^{-1/3})$.

For $|h|>K_+$ the transform argument has magnitude above $x^{\epsilon_0/4}$ since $D_\xi\le8UV^2$. Integration by parts as in Lemma~\ref{lem:upper_shift_cut} with order greater than $4A/\epsilon_0$ gives $O_A(x^{-A})$ per transform. The other factors and the number of terms have polynomial bounds. Taking $A$ large makes the total error $O(x^{-1})$. This proves the moment estimate. The group count and Cauchy--Schwarz in Lemma~\ref{lem:permitted_part} give the claimed inequality with exponent $79/2$. The norm of $\alpha_m$ costs at most another $\lambda^7$ for additional choices by Lemma~\ref{lem:additional_modulus_removal}. In both cases $W_0\lambda^{b_0/2}Y_0^{-1/6}=o(1)$, giving the result.
\end{proof}

\begin{definition}[Congruent pairs]\label{def:joint_pairs}
Fix a box, site and group in Definition~\ref{def:joint_group}. Fix $r,a,g'$ as in Definition~\ref{def:fixed_indices}. For intervals $I_1,I_2\subseteq I_*:=[N,16N]$ set $\mathcal P(I_1,I_2):=\{(n_1,n_2)\in(I_1\times I_2)\cap\mathbb Z^2:n_1\equiv n_2\bmod r\}$. Put $\mathcal P:=\mathcal P(I_*,I_*)$ and $L_0:=N^2/r$.
\end{definition}

\begin{definition}[Pair weights]\label{def:joint_weight}
On $\mathcal P$ put $b(n_1,n_2):=\beta_{n_1}\overline{\beta_{n_2}}\ind_{g'(n_1,n_2)\le Y_0}\ind_{|n_2-n_1|>N/Y_0}$, where $(n_1,n_2)$ in the first indicator denotes the greatest common divisor. Take the lists $\xi$ and $c_\xi$ in Definitions~\ref{def:frequency_list} and~\ref{def:frequency_weight} with $1\le K'\le K_+$.
\end{definition}

\begin{definition}[Functions of two integers]\label{def:joint_functions}
Use $P_\xi(n_1,n_2)$ for the product in Lemma~\ref{lem:local_difference} on $\mathcal P$, zero if $(n_j,l_j)>1$ for either $j$. Put $W_\xi(y,z):=\int g(wy)g(wz)\mathrm e(-whM/D_\xi)\d w$ on $[1,16]^2$. For $\xi,\xi'$ as in Definition~\ref{def:two_lists}, put $F:=P_\xi\overline{P_{\xi'}}$.
\end{definition}

\begin{definition}[Correlation on rectangles]\label{def:joint_mean}
Use $\mathcal M,T$ of Definition~\ref{def:list_average}. For each pair of lists put $C:=L_0^{-1}\max_{I_1,I_2}|\sum_{\mathcal P(I_1,I_2)} F(n_1,n_2)|$. Use $\mathcal C$ for the maximum of $\mathcal M(C)$ over $r,a,g'$ in Definition~\ref{def:joint_pairs}, with value zero for an empty set.
\end{definition}

\begin{lemma}[Averaging in both integers]\label{lem:joint_mean}
With Definition~\ref{def:joint_mean}, $|\mathcal E'(K')|\le x^{o(1)} K'\sqrt{\mathcal C}$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:frequency_weight}, sum over $t$ first, taking $t=(n_2-n_1)/r$. Apart from the interval for $n$ and the restriction on the difference, all list conditions are independent of $t$. The two restrictions on the pair are included in Definition~\ref{def:joint_weight}. Thus $\mathcal E'(K')$ is the sum over $r,a,g'$ of $S_0/(N^2V^2)$, where
$S_0:=\sum_{\mathcal P}b(n_1,n_2)\sum_\xi c_\xi W_\xi(n_1/N,n_2/N)P_\xi(n_1,n_2)$.
The bound $|b|+|c_\xi|\le x^{o(1)}$ follows from Lemmas~\ref{lem:frequency_weight} and~\ref{lem:additional_supports_and_norms}.

The integral in Definition~\ref{def:joint_functions} is over $1/16\le w\le2$. Differentiating at most once in each argument, including the mixed derivative, gives bounded functions by smoothness of $g$. Thus $W_\xi\overline{W_{\xi'}}$ has the same bounds. Two applications of partial summation give an absolute bound $O(L_0 C)$ for its sum against $F$ on $\mathcal P$, with arguments divided by $N$. Indeed the boundary terms use the supremum and the integrals of the first derivatives along edges, and the interior term uses the integral of the absolute mixed derivative. All are bounded after rescaling.

Since $r\le N$ eventually, $\#\mathcal P\ll N(1+N/r)\ll L_0$. Thus $\sum_{\mathcal P}|b|^2\le x^{o(1)}L_0$. In the expansion of the other squared norm the pair $\xi,\xi'$ costs at most $x^{o(1)}L_0 C$ by the partial summation estimate. By Definition~\ref{def:list_average}, the sum of these $C$ is $T^2\mathcal M(C)$.
We have
\[
\begin{aligned}
|S_0|^2
&\le x^{o(1)} L_0\sum_{\mathcal P}|\sum_\xi c_\xi W_\xi(n_1/N,n_2/N)P_\xi(n_1,n_2)|^2\\
&\le x^{o(1)} L_0^2 T^2\mathcal M(C)\\
&\le x^{o(1)} L_0^2 T^2\mathcal C.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz on $\mathcal P$.
The second step follows from summing the estimates for pairs of lists.
The last step follows from the maximum in Definition~\ref{def:joint_mean}.

There are at most $Ux^{o(1)}$ outer choices as in Lemma~\ref{lem:frequency_weight}. Since $U L_0\le N^2$ and $T=K'V^2$, taking square roots and summing proves the claim.
\end{proof}

\subsection{Completion on pairs of congruent integers}

\begin{definition}[Prime factors on each side]\label{def:dual_period}
In Definitions~\ref{def:joint_functions} and~\ref{def:joint_mean}, for $j=1,2$ set $D_j':=[v_j,v_{j+2}]$, $u_j':=(v_j,v_{j+2})$, $A_j':=(v_j,h)(v_{j+2},h')$ and $A':=A_1'A_2'$. Use $R',J$ of Definition~\ref{def:two_lists}.
\end{definition}

\begin{lemma}[Common factors with the frequencies]\label{lem:dual_average}
We have $\mathcal M(A')\le x^{o(1)}$ and $\mathcal M(u_1'u_2')\le x^{o(1)}$.
\end{lemma}
\begin{proof}
Fix nonzero $h,h'$. For the sum of $A'$ enlarge the ranges to four independent integers from one to $2V$, with the extra choices costing $x^{o(1)}$ by Lemma~\ref{lem:list_average}. For each integer paired with $h$, bound its greatest common divisor by the sum of the common divisors. The sum over that integer is at most $\sum_{d\mid |h|} d(2V/d)=2V\tau(|h|)$. The integers paired with $h'$ have the same estimate with $|h'|$. The divisor bound and the $O((K')^2)$ choices of both frequencies give $x^{o(1)}T^2$ before normalization, by Definition~\ref{def:dual_period}.

For the second estimate every prime dividing $u_1'u_2'$ divides $J$. Each of these two divisors is squarefree, and a prime common to both divides $g'$. Hence $u_1'u_2'\le g' J$. Now apply $g'\le Y_0=x^{o(1)}$ and Lemma~\ref{lem:list_shared}.
\end{proof}

\begin{definition}[Functions away from the common class]\label{def:dual_out}
For $p\mid r$ use the local factor of Lemma~\ref{lem:common_phase} at $n_1$, with product $F_0(n_1)$. Put all local factors for $p\mid g'$ in $F_{12}(n_1,n_2)$. At $p\nmid rg'$ put the factors belonging to $v_j,v_{j+2}$ in $F_j(n_j)$ for $j=1,2$. Include the corresponding unit indicators.
\end{definition}

\begin{lemma}[Local separation]\label{lem:dual_out}
On $\mathcal P$ we have $F=F_0 F_{12} F_1 F_2$. Away from $g'$, the function $F_j$ has the form in Definition~\ref{def:shift_base} with period $D_j'/g'$ and exceptional divisor dividing $u_j' A_j'$.
\end{lemma}
\begin{proof}
At the primes in $r$ use $n_1\equiv n_2\bmod r$ and Lemma~\ref{lem:common_phase}. At a prime in $g'$ keep the complete local product from both lists. It depends only on the two residues modulo that prime. Elsewhere each list has at most one complementary factor divisible by the prime. Lemma~\ref{lem:local_difference} then depends on a single argument at that prime for each list, and the two lists multiply even if the arguments differ. This proves the product formula of Definition~\ref{def:dual_out}.

On side $j$, a prime occurring in both lists divides $u_j'$. A prime occurring just once on this side either divides the frequency of that occurrence, in which case it divides $A_j'$, or gives Definition~\ref{def:shift_local} with $b=0$ by the unit sum in Lemma~\ref{lem:complement_phase}. This last calculation is independent of the occurrence on the other side. Every exceptional factor has absolute value at most 16 by the absolute local estimates in that lemma. Take the exceptional divisor to be the product of the exceptional primes in $D_j'/g'$.
\end{proof}

\begin{definition}[Rectangle sums]\label{def:dual_fourier}
For positive periods $d_1',d_2'$ divisible by $r$, let $H(n_1,n_2)$ be periodic with these respective periods and zero off $n_1\equiv n_2\bmod r$. Let $\mathcal F(H)$ be the maximum absolute value of an unnormalized Fourier coefficient of $H$ on $\mathbb Z/d_1'\mathbb Z\times\mathbb Z/d_2'\mathbb Z$.
\end{definition}

\begin{lemma}[Completion]\label{lem:dual_fourier}
For polynomially bounded periods $d_j'\ge Q$ in Definition~\ref{def:dual_fourier}, $|\sum_{\mathcal P(I_1,I_2)} H|\le x^{o(1)}\mathcal F(H)$.
\end{lemma}
\begin{proof}
Expand both interval counts modulo $d_j'$ by additive orthogonality. The absolute coefficients in each expansion sum to $O(1+N/d_j'+\log d_j')$ by Lemma~\ref{lem:shift_base}. Both sums are $x^{o(1)}$ since $N\le\sqrt{2x}$ and $d_j'\ge Q=x^{1/2+o(1)}$. Each Fourier sum costs at most $\mathcal F(H)$ by Definition~\ref{def:dual_fourier}, proving the bound.
\end{proof}

\begin{lemma}[Completion with both lists]\label{lem:dual_full}
For Definition~\ref{def:joint_mean}, $\mathcal C\le x^{o(1)}(1/T+U^{3/2}V^2/N^2)$.
\end{lemma}
\begin{proof}
Use the local product on congruent pairs and zero elsewhere, with periods $rD_j'\ge rv_j>Q$. The Chinese remainder theorem factors each Fourier sum, adding linear phases locally. At $p\mid r$ the residues coincide. Lemmas~\ref{lem:common_phase} and~\ref{lem:shift_local} with no shifts give $O(\sqrt p)$ there unless $p\mid R'$, when we use $p$.

At primes dividing $g'$ there are two variables, at total cost at most $16^{\omega(g')}(g')^2=x^{o(1)}$. For every other prime outside $r$, Lemma~\ref{lem:dual_out} allows separate complete sums in each variable present. On side $j$ their product is bounded in absolute value by $x^{o(1)}\sqrt{D_j'u_j'A_j'}$ by the complete sum argument of Lemma~\ref{lem:shift_base}. The identity $D_j'u_j'=v_jv_{j+2}$ gives
$\mathcal F(F)\le x^{o(1)}\sqrt{U R'} V^2\sqrt{A'}$.
Lemma~\ref{lem:dual_fourier} and division by $L_0$ give $C\le x^{o(1)} U^{3/2}V^2\sqrt{R'A'}/N^2$.

The proof of Lemma~\ref{lem:exceptional_list_pairs} gives $\mathcal M(\mathcal G R')\le x^{o(1)}$. Thus $\mathcal M(\mathcal G\sqrt{R'A'})\le x^{o(1)}$ by Cauchy--Schwarz and Lemma~\ref{lem:dual_average}. For $R'>T$ use $C\le x^{o(1)}$ by the local bounds and $\#\mathcal P\ll L_0$. Lemma~\ref{lem:exceptional_list_pairs} bounds this part by $x^{o(1)}/T$, as required.
\end{proof}

\begin{definition}[Sums in one residue class]\label{def:dual_class}
For $j=1,2$, an interval $I_j\subseteq I_*$ and real $\alpha$, put $B_j(b):=\sum_{n\in I_j,\ n\equiv b\bmod r} F_j(n)\mathrm e(\alpha n)$ using Definition~\ref{def:dual_out}. Let $M_j$ be the supremum of $\sum_{b\bmod r}|B_j(b)|^2$ over $I_j,\alpha$.
\end{definition}

\begin{lemma}[Shifts by a divisor]\label{lem:dual_class}
For each $j$ in Definition~\ref{def:dual_class}, $M_j\le x^{o(1)} N u_j'\sqrt{A_j'}$.
\end{lemma}
\begin{proof}
Fix $I_j,\alpha$ and set $d:=D_j'/g'$. In the expanded square the diagonal costs $Nx^{o(1)}$ by Lemma~\ref{lem:dual_out}. Pair opposite differences by conjugation. For each positive difference $rt$ the twist is constant and the interval is $I_j\cap(I_j-rt)$. By Lemmas~\ref{lem:dual_out} and~\ref{lem:shift_base} the absolute contribution at this difference is at most
$x^{o(1)}(1+N/d)\sqrt{d u_j' A_j'(t,d)}$
since $(r,d)=1$. For $t\le16N/r$, summing $\sqrt{(t,d)}$ costs at most $(16N/r)\sum_{e\mid d}e^{-1/2}\le (N/r)x^{o(1)}$ by counting multiples.

The identity $d=v_jv_{j+2}/(g'u_j')$ gives $\sqrt{d u_j'}\le2V$ and $\sqrt{u_j'/d}\le2\sqrt{g'}u_j'/V$. Thus the total contribution away from the diagonal is at most $x^{o(1)}(N/r)(V+Nu_j'/V)\sqrt{A_j'}$ since $g'\le Y_0=x^{o(1)}$. Both $V\le4r$ and $N/V\le x^{o(1)}r$ hold by $V\le4U$ and $UV\ge Q/2$. Hence the two contributions together are bounded by $x^{o(1)}N u_j'\sqrt{A_j'}$ since $u_j',A_j'\ge1$. Taking the supremum proves the result.
\end{proof}

\begin{lemma}[Average over classes]\label{lem:dual_small}
In Definition~\ref{def:joint_mean}, $\mathcal C\le x^{o(1)}U/N$.
\end{lemma}
\begin{proof}
Expand the factor $F_{12}$ of Definition~\ref{def:dual_out} on the two residue spaces modulo $g'$ in additive characters. There are $(g')^2=x^{o(1)}$ terms with each coefficient at most $16^{\omega(g')}$ in absolute value. For each term the rectangle sum has the form $\sum_{b\bmod r}F_0(b)B_1(b)B_2(b)$ by Lemma~\ref{lem:dual_out}, allowing separate twists in Definition~\ref{def:dual_class}. Since $|F_0|\le1$, Cauchy--Schwarz bounds its magnitude by $\sqrt{M_1M_2}$. Thus Lemma~\ref{lem:dual_class} gives $C\le x^{o(1)}(U/N)\sqrt{u_1'u_2'}(A')^{1/4}$ after division by $L_0$. The average of the last two factors is $x^{o(1)}$ at most by Cauchy--Schwarz, Lemma~\ref{lem:dual_average} and $(A')^{1/2}\le A'$. This proves the result.
\end{proof}

\subsection{Shifting both integers by the same amount}

\begin{definition}[Period to remove]\label{def:parallel_shift_period}
For two lists as in Definition~\ref{def:joint_functions} set $q:=B_\xi$ and $D':=r B_{\xi'}$. On congruent pairs factor $F=H_q H'$ by putting the local factors at $p\mid q$ into $H_q$ and those at $p\mid D'$ with $p\nmid q$ into $H'$. Extend $H'$ by zero to all other pairs.
\end{definition}

\begin{definition}[Simultaneous shift]\label{def:simultaneous_shift}
For $q\le N$ set $J_0:=\lceil16N/q\rceil$. For an integer $s'$ put $\Delta_{s'}H'(n_1,n_2):=H'(n_1+s',n_2+s')\overline{H'(n_1,n_2)}$. Let $C(s')$ be the maximum in Definition~\ref{def:joint_mean} with $\Delta_{s'}H'$ in place of $F$, including the division by $L_0$.
\end{definition}

\begin{lemma}[Shift bound]\label{lem:simultaneous_shift_bound}
For $q\le N$ in Definition~\ref{def:simultaneous_shift}, $C^2\le x^{o(1)}(q/N+J_0^{-1}\sum_{j=1}^{J_0} C(qj))$.
\end{lemma}
\begin{proof}
Group $\mathcal P(I_1,I_2)$ by $t=(n_2-n_1)/r$ and the residue $b$ of $n_1$ modulo $q$. There are $O(Nq/r)$ groups, including the possible difference zero. In each group both residues modulo $q$ are fixed. Thus $H_q$ of Definition~\ref{def:parallel_shift_period} is constant and bounded by $x^{o(1)}$ by Lemma~\ref{lem:complement_phase}. Let $S_{t,b}$ be the sum of $H'$ in the group.

In $\sum_{t,b}|S_{t,b}|^2$ the diagonal costs $L_0x^{o(1)}$ by the count in Lemma~\ref{lem:joint_mean}. A positive difference $qj$ in the first coordinate gives the same difference in the second. Summing over $t,b$ yields the sum of $\Delta_{qj}H'$ on congruent pairs in the intervals $I_i\cap(I_i-qj)$. By Definition~\ref{def:simultaneous_shift} its absolute value is at most $L_0C(qj)$. The opposite difference gives its conjugate.
We have
\[
\begin{aligned}
|\sum_{\mathcal P(I_1,I_2)}F|^2
&\le x^{o(1)}(Nq/r)\sum_{t,b}|S_{t,b}|^2\\
&\le x^{o(1)}(Nq/r)L_0(1+\sum_{j=1}^{J_0}C(qj)).
\end{aligned}
\]
The first step follows from Cauchy--Schwarz over the groups.
The last step follows from summing the bounds for the diagonal and the paired differences.

Divide by $L_0^2$ and maximize over $I_1,I_2$. The factor $(Nq/r)/L_0$ equals $q/N$. Since $qJ_0\le17N$, this gives $C^2\le x^{o(1)}(q/N+J_0^{-1}\sum_{j=1}^{J_0}C(qj))$.
\end{proof}

\begin{lemma}[Shifted sum]\label{lem:parallel_full}
For integers $j\ge1$, $C(qj)\le x^{o(1)}(U^{3/2}V/N^2)\sqrt{R' J (j,D')}$.
\end{lemma}
\begin{proof}
Use the periods $rv_3$ and $rv_4$ in Lemma~\ref{lem:dual_fourier}. Indeed every remaining prime outside $r$ occurs only in the second list and on one side, since the common primes of $v_3,v_4$ divide $g'\mid q$. Each period exceeds $Q$. Both arguments shift by the same integer, so the congruence condition is preserved.

At each complete Fourier frequency there is one local variable for $p\mid r$. Its factor is $O(\sqrt p)$ by Lemmas~\ref{lem:common_phase} and~\ref{lem:shift_local}, unless $p\mid R'j$, since $(r,q)=1$. In the exceptional case use $p$. For $p\mid v_3v_4$ outside $J$, the prime does not divide $q$ and the local factor before shifting has the form in Definition~\ref{def:shift_local} by Lemma~\ref{lem:complement_phase}. Lemma~\ref{lem:shift_local} again gives $O(\sqrt p)$ unless $p\mid j$. For $p\mid J$ or $p\mid j$ with just one variable, use $O(p)$, including a constant factor one before completion if $p\mid q$. For $p\mid g'$ there are two independent variables at cost at most $p^2$. Their total cost is $x^{o(1)}$ since $g'\le Y_0$.

Multiplying gives an upper bound $x^{o(1)}\sqrt{r v_3v_4 R'J(j,D')}$ for the complete sums. Lemma~\ref{lem:dual_fourier} and division by $N^2/r$ prove the assertion since $r<2U$ and $v_3,v_4<2V$.
\end{proof}

\begin{lemma}[Averaging after the shift]\label{lem:parallel_mean}
We have $\mathcal C\le x^{o(1)}(1/T+(V^2/N+U^{3/2}V/N^2)^{1/2})$.
\end{lemma}
\begin{proof}
If $q>N$ then $V^2/N>1/4$ since $q\le v_1v_2<4V^2$. Thus the trivial bound $C\le x^{o(1)}$ suffices for such pairs. Otherwise the mean of $\sqrt{(j,D')}$ over $1\le j\le J_0$ is at most $\sum_{d\mid D'}d^{-1/2}=x^{o(1)}$ by counting multiples. Lemmas~\ref{lem:simultaneous_shift_bound} and~\ref{lem:parallel_full} give
$C\le x^{o(1)}(V^2/N+U^{3/2}V/N^2)^{1/2}(R'J)^{1/4}$
since $R'J\ge1$. This also holds in the first case. Average on $R'\le T$ using $(R'J)^{1/4}\le\sqrt{R'J}$ and Lemma~\ref{lem:exceptional_list_pairs}. For $R'>T$ apply the trivial bound and the other estimate in that lemma. Taking the maximum of Definition~\ref{def:joint_mean} proves the claim.
\end{proof}

\begin{definition}[Three factors]\label{def:parallel_rates}
For Definition~\ref{def:joint_end} put $Z_a:=\sqrt{U/N}$, $Z_b:=U^{3/4}V/N$ and $Z_c:=(V^2/N+U^{3/2}V/N^2)^{1/4}$. Put $Z:=\min(Z_a,Z_b,Z_c)$.
\end{definition}

\begin{theorem}[Bound through a given frequency]\label{thm:parallel_rates}
For every group in Definition~\ref{def:joint_end} and $0\le K'\le K_+$,
$|\mathcal E'(K')|\le x^{o(1)}\min(K'Z_a,\sqrt{K'}/V+K' Z)$.
\end{theorem}
\begin{proof}
For $K'<1$ the sum is empty. Otherwise Lemma~\ref{lem:dual_small} bounds $\mathcal C$ by $x^{o(1)}Z_a^2$. Lemmas~\ref{lem:dual_full} and~\ref{lem:parallel_mean} give bounds $x^{o(1)}(1/T+Z_b^2)$ and $x^{o(1)}(1/T+Z_c^2)$, respectively. Apply Lemma~\ref{lem:joint_mean} to each, using $\sqrt{v+w}\le\sqrt v+\sqrt w$ for nonnegative $v,w$. Since $K'/\sqrt T=\sqrt{K'}/V$ by Definition~\ref{def:list_average}, taking the minimum gives both estimates in the statement by Definition~\ref{def:parallel_rates}.
\end{proof}

\begin{definition}[Divisor test]\label{def:joint_divisor}
For a box and a modulus $l$ as in Definition~\ref{def:joint_group}, let $N_{\max}$ be the largest scale allowed there. Remove $l$ in this box when it has a divisor $r$ with $\sqrt l\le r\le W_0 N_{\max} x^{-\epsilon_0}$ and $l^3\le x^{1-\epsilon_0}r^{5/4}$. Denote the remaining subsets by $\mathcal L_0$.
\end{definition}

\begin{lemma}[All frequencies for the removed moduli]\label{lem:joint_divisor}
With $N=N_{\max}$ and any qualifying divisor in Definition~\ref{def:joint_divisor}, $|\mathcal E'(K_+)|\le x^{-3\epsilon_0/8+o(1)}$ on groups of removed moduli.
\end{lemma}
\begin{proof}
In every group of Definition~\ref{def:joint_end}, $\sqrt{K_+}/V=\sqrt8 x^{\epsilon_0/8}\sqrt{UN/x}$. Since $U\le W_0 Nx^{-\epsilon_0}$ and $N^2\le2x$, this is at most $x^{-3\epsilon_0/8+o(1)}$. In a nonempty group of removed moduli choose $l=rv$. As $Z_0\le l$ and $U>r/2$, we have $Z_0^3/U^{5/4}\le 2^{5/4}l^3/r^{5/4}$. The right side is at most $2^{5/4}x^{1-\epsilon_0}$ by Definition~\ref{def:joint_divisor}.
We have
\[
\begin{aligned}
K_+Z_b
&=8x^{\epsilon_0/4} U^{7/4}V^3/(MN)\\
&=8x^{\epsilon_0/4} Z_0^3/(x U^{5/4})\\
&\ll x^{-3\epsilon_0/4}.
\end{aligned}
\]
The first step follows from Definitions~\ref{def:joint_end} and~\ref{def:parallel_rates}.
The second step follows from $MN=x$ and $UV=Z_0$.
The last step follows from $Z_0^3/U^{5/4}\ll x^{1-\epsilon_0}$.

Since $Z\le Z_b$, Theorem~\ref{thm:parallel_rates} gives the assertion.
\end{proof}

\begin{theorem}[Enlarged divisor range]\label{thm:joint_divisor}
For each $\Omega$ of Definition~\ref{def:joint_set}, $T_x^\Omega=T_x^\Omega(\mathcal L_0)+o(1)$. Every modulus removed in Definition~\ref{def:unremoved} also satisfies the new test. All removed moduli satisfy $l\le x^{13/24-3\epsilon_0/4+o(1)}$. In particular the test applies if $(1000\log_x N_{\max},1000\log_x r,1000\log_x l)$ belongs to $[499.7,500]\times[499,499.5]\times[541,541.2]$ for some $r\mid l$.
\end{theorem}
\begin{proof}
At each box take a choice attaining $N_{\max}$, breaking ties by a fixed ordering. Use the largest qualifying divisor for each removed modulus. Lemma~\ref{lem:joint_divisor} and Lemma~\ref{lem:joint_end} with $b_0=93$ show that the removed contribution tends to zero since $W_0\lambda^{93/2}=x^{o(1)}$. This proves the identity.

For a divisor of Definition~\ref{def:sufficient_divisor}, the upper bound on $r$ holds with $N_{\max}$ in Definition~\ref{def:joint_divisor}. Also $r\le N$ eventually since $W_0=x^{o(1)}$. Thus $l^3\le x^{999/1000}r^{5/4}\sqrt{r/N}\le x^{1-\epsilon_0}r^{5/4}$. This proves the inclusion for the choices of Definition~\ref{def:unremoved}.

Conversely, the new test implies $r\le x^{1/2-\epsilon_0+o(1)}$ since $N_{\max}\le\sqrt{2x}$. Inserting this in $l^3\le x^{1-\epsilon_0}r^{5/4}$ gives the stated exponent since $(1+5/8)/3=13/24$ and $(1+5/4)/3=3/4$. In the indicated ranges, $2\cdot499>541.2$ and $499.5+1000\epsilon_0<499.7$. Finally $3\cdot541.2-5\cdot499/4=999.85<1000(1-\epsilon_0)$, so the test applies throughout. This interval for $l$ is above the upper exponent in Theorem~\ref{thm:unremoved}.
\end{proof}

\subsection{Selecting a divisor for the two-variable estimate}

\begin{definition}[Two restrictions]\label{def:pair_restrictions}
Fix $t_0\in\{192,214\}$. Let $\Omega_{t_0}$ consist of the pairs outside the rectangles of Definition~\ref{def:rectangles} with $\min(U_1(y),U_1(y'))\le t_0$. Set $c_0:=432+t_0$. Use the lists and total $\gamma$ of Definition~\ref{def:lists} for those pairs.
\end{definition}

\begin{definition}[Removal of small entries]\label{def:trim_pair}
Take real $a_0,b_1$ with $a_0+b_1\ge580$. Require either $a_0\ge308$ and $b_1\ge t_0$, or $a_0\ge445$ and $b_1\ge124$. With $L'$ the current total of both lists, delete any entry at most $a_0+b_1-L'$ until all remaining entries exceed this number.
\end{definition}

\begin{lemma}[Restoring one entry]\label{lem:trim_step}
After deleting $u$ from total $L'$, any subset of sum in $[L'-u-a_0,b_1]$ extends to one of sum in $[L'-a_0,b_1]$.
\end{lemma}
\begin{proof}
Keep the subset if its sum already reaches $L'-a_0$. Otherwise adjoin $u$. The new sum reaches $L'-a_0$ by the lower bound for the old sum. It is less than $L'-a_0+u\le b_1$ by Definition~\ref{def:trim_pair}. This gives the claim.
\end{proof}

\begin{definition}[Allowances for a list]\label{def:trim_count}
Put $(d_j')_{j=0}^8:=(0,0,14,29,35,42,46,46,0)$. Use $k_1,k_2$ for the final list lengths in Definition~\ref{def:trim_pair}, $k:=k_1+k_2$ and $L'$ for the final total.
\end{definition}

\begin{lemma}[At most three entries]\label{lem:trim_count}
At termination $k_1,k_2\le8$, $L'\le431+d_{k_1}'+d_{k_2}'$ and $k\le3$.
\end{lemma}
\begin{proof}
Each remaining entry exceeds $580-L'\ge580-544=36$ by Definitions~\ref{def:pair_restrictions} and~\ref{def:trim_pair}. Each list sums to at most 290, so each length is at most eight. If the first list has length eight, $U_8(y)>288>284$, giving $m(y)=290$ by Definition~\ref{def:root_cutoff}. If its length is between one and seven, its sum is at most $U_{k_1}(y)\le m(y)+d_{k_1}'$, using $U_6\le U_7$ at length six. The estimate also holds for the empty list. Apply the same argument to $y'$ and add, using Lemma~\ref{lem:largest_pair} for the sum of the two maxima. This gives the claimed bound with Definition~\ref{def:trim_count}.

In particular $L'\le523$. For $k\ge10$ we would have $L'>10(580-523)=570$. For $k=4,\ldots,9$ the respective upper bounds for $L'$ are $460,474,489,495,502,508$, by using 290 for a single nonempty list and maximizing $431+d_j'+d_{k-j}'$ for $1\le j,k-j\le8$. Denote each bound by $B_k$. The respective values of $k(580-B_k)-B_k$ are $20,56,57,100,122,140$. Thus $L'>k(580-L')\ge B_k$, a contradiction. This proves $k\le3$.
\end{proof}

\begin{lemma}[Subset interval]\label{lem:subset_interval}
In Definition~\ref{def:trim_pair} the original lists have a subset with sum in $[\gamma-a_0,b_1]$.
\end{lemma}
\begin{proof}
At termination take the empty subset if $L'\le a_0$. If only one list is nonempty, then $L'\le290$. Otherwise the lengths are $1,1$ or $1,2$ up to order by Lemma~\ref{lem:trim_count}, so $L'\le431+14=445$. Thus only the case $a_0\ge308$, $b_1\ge t_0$ needs further consideration. For two entries, one in each list, the smaller is at most $t_0$ by Definition~\ref{def:pair_restrictions}. Taking this entry leaves at most $290\le a_0$.

For three entries, each exceeds $580-445=135$, so the largest is less than $445-270=175\le b_1$. Take the largest entry. The two others have sum at most $2L'/3\le890/3<308$. This gives a subset with sum in $[L'-a_0,b_1]$ in every case. Apply Lemma~\ref{lem:trim_step} in reverse order of the deletions to restore the original lists.
\end{proof}

\begin{definition}[Choice on the remaining moduli]\label{def:trim_choice}
For $\Omega_{t_0}$ on $\mathcal L_0$ of Definition~\ref{def:joint_divisor} use the original pairing and $\nu$ of Definition~\ref{def:common_divisor_choice}. Let $r$ be the largest divisor of $l$ at most $W_0 x^{a_0/1000}$, with $a_0$ given in Table~\ref{tab:remaining_modulus_exponents}. Use the groups of Definition~\ref{def:joint_group}.
\end{definition}

\begin{lemma}[Factor sizes]\label{lem:trim_choice}
For Definition~\ref{def:trim_choice}, $\sqrt l\le r\le W_0 N x^{-\epsilon_0}$, $v\le x^{b_1/1000+o(1)}$ and $NV\le x^{c_0/1000+o(1)}$.
\end{lemma}
\begin{proof}
The factorization in Lemma~\ref{lem:modulus_split_ranges} applies to the retained terms by Lemma~\ref{lem:sharp_coefficient_bounds}. The extra condition in Definition~\ref{def:pair_restrictions} is a restriction on pairs of roots, so these terms still have the two original factors bounded as there. Since $a_0\ge290$ throughout Table~\ref{tab:remaining_modulus_exponents}, maximality gives $r\ge\sqrt l$. In the first range $N\gg x^{1/3}$ by Lemma~\ref{lem:four_scales}, and in the other three $a_0\le\nu-1$. These inequalities give the upper bound on $r$.

In the first range use $v\le\sqrt l\le x^{272/1000+o(1)}$. In the third range use the divisor from Lemma~\ref{lem:good_divisor}, so maximality gives $v\le x^{142/1000}$. In the second range $a_0>624-272-130/3>308$, $b_1>t_0$ and $a_0+b_1\ge624-130/3>580$. In the last range $a_0=456$ and $a_0+b_1=580$. In these two ranges take a contributing pair and assign each prime of $q=l/W_0$ to one coordinate as in Lemma~\ref{lem:good_divisor}. The lists of exponents satisfy Definition~\ref{def:pair_restrictions}. By Lemma~\ref{lem:subset_interval} there is a divisor $v'$ of $q$ with $q x^{-a_0/1000}\le v'\le x^{b_1/1000}$. Thus $l/v'$ is allowed and $v\le v'$ by maximality.

In the first three ranges $\nu+b_1\le c_0$. In the last, $\nu\le500+o(1)$ by $N\le\sqrt{2x}$, and $500+124\le c_0$. Since $V\le2v$, this gives the bound for $NV$.
\end{proof}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Exponents for the two factors of each remaining modulus.}
\label{tab:remaining_modulus_exponents}
\begin{tabular}{|c|c|c|}
\hline
\textbf{Range} & $a_0$ & $b_1$\\ \hline
$\nu\le c_0-272$ & $290$ & $272$\\
$c_0-272<\nu<432$ & $\nu-130/3$ & $c_0-\nu$\\
$432\le\nu\le c_0-142$ & $431$ & $142$\\
$\nu>c_0-142$ & $456$ & $124$\\
\hline
\end{tabular}
\end{table}

\subsection{The cost of the restriction on the largest coordinate}

\begin{definition}[A square of pairs]\label{def:largest_coordinate_event}
Let $A:=\{y\in\Delta_{33}:U_1(y)>192\}$, $A^c:=\Delta_{33}\setminus A$ and $\iota(y):=\ind_A(y)$. For a rectangle $D\times E$ in Definition~\ref{def:cut_indicators} let $Q_0(T;D,E)$ denote its contribution with $A\times A$ deleted. Use the sum over the three remaining products of intersections with $A,A^c$.
\end{definition}

\begin{lemma}[One coordinate]\label{lem:largest_coordinate_mass}
For Definition~\ref{def:largest_coordinate_event}, $H(A)<8341402/10^{12}$.
\end{lemma}
\begin{proof}
The sum of all coordinates multiplied by 290 is at most 290, so at most one coordinate can exceed $192/290$. The 33 possible choices are disjoint. By symmetry and the zero mass of the boundary hyperplanes, $H(A)=T_1(192)$ in Definition~\ref{def:tail_sum}.

Use the integer coefficients of Lemma~\ref{lem:tail_integral} at $k=1$. For each $l,v,w$ in Definition~\ref{def:parts_tail} put $m:=j'+b'$ and use the integer
$Z_{l,v,w}290^{69-m}\sum_{i=j'}^m\binom mi 98^i192^{m-i}$.
Let $S$ be their sum. The integer calculation of Lemma~\ref{lem:upper_integers} applies since $290-192=98$. Multiplying $S$ by $10^{18}\cdot986\cdot33$ and dividing by $100d_*290^{69}$ gives integer quotient $8341401453512$. This is $\lfloor10^{18}T_1(192)\rfloor$ by Lemma~\ref{lem:tail_integral}, proving the strict bound.
\end{proof}

\begin{definition}[Vectors for the three products]\label{def:three_products}
In $\mathbb R^2$ let $\mathbf b_0:=(1,0)$, $\mathbf b_1:=(1/2,\sqrt3/2)$, $\mathbf a_0:=(1,1/\sqrt3)$ and $\mathbf a_1:=(1,-1/\sqrt3)$. Put $a(y):=\mathbf a_{\iota(y)}$, $b(y):=\mathbf b_{\iota(y)}$. Denote their components by $a^{(i)},b^{(i)}$ for $i=1,2$.
\end{definition}

\begin{lemma}[Three products]\label{lem:three_products}
For fixed $D,E$ in Definition~\ref{def:largest_coordinate_event}, $\limsup_x[Q_0((\cdot,\cdot)_*;D,E)-Q_0(P_x;D,E)]\le7\sqrt{H(D)H(E)}$.
\end{lemma}
\begin{proof}
The inner products of Definition~\ref{def:three_products} give $a(y)\cdot b(y')=1-\iota(y)\iota(y')$. Also $\|a(y)\|^2=4/3$ and $\|b(y')\|^2=1$. For $C_x$ of Definition~\ref{def:centered}, the difference on the left is $Q_0(C_x;D,E)-(29/21)Q_0((\cdot,\cdot)_*;D,E)$. The last form is nonnegative by Lemma~\ref{lem:monotone_q} on each of the three rectangles.

At fixed $\sigma$ in Definition~\ref{def:segments}, put $f_j:=\ind_D\sum_l c_{e_l(\sigma)-j}p_l$ and $h_j:=\ind_E\sum_l c_{j-l}p_l$ for $0\le j\le80$, with $0\le l\le80$. In the representation of Lemma~\ref{lem:segments} the integrand for $Q_0(C_x;D,E)$ is $\sum_{j,i}C_x(a^{(i)} f_j,b^{(i)} h_j)$ by the inner products above. All functions are allowed by Definition~\ref{def:retained_functions}, since $U_1$ is a finite maximum of linear functions. The sum over $j,i$ of the squared norms of the first arguments is at most $(4/3)C'H(D)$ by the norm identity and disjointness of the $p_l$. For the second arguments it is at most $C'H(E)$.

Apply Lemma~\ref{lem:centered_bilinear} to the finitely many possible arguments and Cauchy--Schwarz over $j,i$. The resulting upper limit for the absolute integrand is at most $(50/21)(2/\sqrt3)C'\sqrt{H(D)H(E)}$. The integrand has finitely many constant pieces independent of $x$ in their endpoints. Integration over the unit interval gives the same bound. Since $C'<5/2$ and $250^2<7^2\cdot21^2\cdot3$, the coefficient is less than seven, as claimed.
\end{proof}

\begin{definition}[Numerators of the margins]\label{def:mask_cost}
For Definition~\ref{def:pair_restrictions} put $m_{192}:=102634951$ and $m_{214}:=162353454$. Let $T_x^{(t_0)}:=T_x^{\Omega_{t_0}}$ as in Definition~\ref{def:joint_set}. Use the weight, benchmark and score of Definition~\ref{def:sharp_sums} for both choices.
\end{definition}

\begin{theorem}[Cost and remaining sum]\label{thm:mask_cost}
For every tuple of Definition~\ref{def:shifts} and both $t_0$ of Definition~\ref{def:pair_restrictions},
$0<B<22845801269/10^{12}$ and $P\ge1+m_{t_0}/10^{12}-\limsup_x T_x^{(t_0)}$.
\end{theorem}
\begin{proof}
The budget is that of Theorem~\ref{thm:sharp_score}. At $t_0=214$, every pair outside the original rectangles satisfies the new condition by Lemma~\ref{lem:largest_pair} and $U_1\le m$. Thus $T_x^{(214)}=T_x^\sharp$ and the result follows from that theorem.

At $t_0=192$ the excluded pairs are the disjoint union of $A\times A$ and the parts of the 38 rectangles outside this square. All indicators are finite linear combinations of products of functions of Definition~\ref{def:retained_functions}, since these sets are obtained by finite unions and intersections of linear inequalities on the two roots separately. Thus Definition~\ref{def:joint_set} applies. Let $C^-$ be the upper limit of the excluded difference as in Theorem~\ref{thm:excluded}, with the square counted once. By Lemma~\ref{lem:one_rectangle} its contribution is at most $6H(A)$. Each other part contributes at most $7\sqrt{H(A_j)H(B_j)}$ by Lemma~\ref{lem:three_products}.
We have
\[
\begin{aligned}
C^-&\le6H(A)+7\sum_{j=1}^{38}\sqrt{H(A_j)H(B_j)}\\
&\le6\cdot8341402/10^{12}+7\sum_{j=1}^{38}\sqrt{H(A_j)H(B_j)}\\
&\le(6\cdot8341402+7\cdot9670091)/10^{12}
=117739049/10^{12}.
\end{aligned}
\]
The first step follows from subadditivity of the upper limit over the disjoint parts.
The second step follows from Lemma~\ref{lem:largest_coordinate_mass}.
The third step follows from Lemma~\ref{lem:upper_integers}.
The last step follows from simple algebra.

In the proof of Lemma~\ref{lem:sharp_sums} the main term and the small modulus estimate apply to each of the finitely many restricted products. Every remaining pair is outside the original rectangles, so the divisor of Lemma~\ref{lem:good_divisor} is still available. Hence the prime power, conductor and box estimates of Lemma~\ref{lem:sharp_boxes} replace the remaining discrepancy by $T_x^{(192)}+o(1)$. The same subtraction as in Theorem~\ref{thm:sharp_score} gives the claim by $220374000-117739049=m_{192}$ in Definition~\ref{def:mask_cost}.
\end{proof}

\subsection{Two remaining frequency ranges}

\begin{definition}[Restricted frequencies]\label{def:strip}
Use Definitions~\ref{def:trim_choice} and~\ref{def:parallel_rates}. Set $K_-:=x^{-\epsilon_0}/Z$. In each group let $\mathcal E_{t_0}$ be $\mathcal E'$ restricted to $K_-<|h|\le K_+$, with $K_+$ of Definition~\ref{def:joint_end}. Set $E_{t_0}(x):=\max|\mathcal E_{t_0}|$ over boxes, sites and groups, with empty maximum zero.
\end{definition}

\begin{lemma}[Uniform lower endpoint]\label{lem:strip_lower}
In Definition~\ref{def:strip}, $K_-\ge x^{433/20000}$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
In the first range of Table~\ref{tab:remaining_modulus_exponents}, $U\le W_0x^{29/100}$ and $N\gg x^{1/3}$. In the second, $U\le W_0Nx^{-13/300}$. Thus $Z\le Z_a\le x^{-13/600+o(1)}$ in these two ranges since $1/3-29/100=13/300$.

In the third range Lemma~\ref{lem:trim_choice} gives $V\le x^{142/1000+o(1)}$. Here $N\ge x^{432/1000}$ and $U\le x^{431/1000+o(1)}$. Thus $V^2/N\le x^{-148/1000+o(1)}$. Also $U^{3/2}V=U^{1/2}Z_0\le x^{(431/2+544)/1000+o(1)}$ since $Z_0\le X_*$. Subtracting twice the lower exponent of $N$ gives $U^{3/2}V/N^2\le x^{-209/2000+o(1)}$.

In the last range $N\ge x^{482/1000}$, $V\le x^{124/1000+o(1)}$ and $U\le x^{456/1000+o(1)}$. The corresponding upper exponents in thousandths are $248-482=-234$ and $456/2+544-964=-192$. Thus in both upper ranges $Z\le Z_c\le x^{-209/8000+o(1)}$ by Definition~\ref{def:parallel_rates}. Since $209/8000>13/600$ and $13/600-1/100000>433/20000$, the lower endpoint follows.
\end{proof}

\begin{lemma}[Removing the initial frequencies]\label{lem:strip}
We have $\mathcal E'(K_+)=\mathcal E_{t_0}+O(x^{-3\epsilon_0/8+o(1)})$. Every retained frequency satisfies $x^{433/20000}<|h|\le x^{(t_0-24)/1000+\epsilon_0/4+o(1)}$.
\end{lemma}
\begin{proof}
Put $K':=\min(K_-,K_+)$. The difference of the two sums is $\mathcal E'(K')$ even if the remaining range is empty. The estimate for $\sqrt{K_+}/V$ in Lemma~\ref{lem:joint_divisor} holds in every group. Since $K'Z\le x^{-\epsilon_0}$, Theorem~\ref{thm:parallel_rates} proves the error estimate.

The lower bound follows from Lemma~\ref{lem:strip_lower}. For the upper bound, $K_+=8x^{\epsilon_0/4}Z_0 NV/x$ since $UV=Z_0$ and $MN=x$. Lemma~\ref{lem:trim_choice} gives $NV\le x^{c_0/1000+o(1)}$. The bound $Z_0\le X_*=x^{544/1000+o(1)}$ and $544+c_0-1000=t_0-24$ give the result.
\end{proof}

\begin{theorem}[Bound on the remaining sum]\label{thm:strip}
Fix a tuple of Definition~\ref{def:shifts}. For each $t_0$ in Definition~\ref{def:pair_restrictions} we have $E_{t_0}(x)\preceq1$ and $|T_x^{(t_0)}|\le C W_0\lambda^{79/2}\sqrt{E_{t_0}(x)}+o(1)$ for a fixed $C>0$.
If only finitely many translates contain at least two primes, then $\liminf_x W_0^2\lambda^{79}E_{t_0}(x)>0$ for both choices.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:joint_divisor} reduces $T_x^{(t_0)}$ to the subsets $\mathcal L_0$ with error $o(1)$. Lemma~\ref{lem:trim_choice} permits the original pairing in Lemma~\ref{lem:joint_end} on those subsets. Its moment bound and Lemma~\ref{lem:strip} give $E_{t_0}(x)\preceq1$. For the signed sum apply the other bound of Lemma~\ref{lem:joint_end} with $b_0=79$. By Lemma~\ref{lem:strip} the maximum there is at most $\sqrt{E_{t_0}(x)}+O(x^{-3\epsilon_0/16+o(1)})$. Since $W_0\lambda^{79/2}=x^{o(1)}$, this proves the asserted inequality.

If there are only finitely many such translates, Theorem~\ref{thm:necessary} gives a lower limit of at least $220374/10^9$ for the full signed discrepancy. At $t_0=214$ Theorem~\ref{thm:sharp_necessary} gives a lower limit of at least $162353454/10^{12}$ for $T_x^{(214)}$. At $t_0=192$ the full discrepancy equals $T_x^{(192)}$ plus the excluded difference and $o(1)$ by the restricted product calculation in Theorem~\ref{thm:mask_cost}. The upper limit for that difference is at most $117739049/10^{12}$. Subtracting gives a lower limit of at least $102634951/10^{12}$ for $T_x^{(192)}$. This gives $T_x^{(t_0)}\ge10^{-4}$ eventually for both choices. The preceding inequality for its absolute value gives $CW_0\lambda^{79/2}\sqrt{E_{t_0}(x)}\ge10^{-4}/2$ for large $x$. Squaring proves the lower limit.
\end{proof}

\begin{theorem}[Conditional comparison for the same square]\label{thm:strip_conditional_comparison}
Suppose $W_0^2\lambda^{79}E_{t_0}(x)\to0$ for a choice in Definition~\ref{def:strip}. Then $B>0$ and $P\ge1+m_{t_0}/10^{12}$. At $t_0=192$ this gives $L/B<995508/10^6$, and at $t_0=214$ it gives $L/B<992894/10^6$. Either hypothesis implies infinitely many translates with at least two primes.
\end{theorem}
\begin{proof}
The hypothesis and Theorem~\ref{thm:strip} give $T_x^{(t_0)}=o(1)$. Thus Theorem~\ref{thm:mask_cost} gives the two bounds for $B$ and $P$. By Definition~\ref{def:budget}, $L/B=1-(P-1)/B$. The fraction $(P-1)/B$ is strictly greater than $m_{t_0}/22845801269$. Using Definition~\ref{def:mask_cost}, the integer parts of these last fractions multiplied by $10^6$ are $4492$ and $7106$, respectively. Subtraction gives the stated strict bounds. Since $P>1$, the assertion on translates follows as in Theorem~\ref{thm:sufficient}.
\end{proof}

\subsection{Three polynomials of degree at most twenty}

\begin{definition}[Larger index set]\label{def:twenty_index_set}
Use $\mathcal I_{20}$ of Definition~\ref{def:indices} with $a+d(v)\le20$ in place of $a+d(v)\le17$. Use the same order and monomials. Denote the matrices of Definition~\ref{def:moment_matrices} on this set by $\mathcal U^{(20)},\mathcal V_y^{(20)}$, with $C_{20}:=75!(21!)^2$ in place of $C$.
\end{definition}

\begin{definition}[Three matrices]\label{def:twenty_matrices}
Use $H_-,H_+$ of Definition~\ref{def:two_matrices} and $H_*$ of Definition~\ref{def:matrix} with the matrices of Definition~\ref{def:twenty_index_set} and exponent $75$ in place of $69$. Replace $6959040$ by $6977187$, the pair $(358637,100000)$ by $(35900956,10000000)$ and $1000220$ by $1001907$. Denote the results by $H_j^{(20)}$ for $j=-,+,*$.
\end{definition}

\begin{lemma}[Orders and entries]\label{lem:twenty_matrix_entries}
The matrices $H_j^{(20)}$ are integral of order $1125$, with positive first diagonal entries.
\end{lemma}
\begin{proof}
The count in Lemma~\ref{lem:integer_matrix_order} gives $141,164,192$ additional monomials at degrees $18,19,20$. Together with the first 628 these give order 1125. In the ordinary integral the factorial denominators divide $74!$ by Lemma~\ref{lem:moment}. The coefficients of an erased monomial have denominators dividing $21!$ by Lemma~\ref{lem:monomial}. Its degree is at most 21, so the factorials for a marginal product divide $75!$ and its integral up to $y$ has degree at most 75 in $y$ by Lemma~\ref{lem:truncated_moments}. Thus the argument of Lemma~\ref{lem:integers} applies with $75$ in place of $69$. The denominators of $y_j^-$ and $y_j$ divide $2860$ and $5800$, respectively. Definition~\ref{def:twenty_matrices} therefore gives integer entries.

For the first monomial the ratio of the marginal to ordinary entry is still $68/35$. In both interval sums each coefficient of an increment is at most $10^6$ by Definition~\ref{def:rounded} and the increments are nonnegative. As in Lemma~\ref{lem:two_start}, positivity follows from $35\cdot6977187>68\cdot2110000$, $35\cdot35900956>68\cdot10^7$ and $35\cdot100\cdot1001907>68\cdot29\cdot10^6$, respectively.
\end{proof}

\begin{definition}[Three squares]\label{def:twenty_vectors}
Apply Definitions~\ref{def:rows} and~\ref{def:polynomial_coefficients} to each $H_j^{(20)}$ with $1125$ indices. Use $k_j^{(20)},\xi_j^{(20)},F_j^{(20)}$ for the stopping index, vector and polynomial. Use $a_-,a_+,a_*$ from Definitions~\ref{def:smaller}, \ref{def:two_profiles} and~\ref{def:polynomial_parameters}. Denote the benchmark and prime score of each square by $G_j^{(20)},P_j^{(20)}$.
\end{definition}

\begin{definition}[Integral values]\label{def:twenty_integrals}
For each $j$ set $d_j^{(20)}:=C_{20}I(F_j^{(20)})$, $V_j^{(20)}(t):=C_{20}J(F_j^{(20)},t)$ and $e_j^{(20)}:=V_j^{(20)}(1)$. Put $p_0':=1000000007$ and $D_0:=10^{12}$.
\end{definition}

\begin{lemma}[Benchmarks]\label{lem:twenty_benchmarks}
All three polynomials of Definition~\ref{def:twenty_vectors} have positive norm and satisfy Table~\ref{tab:twenty_benchmarks}.
\end{lemma}
\begin{proof}
Use the ordering of Definition~\ref{def:twenty_index_set} and the integer sums in Lemma~\ref{lem:polynomial_norm} with $C_{20}$ and exponent $75$. For $H_-^{(20)}$ sum the entries of $2860^{75}\mathcal V_{y_j^-}^{(20)}$ with coefficients $p_j^--p_{j+1}^-$ of Definition~\ref{def:two_matrices}. For $H_*^{(20)}$ use $5800^{75}\mathcal V_{y_j}^{(20)}$ and $p_j-p_{j+1}$ of Definition~\ref{def:rounded}. For $H_+^{(20)}$ only the full marginal matrix is needed. Lemma~\ref{lem:twenty_matrix_entries} permits the initial divisions. In the order $-,+,*$ the updates of Definition~\ref{def:rows} with $D_*=10^{80}$ give $1121,1121,1111$ positive tests, each followed by a negative test. These give the first numerical column.

After the decreasing recurrence of Definition~\ref{def:polynomial_coefficients}, for each $j$ sum the entries of $\mathcal U^{(20)},\mathcal V_1^{(20)}$ multiplied by the corresponding pairs of coefficients. The expansion in Lemma~\ref{lem:forms} identifies these sums with $d_j^{(20)},e_j^{(20)}$. Their remainders upon division by $p_0'$ give the two middle columns. The first remainder in each row is nonzero, and the integral defining $d_j^{(20)}$ is nonnegative. This proves positivity. Divide $D_0 e_j^{(20)}$ by $d_j^{(20)}$ to obtain the integer parts in the penultimate column. By Lemma~\ref{lem:dilation}, multiplying the original fractions by $143/500$, $4999/10000$ and $29/100$, respectively, before taking integer parts gives the last column.
\end{proof}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Stopping indices, residues modulo $p_0'$ and integer parts for Definition~\ref{def:twenty_integrals}.}
\label{tab:twenty_benchmarks}
\begin{tabular}{|c|r|r|r|r|r|}
\hline
$j$ & $k_j^{(20)}$ & $d_j^{(20)}$ & $e_j^{(20)}$ & $D_0 M(F_j^{(20)})$ & $D_0G_j^{(20)}$\\ \hline
$-$&1122&173820930&58447592&3468935990103&992115693169\\
$+$&1122&857261725&328104267&3590095608577&1794688794727\\
$*$&1112&310088060&542628082&3531694581282&1024191428571\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Mixture of two squares]\label{def:twenty_blend}
Fix $1<\sigma\le152/125$. Apply Definitions~\ref{def:two_normal} and~\ref{def:two_mixed} to $F_\pm^{(20)}$ of Definition~\ref{def:twenty_vectors}. Denote the normalized squares by $W_\pm^{(20)}$, the mixture by $W_\sigma^{(20)}$ and its quantities by $P_\sigma^{(20)},G_\sigma^{(20)},B_\sigma^{(20)},L_\sigma^{(20)}$.
\end{definition}

\begin{definition}[Subdivision for the new polynomial]\label{def:twenty_grid}
Use $(F,a)=(F_-^{(20)},143/500)$ in Definitions~\ref{def:fine_data}, \ref{def:fine_rational_coefficients} and~\ref{def:fine_sum}. Use the same $n,D',k,A,p$ as there. For $j=0,\ldots,n$ evaluate the marginal at $\tau_j/a$ by $V_-^{(20)}(\tau_j/a)$ of Definition~\ref{def:twenty_integrals}.
\end{definition}

\begin{table}[htb]
\captionsetup{justification=raggedright,singlelinecheck=false}
\centering
\caption{Bounds at the fixed budget of Theorem~\ref{thm:fine} with the weight of Definition~\ref{def:twenty_blend}. Lemma~\ref{lem:blend_ratio} sharpens the ratio bound in the last row.}
\label{tab:twenty_budget_bounds}
\begin{tabular}{|r|r|r|r|r|}
\hline
$n$ & $k$ & $D_0P_-^{(20)}\ge p$ & $D_0P_\sigma^{(20)}\ge q$ & $10^7 L_\sigma^{(20)}/B_\sigma^{(20)}<r$\\ \hline
80&25&894268812790&645361905978&26456503\\
320&101&894352065091&645421986195&26453715\\
1280&405&894363423134&645430182889&26453335\\
5120&1622&894365500605&645431682126&26453265\\
20480&6487&894365960969&645432014354&26453250\\
\hline
\end{tabular}
\end{table}

\begin{lemma}[First square of the mixture]\label{lem:twenty_score}
For each row of Table~\ref{tab:twenty_budget_bounds}, Definition~\ref{def:twenty_grid} gives the stated $k,p$ and $D_0P_-^{(20)}\ge p$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:fine_data}, expand $V_-^{(20)}(t)=\sum_{i=33}^{75}c_i t^i$. The coefficients are integers by the factorial and degree calculation of Lemma~\ref{lem:twenty_matrix_entries}, expanding the binomial tails in Definition~\ref{def:moment_cutoff_factor}. For $\tau_j/a=v/w$ in lowest terms the exact mass through $\tau_j$ is
$a\sum_{i=33}^{75}c_i v^i w^{75-i}/(d_-^{(20)}w^{75})$
by Definition~\ref{def:range}. Take consecutive differences, retaining the starting mass as $g_0$. Use the integer comparisons for $z_j$ in Lemma~\ref{lem:fine_data}. The successive minima give the column $k$ and summation with downward rounding gives $A$ with remainders $786755,125429,852986,206696,506161$ modulo $10^6$ in table order. The integer quotients are the column $p$.

The coefficients $u_j$ are successive minima of nonnegative numbers by Definition~\ref{def:fine_rational_coefficients}. Thus $u_j\ge u_{j+1}\ge0$. The norm is positive by Lemma~\ref{lem:twenty_benchmarks} and $1/4<143/500\le3/10$.
We have
\[
 D_0P_-^{(20)}\ge D_0 S_n\ge A/10^6\ge p.
\]
The first step follows from Lemma~\ref{lem:finer}.
The second step follows from rounding each summand down in Definition~\ref{def:fine_sum}.
The last step follows from $p=\lfloor A/10^6\rfloor$.
\end{proof}

\begin{definition}[Endpoint functions]\label{def:twenty_end}
For $p$ in Table~\ref{tab:twenty_budget_bounds} and $1<y\le152/125$ put $T_{20}(y):=(1794688794727-D_0y)/802573101558$ and $R_{20,p}(y):=(y-T_{20}(y)p/D_0)/(y-1)$. Extend $T_{20}$ to $y=1$ by the same formula.
\end{definition}

\begin{lemma}[Mass of the first square]\label{lem:twenty_mass}
In Definition~\ref{def:twenty_blend}, $G_\sigma^{(20)}=\sigma$ and $D_0P_\sigma^{(20)}\ge T_{20}(\sigma)p$ for every $p$ of Definition~\ref{def:twenty_end}.
\end{lemma}
\begin{proof}
Fix a tuple of Definition~\ref{def:shifts}. Take $e$ from Definition~\ref{def:excluded_prime} and any class $c$ of Definition~\ref{def:class}, which exists by admissibility and the Chinese remainder theorem. By Lemma~\ref{lem:twenty_benchmarks}, $G_-^{(20)}<1<\sigma<G_+^{(20)}$. Thus the coefficient of $W_-^{(20)}$ is strictly between zero and one. Substituting $(G_+^{(20)}-\sigma)/(G_+^{(20)}-G_-^{(20)})$ for that coefficient in Definition~\ref{def:two_mixed} gives $G_\sigma^{(20)}=\sigma$.

Lemma~\ref{lem:mass_full} gives $b^{34}\mathcal E_x(W_\pm^{(20)})\to1$ by the normalization in Definition~\ref{def:two_normal}. Hence the fraction of the ordinary mass from the first square tends to its coefficient. The score of this square is unchanged by division by its positive norm. The second prime numerator is nonnegative.
We have
\[
\begin{aligned}
 D_0P_\sigma^{(20)}
 &\ge\frac{G_+^{(20)}-\sigma}{G_+^{(20)}-G_-^{(20)}}D_0P_-^{(20)}\\
 &\ge\frac{G_+^{(20)}-\sigma}{G_+^{(20)}-G_-^{(20)}}p .
\end{aligned}
\]
The first step follows from retaining the first numerator in Definition~\ref{def:score}.
The last step follows from Lemma~\ref{lem:twenty_score}.

For $u<\sigma<v$ the derivatives of $(v-\sigma)/(v-u)$ in $u$ and $v$ have numerators $v-\sigma$ and $\sigma-u$ over the common positive denominator $(v-u)^2$. Replacing each benchmark by its lower bound in Table~\ref{tab:twenty_benchmarks} cannot increase the coefficient. The smaller bound is below $\sigma$ and the larger exceeds $\sigma$. Their difference is $802573101558/D_0$, so the new coefficient is $T_{20}(\sigma)$ and $D_0P_\sigma^{(20)}\ge T_{20}(\sigma)p$.
\end{proof}

\begin{lemma}[Comparison at the two endpoints]\label{lem:twenty_end}
If $1<y\le\sigma\le z\le152/125$, then $D_0P_\sigma^{(20)}\ge T_{20}(z)p$ and $L_\sigma^{(20)}/B_\sigma^{(20)}\le R_{20,p}(y)$ for each $p$ of Definition~\ref{def:twenty_end}.
\end{lemma}
\begin{proof}
The slope of $T_{20}$ is negative. Since $p>0$, Lemma~\ref{lem:twenty_mass} gives $D_0P_\sigma^{(20)}\ge T_{20}(z)p$. At $z=\sigma$ this gives $P_\sigma^{(20)}\ge T_{20}(\sigma)p/D_0$. Also $B_\sigma^{(20)}=\sigma-1>0$ by the same lemma.

The value $T_{20}(1)=794688794727/802573101558$ lies in $(0,1)$. Table~\ref{tab:twenty_budget_bounds} gives $0<p<D_0$, so $1-T_{20}(1)p/D_0>0$. Differentiating in Definition~\ref{def:twenty_end} gives $(y-1)^2R_{20,p}'(y)=T_{20}(1)p/D_0-1<0$. Thus $R_{20,p}$ decreases on this interval.
We have
\[
 \frac{L_\sigma^{(20)}}{B_\sigma^{(20)}}
 =\frac{\sigma-P_\sigma^{(20)}}{\sigma-1}
 \le\frac{\sigma-T_{20}(\sigma)p/D_0}{\sigma-1}
 =R_{20,p}(\sigma)\le R_{20,p}(y).
\]
The first step follows from Definition~\ref{def:twenty_blend}.
The second step follows from the score bound at $z=\sigma$ since $\sigma-1>0$.
The third step follows from Definition~\ref{def:twenty_end}.
The last step follows from monotonicity since $y\le\sigma$.
\end{proof}

\begin{theorem}[Prime score]\label{thm:twenty_prime_score}
For every fixed tuple of Definition~\ref{def:shifts} and $2431/2000\le\sigma\le1215500413/10^9$, $B_\sigma^{(20)}=\sigma-1>0$ and Table~\ref{tab:twenty_budget_bounds} holds. In particular $P_\sigma^{(20)}\ge645432014354/10^{12}$ and $L_\sigma^{(20)}/B_\sigma^{(20)}<2645325/10^6$.
\end{theorem}
\begin{proof}
Fix $y:=2431/2000$ and $z:=1215500413/10^9$. Lemma~\ref{lem:twenty_mass} gives $B_\sigma^{(20)}=\sigma-1>0$. Lemma~\ref{lem:twenty_score} gives the columns $k,p$ of Table~\ref{tab:twenty_budget_bounds}.

In Definition~\ref{def:twenty_end} the numerators of $T_{20}(y)$ and $T_{20}(z)$ are $579188794727$ and $579188381727$, respectively. For each $p$, integer division of $579188381727p$ by $802573101558$ gives the entry $q$. Hence $D_0P_\sigma^{(20)}\ge q$ by Lemma~\ref{lem:twenty_end}.

For the ratio, divide $10^7(2431\cdot802573101558D_0-2000\cdot579188794727p)$ by $431\cdot802573101558D_0$. The quotients in table order are $26456502$, $26453714$, $26453334$, $26453264$ and $26453249$. Thus $\lfloor10^7R_{20,p}(y)\rfloor=r-1$ in every row, so Lemma~\ref{lem:twenty_end} gives $10^7L_\sigma^{(20)}/B_\sigma^{(20)}<r$. With $n=20480$ the two comparisons give $P_\sigma^{(20)}\ge645432014354/10^{12}$ and $L_\sigma^{(20)}/B_\sigma^{(20)}<2645325/10^6$.
\end{proof}

\begin{theorem}[Two further budgets]\label{thm:twenty_budgets_at_two_scales}
For every tuple of Definition~\ref{def:shifts} at $\sigma=(71/250)M(F_*)$ and $(29/100)M(F_*)$, respectively, $B_\sigma^{(20)}=\sigma-1>0$ and $D_0P_\sigma^{(20)}$ is at least $883703881975$ and $860121151856$, with $10^6 L_\sigma^{(20)}/B_\sigma^{(20)}$ strictly below $70081016$ and $7122738$.
\end{theorem}
\begin{proof}
Take $p:=894365960969$ from Table~\ref{tab:twenty_budget_bounds}. By Lemmas~\ref{lem:benchmark} and~\ref{lem:values}, the integer parts of $D_0\sigma$ are $1001683474345$ and $1022845801268$, respectively. For each integer part $g_*$ set $y:=g_*/D_0$ and $z:=(g_*+1)/D_0$. Then $1<y\le\sigma<z\le152/125$, so $B_\sigma^{(20)}=\sigma-1>0$ by Lemma~\ref{lem:twenty_mass}.

In Definition~\ref{def:twenty_end} the numerator at $z$ is $1794688794726-g_*$. Multiplication by $p$ and integer division by $802573101558$ give $883703881975$ and $860121151856$ for $\lfloor T_{20}(z)p\rfloor$. For the ratio use the denominator $802573101558(g_*-D_0)$ and numerator $10^6(802573101558g_*-(1794688794727-g_*)p)$. The integer parts of $10^6R_{20,p}(y)$ are $70081015$ and $7122737$. Lemma~\ref{lem:twenty_end} gives $D_0P_\sigma^{(20)}\ge883703881975$ and $10^6L_\sigma^{(20)}/B_\sigma^{(20)}<70081016$ at the first benchmark. At the second it gives $D_0P_\sigma^{(20)}\ge860121151856$ and $10^6L_\sigma^{(20)}/B_\sigma^{(20)}<7122738$.
\end{proof}

\subsection{A larger margin for the single square}

\begin{definition}[Polynomial for the single square]\label{def:large_polynomial}
Use $F_*^{(20)}$ from Definition~\ref{def:twenty_vectors} at scale $a_*=29/100$. Denote its quantities from Definitions~\ref{def:weight}, \ref{def:score} and~\ref{def:budget} by $D_x^{(20)},P_*^{(20)},G_*^{(20)},B_*^{(20)},L_*^{(20)}$. Use $D_0=10^{12}$ of Definition~\ref{def:twenty_integrals}.
\end{definition}

\begin{definition}[Two interval calculations]\label{def:large_tests}
Use Definition~\ref{def:finer} with $n=20480$ and the coefficients of Definitions~\ref{def:fine_data} and~\ref{def:fine_rational_coefficients} for the square of Definition~\ref{def:large_polynomial}. Separately, put $S_*^{(20)}:=S(a_*,\theta_*,u^*)$ in Definition~\ref{def:diagonal_value} for this polynomial with the 80 intervals of Definition~\ref{def:polynomial_parameters}.
\end{definition}

\begin{lemma}[Two values]\label{lem:large_tests}
In Definition~\ref{def:large_tests} we have $A=812867272151578068$ for Definition~\ref{def:fine_sum} and $\lfloor D_0 S_*^{(20)}\rfloor=1001907134898$.
\end{lemma}
\begin{proof}
For each endpoint $\tau_j/a_*=v/w$ use the numerator $29\sum_{i=33}^{75}c_i v^i w^{75-i}$ and denominator $100d_*^{(20)} w^{75}$ for $\Gamma_{a_*}(\tau_j)$. Here $c_i$ are the integer coefficients of $V_*^{(20)}$ from Definition~\ref{def:twenty_integrals} as in Lemma~\ref{lem:twenty_score}. Subtract successive fractions to obtain the interval masses after the first. At $\theta=1/2$ the comparisons of Definition~\ref{def:fine_rational_coefficients} give $7168$ positive coefficients. Integer division toward $-\infty$ at each summand gives quotient $812867272151$ and remainder $578068$ for $A$ divided by $10^6$. This gives the first value.

At $\theta_*=68/125$ use $v=5080+9j$ and $w=5800$. Starting from $g_0$, add $g_j u_j^*/(\alpha_j+u_j^*)-u_j^*\beta_j h_j'$ using Table~\ref{tab:interval_coefficients}. The integer parts after multiplication by $D_0$, at $0,5,10$ terms, are $990550303787$, $995902617191$ and $999368201785$. At 15 and 20 terms they are $1001161619310$ and $1001808829255$. The last two values at 25 and 26 terms are $1001907168641$ and $1001907134898$. Since $u_j^*=0$ for $j>26$, the last is the required integer part.
\end{proof}

\begin{theorem}[The single square]\label{thm:large_tests}
For every fixed tuple of Definition~\ref{def:shifts},
$24191428571\le D_0B_*^{(20)}<24191428572$,
$P_*^{(20)}\ge812867272151/D_0$ and $L_*^{(20)}/B_*^{(20)}<8735498/10^6$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:twenty_benchmarks}, subtracting one from the benchmark in the last row of Table~\ref{tab:twenty_benchmarks} gives the budget bounds. The first calculation of Lemma~\ref{lem:large_tests} uses nonnegative, nonincreasing coefficients. Lemma~\ref{lem:finer} and the downward rounding in Definition~\ref{def:fine_sum} give the score bound. Lemma~\ref{lem:ratio} therefore bounds the ratio by $1+187132727849/24191428571$. Multiplication by $10^6$ gives integer part $8735497$, proving the strict comparison.
\end{proof}

\begin{definition}[Tails for the single square]\label{def:large_tail}
In Definitions~\ref{def:two_forms}, \ref{def:tail_sum} and~\ref{def:upper_tail} use $F_*^{(20)}$ and replace $1023/1000$ by $1025/1000$. Use $H_{20},T_{k,20},H_{20}'$ for the masses and bounds. Let $r_{j,20}'$ be the integer of Definition~\ref{def:upper_integers} with $H_{20}'$.
\end{definition}

\begin{lemma}[Exclusion bounds]\label{lem:large_tail}
We have $\sum_j r_{j,20}'=61137660$, $D_0 T_{1,20}(170)<194411480$ and $D_0 T_{1,20}(192)<12282202$.
\end{lemma}
\begin{proof}
By Table~\ref{tab:twenty_benchmarks} the total mass is less than $1025/1000$. Thus Lemma~\ref{lem:upper_tail} holds with Definition~\ref{def:large_tail}. In Definitions~\ref{def:marginal_z} and~\ref{def:parts_tail} take the coefficients of $F_*^{(20)}$ and use $21!,75!,d_*^{(20)}$ in place of $18!,69!,d_*$. The erased polynomial has degree at most 21 by Lemma~\ref{lem:twenty_matrix_entries}, so $j'+b'\le33+42=75$. The integral in Lemma~\ref{lem:tail_integral} follows with these replacements by the same splitting of powers between the $k$ chosen and $33-k$ remaining coordinates.

For argument $t<290$ use the integer multiplier
$290^{75-j'-b'}\sum_{i=j'}^{j'+b'}\binom{j'+b'}i(290-t)^i t^{j'+b'-i}$
on each resulting $Z_{l,v,w}$. Multiply the sum by $986\binom{33}k$ and divide by $100d_*^{(20)}290^{75}$, using Definition~\ref{def:moment_cutoff_factor}. At $k=1$ the integer parts after multiplication by $D_0$ are $194411479$ and $12282201$ for $170$ and $192$. For the 38 products use the squared integer comparisons in Lemma~\ref{lem:upper_integers}. The sums of $r_{j,20}'$ in consecutive groups of five, with three in the last group, are $170$, $401341$, $14859156$, $20955701$, $20722355$, $4193804$, $5034$ and $99$. Adding these integers gives the claimed sum.
\end{proof}

\begin{definition}[Three signed sums]\label{def:large_signed}
For $t_0\in\{170,192,214\}$ use $\Omega_{t_0}$ of Definition~\ref{def:pair_restrictions} with the same condition also at 170. Use $T_{20,x}^{(t_0)}$ for $T_x^{\Omega_{t_0}}$ of Definition~\ref{def:joint_set} with the polynomial and normalization of Definition~\ref{def:large_polynomial}. Use $c_0:=432+t_0$.
\end{definition}

\begin{definition}[Costs and margins]\label{def:large_margins}
For $t_0$ in increasing order in Definition~\ref{def:large_signed}, let $b_{t_0}'$ have values $1594432500$, $501656832$ and $366825960$, respectively. Set $m_{t_0}':=1907134898-b_{t_0}'$.
\end{definition}

\begin{theorem}[Three unconditional reductions]\label{thm:large_signed}
For every fixed tuple of Definition~\ref{def:shifts} and each $t_0$ of Definition~\ref{def:large_signed},
$P_*^{(20)}\ge1+m_{t_0}'/D_0-\limsup_x T_{20,x}^{(t_0)}$.
The respective values of $m_{t_0}'$ are $312702398$, $1405478066$ and $1540308938$.
\end{theorem}
\begin{proof}
The symmetric polynomial is bounded and has positive norm by Lemma~\ref{lem:twenty_benchmarks}. The integral and norm arguments of Lemmas~\ref{lem:retained_integral} and~\ref{lem:retained_cap} therefore apply, since the scale $29/100$ and the room $21/100$ are unchanged. The interval matrix of Definition~\ref{def:symmetric_q} depends only on $a_*,\theta_*,u^*$ and is also unchanged. Hence the proofs of Lemmas~\ref{lem:one_rectangle} and~\ref{lem:three_products} give the same constants 6 and 7 for $H_{20}$. In the latter proof one can use $A=\{U_1>t_0\}$ since the inner product identity holds for either value of each indicator.

By Lemma~\ref{lem:large_tail}, the sum of the 38 square roots is below $61137660/D_0$. At $t_0=214$ the 38 rectangles suffice by Lemma~\ref{lem:largest_pair}, giving cost at most $6\cdot61137660/D_0$. At the other thresholds the additional square has marginal mass at most $T_{1,20}(t_0)$ by the union bound. Delete it first as in Theorem~\ref{thm:mask_cost}. In units of $1/D_0$, the two cost bounds are $7\cdot61137660+6\cdot194411480$ and $7\cdot61137660+6\cdot12282202$. These are exactly the bounds of Definition~\ref{def:large_margins}.

The coefficient support and absolute bounds of Lemma~\ref{lem:sharp_coefficient_bounds} only use boundedness, the root restrictions and the interval endpoints. The divisors from Lemma~\ref{lem:good_divisor} are still available. Consequently Lemmas~\ref{lem:sharp_sums} and~\ref{lem:sharp_boxes} apply to the corresponding restricted products, with $D_x^{(20)}$ in the normalization by Lemma~\ref{lem:mass_full}. The upper limit of the discrepancy in Lemma~\ref{lem:reduction} is therefore at most $b_{t_0}'/D_0+\limsup_x T_{20,x}^{(t_0)}$. Subtracting this from the diagonal lower bound in Lemma~\ref{lem:large_tests} gives the asserted inequality and all three integers.
\end{proof}

\subsection{The remaining frequencies for the new square}

\begin{definition}[Choice at the smaller threshold]\label{def:narrow}
At $t_0=170$ in Definition~\ref{def:large_signed}, use Definition~\ref{def:trim_choice} with $(a_0,b_1)$ equal to $(290,272)$ for $\nu\le330$, $(\nu-22,602-\nu)$ for $330<\nu<432$, $(431,142)$ for $432\le\nu\le460$ and $(\nu-15,602-\nu)$ for $\nu>460$.
\end{definition}

\begin{lemma}[Subset for the threshold 170]\label{lem:narrow}
At $330<\nu<432$ or $\nu>460$ in Definition~\ref{def:narrow}, the lists of Definition~\ref{def:lists} from $\Omega_{170}$ have a subset with sum in $[\gamma-a_0,b_1]$.
\end{lemma}
\begin{proof}
Apply the deletion rule of Definition~\ref{def:trim_pair}. The proofs of Lemmas~\ref{lem:trim_step} and~\ref{lem:trim_count} use only $a_0+b_1\ge580$, the coordinate bounds and $m(y)+m(y')\le431$. Here the sum of the parameters is 580 or 587 and Lemma~\ref{lem:largest_pair} gives the bound on $m$. Thus at most three entries remain. Their total $L'$ is at most 290 for a single nonempty list and at most $431+14=445$ otherwise. For $\nu>460$ we have $a_0>445$ and $b_1>0$ eventually since $\nu\le500+o(1)$. The empty subset suffices.

In the other range we have $a_0>308$ and $b_1>170$. If $L'\le a_0$ use the empty subset. For two entries on different lists take the smaller, which is at most 170 by the condition on $\Omega_{170}$. For three entries each exceeds $580-445=135$ and each is less than $445-270=175$. If the largest is at most $b_1$, take it, leaving at most $890/3<308$. Otherwise $b_1<175$, so $a_0>405$. Both other entries are less than $445-170-135=140$. Taking one leaves a sum less than $445-135=310<a_0$. In each case Lemma~\ref{lem:trim_step} restores a subset in the stated interval.
\end{proof}

\begin{lemma}[Sizes at the smaller threshold]\label{lem:narrow_size}
Under Definition~\ref{def:narrow}, $\sqrt l\le r\le W_0 N x^{-\epsilon_0}$, $NV\le x^{602/1000+o(1)}$ and $Z\le x^{-11/1000+o(1)}$ for $Z$ of Definition~\ref{def:parallel_rates}.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:trim_choice} gives the divisor bounds and $v\le x^{b_1/1000+o(1)}$ with Lemma~\ref{lem:narrow} for the second and fourth ranges. Indeed $a_0\ge290$ and $a_0\le\nu-1$ for large $x$ by Lemma~\ref{lem:four_scales}. The first and third ranges use the original divisors exactly as in Lemma~\ref{lem:trim_choice}. Since $\nu+b_1\le602$, this gives the bound on $NV$.

In the first two ranges $U/N\le x^{-22/1000+o(1)}$ by the upper bound on $r$ at the chosen $a_0$. Thus $Z_a\le x^{-11/1000+o(1)}$. In the third range the proof of Lemma~\ref{lem:strip_lower} gives $Z_c\le x^{-209/8000+o(1)}$. In the last range $b_1<142$, so $V^2/N\le x^{-176/1000+o(1)}$. Since $U\le N$ eventually, $U^{3/2}V/N^2\le Z_0/N^{3/2}\le x^{(544-690)/1000+o(1)}$ by $\nu>460$. Taking the fourth root of the sum as in Definition~\ref{def:parallel_rates} gives $Z_c\le x^{-146/4000+o(1)}$. Taking the minimum proves the result.
\end{proof}

\begin{definition}[Three remaining ranges]\label{def:twenty_ranges}
For each signed sum of Definition~\ref{def:large_signed} remove moduli by Definition~\ref{def:joint_divisor}. On the rest use Definition~\ref{def:narrow} at 170 and Definition~\ref{def:trim_choice} at 192 and 214. Put $E_{20,t_0}(x)$ equal to the maximum of Definition~\ref{def:strip} for these choices and $F_*^{(20)}$.
\end{definition}

\begin{definition}[Exponents]\label{def:twenty_frequency_exponents}
Let $\delta_{170}:=549/50000$, $\delta_{192}:=\delta_{214}:=433/20000$ and $\rho_{t_0}:=(t_0-24)/1000+\epsilon_0/4$. Use the fixed $\epsilon_0$ of Definition~\ref{def:joint_group}.
\end{definition}

\begin{theorem}[Unconditional frequency estimates]\label{thm:twenty_frequency_bounds}
For every fixed tuple of Definition~\ref{def:shifts} and each $t_0$ in Definition~\ref{def:twenty_ranges}, the frequencies retained satisfy $x^{\delta_{t_0}}<|h|\le x^{\rho_{t_0}+o(1)}$. We have $E_{20,t_0}(x)\preceq1$ and there is a constant $C>0$ such that
$|T_{20,x}^{(t_0)}|\le C W_0\lambda^{79/2}\sqrt{E_{20,t_0}(x)}+o(1)$.
\end{theorem}
\begin{proof}
For the new square the absolute coefficient, residue and support bounds in the proof of Theorem~\ref{thm:large_signed} hold for each restriction. The ordinary mass is asymptotic to $I(F_*^{(20)})/b^{34}$ by Lemma~\ref{lem:mass_full}, with positive numerator by Lemma~\ref{lem:twenty_benchmarks}. Thus the normalized estimates of Lemma~\ref{lem:joint_end} apply. The correlation estimates up to Theorem~\ref{thm:parallel_rates} use just those bounds and the convolution scales. Consequently Theorem~\ref{thm:joint_divisor} removes the specified moduli with error $o(1)$ for the new polynomial as well.

At 192 and 214 the two endpoint estimates follow from Lemma~\ref{lem:strip} since the choices and bounds for the divisors are unchanged. At 170, Lemma~\ref{lem:narrow_size} gives $K_-\ge x^{11/1000-\epsilon_0-o(1)}>x^{549/50000}$ eventually. Its bound on $NV$ gives $K_+\le x^{(544+602-1000)/1000+\epsilon_0/4+o(1)}$ by the identity for $K_+$ in Lemma~\ref{lem:strip}. These are the exponents of Definition~\ref{def:twenty_frequency_exponents}.

For each threshold the initial sum through $\min(K_-,K_+)$ has magnitude at most $x^{-3\epsilon_0/8+o(1)}$ by Theorem~\ref{thm:parallel_rates} as in Lemma~\ref{lem:strip}. By Lemma~\ref{lem:joint_end} the maximum in Definition~\ref{def:twenty_ranges} is therefore bounded by a fixed power of $\lambda$. The same lemma with $b_0=79$ gives the asserted comparison since $W_0\lambda^{79/2}x^{-3\epsilon_0/16+o(1)}=o(1)$.
\end{proof}

\begin{theorem}[Conditional strict bounds]\label{thm:twenty_conditional}
Fix any tuple of Definition~\ref{def:shifts}. If $\limsup_x T_{20,x}^{(214)}\le1/1000$, then $P_*^{(20)}\ge1+540308938/D_0$ and $L_*^{(20)}/B_*^{(20)}<977666/10^6$. If $W_0^2\lambda^{79} E_{20,t_0}(x)\to0$ at 170, 192 or 214, then $P_*^{(20)}\ge1+m_{t_0}'/D_0$ and the ratio is strictly below $987074/10^6$, $941902/10^6$ or $936329/10^6$, respectively. Each hypothesis implies infinitely many translates containing at least two primes.
\end{theorem}
\begin{proof}
The first hypothesis and Theorem~\ref{thm:large_signed} give the first score bound since $1540308938-10^9=540308938$. Under any one of the three decay hypotheses, Theorem~\ref{thm:twenty_frequency_bounds} gives $T_{20,x}^{(t_0)}=o(1)$ at that threshold. Theorem~\ref{thm:large_signed} gives the corresponding score bound.

By Theorem~\ref{thm:large_tests}, $0<D_0B_*^{(20)}<24191428572$. When $P_*^{(20)}\ge1+d/D_0$ with $d>0$, the ratio is strictly less than $1-d/24191428572$ by Definition~\ref{def:budget}. For $d=540308938$, $312702398$, $1405478066$ and $1540308938$, the integer parts of $10^6d/24191428572$ are $22334$, $12926$, $58098$ and $63671$, respectively. Subtracting these from $10^6$ proves all the comparison bounds. Each score exceeds one, so the conclusion on translates follows as in Theorem~\ref{thm:sufficient}.
\end{proof}

\subsection{Choosing the threshold at each scale}

\begin{definition}[Two minima]\label{def:simultaneous}
For $t_0\in\{170,192,214\}$ use Definitions~\ref{def:large_signed}, \ref{def:large_margins} and~\ref{def:twenty_ranges}. Put
$J_x:=\min_{t_0}(T_{20,x}^{(t_0)}-m_{t_0}'/D_0)$ and $E_{\min}(x):=\min_{t_0} E_{20,t_0}(x)$. Use $P_{20,x}$ for the score before taking the lower limit in Definition~\ref{def:large_polynomial}.
\end{definition}

\begin{lemma}[Minimum before the limit]\label{lem:simultaneous}
For each fixed tuple of Definition~\ref{def:shifts}, $P_{20,x}\ge1-J_x-o(1)$ and $J_x\le C W_0\lambda^{79/2}\sqrt{E_{\min}(x)}-312702398/D_0+o(1)$ for some $C>0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:completion} the omitted squares have nonnegative coefficients, and the squares subtracted there have the upper bounds in Lemma~\ref{lem:residual_squares_bound} up to $o(1)$. Thus $P_{20,x}\ge Q_x-\sum_k v_kR_k-o(1)$ for the polynomial of Definition~\ref{def:large_polynomial}. The identity for $Q_x$ in Lemma~\ref{lem:reduction} holds before taking limits. For each threshold the excluded difference in Theorem~\ref{thm:large_signed} is at most $b_{t_0}'/D_0+o(1)$ by its upper limit, and the rest of the discrepancy is $T_{20,x}^{(t_0)}+o(1)$. Substitution of Lemmas~\ref{lem:diagonal} and~\ref{lem:large_tests} gives $P_{20,x}\ge1+m_{t_0}'/D_0-T_{20,x}^{(t_0)}-o(1)$. The score is the same in all three inequalities. The maximum of the three absolute errors tends to zero, so taking the largest lower bound proves the first assertion by Definition~\ref{def:simultaneous}.

Take a threshold attaining $E_{\min}(x)$. Its margin is at least $312702398/D_0$ by Theorem~\ref{thm:large_signed}. Apply Theorem~\ref{thm:twenty_frequency_bounds} with the largest of its three constants. The corresponding corrected signed sum bounds $J_x$ from above, giving the second assertion.
\end{proof}

\begin{theorem}[Varying thresholds]\label{thm:simultaneous}
If $W_0^2\lambda^{79} E_{\min}(x)\to0$, then $P_*^{(20)}\ge1+312702398/D_0$ and $L_*^{(20)}/B_*^{(20)}<987074/10^6$. If $L_*^{(20)}/B_*^{(20)}\ge1$, then $\limsup_x J_x\ge0$. If just finitely many translates contain two or more primes, we have both $\liminf_x J_x\ge0$ and $\liminf_x W_0^2\lambda^{79}E_{\min}(x)>0$.
\end{theorem}
\begin{proof}
Under the decay assumption apply both inequalities in Lemma~\ref{lem:simultaneous} and take the lower limit of the score. The budget bound of Theorem~\ref{thm:large_tests} and the integer comparison for $312702398$ in the proof of Theorem~\ref{thm:twenty_conditional} give the ratio bound. If the ratio is at least one, positivity of the same budget gives $P_*^{(20)}\le1$, so the first inequality in Lemma~\ref{lem:simultaneous} forces $\limsup_x J_x\ge0$.

With only finitely many such translates, $P_{20,x}\le1$ for all large $x$ because the weight is nonnegative and $n>x$ throughout the average. Thus $J_x\ge-o(1)$. By the second inequality in Lemma~\ref{lem:simultaneous}, $C W_0\lambda^{79/2}\sqrt{E_{\min}(x)}\ge156351199/D_0$ eventually. Squaring and dividing by $C^2$ gives the positive lower limit.
\end{proof}

\begin{definition}[Bound at the endpoint]\label{def:joint_limit}
Put
$D_+:=\min(K_+Z_a,\sqrt{K_+}/V+K_+Z)$, the factor in the bound of Theorem~\ref{thm:parallel_rates} at the upper endpoint of Definition~\ref{def:joint_end}. Set $\theta_0:=\log_x Z_0$, $u:=\log_x U$ and $n':=\log_x N$.
\end{definition}

\begin{theorem}[Upper endpoint of the three estimates]\label{thm:joint_limit}
Along any sequence of groups of Definition~\ref{def:joint_limit} with $\theta_0\to68/125$ and $x\to\infty$, $\liminf\log_x D_+\ge7/1000+3\epsilon_0/2$. This lower bound concerns the expression for the estimate.
\end{theorem}
\begin{proof}
By Definition~\ref{def:joint_group}, $u\le n'-\epsilon_0+o(1)$ and $n'\le1/2+o(1)$. Also $\log_x V=\theta_0-u$ and $\log_x K_+\ge2\theta_0-u+n'-1+\epsilon_0/4$ by $MN=x$. Use Definition~\ref{def:parallel_rates}. For $K_+Z_a$ the resulting exponent is at least $2\theta_0-1+(n'-u)/2+\epsilon_0/4$, with lower limit at least $88/1000$. For $K_+Z_b$ the exponent is at least $3\theta_0-1-5u/4+\epsilon_0/4$. Its lower limit is at least $3\cdot68/125-1-5/8+3\epsilon_0/2=7/1000+3\epsilon_0/2$.

For $Z_c$ use the term $U^{3/2}V/N^2$ under the fourth root. This gives an exponent for $K_+Z_c$ of at least $9\theta_0/4-1+n'/2-7u/8+\epsilon_0/4$. Since $n'\ge u$ eventually and $u\le1/2+o(1)$, its lower limit is at least $9\cdot68/500-1-3/16=73/2000$. Both $88/1000$ and $73/2000$ exceed $7/1000+3\epsilon_0/2$ since $\epsilon_0\le1/100000$. Finally $D_+\ge K_+Z$ by Definition~\ref{def:joint_limit}, so the smallest of the three bounds proves the assertion.
\end{proof}

\subsection{A character estimate with a fixed factor}

\begin{definition}[Scales for reciprocal sums]\label{def:hybrid_scales}
In the estimates below all positive scales and their inverses are polynomially bounded in $x$. Use $n\sim A$ for $A\le n<2A$ and the convention of Definition~\ref{def:uniform}. A smooth weight has fixed compact support in $(0,\infty)$ and every fixed derivative is $O(x^{o(1)})$.
\end{definition}

\begin{definition}[Dirichlet series]\label{def:hybrid_series}
Extend $D_\chi$ of Definition~\ref{def:characters} to characters of any modulus $b$ by the same series on $\Re z>1$. For the trivial character of modulus one put $\mathfrak D_\chi(z):=(z-1)\zeta(z)/(z+1)$. For primitive nonprincipal $\chi$ put $\mathfrak D_\chi:=D_\chi$.
\end{definition}

\begin{lemma}[Growth to the right of the critical line]\label{lem:hybrid_growth}
For primitive $\chi$ of polynomial modulus and $|t|\le x^{O(1)}$, we have $|\mathfrak D_\chi(\sigma+\mathrm i t)|\le x^{o(1)}$ uniformly on $1/2+\delta\le\sigma\le2$ for each fixed $0<\delta<1/4$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pre_nonvanishing}, the Dirichlet $L$-function has no zeros in $\Re z>1/2$ away from the principal pole. The pole in Definition~\ref{def:hybrid_series} is removed with nonzero value by Lemma~\ref{lem:continuation}. This includes conductor one. The argument in that lemma for a nonprincipal character only uses periodicity and cancellation over a period, so it applies to every modulus $b$. Thus $\mathfrak D_\chi$ is analytic and nonzero on this half-plane and has polynomial growth in $b(2+|\Im z|)$ for $1/2\le\Re z\le4$.

Choose its analytic logarithm from the absolutely convergent Euler product on the line of real part two, including the logarithm of the rational factor there. It is bounded on this line. On the disk of radius $3/2-\delta/4$ about $2+\mathrm i v$ its real part is at most $O_\delta(\log(2b(2+|v|)))$. To bound the logarithm itself, subtract its value at the center and call the result $F$. For a positive upper bound $A$ on $\Re F$, the function $F/(2A-F)$ has modulus at most one and vanishes at the center. Schwarz's lemma on the disk therefore bounds $|F|$ by $O_\delta(A)$ up to radius $3/2-\delta/2$.

Apply the three-lines theorem to $\exp((z-\mathrm i t)^2)\log \mathfrak D_\chi(z)$ between real parts $1/2+\delta/2$ and two. The Gaussian controls the growth as $|v-t|$ increases. On the left boundary the supremum is $O_\delta(\log(2b(2+|t|)))$ and on the right it is bounded. Thus on the stated interval at height $t$ the logarithm is $O_\delta((\log(2b(2+|t|)))^{1-c})$ for some $c=c(\delta)>0$. For $b+|t|\le x^{O(1)}$, this is $o(\log x)$. Exponentiating gives $|\mathfrak D_\chi(\sigma+\mathrm i t)|\le x^{o(1)}$ throughout the required strip.
\end{proof}

\begin{lemma}[Smooth sum]\label{lem:hybrid_smooth}
For $w$ as in Definition~\ref{def:hybrid_scales}, $A\ge1$, any $\chi\bmod b$ with $b+|t|\le x^{O(1)}$, the sum $\sum_n w(n/A)\chi(n)n^{\mathrm i t}$ is $O(x^{o(1)}(\sqrt A+\delta_\chi A/(1+|t|)^2))$.
\end{lemma}
\begin{proof}
Here $\delta_\chi$ is the principal indicator as in Definition~\ref{def:characters}. For the inducing primitive character use the product over the prime powers of $b$, taking the least exponent in each component through which the character factors. The missing Euler factors in $D_\chi$ contribute at most $2^{\omega(b)}=x^{o(1)}$ for positive real part by Lemma~\ref{lem:ordinary}.

As in Lemma~\ref{lem:small_conductors}, Mellin inversion gives the integral of $A^z D_\chi(z-\mathrm i t)\int_0^\infty w(u)u^{z-1}\d u$ on the line of real part two, divided by $2\pi\mathrm i$. Move to $1/2+\delta$. The transform is $O_j(x^{o(1)}(1+|\Im z|)^{-j})$ for each $j$ by integration by parts. The polynomial bounds in the proof of Lemma~\ref{lem:hybrid_growth} permit truncation beyond a sufficiently large power of $x$ with error $O(x^{-2})$. On the new line the rational factor restoring the pole is bounded. Thus Lemma~\ref{lem:hybrid_growth} bounds the integral by $x^{o(1)}A^{1/2+\delta}$. Only a principal character gives a residue, at $1+\mathrm i t$, bounded by $x^{o(1)} A/(1+|t|)^2$ by the transform bound. Taking $\delta$ arbitrarily small proves the claim.
\end{proof}

\begin{definition}[Fixed modulus]\label{def:hybrid_fixed}
For an integer $1\le f\le x^{O(1)}$ and $D,T,L\ge1$ let $\mathcal H(f,D,T;c)$ be the sum of $\int_{-T}^T|\sum_{n\le L}c_n\chi(n)\rho(n)n^{\mathrm i t}|^2\d t$ over $d\sim D$ coprime to $f$, primitive $\rho\bmod d$ and all $\chi\bmod f$. The coefficients are common to the family.
\end{definition}

\begin{lemma}[Hybrid large sieve]\label{lem:hybrid_fixed}
Under the hypotheses of Definition~\ref{def:hybrid_fixed}, $\mathcal H(f,D,T;c)\le x^{o(1)}(fD^2T+L)\sum_{n\le L}|c_n|^2$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pre_hybrid_sieve} with fixed factor $f$. The inputs are the reduced fractions $n/1$, so the product of numerator and denominator is $n$. The varying modulus $d$ is coprime to $f$, its character is primitive, and the character on the fixed factor is unrestricted. These are exactly the character conditions of the sieve.

Cover $[D,2D)$ by $(D/2,D]$ and $(D,2D]$, and separate $n$ into $O(1+\log L)$ intervals $(L'/2,L']$ with $L'\le L$. Cauchy--Schwarz over the latter intervals costs their number. For the time integral use the interval $[2T,4T]$ and multiply each input by $n^{-3\mathrm i T}$. Translating the variable now gives $[-T,T]$. The bound on each block is $O_\epsilon((fDTL)^\epsilon(fD^2T+L'))$ times the squared norm of its inputs. The intervals in $n$ are disjoint. Thus the sum of the squared norms equals $\sum_{n\le L}|c_n|^2$. Since $L'\le L$, the cost of the interval decomposition is $O(1+\log L)$. By Definition~\ref{def:hybrid_scales}, $fDTL$ is polynomially bounded in $x$. Letting $\epsilon$ decrease to zero gives $\mathcal H(f,D,T;c)\le x^{o(1)}(fD^2T+L)\sum_{n\le L}|c_n|^2$.
\end{proof}

\begin{definition}[Two divisibility conditions]\label{def:hybrid_sum}
Take $H_1,M_1\ge1$, $Z_1:=H_1M_1$ and a smooth weight $w$ of Definition~\ref{def:hybrid_scales}. Take $|\alpha_m|\le x^{o(1)}$ supported on $m\asymp M_1$. For positive integers $i,j$ define
$F_{\chi,i,j}(u):=\sum_{i\mid h,j\mid m} w(h/H_1)\overline{\alpha_m}\chi(m)\mathrm e(uhm)$.
\end{definition}

\begin{definition}[Mean over reduced classes]\label{def:hybrid_mean}
For $f$ as in Definition~\ref{def:hybrid_fixed} and $J,T\ge1$, define $\mathcal M_f(J,T;i,j)$ by summing $\int_{-T}^T|F_{\chi,i,j}(u/b+y/Z_1)|^2\d y$ over $b\sim J$ coprime to $f$, units $u\bmod b$ and primitive $\chi\bmod f$.
\end{definition}

\begin{lemma}[Separation in the integral]\label{lem:hybrid_plancherel}
For $z_n$ of polynomial size supported on $n\asymp Z_1$ and fixed $\epsilon,A>0$, $\int_{-T}^T|\sum_n z_n\mathrm e(yn/Z_1)|^2\d y\ll\int_{|t|\le x^\epsilon T}|\sum_n z_n(n/Z_1)^{\mathrm i t}|^2\d t+x^{-A}$.
\end{lemma}
\begin{proof}
Insert a fixed smooth cutoff in $s=n/Z_1$ equal to one on the support. In Mellin inversion of the cutoff times $\mathrm e(ys)$ discard $|t|>x^\epsilon T$. On $|y|\le T$ each integration by parts in $\log s$ gives a factor $O((1+T)/|t|)$. The coefficients, counts and $T$ are polynomially bounded, so the discarded part has arbitrarily small power size.

Interchange the finite sum and the truncated integral. The resulting function of $y$ is a Fourier transform up to reflection. Its input is the cutoff divided by $s$ times a Fourier integral in $\log s$. The latter uses the sum on the right restricted to $|t|\le x^\epsilon T$, with the Mellin inversion constant. Extend the squared integral in $y$ to the real line. Plancherel first in $s$, then in $\log s$, gives the assertion since the cutoff is supported away from zero and infinity.
\end{proof}

\begin{definition}[Divisors of the denominator]\label{def:hybrid_split}
In Definition~\ref{def:hybrid_mean} take $a:=(m,b)$, $b':=(h,b/a)$ and $k:=b/(ab')$. Put $m':=m/a$, $h':=h/b'$, $H':=H_1/[i,b']$ and $M':=M_1/[j,a]$. For $\rho\bmod k$ let $d$ be its conductor and $c:=k/d$.
\end{definition}

\begin{lemma}[Two character sums]\label{lem:hybrid_split}
Fix $a,b',y$ and sum the square over units $u\bmod b$. The square formed by replacing $\mathrm e(uh'm'/k)$ with $\rho(h'm')$ has weight $O(x^{o(1)}ab'/c)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:hybrid_split} the restrictions are $(m',b'k)=1$ and $(h',k)=1$. The additive factor at $y=0$ is $\mathrm e(uh'm'/k)$. Expand it on units in the characters $\rho\bmod k$. The coefficient of $\rho(uh'm')$ is the Gauss sum of $\bar\rho$ at one divided by $\varphi(k)$. Summing the square over $u$ gives at most $ab'$ times the sum over units modulo $k$. Thus each weight is at most $ab'$ times the squared Gauss sum divided by $\varphi(k)$.

To bound that Gauss sum, impose coprimality to $c$ by inclusion and exclusion using the primitive character modulo $d$. On multiples of $s\mid c$, summing the additive phase over lifts modulo $d$ gives zero unless $s=c$. The remaining magnitude is at most $\sqrt d$. Indeed for a primitive character the Gauss sum at a unit frequency is its value at one times a unit phase. At a nonunit frequency $j'$ it vanishes by multiplying by a unit congruent to one modulo $d/(d,j')$ on which the character is nontrivial. Such a unit exists by primitivity. Parseval then gives squared magnitude $d$ at one, also valid for $d=1$. Since $k/\varphi(k)\le2^{\omega(k)}$, this gives the asserted weight. The factor involving $y$ does not depend on $u$.
\end{proof}

\begin{lemma}[Mixed mean square]\label{lem:hybrid_mean}
In Definition~\ref{def:hybrid_mean}, $\mathcal M_f(J,T;i,j)\le x^{o(1)} Z_1(fJ^2T+Z_1+fJH_1)/(ij)$.
\end{lemma}
\begin{proof}
For the mixed mean square of Lemma~\ref{lem:pre_mixed}, separate the divisors in Definition~\ref{def:hybrid_split}. Cauchy--Schwarz over $a,b'$ costs at most $\tau(b)^2$. After Lemma~\ref{lem:hybrid_split}, apply Lemma~\ref{lem:hybrid_plancherel} at $n=hm$, with the error exponent large enough for the polynomially many terms. We may suppose $i\ll H_1$, $j\ll M_1$ and $H',M'\gg1$ on nonempty sums. The resulting integrand is a product of squares.

In the $h'$ sum extract $i/(i,b')$. Lemma~\ref{lem:hybrid_smooth} bounds its square by $x^{o(1)}(H'+\ind_{d=1}(H')^2/(1+|t|)^4)$, also by counting for $H'\asymp1$. For the first term fix $a,b',c$. The twist in $m'$ is the product of $\chi$ and the primitive part of $\rho$, with the additional mask $(m',b'c)=1$. Its coefficients are common to all $d$, on $m'\ll M_1/a$, with squared norm at most $x^{o(1)}M'$. Indeed $j/(j,a)$ divides $m'$. Factors at $a$ or $b'$ outside the sums have magnitude at most one.

Here $d\asymp J/(ab'c)$ and $(f,d)=1$. Apply Lemma~\ref{lem:hybrid_fixed} on a bounded number of dyadic ranges, with time bound $x^\epsilon T$. With $D':=J/(ab'c)$ the first contribution, up to $x^{\epsilon+o(1)}$, is at most $\sum_{a,b',c}(ab'/c)H'M'(f(D')^2T+M_1/a)$. The identity $ab'H'M'=Z_1(i,b')(j,a)/(ij)$ gives a bound $x^{o(1)} Z_1(fJ^2T+Z_1)/(ij)$ for this sum. For the first term sum $(i,b')/(b')^2$, $(j,a)/a^2$ and $c^{-3}$. For the second sum $(j,a)/a$, $1/c$ and $\sum_{b'\ll H_1}(i,b')\ll H_1\tau(i)$. These estimates follow by bounding each greatest common divisor by the sum of its divisors.

For $d=1$ there is one $\rho$ per $k$. Orthogonality after enlarging the primitive family modulo $f$ to all characters bounds the squared $m'$ sums at each $t$ by $x^{o(1)}(f+M_1/a)M'$ by counting in residue classes. The time weight is integrable. Since $c=b/(ab')$, summing the multiplier $(ab')^2/b$ over $b\sim J$ divisible by $ab'$ costs $O(ab')$. Now $ab'(H')^2M'\le H_1 Z_1(i,b')(j,a)/(ijb')$ since $(i,b')\le i$. Summing over $a\le2J/b'$ gives at most $x^{o(1)}(fJ/b'+M_1)$ for the factor $(j,a)(f+M_1/a)$. Summing $(i,b')/b'$ costs $x^{o(1)}$. This proves the remaining bound $x^{o(1)}Z_1(fJH_1+Z_1)/(ij)$. Let $\epsilon$ decrease to zero.
\end{proof}

\begin{lemma}[Varying coprimality condition]\label{lem:hybrid_mask}
Lemma~\ref{lem:hybrid_mean} still holds with $(m,c_0)=1$ in each sum, for $c_0\le x^{O(1)}$ allowed to depend on $b,u,\chi$.
\end{lemma}
\begin{proof}
Expand the indicator by $\sum_{s\mid(m,c_0)}\mu(s)$. Cauchy--Schwarz costs at most $\tau(c_0)=x^{o(1)}$. Drop $s\mid c_0$ from the sums of squares. At each $s$ apply Lemma~\ref{lem:hybrid_mean} with $[j,s]$ in place of $j$. For a fixed polynomial upper bound $X$ on $c_0$, the extra factor is at most $\sum_{s\le X}(j,s)/s\le\tau(j)(1+\log X)$ by summing over common divisors, as desired.
\end{proof}

\subsection{A positive majorant for reciprocal sums}

\begin{definition}[Short divisor]\label{def:projective_split}
Take $U,V\ge1$ with $v\sim V$ squarefree and $r\sim U$. Use $H_1,M_1,Z_1,w,\alpha$ from Definition~\ref{def:hybrid_sum} with $V\le Z_1\le VU^2$. Set $Y_1:=\sqrt{Z_1/V}$. For integral $t$ put $\mathrm e_b(t):=\mathrm e(t/b)$. In its argument divide by units modulo $b$.
\end{definition}

\begin{definition}[Coherent classes]\label{def:projective_sum}
Fix a unit $a_v$ modulo each $v$. For squarefree $vr$ take any unit $a_{v,r}$ reducing to $a_v$ modulo $v$. Define
$T_{v,r}:=\sum_{(h,m)=1,(m,vr)=1}w(h/H_1)\alpha_m\mathrm e_{vr}(a_{v,r}h/m)$.
Take $W$ smooth, fixed and nonnegative, with compact support in $(0,\infty)$ and $W\ge1$ on $[1,2]$.
\end{definition}

\begin{definition}[Weights on frequencies]\label{def:projective_weight}
For any $r\ge1$, $s\bmod vr$, put $n:=(s,r)$, $t:=r/n$ and
$\omega_r(s):=\prod_{p\mid n,p\nmid t}p/(p+1)\sum_{l\mid n,(l,t)=1,lt\ge Y_1}\mu(l)^2/l$,
with the quotient inside the product. Put $c_b(A):=\sum_{u\bmod b}^{(u,b)=1}\mathrm e_b(uA)$.
\end{definition}

\begin{definition}[Local matrices]\label{def:projective_matrix}
Index matrices by pairs $(h,m)$ with $(h,m)=(m,v)=1$. For two indices put $D:=hm'-h'm$. When $p\nmid v$ define the entries at indices $0,1,k\ge2$ respectively by $K_{p,0}:=p/(p+1)$, $K_{p,1}:=c_p(D)+1/(p+1)$ and $K_{p,k}:=c_{p^k}(D)$.
\end{definition}

\begin{lemma}[Positivity at one prime]\label{lem:projective_matrix}
Each matrix in Definition~\ref{def:projective_matrix} is positive semidefinite on every finite set of indices.
\end{lemma}
\begin{proof}
Two primitive pairs have equal projective class modulo $p^k$ if and only if $p^k\mid D$. Indeed one coordinate of each pair is a unit and can be normalized to one. The divisibility condition then forces the same coordinate to be a unit for the other pair and the other normalized coordinates to coincide.

At index zero the matrix is constant and positive. At index one use $K_{p,1}=p(\ind_{p\mid D}-1/(p+1))$. On the $p+1$ projective classes this is $p$ times the orthogonal projection off constants. Pulling back to the primitive pairs preserves positivity. For $k\ge2$ the Ramanujan sum equals $p^k\ind_{p^k\mid D}-p^{k-1}\ind_{p^{k-1}\mid D}$ by subtracting the frequencies divisible by $p$. Each projective class at level $k-1$ has $p$ lifts by the same coordinate normalization. On each family of lifts, Cauchy--Schwarz bounds the square of the sum by $p$ times the sum of the squares. This proves positivity.
\end{proof}

\begin{definition}[Kernel at the fixed divisor]\label{def:projective_fixed}
For $p\mid v$ and $p^j\Vert r$, allowing $j=0$, set $b_p:=vr/p^{j+1}$. With the indices of Definition~\ref{def:projective_matrix} put
$K_p^*:=\sum_{s\bmod p^{j+1},smm'\equiv a_v\bmod p}\mathrm e_{p^{j+1}}(sD/b_p)$.
\end{definition}

\begin{lemma}[The fixed local matrix]\label{lem:projective_fixed}
The matrix in Definition~\ref{def:projective_fixed} is positive semidefinite.
\end{lemma}
\begin{proof}
Lift $a_v$ to any unit $\tilde a$ modulo $p^{j+1}$. 
We have
\[
 K_p^*=p^j\ind_{p^j\mid D}\mathrm e_{p^{j+1}}(\tilde a(h/m-h'/m')/b_p).
\]
The first step follows from summing the $p^j$ lifts of $\tilde a/(mm')\bmod p$.
The indicator is an equality matrix on residues modulo $p^j$. The phase multiplies each row by a unit complex number and each corresponding column by its conjugate. Both operations together preserve positivity.
\end{proof}

\begin{definition}[Products of sums]\label{def:projective_character_products}
With $F$ of Definition~\ref{def:hybrid_sum}, put $G_{\chi,i,j}:=F_{\chi,i,j}\overline{F_{\bar\chi,j,i}}$ and
$G_\chi:=\sum_{i,j\le C H_1}\mu(i)\mu(j)G_{\chi,i,j}$.
Take the constant $C$ large enough to include the support of $w$ and its upper endpoint times the bound for $m/M_1$.
\end{definition}

\begin{definition}[Sum over all moduli]\label{def:projective_modulus_sum}
For $\chi\bmod v$, weights $\omega=(\omega_r)$ and a one-periodic function $G$ put
$\mathcal A_v(\chi,\omega,G):=\sum_{r\ge1}W(r/U)\sum_{s\bmod vr}\omega_r(s)\chi(s)G(s/(vr))$.
Use $1$ for the constant weights.
\end{definition}

\begin{lemma}[Extension to all moduli]\label{lem:projective_extension}
For each $v$ of Definition~\ref{def:projective_split},
$\sum_{r\sim U,vr\ {\rm squarefree}} |T_{v,r}|^2\le\varphi(v)^{-1}\sum_{\chi\bmod v}\overline{\chi(a_v)}\mathcal A_v(\chi,\omega,G_\chi)$.
\end{lemma}
\begin{proof}
Use the projection underlying Lemma~\ref{lem:pre_majorant}. For squarefree $vr$ the phase modulo each $p\mid r$ is a nonconstant additive character on the finite classes $h/m\bmod p$, extended by zero at infinity. This accounts for $(m,r)=1$ in Definition~\ref{def:projective_sum}. The vector has squared norm $p$ and is orthogonal to constants. On the product of the class spaces, project onto the tensor product of these orthogonal complements. Cauchy--Schwarz against the tensor of phases bounds the square by the form with kernel
$\mathrm e_v(a_vD/(rmm'))\prod_{p\mid r} K_{p,1}$
on the coefficients $w(h/H_1)\alpha_m$. Indeed the factor at $v$ comes from the Chinese remainder theorem and the squared norm at each $p$ multiplies the local projection by $p$.

For any $r$ use the fixed matrices of Definition~\ref{def:projective_fixed} at $p\mid v$. At $p^j\Vert r$ with $p\nmid v$ choose $K_{p,k}$ for $0\le k\le j$. Sum the products of entries over choices with $\prod_{p\mid r}p^k\ge Y_1$, taking $k=j$ whenever $p\mid v$. Each product is positive semidefinite by Lemmas~\ref{lem:projective_matrix} and~\ref{lem:projective_fixed}, since tensoring Gram vectors multiplies their inner products. For the original moduli the choice $k=j$ everywhere occurs by $r\ge U\ge Y_1$. Thus the sum of these forms weighted by $W(r/U)$ majorizes the left side.

Expand the local matrices in additive characters of $D$. The local frequency of $\mathrm e_{vr}(sD)$ at $p^j\Vert r$, $p\nmid v$, has conductor equal to the $p$-part of $t=r/(s,r)$. For a nonzero local frequency this forces the index $k$ to be the exponent of that conductor, with coefficient one. A zero local frequency gives the two choices $0,1$ with coefficients $p/(p+1)$ and $1/(p+1)$. At $p\mid v$ the frequency must satisfy $smm'\equiv a_v\bmod p$, so $p\nmid s$. The forced indices contribute $t$ to the product. The extra choices of index one contribute a squarefree $l\mid n$ coprime to $t$ with relative weight $1/l$. Thus the resulting coefficient is $\ind_{smm'\equiv a_v\bmod v}\omega_r(s)$ by Definition~\ref{def:projective_weight}.

Use Lemma~\ref{lem:character_orthogonality} on this last congruence, extending characters by zero off units. Expand the two primitive pair conditions by $i\mid(h,m)$ and $j\mid(h',m')$ with coefficients $\mu(i),\mu(j)$. The products $hm'$ and $h'm$ in $D$ now give precisely the two sums in Definition~\ref{def:projective_character_products}, with $\chi(m)\chi(m')$ from orthogonality. Summing gives the required expression of Definition~\ref{def:projective_modulus_sum}.
\end{proof}

\begin{lemma}[Separated fractions]\label{lem:projective_spacing}
For $\chi\bmod v$ and $T\ge1$, $\sum_{t\sim T}\sum_{u\bmod vt}^{(u,vt)=1}|G_{\chi,i,j}(u/(vt))|\le x^{o(1)}(Z_1+vT^2)Z_1/(ij)$.
\end{lemma}
\begin{proof}
For $F_{\chi,i,j}$ in Definition~\ref{def:hybrid_sum}, collect the coefficients of each $hm$. There are $O(Z_1/(ij))$ pairs and at most $\tau(hm)=x^{o(1)}$ per product. Cauchy--Schwarz on each product gives squared coefficient norm at most $x^{o(1)}Z_1/(ij)$. Distinct reduced fractions in the sum have circular spacing at least $1/(4vT^2)$ since the cross differences are divisible by $v$. The integration over disjoint intervals in the proof of Lemma~\ref{lem:character_large_sieve} therefore bounds the sum of squares by $O(Z_1+vT^2)$ times this norm squared. The conjugate character and the interchanged indices give the same estimate. Cauchy--Schwarz gives the assertion by Definition~\ref{def:projective_character_products}.
\end{proof}

\begin{lemma}[Principal term]\label{lem:projective_principal}
For the principal character $\chi_0\bmod v$, $|\mathcal A_v(\chi_0,\omega,G_{\chi_0})|/\varphi(v)\le x^{o(1)}U^2 Z_1$.
\end{lemma}
\begin{proof}
Put $r=nt$ and $s=nu$ as in Definition~\ref{def:projective_weight}. On the support of $\chi_0$ we have $(n,v)=1$ and $(u,vt)=1$. The sum over all possible extra primes in that definition, without $lt\ge Y_1$, is exactly one by the product expansion. Thus $\omega_r(s)=1$ for $t\ge Y_1$. Otherwise it is at most $\tau(n)t/Y_1$ since each allowed $l$ is at least $Y_1/t$.

On $t\sim T$ there are $O(U/T)$ choices of $n$ and $T\ll U$. Apply Lemma~\ref{lem:projective_spacing} and sum $1/(ij)$ over Definition~\ref{def:projective_character_products}, at logarithmic cost. Up to $x^{o(1)}$ this gives at most
$(U/(vT))\min(1,T/Y_1)(Z_1+vT^2)Z_1$.
For the first term use $Z_1/v\le Y_1^2$ and $\min(1,T/Y_1)\le T/Y_1$, giving at most $U Y_1 Z_1$. The second term is at most $UTZ_1$. Both suffice since $Y_1\le U$. Sum over the dyadic intervals.
\end{proof}

\begin{lemma}[Cost of removing the frequency weight]\label{lem:projective_short}
For each $v$ and nonprincipal $\chi\bmod v$,
$|\mathcal A_v(\chi,\omega-1,G_\chi)|\le x^{o(1)}\sqrt V Z_1^2$.
\end{lemma}
\begin{proof}
Use $r=nt$, $s=nu$ as in Lemma~\ref{lem:projective_principal}. Only $t<Y_1$ contributes. For fixed $t,u$, the weight $1-\omega_r(s)$ has the formula of Definition~\ref{def:projective_weight} with $lt<Y_1$. Expand $\prod_{p\mid n,p\nmid t}(1-1/(p+1))$ by divisors $j'\mid n$ coprime to $t$ with coefficients of magnitude at most $1/j'$. For fixed $l,j'$ the sum in $n$ now runs over multiples of $[l,j']$ with factor $\chi(n)W(nt/U)$.

Each such sum is at most $x^{o(1)}\sqrt V$ in absolute value. Indeed extract the multiplier and remove by inclusion and exclusion the missing unit conditions on the primitive character of conductor $f>1$ inducing $\chi$. This costs at most $\tau(v)$. At any resulting scale $A>0$ use Lemma~\ref{lem:poisson} in classes modulo $f$ and the Gauss sum evaluation in Lemma~\ref{lem:hybrid_split}. The zero frequency vanishes. The rest is bounded by $(A/\sqrt f)\sum_{k\ne0}|\widehat W(kA/f)|\ll\sqrt f$ by rapid decay and summation of a decreasing majorant. Summing $1/(lj')$ costs $x^{o(1)}$.

The arguments $u/(vt)$ of $G_\chi$ are independent of $n$. Apply Lemma~\ref{lem:projective_spacing} with $vT^2\le2Z_1$ on the relevant dyadic intervals. Summing over these intervals and over $i,j$ yields the bound.
\end{proof}

\subsection{Summing over the short divisors}

\begin{definition}[Primitive component]\label{def:centers_primitive_component}
For a nonprincipal $\chi\bmod v$ let $f>1$ be its conductor and $\chi^*$ its primitive component. Put $c:=v/f$. For $l\mid c$ put $a:=c/l$. Take an even Schwartz function $K_0$ whose Fourier transform is smooth, compactly supported and one on $[-2C,2C]$ for $C$ in Definition~\ref{def:projective_character_products}.
\end{definition}

\begin{definition}[Smoothed sum]\label{def:centers_kernel}
Set $G:=G_{\chi,i,j}$ as in Definition~\ref{def:projective_character_products}. Put
$W_1(y,z):=\int s W(s)\widehat K_0(ys)\mathrm e(-zs)\d s$.
For $a\mid c$ let
$\Phi_a(u):=\sum_{r\ge1}W(r/U)\sum_{n\in\mathbb Z}\chi^*(n)K_0(Z_1(n/(far)-u))$.
\end{definition}

\begin{lemma}[Smoothing identity]\label{lem:centers_kernel}
For $G$ of Definition~\ref{def:centers_kernel},
\[
\mathcal A_v(\chi,1,G)=Z_1\sum_{l\mid c}\mu(l)\chi^*(l)\int_0^1G(u)\Phi_a(u)\d u.
\]
\end{lemma}
\begin{proof}
All frequencies of $G$ are differences of two products at most $C Z_1$ by Definition~\ref{def:projective_character_products}. The periodization of $Z_1 K_0(Z_1 u)$ has Fourier coefficient one at each such frequency by Definition~\ref{def:centers_primitive_component}. Indeed absolute convergence permits combining the translated integrals into the integral on the real line. Thus convolution with it fixes $G$. Insert this convolution at $s/(vr)$ in Definition~\ref{def:projective_modulus_sum}, summing over all lifts of $s$. Substitute $\chi(s)=\chi^*(s)\sum_{l\mid(c,s)}\mu(l)$ and put $s=ln$. Since $v/l=fa$, the resulting integral is the one claimed.
\end{proof}

\begin{definition}[Gauss sum and dual scale]\label{def:centers_dual}
With $\chi^*$ from Definition~\ref{def:centers_primitive_component} put $T:=Z_1/(aU)$ and $\tau(\chi^*):=\sum_{n\bmod f}\chi^*(n)\mathrm e_f(n)$.
\end{definition}

\begin{lemma}[Expansion over centers]\label{lem:centers_poisson}
With Definition~\ref{def:centers_dual},
\[
 \Phi_a(u)=(aU^2\tau(\chi^*)/Z_1)\sum_{k\ne0,b\in\mathbb Z}\overline{\chi^*(k)} W_1(k/T,U(aku-b)).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:poisson} in the $n$ variable modulo $f$ in Definition~\ref{def:centers_kernel}. Its Fourier series proof applies to $K_0$ since it and all its derivatives have rapid decay. By the Gauss sum evaluation in Lemma~\ref{lem:hybrid_split} the zero frequency vanishes and the factor at $k$ is $\tau(\chi^*)\overline{\chi^*(k)}$. The change of variable in the transform gives the additional factor $(ar/Z_1)\widehat K_0(ark/Z_1)\mathrm e(-arku)$. Sum in $r$ by Lemma~\ref{lem:poisson} with modulus one and change the sign of the dual index. Rescaling $r$ by $U$ gives exactly the function $W_1$ and the prefactor in the statement. The first argument of $W_1$ is restricted to a fixed compact interval since $W$ vanishes near zero. Every derivative decays more rapidly than any inverse power of the second argument, by integration by parts. Thus the sums converge absolutely.
\end{proof}

\begin{definition}[Rational centers]\label{def:centers_reduced}
In Lemma~\ref{lem:centers_poisson} put $(k,b)=n(t,b_1)$ as an identity of ordered pairs, with $n\ne0$, $t\ge1$, $\gcd(t,b_1)=1$. Put $g_1:=\gcd(a,b_1)$, $d:=a/g_1$ and $z:=b_1/g_1$. Call $z/(dt)$ the center.
\end{definition}

\begin{definition}[Dyadic intervals]\label{def:centers_scales}
For $l\sim L$, $g_1\sim A$, $d\sim D$, $t\sim J$ and $1+Z_1|u-z/(dt)|\sim T_1$ take all five scales to be powers of two at least one. Set $P_0:=Z_1/(ADUJT_1)$, so $fLAD\asymp V$. For $\epsilon>0$ let $I_a$ be the union of $|u-m/(far)|\le x^\epsilon/Z_1$ for integers $m,r$ with $(m,f)=1$ and $W(r/U)\ne0$.
\end{definition}

\begin{lemma}[Sum at a center]\label{lem:centers_point}
At every center of Definition~\ref{def:centers_reduced}, the $n$-sum in Lemma~\ref{lem:centers_poisson} without its prefactor is $O(x^{o(1)}\sqrt{P_0})$.
\end{lemma}
\begin{proof}
We verify the bound of Lemma~\ref{lem:pre_reduced_center} on these scales. By Definition~\ref{def:centers_reduced}, $(z,d)=(z,t)=1$, so $z/(dt)$ is reduced. Put $\Delta:=|u-z/(dt)|$. The larger of the absolute arguments of $W_1$ is $|n|\max(t/T,Uat\Delta)$, comparable to $|n|/P_0$ by Definition~\ref{def:centers_scales}. Separate the signs of $n$ and use the smooth partition of Definition~\ref{def:partition_smooth} on $|n|$. On a scale $B$ every fixed derivative in $|n|/B$ is $O_j((1+B/P_0)^{-j})$ for any prescribed $j$, by the support and decay in Lemma~\ref{lem:centers_poisson}. Derivatives of the arguments cost powers of $B/P_0$, absorbed by starting with more decay. The constant factor $\overline{\chi^*(t)}$ has modulus at most one. Apply Lemma~\ref{lem:hybrid_smooth} to $\overline{\chi^*}$, which is nonprincipal, after extracting $(1+B/P_0)^{-2}$. The singleton at one has the same bound by counting. Summing $B^{1/2}(1+B/P_0)^{-2}$ over dyadic $B$ gives $O(\sqrt{P_0})$ by splitting at $P_0$.
\end{proof}

\begin{lemma}[Range in the integral]\label{lem:centers_range}
In Lemma~\ref{lem:centers_kernel} one may require $u\in I_a$, $x^{-\epsilon}\le P_0\ll x^\epsilon fD$ and $(dt,f)=1$ with error $O_B(x^{-B})$ for fixed $\epsilon,B>0$.
\end{lemma}
\begin{proof}
First restrict $u$ in the original integral to $I_a$ of Definition~\ref{def:centers_scales}. On the complement the Schwartz bound on $K_0$ saves every power of $x$ by summation on a lattice of polynomial density. This restriction precedes the expansion of $\Phi_a$.

Now $k$ has polynomial size by Lemma~\ref{lem:centers_poisson}, and $b$ may be restricted to polynomial size with negligible error by rapid decay. If $P_0<x^{-\epsilon}$ the argument estimate of Lemma~\ref{lem:centers_point} saves every power of $x$. On a nonzero term $(t,f)=1$, and $(a,f)=1$ since $v$ is squarefree. Thus $(dt,f)=1$. For $u$ in the union, the integer $mdt-zfar$ is a unit modulo $f>1$. Consequently $1/(fardt)\le |m/(far)-z/(dt)|\ll x^\epsilon T_1/Z_1$ by the triangle inequality. Inserting $r\asymp U$, $a\asymp AD$ and $dt\asymp DJ$ proves the upper bound.
\end{proof}

\begin{definition}[Three terms]\label{def:centers_cost}
In Definition~\ref{def:projective_split} put
$\mathcal B_1:=1+\sqrt V Z_1/U^2+\sqrt V H_1/U$.
For fixed $f>1$ put $S_f(i,j):=\sum_{v,\chi}|\mathcal A_v(\chi,1,G_{\chi,i,j})|/\varphi(v)$ over the squarefree $v\sim V$ and characters modulo $v$ of conductor $f$.
\end{definition}

\begin{lemma}[Sum at a fixed conductor]\label{lem:centers_cost}
In Definition~\ref{def:centers_cost}, $S_f(i,j)\le x^{o(1)}VU^2 Z_1\mathcal B_1/(fij)$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:centers_kernel} and~\ref{lem:centers_poisson} with the restriction of Lemma~\ref{lem:centers_range}. On a block of Definition~\ref{def:centers_scales}, Lemma~\ref{lem:centers_point} and $|\tau(\chi^*)|=\sqrt f$ bound the multiplier of the absolute integral, including $Z_1/\varphi(v)$, by $x^{o(1)}aU^2\sqrt{fP_0}/v$. This is at most $x^{o(1)}U^2\sqrt{P_0}/(L\sqrt f)$ since $v=fla$.

Fix $l,g_1$. The reduced denominator $dt\asymp DJ$ determines $d,t$ up to $\tau(dt)$ choices, and then $v=flg_1d$. The numerator $z$ has $O(x^\epsilon)$ relevant lifts per class modulo $dt$ since $0\le u\le1$ and $T_1/Z_1\le x^\epsilon/(ADUJ)$. In each integral use $y=Z_1(u-z/(dt))$. After taking absolute values enlarge its range to $|y|\le2T_1$.

Apply Cauchy--Schwarz to the product in Definition~\ref{def:projective_character_products} over the reduced classes, the primitive components $\chi^*$ and $y$. In either factor $\chi$ has the additional condition $(m,c)=1$ for $c=lg_1d$. To handle multiplicities, order the possible decompositions of $dt$ and lifts of $z$ and sum separately at each index. The condition is now a mask allowed by Lemma~\ref{lem:hybrid_mask}. Since $(dt,f)=1$, that lemma applies with denominator scale comparable to $DJ$ in a bounded number of intervals. Conjugation permutes the primitive characters, and interchanging $i,j$ preserves the estimate. The factor $1/Z_1$ from the substitution cancels $Z_1$ in Lemma~\ref{lem:hybrid_mean}. Thus for each $l,g_1$ the sum of absolute integrals is at most
$x^{\epsilon+o(1)}(fD^2J^2T_1+Z_1+fDJH_1)/(ij)$.

Insert the multiplier and sum over $O(LA)$ choices of $l,g_1$. Normalize by $VU^2Z_1/(fij)$. Since $V\asymp fLAD$, the three terms have a common multiplier bounded by $x^{\epsilon+o(1)}\sqrt{P_0}/(L\sqrt f DZ_1)$. Suppress the factor $x^{\epsilon+o(1)}$ and insert $J=Z_1/(ADUT_1P_0)$ from Definition~\ref{def:centers_scales}. The contribution of the first term is $\frac{\sqrt f Z_1}{LA^2DU^2P_0^{3/2}T_1}$. This is $O(x^{3\epsilon/2}\sqrt V Z_1/U^2)$ since $P_0\ge x^{-\epsilon}$ and $f\le2V$. The middle term gives $\sqrt{P_0}/(L\sqrt f D)$, which is $O(x^{\epsilon/2})$ by the upper bound on $P_0$. The last term gives $\frac{\sqrt f H_1}{LADU\sqrt{P_0}T_1}$. Again the lower bound on $P_0$ gives $O(x^{\epsilon/2}\sqrt V H_1/U)$. Sum the logarithmically many choices of each scale and take $\epsilon$ arbitrarily small.
\end{proof}

\begin{theorem}[Reciprocal sums with a short divisor]\label{thm:centers_cost}
The sum of $|T_{v,r}|^2$ over pairs with squarefree $vr$ in Definitions~\ref{def:projective_split} and~\ref{def:projective_sum} is at most $x^{o(1)}VU^2Z_1\mathcal B_1$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:projective_extension} before summing over $v$. The principal terms contribute at most $x^{o(1)}VU^2Z_1$ by Lemma~\ref{lem:projective_principal}. On nonprincipal characters replace $\omega$ by one. There are at most $\varphi(v)$ characters for each $v$, so Lemma~\ref{lem:projective_short} bounds the total cost by $x^{o(1)}V^{3/2}Z_1^2$. This is the second term of $VU^2Z_1\mathcal B_1$ up to $x^{o(1)}$.

For the resulting terms use Definition~\ref{def:projective_character_products} and Lemma~\ref{lem:centers_cost}. The sum of $1/(fij)$ for $f\le2V$ and $i,j\le C H_1$ costs $x^{o(1)}$. Combining the three estimates gives the claim. In particular the two size restrictions $\sqrt V Z_1\le U^2$ and $\sqrt V H_1\le U$ in Lemma~\ref{lem:pre_reciprocal} are replaced here by the explicit factor in Definition~\ref{def:centers_cost}.
\end{proof}

\subsection{Removing larger smooth factors from the signed sum}

\begin{definition}[One unrestricted scale]\label{def:reduced_box}
Take a box $\mathcal B$ from $f_1$ of Definition~\ref{def:sharp_boxes}. Let $N$ be the larger of its two unrestricted scales and assume $N>x^{1/4}$, breaking ties in favor of $\mathbf 1$. Put $M:=x/N$ and take $\xi_m$, $\Psi$ and $\Phi$ as in Definitions~\ref{def:dyadic} and~\ref{def:transforms} with this choice of variable.
\end{definition}

\begin{definition}[Full discrepancy]\label{def:reduced_discrepancy}
For $l\in\mathcal L_1$ of Definition~\ref{def:good_divisor} and $(z,l)=1$ put
$D_l(z):=\sum_y f_{\mathcal B}(y)g(y/x)(\ind_{y\equiv z\bmod l}-\ind_{(y,l)=1}/\varphi(l))$.
Use a coherent choice $z_l$, given by a fixed unit at each prime and the Chinese remainder theorem.
\end{definition}

\begin{definition}[Choice depending on the modulus]\label{def:reduced_choice}
Put $\delta_1:=1/2000$. For any $N>0$ and $l\in\mathcal L_1$ take the least $v=v(l)$ dividing $l$ with $l^2\le x^{1-\delta_1}v$. Put $r:=l/v$. Let $\mathcal L_2(N)$ consist of these moduli with $N^2\ge x^{\delta_1}l v^{3/2}$.
\end{definition}

\begin{lemma}[Available divisor]\label{lem:reduced_choice}
In Definition~\ref{def:reduced_choice}, $v\le x^{142/1000}$ for large $x$. If $N>x^{379/1000}$ then $\mathcal L_2(N)=\mathcal L_1$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:good_divisor} there is a divisor $v'$ with $v'\le x^{142/1000}$ and $l/v'\le W_0x^{431/1000}$. Since $l\le X_*$, the quotient $l^2/v'$ is at most $W_0^2 x^{975/1000}$, below $x^{1-\delta_1}$ eventually by Lemma~\ref{lem:mass}. Minimality gives $v\le v'$. Thus $x^{\delta_1}lv^{3/2}\le W_0x^{1515/2000}$, strictly below $x^{758/1000}$ for all large $x$. This proves the second assertion.
\end{proof}

\begin{definition}[Groups and frequency scales]\label{def:reduced_groups}
For $l\in\mathcal L_2(N)$ use $v,r$ of Definition~\ref{def:reduced_choice}. Use $v\sim V$, $r\sim U$ with dyadic scales. For fixed $0<\epsilon<1/10000$ put $H_0:=UV/N$ and take dyadic $1\le H_2\le 4x^\epsilon H_0$.
\end{definition}

\begin{definition}[Reduced frequency sum]\label{def:reduced_frequency}
Put $Z_2:=H_2 M$ and $C_2:=1+V^{1/2} Z_2/U^2+V^{1/2} H_2/U$ in Definition~\ref{def:reduced_groups}. For each $l$ set
\[
A_l:=\frac Nl\sum_{(m,l)=1}\xi_m\sum_{h\ne0}\Phi(m/M,hN/l)\mathrm e_l(z_lh/m).
\]
\end{definition}

\begin{lemma}[Full discrepancy]\label{lem:reduced_discrepancy_error}
For Definitions~\ref{def:reduced_discrepancy} and~\ref{def:reduced_frequency}, $\sum_{l\in\mathcal L_2(N)}|D_l(z_l)-A_l|\le x^{o(1)}M$.
\end{lemma}
\begin{proof}
For $(m,l)=1$, the congruence on the smooth variable is $n\equiv z_l/m\bmod l$. Its unit average uses the same $m$ since multiplication by $m$ permutes the units. Nonunits $m$ give neither term.
We have
\[
 D_l(z_l)=\frac{N}{l}\sum_{(m,l)=1}\xi_m
 \sum_{h\ne0}\Phi(m/M,hN/l)(\mathrm e_l(z_lh/m)-c_l(h)/\varphi(l)).
\]
The first step follows from Lemma~\ref{lem:poisson} in the smooth variable. The zero frequency cancels since $c_l(0)=\varphi(l)$ by Definition~\ref{def:projective_weight}. The estimates of Lemma~\ref{lem:transforms} hold here since $N>1$ and the other variables have the same coefficient bounds. They also hold for each fixed number of derivatives in the second argument of $\Phi$, since these insert powers of $-2\pi\mathrm i v$ on the same compact support. In particular $m\asymp M$ and $|\xi_m|\le x^{o(1)}$. For squarefree $l$ the local unit sums give $|c_l(h)|\le(h,l)$. For each $d\mid l$, summing $(1+|h|N/l)^{-2}$ over nonzero multiples of $d$ costs $O(l/(dN))$ by integral comparison. Summing with coefficient $d$ over these divisors bounds the absolute cost of the term with $c_l(h)$ by $x^{o(1)}M/\varphi(l)$. Sum over $l$ using the estimate for the sum of $1/\varphi(l)$ in the proof of Lemma~\ref{lem:unweighted_prime_discrepancy}. The other term in the formula is $A_l$.
\end{proof}

\begin{lemma}[Cancellation of common divisors]\label{lem:reduced_sizes}
For $1\le k\ll H_2$ with $H_2/k,M/k\gg1$, the scales $H_1=\max(1,H_2/k)$, $M_1=\max(1,M/k)$ satisfy Definition~\ref{def:projective_split} for large $x$.
\end{lemma}
\begin{proof}
In a nonempty group of Definition~\ref{def:reduced_groups}, $Q/4<UV\le X_*$ by Definition~\ref{def:range_large}. The inequalities $x^{1/4}<N\le x^{432/1000}$ follow from Definitions~\ref{def:reduced_box} and~\ref{def:sharp_boxes}. Thus $M/H_2\gg x^{1-\epsilon}/(UV)\ge x^{456/1000-\epsilon-o(1)}$. Since $Z_1\asymp H_2M/k^2\gg M/H_2$ and $V\le x^{142/1000}$ by Lemma~\ref{lem:reduced_choice}, this gives $Z_1\ge V$. Also $Z_1/(VU^2)\ll x^{1+\epsilon}/(N^2U)$. By Definition~\ref{def:reduced_choice}, $N^2 U\ge x^{\delta_1}l^2\sqrt v/2$ since $U>r/2$. Since $l>Q=x^{1/2+o(1)}$, the ratio is at most $x^{-\delta_1+\epsilon+o(1)}$. This proves $Z_1\le VU^2$.
\end{proof}

\begin{lemma}[Bound on a group]\label{lem:reduced_group}
For each group of Definition~\ref{def:reduced_groups} the sum of $|A_l|$ is at most $x^{o(1)}\sum_{H_2}N\sqrt{U Z_2 C_2}+O(x^{-2})$.
\end{lemma}
\begin{proof}
Split the signs of $h$ in Definition~\ref{def:reduced_frequency} and partition $|h|$ by Definition~\ref{def:partition_smooth}. The singleton at one can be represented by a fixed smooth bump supported in $(1/2,3/2)$ at scale one. For $H_2>4x^\epsilon H_0$, $|h|N/l>x^\epsilon$ wherever the dyadic weight is nonzero. Lemma~\ref{lem:transforms} with arbitrarily many integrations by parts makes the sum of the discarded terms $O(x^{-2})$, even after summing over $l,m$.

Fix the sign and a dyadic scale. Extract $N/(UV)$. For $s=m/M$, $y=l/(UV)$ and $w'=|h|/H_2$ the resulting weight is $y^{-1}\Phi(s,\pm H_2 w'/(H_0 y))$ times the smooth partition factor. Here $1\le y\le4$ and $s$ is in a fixed compact interval. All derivatives in $w'$ of the weight, its first derivatives in $s,y$ and its mixed derivative in $s,y$ are $O(\lambda)$ by rapid decay. The fundamental theorem of calculus in $s$ and $y$ expresses it by the value at the lower corner, two edge integrals and one double integral of these derivatives. In each integrand the only additional conditions are lower bounds on $s$ or $y$. The former restricts $\xi_m$ and the latter restricts the moduli. Thus it suffices to treat fixed smooth weights in $w'$, uniformly, since the integration intervals have bounded length.

Set $k:=(|h|,m)$. Terms with $(k,l)>1$ vanish and otherwise the common factor cancels in the phase. The remaining sum has the form of Definition~\ref{def:projective_sum} with coefficient $\xi_{km'}$ at $m'=m/k$ and with the sign incorporated in the unit. The residue on $v$ is fixed by coherence. The scales of Lemma~\ref{lem:reduced_sizes} require at most bounded dilations of the weights, since $k\ll H_2$ and $k\ll M$. In those scales $Z_1\ll Z_2/k^2$ and $\mathcal B_1\ll C_2$. In taking the sum of squares we may include all squarefree $vr$ in the group ranges, dropping the restrictions on moduli and extending the coherent choices.

Denote this contribution to the sum of absolute values at scale $H_2$ and divisor $k$, including the prefactor, by $A(H_2,k)$.
We have
\[
\begin{aligned}
 A(H_2,k)&\ll\frac{N}{UV}\sqrt{UV}(\sum_{v,r}|T_{v,r}|^2)^{1/2}\\
 &\le x^{o(1)}\frac{N}{UV}\sqrt{UV}(VU^2Z_1\mathcal B_1)^{1/2}\\
 &\le x^{o(1)}\frac{N}{UV}\sqrt{UV}(VU^2Z_2C_2/k^2)^{1/2}
 =x^{o(1)}N\sqrt{U Z_2 C_2}/k.
\end{aligned}
\]
The first step follows from Cauchy--Schwarz over $O(UV)$ moduli.
The second step follows from Theorem~\ref{thm:centers_cost}.
The third step follows from $Z_1\mathcal B_1\ll Z_2C_2/k^2$.
The last step follows from simple algebra.

The harmonic sum over $k\ll\min(H_2,M)$ is $O(\lambda)$ since the scales are polynomial in $x$. Summing over $H_2$ and restoring the truncation error gives $\sum_l |A_l|\le x^{o(1)}\sum_{H_2}N\sqrt{UZ_2 C_2}+O(x^{-2})$ in the group.
\end{proof}

\begin{theorem}[One smooth factor]\label{thm:reduced_smooth_factor}
For each box of Definition~\ref{def:reduced_box} and every coherent choice in Definition~\ref{def:reduced_discrepancy}, the sum of $|D_l(z_l)|$ over $\mathcal L_2(N)$ is at most $x^{1-1/4000+o(1)}$ uniformly.
\end{theorem}
\begin{proof}
Fix a nonempty group of Definition~\ref{def:reduced_groups}. Then $H_2\le4x^\epsilon UV/N$. Since $M=x/N$, Definition~\ref{def:reduced_frequency} gives $Z_2\le4x^\epsilon UVx/N^2$. Expand $N^2UZ_2C_2/x^2$ using the three terms of $C_2$. The constant term contributes at most $4x^\epsilon U^2V/x$. The second term contributes $N^2\sqrt V Z_2^2/(Ux^2)$, at most $16x^{2\epsilon}UV^{5/2}/N^2$. The third contributes $N^2\sqrt V Z_2H_2/x^2$, at most $16x^{2\epsilon}U^2V^{5/2}/(xN)$.

Fix a modulus $l=rv$ in this group. Definition~\ref{def:reduced_choice} gives $l^2/(vx)\le x^{-\delta_1}$ from the choice of $v$ and $lv^{3/2}/N^2\le x^{-\delta_1}$ from $l\in\mathcal L_2(N)$. By Lemma~\ref{lem:reduced_choice}, $v^{3/2}\le x^{213/1000}$. Thus $v^{3/2}/N<x^{-37/1000}$ since $N>x^{1/4}$. Multiplying the first estimate by this factor gives $l^2\sqrt v/(xN)\le x^{-\delta_1-37/1000}$.
We have
\[
\begin{aligned}
 \frac{N^2UZ_2 C_2}{x^2}
 &\ll x^{2\epsilon}(\frac{U^2V}{x}+\frac{UV^{5/2}}{N^2}+\frac{U^2V^{5/2}}{xN})\\
 &\le x^{2\epsilon}(\frac{l^2}{vx}+\frac{lv^{3/2}}{N^2}+\frac{l^2\sqrt v}{xN})
 \ll x^{2\epsilon-\delta_1}.
\end{aligned}
\]
The first step follows from adding the three bounds in the expansion of $C_2$.
The second step follows from $U\le r$, $V\le v$ and $l=rv$ for any modulus in the group.
The last step follows from adding the three component estimates.

Taking square roots gives $N\sqrt{UZ_2C_2}\ll x^{1+\epsilon-\delta_1/2}$. Lemma~\ref{lem:reduced_group} now bounds the sum of $|A_l|$ over the $O(\lambda^3)$ choices of scales by $x^{1+\epsilon-\delta_1/2+o(1)}$. Lemma~\ref{lem:reduced_discrepancy_error} contributes at most $x^{3/4+o(1)}$ since $M=x/N<x^{3/4}$. As $\epsilon>0$ is arbitrarily small and $\delta_1=1/2000$, we obtain $\sum_{l\in\mathcal L_2(N)}|D_l(z_l)|\le x^{1-1/4000+o(1)}$.
\end{proof}

\begin{definition}[List of classes]\label{def:reduced_list}
At site $i$ and $l=W_0q$ of Definition~\ref{def:progressions}, let $\mathcal Z_i(l)$ consist of all unit classes reducing to $c+h_i$ modulo $W_0$ and to one of the differences $h_i-h_j$, $j\in J_i$, at each $p\mid q$. Use only moduli of nonzero coefficients in Definition~\ref{def:large_signed}.
\end{definition}

\begin{lemma}[Full discrepancy on the lists]\label{lem:reduced_list}
Over the moduli in $\mathcal L_2(N)$ of Definition~\ref{def:reduced_list} the sum of $300^{\omega(l)}\max_{z\in\mathcal Z_i(l)}|D_l(z)|$ is at most $x^{1-1/4000+o(1)}$.
\end{lemma}
\begin{proof}
Use the averaging in Lemma~\ref{lem:pre_averaging}. By Lemma~\ref{lem:classes}, all allowed residues are units for large $x$. Choose a residue independently and uniformly from the distinct choices at each prime, keeping the one prescribed at primes of $W_0$. Complete the choices at all other primes by arbitrary units. This gives one coherent family. At each $l$ a maximizing residue is chosen with probability at least $33^{-\omega(l)}$. Thus the weighted maximum is at most $9900^{\omega(l)}$ times the expected absolute discrepancy. Since $9900^{\omega(l)}\le x^{o(1)}$ uniformly by Lemma~\ref{lem:ordinary}, sum over the moduli, apply Theorem~\ref{thm:reduced_smooth_factor} to each realization and take the expectation.
\end{proof}

\begin{definition}[Nonprincipal terms of smaller conductor]\label{def:reduced_low}
For a box of Definition~\ref{def:reduced_box} put $E_l':=\max_{(z,l)=1}|D_l(z)-\mathcal P_l(f_{\mathcal B};z)|$ using Definition~\ref{def:projected}. Here $D_l(z)$ uses the formula of Definition~\ref{def:reduced_discrepancy} at any unit.
\end{definition}

\begin{lemma}[Removing the smaller conductors]\label{lem:reduced_low}
We have $\sum_{l\in\mathcal L_2(N)}300^{\omega(l)}E_l'\ll x\lambda^{-1000}$ uniformly in the box.
\end{lemma}
\begin{proof}
By character orthogonality the difference in Definition~\ref{def:reduced_low} consists exactly of conductors $1<d\le Q$ dividing $l$. For $d\le x^{1/10}$ fix $m$ and sum the character on the unrestricted variable. With the primitive character modulo $d$ and the additional condition of coprimality to $l/d$, each initial sum is $O(d\tau(l))$ by inclusion and exclusion, since the primitive character sums to zero on a period. Partial summation against $\Psi(m/M,n/N)$ costs $O(\lambda)$ by the support and derivative calculation in Lemma~\ref{lem:transforms}. There are at most $d$ characters of conductor $d$ and $O(M)$ choices of $m$, with $|\xi_m|\le x^{o(1)}$. Hence the contribution at $l$ is at most $x^{o(1)} Mx^{1/5}/\varphi(l)$ by the divisor bound. Summing with the weights costs at most $x^{19/20+o(1)}$ since $M<x^{3/4}$.

For $x^{1/10}<d\le Q$, take the two pairs in Definition~\ref{def:four_scales}, independently of the choice of smooth variable. Lemma~\ref{lem:four_scales} applies to the box of $f_1$. The proof of Lemma~\ref{lem:extra_box} takes absolute values within the character sum and includes every conductor between $x^{68/1000}$ and $Q$. Its bound $O(x\lambda^{7-5H})$ on the unweighted sum therefore applies. For the individual bound keep the sum over each full conductor. Lemma~\ref{lem:project} and Lemma~\ref{lem:extra_unit} give the same $O(6^{\omega(l)}x\lambda^{1025}/l)$ as in Lemma~\ref{lem:extra_weight}, since each conductor still occurs at most once. Cauchy--Schwarz with the divisor weights as in that lemma gives $O(x\lambda^{-1000})$. Adding the smaller range proves the assertion.
\end{proof}

\begin{theorem}[Projection on the selected moduli]\label{thm:reduced_box}
For each box in Definition~\ref{def:reduced_box}, the sum of $300^{\omega(l)}\max_{z\in\mathcal Z_i(l)}|\mathcal P_l(f_{\mathcal B};z)|$ over the moduli in $\mathcal L_2(N)$ of Definition~\ref{def:reduced_list} is $O(x\lambda^{-1000})$.
\end{theorem}
\begin{proof}
At each unit the absolute value of the projection is at most $|D_l(z)|+E_l'$ by Definition~\ref{def:reduced_low}. Sum the two maxima with the given weights. Lemma~\ref{lem:reduced_list} bounds the first by $x^{1-1/4000+o(1)}=o(x\lambda^{-1000})$ and Lemma~\ref{lem:reduced_low} bounds the second by $O(x\lambda^{-1000})$.
\end{proof}

\subsection{A shorter signed sum for the prime score}

\begin{definition}[Short interval for a subset]\label{def:credit_list}
Use the lists of Definition~\ref{def:lists} with the pair outside the rectangles of Definition~\ref{def:rectangles}. Put $a_1:=2277/5$ and $b_2:=591/5$. Starting at total $L':=\gamma$, delete any entry at most $a_1+b_2-L'$, updating $L'$ to the sum of the remaining entries each time.
\end{definition}

\begin{lemma}[Terminal lists]\label{lem:credit_list}
At termination in Definition~\ref{def:credit_list} there is a subset with sum in $[L'-a_1,b_2]$.
\end{lemma}
\begin{proof}
Suppose there is no such subset. Then $L'>a_1$ by the empty subset. Both lists are nonempty since each has total at most $290$. Each remaining entry exceeds $a_1+b_2-544=148/5$. Any three therefore have sum above $444/5>544-a_1\ge L'-a_1$. By the supposition their sum exceeds $b_2$. Eight entries in one list would contain two disjoint triples and two more entries with total above $2b_2+296/5>290$. Thus the lengths $k_1,k_2$ are at most seven.

By Definition~\ref{def:root_cutoff} the first list sums to at most $m(y)+d_{k_1}'$ with the allowances of Definition~\ref{def:trim_count}. At length six use $U_6\le U_7$. The bound also holds when $m(y)=290$. The second list satisfies the corresponding bound with $y'$. As in Lemma~\ref{lem:good_divisor}, being outside the rectangles gives $m(y)+m(y')\le431$. Hence $L'\le431+d_{k_1}'+d_{k_2}'\le523$. Every remaining entry now exceeds $a_1+b_2-523=253/5$.

If $k_1+k_2\ge9$, the two smallest entries have sum at most $2L'/9\le1046/9<b_2$ by averaging. Their sum exceeds $506/5>544-a_1$, a contradiction. Thus $k_1+k_2\le8$. For $\min(k_1,k_2)=1,2,3,4$ the two allowances sum to at most $46,60,71,70$, respectively, since they are nondecreasing through length seven. Consequently $L'\le502$. Then $L'-a_1\le233/5<253/5$, so every entry must exceed $b_2$.

Three entries above $b_2$ cannot fit in one list since $3b_2>290$. If the lengths are both two, the total exceeds $4b_2>459$ but is at most $431+2d_2'=459$. Otherwise the total is at most $431+d_1'+d_2'=445<a_1$, again a contradiction.
\end{proof}

\begin{lemma}[Divisor of a retained modulus]\label{lem:credit_divisor}
At each nonzero coefficient of Definition~\ref{def:large_signed} with $l=W_0q>Q$, the divisor $v(l)$ of Definition~\ref{def:reduced_choice} satisfies $v(l)\le x^{591/5000}$ for large $x$.
\end{lemma}
\begin{proof}
Take a contributing pair and assign each prime of $q$ to one coordinate as in Lemma~\ref{lem:good_divisor}. This yields the two lists of Definition~\ref{def:credit_list} with $\gamma=1000\log q/\lambda$. Restore the deleted entries in reverse order, starting with Lemma~\ref{lem:credit_list}. When restoring $u$ to total $L'-u$, keep the subset if its sum reaches $L'-a_1$. Otherwise adjoin $u$. Its sum then reaches $L'-a_1$ and is below $L'-a_1+u\le b_2$ by the deletion rule. This proves the required extension directly, as in Lemma~\ref{lem:trim_step}.

The original lists now give a divisor $v'$ of $q$ between $q x^{-2277/5000}$ and $x^{591/5000}$. Thus $l^2/v'\le W_0^2 x^{4997/5000}$ by $q\le x^{544/1000}$. Since $4997/5000<1-\delta_1$ and $W_0=x^{o(1)}$ by Lemma~\ref{lem:mass}, this divisor qualifies in Definition~\ref{def:reduced_choice}. Minimality gives the claim.
\end{proof}

\begin{definition}[Restricted sum]\label{def:credit_short}
For each $t_0$ of Definition~\ref{def:large_signed} put $\widetilde T_x^{(t_0)}$ equal to $T_{20,x}^{(t_0)}$ with the following omissions in each box. First omit the moduli of $\mathcal L_2(N)$ from Definition~\ref{def:reduced_choice}, using the larger unrestricted scale $N$. Then omit those passing Definition~\ref{def:joint_divisor}.
\end{definition}

\begin{theorem}[Restriction on each smooth variable]\label{thm:credit_short}
For every tuple of Definition~\ref{def:shifts}, $T_{20,x}^{(t_0)}=\widetilde T_x^{(t_0)}+o(1)$ for all three choices. Each unrestricted scale of a remaining term is at most $x^{361/1000}$ and their product is at most $x^{361/500}$ for large $x$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:good_divisor} and the support argument of Theorem~\ref{thm:large_signed} give $l\in\mathcal L_1$ at each nonzero coefficient. If $N\le x^{1/4}$, then $x^{\delta_1}l v^{3/2}\ge x^{\delta_1}Q>x^{1/2}$ for large $x$, so there are no omissions in the first step. Otherwise Theorem~\ref{thm:reduced_box} applies. Indeed the classes lie in Definition~\ref{def:reduced_list} and the sum of absolute coefficients at a modulus is $O(300^{\omega(l)})$ by Lemma~\ref{lem:sharp_coefficient_bounds} with the restrictions of Definition~\ref{def:large_signed}. The absolute prefactor of Definition~\ref{def:projected} is $O(W_0\lambda^{33}/x)$ by Lemmas~\ref{lem:mass_full} and~\ref{lem:twenty_benchmarks}. The $34$ sites and $O(\lambda^4)$ boxes therefore cost $O(W_0\lambda^{-963})=o(1)$ since $W_0=\lambda^{o(1)}$ as in the proof of Lemma~\ref{lem:mass}.

The second omission uses Theorem~\ref{thm:joint_divisor} on the remaining subset in each box. This subset is common to all sites because the first test depends only on the modulus and the box. Thus Definition~\ref{def:permitted_part} and Lemma~\ref{lem:joint_end} apply with the same upper bounds as in the proof of Theorem~\ref{thm:twenty_frequency_bounds}. That proof gives $o(1)$ for the second omission even after the first. The two omitted sets are disjoint. Hence $T_{20,x}^{(t_0)}=\widetilde T_x^{(t_0)}+o(1)$ for each $t_0$ of Definition~\ref{def:credit_short}.

For a retained term, let $N$ be the larger unrestricted scale. By Lemma~\ref{lem:credit_divisor}, $v(l)\le x^{591/5000}$. The support gives $l\le W_0x^{544/1000}$. Thus $lv(l)^{3/2}\le W_0x^{7213/10000}$.
We have
\[
 N^2<x^{\delta_1}l v(l)^{3/2}
 \le W_0 x^{\delta_1+7213/10000}
 =W_0 x^{3609/5000}<x^{361/500}.
\]
The first step follows from $l\notin\mathcal L_2(N)$ in Definition~\ref{def:reduced_choice}.
The second step follows from the bound for $lv(l)^{3/2}$.
The third step follows from $\delta_1=1/2000$.
The last step follows from $W_0=x^{o(1)}$ by Lemma~\ref{lem:mass}.

Each scale is at most $N<x^{361/1000}$. Their product is at most $N^2<x^{361/500}$.
\end{proof}

\begin{definition}[Restricted frequency maximum]\label{def:restricted_frequency_maximum}
Define $\widetilde E_{t_0}(x)$ as in Definition~\ref{def:twenty_ranges} using only the moduli remaining in Definition~\ref{def:credit_short} before forming the groups and squaring. Put $\widetilde E(x):=\min_{t_0}\widetilde E_{t_0}(x)$.
\end{definition}

\begin{lemma}[Bound after both restrictions]\label{lem:restricted_frequency_bound}
For each threshold, $|\widetilde T_x^{(t_0)}|\le C W_0\lambda^{79/2}\sqrt{\widetilde E_{t_0}(x)}+o(1)$ for a fixed $C>0$, and the frequency range in Theorem~\ref{thm:twenty_frequency_bounds} still holds.
\end{lemma}
\begin{proof}
At the original pairing, form the groups of Definition~\ref{def:joint_group} on the subset specified by Definition~\ref{def:restricted_frequency_maximum}. Lemma~\ref{lem:joint_end} applies to this subset. The divisors of Lemmas~\ref{lem:narrow_size} and~\ref{lem:trim_choice} remain available for every modulus separately. Thus the lower and upper frequency bounds in the proof of Theorem~\ref{thm:twenty_frequency_bounds} hold on the new groups. Theorem~\ref{thm:parallel_rates} again bounds the omitted initial frequencies by $x^{-3\epsilon_0/8+o(1)}$ using the same $K_-$, as in Lemma~\ref{lem:strip}. The contribution of their square roots tends to zero after multiplication by $W_0\lambda^{79/2}$. Take the largest of the three constants.
\end{proof}

\begin{definition}[Remainder of the comparison]\label{def:credit_remainder}
Use Definitions~\ref{def:interval_masses_and_lengths}, \ref{def:price} and~\ref{def:partial} for Definition~\ref{def:large_polynomial} at $(\theta_*,u^*)$ of Definition~\ref{def:polynomial_parameters}. Put $R_x^+:=\|X-D\|_x^2+\sum_{k=1}^{40}v_k\|Y_k+B_k'\|_x^2$.
\end{definition}

\begin{definition}[Signed difference]\label{def:credit_loss}
For the margins of Definition~\ref{def:large_margins} and the restricted sums of Definition~\ref{def:credit_short} put
$\widetilde J_x:=\min_{t_0}(\widetilde T_x^{(t_0)}-m_{t_0}'/D_0)-R_x^+$.
\end{definition}

\begin{lemma}[Signed bound]\label{lem:credit_loss}
For some $C>0$, $P_{20,x}\ge1-\widetilde J_x-o(1)$ and $\widetilde J_x+R_x^+\le C W_0\lambda^{79/2}\sqrt{\widetilde E(x)}-312702398/D_0+o(1)$.
\end{lemma}
\begin{proof}
Retain the nonnegative squares in Lemma~\ref{lem:pre_signed}. For $P_{20,x}$ of Definition~\ref{def:simultaneous}, the positive terms of Lemma~\ref{lem:completion} are exactly $R_x^+$ in Definition~\ref{def:credit_remainder}. The subtracted squares cost at most $\sum_k v_k R_k+o(1)$ by Lemma~\ref{lem:residual_squares_bound}. Therefore the proof of Lemma~\ref{lem:simultaneous} gives $P_{20,x}\ge1+m_{t_0}'/D_0-T_{20,x}^{(t_0)}+R_x^+-o(1)$ at each threshold. The omitted root pairs and their costs occur only in $Q_x$, so they leave the retained squares unchanged. Apply Theorem~\ref{thm:credit_short} and take the largest of these three bounds. The maximum of the three absolute errors tends to zero. Definition~\ref{def:credit_loss} now gives $P_{20,x}\ge1-\widetilde J_x-o(1)$.

Choose $t_0$ attaining the minimum in Definition~\ref{def:restricted_frequency_maximum}. Its margin satisfies $m_{t_0}'\ge312702398$ by Definition~\ref{def:large_margins}.
We have
\[
\begin{aligned}
 \widetilde J_x+R_x^+
 &\le\widetilde T_x^{(t_0)}-m_{t_0}'/D_0\\
 &\le C W_0\lambda^{79/2}\sqrt{\widetilde E(x)}-m_{t_0}'/D_0+o(1)\\
 &\le C W_0\lambda^{79/2}\sqrt{\widetilde E(x)}-312702398/D_0+o(1).
\end{aligned}
\]
The first step follows from Definition~\ref{def:credit_loss}.
The second step follows from Lemma~\ref{lem:restricted_frequency_bound} at the chosen threshold.
The last step follows from the lower bound on $m_{t_0}'$ since $D_0>0$.
\end{proof}

\begin{theorem}[Score and sufficient estimates]\label{thm:large_polynomial_score}
For every fixed tuple of Definition~\ref{def:shifts}, the square of Definition~\ref{def:large_polynomial} satisfies the following bounds.

\textbf{(a)} We have $B_*^{(20)}>0$ and $P_*^{(20)}\ge1-\limsup_x\widetilde J_x$.

\textbf{(b)} If $\limsup_x(\widetilde T_x^{(214)}-R_x^+)\le1/1000$, then $P_*^{(20)}\ge1+540308938/D_0$ and $L_*^{(20)}/B_*^{(20)}<977666/10^6$.

\textbf{(c)} If $W_0^2\lambda^{79}\widetilde E(x)\to0$, then $P_*^{(20)}\ge1+312702398/D_0$ and $L_*^{(20)}/B_*^{(20)}<987074/10^6$.

Each hypothesis in (b) and (c) implies that infinitely many translates contain at least two primes.
\end{theorem}
\begin{proof}
\textbf{Proof of Part (a).} Theorem~\ref{thm:large_tests} gives $0<D_0B_*^{(20)}<24191428572$. Since $D_0=10^{12}$, the budget is positive. Taking the lower limit of the first inequality in Lemma~\ref{lem:credit_loss} gives $P_*^{(20)}\ge1-\limsup_x\widetilde J_x$ by Definition~\ref{def:simultaneous}.

\textbf{Proof of Part (b).} Definition~\ref{def:large_margins} gives $m_{214}'=1540308938$. Evaluating the minimum of Definition~\ref{def:credit_loss} at $214$ gives $\widetilde J_x\le\widetilde T_x^{(214)}-R_x^+-1540308938/D_0$. The hypothesis therefore gives $\limsup_x\widetilde J_x\le-540308938/D_0$. By Part (a), $P_*^{(20)}\ge1+540308938/D_0$.
We have
\[
 \frac{L_*^{(20)}}{B_*^{(20)}}
 =1-\frac{P_*^{(20)}-1}{B_*^{(20)}}
 \le1-\frac{540308938}{D_0B_*^{(20)}}
 <1-\frac{540308938}{24191428572}
 \le\frac{977666}{10^6}.
\]
The first step follows from Definition~\ref{def:budget}.
The second step follows from the score bound since $B_*^{(20)}>0$.
The third step follows from the upper bound on $D_0B_*^{(20)}$ since $540308938>0$.
The last step follows from $10^6\cdot540308938-22334\cdot24191428572=17572272952>0$.

Since $P_*^{(20)}>1$, Definition~\ref{def:score} gives $P_{20,x}>1$ for all sufficiently large $x$. If every translate with positive weight contained at most one prime, its contribution to the numerator would be at most its contribution to the denominator, as in Theorem~\ref{thm:sufficient}. Hence some translate contains at least two primes. By the support of $g$ in Definition~\ref{def:average}, its initial integer lies in $(x,2x)$. Taking $x$ through powers of two gives disjoint intervals and hence infinitely many such translates.

\textbf{Proof of Part (c).} The inequalities $v_k\ge0$ follow from the monotonicity of $u_k^*$ in Table~\ref{tab:interval_coefficients} and Definition~\ref{def:price}. Thus $R_x^+\ge0$ by Definition~\ref{def:credit_remainder}. The hypothesis gives $W_0\lambda^{79/2}\sqrt{\widetilde E(x)}\to0$. The second inequality of Lemma~\ref{lem:credit_loss} yields $\limsup_x\widetilde J_x\le-312702398/D_0$. Part (a) now gives $P_*^{(20)}\ge1+312702398/D_0$.

The budget is unchanged. Substituting $312702398$ for $540308938$ in the comparison of Part (b) gives $L_*^{(20)}/B_*^{(20)}<1-312702398/24191428572$. Since $10^6\cdot312702398-12926\cdot24191428572=3992278328>0$, this gives $L_*^{(20)}/B_*^{(20)}<987074/10^6$. Again $P_*^{(20)}>1$ gives infinitely many translates containing at least two primes.
\end{proof}

\begin{lemma}[Degree-$20$ ratio]\label{lem:blend_ratio}
For every fixed admissible $34$-tuple and $2431/2000\le\sigma\le1215500413/10^9$, we have $B_\sigma^{(20)}=\sigma-1>0$ and $L_\sigma^{(20)}/B_\sigma^{(20)}<2.645324944$.
\end{lemma}
\begin{proof}
For the mixture in Definition~\ref{def:twenty_blend}, Lemma~\ref{lem:twenty_mass} and Definition~\ref{def:budget} give $B_\sigma^{(20)}=\sigma-1>0$. Set $y:=2431/2000$ and take $p:=894365960969$ from the last row of Table~\ref{tab:twenty_budget_bounds}. With $D_0=10^{12}$ as in Definition~\ref{def:twenty_integrals}, put $u:=802573101558D_0$ and $v:=579188794727p$. Then $T_{20}(y)p/D_0=v/u$ by Definition~\ref{def:twenty_end}.
We have
\[
\frac{L_\sigma^{(20)}}{B_\sigma^{(20)}}
\le R_{20,p}(y)
=\frac{2431u-2000v}{431u}
<\frac{2645324944}{10^9}.
\]
The first step follows from Lemma~\ref{lem:twenty_end} since $1<y\le\sigma\le1215500413/10^9<152/125$.
The second step follows from substituting $y$ and $v/u$ in Definition~\ref{def:twenty_end} and multiplying numerator and denominator by $2000u$.
The last step follows from $431u>0$ and $2645324944\cdot431u-10^9(2431u-2000v)=36391037667038000000000000>0$.
\end{proof}

\subsection{The comparison of two profiles}

\begin{definition}[Physical lengths]\label{def:pair_length}
For Definition~\ref{def:shifts} take $e=1$ in Definition~\ref{def:scale}. In the two-profile comparison write $t(a):=\log a/\lambda$, $b_0:=b/s$, $\eta:=.15$, $\epsilon:=10^{-9}$, $X:=.262485$ and $Y:=.2852$. Use $u_i:=t(r_i)$ and $v:=\sum u_i$ on the positions under consideration. Let $\mu_{\rm M}$ be the M\"obius function.
\end{definition}

\begin{definition}[Small prime factors]\label{def:pair_small_prime_factors}
Let $\rho(t):=1$ on $[0,1]$ and extend continuously by $t\rho'(t)=-\rho(t-1)$ for $t>1$. For $0<a\le\eta$ give $u\in[0,Y]$ and the unordered list $z_1,\ldots,z_j\ge a$ the measure $\rho((u-\sum z_l)/a)\d u\prod_l(\d z_l/z_l)/j!$ on $\sum z_l\le u$.
\end{definition}

\begin{definition}[One-coordinate measure]\label{def:pair_tau}
Use $\tau$ for Definition~\ref{def:pair_small_prime_factors} with $a=\epsilon$ restricted to $z_l\le\eta$ for all $l$. Use product measure. Put $\mu(u):=1-\log\max(1,u/\eta)$. Write $T_i$ for integration in coordinate $i$ against $\tau$ and $T$ for the column of the $34$ resulting functions with the sum inner product.
\end{definition}

\begin{lemma}[Marginal density]\label{lem:pair_density}
In Definition~\ref{def:pair_tau} the density of $u$ is $\mu(u)$. Forgetting factors below $a\in[\epsilon,\eta]$ gives the same law at cutoff $a$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:pair_small_prime_factors} and the large factor law of Lemma~\ref{lem:pre_large_factor_law} at the two cutoffs. With harmonic weights $\mu_{\rm M}^2(r)/(b_0\varphi(r))$, the unrestricted marginal is $\d u$ by the same lemma. Forgetting factors below $a$ before taking the limit yields the second assertion since the boundary at $a$ has measure zero. As $Y<2\eta$, at most one factor can exceed $\eta$. Marking that factor in the unrestricted law cancels one factorial and leaves unrestricted density one at the remaining length. The removed density at $u>\eta$ is therefore $\int_\eta^u\d z/z$. This gives the asserted marginal. In particular $0\le\rho\le1$ by the empty list probability before restriction.
\end{proof}

\begin{definition}[Tests on the factors]\label{def:pair_test}
On a list of retained positions put $A(y):=\sum_{z_l\ge y}z_l$ over their factors. For $v>.21476$ require $A(.057)\le.1997$ and $A(y)+1.5y\le\max(v,.23977,.21479+y)$ for $\epsilon\le y<.057$. For $v>.23977$ require also $A(.057)\le.1869$.
\end{definition}

\begin{definition}[Two length functions]\label{def:pair_profile}
Let $F,U$ be bounded real functions of $34$ lengths with null sets of discontinuities, zero above total lengths $Y,X$, respectively. Put $R_1:=F-U$. Let $\Omega$ be failure of Definition~\ref{def:pair_test} on the full set or after omitting one position. Write $f:=F\ind_\Omega$, $u:=U\ind_\Omega$.
\end{definition}

\begin{definition}[Retained intervals]\label{def:pair_interval}
For $0\le j\le909$ set $e_j:=\min(Y,X+.000025j)$. For $j\ge1$ set $E_j:=(e_{j-1},e_j]$, $S_j:=(2X-e_j,2X-e_{j-1}]$. For $i\le k$ use $\rho_k,C_{kS_i},C_{kE_i}$ of Definitions~\ref{def:pre_mesh} and~\ref{def:pre_short_entries}.
\end{definition}

\begin{definition}[Interval coefficients]\label{def:pair_price}
For $i\le k$ put $a_{ki}:=(1-\rho_k)(C_{kS_i}-1)/(C_{kS_i}-\rho_k)$, $c_{ki}:=1/(C_{kE_i}-\rho_k)$. Round the former up and the latter down to multiples of $10^{-16}$. For $x_k>0$ set $\alpha|_{S_i}:=\sum_{k\ge i}x_ka_{ki}$, $\gamma|_{E_i}:=1/\sum_{k\ge i}x_kc_{ki}$, each zero elsewhere.
\end{definition}

\begin{definition}[Prime form]\label{def:pair_prime}
For Definition~\ref{def:pair_profile} and the coefficients of Definition~\ref{def:pair_price} acting on retained total length, put $\mathcal J(F,U):=\|TF\|^2-\|TR_1\|^2-\|\sqrt{\alpha}\,TU\|^2-\|\sqrt{\gamma}\,TF\|^2$. Write $\mathcal J_r:=\mathcal J(F-f,U-u)$.
\end{definition}

\begin{definition}[Two additional positions]\label{def:pair_additional_shifts}
Choose two new distinct shifts above the original ones congruent to $h_1$ modulo $\prod_{p\le36}p$. Take $0<2d<\epsilon$ and a smooth function $\psi_d$ supported in $(0,d)$ of squared integral one. Multiply each function of the original positions by $\psi_d(u_{35})\psi_d(u_{36})$.
\end{definition}

\begin{definition}[Divisor sums for the enlarged tuple]\label{def:pair_enlarged_divisor_sum}
Write $L_d(V)$ for Definition~\ref{def:divisor_sum} on the $36$ positions of Definition~\ref{def:pair_additional_shifts}, with $b_0$ replacing $b$, the indicated extension of $V$ and no root prime above $x^\eta$. Use $\langle Z\rangle:=b_0^{36}(W_0/x)\sum Z(n)$ over $x\le n<2x$ in a class avoiding all $36$ shifts modulo $W_0$.
\end{definition}

\begin{definition}[Support margins]\label{def:pair_margins}
First take smooth $F,U$ supported strictly below $Y,X$ with both margins greater than $2d$. In testing for $\Omega_d$, apply Definition~\ref{def:pair_test} with $v+2d$ in the two thresholds only. Set $F_d:=F\ind_{\Omega_d^c}$, $U_d:=U\ind_{\Omega_d^c}$ and $H_d:=2L_d(F_d)L_d(U_d)-L_d(U_d)^2$.
\end{definition}

\begin{definition}[Columns at a prime]\label{def:pair_prime_columns}
For $V=F_d,U_d$ restrict $L_d(V)$ to roots with total outside position $i$ in $l$, where $l=[0,.23977],S_j$ or $E_j$. Use the column over $1\le i\le36$ of these sums multiplied by $\pi_i$, extending Definition~\ref{def:shifts}. Pair columns by summing Definition~\ref{def:pair_enlarged_divisor_sum} over $i$.
\end{definition}

\begin{definition}[Normalized form]\label{def:pair_normalized_columns}
At fixed $d$ take any common limit of the Gram entries in Definition~\ref{def:pair_prime_columns}. Divide each column by the norm of its $36$ erased functions restricted to $l$, using Definition~\ref{def:pair_tau} in all positions. Replace each null column by an orthogonal unit vector.
\end{definition}

\begin{definition}[Principal blocks]\label{def:pair_blocks}
In Definition~\ref{def:pair_normalized_columns} take $U_d$ on $S_i$, then $F_d$ on $E_i$, $1\le i\le k$. Write $H_k$ for this Gram matrix, $M_k$ for its upper right block, $M:=M_{909}$, and $C_k$ for the diagonal with entries $C_{kS_i},C_{kE_i}$ in that order.
\end{definition}

\begin{lemma}[The interval forms]\label{lem:pair_interval_forms}
In Definition~\ref{def:pair_blocks}, $\rho_k I\le H_k\le C_k$ for every $k$. The short block is the identity and $M_k$ is upper triangular.
\end{lemma}
\begin{proof}
Use the support margins of Definition~\ref{def:pair_margins}. The extended tuple omits a class at every prime by Definition~\ref{def:pair_additional_shifts} for $p\le36$ and by cardinality for larger primes. Use the scale $s'=37/125$ of Definition~\ref{def:pre_lengths}. Each rescaled root coordinate is $u_i/s'$. Multiplication of the rescaled divisor sum by $(s')^{36}$ gives exactly $L_d$ since the normalizing constant is $s'b_0$. Both new coordinates are below $d<\epsilon$, so neither has a recorded factor. If one of the original positions is erased, the retained length increases by less than $2d$ from the tested one. Erasing either new position leaves the tested full list with an increase below $d$. In each case the right side of the test can only increase. This verifies both the ordered list test and the stronger conditions for the short and exterior intervals in Definition~\ref{def:pre_retained}. The support margins give the two required bounds on total length.

Use the $35$-variable functions obtained after the first multiplication in Definition~\ref{def:pair_additional_shifts}, then their extension in the last coordinate. The prime square bound in Lemma~\ref{lem:pre_prime_square} gives bounded Gram entries by Cauchy's inequality. Hence common subsequential limits exist. The comparisons on the reflected intervals use only boundedness, the support tests and null boundaries for the restricted columns. The tests here have null boundary since it suffices to check the jumps and the limit at $.057$ in each fixed list size. In particular the comparison of linear combinations applies to $U_d+tF_d$ for fixed $t>0$, with exterior columns divided by $t$ before $t$ tends to zero. Lemma~\ref{lem:pre_gram} gives both form bounds after division as in Definition~\ref{def:pair_normalized_columns}. For two permitted lists with endpoint sum at most $2X$, Lemma~\ref{lem:pre_pair_primes} gives prime distribution on their moduli. For retained intervals whose upper endpoints sum to at most $2X$, the pairing below the distribution level in Lemma~\ref{lem:pre_below_distribution_level} gives the harmonic integral, zero for disjoint intervals. The short block is the identity on normalization by the marginal norms. For $i>j$ the mixed entry vanishes since the upper endpoints of $S_i,E_j$ sum to at most $2X$. A null column has zero prime norm by the square bound. Its replacement preserves both inequalities since $\rho_k<1<C_{kl}$.

For the reflected intervals, Lemma~\ref{lem:hybrid_smooth} gives the smooth sum in Lemma~\ref{lem:pre_smooth_sum}. When the two conductor factors are coprime, split the primitive character into its two components. Lemma~\ref{lem:hybrid_fixed} then gives the $fD^2T+L$ bound of Lemma~\ref{lem:pre_fixed_conductor} up to $x^{o(1)}$, absorbed by the arbitrary positive power in the distribution estimate. These uses require only polynomial ranges of the scales. The interval estimates hold before a profile in dimension $35$ is chosen.
\end{proof}

\begin{lemma}[Mixed contribution]\label{lem:pair_mixed}
For the normalized mixed block $M$ of Lemma~\ref{lem:pair_interval_forms} and real columns $p,q$ one has $2p^\top Mq\ge-\sum_i\alpha(S_i)p_i^2-\sum_j\gamma(E_j)q_j^2$.
\end{lemma}
\begin{proof}
On the first $k$ intervals of each type let $M_k$ and $N_k$ be the mixed and exterior blocks. Before rounding, completing squares against the identity short block gives
$M_k^\top M_k/(1-\rho_k)\le N_k-\rho_k I$ and
$M_k^\top\operatorname{diag}(1/(C_{kS_i}-1))M_k\le\operatorname{diag}(C_{kE_j})-N_k$.
Adding gives $M_k^\top\operatorname{diag}(1/a_{ki})M_k\le\operatorname{diag}(1/c_{kj})$. Both roundings preserve this inequality. The matrix with entries $M_{ij}\sqrt{c_{kj}/a_{ki}}$ on this block is a contraction. Apply its transpose to $(\sqrt{a_{ki}}p_i)_{i\le k}$. With $z:=M^\top p$, triangularity gives $\sum_{j\le k}c_{kj}z_j^2\le\sum_{i\le k}a_{ki}p_i^2$. Multiply by $x_k$ and sum over $k$.
We have
\[
 2p^\top Mq
 \ge-\sum_j(z_j^2/\gamma(E_j)+\gamma(E_j)q_j^2)
 \ge-\sum_i\alpha(S_i)p_i^2-\sum_j\gamma(E_j)q_j^2.
\]
The first step follows from the nonnegativity of $(z_j/\sqrt{\gamma(E_j)}+\sqrt{\gamma(E_j)}q_j)^2$.
The last step follows from the summed inequality and Definition~\ref{def:pair_price}. This is the mixed comparison of Lemma~\ref{lem:pre_mixed_block} with outward rounding.
\end{proof}

\begin{lemma}[Prime lower bound]\label{lem:pair_lower}
For Definition~\ref{def:pair_margins}, $\liminf_{d\downarrow0}\liminf_{x\to\infty}\sum_{i\in K}\langle\pi_i H_d\rangle\ge\mathcal J_r$.
\end{lemma}
\begin{proof}
On $\pi_i=1$ each $p\mid r_i$ is smaller than $n+h_i$ and contributes $1/(p-1)$ in Definition~\ref{def:pair_prime_columns}. Split the retained total at the intervals of Definition~\ref{def:pair_interval} and $[0,.23977]$. The individual prime squares are bounded by the prime square estimate of Lemma~\ref{lem:pre_prime_square}, so take any common subsequential limit. First include all $36$ positions. With the normalization of Lemma~\ref{lem:pair_interval_forms}, products below the level $2X$ give the harmonic pairings of the erased profiles. Distinct intervals contribute zero to these pairings. The $U_d$ column has no exterior part. Thus the short and initial terms contribute $2(TF_d,TU_d)-\|TU_d\|^2$ with the two new positions included and the erasures taken on the extended profiles. The remaining terms are twice the mixed pairing. Apply Lemma~\ref{lem:pair_mixed} with the column norms of $U_d,F_d$ in that order.

For either added position use $H_d\le L_d(F_d)^2$. The upper bound for its contribution is $5d\|F\|^2$ by the same one-position estimate, since $(\int\psi_d)^2\le d$. For each original erasure the two squared factors integrate to one. Their lengths move the retained total by at most $2d$. All interval boundaries and the boundaries of the list tests are null by Lemma~\ref{lem:pair_density} and the list law. Dominated convergence gives the claimed bound by Definition~\ref{def:pair_prime}.
\end{proof}

\begin{definition}[Auxiliary divisors]\label{def:pair_probe}
Take $h:=1/2500$. In order, let $b_l/h$ be $32$, $65$, $112$, $192$, $227$ and $367$. For $i\in K$ and $1\le l\le6$ put $P_{il}:=\sum_{a\mid n+h_i,(a,W_0)=1}\mu_{\rm M}(a)(1-t(a)/b_l)_+$. Use $z_+:=\max(z,0)$ and $\mu_{\rm M}$ as in Definition~\ref{def:pair_length}.
\end{definition}

\begin{definition}[Columns]\label{def:pair_columns}
For a real $2$ by $6$ matrix $C$ put $\Pi:=(1,(C\sum_i(P_{il})_{l=1}^6)^\top)^\top$, summing over $K$. Write $z:=(F,R_1)^\top$, $q:=(f,f-u)^\top$ and $q_d:=z\ind_{\Omega_d}$. Apply $L_d$ componentwise. Put $Z:=L_d(z)\otimes\Pi$ and $\Lambda:=I_2\otimes(1,0,0)$.
\end{definition}

\begin{definition}[Quadratic form]\label{def:pair_quadratic_form}
Take symmetric matrices $Q,D$ of orders six and two, respectively, a real $2$ by $2$ matrix $A$ and a skew-symmetric matrix $V$ of order three. Put $J:=\operatorname{diag}(1,-1)$ and let $V_*$ have block rows $(0,V)$ and $(-V,0)$. Put $w_d:=Z^\top QZ+2(\Lambda Z)^\top A L_d(q_d)+L_d(q_d)^\top D L_d(q_d)$.
\end{definition}

\begin{definition}[Positivity]\label{def:pair_positive_definiteness}
For $l=0,1$ let $B_l$ have block rows $(Q-l(V_*+\Lambda^\top J\Lambda),\Lambda^\top(A+lJ))$ and $((A+lJ)^\top\Lambda,D-lJ)$. Require $B_0,B_1$ positive definite.
\end{definition}

\begin{lemma}[Majorization]\label{lem:pair_majorization}
Under Definition~\ref{def:pair_positive_definiteness} one has $w_d\ge0$ and $w_d\ge H_d$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:pair_columns}, $Z^\top V_* Z=0$ since $\Pi^\top V\Pi=0$. The two entries of $\Lambda Z-L_d(q_d)$ are $L_d(F_d)$ and $L_d(F_d-U_d)$. Thus evaluation of $B_l$ on the column with blocks $Z,L_d(q_d)$ gives $w_d-lH_d$. Apply the matrix conditions at both values of $l$, as in the pointwise majorant of Lemma~\ref{lem:pre_pointwise}.
\end{proof}

\begin{definition}[Local pairings]\label{def:pair_local_pairings}
Use $K_0,K_b,K_{bc}$ on $[0,Y]^2$ for zero, one and two auxiliary factors at a position, respectively. Take the measures of Definition~\ref{def:pre_kernels} and Lemmas~\ref{lem:pre_one_factor} and~\ref{lem:pre_two_factors} with cutoff $\eta$ and lengths from Definition~\ref{def:pair_probe}. In particular $K_0(\d x,\d y):=\mu(x)\d x\,\delta_x(\d y)$.
\end{definition}

\begin{definition}[Ordinary and erased masses]\label{def:pair_masses}
Let $D_*$ pair $z\otimes\Pi$ with itself against $Q$ using products of Definition~\ref{def:pair_local_pairings} after expansion. For $E_*$ sum the corresponding pairings of $T_i z$ over $i\in K$, replacing $P_{il}$ by $1$ at the erased position and using only the other $33$ positions in the products.
\end{definition}

\begin{definition}[Full masses]\label{def:pair_full}
For real columns of functions write $(v,Mw)$ for integration of $v^\top Mw$, summing over erasures when present. Put $\mathcal D:=D_*+(q,(D+A+A^\top)q)$ and $\mathcal N:=E_*+2(Tz,A Tq)+(Tq,D Tq)$. For positive $\mathcal D$ use the benchmark $G:=\mathcal N/\mathcal D$ in Definition~\ref{def:budget}.
\end{definition}

\begin{lemma}[Ordinary limit]\label{lem:pair_ordinary}
For smooth data with the corresponding local pairings, $\langle w_d\rangle$ tends to $\mathcal D$ as $x\to\infty$ then $d\downarrow0$.
\end{lemma}
\begin{proof}
First use smooth functions equal to one at zero in place of the triangular cutoffs, supported below $\eta$ and converging as in the smooth approximation of Lemma~\ref{lem:pre_operators}. Use the corresponding local pairings. At fixed $d$, expansion into residue classes gives the independent prime residue mean up to $o(1)$. Indeed each root tuple has product at most $x^Y$, each auxiliary divisor is at most $x^\eta$, the assignments and absolute expansion per product cost $x^{o(1)}$, and $2Y+2\eta<1$. The same estimate holds on each fixed subinterval, with main term multiplied by its relative length.

For $Z^\top QZ$ apply the one-coordinate product formula of Lemma~\ref{lem:pre_product_form}. It uses one factor for each position, so the unmarked extra positions contribute $(\int\psi_d^2)^2=1$. For the remaining products only roots occur. Orthogonality leaves equal roots and hence the harmonic integral, by the ordinary normalization in Lemma~\ref{lem:pre_normalization}. In that integral $q_d$ is $z$ times an indicator. Thus the two terms besides $D_*$ give $(q_d,(D+A+A^\top)q_d)$. Dominated convergence proves the assertion. The calculation also gives $D_*$ for the triangular cutoffs in the limit of smooth approximation.
\end{proof}

\begin{lemma}[Erasure in the benchmark]\label{lem:pair_erase}
Summing the erased pairings gives $\mathcal N$. On an unrestricted square the rule gives $G$ of Definition~\ref{def:budget}.
\end{lemma}
\begin{proof}
In the prime column at position $i$ the only auxiliary divisor there is one. The erased root is integrated with its harmonic measure, independently in the two factors. The sum of errors from a common prime above $w$ in an erased and a retained root tends to zero by the coprimality estimate in Lemma~\ref{lem:pre_normalization}. The erased functions therefore use $T_i$ by Lemma~\ref{lem:pair_density}. Pairing the first term gives $E_*$ by Definition~\ref{def:pair_masses}. The other two terms give $2(Tz,A Tq)$ and $(Tq,D Tq)$ by bilinearity. This computes the benchmark before applying the prime interval inequalities.

For a single square in Definition~\ref{def:weight} with unrestricted root primes the physical coordinate is $s$ times the coordinate of Definition~\ref{def:roots}. The ordinary integral acquires $s^{34}$ and the erased one $s^{33}s^2$. Cancelling gives $sJ(F_a,1)/I(F_a)$. Linearity of both masses also gives the average of benchmarks weighted by ordinary mass for a sum of squares.
\end{proof}

\begin{lemma}[Approximation]\label{lem:pair_continuity}
For Definition~\ref{def:pair_profile}, $\mathcal D,\mathcal N,\mathcal J_r$ are limits of the corresponding quantities with strict support margins and smooth length and auxiliary functions.
\end{lemma}
\begin{proof}
Truncate inside each simplex, then convolve with smooth approximate identities. Average the triangular functions over lengths increasing to $b_l$ from below. The one-coordinate bounds of Lemma~\ref{lem:pre_operators} are $1$ for one triangular factor and $3/2$ for two before subtracting translations. The subtractions have bounded total weight $\log(Y/\eta)$ and translations are contractions. Apply these bounds in each position of the finite expansions, first to products and then by density. The same argument applies in $33$ positions. Erasure is bounded by Cauchy's inequality and Lemma~\ref{lem:pair_density}. Multiplication by the test indicators is contractive, and all the interval coefficients are fixed and finite. This gives convergence of the three quantities, including the two cross terms in Definition~\ref{def:pair_full}.
\end{proof}

\begin{definition}[Weight in the smooth average]\label{def:pair_weight}
For $0<\delta<1/4$ take $g$ in Definition~\ref{def:average} positive on $[1+\delta,2-\delta]$. On that interval in $n/x$ set $W(n):=b_0^{36}w_d(n)\lambda/(g(n/x)\log n)$ and set $W(n):=0$ elsewhere. Use the ratio of the erased and ordinary masses of this weight as in Definition~\ref{def:pair_full}.
\end{definition}

\begin{lemma}[Realization of the three bounds]\label{lem:pair_weight_realization}
If Definition~\ref{def:pair_positive_definiteness} holds and $\mathcal D,\mathcal J_r>0$, then for every $\xi>0$ one can take $W$ of Definition~\ref{def:pair_weight} with $|G-\mathcal N/\mathcal D|<\xi$ and $P>\mathcal J_r/\mathcal D-\xi$.
\end{lemma}
\begin{proof}
First use Lemma~\ref{lem:pair_continuity} with the required accuracy. For the smooth data choose $d$ small in Lemmas~\ref{lem:pair_lower} and~\ref{lem:pair_ordinary}. The two extra factors integrate to one in the erased pairings as well. By Lemma~\ref{lem:pair_erase} and convergence of the indicators, their sum tends to $\mathcal N$ as $d\downarrow0$. Shrinking the interval multiplies both ordinary masses by $1-2\delta$, and the factors in Definition~\ref{def:average} cancel on the remaining interval.

By Lemma~\ref{lem:pair_majorization} it suffices to count primes against $H_d$ on the remaining interval. On the two deleted intervals use $H_d\le L_d(F_d)^2$. For one prime position the prime square estimate in Lemma~\ref{lem:pre_prime_square} bounds the upper limit on the deleted intervals by $10\delta$ times the squared norm of the corresponding erased function. Indeed the auxiliary square of length $.2$ is one on primes, its ordinary factor is $1/.2$, and $2(Y+.2)<1$ permits the same residue count on intervals of total length $2\delta x$. Thus the deleted contribution has upper limit $O(\delta)$ for fixed smooth data and $d$. Choose $\delta$ small. The limiting ordinary mass stays positive. Division and Definition~\ref{def:score} give both claims, since the approximations can be made arbitrarily close in the indicated order.
\end{proof}

\begin{definition}[Grid]\label{def:pair_grid}
Use $h$ of Definition~\ref{def:pair_probe}, $N:=713$ and $[t]:=10^{-10}\lfloor10^{10}t+1/2\rfloor$. Cell $j$ is $[jh,(j+1)h)$, $0\le j<N$. In calculations on cells, lengths in cell units are physical lengths divided by $h$. Continue arrays by zero.
\end{definition}

\begin{definition}[Angular factors]\label{def:pair_angular}
For $1\le l\le10$ take $(a_l,p_l,c_l)$ from Table~\ref{tab:pair_controls}. For $t$ in cell $j$ set $g_l(t):=g_{lj}:=[\sqrt{a_l}(1+a_l(j+1/2)h)^{-p_l}+c_l]$ as in Definition~\ref{def:pair_grid}. Use these ten functions for both profiles.
\end{definition}

\begin{definition}[Radial values]\label{def:pair_radial}
For $W=F,U$ take $r=Y,X$, respectively. Interpolate the heights of Tables~\ref{tab:pair_f_heights_1_to_5}, \ref{tab:pair_f_heights_6_to_10}, \ref{tab:pair_u_heights_1_to_5} and~\ref{tab:pair_u_heights_6_to_10} linearly at knots $[.065+(r-.065)(1-(1-i/31)^{27/20})]$, $0\le i\le31$, with zero extension. Write $H_{W,l,j}$ for the rounded midpoint value on cell $j$ if $(j+1)h\le r$, and zero otherwise.
\end{definition}

\begin{definition}[Trial functions]\label{def:pair_trial}
In Definition~\ref{def:pair_profile} take $W:=\sum_{l=1}^{10}H_{W,l,j}\prod_{i\in K}g_l(u_i)$ for $W=F,U$ when the total is in cell $j$, and zero outside the grid. Use $H_{R_1}:=H_F-H_U$. Take $x_k$ in Definition~\ref{def:pair_price} from Table~\ref{tab:pair_controls}.
\end{definition}

\begin{definition}[Numerical matrices]\label{def:pair_matrices}
Use the matrices $C,Q,V,A,D$ of Table~\ref{tab:pair_matrices} in Definitions~\ref{def:pair_columns} and~\ref{def:pair_quadratic_form}. All decimal entries in the comparison are exact. Use the data of Definitions~\ref{def:pair_angular}--\ref{def:pair_trial} in the rest of Section~3.
\end{definition}

\begin{table}[htbp]
\centering
\caption{Angular parameters and interval weights. Each $x_k$ applies from the previous endpoint plus one to the indicated endpoint $k$, starting at one. Read the two pairs of weight columns from top to bottom, left pair first.}\label{tab:pair_controls}
\begin{tabular}{rrrrrrrr}
\toprule
$l$ & $a_l$ & $p_l$ & $100c_l$ & $k$ & $10^6x_k$ & $k$ & $10^6x_k$ \\
\midrule
$1$ & $340$ & $1$ & $10$ & $87$ & $1361779$ & $540$ & $31184$ \\
$2$ & $490$ & $1$ & $50$ & $88$ & $24297671$ & $580$ & $23118$ \\
$3$ & $720$ & $1$ & $70$ & $129$ & $4$ & $620$ & $17919$ \\
$4$ & $690$ & $1$ & $0$ & $130$ & $12537419$ & $660$ & $14785$ \\
$5$ & $800$ & $1$ & $-12$ & $219$ & $5306401$ & $700$ & $11804$ \\
$6$ & $900$ & $1$ & $150$ & $220$ & $11459055$ & $740$ & $9731$ \\
$7$ & $600$ & $9/10$ & $30$ & $260$ & $1334989$ & $780$ & $8118$ \\
$8$ & $900$ & $17/20$ & $50$ & $300$ & $1596870$ & $820$ & $7085$ \\
$9$ & $365$ & $19/20$ & $65$ & $340$ & $399724$ & $860$ & $6204$ \\
$10$ & $560$ & $11/10$ & $60$ & $380$ & $181380$ & $900$ & $5756$ \\
 &  &  &  & $420$ & $104385$ & $908$ & $5668$ \\
 &  &  &  & $460$ & $65981$ & $909$ & $5000$ \\
 &  &  &  & $500$ & $43969$ &  &  \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering
\caption{Matrix entries times $10^{10}$ in row order. Use the upper triangles of $Q,D$ and the strict upper triangle of $V$. The index $j$ refers to the first entry of the row in this order.}\label{tab:pair_matrices}
\begin{tabular}{rrrrrr}
\toprule
 & $j$ & $j$ & $j+1$ & $j+2$ & $j+3$ \\
\midrule
$C$ & $1$ & $-13833902$ & $234950553$ & $261534372$ & $38893990$ \\
 & $5$ & $-205636543$ & $-286683852$ & $15855307$ & $-270819766$ \\
 & $9$ & $-71984227$ & $101657799$ & $-27487466$ & $12208446$ \\
$Q$ & $1$ & $11719907292$ & $-4389779174$ & $-126102448$ & $-4311367042$ \\
 & $5$ & $9850601898$ & $-639773687$ & $14028105758$ & $2603965467$ \\
 & $9$ & $758775123$ & $4093052497$ & $4744388230$ & $1861271505$ \\
 & $13$ & $-25353718$ & $677469671$ & $488629780$ & $1683528533$ \\
 & $17$ & $-4347489136$ & $-122653104$ & $14172290802$ & $2616292230$ \\
 & $21$ & $1828718094$ &  &  &  \\
$V$ & $1$ & $9108029108$ & $-633270889$ & $4137246004$ &  \\
$A$ & $1$ & $-9870349923$ & $-899000610$ & $621791082$ & $829161745$ \\
$D$ & $1$ & $1145731190711$ & $-1016642935726$ & $1218238940874$ &  \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering
\caption{Heights for $F$ times $10^{10}$ at knot $i$. The column headings are the indices $l$.}\label{tab:pair_f_heights_1_to_5}
\begin{tabular}{rrrrrr}
\toprule
$i$ & $1$ & $2$ & $3$ & $4$ & $5$ \\
\midrule
$0$ & $10542812021$ & $3803035721$ & $434011151$ & $-131774531$ & $890830119$ \\
$1$ & $-8015247990$ & $1578821834$ & $218587704$ & $-3654708866$ & $1993811632$ \\
$2$ & $-7720835005$ & $2143694397$ & $323582655$ & $-4697122252$ & $2691126499$ \\
$3$ & $-9157865794$ & $2677750544$ & $355533189$ & $-4615154493$ & $2813687037$ \\
$4$ & $-10667139495$ & $2919292888$ & $326469195$ & $-4443680261$ & $2986733704$ \\
$5$ & $-11760435493$ & $3119326692$ & $314241565$ & $-4421937108$ & $3283187072$ \\
$6$ & $-12590081593$ & $3308062278$ & $301218992$ & $-4415352640$ & $3651618484$ \\
$7$ & $-13087192771$ & $3462970205$ & $293468450$ & $-4476860134$ & $4071247034$ \\
$8$ & $-13590633889$ & $3634361404$ & $295388598$ & $-4637092548$ & $4533327288$ \\
$9$ & $-13921803853$ & $3784222208$ & $297151387$ & $-4783743049$ & $5061958190$ \\
$10$ & $-13939876127$ & $3887029065$ & $297023477$ & $-4870448722$ & $5597419135$ \\
$11$ & $-13582439861$ & $3937142468$ & $303412063$ & $-4716487254$ & $5902820470$ \\
$12$ & $-12938665008$ & $3957022856$ & $316127578$ & $-4574198919$ & $6138149802$ \\
$13$ & $-12079606780$ & $3964008086$ & $333038704$ & $-4395499466$ & $6332955711$ \\
$14$ & $-11101611428$ & $3943306275$ & $347153082$ & $-4193549088$ & $6462334094$ \\
$15$ & $-10097393519$ & $3904545663$ & $372422676$ & $-3515897587$ & $5897662080$ \\
$16$ & $-9088207851$ & $3841792386$ & $390748598$ & $-2942545244$ & $5307764193$ \\
$17$ & $-7746670089$ & $3722010929$ & $414653495$ & $-2379967489$ & $4488553205$ \\
$18$ & $-6449171948$ & $3583952999$ & $431511551$ & $-1918742062$ & $3622543428$ \\
$19$ & $-5009903168$ & $3346061397$ & $447082379$ & $-1238076716$ & $1959245335$ \\
$20$ & $-3709521826$ & $3131540053$ & $452532498$ & $-1159904125$ & $877353518$ \\
$21$ & $-2824214551$ & $2928045496$ & $430600953$ & $-1473260289$ & $677809901$ \\
$22$ & $-1169446301$ & $2479287842$ & $414086975$ & $-903680677$ & $-830962129$ \\
$23$ & $-1938252137$ & $2375295560$ & $354690460$ & $89399392$ & $-2932288797$ \\
$24$ & $1159802638$ & $1407758658$ & $314429280$ & $-635820184$ & $-4135497487$ \\
$25$ & $-4297918250$ & $2694655885$ & $376434686$ & $2808513135$ & $-11694475912$ \\
$26$ & $230142206$ & $1788956438$ & $538047565$ & $1714764932$ & $-19446123606$ \\
$27$ & $-4608182351$ & $3328631323$ & $519345928$ & $2777264514$ & $-23501589335$ \\
$28$ & $-1440194758$ & $3113565340$ & $546604744$ & $1111210977$ & $-23014129592$ \\
$29$ & $484014499$ & $2763138056$ & $550410664$ & $455360099$ & $-24333757021$ \\
$30$ & $2184857851$ & $2200946612$ & $531797212$ & $-7618974$ & $-24253190728$ \\
$31$ & $3066562476$ & $1465947700$ & $325999571$ & $-2002175683$ & $-16103856595$ \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering
\caption{Heights for $F$ times $10^{10}$ at knot $i$. The column headings are the indices $l$.}\label{tab:pair_f_heights_6_to_10}
\begin{tabular}{rrrrrr}
\toprule
$i$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$0$ & $-8829829$ & $-157635056$ & $3380846$ & $-1147485352$ & $-13938976664$ \\
$1$ & $-9054160$ & $-46632252$ & $6066930$ & $465065207$ & $-4231366322$ \\
$2$ & $-10778509$ & $-80741606$ & $6585302$ & $327444617$ & $-5954766304$ \\
$3$ & $-10200331$ & $-128827429$ & $6722574$ & $333631328$ & $-7415031312$ \\
$4$ & $-9232960$ & $-152904820$ & $6976842$ & $359880406$ & $-7887927758$ \\
$5$ & $-8497771$ & $-168547816$ & $7029273$ & $358743431$ & $-8429517289$ \\
$6$ & $-7862629$ & $-183526922$ & $7091579$ & $345801039$ & $-8903915655$ \\
$7$ & $-7263249$ & $-194900254$ & $7074589$ & $322355569$ & $-9338391080$ \\
$8$ & $-6785752$ & $-209251334$ & $7054732$ & $300730824$ & $-9793854472$ \\
$9$ & $-6335898$ & $-222629356$ & $6971841$ & $276452090$ & $-10206113818$ \\
$10$ & $-5873075$ & $-232258341$ & $6825226$ & $247707167$ & $-10549137329$ \\
$11$ & $-5365540$ & $-236440622$ & $6493110$ & $214171474$ & $-10976196802$ \\
$12$ & $-4956878$ & $-238892460$ & $6127229$ & $179575813$ & $-11367356911$ \\
$13$ & $-4689815$ & $-241960536$ & $5810866$ & $146052426$ & $-11769227883$ \\
$14$ & $-4489191$ & $-244248378$ & $5568242$ & $115699625$ & $-12065729743$ \\
$15$ & $-4266625$ & $-244418761$ & $5172754$ & $88719858$ & $-12579408952$ \\
$16$ & $-4059097$ & $-244434588$ & $4820243$ & $65820708$ & $-12841425311$ \\
$17$ & $-3977658$ & $-240313143$ & $4476917$ & $42062117$ & $-13048603024$ \\
$18$ & $-3939644$ & $-236797434$ & $4254168$ & $22727103$ & $-13065154452$ \\
$19$ & $-3783693$ & $-222307578$ & $3817340$ & $4402259$ & $-12912043819$ \\
$20$ & $-3711061$ & $-214470878$ & $3600707$ & $-8956722$ & $-12435689316$ \\
$21$ & $-3562307$ & $-211521587$ & $3607508$ & $-14776814$ & $-11542002911$ \\
$22$ & $-3226599$ & $-178235910$ & $3021959$ & $-27264637$ & $-10682157969$ \\
$23$ & $-2689479$ & $-190669093$ & $2995724$ & $-12311742$ & $-9444724640$ \\
$24$ & $-2206555$ & $-94473942$ & $1802066$ & $-34694407$ & $-7055463753$ \\
$25$ & $-2646043$ & $-253471008$ & $3489192$ & $15584704$ & $-9905835892$ \\
$26$ & $-2715408$ & $-138743387$ & $919944$ & $-30772238$ & $-10019071733$ \\
$27$ & $-3340579$ & $-371539221$ & $3772497$ & $20032884$ & $-10718487105$ \\
$28$ & $-3958285$ & $-375098298$ & $4325630$ & $-1314361$ & $-10409737385$ \\
$29$ & $-4202021$ & $-355467707$ & $4407664$ & $-10600154$ & $-9779914254$ \\
$30$ & $-4031402$ & $-296457681$ & $3808897$ & $-20250319$ & $-8867663731$ \\
$31$ & $-2995836$ & $-214846309$ & $3417389$ & $-22572548$ & $-4535761370$ \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering
\caption{Heights for $U$ times $10^{10}$ at knot $i$. The column headings are the indices $l$.}\label{tab:pair_u_heights_1_to_5}
\begin{tabular}{rrrrrr}
\toprule
$i$ & $1$ & $2$ & $3$ & $4$ & $5$ \\
\midrule
$0$ & $-103756317204$ & $-4352912805$ & $-390907743$ & $-8598440151$ & $1617676460$ \\
$1$ & $-10196506410$ & $-3621345355$ & $-25209753$ & $-6790182581$ & $2028179576$ \\
$2$ & $-22851772612$ & $1002033636$ & $443253511$ & $-5236071940$ & $1208442830$ \\
$3$ & $-20470129379$ & $2051572080$ & $505854477$ & $-8387193099$ & $2900660111$ \\
$4$ & $-22547732585$ & $2555040342$ & $523957351$ & $-9944613189$ & $4124953220$ \\
$5$ & $-26297439489$ & $3075693837$ & $501655380$ & $-11023234128$ & $5258249278$ \\
$6$ & $-29884288146$ & $3567061166$ & $453718240$ & $-12061451629$ & $6530216065$ \\
$7$ & $-32173885733$ & $3973988877$ & $416541207$ & $-13324830333$ & $7998784433$ \\
$8$ & $-34118917740$ & $4325735944$ & $334555319$ & $-14486651517$ & $9749294229$ \\
$9$ & $-35416861107$ & $4592618158$ & $227706506$ & $-14703942770$ & $11286834409$ \\
$10$ & $-36067494326$ & $4804185940$ & $124178842$ & $-14057302944$ & $12390921150$ \\
$11$ & $-36240275072$ & $5000078204$ & $38131612$ & $-12916983005$ & $13225814334$ \\
$12$ & $-35540134113$ & $5100643565$ & $-31085903$ & $-11252485717$ & $13686964849$ \\
$13$ & $-33937609812$ & $5074645747$ & $-74162974$ & $-8803162313$ & $13375194371$ \\
$14$ & $-32141744155$ & $5017643522$ & $-94424302$ & $-6246300852$ & $12683344272$ \\
$15$ & $-29916284196$ & $4895490431$ & $-77391665$ & $-3220426401$ & $11082994049$ \\
$16$ & $-27660089160$ & $4779454238$ & $-39497654$ & $-316040920$ & $9177333264$ \\
$17$ & $-25277253888$ & $4638711086$ & $3402625$ & $2079934269$ & $7402933719$ \\
$18$ & $-22586124669$ & $4465301792$ & $74983743$ & $4610401630$ & $4804181921$ \\
$19$ & $-20046924718$ & $4293281397$ & $150197844$ & $6946623197$ & $1855769541$ \\
$20$ & $-17508587279$ & $4100260523$ & $235944059$ & $9199005719$ & $-1765881099$ \\
$21$ & $-14629191809$ & $3820097942$ & $314537346$ & $10917065389$ & $-5269561665$ \\
$22$ & $-12537440118$ & $3692065450$ & $376014332$ & $12033003050$ & $-8082974677$ \\
$23$ & $-10266556720$ & $3456146743$ & $441652903$ & $13495534490$ & $-11803661421$ \\
$24$ & $-7492910625$ & $3095069962$ & $519012399$ & $14641959255$ & $-16491430732$ \\
$25$ & $-5269171640$ & $2803783418$ & $531764808$ & $12868466863$ & $-17213775899$ \\
$26$ & $-4249757647$ & $2801764683$ & $552538265$ & $10487684708$ & $-16326407381$ \\
$27$ & $837866153$ & $1942623283$ & $613647266$ & $7772637456$ & $-15570365273$ \\
$28$ & $-2588909082$ & $2593918708$ & $576702508$ & $7272984879$ & $-14311199694$ \\
$29$ & $323183091$ & $1400810488$ & $507076384$ & $5634683871$ & $-14180700103$ \\
$30$ & $2309217185$ & $303671627$ & $362237619$ & $3764130415$ & $-12297548627$ \\
$31$ & $833558920$ & $389258404$ & $260235661$ & $3442664329$ & $-11296141710$ \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering
\caption{Heights for $U$ times $10^{10}$ at knot $i$. The column headings are the indices $l$.}\label{tab:pair_u_heights_6_to_10}
\begin{tabular}{rrrrrr}
\toprule
$i$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$0$ & $-6638351$ & $75185732$ & $11947790$ & $8233465196$ & $23476282275$ \\
$1$ & $-5546434$ & $363017222$ & $5753437$ & $1356264215$ & $7808663356$ \\
$2$ & $-9583030$ & $-40958031$ & $5209499$ & $1394783916$ & $-2636597625$ \\
$3$ & $-14376797$ & $-163436561$ & $8661018$ & $1107192670$ & $-1932789138$ \\
$4$ & $-15465366$ & $-203227322$ & $9654989$ & $1065792893$ & $-2521852155$ \\
$5$ & $-15543082$ & $-246456091$ & $10557474$ & $1093475649$ & $-3063783330$ \\
$6$ & $-14932640$ & $-284313276$ & $11342080$ & $1103922766$ & $-3436325959$ \\
$7$ & $-14044021$ & $-309827095$ & $11788006$ & $1063688503$ & $-3828783196$ \\
$8$ & $-12704982$ & $-331593472$ & $12253036$ & $1016666764$ & $-3741168359$ \\
$9$ & $-10811204$ & $-342086609$ & $12290041$ & $953797470$ & $-3873898685$ \\
$10$ & $-8694690$ & $-345287196$ & $11963572$ & $879930768$ & $-4359194408$ \\
$11$ & $-6715383$ & $-347360943$ & $11426643$ & $802260888$ & $-5123465269$ \\
$12$ & $-4872798$ & $-340366448$ & $10630434$ & $714436747$ & $-6060413249$ \\
$13$ & $-3148767$ & $-319995594$ & $9445271$ & $618928324$ & $-7316516605$ \\
$14$ & $-1735959$ & $-298290538$ & $8238797$ & $531735908$ & $-8621333927$ \\
$15$ & $-582220$ & $-270156468$ & $6770359$ & $447143491$ & $-10258149068$ \\
$16$ & $184982$ & $-246930144$ & $5425180$ & $372879599$ & $-11872282271$ \\
$17$ & $587395$ & $-226630771$ & $4356837$ & $306709135$ & $-13144363942$ \\
$18$ & $684881$ & $-204892918$ & $3307849$ & $243901212$ & $-14638416190$ \\
$19$ & $671152$ & $-185676406$ & $2372741$ & $190506026$ & $-15966606896$ \\
$20$ & $568222$ & $-166158481$ & $1422065$ & $143089159$ & $-17215022788$ \\
$21$ & $356712$ & $-142878006$ & $572060$ & $98042669$ & $-17945414388$ \\
$22$ & $-92260$ & $-143303506$ & $371810$ & $68928019$ & $-18420398810$ \\
$23$ & $-415294$ & $-128558324$ & $-108077$ & $39685695$ & $-18910176963$ \\
$24$ & $-780511$ & $-101783068$ & $-801583$ & $8345692$ & $-19106030379$ \\
$25$ & $-1273234$ & $-97314939$ & $-532887$ & $-10685212$ & $-17635415825$ \\
$26$ & $-1992617$ & $-123464784$ & $289770$ & $-16725023$ & $-16791932008$ \\
$27$ & $-2573224$ & $-42775441$ & $-446876$ & $-63432589$ & $-15783534307$ \\
$28$ & $-2772593$ & $-152600193$ & $1073536$ & $-24410303$ & $-15628055127$ \\
$29$ & $-2045215$ & $-46247168$ & $-570055$ & $-40692366$ & $-12059554191$ \\
$30$ & $-1119210$ & $40673135$ & $-1683725$ & $-46020713$ & $-7308581461$ \\
$31$ & $-838165$ & $2642437$ & $-798015$ & $-25683009$ & $-5365069194$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Feasibility of the matrices]\label{lem:pair_feasible}
Definition~\ref{def:pair_positive_definiteness} holds for Definition~\ref{def:pair_matrices}.
\end{lemma}
\begin{proof}
Form each $B_l$ using Table~\ref{tab:pair_matrices}. For successive indices $r=1,\ldots,8$ record $p_r:=(B_l)_{rr}$ at the current stage, then subtract $(B_l)_{ir}(B_l)_{rj}/p_r$ from each trailing entry $(i,j)$. In order, the integer parts of $10^{12}p_r$ are
$1171990729200$, $1238388104560$, $133206054436$, $3006261364$, $692607067$, $2434$, $4486496954$ and $5078232$ for $B_0$. For $B_1$ they are $171990729200$, $282391976139$, $777181252$, $1912027897$, $3096676333$, $29422$, $603960927832$ and $5655833$.
All are positive. Successive completion of squares proves positive definiteness.
\end{proof}

\begin{lemma}[Bounds for the coefficients]\label{lem:pair_coeff}
We have $0\le\alpha<18.182$, $0\le\gamma<868$, $34(X-v)\alpha(v)<.370$ and $34(Y-v)\gamma(v)<.635$ on $[0,Y]$.
\end{lemma}
\begin{proof}
Use the short and exterior entries in Definition~\ref{def:pair_interval}. For each $k$ run $i$ from $1$ to $k$ and form the two rational numbers of Definition~\ref{def:pair_price} before rounding. In the short range $.5315<t\le.54$ use index $\lceil(t-.5315)/.00025\rceil$ with index zero for the first entry of the short interval array in Definition~\ref{def:pre_short_multipliers}. Multiply the ceiling and floor at scale $10^{16}$ by $10^6 x_k$ and add separately at $i$. Call the two integer sums $p_i,q_i$. All $q_i>0$. For $1\le i\le909$ compare $p_i/10^{22}$ and $10^{22}/q_i$ against $18.1811$ and $867.116$. Multiplication by $34(e_i-X)$ and $34(Y-e_{i-1})$, respectively, gives upper endpoints $.3691$ and $.6343$. These are the largest possible linear factors on the two intervals. Off the indicated intervals the coefficients vanish.
\end{proof}

\begin{definition}[Fractional parts]\label{def:pair_fractions}
For $m\ge2$ put $B_m^*(t):=\sum_{k=0}^m(-1)^k\binom mk(t-k)_+^{m-1}/(m-1)!$. Write $I_{m,j,p}(a):=\int_0^a v^p B_m^*(j+v)\d v$ for $0\le j<m$, $0\le a\le1$ and integer $p\ge0$. Put $I_{m,j,p}:=I_{m,j,p}(1)$.
\end{definition}

\begin{lemma}[Cell integration]\label{lem:pair_sum}
For independent uniform fractional parts the sum has density $B_m^*$. The moments in Definition~\ref{def:pair_fractions} are rational for rational $a$.
\end{lemma}
\begin{proof}
The volume below total $t$ in the positive orthant is $t_+^m/m!$ by iterated integration. Excluding coordinates above one by inclusion and exclusion and differentiating gives the stated density.
We have
\[
 I_{m,j,p}(a)=\frac1{(m-1)!}\sum_{k=0}^j(-1)^k\binom mk
 \sum_{d=0}^{m-1}\binom{m-1}d(j-k)^{m-1-d}\frac{a^{p+d+1}}{p+d+1}.
\]
The first step follows from the binomial expansion of $(j-k+v)^{m-1}$ and integration of each monomial. Use $0^0=1$.
\end{proof}

\begin{definition}[Step densities]\label{def:pair_step}
On cell $j$ put $\mu_j^0:=\mu((j+1/2)h)$, $\mu_j^+:=\mu(jh)+10^{-12}\ind_{j\ge375}$ and $\mu_j^-:=\mu((j+1)h)-10^{-12}\ind_{j\ge375}$. Use these densities only in the finite sums. Write $T^0$ for erasure with $\mu^0$ and use $\|\cdot\|_\pm$ for retained product densities $\mu^\pm$.
\end{definition}

\begin{definition}[Erased values]\label{def:pair_erase_values}
For $W=F,U,R_1$ set $V_{W,l,k}:=h\sum_jg_{lj}\mu_j^0 H_{W,l,k+j}$. For any array in the cell index write $\partial V_k:=V_{k+1}-V_k$. Put $Z_{W,l,k}(t):=V_{W,l,k}+t\partial V_{W,l,k}$.
\end{definition}

\begin{lemma}[Erased interpolation]\label{lem:pair_linear}
At retained total $h(k+t)$ with $0\le t<1$, the radial factors of $T_i^0W$ in Definition~\ref{def:pair_erase_values} are $Z_{W,l,k}(t)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:pair_step}, in the erased cell $j$ the total is in cell $k+j$ for a proportion $1-t$ and in cell $k+j+1$ for a proportion $t$. The density $\mu_j^0$ and the angular factor are constant there. Multiplying by $hg_{lj}\mu_j^0$ and summing the two contributions over $j$ gives the assertion.
\end{proof}

\begin{definition}[Diagonal sums]\label{def:pair_diagonal_sums}
For $l,p$ and a density $w_j$ on cell $j$ set $d_j:=hg_{lj}g_{pj}w_j$ and $d^{*m}_r:=[z^r](\sum_jd_jz^j)^m$. For radial values $A_l,B_p$ take $d^{*m}_r\int_0^1 A_l(k,t)B_p(k,t) B_m^*(j+t)\d t$ at $k=r+j$.
\end{definition}

\begin{lemma}[Products on retained cells]\label{lem:pair_retained_cell_products}
The sum in Definition~\ref{def:pair_diagonal_sums} over $l,p,r,j$ integrates the product in $m$ positions, with total length $h(k+t)$.
\end{lemma}
\begin{proof}
Expand both sums of products in Definition~\ref{def:pair_trial} or Lemma~\ref{lem:pair_linear}. The integer parts add by convolution since the individual densities are constant. Conditional on these integer parts the fractional parts are uniform and independent. Apply Lemma~\ref{lem:pair_sum}. The total length is $h(r+j+t)$, proving the weighted formula.
\end{proof}

\begin{definition}[Absolute sums]\label{def:pair_absolute_sums}
For sums of products use the sum of the absolute products as a majorant, including terms within $H_F-H_U$, $V$ and all differences. Use $u_0:=2^{-53}$ as the rounding unit. Regard a summation of $k$ terms as having at most $k$ additions on each path from an input to its output.
\end{definition}

\begin{lemma}[Arithmetic of the diagonal sums]\label{lem:pair_diagonal_arithmetic}
In Lemma~\ref{lem:pair_retained_cell_products} with at most $34$ factors, the sums used below for norms and prime integrals have error below $5\cdot10^{-12}$ times their absolute sums.
\end{lemma}
\begin{proof}
Use exact integer arithmetic for Table~\ref{tab:pair_controls} and the matrices. Check each rounded angular value by raising both endpoints after subtracting $c_l$ to twice the denominator of $p_l$ and comparing rational numbers. Check the knots by twentieth powers of the distances from the endpoint. Interpolate by rational arithmetic before rounding. Evaluate logarithms with $54$ or more decimal digits, or enclose $\log t$ by summing $2\sum_{j=0}^{79}z^{2j+1}/(2j+1)$ for $z=(t-1)/(t+1)$ with error at most $2|z|^{161}/(1-z^2)$, since $1\le t<2$. Use the exact moments in Lemma~\ref{lem:pair_sum}, taking differences before rounding to nearest.

A product of $k$ factors $1+\theta$ with $|\theta|\le u_0$ differs from one by at most $ku_0/(1-ku_0)$ by expansion. Distribute such factors along each summand, counting both inputs to a product. In the successive positive convolutions each of $34$ stages uses at most $713$ additions and ten further operations per path including the new input. Each of the two radial values costs at most $750$ more. There are at most $20$ subintervals per cell, $34$ fractional carries, four pairs of powers and $100$ angular pairs. Sum separately over each of these indices and the $713$ cells. The total count is below $30000$. The bound follows by Definition~\ref{def:pair_absolute_sums}. Terms below the normal binary range contribute less than $10^{-200}$ in these sums. Indeed $h\sum_jg_{lj}^2<3$ for each $l$ by direct summation, so $34$ convolutions amplify an absolute error by less than $3^{34}$. The radial entries are below $13$ in modulus and the remaining factors and number of operations together are below $10^{30}$.
\end{proof}

\begin{definition}[High coordinates]\label{def:pair_high}
Write $\mathcal H_m(W):=\sum_{i=1}^m\int_{u_i\ge\eta}|W|^2$ in Lebesgue measure. For the erased column apply this sum to its $33$ retained variables and sum over the erasures. Use $\|\cdot\|_{\rm Leb}$ for the corresponding unrestricted norm without the indicator or position sum.
\end{definition}

\begin{lemma}[High mass and erasure error]\label{lem:pair_high}
In Definition~\ref{def:pair_high}, for $W=F,U,R_1$ we have $\mathcal H_{34}(W)<.00286$, $\mathcal H_{33}(T^0W)<.00118$ and $\|(T-T^0)W\|_{\rm Leb}<10^{-7}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pair_retained_cell_products} with $w=1$, replacing $d^{*m}$ by $m(d\ind_{j\ge375})*d^{*(m-1)}$. For $m=34$ pair $H_{W,l,k}$ with its counterpart at $p$. For $m=33$ use the two affine values in Definition~\ref{def:pair_erase_values} and multiply by $34$. In order $F,U,R_1$, the two triples in millionths lie strictly between $(2855,1314,2234)$ and $(2857,1315,2235)$, and between $(1178,450,659)$ and $(1179,451,661)$, respectively.

In cell $j\ge375$ the first derivative of the density in cell units at the midpoint is $-1/(j+1/2)$ and the Taylor remainder is at most $1/(8\cdot375^2)$. At retained fraction $t$ the linear term adds $t(1-t)$ times the radial value
$-h\sum_{j\ge375}g_{lj}\partial H_{W,l,k+j}/(2j+1)$ by integrating on the two sides of $1-t$. For its squared norm use the same $33$-position sum with $w=1$ and the displayed radial value divided by four, since $t(1-t)\le1/4$. The three upper endpoints are $(42,22,27)10^{-16}$. For the remainder Cauchy's inequality gives norm at most $\sqrt{(Y-\eta)\mathcal H_{34}(W)}/(8\cdot375^2)<2\cdot10^{-8}$. Adding the two norm bounds proves the result. For Lemma~\ref{lem:pair_diagonal_arithmetic} the absolute sums for the two high masses and the linear square are below $2.30,4.13,3\cdot10^{-8}$, respectively, by the same sums with absolute radial entries and addition in place of subtraction.
\end{proof}

\begin{lemma}[Four prime integrals]\label{lem:pair_four}
We have $\|TF\|<1.008$, $\|TR_1\|<.197$, $\|\sqrt\alpha TU\|^2<.005271$, $\|\sqrt\gamma TF\|^2<.005492$ and $\mathcal J(F,U)>.965265$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pair_retained_cell_products} with $m=33$, multiplying by $34$. In each cell split the affine product at every retained interval endpoint. The fractions there are multiples of $1/400$. For each monomial $t^d$ subtract the two values of $I_{33,j,d}$ at the new endpoints, then multiply by the interval coefficient.
We have
\[
\begin{aligned}
 1.0145160&<\|T^0 F\|_-^2<1.0145163,&
 .0384888&<\|T^0R_1\|_+^2<.0384891,\\
 .0054908&<\|\sqrt\gamma T^0 F\|_+^2<.0054910,&
 .0052701&<\|\sqrt\alpha T^0 U\|_+^2<.0052705 .
\end{aligned}
\]
The first step follows from summing the four products with densities $\mu^-,\mu^+,\mu^+,\mu^+$, respectively. Applying Lemma~\ref{lem:pair_diagonal_arithmetic} with absolute sums below $435,1719,15.33,1.88$ includes rounding in these bounds. For the upper bound on $\|TF\|$ the same sum with density one gives $\|T^0F\|_{\rm Leb}^2<1.015$. The two weighted quantities use only retained lengths exceeding $.23977$, where $T=T^0$ on the trial functions since $Y-.23977<\eta$.

Use $\mu^-\le\mu\le\mu^+$ and Lemma~\ref{lem:pair_high}. The change of the two unweighted squares costs less than $2.5\cdot10^{-7}$ in total, by the norm bounds and the triangle inequality. Thus $\|TF\|<1.008$ and $\|TR_1\|<.197$.
We have
\[
 \mathcal J(F,U)>1.0145160-.0384891-.0054910-.0052705-.00000025>.965265.
\]
The first step follows from Definition~\ref{def:pair_prime} and the four bounds.
The last step follows from subtraction.
\end{proof}

\begin{definition}[Translations]\label{def:pair_translations}
Let $K_b^0,K_{bc}^0$ be the measures in Definition~\ref{def:pair_local_pairings} before subtraction of translations. Write $\nu(\d t):=\ind_{\eta\le t\le Y}\d t/t$. Use $\nu_h$ obtained by rounding $t$ to the nearest grid point $jh$ and each resulting mass to the nearest multiple of $2^{-30}$.
\end{definition}

\begin{definition}[Grid pairings]\label{def:pair_grid_pairings}
For a marked position use $K_b^0$ or $K_{bc}^0$ minus its simultaneous translation in both arguments integrated against $\nu_h$. For $D_h,E_h$ use Definition~\ref{def:pair_masses} with these pairings and unmarked densities $\mu^+,\mu^-$, respectively. In $E_h$ use $T^0$.
\end{definition}

\begin{lemma}[Translation error]\label{lem:pair_translation_error}
In Definition~\ref{def:pair_grid_pairings} the marked errors are supported on $[\eta,Y]^2$ with norms below $.00402$ for $K_b$ and $.00469+1.30c/(8b)$ for $K_{bc}$, $b\ge c$.
\end{lemma}
\begin{proof}
For $t<Y$ the two cumulative masses differ by at most $\delta:=.00134$, since rounding changes a half interval of length at most $h/2$ at density at most $1/\eta$, and the mass errors sum to at most $339\cdot2^{-31}$. All translations are at least $\eta$. In the translated powers of Definition~\ref{def:pre_powers}, the change in $J_0$ is at most $\delta$. The change in a difference of $J_1$ over distance $r$ is at most $r\delta$ by integration. The one-factor density gives a row integral at most $3\delta$ in absolute value for one factor, using width $2b$ and denominator $2b$. The cumulative bound is strict, giving the first assertion.

For two factors take $b\ge c$, $d=|x-z|$ and $s=(b+c-d)/2$. Before translating the line $x+z=b+c$, use the regular part of the two-factor density in Lemma~\ref{lem:pre_two_factors}. For $d<b-c$ the density error times $4bc$ is at most $(4+1.5+.5)c\delta$. For $b-c<d<b+c$ the three terms cost at most $(4+2+.5)s\delta$. Integrating $\min(c,s)$ over $0\le d\le b+c$ gives $bc$. Both orientations therefore cost at most $3.25\delta$.

On each of the lines $x-z=\pm(b-c)$ the untranslated numerator of the singular part in Lemma~\ref{lem:pre_two_factors} is $\min(x,z,c)^2/2$. Integration against the difference of translations costs at most $c^2\delta/2$ by monotonicity. The two lines together cost at most $\delta/4$ after division. For $x+z=b+c$ use the sum of the masses of $\nu,\nu_h$, below $1.30$, and the line weight at most $c/(8b)$. All the bounds apply to columns by symmetry. Cauchy's inequality with the absolute measures gives operator norm below $3.5\delta+1.30c/(8b)$, with $3.5\delta=.00469$.
\end{proof}

\begin{definition}[Coefficients after expansion]\label{def:pair_expand}
For $p=0,1$ let $S_p$ have first row $(1,0,\ldots,0)$ and two remaining rows $(pC\mathbf1,C)$ with $\mathbf1$ the column of six ones. Set $Q_p:=(I_2\otimes S_p)^\top Q(I_2\otimes S_p)$. Use $n=34-p$ for the number of remaining positions.
\end{definition}

\begin{definition}[Local cells]\label{def:pair_local}
In cell units write the two coordinates of a marked position as $i+x,j+y$ with $0\le x,y<1$. Split the unit square by both diagonals into four triangles. Use the measures in Definition~\ref{def:pair_grid_pairings} divided by $h$ on this square. In the angular product $l,p$ multiply back by $hg_{li}g_{pj}$.
\end{definition}

\begin{lemma}[Integration at marked positions]\label{lem:pair_local}
One marked position has affine density on each triangle and quadratic line weights. Two distinct positions give a piecewise quadratic density.
\end{lemma}
\begin{proof}
For one factor with $B=b/h$ take the sum of the indicators of $|i+x-j-y|<B$ and $i+x+j+y<B$, divided by $2B$. Use the same formula on the nonnegative quadrant after subtracting an integer translation from both coordinates and subtract these values with the masses of Definition~\ref{def:pair_translations}. This one-factor formula from Lemma~\ref{lem:pre_one_factor} gives the full square and the three parts $x\ge y$, $x\le y$, $x+y\le1$ as the possible summands, up to null sets.

For two factors at one position take the regular part in Lemma~\ref{lem:pre_two_factors} with $J_0(t)=\ind_{t\ge0}$ and $J_1(t)=t_+$, using lengths in cell units. Add both difference lines and the sum line of the singular part with $J_2(t)=t_+^2$. Divide by four times the product of the two lengths in cell units. Apply the same subtraction to the whole measure, including the sum line. All break lines have integer coordinate sums or differences or integer coordinates. The formula is affine off the lines, and each line weight is quadratic between its break points. Use the traces from inside each open triangle at its three vertices and the values from within each segment at its endpoints and midpoint.

For distinct positions convolve two of the four indicators. At $(x,y)$ take the area of the intersection of the first polygon with the second reflected and translated by $(x,y)$. Each vertex depends affinely on the translation until a vertex meets an edge. The edge normals are coordinate vectors or $(1,\pm1)$ up to sign, and all polygon vertices are integral. Thus every change occurs on a grid edge or diagonal. The area is quadratic on each resulting triangle by the determinant formula. It suffices to use its values at the vertices and edge midpoints in each of the four squares of $[0,2]^2$.
\end{proof}

\begin{definition}[Fractional integrals]\label{def:pair_offset}
Let $m$ be the number of unmarked positions, $j+t$ their sum of fractional parts, $0\le t<1$. For a local piece at $(x,y)$ in Lemma~\ref{lem:pair_local} put $a=j+\lfloor t+x\rfloor$, $b=j+\lfloor t+y\rfloor$, $v=j+t+x-a$, $w=j+t+y-b$.
\end{definition}

\begin{definition}[Weights of the pieces]\label{def:pair_piece}
For each $a,b$ integrate $v^e w^f$ on that piece with the local density or line weight and with $B_m^*(j+t)\d t$, summing over $j$. Use $0\le e,f\le p$ from Definition~\ref{def:pair_expand}. Keep a separate coefficient array indexed by the two unshifted cell indices for each basis function on a piece.
\end{definition}

\begin{lemma}[Finite integration]\label{lem:pair_stencil}
All weights of Definition~\ref{def:pair_piece} are obtained by rational integration at seven values of $t$ on each half interval followed by Lemma~\ref{lem:pair_sum}.
\end{lemma}
\begin{proof}
Within a unit square use its fractional coordinates. Cut each triangle or line segment at the two coordinate values $1-t$. For fixed $a,b$ of Definition~\ref{def:pair_offset} the retained vertices are affine in $t$ on either side of $1/2$. Indeed the two cuts can cross a vertex, or meet on a diagonal, only at $0,1/2,1$ or throughout the interval. Triangulate each remaining polygon from one vertex. For a triangle of area $S$ the integral of a monomial with barycentric exponents $i,j,k$ is $2S i!j!k!/(i+j+k+2)!$ by iterated integration. On a diagonal use the horizontal length times $i!j!/(i+j+1)!$ for the two endpoint coordinates. The polynomial degree before integration is at most four. Substitution of the vertices and multiplication by the area or length gives degree at most six in $t$. Interpolate at $(2r+1)/28$ and at $1/2+(2r+1)/28$, $0\le r<7$, on the respective halves. Apply the moments of Definition~\ref{def:pair_fractions} at $1/2$ and $1$ to the resulting polynomials.
\end{proof}

\begin{definition}[Radial products]\label{def:pair_radial_products}
For angular indices $l,p'$ and each of the two profile indices use $H$ as the radial array for $D_h$ and $V,\partial V$ for powers $0,1$ for $E_h$. For a pair of these arrays $M_l,N_{p'}$ put $R_{ij}:=\sum_r d^{*m}_r M_{l,i+r}N_{p',j+r}$ with $d$ from Definition~\ref{def:pair_diagonal_sums}.
\end{definition}

\begin{lemma}[Grid sum]\label{lem:pair_grid_sum}
In Definition~\ref{def:pair_grid_pairings}, a piece with local array $K_{ij}$ and offsets $a,b$ contributes its weight times $\sum_{i,j}K_{ij}R_{i+a,j+b}$ before multiplication by the matrix entry and multiplicity.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pair_retained_cell_products} on the unmarked positions. On one marked position use Definition~\ref{def:pair_local}, and for two distinct positions convolve their arrays in the two integer indices. The fractional integration in Lemma~\ref{lem:pair_stencil} adds $a,b$ to the integer indices, leaving exactly Definition~\ref{def:pair_radial_products} by Lemma~\ref{lem:pair_linear}. Without marks use Lemma~\ref{lem:pair_retained_cell_products} directly. For one factor or two at the same position multiply by $n$, for two distinct positions by $n(n-1)$. Sum against $Q_p$ and multiply by $34^p$ for the erasures.
\end{proof}

\begin{definition}[Fourier sums]\label{def:pair_fft}
For a rectangular array of size $M$ in total, write $\widehat A$ for the unnormalized discrete Fourier transform with negative sign in the exponent. Divide the inverse sum by $M$. Use Euclidean norm for arrays and put $\zeta_0:=3\cdot10^{-12}$.
\end{definition}

\begin{lemma}[Error in the Fourier sums]\label{lem:pair_fft}
For sides $512,768,1024,1536$ the pointwise and norm errors in Definition~\ref{def:pair_fft} are at most $\zeta_0\sum|A_{ij}|,\zeta_0\sqrt M\|A\|_2$.
\end{lemma}
\begin{proof}
For the inverse divide both bounds by $M$ by conjugation. Use successive even and odd splits on the binary part of each side and a final three-term sum if necessary. Compute the roots of unity by positive half angles from $\mathrm i$ and products with $(-1\pm\mathrm i\sqrt3)/2$, with $54$ decimal digits before conversion. At each of at most nine halvings the square roots have arguments at least $10^{-6}$, so the error is multiplied by at most $10^3$ at a step. Fewer than $10^4$ unit products, even allowing $10^4$ repetitions of the error of a primitive root, leave error below $10^{-17}$. Conversion adds at most $2u_0$ in modulus.

A complex product has absolute error at most $6u_0$ times the product of moduli by expanding its four real products. In a sum of two or three rotated inputs the error is bounded by $16u_0$ times the sum of their moduli, including the root errors. After division by the square root of the block size the exact matrix is unitary and the error in norm is at most $32u_0$ times the input norm by Cauchy's inequality. For a single output sum absolute errors along the paths to it, one from each input. For the norm use the product of the stage bounds. There are at most $24$ stages. Combining two real rows as real and imaginary parts and separating conjugate frequencies adds two sums or differences and division by two. This changes the absolute bounds by a factor at most four, including the final normalization. Both estimates follow since $4((1+32u_0)^{28}-1)<\zeta_0$.
\end{proof}

\begin{lemma}[Evaluation of the grid]\label{lem:pair_grid_evaluation}
The two sums satisfy $|D_h-.97603769|<.0000033$ and $|E_h-1.00113541|<.0000114$.
\end{lemma}
\begin{proof}
Use all $55$ pairs $1\le p'\le l\le10$, with multiplicity two for $p'<l$ by exchange of the two arguments and symmetry of $Q_p$. Use Lemma~\ref{lem:pair_grid_sum} with $m=n,n-1,n-1,n-2$ in order of no factors, one factor, two at one position and two at distinct positions. Truncate the positive convolutions for $d$ after index $712$. For two marked positions use a square of side $1536$ to convolve the local arrays, then discard indices at least $713$. For the shifted products use side $768$ and conjugate one transform. There is no wrap since $2\cdot712<1536$ and $712+35<768$. Summing over the offsets, powers, profile indices and angular pairs gives, to within $10^{-8}$ before the arithmetic allowance, the four pairs
$(1.26371308,1.25578775)$, $(-.57713792,-.51486395)$, $(.01994334,.01846822)$ and $(.26951920,.24174339)$.

For each piece bound the error using $X:=\sum_r d_r^{*m}\|M_{l,\ge r}\|_2\|N_{p',\ge r}\|_2$, with the tails starting at $r$ and the absolute sums of Definition~\ref{def:pair_absolute_sums} inside both norms. This bounds the array norm of the radial products by the triangle inequality. Multiply by the norm of the local coefficient array with the absolute mixing coefficients of $C$. For two distinct positions with arrays $J,K$ use the smaller of $\|J\|_1\|K\|_2$ and $\|J\|_2\|K\|_1$ by the triangle inequality for translations. Apply the absolute entries of $Q$ and the absolute expansion of $S_p$, the multiplicities and the sum of absolute fractional weights. The three resulting upper bounds for terms with marks are $(4040,404,11543)$ and $(17061,1346,37813)$, respectively. They can be summed by taking the tail squares successively from $712$ to zero, using four indicators for a single factor, $12+6$ coefficients for two at a position and ten unordered pairs of indicators at distinct positions.

For the convolution the error in norm is at most $3\cdot10^{-11}$ times the indicated product bound. Indeed apply Lemma~\ref{lem:pair_fft} in maximum norm to one forward transform and in Euclidean norm to the other and to the inverse. For a shifted product the same factor applies by Cauchy's inequality on the two transforms and the pointwise inverse estimate. In both estimates the factors $\sqrt M$ cancel by orthogonality, and $3\zeta_0+6u_0<3\cdot10^{-11}$ leaves room for products of errors. The local coefficients before division by the lengths use dyadic masses and integer translations. For integer shifts the cumulative sums of powers through order two use at most $30+20$ binary digits since $713^2<2^{20}$. Evaluate the affine traces by extrapolation from interior dyadic points and the line quadratics at quarters, using rational arithmetic before conversion. Lemma~\ref{lem:pair_diagonal_arithmetic} covers the radial products, and the remaining sums use fewer than $10^4$ further operations on any path when summed by index. Thus $2\cdot10^{-10}$ times each majorant suffices. For the unmarked terms use the same diagonal calculation as in Lemma~\ref{lem:pair_diagonal_arithmetic}, with absolute sums below $5000$. The combined errors are below $2\cdot10^{-10}M+5000\cdot5\cdot10^{-12}+10^{-8}$ for $M=15987,56220$, respectively, including rounding of the two totals. This gives the stated bounds.
\end{proof}

\begin{definition}[Matrices on the high coordinates]\label{def:pair_high_matrices}
For $p=0,1$ use $n$ of Definition~\ref{def:pair_expand}. Put $z_0:=z$, $z_1:=T^0z$. Let $H_p$ be the Gram matrix of the two components of $z_p$ in Definition~\ref{def:pair_high}. Let $\widehat H_p$ have upper triangle $(2860,1888,2239)10^{-6}$ or $(1182,694,664)10^{-6}$, respectively, in row order, with symmetric completion.
\end{definition}

\begin{definition}[Sums over the coefficients]\label{def:pair_mark_sum}
For symmetric $2$ by $2$ matrices $W$ put $d_p(W):=\sqrt{(\operatorname{tr}(\widehat H_p W))^2+4\det(\widehat H_p)(-\det W)_+}$. For an array $M$ of such matrices let $\mathcal S_p(M)$ sum $d_p$ over its entries.
\end{definition}

\begin{lemma}[Pairing on a high coordinate]\label{lem:pair_mark_norm}
Inserting contractions in the summands of $H_p$ gives a pairing against $W$ of modulus at most $d_p(W)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:pair_high_matrices}. Write $m,u,j$ for the three high masses in the proof of Lemma~\ref{lem:pair_high} at $p$. The diagonal of $H_p$ is $(m,j)$ and the off-diagonal entry is $(m+j-u)/2$ since $R_1=F-U$. Substitution of the endpoints gives nonnegative diagonal entries in $\widehat H_p-H_p$, each at least the absolute off-diagonal entry. Thus $H_p\le\widehat H_p$, and $\widehat H_p$ is positive definite by its determinant.

Take the direct sum over the high positions and any erasures. The components of $\widehat H_p^{-1/2}z_p$ in this sum have Gram matrix at most the identity. This remains true after an orthogonal change of basis diagonalizing $\widehat H_p^{1/2}W\widehat H_p^{1/2}$. Each resulting component has squared norm at most one. Cauchy's inequality therefore bounds the pairing by the sum of the absolute eigenvalues. Squaring this sum gives the expression under the radical in Definition~\ref{def:pair_mark_sum}, by the trace and determinant.
\end{proof}

\begin{definition}[Blocks of the expanded form]\label{def:pair_mark_block}
In $Q_p$ of Definition~\ref{def:pair_expand} index rows and columns by a component and $i=0,\ldots,6$, with $0$ unmarked. Let $W_{ij}$ be the symmetric part of the $2$ by $2$ component matrix at $i,j$. Put $v=(W_{i0})_{i=1}^6$ and $M=(W_{ij})_{i,j=1}^6$.
\end{definition}

\begin{definition}[Length intervals]\label{def:pair_mark_segments}
For $1\le a,i\le6$ put $l_1:=0$, $l_a:=b_{a-1}$ for $a>1$, $I_a:=(l_a,b_a]$ and $R_{ai}:=\ind_{a\le i}|I_a|/b_i$. Matrix products with $R$ act only on the length indices of Definition~\ref{def:pair_mark_block}.
\end{definition}

\begin{lemma}[Changes at marked positions]\label{lem:pair_marked_error}
With $z_p$ fixed, replacing the marked pairings in Definition~\ref{def:pair_grid_pairings} by the exact ones costs less than $17\cdot10^{-6}$ for $p=0$ and $6.1\cdot10^{-6}$ for $p=1$.
\end{lemma}
\begin{proof}
Each change is supported on $[\eta,Y]^2$ by Lemma~\ref{lem:pair_translation_error}. Every other coordinate on both sides is then below $\eta$ since $2\eta>Y$. Thus other translations vanish and the remaining unmarked densities are one. Symmetry of the measures in the two arguments permits the symmetric parts in Definition~\ref{def:pair_mark_block}. For distinct positions sum over the ordered pairs, exchanging their labels when interchanging the two factors.

Write $\delta=.00134$, $d=|x-y|$, $w=\min(x,y)$, and let $e(t)$ denote the cumulative mass of $\nu_h-\nu$ in Definition~\ref{def:pair_translations}. By the one-factor formula in Lemma~\ref{lem:pre_one_factor}, the change at length $b_i$ has density
$\ind_{d<b_i}(2e(w)-e((x+y-b_i)/2))/(2b_i)$.
Use $|e|<\delta$ as in Lemma~\ref{lem:pair_translation_error}. In the first term decompose $\ind_{d<b_i}/(2b_i)$ as the sum over $a$ of $R_{ai}\ind_{d\in I_a}/(2|I_a|)$ by Definition~\ref{def:pair_mark_segments}, up to null sets. Each normalized kernel has row and column integrals at most one. The same holds after adding $\ind_{x+y\in I_a}/(2|I_a|)$ by reflection across zero. This latter decomposition applies to $K_{b_i}^0$. For the second term use the original kernel with norm bound $\delta$.

Use $\mathcal S=\mathcal S_p$ from Definition~\ref{def:pair_mark_sum}. For one factor the bound from Lemma~\ref{lem:pair_mark_norm} is $2\delta(2\mathcal S(Rv)+\mathcal S(v))$, allowing either placement. For two at the same position Lemma~\ref{lem:pair_translation_error} gives
$\sum_{i,j=1}^6(.00469+1.30\min(b_i,b_j)/(8\max(b_i,b_j)))d_p(W_{ij})$.
For distinct positions there are $n-1$ choices for the other position for each high position. The two possible changes give
$2(n-1)\delta(2\mathcal S(RMR^\top)+\mathcal S(MR^\top))$
by applying the decomposition of $K_{b_i}^0$ on the other position and the product bound for operator norms.

By Table~\ref{tab:pair_matrices} the three bounds in millionths are below $(.678,8.091,8.187)$ for $p=0$ and below $(.217,2.934,2.876)$ for $p=1$. To obtain them form the blocks by multiplying $Q$ on the two sides as in Definition~\ref{def:pair_expand}, take the indicated sums of blocks before evaluating $d_p$ and round each square root upward to a multiple of $10^{-16}$ by integer squaring. Addition proves the claim.
\end{proof}

\begin{lemma}[Comparison with the grid]\label{lem:pair_perturb}
We have $-.000462<D_*-D_h<.000017$ and $-.0000077<E_*-E_h<.000183$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pair_marked_error}. For unmarked changes and erasure sum absolute entries of $Q_p$ according to the number of indices outside the first column of their seven-column block. For zero, one and two such indices the respective upper endpoints are $2.21,.406,.036$ for both matrices by Table~\ref{tab:pair_matrices}. For one factor without translation the operator norm is at most one and for two at most $3/2$ by the operator bounds of Lemma~\ref{lem:pre_operators}. Put $H=.00286,.00118$ for $p=0,1$, respectively, as in Lemma~\ref{lem:pair_high}.

Changing only the unmarked density at a position multiplies the form with all auxiliary factors elsewhere by the density difference. That form is positive semidefinite by $Q\ge0$ from Lemma~\ref{lem:pair_feasible} and the positivity of the product pairing in Lemma~\ref{lem:pre_product_form}. Thus this change increases the ordinary mass and decreases the erased mass. In absolute value the error is at most
$.00267 H(2.21+.406n+.036(n(n-1)+1.5n))$
by the density range on a cell, giving $.000445,.000175$ as upper bounds.

Finally the change from $T^0$ to $T$ is supported below $Y-\eta$ in retained total. Its own positive quadratic form is bounded by $56\cdot10^{-14}$ by Lemma~\ref{lem:pair_high} and the coefficient sum for $n=33$. For the mixed term use Cauchy's inequality in the exact form. With the grid estimate of Lemma~\ref{lem:pair_grid_evaluation}, the exact form on $T^0z$ is below $1.005$. Hence the erasure change costs at most $2\sqrt{1.005\cdot56}\cdot10^{-7}+56\cdot10^{-14}<.0000016$. Adding gives both inequalities.
\end{proof}

\begin{lemma}[Erasure on excluded lists]\label{lem:pair_excluded_list_erasure}
For $e$ supported on $\Omega$ at total length at most $r\le Y$, $\|Te\|^2\le(34r-33\cdot.21476)\|e\|^2$.
\end{lemma}
\begin{proof}
At full total $v$ the length available for integration in position $i$ is at most $r-v+u_i$ on the support, by Lemma~\ref{lem:pair_density}. Apply Cauchy's inequality in this position and sum. The sum of these lengths is $34r-33v$. By Definition~\ref{def:pair_test} every failure has $v>.21476$. This gives the bound, including the zero function.
\end{proof}

\begin{definition}[Quadratic losses]\label{def:pair_quadratic_losses}
Fix $\zeta\in\{0,.457\}$. Put $\Delta_{.457}:=.635\|f\|^2$ and $\Delta_0:=\Delta_{.457}+2.61\|f-u\|^2+.370\|u\|^2$.
\end{definition}

\begin{definition}[Linear terms]\label{def:pair_residual}
For $\zeta$ in Definition~\ref{def:pair_quadratic_losses} put $h_F:=TU-\gamma TF-\zeta((A_{11}+A_{12})TF+(A_{21}+A_{22})TR_1)$ and $h_U:=TR_1-\alpha TU+\zeta(A_{12}TF+A_{22}TR_1)$. Write $h_F^0,h_U^0$ for the same expressions with $T^0$ replacing $T$.
\end{definition}

\begin{lemma}[Expansion on the excluded set]\label{lem:pair_expand}
We have $\mathcal J_r+\zeta\mathcal N\ge\mathcal J(F,U)+\zeta E_*-2(Tf,h_F)-2(Tu,h_U)-\Delta_\zeta$.
\end{lemma}
\begin{proof}
Expand Definitions~\ref{def:pair_prime} and~\ref{def:pair_full}. The first two terms of $\mathcal J(F,U)$ give $2(TF,TU)-\|TU\|^2$. Replacing $F,U$ by $F-f,U-u$ and adding $2\zeta(Tz,A Tq)$ gives the linear terms of Definition~\ref{def:pair_residual}. For the quadratic part write $a,b$ for corresponding components of $Tf,Tu$ and set $d_{ij}:=\zeta D_{ij}$. The integrand is
$2ab-(1+\alpha)b^2-\gamma a^2+d_{11}a^2+2d_{12}a(a-b)+d_{22}(a-b)^2$.

By Cauchy's inequality in the erased variable, $a^2\le(Y-v)T_i(f^2)$ for $v\le Y$ and $b^2\le(X-v)T_i(u^2)$ for $v\le X$. Lemma~\ref{lem:pair_coeff} gives $34(Y-v)\gamma<.635$ and $34(X-v)\alpha<.370$ on the respective supports. For $\zeta=0$ use $2ab-b^2=a^2-(a-b)^2$. Dropping $a^2$ and applying Lemma~\ref{lem:pair_excluded_list_erasure} to $f-u$ gives the lower bound $-\Delta_0$ of Definition~\ref{def:pair_quadratic_losses} after integration and summation.

For $\zeta=.457$ and $v\le X$ one has $\gamma=0$. The diagonal entries are $d_{11}+2d_{12}+d_{22}>15$ and $d_{22}-1-\alpha>36$, and $|1-d_{12}-d_{22}|<9$ by Table~\ref{tab:pair_matrices} and Lemma~\ref{lem:pair_coeff}. The determinant is positive. At $v>X$ we have $b=0$, leaving at least $-\gamma a^2$. This gives the lower bound $-\Delta_{.457}$.
\end{proof}

\begin{definition}[Bands of prime lengths]\label{def:pair_bands}
Write $u_*(y):=\max(.23977-1.5y,.21479-.5y)$. Use $v_I,A_I$ on positions $I$. For $10\le a\le142$ integral put $b:=\min(a+1,142.5)$, $L_a:=1+\lfloor u_*(bh)/h\rfloor$, $U_a:=\lfloor u_*(ah)/h\rfloor$. Replace $U_{10}$ by $747$.
\end{definition}

\begin{definition}[Integer tests]\label{def:pair_integer}
At band $a$ put $q_I:=\sum_{i\in I}\lceil A_{\{i\}}(ah)/h\rceil$, $t_I:=\lfloor v_I/h\rfloor$. Omit $I$ for the full set. For $9\le a\le142$ put $w_a:=2+2\lfloor a/2\rfloor$ and $s_a:=\min(246,\lceil\max(1.8w_a,2.24w_a-40.48)\rceil)$. Require $q\ge L_a$, $t-q<s_a$ and either $q\le U_a$ or $t-q\ge s_{a-1}$.
\end{definition}

\begin{definition}[Omission tests]\label{def:pair_omit}
For $I=K\setminus\{i\}$ require $q_I\ge L_a$, $t_I\ge536$, $t_I-q_I<1.5b$ and either $q_I\le U_a$ or $t_I-q_I\ge1.5a$. Require also $t-q_I\ge s_a$. When $t-q_I-s_a\le a$, require $A_{\{i\}}(ah)=0$.
\end{definition}

\begin{definition}[First band]\label{def:pair_events}
On $\Omega$ take the first band passing a full or omission test, using index $9$ for a violation at $y\le.004$. Put $(a_1,\ldots,a_6):=(18,25,45,65,85,143)$. Write $\Omega_j$ for first index in $[a_j,a_{j+1})$, $1\le j\le5$, and $\Omega_0$ for index below $18$.
\end{definition}

\begin{definition}[Further tests]\label{def:pair_tail}
For $1\le j\le5$ write $\Omega_{\ge j}:=\bigcup_{i=j}^5\Omega_i$. For $a_j\le a\le142$ the further test at $j$ is $L_a\le q\le U_a$, with the upper endpoint replaced by $747$ at $a=a_j$.
\end{definition}

\begin{lemma}[Cover by integer tests]\label{lem:pair_cover}
Almost everywhere on $\Omega$ at $v<Y$ the index of Definition~\ref{def:pair_events} exists. Almost everywhere on $\Omega_{\ge j}$ a further test at $j$ holds for $v<Y$.
\end{lemma}
\begin{proof}
We refine the cover of excluded lists in Lemma~\ref{lem:pre_list_cover}. Use Definition~\ref{def:pair_bands}. If a band satisfies $q\ge L_a$ and $t-q<s_a$, take the least such $a$. At $a=10$ use $q\le v/h+34\le747$. At $a>10$ the preceding band has at least as large a $q$. Hence $q>U_a$ and $t-q<s_{a-1}$ would give both inequalities there. This proves the full test in Definition~\ref{def:pair_integer}.

For a violation at $.057$ one has $A(.057)>.1869>u_*(.057)$, even if a position was omitted. Thus at $a=142$ we have $q\ge L_a$ and $t-q<.0983/h<246=s_a$. Otherwise, apart from violations at $y\le.004$, Definition~\ref{def:pair_test} gives a set $I$ and $ah\le y\le bh$ with $v_I>.21476$, $A_I(y)>u_*(y)$ and $v_I-A_I(y)<1.5y$. Consequently $q_I\ge L_a$, $t_I\ge536$ and $t_I-q_I<1.5b$. If $I=K$, these imply the first two inequalities of the full test since $1.5b\le s_a$.

Suppose now that no full test holds. Take the first band with these three retained inequalities for this $I=K\setminus\{i\}$. As for the full test, $q_I>U_a$ and $t_I-q_I<1.5a$ would give the same three inequalities in the preceding band. Since $q\ge q_I\ge L_a$, the first paragraph gives $t-q\ge s_a$. Thus $t-q_I-s_a\ge q-q_I$. A nonempty list above $ah$ in position $i$ gives $q-q_I\ge a+1$ off the null set of equality at the cutoff. This proves Definition~\ref{def:pair_omit} almost everywhere.

In either case a test at $a$ implies $q\ge L_a$. On $\Omega_{\ge j}$ take the least $a\ge a_j$ with this last property. If $a>a_j$ and $q>U_a$, the preceding band would have it as well. This gives Definition~\ref{def:pair_tail}.
\end{proof}

\begin{definition}[Density bounds]\label{def:pair_density_bounds}
For $q_i=k$ in cell $j$ set $r:=j+1-k$. Let $c_0:=1$, $c_1=\cdots=c_a:=0$ and $d_0=\cdots=d_a:=1$. For $k>a$ set $c_k:=\min(1/a,(\ind_{k\le375}+\sum_{i=\max(1,k-375)}^{k-a}c_i)/(k-1))$ and $d_k:=\sum_{i=k-a}^{k-1}d_i/k$, rounding upward at each index to multiples of $10^{-12}$.
\end{definition}

\begin{lemma}[One-position majorant]\label{lem:pair_single_position_majorant}
On cell $j$ the density in physical length with $q_i=k$ vanishes for $r<0$. Otherwise it is bounded by $c_kd_{\max(0,r-1)}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pair_density} at cutoff $ah$. In cell units let $g$ be the density of the sum of a nonempty list with factors in $[a,375]$, with the residual density removed. Multiplication by the sum marks one factor and cancels its denominator. The choice of the marked factor cancels one factorial, so
$zg(z)=\ind_{a\le z\le375}+\int_{\max(0,z-375)}^{z-a}g(s)\d s$
for $z\ge a$. Without the upper cutoff induction in intervals of length $a$ gives $g(z)\le1/a$, as in the residual density estimate of Lemma~\ref{lem:pre_residual}. For $k-1<z\le k$ bound the integral on whole cells and use $z\ge k-1$. This gives $c_k$ in Definition~\ref{def:pair_density_bounds} as an upper bound on the mass. At zero use the empty list.

For $r$ in Definition~\ref{def:pair_density_bounds} the residual length in cell units is at least $\max(0,r-1)$, and negative $r$ is impossible. By Definition~\ref{def:pair_small_prime_factors}, $\rho$ is decreasing in the weak sense and $s\rho(s)=\int_{s-1}^s\rho(x)\d x$ for $s\ge1$ by differentiation and evaluation at one. Use the left endpoints of the $a$ equal pieces of this integral at $s=k/a$. This gives $\rho(k/a)\le d_k$ by induction. Multiplying the two bounds proves the claim.
\end{proof}

\begin{lemma}[Smallest bands]\label{lem:pair_smallest_bands}
Violations at $y\le.004$ contribute less than $4\cdot10^{-14}$ to each of $\|f\|^2,\|u\|^2$.
\end{lemma}
\begin{proof}
Take $b=.004(50/51)^s$, $a=50b/51$, $0\le s<768$. These bands reach below $\epsilon$. In the last band we may also record factors down to $a$ by Lemma~\ref{lem:pair_density} applied before imposing the cutoff $\epsilon$. The full length exceeds $.23377$ by $A_I(y)>u_*(y)$. On failure omit the position outside $I$, or a smallest position if $I=K$. The remaining $33$ positions have residual sum below $1.5b$. The omitted length is below $.05143$ for $F$ and $.02863$ for $U$, by the full support bounds and $A_I(y)>.23377$ in the omission case, and by $Y/34$ otherwise.

Majorize the residual test by $\exp(28.5-19T_I(a)/b)$ on the remaining positions. With $r=\exp(-19h/b)$ an upper bound for the one-position integral against $g_l^2$ is
$p_l(b):=\sum_jg_{lj}^2(b(1-r)r^j/19+51h\ind_{j\ge\lfloor a/h\rfloor}/950)$.
Indeed the first term integrates the empty list. For a nonempty list use density at most $1/a$ as in Lemma~\ref{lem:pair_single_position_majorant}, integrate the exponential over the residual length and multiply by the cell width.

For $W=F,U$ use $J=129,72$ respectively. Put $M_l:=\max_{j\ge584}|H_{W,l,j}|$. Taking the union over the bands and $34$ choices, then the triangle inequality over angles, bounds the norm by
$\sum_l M_l(34\cdot2384474784799\,h\sum_{j<J}g_{lj}^2\sum_b p_l(b)^{33})^{1/2}$,
since $\exp(28.5)<2384474784799$. Squaring gives upper endpoints $2.94\cdot10^{-14}$ and $2.06\cdot10^{-14}$. For example, enclose $\exp(-t)$ by $[0,10^{-40}]$ for $t>100$, and otherwise use the alternating series at $t/128$ through terms $50,51$ and raise to power $128$. The positive exponential follows by inversion. These bounds suffice for the two comparisons.
\end{proof}

\begin{definition}[Polynomials for a band]\label{def:pair_band_polynomials}
For angles $l,p$ use $0\le j<N$ and $0\le k\le j+1$. Put $P_{lp}(z,w):=\sum_{j,k} h g_{lj}g_{pj}c_k d_{\max(0,j-k)} z^{j+1-k}w^k$. Write $C_{m,r,q}$ for the coefficient of $z^rw^q$ in $P_{lp}^m$, with $l,p,a$ understood.
\end{definition}

\begin{definition}[Weighted integrals]\label{def:pair_charges}
For $W=F,U$ take $(J_W,\beta_W)=(713,.0015),(656,.02)$ respectively. Define $R_{W,j}(\zeta)$ as the integral on $\Omega_{\ge j}$, $v<J_Wh$ of $(v+34\beta_W)\sum_{i\in K}|h^0_{W,i}|^2/(u_i+\beta_W)$ with product measure $\tau$.
\end{definition}

\begin{lemma}[Sums for the squared norms]\label{lem:pair_norm_sum}
The full and omission integrals of $F^2,U^2,R_1^2$ admit upper bounds from $C_{34,r,q}$ and $C_{33,r,q}$, respectively, using moments through degree one.
\end{lemma}
\begin{proof}
Use the majorant of Lemma~\ref{lem:pair_single_position_majorant} in each position before expanding a square. In $m$ positions the sum of integer cell indices is $M=r+q-m$ in Definition~\ref{def:pair_band_polynomials}. For each angular pair and each $r,q$ use $C_{m,r,q}$ and run $j=0,\ldots,m-1$. Put $t'=M+j$. For $m=34$ keep $0\le t'<N$ satisfying Definition~\ref{def:pair_integer} at $t=t'$ and total $q$. Multiply by $I_{34,j,0}$ and the radial product $H_{W,l,t'}H_{W,p,t'}$ for $W=F,U,R_1$.

For $m=33$ take $t_I=t'$, $q_I=q$ satisfying the retained inequalities of Definition~\ref{def:pair_omit}. For each omitted cell $s\ge0$ use total index $t=t'+s+k<N$ with $k=0,1$, retaining $t-q_I\ge s_a$. Multiply by $34hg_{ls}g_{ps}$ by Lemma~\ref{lem:pair_density} and symmetry. For $t-q_I-s_a\le a$ multiply also by $d_s$ by Lemma~\ref{lem:pair_single_position_majorant} at zero recorded mass. Use the radial product at $t$ and weights $I_{33,j,0}-I_{33,j,1}$ and $I_{33,j,1}$ for $k=0,1$, respectively. Indeed at retained fraction $x$ the omitted fractional part gives carry one on a set of length $x$. Lemma~\ref{lem:pair_sum} gives both weights. Sum over both angular indices and the cells. Each density bound applies to a nonnegative square before expansion, allowing signed radial products.
\end{proof}

\begin{lemma}[Sums for the linear terms]\label{lem:pair_linear_term_sums}
Each $R_{W,j}(\zeta)$ of Definition~\ref{def:pair_charges} admits an upper bound from $C_{33,r,q}$ using moments through degree two and the further tests.
\end{lemma}
\begin{proof}
For a fixed $j$ take $a\ge a_j$, $m=33$ and $M=r+q-33$ from Lemma~\ref{lem:pair_norm_sum}. For $0\le M<J_W$ multiply $34 C_{33,r,q}$ by the integrated radial product of $h^0_{W,i}$ at retained total $h(M+i'+t)$, summed over $i'=0,\ldots,32$ against $B_{33}^*(i'+t)\d t$. Use Definitions~\ref{def:pair_residual} and~\ref{def:pair_erase_values}. Split the affine products at the interval endpoints as in Lemma~\ref{lem:pair_four}, now using powers zero, one and two of the price on each interval.

For the missing coordinate take all $k\ge0$ passing the further test at $j$ of Definition~\ref{def:pair_tail} at $q+k$. With $\beta=\beta_W/h$ the additional factor for this coordinate is
$h\sum_k c_k\sum_{s=\max(0,k-1)}^{J_W-M-1}d_{\max(0,s-k)}(1+(M+33+33\beta)/(s+\beta))$.
Indeed the retained length in cell units is at most $M+33$ and the missing length is at least $s$. Use Lemma~\ref{lem:pair_single_position_majorant} for the missing density. The stated range contains every possible cell below the total cutoff. This upper bound depends only on $M,q$ and is applied before expansion of the square. Summing over both angular indices, $r,q$ and the bands suffices by Lemma~\ref{lem:pair_cover}.
\end{proof}

\begin{definition}[Cyclic coefficient sums]\label{def:pair_cyclic}
For band $a$ take $c=.2$ if $a<18$ and $.085$ otherwise, $s=1-\min(c,5/(a+4))$, $t=.996$ and $A$ the coefficient array of $P_{lp}(sz,tw)$ with $z$-degree below $512$. Use periods $512,1024$ in $z,w$. Write $s_0:=\sum A_{ij}$ and $M_0:=512\cdot1024$.
\end{definition}

\begin{lemma}[Upper sums and rounding]\label{lem:pair_cyclic}
In Lemmas~\ref{lem:pair_norm_sum} and~\ref{lem:pair_linear_term_sums} one may use the cyclic powers of $A$ divided at $(r,q)$ by $s^rt^q$ for an upper bound before rounding.
\end{lemma}
\begin{proof}
All terms required satisfy $q\le747$ and $r<512$. Indeed in the norm sums $r+q<N+m$ and $q\ge L_a$. In the further test $M<J_W$ and $M+k-1<J_W$ for its omitted cell, so $r\le N+33-L_a$. In both cases $L_a\ge466$. Truncating the input therefore retains every needed term. The cyclic power includes also terms from indices $(r+512i,q+1024j)$ with nonnegative $i,j$ and $i+j>0$, with multiplier $s^{512i}t^{1024j}$. For each fixed collection of input cells these terms have a common nonnegative factor independent of the angular pair. Summing over that pair gives a square at the output length with the input angular factors, also for the retained linear combinations. All tests and multipliers use the output indices. Thus the extra contributions are nonnegative.

For completeness write $Z$ for the computed transform of $A$. At each coefficient before division a rounding allowance is
$e_m:=6\cdot10^{-11}s_0\sum_\omega (|Z_\omega|+\zeta_0s_0)^{m-1}/M_0$.
One may double the sum over the stored half of the frequencies. To see this, form the entries by positive products, using the upward integer recurrences of Definition~\ref{def:pair_density_bounds} and repeated multiplication for powers. Fewer than $1300$ operations per input give error below $2\cdot10^{-13}s_0$ in sum. The proof of Lemma~\ref{lem:pair_fft} gives forward error below $10^{-12}s_0$ including this amount. Use the difference of two $m$th powers, with $m\le34$. The forward error costs at most $34\cdot10^{-12}$ times the sum in the allowance including $s_0/M_0$. The repeated complex products and the inverse cost less than $10^{-11}$ times that sum by Lemma~\ref{lem:pair_fft}, since $|Z_\omega|\le(1+\zeta_0)s_0$. This leaves room for rounding in the positive error sum even with $M_0$ additions.
\end{proof}

\begin{definition}[Loss bounds in millionths]\label{def:pair_loss_vectors}
Put $M:=(.0000064,.00445,.12524,.52881,10.657)$, $V(0):=(383,202,131,93,69)$ and $V(.457):=(741,398,258,185,137)$. Write $m_j:=\int_{\Omega_j} f^2\d\tau$ for $1\le j\le5$.
\end{definition}

\begin{lemma}[Costs of exclusion]\label{lem:pair_costs}
In millionths, $(\|f\|^2,\|u\|^2,\|f-u\|^2)<(11.316,.2374,11.115)$, $m_j<M_j$, $R_{F,j}(\zeta)<V_j(\zeta)$ and $R_{U,1}(\zeta)<.372$.
\end{lemma}
\begin{proof}
For each $a=10,11,\ldots,142$ use the two sums of Lemma~\ref{lem:pair_norm_sum} and from $a=a_j$ the sums at $j$ of Lemma~\ref{lem:pair_linear_term_sums}. Use Lemma~\ref{lem:pair_cyclic} with multiplicity two for $p<l$ as in Lemma~\ref{lem:pair_grid_evaluation}. For each computed cyclic coefficient $z$ propagate $e_m+5\cdot10^{-12}|z|$ through the norm sums with absolute radial products. For the further tests use $e_{33}+5\cdot10^{-11}|z|$ with absolute values of each product of affine coefficients and prices. Also propagate $5\cdot10^{-12}(|z|+e_{33})$ through their full absolute sums as in Lemma~\ref{lem:pair_diagonal_arithmetic} for the formation of the affine coefficients.

In the norm sums group the carries at fixed total cell and rounded mass. For a full test at most $748$ masses enter at a cell. In an omission test fix the output cell. For each $536\le t_I<713$ the difference $t_I-q_I$ is between $-33$ and $1.5b$. At $a=10$ this allows at most $50$ integers. Otherwise there are at most two choices of $q_I$ from $[L_a,U_a]$ and at most two further choices from $1.5a\le t_I-q_I<1.5b$. Including both carries gives at most $2\cdot177\cdot50$ summands. Sum separately over cells, angles and bands. In the further tests sum $d_{\max(0,s-k)}$ and its quotient by $s+\beta$ over $s$ by positive addition, then sum over $k$ and group by $M$ before taking the radial product. Each sum uses at most $1024$ indices. These counts give fewer than $40000$ operations on any path including the powers of Definition~\ref{def:pair_cyclic}. The allowances therefore cover the remaining operations by Lemma~\ref{lem:pair_diagonal_arithmetic}.

For the three squared norms the sums in millionths are below $(11.264,.23443,11.0622)$. The respective rounding errors in the same units are below $(.0513,.00286,.0515)$. For $10\le a<18$ the first two bounds including errors in original units are $3.15\cdot10^{-14}$ and $.43\cdot10^{-14}$. Add Lemma~\ref{lem:pair_smallest_bands}, using $(f-u)^2\le2f^2+2u^2$ for the third norm.

For the five ranges of Definition~\ref{def:pair_events} the sums for $m_j$ including errors in millionths are below $(.00000631,.004444,.125237,.528801,10.65641)$. For each $R_{F,j}$ start at $a_j$ with upper cutoff $747$, then use $U_a$ through $a=142$. At $\zeta=0,.457$ respectively the resulting sums including errors are below $(382.04,201.48,130.27,92.82,68.11)$ and $(740.62,397.63,257.36,184.79,136.76)$. Those for $R_{U,1}$ are below $.3717,.3577$. All these comparisons use millionths. Apply Lemma~\ref{lem:pair_cover} to each range and compare with Definition~\ref{def:pair_loss_vectors}.
\end{proof}

\begin{definition}[Weights for the five ranges]\label{def:pair_range_weights}
For $\zeta=0,.457$ respectively take $(l_1,\ldots,l_5)$ equal to $(5300,127,17,6.8,2.55)$ and $(7300,178,24,9.5,3.6)$. Put $c_1:=1/l_1$ and $c_j:=1/l_j-1/l_{j-1}$ for $2\le j\le5$. Write $e_1:=\ind_{\Omega_{\ge1}}$.
\end{definition}

\begin{lemma}[Linear terms on the five ranges]\label{lem:pair_linear_ranges}
In millionths, $2|(T(e_1f),h_F^0)|$ is below $66.92,94.22$ for $\zeta=0,.457$, respectively, and $2|(T(e_1u),h_U^0)|<.595$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:pair_residual} and~\ref{def:pair_charges}. Write each pairing as an integral on the full set of positions by integrating first in the erased variable. By Cauchy's inequality with weights $u_i+\beta_W$, the square of $\sum_i h_{W,i}^0$ is at most the integrand defining $R_{W,j}$. The supports in Definition~\ref{def:pair_radial} give the cutoffs $J_Wh$. For $U$ another application of Cauchy's inequality gives the bound $2\sqrt{.2374\cdot.372}<.595$ in millionths by Lemma~\ref{lem:pair_costs}.

For $F$ use Definition~\ref{def:pair_range_weights}. Each $c_j$ is positive since the $l_j$ decrease.
We have
\[
 2|(T(e_1f),h_F^0)|
 \le \sum_{j=1}^5(l_jm_j+c_jR_{F,j}(\zeta))
 <10^{-6}\sum_{j=1}^5(l_jM_j+c_jV_j(\zeta)).
\]
The first step follows from $2|xy|\le l_jx^2+y^2/l_j$ on $\Omega_j$ and $\sum_{i\le j}c_i=1/l_j$, since the integral over $\Omega_{\ge i}$ contains $\Omega_j$ for $i\le j$.
The last step follows from Lemma~\ref{lem:pair_costs}. Substitution from Definition~\ref{def:pair_loss_vectors} gives $239281673413/3575843750<66.92$ at $\zeta=0$. At $\zeta=.457$ the corresponding sum is $4186947019393/44439480000<94.22$.
\end{proof}

\begin{lemma}[Linear loss]\label{lem:pair_linear_loss}
The sum $2|(Tf,h_F)|+2|(Tu,h_U)|$ is below $.000070$ for $\zeta=0$ and below $.000097$ for $\zeta=.457$.
\end{lemma}
\begin{proof}
By the estimates for $a<18$ and $y\le.004$ in the proof of Lemma~\ref{lem:pair_costs}, the integrals of $f^2,u^2$ on $\Omega_0$ are below $.072\cdot10^{-12},.045\cdot10^{-12}$, respectively. Apply Lemma~\ref{lem:pair_excluded_list_erasure} with $r=Y,X$ to the two restricted functions. The multipliers for squared norms are below $2.61,1.838$. For the terms with prices use $\|\sqrt\gamma Te\|^2\le.635\|e\|^2$ for the first support and $\|\sqrt\alpha Te\|^2\le.370\|e\|^2$ for the second by Lemma~\ref{lem:pair_coeff} as in Lemma~\ref{lem:pair_expand}. By Lemma~\ref{lem:pair_four}, $\|TU\|\le\|TF\|+\|TR_1\|<1.205$. By Table~\ref{tab:pair_matrices} and Definition~\ref{def:pair_residual} the two bounds for the linear functionals before doubling are
$\sqrt{2.61}(1.205+.507\cdot1.008+.069\cdot.197)+\sqrt{.635\cdot.005492}<2.86$
and
$\sqrt{1.838}(.197+.043\cdot1.008+.039\cdot.197)+\sqrt{.370\cdot.005271}<.39$.
The initial contribution in millionths is therefore at most $2(2.86\sqrt{.072}+.39\sqrt{.045})<1.71$.

On $\Omega_{\ge1}$ replace $h_W$ by $h_W^0$. The price terms agree by Lemma~\ref{lem:pair_four}, and each column changes by less than $2\cdot10^{-7}$ in norm by Lemma~\ref{lem:pair_high} and the same coefficient bounds. By Lemmas~\ref{lem:pair_excluded_list_erasure} and~\ref{lem:pair_costs} the total error in millionths is below $.0004(\sqrt{2.61\cdot11.316}+\sqrt{1.838\cdot.2374})<.003$. Add $1.71+.003+.595$ to $66.92$ and $94.22$ by Lemma~\ref{lem:pair_linear_ranges}. The sums are below $70$ and $97$.
\end{proof}

\begin{lemma}[Two masses]\label{lem:pair_total}
We have $.97557<\mathcal D<.9764312$ and $1.0007<\mathcal N<1.0028$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:pair_grid_evaluation} and~\ref{lem:pair_perturb} give $.97557<D_*<.976058$ and $1.001116<E_*<1.001330$. Write $m=\|f\|^2$, $n=\|u\|^2$, $j=\|f-u\|^2$. In Definition~\ref{def:pair_full} substitute $2(f,f-u)=m+j-n$. The coefficients of $m,n,j$ in $\mathcal D-D_*$ are $(109070345611,1016920145254,202977119110)/10^{10}$ by Table~\ref{tab:pair_matrices}. All are positive. By Lemma~\ref{lem:pair_costs} this difference is less than $(10.908\cdot11.316+101.693\cdot.2374+20.298\cdot11.115)10^{-6}<.0003732$. Addition gives both bounds on $\mathcal D$.

In Definition~\ref{def:pair_residual} write $C(\zeta):=2(Tf,h_F)+2(Tu,h_U)$. The difference $C(0)-C(.457)$ equals $2\cdot.457(Tz,A Tq)$ since the terms independent of $\zeta$ cancel. By Lemma~\ref{lem:pair_linear_loss} this gives $|2(Tz,A Tq)|<.000167/.457<.000366$.

By Lemma~\ref{lem:pair_feasible}, $D$ is positive definite. Apply Lemma~\ref{lem:pair_excluded_list_erasure} to both components of $D^{1/2}q$ at $r=Y$. This gives $0\le(Tq,D Tq)\le2.61(q,Dq)$. The coefficients of $m,n,j$ in $(q,Dq)$ are $D_{11}+D_{12},-D_{12},D_{22}+D_{12}$. They are positive by Table~\ref{tab:pair_matrices}. Substitution of Lemma~\ref{lem:pair_costs} gives $(q,Dq)<.000395$. Subtracting $.000366$ from the lower bound on $E_*$ and adding $.000366+2.61\cdot.000395$ to its upper bound prove the two bounds on $\mathcal N$.
\end{proof}

\begin{lemma}[Combined lower bound]\label{lem:pair_combined}
We have $\mathcal J_r>.9884545\mathcal D$ and $\mathcal J_r+.457\mathcal N>1.457010\mathcal D$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pair_costs}, in millionths $\Delta_{.457}<.635\cdot11.316<7.2$ and $\Delta_0<.635\cdot11.316+2.61\cdot11.115+.370\cdot.2374<37$. Adding the linear losses of Lemma~\ref{lem:pair_linear_loss} gives upper bounds $.0001042$ and $.000107$, respectively. At $\zeta=0$ Lemmas~\ref{lem:pair_expand} and~\ref{lem:pair_four} give $\mathcal J_r>.965265-.000107=.965158$. This exceeds $.9884545\cdot.9764312$, proving the first inequality by Lemma~\ref{lem:pair_total}.

For $\zeta=.457$ use $E_*>1.001116$ from the proof of Lemma~\ref{lem:pair_total}.
We have
\[
 \mathcal J_r+.457\mathcal N
 >.965265+.457\cdot1.001116-.0001042
 >1.457010\cdot.9764312
 >1.457010\mathcal D.
\]
The first step follows from Lemma~\ref{lem:pair_expand} and the lower bound on $\mathcal J(F,U)$ in Lemma~\ref{lem:pair_four}.
The second step follows from $1.422670812-1.457010\cdot.9764312=789288/10^{12}$.
The last step follows from Lemma~\ref{lem:pair_total}.
\end{proof}

\begin{definition}[Moduli for the short intervals]\label{def:pair_edge}
Put $t_0:=.531572$, $a:=.42632$, $r_*:=.14734$ and $w_*:=.139481$. Take $\mathcal Q^*(.531570)$ and its enlargements $\mathcal B(t_0)$ from Definition~\ref{def:pre_restricted}. For $b_*\in\mathcal B(t_0)$ write $\theta:=\log_x b_*$ and $\lambda_*:=2\theta-1$.
\end{definition}

\begin{definition}[Discrepancy]\label{def:pair_discrepancy}
Use $\mathcal E(\mathcal B)$ of Definition~\ref{def:pre_distribution}. The absolute discrepancies from the mean on units, maximized over classes formed from boundedly many unit choices per prime and summed over $\mathcal B$ with any fixed divisor power, must be $O_A(x(\log x)^{-A})$ for every $A>0$. A coherent class fixes one choice per prime.
\end{definition}

\begin{definition}[Convolution]\label{def:pair_convolution}
Use a coefficient $\alpha_0$ at $M=x^w$, $0\le w\le w_*$, and smooth factors $\psi_i(n)=W_i(n/N_i)$ as in Definition~\ref{def:pre_coefficient_scales}. Require $MN_1N_2N_3\asymp x$ and $N_iN_j\ge x^{1-a-o(1)}$ for $i\ne j$. Take $D_0:=\alpha_0*\psi_1*\psi_2*\psi_3$ supported in $[x/2,3x]$.
\end{definition}

\begin{definition}[Primitive characters]\label{def:pair_conductor}
In Definition~\ref{def:pair_edge} write $b_*=df$ for a character of conductor $f>1$. Set $\nu:=\log_x f$, $U_*:=\theta-\nu$ and use $f\sim F_0$. Write $\alpha_d(m):=\alpha_0(m)\ind_{(m,d)=1}$. Use the smooth weights and dyadic convention of Definition~\ref{def:hybrid_scales}.
\end{definition}

\begin{lemma}[Small conductors]\label{lem:pair_small}
For a coherent class the sum over $\mathcal B(t_0)$ of the absolute contributions of $f\le x^{.4998}$ to the discrepancies of $D_0$ is at most $x^{.9998+o(1)}$.
\end{lemma}
\begin{proof}
Orthogonality removes the principal character. Fix $d,F_0$ in Definition~\ref{def:pair_conductor}. Since $df$ is squarefree, a primitive character modulo $f$ induces the character on $df$ by restricting to integers coprime to $d$. By Lemma~\ref{lem:hybrid_smooth} at frequency zero the three smooth sums in Definition~\ref{def:pair_convolution} have product of absolute values at most $x^{o(1)}\sqrt{x/M}$.

For a primitive character $\chi$ modulo $f$ put $S_\chi(t):=\sum_m\alpha_d(m)\chi(m)m^{\mathrm i t}$. Integrate the derivative of $|S_\chi|^2$ from zero to $t$ and average for $|t|\le1$. This gives $|S_\chi(0)|^2\ll\int_{-1}^1(|S_\chi(t)|^2+|S'_\chi(t)|^2)\d t$. Apply Lemma~\ref{lem:hybrid_fixed} with fixed modulus one, varying scale $F_0$, $T=1$ and $L\asymp M$ covering the support. Both coefficient squares sum to at most $Mx^{o(1)}$, including the logarithm from differentiation. Hence the sum of $|S_\chi(0)|^2/\varphi(f)$ is at most $x^{o(1)}(F_0^2+M)M/F_0$.

The sum of $1/\varphi(f)$ over these characters is $O(F_0)$. Cauchy's inequality now bounds the block by $x^{o(1)}\sqrt{x(F_0^2+M)}/\varphi(d)$ by the mean square in Lemma~\ref{lem:pre_small_conductors}. Sum over the dyadic ranges and use $M\le x^{.139481}$ and $\sum_{d\le x}1/\varphi(d)\le x^{o(1)}$.
\end{proof}

\begin{definition}[Divisor of the conductor]\label{def:pair_split}
For $f>x^{.4998}$ put $y_0:=\lambda_*-2U_*/3+.000005$. For a divisor $b'$ of $b_*$ with $|\log_x b'-y_0|\le2\epsilon$ put $r:=(b',f)$, $q:=f/r$ and $s':=\log_x r$. Use $r\sim R_0$, $q\sim Q_0$.
\end{definition}

\begin{lemma}[Divisor bounds]\label{lem:pair_split}
Definition~\ref{def:pair_split} is possible with $s'>2\nu-1+.0000049$, $5s'+w<\nu$ and $3s'+\nu+3U_*+2w<.999982$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:pair_edge}, $t_0-10^{-7}\le\theta\le t_0$ and $0\le U_*<.031772$. Thus $.041<y_0<.064$ and $\theta-y_0>.46$. In the two parts of lengths $\theta-y_0,y_0$ put the primes of length at least $.057$ in the first part. Their total is at most $2(.1869)$ by Definition~\ref{def:pair_test} on the two lists. Place the other primes in decreasing order as in the two-part split of Lemma~\ref{lem:pre_two_parts}.

At a failure of length $\epsilon<y<.057$ each unused length is less than $y$. The sum of the placed lengths and the failing length is at most $A_1(y)+A_2(y)$ for the two lists. Hence $\theta<A_1(y)+A_2(y)+y$. The two maxima in the list conditions have sum at most $\max(.531570,.52497,.49999+y)$ since either total is at most $Y$. Subtracting $2y$ gives a bound below $\theta$, a contradiction. At a later failure the unused total is at most $2\epsilon$, so the product in the second part supplies $b'$.

Removal of a divisor of $d$ gives $y_0-U_*-2\epsilon\le s'\le y_0+2\epsilon$. The lower bound exceeds $.010$ and $2\nu-1+.0000049$ since $2\nu-1=\lambda_*-2U_*$. Also $5s'+w\le5(.063149+2\epsilon)+w_*<.456<\nu$.
We have
\[
 3s'+\nu+3U_*+2w\le 7\theta-3+.000015+6\epsilon+2w
 \le 7t_0-3+.000015+6\epsilon+2w_*<.999982 .
\]
The first step follows from the upper bound on $s'$ and $\nu+U_*=\theta$.
The second step follows from the bounds on $\theta,w$.
The last step follows from substitution, giving $.999981006$.
\end{proof}

\begin{definition}[Frequency sums]\label{def:pair_frequencies}
Use the sums $\mathcal K_f$ and $T_{r,q}$ of Definitions~\ref{def:pre_cubic}--\ref{def:pre_cubic_reciprocal} with coefficient $\alpha_d$, three smooth frequency factors at $H_i\ge1$ and unit $a_{rq}$ fixed modulo $r$ for fixed $r$. Write $Z_0:=MH_1H_2H_3$ and $\eta_0:=5\cdot10^{-7}$.
\end{definition}

\begin{lemma}[Distribution of the convolution]\label{lem:pair_cubic}
The convolution $D_0$ in Definition~\ref{def:pair_convolution} belongs to $\mathcal E(\mathcal Q^*(.531570))$.
\end{lemma}
\begin{proof}
For a coherent class in Definition~\ref{def:pair_discrepancy} it remains by Lemma~\ref{lem:pair_small} to treat $f>x^{.4998}$. Fix $d$ and the dyadic ranges in Definitions~\ref{def:pair_conductor} and~\ref{def:pair_split}, choosing one $b'$ per modulus. For each primitive character modulo $f$, the common factor $d$ restricts all four arguments to units modulo $d$.

In the three smooth sums remove coprimality to $d$ by M\"obius inversion with $l_i\mid d$. Put $t:=l_1l_2l_3$. For primitive $\chi$ modulo $f$ use the Fourier transform and Gauss sum of Definitions~\ref{def:pre_transform} and~\ref{def:pre_cubic}.
We have
\[
 \sum_{l_i\mid n} W_i(n/N_i)\chi(n)
 =\frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h_i\ne0}\overline{\chi(h_i)}\widehat W_i(h_iN_i/(l_i f)).
\]
The first step follows from Poisson summation on residue classes modulo $f$ after writing $n=l_i n'$. The zero frequency vanishes because $\chi$ is primitive and $f>1$.

Each $N_i\le x^{a+o(1)}$ by the complementary pair bound, so $F_0/N_i\ge x^{.4998-a-o(1)}$. Rapid decay permits smooth dyadic ranges $1\le H_i\ll x^{\eta_0}l_iF_0/N_i$ with arbitrary power saving in the tail. Using Lemma~\ref{lem:pre_separation}, separate $f/F_0$ by integrating the derivative in this variable from $1$ to $f/F_0$. The derivative on a factor introduces a bounded scalar times its argument times the derivative of its Fourier transform, so all separated weights satisfy Definition~\ref{def:hybrid_scales}. Only a restriction on the moduli remains.

Fix the product $\sigma_0$ of the three signs and let $a_f$ be the given residue modulo $f$. The character multiplier besides the three Gauss sums is $\chi(tm)\overline{\chi(\sigma_0 a_f|h_1h_2h_3|)}$. Summation with weight $1/\varphi(f)$ gives $f\mathcal K_f(\sigma_0 a_f|h_1h_2h_3|/(tm))$. Since $(d,f)=1$, the unit $\sigma_0 a_f/t$ is fixed modulo $r$ at fixed $r$. The three scalar factors from Poisson summation contribute $N_1N_2N_3/(tf^3)$. Multiplication by $f/\varphi(d)$ and the relation $MN_1N_2N_3\asymp x$ bound the block by
$x^{1+o(1)}\sum_{r,q}|T_{r,q}|/(\varphi(d)MtF_0^2)$
with Definition~\ref{def:pair_frequencies}.

By Lemma~\ref{lem:pair_split}, $R_0^4 M\le Q_0$. The frequency bounds give $Z_0\ll x^{3\eta_0}F_0^3tM^2/x$. Hence $\log_x(R_0Z_0/Q_0^2)\le3s'+\nu+3U_*+2w-1+3\eta_0+o(1)<0$ since $t\le d^3$. The first inequality uses $5s'+w<\nu$ with fixed slack. For the second, the exponent of $R_0F_0^3/Q_0^2$ is $3s'+\nu+o(1)$, and $3\eta_0<1-.999982$. Here $r>1$, $rq$ is squarefree and the separated coefficients are independent of $r,q$. Thus Lemma~\ref{lem:pre_cubic} gives $\sum_{r,q}|T_{r,q}|^2\le x^{o(1)}R_0 Q_0^2Z_0$. The restriction left by separation can be dropped after taking absolute values and squaring the frequency sums.

Write $B_*$ for the resulting block bound divided by $x/\varphi(d)$.
We have
\[
 B_*^2\le x^{o(1)}\frac{F_0R_0Q_0^2Z_0}{M^2t^2F_0^4}
 \le x^{3\eta_0+o(1)}\frac{F_0^2}{xR_0t}
 \le x^{-.0000034+o(1)} .
\]
The first step follows from Cauchy's inequality over $O(F_0)$ pairs and the mean square bound.
The second step follows from the estimate for $Z_0$ and $R_0Q_0\asymp F_0$.
The last step follows from $s'>2\nu-1+.0000049$ and $t\ge1$.

The number of blocks at fixed $d$ and the sum of $1/\varphi(d)$ are $x^{o(1)}$. Independent uniform choices at the primes attain a maximizing class with probability at least $x^{-o(1)}$ by the divisor bound. The power saving absorbs the reciprocal probability and the divisor weights. Transfer to the original moduli by Lemma~\ref{lem:pre_lifting} and the enlargement in Definition~\ref{def:pre_restricted}, since $|D_0|\le x^{o(1)}$ on its support and the enlargement leaves exponent at least $.0000019$.
\end{proof}

\begin{definition}[Three counts]\label{def:pair_counts}
Fix a shift $h_i$ of Definition~\ref{def:pair_additional_shifts}. Take squarefree $m\in[x+h_i,2x+h_i)$ with all primes above $x^{r_*}$ and all divisor sizes $\log_m d$ low (below $a$) or high (above $1-a$). Use $U_0,J_0,K_0$ of Definition~\ref{def:pre_counts} on this set and zero elsewhere. Put $\Psi:=U_0+2J_0-6K_0$.
\end{definition}

\begin{lemma}[Values on prime factors]\label{lem:pair_values}
The function $\Psi$ is one on primes in the interval, $-24$ on five primes with all pairs low in Definition~\ref{def:pair_counts}, and zero elsewhere.
\end{lemma}
\begin{proof}
The three counts are the sum of M\"obius values on low divisors, the number of unordered partitions into three nonempty low blocks and the number of high triples with all pairs low. We check the signs in Lemma~\ref{lem:pre_signs} at the cutoffs of Definition~\ref{def:pair_edge}. A high singleton leaves all subsets of its complement low. The alternating sum then vanishes unless the complement is empty, and both other counts vanish.

Otherwise all singletons are low. Since $3r_*>a$, every triple is high for sufficiently large $x$. Hence there are at most five primes, and two are impossible since $2a<1$. For three primes the counts are $(-2,1,0)$. For four, one edge of each complementary pair is high. The three high edges intersect pairwise. A triangle would leave the fourth length below $(3a-1)/2=.13948<r_*$ by adding its three inequalities. Thus the high edges form a star. Each low edge gives a partition and the three leaves form the unique counted triple, giving $(0,3,1)$. For five, every pair is low by complementation. Choosing a singleton and pairing the other four gives $15$ partitions, hence the counts are $(6,15,10)$. Substitution gives $0,0,-24$ in the three cases.
\end{proof}

\begin{lemma}[Distribution of the test]\label{lem:pair_test_distribution}
For Definition~\ref{def:pair_counts}, $\Psi\in\mathcal E(\mathcal Q^*(.531570))$.
\end{lemma}
\begin{proof}
By the variable endpoint bounds in Lemmas~\ref{lem:pre_variable_smooth} and~\ref{lem:pre_variable_groups} the lower endpoints for one smooth factor and for two groups are $2t_0-.749993=.313151$ and $.30+4(t_0-.5)+.000030=.426318$. Separate the central products as in Lemma~\ref{lem:pre_central}. Indeed $7r_*>1$, $r_*>.10$ and $a+.538<1$, so the bounds for repetitions and boundary strips apply. The excluded middle divisors give two groups of exponents at least $a-o(1)>.426318$. The remaining rough factors expand into free smooth factors and pieces of exponent at most $r_*+o(1)$. With at most three expansions, each group of exponent at least $.426318$ contains a factor of exponent at least $.019$ with the required Siegel--Walfisz property by the same separation.

In $U_0$ mark the primes of a low divisor. In $K_0$ set aside the first prime of the marked triple below size $.215$ in a fixed ordering. It exists since $2(.215)>a$. The other two primes form a low pair. In either case start with the low marked product and adjoin the small pieces of the remaining rough factor as in the distribution of the three counts in Lemma~\ref{lem:pre_central}. A first crossing of $a$ has exponent at most $a+r_*+o(1)<1-a$, so the two groups suffice. Without a crossing the free exponent is at least $1-a-.215-o(1)>.313151$.

In $J_0$ expand the three blocks separately. A pair of free factors in the middle range permits two groups. If a free pair is low, restore the small pieces of its two blocks until the first crossing, since the original pair is high. In the remaining case all free pairs have exponent at least $1-a-o(1)$. Adding gives residual exponent at most $(3a-1)/2+o(1)<w_*$. Apply Lemma~\ref{lem:pair_cubic} to the three free factors with all remaining pieces in the coefficient. The logarithmic number of boxes is absorbed by choosing the logarithmic saving on each box as in the separation lemma. Linearity gives the result.
\end{proof}

\begin{definition}[Revised diagonal]\label{def:pair_revised_diagonal}
For $i\le k$ put $t_{ki}:=e_k+2X-e_{i-1}+.000002$. In $C_k$ of Definition~\ref{def:pair_blocks} replace $C_{kS_i}$ by $1/(1-.0127)$ when $.5315<t_{ki}\le t_0$. Denote the resulting diagonal by $C'_k$.
\end{definition}

\begin{lemma}[Upper comparison]\label{lem:pair_diagonal_upper_bound}
In Definition~\ref{def:pair_revised_diagonal} one has $H_k\le C'_k$ for every $k$.
\end{lemma}
\begin{proof}
For a changed entry the sum of the right endpoints of $S_i,E_k$ is at most $.531570$. By Lemma~\ref{lem:pair_interval_forms} the lists satisfy the hypotheses of Definition~\ref{def:pair_edge}. Use the short test of Definition~\ref{def:pre_short} with cutoff $.0799$, value one on a prime, $-24$ on five factors with all pairs low and zero otherwise. If every pair is low, the other four sizes sum to less than $2a$, so each size exceeds $1-2a>r_*$. Thus on the shifted interval this function equals $\Psi$ for large $x$ by Lemma~\ref{lem:pair_values}. The boundary has measure zero. Lemma~\ref{lem:pair_test_distribution} gives the required discrepancy estimate, since the shifted classes allow boundedly many choices per prime.

For five such sizes each $u$ satisfies $1+3u<4a$ by adding its four pair inequalities, so $.14<u<.24$. Each pair exceeds $1-3a/2>.35$ by the three inequalities on the complementary triple. Each triple exceeds $1-a>.46004$. By the mark weights in Definitions~\ref{def:pre_exterior_marks} and~\ref{def:pre_list_norm} the additional marks vanish and the first coordinate is $1+\sum_i(2u_i-.92)=-1.6$. Thus the squared norm of the exterior vector is $2.56$.

Put $t:=5a-2$ and let $m_5$ be the mass of these lists under the measure of Definition~\ref{def:pre_sizes}. For the largest two sizes $y\ge z$ write the other three as $z-u_j$. Put $v:=a-y-z$ and $b':=y-z$. As in the volume bound of Lemma~\ref{lem:pre_five_volume}, $5v+3b'+2\sum_j u_j=t$, with nonnegative variables. Solve for $y=(a-v+b')/2$ and $z=(a-v-b')/2$. In the four coordinates $y,z,z-u_1,z-u_2$ the absolute Jacobian in $v,b',u_1,u_2$ is therefore $1/2$. Eliminating $u_3$ gives the simplex $5v+3b'+2u_1+2u_2\le t$. There are $5\cdot4$ choices of the two largest labels. Thus the labelled volume is at most $20t^4/(2\cdot4!\cdot5\cdot3\cdot2^2)=t^4/144$.

The logarithm of the product of the sizes is concave, so its minimum occurs at a vertex. When only $v$ is positive the five sizes are equal. When only $b'$ is positive four sizes are $(1-a)/3$. When just one $u_j$ is positive four sizes are $a/2$. The least vertex product is $(1-2a)(a/2)^4$ by comparison with $5^{-5}$ and $(4a-1)(1-a)^4/3^5$ at $a=.42632$.

For the mass, the reciprocal product is the density in four independent sizes. Removing the labels divides the integral by $5!$ because all orderings have equal measure. Let $C^*$ be the cost of this test in Definition~\ref{def:pre_cost}.
We have
\[
 C^*-1=\frac{24^2m_5}{2.56}
 \le\frac{t^4}{76.8(1-2a)(a/2)^4}
 <.012837<\frac{.0127}{1-.0127}.
\]
The first step follows from the value and squared norm on the only nonzero composite row.
The second step follows from the volume and product bounds after division by $5!$.
The third step follows from substitution, giving $114415176572265625/8912996935613383212$.
The last step follows by multiplication by $1-.0127>0$.

By Lemmas~\ref{lem:pre_common} and~\ref{lem:pre_diagonal} the short tests share one exterior vector. Thus the other short functions and all exterior entries in the comparison of Lemma~\ref{lem:pre_gram} are unchanged. Apply the normalization of Lemma~\ref{lem:pair_interval_forms}, including the orthogonal replacements for null columns, to obtain $H_k\le C'_k$.
\end{proof}

\begin{definition}[Change of the prime form]\label{def:pair_gain}
Continue $x_j$ by zero for $j>909$. Put $\omega_i:=x_{i+261}+x_{i+262}+x_{i+263}$ and let $\omega$ be $\omega_i$ on $S_i$, zero elsewhere. Put $\alpha':=\alpha-.11014\omega$ and $\mathcal J'_r:=\mathcal J_r+.11014\|\sqrt\omega\,T(U-u)\|^2$.
\end{definition}

\begin{lemma}[Improved comparison]\label{lem:pair_improved_comparison}
Lemma~\ref{lem:pair_weight_realization} holds with $\mathcal J'_r$ in place of $\mathcal J_r$ throughout.
\end{lemma}
\begin{proof}
By Definition~\ref{def:pair_interval}, $10^6t_{ki}=524972+25(k-i+1)-10\ind_{k=909}$. Thus the changed entries have precisely $261\le k-i\le263$. Here $\rho_k=0$ and the index in the original array of Definition~\ref{def:pre_short_multipliers} was $\lceil(t_{ki}-.5315)/.00025\rceil=1$. In Definition~\ref{def:pair_price} the short coefficient changes from $.12284$ to $.0127$, both exact multiples of $10^{-16}$. Consequently its weighted sum is $\alpha'$ of Definition~\ref{def:pair_gain}, still positive on every short interval. The exterior coefficients do not change.

Use $H_k\ge\rho_k I$ from Lemma~\ref{lem:pair_interval_forms} and $H_k\le C'_k$ from Lemma~\ref{lem:pair_diagonal_upper_bound} in the two completions of squares of Lemma~\ref{lem:pair_mixed}. They give the same contraction with the changed short coefficients, hence the mixed lower bound with $\alpha'$ in place of $\alpha$. In Lemma~\ref{lem:pair_lower} the sole change is therefore the addition of $.11014\|\sqrt\omega\,T(U-u)\|^2$ to the lower bound. This term is continuous under the approximation of Lemma~\ref{lem:pair_continuity} since $\omega$ is bounded. The ordinary and erased masses and the deleted interval bound in Lemma~\ref{lem:pair_weight_realization} are unchanged. Division by the positive ordinary mass gives the assertion.
\end{proof}

\begin{definition}[Restricted squares]\label{def:pair_small_squares}
On $S_i$ restrict the $33$ retained coordinates to lengths below $\eta$ and denote the resulting norm, summed in square over the erasures, by $\|\cdot\|_{i,*}$. Set $s_i:=\|TU\|_{i,*}^2$ and $b_i:=10^{-24}\lfloor10^{24}s_i\rfloor$.
\end{definition}

\begin{lemma}[Gain on three diagonals]\label{lem:pair_gain}
For Definition~\ref{def:pair_trial} one has $\mathcal J'_r-\mathcal J_r>.0000723$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:pair_small_squares} and~\ref{def:pair_gain}. The retained density is one by Lemma~\ref{lem:pair_density}. The erased length is at most $X-.23977<\eta$, so $T^0U=TU$ there.

For $1\le l,p\le10$ set $C(z):=h\sum_{j<375}g_{lj}g_{pj}z^j$ with $j\ge0$. Compute $P_0=C^{33}$ through degree $712$ from $P_0(0)=C(0)^{33}$ and $CP_0'=33C'P_0$ by comparing coefficients. In detail, if $C_j$ and $p_j$ denote the coefficients of $C$ and $P_0$ respectively, then $n C_0 p_n=\sum_{j=1}^n(34j-n)C_jp_{n-j}$. Thus $C_0>0$ determines each successive coefficient by rational division.

Apply Lemma~\ref{lem:pair_retained_cell_products} with $m=33$ and $d^{*33}_r=[z^r]P_0$. For $0\le j\le32$ and $k=r+j<713$ multiply the two affine functions $Z_{U,l,k},Z_{U,p,k}$ of Lemma~\ref{lem:pair_linear}. Integrate the three monomials over $0\le t<1$ with $h(k+t)\in S_i$ by differences of $I_{33,j,d}$ for $0\le d\le2$ from Lemma~\ref{lem:pair_sum}. The endpoints in $t$ are multiples of $1/400$. Sum over $l,p,r,j$ and multiply by $34$ before rounding down. In these sums all angular and radial entries have denominator dividing $10^{10}$. The product of $33$ cell factors and the two erased values therefore has denominator dividing $(2500\cdot10^{20})^{35}$ before the moment differences. Rational evaluation with Table~\ref{tab:pair_controls} gives
$\sum_i\omega_i b_i=333466187315131809792096361/(5\cdot10^{29})>.0006669$.

On $S_i$ the available length for $u$ is at most $e_i-X$. By Cauchy's inequality in that coordinate and Lemma~\ref{lem:pair_costs},
$\sum_i\omega_i\|Tu\|_{i,*}^2\le34\|u\|^2\max_i\omega_i(e_i-X)<357677961003/10^{19}<.0000000358$,
where the first strict bound uses $.2374\cdot10^{-6}$ for $\|u\|^2$.
We have
\[
 \|\sqrt\omega\,T(U-u)\|^2
 \ge\sum_i\omega_i\|T(U-u)\|_{i,*}^2
 >(\sqrt{.0006669}-\sqrt{.0000000358})^2>.0006571 .
\]
The first step follows from restriction of nonnegative integrands.
The second step follows from the reverse triangle inequality and the two bounds above.
The last step follows by squaring $.0006669+.0000000358-.0006571>0$ and comparing with $4(.0006669)(.0000000358)$. Multiplication by $.11014$ gives the claim.
\end{proof}

\begin{definition}[Nine ranges]\label{def:part_cuts}
For $1\le j\le9$ integral set $t_j:=.5315+.00025j$, $a_j:=.42603+.001j$, $\sigma_j:=1-2a_j$, $\beta_j:=.2609-.0015j$ and $w_j:=(4-7t_j-.000040)/2$. Take $10^3 b'_j$ successively equal to $284,281,279,276,273,270,267,263,259$.
\end{definition}

\begin{definition}[Lists of factors]\label{def:part_list}
At fixed $j$ in Definition~\ref{def:part_cuts} write $a,\sigma,\beta,b$ for $a_j,\sigma_j,\beta_j,b'_j$. Use the ordered lists of Definition~\ref{def:pre_sizes} with the restrictions of Definition~\ref{def:pre_partitions} at cutoff $.0799$. Each size is at least $\sigma$. Every subset has total size low (below $a$) or high (above $1-a$).
\end{definition}

\begin{definition}[Two step functions]\label{def:part_steps}
Use the step function $r$ of Definition~\ref{def:pre_steps}. It vanishes below $\beta$. On $[\beta,.26)$ take $.30$ for $j\le3$ and $.29$ otherwise, then $.35$ up to $.30$. Above this cut take $100r$ successively equal to $30,31,31,32,33,33,34,35,35$. Put $r_b(v):=r(v)\ind_{v\ge b}$, using right limits.
\end{definition}

\begin{definition}[Two sums over partitions]\label{def:part_sums}
For each unordered partition of a list in Definition~\ref{def:part_list} into three nonempty low blocks of sizes $u<v<z$ with $\beta\le u<b$, add $2-r_b(u)-r_b(v)-r_b(z)$ to $J_j$. Add the same amount to $K_j$ once for each of the last two blocks containing at least two positions.
\end{definition}

\begin{definition}[Modified test]\label{def:part_function}
Use $F_j(r)$ of Definition~\ref{def:pre_partition_test}. Put $\Phi_j:=F_j(r_b)+J_j-K_j$ with Definitions~\ref{def:part_steps} and~\ref{def:part_sums}. Extend all three terms by zero outside Definition~\ref{def:part_list}. Use sizes $\log_m p$ on squarefree $m$ and zero otherwise.
\end{definition}

\begin{lemma}[Values of the test]\label{lem:part_values}
On lists of two or three positions with least size in $[\beta,b)$, $\Phi_j$ vanishes. Elsewhere it equals $F_j(r)$ almost everywhere.
\end{lemma}
\begin{proof}
By Definition~\ref{def:part_cuts}, $\beta<b<2\sigma$, $\beta+2\sigma>a$, $2\beta>a$ and $(4a-1)/3<\beta$. Disjoint nonempty products have distinct sizes off null sets and always on squarefree integers. A high singleton precludes three low blocks. By the singleton formulas in Lemmas~\ref{lem:pre_high_singleton} and~\ref{lem:pre_three_singletons} the two-position value before adding $J_j-K_j$ is $r_b$ of the smaller size. On three low singletons the value is zero below the cutoff $\beta$ on the least size and $-2+\sum r_b$ otherwise. In the indicated range the unique partition cancels this last value. On four positions the first term vanishes by Lemma~\ref{lem:pre_four_singletons} since $2\beta>a$. Each counted partition has one double block and two singletons. The least block is a singleton since $b<2\sigma$, so the two sums cancel.

Suppose there are at least five positions. If the two step functions differ on a subset sum, it is a singleton $u\in[\beta,b)$. With a high singleton both tests vanish. Otherwise a high pair containing $u$ has other member greater than $1-a-b>a-\sigma$. Thus every pair containing that member is high. Since $5\beta>1$, some other position has size below $\beta$, so both tests vanish by the high-pair cancellation in Lemma~\ref{lem:pre_high_pairs}.

If all pairs containing $u$ are low, five positions would give $1+3u<4a$, contrary to $u\ge\beta$. With $n\ge6$, every triple containing $u$ is high since $\beta+2\sigma>a$. All complementary sets are low. Their average size is $(n-3)(1-u)/(n-1)\ge3(1-u)/5>3(1-b)/5>a$ by the nine choices. This is impossible. Hence the two tests agree, since they read the step function only at subset sums.

In a counted partition the least block is such a singleton $u$. If another block contains at least three positions, removing one of them leaves, together with $u$, size at least $\beta+2\sigma>a$ and at most $b+a-\sigma<1-a$, impossible. Thus five positions would require two double blocks. Each member of either has size below $a-\sigma$, so every pair with $u$ is below $1-a$ and hence low. Adding them gives $1+3u<4a$, contrary to $u\ge\beta$. Thus neither sum contributes on five or more positions.
\end{proof}

\begin{lemma}[Three smooth factors at the new cutoffs]\label{lem:part_cubic}
Lemma~\ref{lem:pair_cubic} holds at $(t_0,a,w_*)=(t_j,a_j,w_j)$ with modulus family $\mathcal Q^*(t_j-.000002)$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:pair_edge}--\ref{def:pair_conductor} at the stated parameters of Definition~\ref{def:part_cuts}. Since $w_j\le.138855$, the small conductor argument of Lemma~\ref{lem:pair_small} is unchanged. For the other conductors take $y_0$ of Definition~\ref{def:pair_split}. Here $0\le U_*<.03395$, $.041<y_0<.067506$ and $\theta-y_0>.46$. In Lemma~\ref{lem:pair_split} the two maxima now have sum at most $\max(t_j-.000002,.52497,.49999+y)$. Subtracting $2y$ again gives a number below $\theta$ for $\epsilon<y<.057$. Thus the divisor exists with $y_0-U_*-2\epsilon\le s'\le y_0+2\epsilon$.

The lower endpoint exceeds $.010$ since $y_0-U_*=\theta/3+5\nu/3-1+.000005$. It also exceeds $2\nu-1+.0000049$. The upper endpoint gives $5s'+w<.48<\nu$ for $w\le w_j$.
We have
\[
 3s'+\nu+3U_*+2w
 \le 7t_j-3+.000015+6\epsilon+2w_j
 =.999975006<.999982.
\]
The first step follows from $s'\le2\theta-1-2U_*/3+.000005+2\epsilon$ and $\theta=\nu+U_*\le t_j$.
The second step follows from the formula for $w_j$ and $\epsilon=10^{-9}$.
The last step follows from the positive difference $.000006994$.

In the proof of Lemma~\ref{lem:pair_cubic}, the frequency ranges are valid since $.4998-a_j\ge.06477$. The two bounds for the cubic mean square and the saving in $B_*^2$ now follow with the same strict margins required there. The enlargement leaves exponent at least $.0000019$ for the enlargements of Definition~\ref{def:pre_restricted}.
\end{proof}

\begin{lemma}[Distribution on the shifted interval]\label{lem:partition_shifted_distribution}
For a short $l$ with $T_l+T_{E_k}\le t_j-.000002$, $\Phi_j$ satisfies the short test conditions of Definition~\ref{def:pre_short}, where $T$ denotes the right endpoint.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:part_values} gives value one on primes. All cuts have null boundary apart from constant tests, which are imposed directly. In Definition~\ref{def:part_function}, $F_j(r_b)$ has the required discrepancy estimate by the distribution estimate of Lemma~\ref{lem:pre_partition_distribution} since $r_b$ is bounded and vanishes below $\beta$.

For the two sums of Definition~\ref{def:part_sums}, remove the restriction that every subset be low or high while retaining the cuts on the blocks. Indeed, on the original prime tuples a subset in $[a,1-a]$ gives two groups of size at least $a-o(1)$. The bounds for balanced products in Lemmas~\ref{lem:pre_partition_boundary} and~\ref{lem:pre_partition_balanced} give the required discrepancy bound for these terms, including repeated primes and boundary strips. There are at most seven primes since $8\sigma>1$.

In $K_j$ mark the prime of size $u$ and all primes of the specified nonsingleton block of size $v$ or $z$. Only the total of the remaining rough factor is used. Retain the condition that deleting the smallest prime of the specified block leaves a low marked product. This holds on the original lists because the remaining size is below $b+a-\sigma<1-a$. The deleted prime has size below $a/2<\beta$. Expand the remaining rough factor as in the expansion of Lemma~\ref{lem:pre_expansion}. Starting with the low marked product, add the small parts of the expansion, keeping the deleted prime aside. A first crossing of $a$ gives two groups of size at least $a-o(1)$ since $a+\sigma=1-a$. Otherwise the smooth factor has size at least $1-a-\beta-o(1)>2t_j-.749993$. Use the bilinear bound of Lemma~\ref{lem:pre_partition_groups} in the crossing case and the one-factor bound of Lemma~\ref{lem:pre_variable_smooth} otherwise. The least block consists of a single prime since $u<b<2\sigma$.

In $J_j$ expand the three rough blocks separately as in Lemma~\ref{lem:pre_expansion}. Use all three ordered slots with the ordering imposed on their total sizes. On intervals $[M_0,(1+\xi)M_0)$ of the total product, $\xi=(\log x)^{-D}$, use threshold $M_0^\sigma$ and boxes of relative width $O(\xi^2)$. Changing the threshold costs a prime boundary strip on the original integers. After expansion the block cuts involve only the original three products. The divisor bounds for the rough factor apply separately to each expansion. Thus the boundary estimate of Lemma~\ref{lem:pre_partition_boundary} bounds the strips for these cuts with arbitrary logarithmic saving by increasing $D$. Each expansion gives one free smooth factor and small parts of size at most $\sigma+o(1)$. At most three final parts have size below $.02$, so each group of size at least $a-o(1)$ contains a factor of size at least $.019$ with the required Siegel--Walfisz property, as in Lemma~\ref{lem:pair_test_distribution}.

If a free pair has size in $[a,1-a]$, use two groups. For a low free pair, restore the small parts of its two blocks until the first crossing of $a$, possible since the third block is low. Again two groups suffice. Otherwise let $n_1,n_2,n_3$ be the free exponents in block order and $w$ the total exponent of all remaining parts. All pairs have size at least $1-a-o(1)$.
We have
\[
 \sigma+w\le n_1+o(1)\le b+o(1)<\sigma+w_j .
\]
The first step follows from adding the two bounds involving $n_1$ and subtracting $n_1+n_2+n_3=1-w+o(1)$.
The second step follows from the size of the first block.
The last step follows from $b-\sigma<w_j$ in Definition~\ref{def:part_cuts} for each $j$.

Lemma~\ref{lem:part_cubic} now applies with all small parts in the coefficient. The savings on each box absorb the fixed logarithmic powers from subdivision. The two sums therefore satisfy the required estimate. Their difference added to $F_j(r_b)$ gives the assertion by linearity.
\end{proof}

\begin{definition}[Deductions for short intervals]\label{def:part_cost}
For $j$ of Definition~\ref{def:part_cuts} put $10^5 d_j$ successively equal to $9046,9707,10135,10783,11421,11976,12599,13327,14033$. Use $C^*$ and the exterior vector of Definitions~\ref{def:pre_cost} and~\ref{def:pre_vector_cost} and $.30455\le y\le.35$.
\end{definition}

\begin{lemma}[Cost of the modified test]\label{lem:part_cost}
Under Definition~\ref{def:part_cost} one has $C^*(\Phi_j)<1/(1-d_j)$ for each $j$.
\end{lemma}
\begin{proof}
Of the five contributions to the joint cost bound in Lemma~\ref{lem:pre_joint_cost}, only the first two change by Lemma~\ref{lem:part_values}. In the bounds for $C^*(F_j(r))-1$ omit the cells for two and three positions having least size in $[\beta,b)$. This removes whole cells because $b$ is a cut.

Cut $[\beta,a]$ at multiples of $.001$ and at $.30455$ as in the cell partition of Definition~\ref{def:pre_cells}. For $I=[l,h)$ set $g_I:=2.5(.30455-h)_+\ind_{l\ge.26}$ and $m_I:=(.45/.23)(.41-h)_+\ind_{l\ge.26}$, since $\beta>.24$. For a tuple of intervals put $W:=(1+\sum g_I)^2+\sum m_I$ and let $e$ be the product of factorials of the multiplicities. In the two-position sum take just the interval of the smaller size. In the three-position sum take $I_1\le I_2\le I_3$ in order of their left endpoints $l_i$, with upper endpoints $h_i$.

For $l_1<b$ denote the removed cell bounds by $R_2,R_3$, respectively. Let $A$ be twice the area of the slice of total size one in the first two coordinates. For a three-position cell let $p_i(S)$ equal $h_i$ for $i\in S$ and $l_i$ otherwise.
We have
\[
 \begin{aligned}
 A&=\sum_{S\subseteq\{1,2,3\}}(-1)^{\#S}(1-\sum_i p_i(S))_+^2,\\
 R_2&=\frac{(h_1-l_1)r(l_1)^2}{l_1(1-l_1)W},&
 R_3&=\frac{A(2-\sum_i r(l_i))^2}{2eW\prod_i l_i}.
 \end{aligned}
\]
The first step follows from inclusion and exclusion on the upper endpoints after translation by the lower endpoints.
The last step follows from the cell bounds for two and three sizes in Lemma~\ref{lem:pre_cells}. The denominator uses the singleton marks and the lower endpoint $.30455$ for $y$, and the factor $e$ accounts for ordering inside equal intervals.

Let $N_j$ count the removed triples of intervals with $A>0$. For each term round down to a multiple of $10^{-16}$ and let $s_j$ be the floor of $10^6$ times the sum of these rounded terms for both sizes. Let $q_j$ denote the old upper bound in millionths in Lemma~\ref{lem:pre_joint_cost}. Using Definition~\ref{def:part_steps}, we obtain Table~\ref{tab:part_cost}.
\begin{table}[ht]
\centering
\caption{Deductions from the bounds for $10^6(C^*-1)$ in Lemma~\ref{lem:part_cost}.}\label{tab:part_cost}
\begin{tabular}{rrrrr}
\toprule
$j$ & $N_j$ & $s_j$ & $q_j$ & $q_j-s_j$ \\
\midrule
$1$ & $3232$ & $40578$ & $140028$ & $99450$ \\
$2$ & $3088$ & $37863$ & $145366$ & $107503$ \\
$3$ & $2970$ & $38036$ & $150809$ & $112773$ \\
$4$ & $2827$ & $35526$ & $156381$ & $120855$ \\
$5$ & $2568$ & $33170$ & $162098$ & $128928$ \\
$6$ & $2427$ & $31900$ & $167947$ & $136047$ \\
$7$ & $2169$ & $29795$ & $173943$ & $144148$ \\
$8$ & $1894$ & $26402$ & $180157$ & $153755$ \\
$9$ & $1506$ & $23354$ & $186581$ & $163227$ \\
\bottomrule
\end{tabular}
\end{table}
Iterate over the first two intervals in order. Include all third intervals at or after the second with $l_3<1-l_1-l_2$ and $h_3>1-h_1-h_2$. These are exactly the positive areas. The removed terms were rounded up in the original sum, so their removal saves at least $10^{-6}s_j$ in that upper bound. Finally $(10^6+q_j-s_j)(1-d_j)<10^6$ by multiplication in each row. This proves the claimed bound.
\end{proof}

\begin{definition}[Weights on the short intervals]\label{def:part_gain}
For $i\le k$ with $.531572<t_{ki}\le.533750$ in Definition~\ref{def:pair_revised_diagonal}, put $j:=\lceil(t_{ki}-.5315)/.00025\rceil$ and $\delta_{ki}:=a_{ki}-d_j$. Otherwise set $\delta_{ki}:=0$. Define $\tau$ to be $\tau_i:=\sum_{k\ge i}x_k\delta_{ki}$ on $S_i$ and zero elsewhere.
\end{definition}

\begin{definition}[Second change of the prime form]\label{def:part_revised_prime_form}
Put $\mathcal J''_r:=\mathcal J'_r+\|\sqrt{\tau}\,T(U-u)\|^2$ using Definitions~\ref{def:pair_gain} and~\ref{def:part_gain}.
\end{definition}

\begin{lemma}[Comparison for the nine ranges]\label{lem:part_comparison_nine_ranges}
Lemma~\ref{lem:pair_weight_realization} holds with $\mathcal J''_r$ in place of $\mathcal J_r$ throughout.
\end{lemma}
\begin{proof}
For a changed entry, $k>220$ by the formula for $t_{ki}$ in Lemma~\ref{lem:pair_improved_comparison}. Thus $\rho_k=0$. The endpoint sum is at most $t_j-.000002$. The tests in Lemma~\ref{lem:pair_interval_forms} give the required modulus family, and the exterior level $.87498-2e_k$ is in $[.30455,.35]$. Apply Lemmas~\ref{lem:partition_shifted_distribution} and~\ref{lem:part_cost} in the exterior vector bound of Lemma~\ref{lem:pre_diagonal}. Keeping the same exterior vector as in Lemma~\ref{lem:pair_diagonal_upper_bound} permits the simultaneous replacement of these entries by $1/(1-d_j)$.

By the array in Definition~\ref{def:pre_short_multipliers} the original $10^5a_{ki}$ for $1\le j\le9$ are $12284$, $12693$, $13106$, $13525$, $13950$, $14381$, $14818$, $15267$ and $15726$, respectively. Definition~\ref{def:pair_price} gives the new coefficient $d_j$ exactly. Thus every change is a decrease and the short coefficient function becomes $\alpha'-\tau>0$ on the short intervals. The lower matrix comparison and the exterior coefficients are unchanged. Apply the two completions of squares in Lemma~\ref{lem:pair_mixed}. The increase in the lower bound in Lemma~\ref{lem:pair_lower} is precisely the added term in Definition~\ref{def:part_revised_prime_form}. Since $\tau$ is bounded, the continuity and realization argument of Lemma~\ref{lem:pair_improved_comparison} applies.
\end{proof}

\begin{lemma}[Gain on the short intervals]\label{lem:part_gain}
For Definition~\ref{def:pair_trial} one has $\mathcal J''_r-\mathcal J'_r>.0003473$.
\end{lemma}
\begin{proof}
Compute $b_i$ of Definition~\ref{def:pair_small_squares} by the rational recurrence and integrations of Lemma~\ref{lem:pair_gain}. Use $10^6t_{ki}=524972+25(k-i+1)-10\ind_{k=909}$ for $1\le i\le k\le909$. Summing over $k$ in Definition~\ref{def:part_gain} gives $52374$ positive differences. With the $x_k$ of Table~\ref{tab:pair_controls}, integer multiplication gives
$10^{35}\sum_i\tau_i b_i=35018858445889263758796144036512$.
In particular $\sum_i\tau_i b_i>.0003501885$.

Set $A_0:=.0003501885$ and $A_1:=.000000005904$. For the excluded mass use the same erased lengths as in Lemma~\ref{lem:pair_gain}.
We have
\[
 \sum_i\tau_i\|Tu\|_{i,*}^2
 \le 34(.2374\cdot10^{-6})\max_i\tau_i(e_i-X)
 =\frac{7379190812824893}{125\cdot10^{22}}<A_1 .
\]
The first step follows from Cauchy's inequality in the erased coordinate and Lemma~\ref{lem:pair_costs}.
The second step follows from taking the maximum over the $909$ intervals with the same coefficients $\tau_i$.
The last step follows by multiplication by $125\cdot10^{22}$.

Since $A_0>A_1$, the two bounds separate the norms of the full and excluded terms.
We have
\[
 \mathcal J''_r-\mathcal J'_r
 \ge\sum_i\tau_i\|T(U-u)\|_{i,*}^2
 >(\sqrt{A_0}-\sqrt{A_1})^2>.0003473 .
\]
The first step follows from restricting the nonnegative integrands in Definition~\ref{def:part_revised_prime_form}.
The second step follows from the reverse triangle inequality and the preceding two estimates.
The last step follows from $A_0+A_1-.0003473>0$ and $(A_0+A_1-.0003473)^2>4A_0A_1$.
\end{proof}

\begin{definition}[Short coefficients after both changes]\label{def:divisor_base}
Set $\widehat a_{ki}:=a_{ki}-.11014\cdot\ind_{261\le k-i\le263}-\delta_{ki}$ using Definitions~\ref{def:pair_price} and~\ref{def:part_gain}. Write $\widehat\alpha$ for the corresponding short coefficient function. For $131\le k\le300$ put $I_k:=\{i\le k:t_{ki}\le.531572\}$ using Definition~\ref{def:pair_revised_diagonal}.
\end{definition}

\begin{definition}[Five prime factors]\label{def:divisor_five}
For $i\in I_k$ put $a:=.30004+4\max(.025,t_{ki}-.500002)$ if $t_{ki}\le.5315$, and $a:=.42632$ otherwise. Let $R_{ki}$ consist of products $m$ of five distinct primes with $\log_m(pq)<a$ for distinct primes $p,q\mid m$. Set $D_{ki}:=(5a-2)^4/(76.8(1-2a)(a/2)^4)$.
\end{definition}

\begin{definition}[Columns after erasure]\label{def:divisor_column}
Keep $d$ fixed in Definition~\ref{def:pair_margins}. In the column of Definition~\ref{def:pair_prime_columns} use $U_d$ on $S_i$ and $F_d$ on $E_j$. At position $l$ omit $\pi_l$ and replace each $1-p\ind_{p\mid n+h_l}$ at this position by one. Divide as in Definition~\ref{def:pair_normalized_columns}, omitting null columns. Write $m:=n+h_l$.
\end{definition}

\begin{definition}[Prime divisors]\label{def:divisor_mark}
For $131\le k\le220$ take $b_*:=.230$ and for $221\le k\le300$ take $b_*:=.2352$. Put $w(v):=(v-.169)_+\ind_{v\le b_*}/.155$, $V(m):=(\sqrt{w(t(p))}\ind_{p\mid m})_{p\in\mathbb P}$ and $W_*(m):=\|V(m)\|^2$, with $t$ of Definition~\ref{def:pair_length}.
\end{definition}

\begin{definition}[Auxiliary sum]\label{def:divisor_sieve}
On squarefree $r\le x^{.21}$ coprime to $W_0$ with all prime factors below $x^{.139}$ take weights $1/\varphi(r)$. Let $Z(m)$ be the weighted mean of $\prod_{p\mid r}(1-p\ind_{p\mid m})$. Put $w_0:=.21-\int_{.139}^{.21}(.21-v)\d v/v$.
\end{definition}

\begin{definition}[Vector columns]\label{def:divisor_vectors}
In Definition~\ref{def:divisor_column} multiply each entry on $S_i$, $i\in I_k$, by $24\cdot\ind_{R_{ki}}(m)V(m)/W_*(m)$, taking $0/0=0$. On $E_j$, $j\le k$, multiply by $Z(m)V(m)$. Pair by the inner product on the prime indices and the sum over positions of Definition~\ref{def:pair_enlarged_divisor_sum}.
\end{definition}

\begin{lemma}[Short and mixed entries]\label{lem:divisor_short}
In Definition~\ref{def:divisor_vectors} the mixed entries tend to $(M_k)_{ij}$ along the chosen subsequence. The limiting short block is diagonal with entries at most $2.56D_{ki}$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:divisor_five}, every size $u=\log_m p$ exceeds $1-2a$ by pairing the other four primes, and $1+3u<4a$ by summing the four inequalities containing $p$. At $k\le220$ we have $a\le.421928$ by Definition~\ref{def:pair_interval}. Otherwise $a\le.42632$. Thus $.1473<u<b_*$ with fixed slack. Uniformly for $m\in R_{ki}$ in the shifted interval, Definition~\ref{def:divisor_sieve} gives $Z(m)=1$ for large $x$. By Definition~\ref{def:divisor_mark} we have $W_*(m)\ge(\log_x m-5(.169))/.155=1+o(1)$.

The inner product of the two multipliers in Definition~\ref{def:divisor_vectors} is therefore $24\cdot\ind_{R_{ki}}(m)$. Definition~\ref{def:divisor_column} uses the erased sums of Definition~\ref{def:pre_prime_columns} rescaled by Lemma~\ref{lem:pair_interval_forms}. They agree with the normalized prime columns on primes since every root prime is smaller than $m$. It suffices to show that $\ind_{\mathbb P}-24\ind_{R_{ki}}$ gives a vanishing mixed entry. The two lists satisfy the tests in Lemma~\ref{lem:pair_interval_forms}, and the endpoint sum is at most $t_{ki}-.000002$. For $t_{ki}\le.5315$ use the moving cutoff of Lemma~\ref{lem:pre_five} at the endpoint sum $t_{ki}-.000002$ for $S_i,E_k$. In the remaining range use Lemmas~\ref{lem:pair_values} and~\ref{lem:pair_test_distribution} as in Lemma~\ref{lem:pair_diagonal_upper_bound}. Thus the discrepancy hypothesis for a short test in Definition~\ref{def:pre_short} holds. Lemma~\ref{lem:pre_short_mixed} gives a zero mixed entry. For the two different profiles take the coefficient of $s$ in the pairing for $U_d+sF_d$, whose exterior part is $sF_d$.

For the short block apply the product estimate for two short sums in Lemma~\ref{lem:pre_short_product} to the inner products of the short multipliers. These are uniformly bounded. The sizes $\log_x p$ in the marks differ from $\log_m p$ by $o(1)$ uniformly, so the same weak convergence applies since all the cuts have null boundary. Distinct short intervals give zero. On a single interval the squared multiplier is $576\ind_{R_{ki}}/W_*$. The limiting integral is at most $576$ times the mass of the five sizes under the measure in Definition~\ref{def:pre_sizes}. This is at most $2.56D_{ki}$ by the volume bound in Lemma~\ref{lem:pre_five} for the first range and the proof of Lemma~\ref{lem:pair_diagonal_upper_bound} for the second. The retained square has factor one by normalization.
\end{proof}

\begin{lemma}[Exterior entries]\label{lem:divisor_exterior}
The limiting exterior block of Definition~\ref{def:divisor_vectors} is diagonal with entries $w_0^{-1}\int_{.169}^{b_*} w(v)\d v/v$, less than $.297$ for $k\le220$ and $.344$ otherwise.
\end{lemma}
\begin{proof}
Use the calculation for the additional coordinates in Lemma~\ref{lem:pre_ordinary} with a single prime and fixed auxiliary exponent $.21$. We check the change of exponent. In a product the two marks must be the same prime $p$. The least common multiple $M_0$ of this prime and the two auxiliary divisors has exponent at most $.2352+2(.21)=.6552$. The prime is determined by $M_0$ since all other prime factors are below $x^{.139}$. The grouped coefficients are bounded by $x^{o(1)}$ by the divisor bound. The remaining smooth variable has exponent at least $.3448-o(1)$, greater than $4e_{300}-.74997=.32997$. Thus the smooth completion in Lemma~\ref{lem:pre_completion} applies to both retained lists after separating the smooth weight as in the completion for two vectors. The errors in the coprime means sum to at most $x^{.6552+o(1)}$ before normalization. Smooth upper and lower approximations to the interval apply to every square, giving the entries by polarization.

At the prime $p$ the density is $1/p$ since $p>x^{.169}$ exceeds all retained and auxiliary prime factors. At the other primes the diagonal calculation of Lemma~\ref{lem:pre_ordinary} gives zero in the limit between disjoint intervals. In a square it gives $b_0/\sum_r 1/\varphi(r)$ with the roots of Definition~\ref{def:divisor_sieve}. The denominator divided by $b_0$ tends to $w_0$ by the auxiliary measure formula in Lemma~\ref{lem:pre_aux_roots}, since a root of length at most $.21$ has at most one factor of length at least $.139$. Summing $w(t(p))/p$ by Mertens' theorem gives the claimed integral.

For $r>1$ set $z:=(r-1)/(r+1)$. Integrating the geometric series gives $0\le\log r-2\sum_{j=0}^7 z^{2j+1}/(2j+1)\le2z^{17}/(17(1-z^2))$. Use the upper bound at $.21/.139$ to get $w_0=.281-.21\log(.21/.139)>.194$. The lower bound at $b_*/.169$ gives $(b_*-.169-.169\log(b_*/.169))/.155<.05754,.06671$ for the two choices in order. These are the bounds for the integral before division by $w_0$. Division by $.194$ gives the stated bounds.
\end{proof}

\begin{lemma}[Restricted mixed form]\label{lem:divisor_mixed}
For $131\le k\le300$ and $p\in\mathbb R^k$ supported on $I_k$ we have $\sum_{j\le k}c_{kj}(M_k^\top p)_j^2\le(4/17)\sum_{i\in I_k}\widehat a_{ki}p_i^2$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:divisor_base}. For $t_{ki}\le.5315$ the entry $\widehat a_{ki}$ is at least $D_{ki}/(1+D_{ki}/(1-\rho_k))$ by Definition~\ref{def:pair_price} and the short entries of Definition~\ref{def:pre_short_entries}. Indeed the coefficient uses $t_{ki}$ in place of $t_{ki}-.000002$ in the cutoff, followed by upward rounding. For $a>.4$ the denominator $(1-2a)(a/2)^4$ decreases. Substitution of $.421928$ and $.42632$ gives $D_{ki}<.0061$ for $k\le220$ and $D_{ki}<.012837$ otherwise. As $\rho_k=.65,0$ respectively, $D_{ki}\le1.02\widehat a_{ki}$. The same holds for the remaining $i\in I_k$ since $\widehat a_{ki}=.0127$ there.

For $1\le j\le k$ the bounds on $c_{kj}$ in the two ranges are $.302$ and $.254$. To check them, put $u_l:=(2e_l-.52498)/.046$. By the exterior polynomial and entries in Lemma~\ref{lem:pre_exterior_cost} and Definition~\ref{def:pre_mesh} the reciprocal before rounding is
$4.025-\rho_k+(-285u_k+329u_j+198u_k^2-184u_ku_j+260u_j^2)/1000$.
This increases in $u_j$ and decreases in $u_k$ for $0\le u_j\le u_k\le u_{300}<.326$. Taking $j=1$ and $k=220,300$ gives the respective bounds by inversion.

Write $q_j:=c_{kj}(M_k^\top p)_j$, $A:=\sum_{i\in I_k}\widehat a_{ki}p_i^2$ and $B_*:=\sum_{j\le k}q_j^2/c_{kj}$. Let $C$ be the exterior entry in Lemma~\ref{lem:divisor_exterior}. Null columns have zero mixed entries by Definition~\ref{def:pair_normalized_columns}.
We have
\[
 B_*^2=(p^\top M_kq)^2
 \le 2.56\sum_{i\in I_k}D_{ki}p_i^2\cdot C\sum_{j\le k}q_j^2
 \le (4/17)AB_* .
\]
The first step follows from the definition of $q_j$.
The second step follows from Cauchy's inequality for the vector columns and Lemmas~\ref{lem:divisor_short} and~\ref{lem:divisor_exterior}.
The last step follows from $2.56(1.02)\max(.297\cdot.302,.344\cdot.254)<4/17$. If $B_*>0$ divide by $B_*$. Otherwise the assertion follows from $A\ge0$.
\end{proof}

\begin{definition}[Revised interval coefficients]\label{def:divisor_revised_coefficients}
Start with $(a^*_{ki},c^*_{ki}):=(\widehat a_{ki},c_{ki})$. For $131\le k\le264$ multiply $c^*_{ki}$ by $17/4$. For $265\le k\le280$ take $(h,r):=(2,1/5)$ and for $281\le k\le300$ take $(h,r):=(1,11/25)$. In these last two ranges multiply $c^*_{ki}$ by $h$ and $a^*_{ki}$ by $4h/(17(1-r))$ on $I_k$ and $h/r$ off $I_k$.
\end{definition}

\begin{definition}[Revised prime form]\label{def:divisor_form}
Use Definition~\ref{def:divisor_revised_coefficients} in Definitions~\ref{def:pair_price} and~\ref{def:pair_prime}, without further rounding. Write $\alpha^*,\gamma^*,\mathcal J^*_r$ for the resulting functions and restricted prime form.
\end{definition}

\begin{lemma}[Comparison using a prime divisor]\label{lem:divisor_prime_comparison}
Lemma~\ref{lem:pair_weight_realization} holds with $\mathcal J^*_r$ in place of $\mathcal J_r$ throughout.
\end{lemma}
\begin{proof}
For $p\in\mathbb R^{909}$ set $z:=M^\top p$. The proof of Lemma~\ref{lem:part_comparison_nine_ranges} gives $\sum_{j\le k}c_{kj}z_j^2\le\sum_{i\le k}\widehat a_{ki}p_i^2$. We prove this with the coefficients of Definition~\ref{def:divisor_revised_coefficients}. By triangularity in Lemma~\ref{lem:pair_interval_forms} only the first $k$ inputs enter. For $131\le k\le264$ all these indices belong to $I_k$ since $10^6t_{ki}=524972+25(k-i+1)$. Thus Lemma~\ref{lem:divisor_mixed} gives the result.

For $265\le k\le300$ let $z',z''$ denote the contributions to $z$ from indices in $I_k$ and its complement.
We have
\[
 \sum_{j\le k}c^*_{kj}z_j^2
 \le h\sum_{j\le k}c_{kj}((z'_j)^2/(1-r)+(z''_j)^2/r)
 \le\sum_{i\le k}a^*_{ki}p_i^2 .
\]
The first step follows from Cauchy's inequality with positive weights $1-r,r$ of sum one.
The last step follows from Lemma~\ref{lem:divisor_mixed} on $I_k$ and the initial inequality on the complement.

Multiply by $x_k$ and sum over $k$. Completing squares as in Lemma~\ref{lem:pair_mixed} gives the mixed bound with $\alpha^*,\gamma^*$ of Definition~\ref{def:divisor_form}. Both are bounded and positive on their respective intervals. Substitution in Lemma~\ref{lem:pair_lower} gives $\mathcal J^*_r$. The proof of Lemma~\ref{lem:pair_continuity} applies to these bounded coefficients. The masses and deleted interval bound in Lemma~\ref{lem:pair_weight_realization} are unchanged, so its proof gives the asserted realization.
\end{proof}

\begin{definition}[Differences of the coefficients]\label{def:divisor_coefficient_differences}
Put $\Delta_{1i}:=10^{-16}\lfloor10^{16}(\gamma-\gamma^*)(E_i)\rfloor$, $\Delta_{2i}:=(\widehat\alpha-\alpha^*)_+(S_i)$ and $\Delta_{3i}:=(\alpha^*-\widehat\alpha)_+(S_i)$. For $l=1,2,3$ write $\Delta_l$ for the function taking these values on $E_i,S_i,S_i$, respectively, zero elsewhere.
\end{definition}

\begin{definition}[Three sums of squares]\label{def:divisor_squares}
Use $b_{2i}:=b_i$ of Definition~\ref{def:pair_small_squares}. Use the same restriction and rounding for $b_{1i}$ with $F,E_i$ in place of $U,S_i$. For $b_{3i}$ use $U,S_i$ with Lebesgue measure on all lengths, without the restriction below $\eta$, and add $10^{-24}$ after rounding down. Set $A_l:=\sum_i\Delta_{li}b_{li}$.
\end{definition}

\begin{lemma}[Full and excluded squares]\label{lem:divisor_squares}
In millionths, $A_1>39.781$, $A_2>15.143$, $A_3<3.70262$ and $\|\sqrt{\Delta_l}TV_l\|^2$ is below $.10395,.002364,.02636$ for $V_1=f$, $V_2=V_3=u$, respectively.
\end{lemma}
\begin{proof}
All $\Delta_{li}$ in Definition~\ref{def:divisor_coefficient_differences} are nonnegative since $c^*_{ki}\ge c_{ki}$. Use Table~\ref{tab:pair_controls} in the sums over $k$. For $131\le k\le300$ the test for $i\in I_k$ is $k-i\le263$, giving $35969$ pairs. Compute the two reciprocal sums defining $\gamma,\gamma^*$ over all $k\ge i$ before taking the floor of their difference. The changes vanish for $i>300$.

For Definition~\ref{def:divisor_squares} use the recurrence of Lemma~\ref{lem:pair_gain} with $375$ terms in $C$ for $l=1,2$ and $713$ for $l=3$, raising each polynomial to power $33$. The erased lengths are below $Y-.23977<\eta$ in all three cases. Thus the erasure uses the affine functions of Lemma~\ref{lem:pair_linear} with $F,U,U$, respectively, by Lemma~\ref{lem:pair_density}. Use the moments of Lemma~\ref{lem:pair_sum} at both ends of each intersection of a cell with the indicated interval. Sum over angular pairs and multiply by $34$ before rounding. Rational multiplication and summation give the three integers $\lfloor10^{12}A_l\rfloor$ in order as $39781002,15143194,3702618$. These imply the stated bounds.

For the excluded terms put $m_1:=11.316$, $m_2=m_3:=.2374$, $d_{1i}:=Y-e_{i-1}$ and $d_{2i}=d_{3i}:=e_i-X$. Put $(q_1,q_2,q_3):=(103950,2364,26360)$.
We have
\[
 10^{12}\|\sqrt{\Delta_l}TV_l\|^2
 \le 34\cdot10^{12}\|V_l\|^2\max_i\Delta_{li}d_{li}
 \le34\cdot10^6m_l\max_i\Delta_{li}d_{li}<q_l .
\]
The first step follows from Cauchy's inequality on the erased length, at most $d_{li}$.
The second step follows from Lemma~\ref{lem:pair_costs}.
The last step follows by taking the maxima over $1\le i\le300$ with the same rational differences. The floors of the bounds with $m_l$ are $103945,2363,26358$, respectively.
\end{proof}

\begin{lemma}[Gain from the prime divisor]\label{lem:divisor_gain}
For Definition~\ref{def:pair_trial} one has $\mathcal J^*_r-\mathcal J''_r>.0000462$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:part_revised_prime_form} and~\ref{def:divisor_form} the exterior gain is at least $\|\sqrt{\Delta_1}T(F-f)\|^2$. The short change is $\|\sqrt{\Delta_2}T(U-u)\|^2-\|\sqrt{\Delta_3}T(U-u)\|^2$. For the positive terms restrict the retained lengths as in Definition~\ref{def:divisor_squares}. Their densities are one by Lemma~\ref{lem:pair_density}. For the subtracted term use the full domain. Its square before exclusion is at most $A_3$ since the retained densities are at most one and the erased length is below $\eta$.

In units of $10^{-6}$ take the bounds $v_1:=39.781$, $v_2:=15.143$, $v_3:=3.70262$ for the full terms. For the excluded terms take $r_1:=.10395$, $r_2:=.002364$, $r_3:=.02636$. Thus $v_l>r_l$ for $l=1,2$.
We have
\[
 10^6(\mathcal J^*_r-\mathcal J''_r)
 >\sum_{l=1}^2(\sqrt{v_l}-\sqrt{r_l})^2-(\sqrt{v_3}+\sqrt{r_3})^2
 >35.817+14.766-4.354>46.2 .
\]
The first step follows from the reverse triangle inequality for the two gains and the triangle inequality for the subtracted norm, using Lemma~\ref{lem:divisor_squares}.
The second step follows by taking $(t_1,t_2,t_3):=(35.817,14.766,4.354)$ and checking $(v_l+r_l-t_l)^2>4v_lr_l$, with $v_l+r_l-t_l$ positive for $l=1,2$ and negative for $l=3$.
The last step follows from $35.817+14.766-4.354=46.229$.
\end{proof}

\begin{theorem}[Two profiles on $34$ shifts]\label{thm:pair_score}
For every fixed admissible $34$-tuple there is a nonnegative weight of Definition~\ref{def:pair_weight} with $1<G<1.028$, $P>.9889317$ and $P+.43772G>1.43772028$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:pair_total}, $\mathcal N/\mathcal D$ is between $1.0007/.9764312>1.024$ and $1.0028/.97557<1.02799$. In the proof of Lemma~\ref{lem:pair_combined} the lower bounds for $\mathcal J_r$ and $\mathcal J_r+.457\mathcal N$ are $.965158$ and $1.422670812$. Lemmas~\ref{lem:pair_gain}, \ref{lem:part_gain} and~\ref{lem:divisor_gain} give $\mathcal J^*_r-\mathcal J_r>.0000723+.0003473+.0000462=.0004658$.
We have
\[
 \mathcal J^*_r+.43772\mathcal N
 >\frac{.01928(.965158)+.43772(1.422670812)}{.457}+.0004658
 >1.4377203\mathcal D .
\]
The first step follows from the two bounds with weights $.01928/.457$ and $.43772/.457$ and the gain above.
The last step follows from $\mathcal D<.9764312$ in Lemma~\ref{lem:pair_total}. At this upper endpoint the difference is $111963431/(57125\cdot10^{11})>0$.

Apply Lemma~\ref{lem:divisor_prime_comparison} at $\xi=10^{-8}$ using Lemma~\ref{lem:pair_feasible} and the positivity of $\mathcal D$ and $\mathcal J^*_r$. The resulting weight has positive limiting mass and $1<G<1.028$. Its score satisfies $P>(.965158+.0004658)/.9764312-\xi>.9889317$. The joint estimate gives $P+.43772G>1.4377203-1.43772\xi>1.43772028$.
\end{proof}

\begin{lemma}[Ratio for the two profiles]\label{lem:two_profile_ratio}
For every fixed admissible $34$-tuple the weight of Theorem~\ref{thm:pair_score} has $B>0$ and $L/B<1.43771$.
\end{lemma}
\begin{proof}
Theorem~\ref{thm:pair_score} gives $0<B=G-1<.028$ and $P+.43772G-1.43772>.00000028$.
We have
\[
 \frac LB=1.43772-\frac{P+.43772G-1.43772}{G-1}<1.43772-\frac{.00000028}{.028}=1.43771.
\]
The first step follows from $L=G-P$ and $B=G-1$ in Definition~\ref{def:budget}.
The second step follows from the strict bounds for the numerator and denominator of the subtracted term.
The last step follows from $.00000028=.00001\cdot.028$.
\end{proof}

\subsection{Supports and transfer of the discrepancy}\label{sec:discrepancy_transfer}

\begin{definition}[Scale and shifts]\label{def:transfer_scale_and_shifts}
Fix an admissible tuple of 34 distinct integers $h_j$ and an index $i$. Put $m:=n+h_i$, $t(d):=\log_x d$, $K:=\{1,\ldots,34\}\setminus\{i\}$ and $\pi(m):=\mathbf1_{m\in\mathbb P}$. Take $x$ sufficiently large in terms of the tuple.
\end{definition}

\begin{definition}[Averages]\label{def:transfer_averages}
Use Definitions~\ref{def:scale} and~\ref{def:class} with $e=1$. Set $b_1:=\varphi(W_0)\log x/W_0$. Fix $0\le g\in C_c^\infty(1,2)$ of integral one. Put $\langle f\rangle_x:=(W_0 b_1^{34}/x)\sum_{n\equiv c\bmod W_0}g(n/x)f(n)$.
\end{definition}

\begin{definition}[Retained sum]\label{def:transfer_retained_sum}
For a retained root $\mathbf r=(r_j)_{j\in K}$ of squarefree product coprime to $W_0$ set $s(\mathbf r):=\sum_{j\in K}t(r_j)$. For uniformly bounded real $U$ on such roots put $D_i(U):=b_1^{-33}\sum_{\mathbf r}U(\mathbf r)\prod_{j\in K}\prod_{p\mid r_j}((1-p\mathbf1_{p\mid n+h_j})/(p-1))$.
\end{definition}

\begin{definition}[Normalization]\label{def:transfer_normalization}
Take lengths in base $x$. For $s$ of Definition~\ref{def:scale} use $b=s b_1$ and $t(r_j)=s\log_{x^s}r_j$. In Definition~\ref{def:transfer_retained_sum} the normalization is $s^{33}b^{-33}$.
\end{definition}

\begin{definition}[Erasure]\label{def:transfer_erasure}
With Definition~\ref{def:transfer_normalization}, for a full array $F$ on 34 coordinates write $\mathbf r[i\gets a]$ for the insertion of $a$ at position $i$. Its erasure is $b_1^{-1}\sum_a F(\mathbf r[i\gets a])/\varphi(a)$ with the same squarefree and coprimality restrictions. We take full arrays bounded uniformly and supported on total length at most $0.2866$.
\end{definition}

\begin{definition}[Lengths]\label{def:transfer_lengths}
Put $\mu_0:=10^{-6}$, $T:=0.541220$, $T_0:=0.525858$. Each prime in a root has length at most $0.14825$. Let $A(y)$ and $C(y)$ sum the lengths at least $y$ on two roots of total lengths $s_1,s_2$, respectively.
\end{definition}

\begin{definition}[Pair condition]\label{def:transfer_pair_condition}
For the lengths of Definition~\ref{def:transfer_lengths} impose the following conditions. Require $s_1+s_2\le T$. For $y\ge2\mu_0$ require either $A(y)\le0.1798$ and $C(y)\le0.2$, or $A(y)+C(y)+3y\le T$. Require the first alternative whenever $y\ge0.049$.
\end{definition}

\begin{definition}[Intervals]\label{def:transfer_intervals}
Put $d:=0.2866/3477$. Interval $j$ runs from $(j-1)d$ to $jd$, including only its left endpoint except that $0.2866$ is included. At prefix $3191\le k\le3477$ take outer indices $3191,\ldots,k$ and inner indices $l\le3189$ with $6521\le k+l\le6566$.
\end{definition}

\begin{definition}[Small lengths]\label{def:transfer_small_lengths}
Take $s_1<0.26292$, $s_2\le0.2866$. For $2\mu_0\le y<0.007$ impose the respective bounds above thresholds $0.1798,0.2$.
\[
\begin{aligned}
 A(y)&\le\min\{\max(s_1,T_0-0.2866)-1.5y,T_0-0.2-3y\},\\
 C(y)&\le\min\{\max(s_2,0.262938)-1.5y,T_0-0.1798-3y\}.
\end{aligned}
\]
\end{definition}

\begin{definition}[Larger lengths]\label{def:transfer_larger_lengths}
For $y\ge0.007$ take the same bounds as Definition~\ref{def:transfer_small_lengths} with the two maxima replaced by $0.25292$ and $0.272938$. Here too the respective bound is required only above $0.1798$ or $0.2$.
\end{definition}

\begin{definition}[Discrepancy]\label{def:transfer_discrepancy}
For a finitely supported sequence $F$ let $\Delta(F;q,r)$ be its sum at $r\bmod q$ minus its mean over unit classes. A coherent family of units is obtained by one unit choice at each prime. Allow a fixed bounded number of choices per prime when taking a maximum.
\end{definition}

\begin{definition}[Moduli]\label{def:transfer_moduli}
Use the union over all pairs of roots from Definition~\ref{def:transfer_pair_condition} of the moduli $q=W_0q_1$, where $q_1$ is any squarefree divisor of the product of the two roots. Use the fixed class $c+h_i$ at $W_0$ and the classes $h_i-h_j$, $j\in K$, at primes outside $W_0$.
\end{definition}

\begin{definition}[Added primes]\label{def:transfer_added_primes}
For $q$ in Definition~\ref{def:transfer_moduli} set $Y:=x^{T+2\mu_0}/q$. Use $b:=qe$ with $e$ squarefree, coprime to $q$, in $[Y/2,Y]$ and all its prime lengths in $[0.6\mu_0,1.5\mu_0]$. Allow one additional unit at every prime.
\end{definition}

\begin{lemma}[Enlargement]\label{lem:transfer_enlargement}
For $|F|\le x^{o(1)}$ on $m\asymp x$, every logarithmic saving with fixed divisor weights transfers from Definition~\ref{def:transfer_added_primes} to Definition~\ref{def:transfer_moduli}.
\end{lemma}
\begin{proof}
Use the shifts and progression of Definitions~\ref{def:transfer_scale_and_shifts} and~\ref{def:transfer_averages}. We apply Lemmas~\ref{lem:pre_enlargements} and~\ref{lem:pre_lifting} at this level. For large $x$, $Y\ge x^{1.9\mu_0}$ by Definition~\ref{def:transfer_pair_condition} and $W_0=x^{o(1)}$.

Put $r=\lceil t(Y)/(1.5\mu_0)\rceil$ and $Z=Y^{1/r}$. Then $2\le r\le400000$ and $t(Z)>0.75\mu_0$. Choose $r$ distinct primes outside $q$ in $[(1-1/(2r))Z,Z]$. Their product meets the conditions. The prime number theorem, the bounded number of possible $r$ and division by $r!$ give $\gg Y/(\log x)^{400000}$ choices.

Sum the discrepancies at the unit lifts modulo $e$ of a maximizing class at $q$. The result is the discrepancy at $q$ for $F\mathbf1_{(\cdot,e)=1}$. Removing this mask costs $\ll(x/q)x^{-0.6\mu_0+o(1)}$ by counting multiples of each added prime in the progression and in the coprime mean. The progression error of one per prime is absorbed since $q\le x^{0.542}$.

At each prime append one independently uniform unit to the permitted list. The sum of absolute lifted discrepancies for a fixed enlargement is at most $\varphi(e)$ times the expected enlarged maximum, since a uniform lift is available in that maximum. Average over $e$. The cost is at most a constant times $(\log x)^{400000}$ and one more factor $\tau(b)$ for the choices of $q\mid b$. The sum of the mask errors with any fixed divisor power has a power saving by Lemma~\ref{lem:pre_moments}. This proves the transfer.
\end{proof}

\begin{definition}[Saving]\label{def:transfer_saving}
Write $\mathcal E$ for the property that for every fixed $A,D>0$ the sum of $\tau(q)^D\max_r|\Delta(F;q,r)|$ over Definition~\ref{def:transfer_moduli} is $O_{A,D}(x(\log x)^{-A})$. Use the same convention for Definition~\ref{def:transfer_added_primes}, uniformly in the appended units.
\end{definition}

\begin{definition}[Coefficients]\label{def:transfer_coefficients}
At scale $N$ use support in $[c_1N,c_2N]$ for fixed $0<c_1<c_2$. Coefficients are bounded by fixed powers of $\tau$ and $\log x$. A smooth coefficient is a rescaled smooth cutoff with each fixed derivative bounded by a power of $\log x$ in the rescaled variable.
\end{definition}

\begin{definition}[Auxiliary cancellation]\label{def:transfer_auxiliary_cancellation}
A coefficient $\beta$ at $N$ has property $S$ if for some fixed $C$ and every $A>0$ one has $|\Delta(\beta\mathbf1_{(\cdot,v)=1};q,r)|\ll_A \tau(qv)^C N(\log x)^{-A}$ for all positive $q,v$ and unit $r$.
\end{definition}

\begin{lemma}[Choice of units]\label{lem:transfer_choice_of_units}
On the enlarged family a bound with every logarithmic saving for a single coherent unit suffices for Definition~\ref{def:transfer_saving}.
\end{lemma}
\begin{proof}
Take the coefficient bounds of Definition~\ref{def:transfer_coefficients}. Fix $D$ and bound the number of unit choices per prime by $C$. For $\tau(b)\le(\log x)^B$, choosing a unit independently at each prime realizes a maximizing class with probability at least $C^{-\omega(b)}=\tau(b)^{-\log_2 C}$. Take expectations and use a larger saving exponent. For the remaining moduli the progression and total divisor moments in Lemma~\ref{lem:pre_moments} give a bound $(x/b)\tau(b)^{O(1)}(\log x)^{O(1)}$ per discrepancy. Multiply by $\tau(b)(\log x)^{-B}$ and sum, choosing $B$ large. The logarithmic bound for $\sum_{b\le x}\tau(b)^k/b$ follows by the Euler product for fixed $k$.
\end{proof}

\begin{lemma}[Sparse errors]\label{lem:transfer_sparse_errors}
On Definition~\ref{def:transfer_moduli}, divisor and log bounded coefficients on $E$ integers in $[x/2,3x]$ have weighted discrepancy sum $\ll\sqrt{xE}(\log x)^{O(1)}$.
\end{lemma}
\begin{proof}
As in the boundary estimate of Lemma~\ref{lem:pre_partition_boundary}, an integer in a permitted class satisfies $q\mid W_0\prod_{j\in K}(m+h_j-h_i)$. Each factor is nonzero for sufficiently large $x$. Summing divisor weights on these divisors gives at most a fixed power of $\tau(W_0)\prod_{j\in K}\tau(m+h_j-h_i)$. Use $\tau(W_0)\le(\log x)^{O(1)}$, Cauchy--Schwarz on the support and H\"older's inequality with Lemma~\ref{lem:pre_moments}. For the means use $\sum_{q\le x}\tau(q)^D/\varphi(q)\ll(\log x)^{O_D(1)}$ and the same moment bound.
\end{proof}

\begin{definition}[Rough remainder]\label{def:transfer_rough_remainder}
Let $R(v)=\mathbf1_{\text{all prime factors of }v\text{ are at least }x^{0.07}}$, including $v=1$. On prime powers with $p<x^{0.07}$ put $C(p^j)=-1/j$ for $j\ge1$, and put $C=0$ elsewhere. Write $\exp_*(C)=\sum_{l\ge0}C^{*l}/l!$ for Dirichlet convolution with the usual identity at $l=0$.
\end{definition}

\begin{lemma}[Rough expansion]\label{lem:transfer_rough_expansion}
For $m\asymp x$, modulo $\mathcal E$, $R$ reduces to one free factor and factors of lengths $\le0.07+o(1)$, all but one satisfying $S$ at polynomial scales.
\end{lemma}
\begin{proof}
For $S$ use Definition~\ref{def:transfer_auxiliary_cancellation}. For $R$ in Definition~\ref{def:transfer_rough_remainder} we adapt the expansion of Lemma~\ref{lem:pre_expansion}. Euler factors give $R=\mathbf1*\exp_*(C)$ with $\mathbf1$ the constant function one. The absolute exponential has coefficients at most one since each local series is $(1-z)^{-1}$ at the allowed primes. Thus the unrestricted factor and the prime marks give an absolute divisor bound before any subdivisions.

Omit labels $p^j>x^{0.07}$. Such a product has a prime power divisor with exponent at least two and size between $x^{0.07}$ and $x^{0.14}$ by choosing the first crossing. There are $O(\sqrt Y\log x)$ such powers on a dyadic interval of size $Y$. Summing their multiples and using Lemma~\ref{lem:transfer_sparse_errors} justifies the omission.

Separate labels of size at least $x^{0.02}$ by the exponential addition formula. In the ordered sequence of smaller labels close each block at the first product of size at least $x^{0.02}$. The closed blocks are at most $x^{0.04}$, with one possible final block below $x^{0.02}$. For fixed block counts $l_j$ use weights $1/l_j!$ internally and $\prod l_j!/(\sum l_j)!$ outside. There are boundedly many blocks and only a fixed power of $\log x$ choices of the counts. The absolute internal coefficients are at most one, since dropping the block cuts leaves a single term of the absolute exponential.

For a closed block or separated label at scale $P\gg x^{0.019}$, the trivial progression bound handles moduli larger than a sufficiently high power of $\log x$. Otherwise put $Y=\exp(\sqrt{\log x})$. Let $E$ be the weight using only prime bases below $Y$.
We have
\[
 E\ll P^{1-1/\log Y}\prod_{p<Y}(1-p^{-1+1/\log Y})^{-1}
 \ll P\exp(-0.018\sqrt{\log x}).
\]
The first step follows from the absolute convolution exponential.
The last step follows from $p^{1/\log Y}\le e$ and the harmonic sum over primes. Mark the first base at least $Y$. Powers of exponent at least two cost $\ll P\sum_{p\ge Y}p^{-2}$ up to logarithmic powers. For exponent one fix the other labels, of product $d'$. All block cuts give interval conditions on that prime. The prime Siegel--Walfisz estimate on this interval gives any logarithmic saving since the upper scale is $\gg Y$ and $\log(P/d')\gg\sqrt{\log x}$. Remove the primes dividing the auxiliary integer at cost at most its divisor count. Summing the possible marked positions changes $1/h!$ to $1/(h-1)!$, so the other coefficients are bounded by one in absolute value after summing with these weights. The remaining sum of $1/d'$ is logarithmic. This proves property $S$.
\end{proof}

\subsection{Outer squares and reduced fractions}\label{sec:exterior_squares}

\begin{definition}[Conventions]\label{def:exterior_conventions}
Let $x$ tend to infinity. Use $e(u):=\exp(2\pi\mathrm{i} u)$, $e_b(u):=e(u/b)$ and $n\sim N$ for $N\le n<2N$. Fractions in $e_b$ use inversion modulo $b$. Write $A\preceq B$ if $|A|\ll_\epsilon x^\epsilon B$ for every fixed $\epsilon>0$.
\end{definition}

\begin{definition}[Scales]\label{def:exterior_scales}
All scales are polynomially bounded in $x$. A weight at scale $N$ has the form $w(n/N)$ with $w$ smooth on a fixed compact subset of $(0,\infty)$ and each fixed derivative $\preceq1$. Allow complex weights. Extend Dirichlet characters by zero on nonunits.
\end{definition}

\begin{definition}[Bilinear polynomial]\label{def:exterior_bilinear_polynomial}
Fix $H,M\ge1$, $Z:=HM$, a weight $w$ and coefficients $\alpha_m\preceq1$ supported on $m\asymp M$. For positive $i,j$ put
\[
 F_{\chi,i,j}(u):=\sum_{i\mid h,\ j\mid m}
 w(h/H)\overline{\alpha_m}\chi(m)e(uhm).
\]
\end{definition}

\begin{definition}[Mixed mean]\label{def:exterior_mixed_mean}
For a positive integer $f$ and $B,V\ge1$ let $\mathcal M_f(B,V;i,j)$ be the sum of
\[
 \int_{-V}^V |F_{\chi,i,j}(v/l+y/Z)|^2 dy
\]
over $l\sim B$ coprime to $f$, units $v\bmod l$ and primitive $\chi\bmod f$.
\end{definition}

\begin{definition}[Hybrid mean]\label{def:exterior_hybrid_mean}
For integers $k\ge1$, $U,V,D\ge1$ take $c_{u,v}$ on reduced positive pairs with $uv\asymp D$. Sum over primitive $\rho$ and all $\xi$. Set
\[
 \mathcal L:=\int_{-V}^V\sum_{\substack{q\sim U\\(q,k)=1}}
 \sum_{\rho\bmod q}^{*}\sum_{\xi\bmod k}
 |\sum_{(u,v)=1}c_{u,v}
 (\rho\xi)(u)\overline{(\rho\xi)(v)}(u/v)^{\mathrm{i}t}|^2 dt.
\]
\end{definition}

\begin{lemma}[Hybrid large sieve]\label{lem:exterior_hybrid_large_sieve}
In Definition~\ref{def:exterior_hybrid_mean} one has $\mathcal L\preceq(kU^2 V+D)\sum|c_{u,v}|^2$.
\end{lemma}
\begin{proof}
Take the scales and conventions of Definitions~\ref{def:exterior_conventions} and~\ref{def:exterior_scales}. Apply Lemma~\ref{lem:pre_hybrid_sieve}. The change $s=t+3V$ gives $2V\le s\le4V$ after multiplying $c_{u,v}$ by $(u/v)^{-3\mathrm{i} V}$. This preserves the squared norm. Cover the modulus and height ranges by a bounded number of dyadic ranges and use Cauchy--Schwarz on the height pieces. A dyadic endpoint can be covered by a second overlapping interval. This proves the bound, also on any subfamily of the outer sum.
\end{proof}

\begin{lemma}[Weighted Burgess bound]\label{lem:exterior_weighted_burgess_bound}
For primitive $\rho$ of conductor $q>1$, $L\ge1$ and $|t|\le V$, $|\sum_n w(n/L)\rho(n)n^{\mathrm i t}|^2\preceq L\min(L,q^{3/8}V)$.
\end{lemma}
\begin{proof}
Use the trivial bound if $V>L$. Otherwise split the support into $O(V)$ intervals of length $O(L/V)$. The weight including the twist has total variation $\preceq1$ on each interval. Partial summation and Lemma~\ref{lem:pre_burgess} bound each sum by $\preceq(L/V)^{1/2}q^{3/16}$. The parameter two permits every conductor. Sum and square, and also use the trivial estimate. A coprimality restriction $(n,c)=1$ with $c\le x^{O(1)}$ is permissible by inclusion and exclusion, applying the same estimate to the shorter lengths and using $\tau(c)\preceq1$. Nonempty scales bounded below by a positive constant can be treated in the same way.
\end{proof}

\begin{definition}[Lengths after division]\label{def:exterior_lengths_after_division}
Write $[a,b]$ for the least common multiple. For positive integers $a,b,c$ put $H_b:=H/[i,b]$, $M_a:=M/[j,a]$, $I:=i/(i,b)$, $J:=j/(j,a)$ and $U:=B/(abc)$. Only nonempty ranges occur. A scale bounded above and below by positive constants may be taken as one.
\end{definition}

\begin{definition}[Two polynomials]\label{def:exterior_two_polynomials}
Take primitive $\rho\bmod q,\chi\bmod f$ with $q\asymp U$, $(q,f)=1$. Put $P_\rho(t):=\sum_{I\mid h,\ (h,c)=1}w(bh/H)\rho(h)h^{\mathrm i t}$ and $S_{\chi,\rho}(t):=\sum_{J\mid m,\ (m,bc)=1}\overline{\alpha_{am}}(\chi\rho)(m)m^{\mathrm i t}$. For arbitrarily small fixed $\epsilon>0$ let $\mathcal I_{abc}:=\sum_{q,\rho,\chi}\int_{|t|\le x^\epsilon V}|P_\rho S_{\chi,\rho}|^2dt$.
\end{definition}

\begin{lemma}[Separation]\label{lem:exterior_separation}
For Definitions~\ref{def:exterior_bilinear_polynomial}--\ref{def:exterior_two_polynomials} and fixed $A>0$, $\mathcal M_f(B,V;i,j)\preceq\sum_{abc\ll B,\ (abc,f)=1}(ab/c)\mathcal I_{abc}+O_A(x^{-A})$.
\end{lemma}
\begin{proof}
Use the divisibility conditions of Definition~\ref{def:exterior_lengths_after_division}. To apply Lemma~\ref{lem:pre_mixed}, separate the factors. For fixed $l$ split by $a=(m,l)$ and $b=(h,l/a)$, losing at most $\tau(l)^2$ in Cauchy--Schwarz. Write $l=abk$, $m=am'$, $h=bh'$. Then $(m',bk)=(h',k)=1$ and the phase at $v/l$ is $e_k(vh'm')$. Expand this phase on the units modulo $k$ in characters. Each unit modulo $k$ has at most $ab$ lifts. Let $C$ denote the multiplier for a character induced by $\rho\bmod q$ with $k=cq$.
We have
\[
 |C|\le \frac{ab}{\varphi(k)}
 |\sum_{u\bmod k}^{*}\overline{\rho(u)}e_k(u)|^2
 \preceq \frac{ab}{c}.
\]
The first step follows from orthogonality over $v$.
The last step follows from the primitive Gauss sum after removing nonunits.
The star here means units. Inclusion and exclusion on $(u,c)=1$ leaves only the divisor $c$ by summation over lifts modulo $q$. The remaining Gauss sum has magnitude at most $\sqrt q$. A primitive Gauss sum has squared magnitude $q$ by Parseval, since its additive transform vanishes at nonunits by primitivity. The conductor-one case gives the same upper bound. The remaining imprimitive restrictions on $h',m'$ are precisely the masks of Definition~\ref{def:exterior_two_polynomials}.

To separate the phase depending on $y$, collect coefficients $z_n$ with $n=ab h'm'\asymp Z$. Insert a fixed smooth function of $n/Z$ equal to one on that support. Fourier inversion in $\log(n/Z)$ gives the kernel $L_y(t):=\int_0^\infty W(s)e(ys)s^{-it} \frac{ds}{s}$.
For $|y|\le V$, integration by parts permits truncation at $|t|\le x^\epsilon V$ with arbitrary power saving. For the truncated integral against $\sum z_n(n/Z)^{\mathrm{i}t}$ extend the squared integral to all $y$. Plancherel first in $y$ and then in $\log s$ bounds it by a constant times the integral of $|\sum z_n(n/Z)^{\mathrm{i}t}|^2$ on the truncated range. Indeed $W$ is supported away from zero and infinity. Discard the constant phases from $ab/Z$ and $\chi(a)$. The product is the one in Definition~\ref{def:exterior_two_polynomials}. All discarded errors are negligible after summing polynomially many terms.
\end{proof}

\begin{lemma}[Reduced pairs]\label{lem:exterior_reduced_pairs}
One has $\mathcal M_f(B,V;i,j)\preceq fZ(B^2 V+Z)/(ij)$.
\end{lemma}
\begin{proof}
Fix $a,b,c,\chi$ in Lemma~\ref{lem:exterior_separation}. Replace $P_\rho$ by its conjugate inside the absolute value. Extract $d=(h,m)$ in the two polynomials. In a fixed $d$ sum, put $(u,v)=(m/d,h/d)$. The common factor in the character modulo $q$ restricts to $(d,q)=1$. The factor $\chi(du)$ stays in the coefficients, which are independent of $q,\rho,t$. Both integer masks in Definition~\ref{def:exterior_two_polynomials} also stay in the coefficients. The common-divisor restriction on $q$ can be dropped after forming each square. Thus Lemma~\ref{lem:exterior_hybrid_large_sieve} with $k=1$ applies to reduced pairs of height $\asymp Z/(abd^2)$. Let $N_d$ be their squared coefficient norm.
We have
\[
 N_d\preceq H_bM_a\frac{(I,d)(J,d)}{d^2}.
\]
The first step follows from counting the multiples of $I/(I,d)$ and $J/(J,d)$. This bound includes the cases in which one of the counts is bounded, since a nonempty interval has upper endpoint at least the required multiple.

Use the triangle inequality in the mean-square norm over $q,\rho,t$.
We have
\[
 \sum_{d\ll x^{O(1)}}\frac{\sqrt{(I,d)(J,d)}}d\preceq1 .
\]
The first step follows from Cauchy--Schwarz and $\sum_{d\le X}(I,d)/d\le\tau(I)(1+\log X)$ by divisor expansion.
We have
\[
 \mathcal I_{abc}\preceq f H_b M_a(U^2 V+Z/(ab)).
\]
The first step follows from summing over at most $f$ characters.
In Lemma~\ref{lem:exterior_separation} the prefactor times $H_b M_a$ is $Z(i,b)(j,a)/(ijc)$. Sum over $c$ harmonically and use the same divisor bound for $a,b$. This proves the assertion.
\end{proof}

\begin{lemma}[Fixed characters]\label{lem:exterior_averaging_the_fixed_characters}
In Definition~\ref{def:exterior_mixed_mean} we have $\mathcal M_f(B,V;i,j)\preceq Z(fB^{19/8}V^2+Z+fBHV)/(ij)$.
\end{lemma}
\begin{proof}
First take $q>1$ in Definition~\ref{def:exterior_two_polynomials}. On writing $h=Ih'$ the first sum is zero if a required unit condition fails.
We have
\[
 |P_\rho(t)|^2\preceq H_b\min(H_b,U^{3/8} V).
\]
The first step follows from Lemma~\ref{lem:exterior_weighted_burgess_bound} and the trivial bound in the remaining case.
For $S_{\chi,\rho}$ use Lemma~\ref{lem:exterior_hybrid_large_sieve} with $k=f$, numerator $m$, denominator one and height $\asymp M/a$. Its common coefficients include $J\mid m$ and $(m,bc)=1$. Their squared norm is $\preceq M_a$. Enlarge the primitive characters modulo $f$ to all characters. The varying characters remain primitive and $(q,f)=1$.
We have
\[
 \mathcal I_{abc}(q>1)\preceq H_b M_a(f U^{19/8}V^2+H_bM/a).
\]
The first step follows from the preceding bound for $P_\rho$ and the hybrid estimate for $S_{\chi,\rho}$.
For the first term use $U^{3/8}V$ in the minimum, and for the second use $H_b$. The two choices are valid separately on the two positive terms from Lemma~\ref{lem:exterior_hybrid_large_sieve}.

For $q=1$ use $|P_\rho|\preceq H_b$ and Lemma~\ref{lem:exterior_hybrid_large_sieve} at the single modulus one. This gives $H_b M_a(f V H_b+H_bM/a)$ up to the allowed loss. Here $c\asymp B/(ab)$.

In Lemma~\ref{lem:exterior_separation} factor out $Z/(ij)$. The remaining multiplier is $(i,b)(j,a)/c$. The term with $U^{19/8}$ sums by the divisor estimate in Lemma~\ref{lem:exterior_reduced_pairs}. Consider the second term.
We have
\[
 \sum_{abc\ll B}\frac{(i,b)(j,a)}{c} \frac{H_b M}{a}
 \le Z\sum_{abc\ll B}\frac{(i,b)^2(j,a)}{iabc}\preceq Z
\]
The first step follows from the definition of $H_b$.
The last step follows from $(i,b)^2\le i(i,b)$ and divisor summation. For conductor one sum $1/c$ on its dyadic interval and use $\sum_{a\ll B/b}(j,a)\ll(B/b)\tau(j)$. Extract $fV$.
We have
\[
 \sum_{ab\ll B}\frac{(i,b)(j,a)H}{[i,b]}\preceq BH\sum_{b\ll B}\frac{(i,b)^2}{ib^2}\preceq BH.
\]
The first step follows from the preceding sum over $a$.
The last step follows from the divisor bound for $i$.
These are the three stated terms.
\end{proof}

\begin{lemma}[Variable mask]\label{lem:exterior_variable_mask}
Lemmas~\ref{lem:exterior_reduced_pairs} and~\ref{lem:exterior_averaging_the_fixed_characters} remain valid with $(m,c_0)=1$ in Definition~\ref{def:exterior_bilinear_polynomial}, even for $c_0\le x^{O(1)}$ varying with the fraction and character.
\end{lemma}
\begin{proof}
Expand by $d\mid(c_0,m)$, apply Cauchy--Schwarz with cost at most $\tau(c_0)$ and drop $d\mid c_0$ from the resulting nonnegative sums. Replacing $j$ by $[j,d]$ costs $\sum_{d\le x^{O(1)}}(d,j)/d\preceq1$, as in Lemma~\ref{lem:pre_mixed}.
\end{proof}

\begin{definition}[Modulus scales]\label{def:exterior_modulus_scales}
Take $R,Q\ge1$ and $r\sim R$, $q\sim Q$, with $rq$ squarefree. At each $r$ fix a unit $a_r$. Allow an arbitrary subfamily of pairs and units $a_{rq}$ restricting to $a_r$ modulo $r$. With Definition~\ref{def:exterior_bilinear_polynomial} put
\[
 T_{r,q}:=\sum_{(h,m)=1,\ (m,rq)=1}w(h/H)\alpha_m e_{rq}(a_{rq} h/m).
\]
\end{definition}

\begin{definition}[Size conditions]\label{def:exterior_size_conditions}
Assume $Z\ge R$, $Z\sqrt R\le Q^2$, $H\sqrt R\le Q$ and $\sqrt R Z^{11/8}\le Q^{19/8}$. Put $Y_0:=\sqrt{Z/R}$. Choose a nonnegative smooth $W$ supported on a compact subset of $(0,\infty)$ with $W\ge1$ on $[1,2]$.
\end{definition}

\begin{definition}[Frequency weights]\label{def:exterior_frequency_weights}
For $s\bmod rq$ and $q\ge1$ set $n:=(q,s)$ and $t:=q/n$. With $\mu$ the M\"obius function put $\omega_q(s):=\prod_{p\mid n,\ p\nmid t}(p/(p+1))\sum_{l\mid n,\ (l,t)=1,\ lt\ge Y_0}\mu^2(l)/l$.
\end{definition}

\begin{definition}[Products]\label{def:exterior_products}
Put $G_{\chi,i,j}:=F_{\chi,i,j}\overline{F_{\bar\chi,j,i}}$ and $G_\chi:=\sum_{i,j\ll H}\mu(i)\mu(j)G_{\chi,i,j}$, including all divisors of the supported $h$. For $\chi\bmod r$ put
\[
 \mathcal A_r(\chi,\omega,G):=\sum_{q\ge1}W(q/Q)
 \sum_{s\bmod rq}\omega_q(s)\chi(s)G(s/(rq)).
\]
\end{definition}

\begin{lemma}[Positive extension]\label{lem:exterior_positive_extension}
For squarefree $r\sim R$, summing over the selected pairs, $\sum_q |T_{r,q}|^2\le\varphi(r)^{-1}\sum_{\chi\bmod r}\overline{\chi(a_r)}\mathcal A_r(\chi,\omega,G_\chi)$.
\end{lemma}
\begin{proof}
We derive the projection in Lemma~\ref{lem:pre_majorant} to specify the extension to nonsquarefree $q$. Work with primitive pairs $z=(h,m)$ and $z'=(h',m')$ with $(mm',r)=1$, and put $D:=hm'-h'm$. For $p\mid q$ in a chosen pair of moduli, the phase on the projective line modulo $p$ is a nonconstant additive character of $h/m$ on the finite classes and zero at infinity. Its sum is zero and its squared norm is $p$. Cauchy--Schwarz after projection orthogonal to constants in every factor gives the kernel $e_r(a_rD/(qmm'))\prod_{p\mid q}p(\mathbf1_{p\mid D}-1/(p+1))$.
Indeed projective equality is exactly $p\mid D$.

For $p^j\Vert q$ outside $r$, allow indices $0\le k\le j$. Write $c_d(D):=\sum_{u\bmod d}^{*} e_d(uD)$ over units. The kernels for indices $0,1,k\ge2$ respectively are $\frac p{p+1}, c_p(D)+\frac1{p+1}, c_{p^k}(D)$.
The first is constant and the second equals the projected kernel at $p$. For $k\ge2$ the last kernel is $p^k\mathbf1_{p^k\mid D}-p^{k-1}\mathbf1_{p^{k-1}\mid D}$. Each projective class modulo $p^{k-1}$ has $p$ lifts by normalizing a unit coordinate. Positivity follows by Cauchy--Schwarz on these lifts.

For $p\mid r$, let $j$ be the exponent of $p$ in $q$ and put $b_p:=rq/p^{j+1}$. Use only index $j$.
We have
\[
 \sum_{\substack{s\bmod p^{j+1}\\smm'\equiv a_r\bmod p}}
 e_{p^{j+1}}(sD/b_p)
 =p^j\mathbf1_{p^j\mid D}
 e_{p^{j+1}}(a_r(h/m-h'/m')/b_p).
\]
The first step follows from summing over the lifts of $a_r$ at $p$. The right side is positive semidefinite by diagonal conjugation.

Multiply the kernels and add all index choices with $\prod p^k\ge Y_0$. Products are positive semidefinite by tensoring Gram vectors.

Each chosen squarefree pair contributes its original projected kernel, since $q\ge Q\ge Y_0$. Sum over all $q$ with weight $W(q/Q)$. By the Chinese remainder theorem the coefficient of $e_{rq}(sD)$ is $\mathbf1_{smm'\equiv a_r\bmod r}\omega_q(s)$.

At primes outside $r$ the nonzero frequencies force their conductor index, giving the product $t$. Zero frequencies permit index zero or one, with relative weight $1/p$ for the latter. This gives exactly Definition~\ref{def:exterior_frequency_weights}.

Expand the congruence by character orthogonality and the two primitive-pair restrictions by M\"obius inversion. Pair $h$ with $m'$ and $h'$ with $m$ in the phase. This gives Definition~\ref{def:exterior_products} and the inequality.
\end{proof}

\begin{lemma}[Small denominators]\label{lem:exterior_small_denominators}
The principal contribution in Lemma~\ref{lem:exterior_positive_extension} and the nonprincipal contribution with $\omega-1$ in place of $\omega$ are each $\preceq Q^2 Z$ in absolute value at fixed $r$.
\end{lemma}
\begin{proof}
We derive the small-denominator bound in Lemma~\ref{lem:pre_small_denominators} by spacing. For $t\sim T$ the reduced fractions $u/(rt)$ have spacing at least $1/(4rT^2)$ modulo one.

The sum of squared Fourier coefficients of $F_{\chi,i,j}$ is $\preceq Z/(ij)$ by counting factorizations of $hm$.
We have
\[
 \sum_{t\sim T}\sum_{u\bmod rt}^{*}
 |G_{\chi,i,j}(u/(rt))|\preceq (Z+rT^2)Z/(ij).
\]
The first step follows from Cauchy--Schwarz and the large sieve for spaced points. To see the latter, on disjoint arcs of length $\delta$ about the points, bound the value of $|F|^2$ by its arc mean plus the integral of $2|F F'|$. Parseval and the frequency bound $O(Z)$ give the multiplier $O(\delta^{-1}+Z)$.

Write $q=nt$ and $s=nu$. The identities $(u,rt)=(n,r)=1$ hold on the support of the character. The weight is at most one, equals one if $t\ge Y_0$, and is $\preceq t/Y_0$ otherwise by counting divisors. Write $E_T$ for the principal term divided by $\varphi(r)$.
We have
\[
 |E_T|\preceq\frac Q{rT}\min(1,T/Y_0)(Z+rT^2)\frac Z{ij}
 \preceq Q^2Z/(ij).
\]
The first step follows from the preceding estimate on the scale $T$.
The last step follows from $Z=RY_0^2$, $Y_0\le Q$ and $T\ll Q$.

For a nonprincipal character only $t<Y_0$ remains in the difference. Subtracting one from Definition~\ref{def:exterior_frequency_weights} replaces the divisor sum by the negative sum over $lt<Y_0$. Expand the prefactor as a sum over squarefree $v\mid n$ with $(v,t)=1$, with coefficients of absolute value at most $1/v$.

For fixed $l,v$, the sum of $\chi(n)W(nt/Q)$ over multiples of $[l,v]$ is $\preceq\sqrt r$. Indeed remove the imprimitive mask by inclusion and exclusion and factor out each multiplier. Let $E$ be the sum for a primitive nonprincipal character of conductor $f$ and set $\widehat W(z):=\int_{\mathbb R} W(v)e(-zv)dv$.
We have
\[
 |E|\le \frac U{\sqrt f}\sum_{k\ne0}|\widehat W(kU/f)|\ll\sqrt f .
\]
The first step follows from Poisson summation at scale $U$ and the primitive Gauss sum.
The last step follows from rapid decay of the Fourier transform.
The zero mode vanishes.

The sum of $1/(lv)$ costs at most logarithmic powers. The spaced-points bound for $T\le Y_0$ now gives $\preceq\sqrt R Z^2/(ij)$ after averaging over characters. Use $\sqrt R Z\le Q^2$ and sum $1/(ij)$ harmonically.
\end{proof}

\begin{definition}[Conductor]\label{def:exterior_conductor}
For a nonprincipal $\chi\bmod r$ put $r=fc$ where $\chi^*$ of conductor $f>1$ induces $\chi$. Given $l\mid c$ put $a:=c/l$. Choose an even Schwartz function $K$ with smooth compactly supported transform equal to one on $[-C,C]$, containing all frequencies of $G_{\chi,i,j}$ divided by $Z$.
\end{definition}

\begin{lemma}[Two transformations]\label{lem:exterior_two_transformations}
For $G=G_{\chi,i,j}$ the contribution of $l$ to $\mathcal A_r(\chi,1,G)$ is $\mu(l)\chi^*(l) Z\int_0^1G(u)\Phi(u) du$, with $\Phi$ given below.
\end{lemma}
\begin{proof}
For the identities of Lemmas~\ref{lem:pre_character_smoothing} and~\ref{lem:pre_double_poisson}, periodize $ZK(Zu)$ on the unit circle. Convolution fixes $G$ by Definition~\ref{def:exterior_conductor}. Write $\Phi(u)$ for the resulting kernel.
We have
\[
 \Phi(u)=\sum_{q\ge1}W(q/Q)\sum_{n\in\mathbb Z}
 \chi^*(n)K(Z(n/(faq)-u)).
\]
The first step follows from expanding the condition $(s,c)=1$ and summing the lifts of $s=ln$.
Use Poisson summation in $n$ on classes modulo $f$. The Gauss sum $\tau_*:=\sum_{v\bmod f}\chi^*(v)e_f(v)$ has $|\tau_*|=\sqrt f$.
On the class $n=v+fj$ the argument of $K$ is $Z(j+v/f-aqu)/(aq)$. Thus the Fourier integral at $k$ has scale $aq/Z$ and the translation contributes $e_f(kv)e(-akqu)$.
We have
\[
 \Phi(u)=\frac{a\tau_*}{Z}\sum_{k\ne0}\overline{\chi^*(k)}
 \sum_{q\ge1} qW(q/Q)\widehat K(aqk/Z)e(-akqu).
\]
The first step follows from Poisson summation in each residue class modulo $f$ and the primitive Gauss sum. Since $f>1$ the zero mode vanishes.

Set $T_0:=Z/(aQ)$ and $W_1(y,z):=\int v W(v)\widehat K(yv)e(-zv) dv$.
We have
\[
 \Phi(u)=\frac{aQ^2\tau_*}{Z}\sum_{k\ne0}\sum_{b\in\mathbb Z}
 \overline{\chi^*(k)}W_1(k/T_0,Q(aku-b)).
\]
The first step follows from Poisson summation over $q$.
The first argument has bounded support, and integration by parts gives rapid decay in the second with each fixed derivative.
\end{proof}

\begin{definition}[Centers]\label{def:exterior_centers}
In Lemma~\ref{lem:exterior_two_transformations} write $(k,b)=n(t,b_1)$ with $n\ne0$, $t>0$, $(t,b_1)=1$. Set $g:=(a,b_1)$, $d:=a/g$, $v:=b_1/g$. The center is $v/(dt)$ with $(v,dt)=1$. On nonzero terms $(dt,f)=1$.
\end{definition}

\begin{definition}[Center scales]\label{def:exterior_center_scales}
Take dyadic $l\sim L$, $g\sim G_0$, $d\sim D$, $t\sim B$ and $1+Z|u-v/(dt)|\sim V$. Put $P:=Z/(G_0D QB V)$. Then $fLG_0D\asymp R$.
\end{definition}

\begin{lemma}[Cancellation at a center]\label{lem:exterior_cancellation_at_a_center}
The sum over $n$ at a fixed center before the prefactor in Lemma~\ref{lem:exterior_two_transformations} is $\ll\min(P,\sqrt f)$. For $P<1$ it is $O_A(P^A)$ for each fixed $A$.
\end{lemma}
\begin{proof}
Fix the center and the scales in Definitions~\ref{def:exterior_centers} and~\ref{def:exterior_center_scales}. The arguments of $W_1$ are $nt/T_0$ and $nQat(u-v/(dt))$. The maximum of the two absolute values is comparable to $|n|/P$. The weight is therefore a Schwartz function of $n/P$ with uniformly bounded seminorms. Indeed after rescaling the two linear coefficients are bounded and at least one has magnitude bounded below. Use the compact support or the rapid decay in Lemma~\ref{lem:exterior_two_transformations} accordingly. The trivial bound is $O(P)$, with arbitrary decay when $P<1$ since $n=0$ contributes zero. Applying the primitive Poisson estimate in Lemma~\ref{lem:exterior_small_denominators} to this Schwartz function gives $O(\sqrt f)$. Taking the smaller of the two bounds proves the claim.
\end{proof}

\begin{lemma}[Fixed conductor]\label{lem:exterior_fixed_conductor}
At fixed $f>1$ the sum of $|\mathcal A_r(\chi,1,G_{\chi,i,j})|/\varphi(r)$ over squarefree $r\sim R$ and characters of conductor $f$ is $\preceq RQ^2 Z/(fij)$.
\end{lemma}
\begin{proof}
We prove the estimate of Lemma~\ref{lem:pre_fixed_average} with the bound of Lemma~\ref{lem:exterior_cancellation_at_a_center}. Let $C_P:=\min(P,\sqrt f)$ and let $E$ denote the factor outside the integral on a block after normalization by $Z/\varphi(r)$.
We have
\[
 |E|\preceq \frac{Q^2 C_P}{L\sqrt f}.
\]
The first step follows from Lemmas~\ref{lem:exterior_two_transformations} and~\ref{lem:exterior_cancellation_at_a_center}.
Take $P\ge x^{-\epsilon}$ with $\epsilon$ arbitrarily small. The omitted terms have arbitrary power saving by Lemma~\ref{lem:exterior_cancellation_at_a_center}. Indeed $|k|\ll T_0$ and $|b|$ can first be truncated at a fixed power of $x$ by rapid decay, or one can sum the decaying tail in $|b|$ directly.

Fix $l,g$. A denominator $dt\asymp D B$ has at most $\tau(dt)$ decompositions, each fixing $a$ and $r$. The number of relevant lifts per residue $v\bmod dt$ is $\ll1+V/Z\ll 1+x^\epsilon/Q$.

Put $y:=Z(u-v/(dt))$. Apply Cauchy--Schwarz over $d,t,v,\chi^*,y$ to the two factors in $G_{\chi,i,j}$. The mask $(m,c)=1$ is permitted by Lemma~\ref{lem:exterior_variable_mask}. Enlarging the family to all denominators in a bounded number of dyadic intervals and all primitive characters is valid for each squared factor.

For fixed $l,g$ let $E$ denote the sum of absolute integrals.
We have
\[
 E\preceq\min\{\frac{fD^2 B^2 V+f Z}{ij},
 \frac{f(DB)^{19/8}V^2+Z+f DBHV}{ij}\}.
\]
The first step follows from Lemmas~\ref{lem:exterior_reduced_pairs} and~\ref{lem:exterior_averaging_the_fixed_characters} at scale $DB$ with $dy=Zdu$. Both bounds are symmetric in $i,j$.

Sum over $O(LG_0)$ choices and divide by $RQ^2Z/(fij)$. The multiplier on either numerator becomes $C_P/(L\sqrt f D Z)$ up to constant factors.

If $f\le LD$ use the first estimate. Normalize the two terms of the first estimate.
We have
\[
 \frac{C_P\sqrt f D B^2 V}{LZ}
 \le \frac{\sqrt f Z}{LG_0^2 D Q^2 PV},
 \frac{C_P\sqrt f}{LD}\le1.
\]
The first step follows from the bound on $DB$ and $C_P\le P$.
Here we used $C_P\le P$ in the first term and $C_P\le\sqrt f$ in the second. The reduced-pair estimate in Lemma~\ref{lem:exterior_reduced_pairs} avoids the additional exponent $3/8$ on the denominator and the additional factor $V$ in this range. Definition~\ref{def:exterior_size_conditions} bounds the first up to $x^{O(\epsilon)}$.

If $f>LD$ use the second estimate.
We have
\[
 \frac{C_P\sqrt f (DB)^{19/8}V^2}{LD Z}
 \le\frac{\sqrt f Z^{11/8}}{LD(G_0 Q)^{19/8}P^{11/8}V^{3/8}} .
\]
The first step follows from the same bound on $DB$ for the first term.
This follows from $DB=Z/(G_0 QPV)$ and $C_P\le P$. The remaining two terms are at most $1/(LD)$ and $\sqrt f H/(LG_0 D Q)$ respectively, using $C_P\le\sqrt f$ and $C_P\le P$ in that order. All three are $\preceq1$ by Definition~\ref{def:exterior_size_conditions} and $f\le2R$. There are only logarithmically many scales in each variable. Taking $\epsilon$ arbitrarily small proves the assertion.
\end{proof}

\begin{lemma}[Reciprocal mean square]\label{lem:exterior_reciprocal_mean_square}
Under Definitions~\ref{def:exterior_modulus_scales} and~\ref{def:exterior_size_conditions},
\[
 \sum_{r,q: (r,q)\ {\mathrm{chosen}}} |T_{r,q}|^2\preceq RQ^2 Z .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:exterior_positive_extension}. The principal term and the nonprincipal correction are bounded by Lemma~\ref{lem:exterior_small_denominators} after summing over $r$. For the nonprincipal terms with weight one, sum Lemma~\ref{lem:exterior_fixed_conductor} over $f\le2R$ and $i,j\ll H$. Each harmonic sum is $\preceq1$.
\end{proof}

\begin{definition}[Discrepancy]\label{def:exterior_discrepancy}
Use $\Delta(F;b,a)$ from Definition~\ref{def:transfer_discrepancy}. Give each prime a bounded list of units and combine the lists by the Chinese remainder theorem at squarefree $b$. A coherent choice fixes one unit per prime for the entire family.
\end{definition}

\begin{definition}[Outer sequence]\label{def:exterior_outer_sequence}
For a smooth $G$ on a fixed compact subinterval of $(0,\infty)$ with every fixed derivative $\preceq1$ take
\[
 F(n):=G(n/x)\sum_{\substack{m\mid n\\m\le x^{0.552}}}\alpha_m,
 |\alpha_m|\preceq1 .
\]
The coefficients are common to all moduli. The remaining factor $n/m$ has scale at least $x^{0.448}$.
\end{definition}

\begin{definition}[Enlarged moduli]\label{def:exterior_enlarged_moduli}
Write $t(d):=\log_x d$. Take any family of squarefree $b$ with $0.573204\le t(b)\le0.573210$. For each $b$ choose one divisor $r$ with $0.146498\le t(r)\le0.146500$ and write $b=rq$.
\end{definition}

\begin{lemma}[Exponent checks]\label{lem:exterior_exponent_checks}
For $r\sim R,q\sim Q,m\sim M$, $M\le x^{0.552}$, let $1\le H\ll x^{0.000002}RQM/x$. Then Definition~\ref{def:exterior_size_conditions} holds for large $x$.
\end{lemma}
\begin{proof}
Use the ranges of Definition~\ref{def:exterior_outer_sequence}.
We have
\[
 t(Q)\ge0.426704,
 t(H)\le0.125222, t(HM)\le0.677232.
\]
The first step follows from the endpoint bounds for the nonempty blocks, up to $O(1/\log x)$.
The last two upper bounds allow $t(M)\le0.552010$. Also $t(M/H)\ge1-0.573210-0.000002=0.426788$ up to the same error. This proves $HM\ge R$, even after division of $H,M$ by a common factor $d\ll H$ on a nonempty block. Bound the three differences from above, allowing $O(1/\log x)$ in each row.
We have
\[
 \begin{array}{c|r}
 t(Z\sqrt R/Q^2)&-0.102926\\
 t(H\sqrt R/Q)&-0.228232\\
 t(\sqrt R Z^{11/8}/Q^{19/8})&-0.008978
\end{array}
\]
The first step follows from substitution of the preceding exponents.
For example the last is at most $0.146500/2+11(0.677232)/8-19(0.426704)/8$. Reducing either length only improves the upper bounds.
\end{proof}

\begin{lemma}[Coherent units]\label{lem:exterior_coherent_units}
For Definitions~\ref{def:exterior_discrepancy}--\ref{def:exterior_enlarged_moduli} and any coherent choice,
\[
 \sum_b|\Delta(F;b,a_b)|\preceq x^{1-0.000038}.
\]
\end{lemma}
\begin{proof}
Apply the completion in Lemma~\ref{lem:pre_poisson_completion} with the smooth weight depending on $m$, then use Lemma~\ref{lem:exterior_reciprocal_mean_square}. Restrict first to $m\sim M$, and write $N:=x/M$. Only $(m,b)=1$ occurs.
We have
\[
 \Delta(F_M;b,a_b)=
 \sum_{\substack{m\sim M\\(m,b)=1}}\frac{x\alpha_m}{bm}
 \sum_{h\ne0}\widehat G(hx/(bm))
 (e_b(a_bh/m)-c_b(h)/\varphi(b)).
\]
The first step follows from Poisson summation in the second variable.
The zero terms cancel. For the coprime mean the inverse of $m$ permutes the units. Since $b$ is squarefree, $|c_b(h)|\le(h,b)$ by the prime factors.
We have
\[
 \sum_{h\ne0}|\widehat G(hx/(bm))|(h,b)\preceq b/N .
\]
The first step follows from summing a decaying majorant over multiples of each divisor of $b$.
The mean terms thus cost $\preceq M$ in total, since $\sum_{b\le x}1/\varphi(b)\preceq1$.

Separate signs of $h$ and dyadic blocks for $r,q$. A smooth dyadic partition restricts $|h|$ to scales $1\le H\ll x^{0.000002} RQ/N$, with negligible error by integration by parts.

After extracting $N/(RQ)$ the remaining weight is $\frac{\phi(z)}{uv}\widehat G(\pm HNz/(RQ uv)), u:=m/M, v:=b/(RQ), z:=|h|/H$, with a smooth compact cutoff $\phi$ away from zero.

All derivatives on the fixed support are $\preceq1$ by rapid decay. Applying the fundamental theorem of calculus successively in $u$ and $v$ separates this weight into integrals of smooth weights in $z$ with restrictions $m/M\ge u_0$, $b/(RQ)\ge v_0$. The first restriction changes the common coefficients and the second selects a subfamily. The two signs preserve coherence.

Extract $d=(|h|,m)$ and cancel it in the phase, imposing $(d,b)=1$ on the family. For each $d$ the two scales are $H/d,M/d$ and the new coefficient is $\alpha_{dm'}$ at $m'$. Scales within constant factors of one may be set equal to one. Apply Lemmas~\ref{lem:exterior_exponent_checks} and~\ref{lem:exterior_reciprocal_mean_square}. Denote the contribution of this block by $E$.
We have
\[
 |E|\preceq \frac N{RQ}\sum_{d\ll H}
 \sqrt{RQ\cdot RQ^2 HM/d^2}
 \preceq x^{1/2+0.000001}\frac{RQ}{\sqrt R}.
\]
The first step follows from Cauchy--Schwarz over $O(RQ)$ moduli and the reciprocal mean square.
The last step follows from the bound on $H$ and $MN=x$. The exponent is at most $1/2+0.000001+0.573210-0.146498/2=1-0.000038$ up to the dyadic error. Summing the blocks proves the estimate.
\end{proof}

\begin{theorem}[Smooth distribution]\label{thm:exterior_smooth_distribution}
For Definitions~\ref{def:exterior_discrepancy}--\ref{def:exterior_enlarged_moduli} and fixed $D>0$,
\[
 \sum_b\tau(b)^D\max_a|\Delta(F;b,a)|\ll_D x^{1-0.000030}.
\]
\end{theorem}
\begin{proof}
Omit moduli with empty lists. Choose independently a uniformly random permitted unit at each prime. A maximizing class at $b$ is selected with probability at least $C^{-\omega(b)}$ if each list has size at most $C$, where $\omega(b)$ counts distinct primes. Since $C^{\omega(b)}\tau(b)^D\preceq1$, taking expectations in Lemma~\ref{lem:exterior_coherent_units} proves the assertion. This is the averaging in Lemma~\ref{lem:pre_averaging}. The slack of $0.000008$ absorbs the subpower factors.
\end{proof}

\begin{definition}[Shifts and scale]\label{def:exterior_shifts_and_scale}
Fix an admissible tuple of 34 distinct integers $h_j$ and an erased index $i$. Put $K:=\{1,\ldots,34\}\setminus\{i\}$, $w_0:=\log\log\log x$, $W_0:=\prod_{p\le w_0}p$, $b_1:=\varphi(W_0)\log x/W_0$. Choose $c\bmod W_0$ with all $c+h_j$ units.
\end{definition}

\begin{definition}[Retained roots]\label{def:exterior_retained_roots}
A retained root $\mathbf r=(r_j)_{j\in K}$ has squarefree product $r_\circ$ coprime to $W_0$, $t(r_\circ)\le0.2866$ and $t(p)\le0.14825$ for $p\mid r_\circ$. Set $C_{\mathbf r}(y):=\sum_{p\mid r_\circ,\ t(p)\ge y}t(p)$.
\end{definition}

\begin{definition}[Outer support]\label{def:exterior_outer_support}
Require $C_{\mathbf r}(0.049)\le0.2$. For $0.000002\le y<0.049$ require
\[
 C_{\mathbf r}(y)\le\max(0.2,0.2866-1.5y).
\]
\end{definition}

\begin{definition}[Original moduli]\label{def:exterior_original_moduli}
Use all $q_0=W_0 d$ with $d$ a squarefree divisor of the product of two roots of Definitions~\ref{def:exterior_retained_roots}--\ref{def:exterior_outer_support}. Use $c+h_i$ at $W_0$ and any of the classes $h_i-h_j$, $j\in K$, at the remaining primes.
\end{definition}

\begin{lemma}[Placement]\label{lem:exterior_placement}
If $b=q_0 e$ is squarefree, $x^{0.573210}/2\le b\le x^{0.573210}$ and all prime lengths of $e$ are below $0.000002$, then $b$ satisfies Definition~\ref{def:exterior_enlarged_moduli}.
\end{lemma}
\begin{proof}
The length of $b$ is at least $0.573204$ for all sufficiently large $x$. Put $\delta:=0.000002$. For a prime of $b$ of length $y>\delta$, the length $L(y)$ on primes of $b$ of length at least $y$ comes from the two roots. If $y\ge0.049$ then $L(y)+y\le0.4+0.14825=0.54825$. For smaller $y$, when both tails exceed $0.2$, Definition~\ref{def:exterior_outer_support} gives $L(y)+y\le0.5732-2y$. Otherwise $L(y)+y\le0.2+0.2866+0.049=0.5356$. In each case $L(y)+y<t(b)$. Consequently the primes strictly smaller than this prime have total length at least $y$.

Start with the interval $[0,\delta]$. Insert the primes in increasing order, adjoining at each step the translate of the current union by the new prime length. For a length at most $\delta$ the intervals overlap. For a larger length use the preceding bound on the total already inserted. Thus all divisor lengths thickened on the right by $\delta$ cover $[0,t(b)+\delta]$. Apply this to $0.146500$ to obtain the required divisor.
\end{proof}

\begin{lemma}[Removing the added primes]\label{lem:exterior_removing_the_added_primes}
For Definition~\ref{def:exterior_original_moduli} and every fixed $D>0$ the sum in Theorem~\ref{thm:exterior_smooth_distribution} with $q_0$ in place of $b$ is $\ll_D x^{1-0.0000005}$.
\end{lemma}
\begin{proof}
Admissibility provides $c$ by the Chinese remainder theorem. Once $w_0$ exceeds all prime divisors of the nonzero shift differences, the other residues are distinct units. Let $Y:=x^{0.573210}/q_0$. Since $q_0\le W_0x^{0.5732}$, $Y\ge x^{0.000009}$ for large $x$. Put $k:=\lceil t(Y)/0.0000015\rceil$ and $Z_0:=Y^{1/k}$. Then $6\le k\le400000$ and $t(Z_0)>0.0000012$. Choose $k$ distinct primes outside $q_0$ in $[(1-1/(2k))Z_0,Z_0]$. Their product $e$ lies in $[Y/2,Y]$ and all their lengths lie in $[0.000001,0.0000015]$ for large $x$. The prime number theorem and division by $k!$ give $\gg Y/(\log x)^{400000}$ such products, uniformly since the number of possible $k$ is fixed. Lemma~\ref{lem:exterior_placement} applies.

For a maximizing unit at $q_0$ sum the discrepancies at the $\varphi(e)$ unit lifts modulo $b=q_0e$. This gives the discrepancy modulo $q_0$ with the extra condition $(n,e)=1$. Since $F(n)\preceq1$, removing the condition costs $\preceq (x/q_0)x^{-0.000001}$ per $q_0$. Indeed count multiples of each prime of $e$ in the progression and in the mean. The progression bound $x/(q_0p)+1$ absorbs the unit error.

Append one independently uniform unit to the list at each prime. The sum of absolute discrepancies over the lifts is bounded by $\varphi(e)$ times the expected maximum over the augmented lists, since the random lift is among them. Average over the available $e$. The factor $\varphi(e)\le Y$ cancels the number of choices up to a fixed logarithmic power. Each $b$ has at most $\tau(b)$ possible divisors $q_0$. Theorem~\ref{thm:exterior_smooth_distribution} therefore gives $\preceq x^{1-0.000030}$ for this part.

The sum of the removal errors is $\preceq x^{1-0.000001}$ by the harmonic sum over $q_0$. Both fit the claimed bound. This is the lifting argument of Lemma~\ref{lem:pre_lifting} with a fixed power saving.
\end{proof}

\begin{definition}[Average]\label{def:exterior_average}
Keep Definition~\ref{def:exterior_shifts_and_scale}, put $m:=n+h_i$ and take $g\ge0$ smooth of integral one with compact support in $(1,2)$. For a function $J$ of $n$ set
\[
 \langle J\rangle_x:=\frac{W_0 b_1^{34}}x
 \sum_{n\equiv c\bmod W_0}g(n/x)J(n).
\]
\end{definition}

\begin{definition}[Arrays]\label{def:exterior_arrays}
For $p>w_0$ write $\lambda_p(v):=(1-p\mathbf1_{p\mid v})/(p-1)$. Take uniformly bounded real arrays $U$ on Definitions~\ref{def:exterior_retained_roots}--\ref{def:exterior_outer_support}. For a squarefree $s$ coprime to $W_0$ write $\lambda_s^*(v):=\prod_{p\mid s}\lambda_p(v)$.
\end{definition}

\begin{definition}[Retained sum and norm]\label{def:exterior_retained_sum_and_norm}
Put $D_i(U):=b_1^{-33}\sum_{\mathbf r}U(\mathbf r)\prod_{j\in K}\lambda_{r_j}^*(n+h_j)$ and $\|U\|_x^2:=b_1^{-33}\sum_{\mathbf r}U(\mathbf r)^2/\varphi(r_\circ)$. A norm of a retained sum denotes the norm of its array.
\end{definition}

\begin{definition}[Auxiliary square]\label{def:exterior_auxiliary_square}
For $0<y\le0.2866$ let $H_x(y):=\sum_{s\le x^y,\ (s,W_0)=1}\mu^2(s)/\varphi(s)$. For fixed $0<y\le0.276$ put $B_y^\circ(m):=(y b_1^2)^{-1}(\sum_{s\le x^y,\ (s,W_0)=1}\mu^2(s)\lambda_s^*(m))^2$, summing over squarefree $s$.
\end{definition}

\begin{definition}[Positive weights]\label{def:exterior_positive_weights}
Use nonnegative coefficients $c_d\preceq1$ supported on squarefree $d\le x^{0.552-2y}$ with a bounded number of prime factors, all larger than $x^y$. Assume $\sum_d c_d/d=O(1)$. Set
\[
 B(m):=\sum_{d\mid m}c_d B_y^\circ(m/d).
\]
\end{definition}

\begin{lemma}[Harmonic mass]\label{lem:exterior_harmonic_mass}
For fixed $0<y\le0.2866$ one has $H_x(y)=yb_1+o(b_1)$ and $\|U\|_x^2=O(1)$.
\end{lemma}
\begin{proof}
For the norm use Definition~\ref{def:exterior_retained_sum_and_norm}. To obtain the harmonic mass in Lemma~\ref{lem:pre_harmonic}, write the summand on all positive integers as the convolution of $1/n$ with a multiplicative function $a$. It has $a(p)=-1/p$ for $p\le w_0$ and $a(p)=-a(p^2)=1/(p(p-1))$ for $p>w_0$, with all other positive prime powers zero. Multiplying the local series verifies the identity.
We have
\[
 \sum_d a(d)=\varphi(W_0)/W_0,
 \sum_d |a(d)|(1+\log d)\ll w_0(1+(\log w_0)^2).
\]
The first step follows from the Euler product for the convolution coefficients.
For the absolute product use $\prod_{p\le w_0}(1+1/p)\le\prod_{2\le n\le w_0}(1+1/n)$ and the convergence of $\sum_{n\ge2}(1+\log n)/(n(n-1))$. Summing $1/n$ up to $x^y/d$ and extending the main term to all $d$ costs at most the displayed absolute bound, since $y\log x\le\log d$ on the tail. This is $o(b_1)$ since $b_1\ge(\log x)/w_0$. Dropping all joint constraints and using $H_x(0.2866)$ on each coordinate bounds the norm.
\end{proof}

\begin{lemma}[Divisor coefficients]\label{lem:exterior_divisor_coefficients}
The weight of Definition~\ref{def:exterior_positive_weights} equals $\sum_{a\mid m}\alpha_a$ with $\alpha_a\preceq1$, supported on squarefree $a\le x^{0.552}$ coprime to $W_0$.
\end{lemma}
\begin{proof}
If $d\mid m$ is used in Definition~\ref{def:exterior_positive_weights} then $B_y^\circ(m/d)=B_y^\circ(m)$ since every prime of $d$ exceeds $x^y$. In the sum before squaring in Definition~\ref{def:exterior_auxiliary_square}, the coefficient of $\mathbf1_{l\mid m}$ is zero unless $l$ is squarefree, coprime to $W_0$ and at most $x^y$. Otherwise its absolute value is at most $lH_x(y)/\varphi(l)$ by summing the complementary divisor. On squaring, each prime of a least common multiple occurs in the first divisor, the second or both. Thus there are at most $3^{\omega(a)}$ assignments for a specified least common multiple $a$. Lemma~\ref{lem:exterior_harmonic_mass} and $l/\varphi(l)\le\tau(l)$ give a subpower bound. The marked product $d$ is coprime to both divisors and their least common multiple is at most $x^{2y}$. Multiplication by $d$ gives the required support, with at most a further $\tau(a)$ choices.
\end{proof}

\begin{definition}[Independent residues]\label{def:exterior_independent_residues}
At primes $p>w_0$ occurring in the expansions, let $m$ have independent uniform residues modulo $p$. Use $n+h_j=m+h_j-h_i$ at these primes and denote expectation by $\mathbb E$.
\end{definition}

\begin{lemma}[Transfer to local averages]\label{lem:exterior_transfer_to_local_averages}
Under Definitions~\ref{def:exterior_shifts_and_scale}--\ref{def:exterior_independent_residues},
\[
 \langle B(m)D_i(U)^2\rangle_x
 = b_1^{34} \mathbb E[B(m)D_i(U)^2]+o(1).
\]
\end{lemma}
\begin{proof}
Expand the average in Definition~\ref{def:exterior_average} with the factors in Definition~\ref{def:exterior_arrays}. Expand only the two retained sums first. Each selected indicator at $j$ requires $m\equiv h_i-h_j\bmod p$. Distinct selected sites at the same prime are incompatible. The surviving selections have modulus $q_0$ and a unit from Definition~\ref{def:exterior_original_moduli}.

For fixed selected primes in a coordinate, the sum over the complementary factors of the absolute constant coefficients is at most $H_x(0.2866)$. By Lemma~\ref{lem:exterior_harmonic_mass} this cancels the coordinate normalization up to a constant. At a selected prime at most 33 sites and three nonempty choices of the two indicators occur, with factor at most $(p/(p-1))^2$. Thus the sum of the absolute coefficients for each modulus is bounded by a fixed divisor power. This is the count in Lemma~\ref{lem:pre_assignments} with 33 retained sites. A prime chosen on one side only can still occur in the complementary constant factors on the other side. These were included in the harmonic sums.

Apply Lemma~\ref{lem:exterior_removing_the_added_primes} and Lemma~\ref{lem:exterior_divisor_coefficients} with $G(v)=g(v-h_i/x)$. The discrepancy error is $o(1)$ after multiplication by $W_0 b_1^{34}/x$, since $W_0 b_1^{34}=x^{o(1)}$. For the unit mean insert the expansion of Lemma~\ref{lem:exterior_divisor_coefficients}. A divisor $a$ sharing a prime with $q_0$ contributes zero.

For $(a,q_0)=1$ and a divisor $v\mid q_0$ the sum of $G(m/x)$ over multiples of $av$ is $x/(av)+O(1)$ by the bounded variation of $G$.
We have
\[
 \frac1{\varphi(q_0)}\sum_{\substack{a\mid m\\(m,q_0)=1}}G(m/x)
 =\frac{x}{a q_0}+O(\tau(q_0)/\varphi(q_0)).
\]
The first step follows from inclusion and exclusion and division by $\varphi(q_0)$.
Before normalization the total remainder is $\preceq x^{0.552}$ because $\sum_{q_0\le x}\tau(q_0)^C/\varphi(q_0)\preceq1$ for every fixed $C$. This last bound follows from the harmonic sum and the divisor bound.

The main term divided by $x/W_0$ is $W_0/(a q_0)$ for coprime divisors and zero otherwise. These are exactly the probabilities of the selected retained classes and the zeros at the primes of $a$ in Definition~\ref{def:exterior_independent_residues}. Summing proves the identity.
\end{proof}

\begin{theorem}[Outer average]\label{thm:exterior_outer_average}
For Definitions~\ref{def:exterior_shifts_and_scale}--\ref{def:exterior_independent_residues} one has
\[
 \langle B(m)D_i(U)^2\rangle_x
 = \|U\|_x^2\sum_d c_d/d+o(1).
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:exterior_transfer_to_local_averages}. Fix $d$ and condition on $d\mid m$, which has probability $1/d$. By Lemma~\ref{lem:exterior_divisor_coefficients} we can use $B_y^\circ(m)$ on this event. Expand its square as well as the two retained sums. With the common factor $b_1^{34}$ the normalization of the four sums is $1/(y b_1^{34})$.

At $p\nmid dW_0$ a single local factor has mean zero. Two factors at the same site have mean $1/(p-1)$. Two at distinct sites have mean $-1/(p-1)^2$ by mutual exclusion. In a product of three or four factors there are at least two distinct sites, since each site occurs at most twice. On any one of their zero residues at most two factors have magnitude one, and all others have magnitude $1/(p-1)$. Outside these residues all factors have magnitude $1/(p-1)$. The mean is thus $O(p^{-2})$ for either multiplicity. The first two moments agree with Lemma~\ref{lem:pre_local}.

In absolute value the sum of local possibilities is at most $1+34/(p-1)+O(p^{-2})$. At $p\mid d$ the two auxiliary variables cannot involve $p$, and retained occurrences give just $1/(p-1)$ each. The total over nonempty states at such a prime is $O(1/p)$.
We have
\[
 \prod_{w_0<p\le x^{0.2866}}(1+34/(p-1)+O(p^{-2}))\ll b_1^{34}.
\]
The first step follows from Mertens' product theorem.
Drop the support constraints only for upper bounds and use boundedness of the arrays. Let $E$ be the normalized contribution from a nonempty state other than a same-site match or any occurrence at $p\mid d$.
We have
\[
 |E|=O_y(\sum_{p>w_0}p^{-2}+\sum_{p\mid d}p^{-1})=o(1).
\]
The first step follows from summing at one exceptional prime before the other primes.
The last step follows from the support of $d$.
This is uniform in $d$ by Definition~\ref{def:exterior_positive_weights}.

The remaining terms pair the retained roots exactly and match the two auxiliary roots. Their products must be mutually coprime and avoid $d$. Removing the extra condition between the retained and auxiliary products costs $o(1)$ by the same product bound, since a shared prime carries two factors $1/(p-1)$. Removing the restriction at $d$ costs $O_y(\sum_{p\mid d}1/p)=o(1)$.

Write $E_d$ for the result at fixed $d$ before multiplying by $1/d$.
We have
\[
 E_d=\frac{H_x(y)}{yb_1}\|U\|_x^2+o(1)=\|U\|_x^2+o(1).
\]
The first step follows from the matching pairs and the empty state.
The last step follows from Lemma~\ref{lem:exterior_harmonic_mass}.
Use Lemma~\ref{lem:exterior_harmonic_mass} and sum against $c_d/d$. The bound on that sum makes the total error $o(1)$.
\end{proof}

\begin{definition}[The 339 weights]\label{def:exterior_the_339_weights}
For $j=0,1,2,3$ use the empty list and cutoffs $y_j:=0.0699,0.0999,0.2199,0.276$ in order. For $4\le j\le338$ take the bin list $P_j$ for $j$ in Table~\ref{tab:values_base} and put
\[
 y_j:=10^{-4}\min(999,2760-25\sum_{a\in P_j}(a+1)).
\]
\end{definition}

\begin{definition}[Ordered assignments]\label{def:exterior_ordered_assignments}
For each slot $a$ of $P_j$ choose a different prime with $\lfloor200t(p)\rfloor=a$. Give its assignment the multiplier $\prod_{a\in P_j}a$. At each $d$ sum the multipliers over ordered assignments of product $d$ to define $c_d$. Use $c_1=1$ alone for an empty list. Write $B_j$ for Definition~\ref{def:exterior_positive_weights} with these data and $y=y_j$.
\end{definition}

\begin{lemma}[Marked and unmarked weights]\label{lem:exterior_marked_and_unmarked_weights}
Each $B_j$ satisfies Theorem~\ref{thm:exterior_outer_average} with $\sum c_d/d\le1+o(1)$. Its value $b_j$ at primes in the sample is $y_j+o(1)$ for $j\le3$ and zero for $j>3$.
\end{lemma}
\begin{proof}
The lists of one, two, three and four slots in the array of marked bins number $36,174,90,35$, respectively. Every label lies in $[20,86]$. The marked cutoffs lie in $[0.046,0.0999]$. Each marked prime has length at least $0.1>y_j$.
We have
\[
 2y_j+\sum_{a\in P_j}(a+1)/200\le0.552 .
\]
The first step follows from the cutoff for each bin in Definition~\ref{def:exterior_the_339_weights}.
The product multiplier is at most $86^4$ with at most $4!$ permutations at a given product. Dropping distinctness increases the reciprocal sum.
We have
\[
 \sum_d c_d/d\le
 \prod_{a\in P_j}(a\log(1+1/a)+o(1))\le1+o(1).
\]
The first step follows from Lemma~\ref{lem:pre_reciprocal_prime_sum} on each bin.
The last step follows from $a\log(1+1/a)\le1$.
Indeed $\sum_{p\le X}\log(p)/p=\log X+O(1)$ by summing $\log n=\sum_{d\mid n}\Lambda(d)$ to $X$, using $\sum_{d\le X}\Lambda(d)\ll X$ and removing prime powers. Partial summation gives the displayed logarithm for every fixed bin. Finally $\log(1+u)\le u$ for $u\ge0$.

The four unmarked weights have reciprocal sum one and satisfy $2y_j\le0.552$. For $m$ prime on the sample no marked assignment occurs, and $B_j(m)=H_x(y_j)^2/(y_j b_1^2)$ for $j\le3$. Use Lemma~\ref{lem:exterior_harmonic_mass}. On squarefree arguments the ordered assignments in Definition~\ref{def:exterior_ordered_assignments} count distinct marked positions.
\end{proof}

\begin{definition}[Shares and centers]\label{def:exterior_shares_and_centers}
For the 338 integers $v_j$ in Table~\ref{tab:values_base}, put $s_0:=1/125$, $s_j:=124v_j/(125\sum_l v_l)$. Set $p_x:=\sum_j s_j b_j$, $r_x:=\sum_j s_j b_j^2$. For a fixed $\beta>0$ put
\[
 a_j:=b_j/(\beta p_x), t_j:=b_j/(2\beta r_x).
\]
\end{definition}

\begin{definition}[Disjoint ranges]\label{def:exterior_disjoint_ranges}
Let $Y,A,T$ denote retained sums of uniformly bounded real arrays on Definitions~\ref{def:exterior_retained_roots}--\ref{def:exterior_outer_support} with pairwise disjoint supports. The same letters inside a norm refer to the respective arrays. In the interval calculation use $d_0:=0.2866/3477$ and intervals of width $d_0$ as in Definition~\ref{def:transfer_intervals}.
\end{definition}

\begin{theorem}[Outer inequality]\label{thm:exterior_outer_inequality}
For each deletion in Definition~\ref{def:exterior_disjoint_ranges}, $\beta\sum_{j=0}^{338}s_j\langle B_j(m)(Y-a_j A-t_j T)^2\rangle_x\le\beta\|Y\|_x^2+r_x\|A\|_x^2/(\beta p_x^2)+\|T\|_x^2/(4\beta r_x)+o(1)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:exterior_marked_and_unmarked_weights} the two denominators $p_x,r_x$ have positive limits. Thus the coefficients in Definition~\ref{def:exterior_shares_and_centers} are bounded at fixed $\beta$. Theorem~\ref{thm:exterior_outer_average} and Lemma~\ref{lem:exterior_marked_and_unmarked_weights} apply to the combined array in each summand. By disjointness its squared norm is $\|Y\|_x^2+a_j^2\|A\|_x^2+t_j^2\|T\|_x^2$. Sum using $\sum s_j=1$, $\beta\sum s_ja_j^2=r_x/(\beta p_x^2)$ and $\beta\sum s_jt_j^2=1/(4\beta r_x)$. The number of weights is fixed.

For the supports in the interval calculation, the outer root bound of Definitions~\ref{def:transfer_small_lengths}--\ref{def:transfer_larger_lengths}, gives Definition~\ref{def:exterior_outer_support}. Below $0.007$ use $\max(t(r_\circ),0.262938)\le0.2866$. For $y\ge0.007$ use $0.272938\le0.2866$, and at $0.049$ use $0.272938-1.5(0.049)<0.2$. The inner bounds are stronger since their threshold is $0.1798$, their first maximum is at most $0.26292$ and the replacement above $0.007$ is $0.25292$. The same conclusion at $0.049$ follows from $0.25292-1.5(0.049)<0.1798$. Boundedness of retained erasures follows from Lemma~\ref{lem:exterior_harmonic_mass} by summing the inserted variable against $1/(b_1\varphi(s))$.

For changed prefixes $k\ge3332$ use $Y$ on indices $3191,\ldots,k$, $A$ on $l\le3179$ with $k+l>6566$ and $T$ on $3180,\ldots,3189$. At earlier prefixes neither the group with $k+l>6566$ nor the reassignment is present, so $A=T=0$. These ranges are disjoint. All 287 shares $\beta$ are fixed positive rationals, so the result holds simultaneously. Summing over the 34 erased positions preserves the error. Admissibility and eventual separation of the residues were the only conditions on the fixed shifts. Multiplication of the averaging cutoff by $\log n/\log x=1+O(1/\log x)$ also preserves the bound by positivity and boundedness of the averages.
\end{proof}

\begin{definition}[Mass bound]\label{def:exterior_mass_bound}
For $a\ge20$ put $u(a):=1-1/(2a)+1/(3a^2)-1/(4a^3)+1/(5a^4)$. Put $\kappa:=0.99944584064$ and use the empty product one for the four unmarked rows.
\end{definition}

\begin{lemma}[Marked mass]\label{lem:exterior_marked_mass}
The coefficient of $\|Y\|_x^2$ in Theorem~\ref{thm:exterior_outer_inequality} may be replaced by $\kappa\beta$ with both other coefficients unchanged.
\end{lemma}
\begin{proof}
For $j>3$ both centers vanish by Lemma~\ref{lem:exterior_marked_and_unmarked_weights}. In the proof of Theorem~\ref{thm:exterior_outer_inequality} retain the upper bound $\prod_{a\in P_j}a\log(1+1/a)$ on these rows. The alternating series gives $a\log(1+1/a)\le u(a)$. For each row multiply the rational factors in the order of the array of marked bins and weight by the share in Definition~\ref{def:exterior_shares_and_centers}.
We have
\[
 \lfloor 10^{15}\sum_{j=4}^{338}s_j
 (1-\prod_{a\in P_j}u(a))\rfloor
 =554159368518.
\]
The first step follows from multiplying the rational factors of Definition~\ref{def:exterior_mass_bound} before taking the floor.
Thus the sum of all the coefficient multipliers is at most $1-554159368518/10^{15}<\kappa$. The other terms involve only the four unmarked weights.
\end{proof}

\subsection{Short products at the erased position}\label{sec:short_products}

\begin{definition}[Shifts]\label{def:short_products_shifts}
Fix an admissible tuple of distinct integers $h_1,\ldots,h_{34}$, an index $i$ and $K:=\{1,\ldots,34\}\setminus\{i\}$. As $x\to\infty$ put $m:=n+h_i$, $t(a):=\log_x a$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$ and $b_1:=\varphi(W_0)\log x/W_0$.
\end{definition}

\begin{definition}[Average]\label{def:short_products_average}
Choose $c$ with $(c+h_j,W_0)=1$ for all $j$. Take $g\ge0$ smooth of integral one supported on a compact subinterval of $(1,2)$. Put $g_i(m):=g((m-h_i)/x)$ and $\langle J\rangle_x:=(W_0b_1^{34}/x)\sum_{n\equiv c\bmod W_0}g(n/x)J(n)$.
\end{definition}

\begin{definition}[Roots]\label{def:short_products_roots}
A retained root $\mathbf r=(r_j)_{j\in K}$ has squarefree product $r_\circ$ coprime to $W_0$, length $s:=t(r_\circ)\le0.2866$ and $t(p)\le0.14825$ for $p\mid r_\circ$. Put $A_{\mathbf r}(y):=\sum_{p\mid r_\circ,\ t(p)\ge y}t(p)$, $\eta:=10^{-6}$ and $d:=0.2866/3477$.
\end{definition}

\begin{definition}[Inner support]\label{def:short_products_inner_support}
Require $s\le3189d$. Impose the following tests only for $s>0.2133$. Take $A_{\mathbf r}(0.049)\le0.1798$. For $2\eta\le y<0.049$ with $A_{\mathbf r}(y)>0.1798$ require $A_{\mathbf r}(y)+1.5y\le\max(s,0.239258)$ below $0.007$ and $\le0.25292$ otherwise.
\end{definition}

\begin{definition}[Pairs]\label{def:short_products_pairs}
Put $T:=0.52498$. For two roots of Definition~\ref{def:short_products_roots} write $s_1,s_2$ for their lengths and $A,C$ for their tails. A short pair has $s_1+s_2\le T$. If $s_1+s_2>0.4999$, also require $A(0.049)\le0.1798$, $C(0.049)\le0.2$ and $A(y)+C(y)+3y\le T$ for $2\eta<y<0.049$.
\end{definition}

\begin{lemma}[Two inner roots]\label{lem:short_products_two_inner_roots}
Every two roots of Definition~\ref{def:short_products_inner_support} with $s_1+s_2\le T$ form a short pair.
\end{lemma}
\begin{proof}
Definition~\ref{def:short_products_inner_support} uses only the inner bounds of Definitions~\ref{def:transfer_small_lengths} and~\ref{def:transfer_larger_lengths}. Indeed $0.525858-0.2866=0.239258$ and $0.25292-1.5(0.049)<0.1798$. Since $3189d<0.26292$, a length at most $0.2133$ gives the first range of Definition~\ref{def:short_products_pairs}. Otherwise the two large-prime conditions hold.

Suppose both tails exceed $0.1798$. Below $0.007$ the sum of the two maxima in Definition~\ref{def:short_products_inner_support} is at most $\max(s_1+s_2,0.26292+0.239258)$. Above or at $0.007$ the bound for $A(y)+C(y)+3y$ is $2(0.25292)$. Both suffice. If just one tail exceeds $0.1798$, the corresponding bounds are $0.1798+0.26292+3(0.007)$ and $0.1798+0.25292+1.5(0.049)$. If neither does, use $2(0.1798)+3(0.049)$. Each bound is below $T$.
\end{proof}

\begin{definition}[Original moduli]\label{def:short_products_original_moduli}
Take the union of $q_0=W_0a$ over all short pairs, with $a$ any squarefree divisor of their product. At $p\mid W_0$ use $c+h_i$. At other primes allow the residues $h_i-h_j$ for $j\in K$. A coherent choice uses one unit per prime.
\end{definition}

\begin{definition}[Discrepancy]\label{def:short_products_discrepancy}
Take $\Delta(F;q,a)$ for the sum of $F$ at $a\bmod q$ minus its mean over unit classes. Write $\mathcal E$ on a given family for $\sum_q\tau(q)^D\max_a|\Delta(F;q,a)|\ll_{D,L}x(\log x)^{-L}$ for every fixed $D,L>0$, using its allowed units. Here $\tau$ counts divisors.
\end{definition}

\begin{definition}[Enlargement]\label{def:short_products_enlargement}
For pairs above $0.4999$ put $T_+:=0.524985$, $Y:=x^{T_+}/q_0$. Use squarefree $b=q_0e$ with $Y/2\le e\le Y$ and $0.6\eta\le t(p)\le1.5\eta$ for $p\mid e$. Allow one additional unit per prime. Put $\theta:=t(b)$ and $L_b(y):=\sum_{p\mid b,\ t(p)\ge y}t(p)$.
\end{definition}

\begin{lemma}[Unit classes and transfer]\label{lem:short_products_unit_classes_and_transfer}
For $|F|\le x^{o(1)}$ supported on $m\asymp x$, uniform $\mathcal E$ in Definition~\ref{def:short_products_enlargement} gives $\mathcal E$ on its original moduli.
\end{lemma}
\begin{proof}
Admissibility in Definition~\ref{def:short_products_shifts} supplies the class of Definition~\ref{def:short_products_average} prime by prime. Every prime dividing a nonzero difference of shifts eventually divides $W_0$. Thus Definition~\ref{def:short_products_original_moduli} uses units and the classes outside $W_0$ at distinct sites are distinct.

We give the transfer of Lemma~\ref{lem:transfer_enlargement} at the new endpoints. By Definitions~\ref{def:short_products_pairs} and~\ref{def:short_products_enlargement}, $t(Y)>4\eta$ for large $x$. Put $r:=\lceil t(Y)/(1.5\eta)\rceil$ and $Z:=Y^{1/r}$. Then $r\le400000$ and $t(Z)>\eta$. Take $r$ different primes outside $q_0$ in $[(1-1/(2r))Z,Z]$. Their product qualifies. The prime number theorem gives $\gg Y/(\log x)^{400000}$ distinct products after division by $r!$.

Summing discrepancies over the unit lifts of a maximizing class modulo $q_0$ gives its discrepancy for $F\mathbf1_{(\cdot,e)=1}$. Counting multiples of each added prime in the progression and in the unit mean bounds the cost of removing this mask by $(x/q_0)x^{-0.6\eta+o(1)}$. The error of one per prime is absorbed since $q_0<x^{0.526}$. Append a uniformly random independent unit at each prime. The absolute sum over lifts is bounded by $\varphi(e)$ times the expected enlarged maximum. Average over the products just counted. Since $\varphi(e)\le Y$, the cost is a fixed power of $\log x$ and a factor $\tau(b)$ for the possible $q_0\mid b$. Summing the mask errors with divisor weights saves a power by Lemma~\ref{lem:pre_moments}. Increasing $D,L$ in Definition~\ref{def:short_products_discrepancy} proves the assertion.
\end{proof}

\begin{definition}[Capacities]\label{def:short_products_capacities}
For $0.399999\le\gamma\le0.5$ put $\lambda:=2\theta-1$, $d_1:=0.299985$, $d_2:=\gamma-10\eta-d_1$, $d_3:=0.5-\gamma+\eta$ and $d_4:=\lambda/2+9\eta$. Use the moduli of Definition~\ref{def:short_products_enlargement}, so $0.5249849\le\theta\le0.524985$ for large $x$.
\end{definition}

\begin{lemma}[Large primes]\label{lem:short_products_large_primes}
The prime divisors of $b$ of length at least $0.049$ fit into the first three capacities of Definition~\ref{def:short_products_capacities}.
\end{lemma}
\begin{proof}
By Definition~\ref{def:short_products_pairs} the lengths can be assigned to two lists with sums at most $0.1798$ and $0.2$. Choose just one occurrence for each shared prime. Sort the lengths as $z_1\ge\cdots\ge z_m$. The two largest sum to at most $0.2965$ and $z_3\le0.1$ when present, since two of the first three belong to one list. We have $d_2\ge0.100004$ and $d_2+d_3=0.200006$. Thus up to three lengths fit by assigning the first two to part one and the third to part two.

For $m\ge4$ and $z_m\le d_3$, put the last two in parts three and two, respectively. The remaining total is at most $0.3798-2(0.049)<d_1$. Suppose $z_m>d_3$. If some list has at least three entries, its two smallest sum to at most $2(0.2)/3$. Since $d_3<0.2/3$, they fit in part two. The same remaining bound applies. Otherwise each list has two entries. Every entry is then below $0.2-d_3<d_2$. Put the largest in part two. The other three have total at most $3(0.3798)/4<d_1$.
\end{proof}

\begin{lemma}[Splitting and density]\label{lem:short_products_splitting_and_density}
There is a split $b=b_1'b_2'b_3'b_4'$ with $d_j-2\eta\le t(b_j')\le d_j$ for $j\le3$ and $d_4\le t(b_4')\le d_4+6\eta$. Also $b$ is singly $x^{3\eta}$-densely divisible.
\end{lemma}
\begin{proof}
The capacities sum to $\theta$. After Lemma~\ref{lem:short_products_large_primes} insert the remaining primes of length $y>2\eta$ in decreasing order. A first failure leaves four residual capacities below $y$ and used length at most $L_b(y)-y$. It would follow that $\theta<L_b(y)+3y\le T$, contrary to Definition~\ref{def:short_products_capacities}. Here the primes of $W_0e$ have length below $2\eta$. Use the remaining primes to fill the first three capacities successively, moving on when the next prime would exceed a capacity. If the primes run out, all residual capacities are zero. Otherwise each of the first three deficits is at most $2\eta$. Put the rest into part four.

For density, a prime of length $y>3\eta$ satisfies $L_b(y)+y<\theta$. Below $0.049$ this follows from Definition~\ref{def:short_products_pairs}. Up to $0.14$ use $0.3798+0.14$. Above $0.14$ each list contributes at most once, so use $3(0.14825)$. Insert primes in increasing order, starting with $[0,3\eta]$ and adjoining its current union translated by each new length. The bound just proved ensures overlap at every step. By Lemma~\ref{lem:pre_prime_factor_test}, divisor lengths thickened on the right by $3\eta$ cover $[0,\theta+3\eta]$, the condition in Definition~\ref{def:pre_dense}.
\end{proof}

\begin{definition}[Coefficients]\label{def:short_products_coefficients}
At scale $N\ge1$ use support $[c_1N,c_2N]$ for fixed $0<c_1<c_2$ and size $\ll\tau(n)^C(\log x)^C$ with fixed $C$. A smooth factor is $\psi(n/N)$ with this support and each derivative of the rescaled profile bounded by a fixed power of $\log x$. Write $*$ for Dirichlet convolution.
\end{definition}

\begin{definition}[Auxiliary cancellation]\label{def:short_products_auxiliary_cancellation}
For $\beta$ of Definition~\ref{def:short_products_coefficients} put $\beta_v:=\beta\mathbf1_{(\cdot,v)=1}$. Property $S$ requires $|\Delta(\beta_v;q,a)|\ll_L\tau(qv)^C N(\log x)^{-L}$ for all $q,v\ge1$, all units $a$ and every fixed $L>0$, with $C$ independent of $L$.
\end{definition}

\begin{lemma}[Bilinear estimate]\label{lem:short_products_bilinear_estimate}
On Definition~\ref{def:short_products_enlargement}, $\alpha*\beta$ has $\mathcal E$ for coefficients at $M,N$ with $MN\asymp x$, $0.399999\le t(N)\le0.5$ and $\beta$ satisfying Definition~\ref{def:short_products_auxiliary_cancellation}.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:pre_bilinear} with a coherent unit. The estimate sums absolute discrepancies with every logarithmic saving over squarefree moduli with one chosen split each. Take $\gamma:=t(N)$ in Lemma~\ref{lem:short_products_splitting_and_density}. Put $r:=b_1'b_2'$, $q:=b_3'b_4'$. Subdivide the four factors dyadically. Within each block fix one divisor of the first size for each $r$ and one of the fourth size for each $q$. Both permitted divisors of $q$ may be this same divisor. No compatibility beyond divisibility and size is required.

Write $R,Q,\Delta_*,V$ for the scales of $r,q$ and their chosen divisors, respectively. Put $H:=RQ^2/M$, $S_*:=V^2$, $J:=1+HS_*\Delta_*/N$ and $K_*:=MHS_*/\Delta_*$. Suppress $O(1/\log x)$ from dyadic endpoints. For $e_0:=\gamma-t(R)$, $z:=t(\Delta_*)$, $v:=t(S_*)$, $h:=t(H)$ and $k:=t(K_*)$, use the first three deficits in Lemma~\ref{lem:short_products_splitting_and_density}.
We have
\[
\begin{aligned}
 10\eta&\le e_0\le14\eta, &0.299983&\le z\le0.299985,\\
 \lambda+18\eta&\le v\le\lambda+30\eta, &h&=\lambda+e_0,\\
 t(Q)&=\theta-\gamma+e_0, &k&=1-\gamma+h+v-z .
\end{aligned}
\]
The first step follows from the three placement deficits. The bounds for $z$ and $e_0$ follow from the first and the first two deficits, respectively. The bound for $v$ follows from the sum of all three. The identities follow from the definitions of the scales. In particular $t(Q)\le0.125$, $t(RQ^2)\le0.649985$ and $t(RQ)>0.52$. The upper bounds for the exponent in $J-1$ and the four scale tests are in millionths.
We have
\[
\begin{array}{c|r}
h+v+z-\gamma&-30\\
h-v&-4\\
z+2h-\gamma&-46\\
k/2+2h-\gamma&-100030\\
3k/2+2h-\gamma-z&-11
\end{array}
\]
The first step follows from maximizing each affine exponent at the indicated endpoints. For the second row use $e_0\le14\eta$ and $v-\lambda\ge18\eta$. For the other rows take $\gamma=0.399999$, $h=0.049984$ and $v=0.05$. Take the upper endpoint of $z$ in rows one and three and the lower in rows four and five. Each expression is affine with the indicated signs. In particular $J=O(1)$. Thus $c=10^{-7}$ suffices for the power margins in Lemma~\ref{lem:pre_bilinear}, including $R\le Nx^{-c}$ and $RQ\ge x^{1/2+c}$. Increase the saving by four logarithmic powers for the blocks. Lemma~\ref{lem:pre_transfer} permits the weights and maximum of Definition~\ref{def:short_products_discrepancy} since there are at most 34 unit choices per prime.
\end{proof}

\begin{definition}[Localized products]\label{def:short_products_localized_products}
Take a bounded number of smooth factors of Definition~\ref{def:short_products_coefficients} at scales $N_j\ge1$ with $X:=\prod_jN_j\asymp x$. Each may be multiplied by $\mu(n)\mathbf1_{n\le(2x)^{1/20}}$, where $\mu$ is the M\"obius function. Call their convolution a localized product.
\end{definition}

\begin{lemma}[Factor grouping]\label{lem:short_products_factor_grouping}
Every localized product of Definition~\ref{def:short_products_localized_products} has $\mathcal E$ on Definition~\ref{def:short_products_original_moduli}.
\end{lemma}
\begin{proof}
For a nonzero product every factor with a M\"obius multiplier has $t(N_j)\le0.05+o(1)$. By Lemmas~\ref{lem:pre_cutoff} and~\ref{lem:pre_convolution}, a group with scale at least $x^\xi$, for fixed $\xi>0$, has $S$. Indeed some factor in it has scale at least a fixed power of $x$. It has $S$ by the smooth cutoff estimate, including its truncated M\"obius version. Fixing the other variables coprime to $qv$ changes the unit by their inverse. The sum of their absolute coefficients costs their scale times a fixed logarithmic power. This proves the assertion by Definition~\ref{def:short_products_auxiliary_cancellation}.

Apply Lemma~\ref{lem:pre_grouping} to $\log_X N_j$ with $\sigma_0:=0.1000004$. These numbers are nonnegative and sum to one. If one is at least $1/2+\sigma_0$, the factor is smooth. For each unit cofactor the discrepancy of this factor is $O(\tau(b)(\log x)^{O(1)})$ by summation over a progression and inclusion and exclusion in the mean. Nonunit cofactors contribute zero. Summing the remaining variables and the moduli costs at most $x^{0.4+0.524985+o(1)}$ including divisor weights.

For original pairs with total length at most $0.4999$ we have $q_0\le x^{0.49995}$. In the absence of the preceding long factor, separate a largest factor from its complement. Both scales are at least a fixed power of $x$. Lemma~\ref{lem:pre_classical} with the weights of Definition~\ref{def:pre_distribution} applies with the property $S$ just verified.

For larger pairs use Definition~\ref{def:short_products_enlargement}. In the second alternative of the partition lemma a subsum is in $(1/2-\sigma_0,1/2]$. This group has scale at least $x^{0.399999}$ for large $x$. A scale just above $\sqrt x$ can be taken at $\sqrt x$ by changing support constants. Apply Lemma~\ref{lem:short_products_bilinear_estimate}.

In the last alternative three individual exponents are in $[2\sigma_0,1/2-\sigma_0]$ and their pair sums are at least $1/2+\sigma_0$. These are smooth factors. In base $x$ their scales lie between $x^{0.2}$ and $x^{0.4}$ and their pair products exceed $x^{0.6}$ for large $x$. Use Lemma~\ref{lem:pre_three_factors} with $\sigma:=0.1$, $\omega:=0.0125$, $\delta:=3\eta$ and $\epsilon:=10\eta$.
We have
\[
 \frac1{18}+\frac{28\omega}{9}+\frac{2\delta}{9}
 =\frac{425003}{4500000},
 \frac12+2\omega-\epsilon=0.52499 .
\]
The first step follows from substituting the chosen values of the exponents. The first value is below $\sigma$ and the second exceeds $T_+$. Here $0<\omega<1/12$ and $0<\delta<1/4+\omega$. Lemma~\ref{lem:short_products_splitting_and_density} supplies single dense divisibility. Use the remaining convolution as coefficient, using the identity at one for an empty group. A coherent unit on all primes in the family gives one class on their product. Restrict the sum of absolute discrepancies to our family and use Lemma~\ref{lem:pre_transfer}. Lemma~\ref{lem:short_products_unit_classes_and_transfer} transfers all three estimates.
\end{proof}

\begin{definition}[Prime lists]\label{def:short_products_prime_lists}
Fix $0<\rho<1$. For squarefree $m$ with all prime factors at least $x^\rho$, use their lengths $u_j:=t(p_j)$, with positions considered up to permutation. A box test is a symmetric indicator made from a fixed finite number of affine comparisons of these lengths at each order. It is zero elsewhere.
\end{definition}

\begin{lemma}[Sharp cuts]\label{lem:short_products_sharp_cuts}
For box tests $P$ of Definition~\ref{def:short_products_prime_lists} with fixed normals and number of cuts, $g_iP$ has $\mathcal E$ on Definition~\ref{def:short_products_original_moduli} uniformly in the thresholds.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:short_products_factor_grouping} away from the strips in Lemma~\ref{lem:pre_sharp}.

For the original moduli the weighted discrepancy of a divisor and logarithm bounded error on $E$ integers in $[x,2x]$ is $\ll\sqrt{xE}(\log x)^{O(1)}$. Indeed a contributing modulus divides $W_0\prod_{j\in K}(m+h_j-h_i)$. Sum its divisor weights first, apply Cauchy--Schwarz on the exceptional integers and use H\"older with Lemma~\ref{lem:pre_moments}. For the means use $\sum_{q\le x}\tau(q)^D/\varphi(q)\ll_D(\log x)^{O_D(1)}$. This is the argument of Lemma~\ref{lem:transfer_sparse_errors}.

There are at most $\lfloor1/\rho\rfloor$ primes for large $x$. Label the positions and divide by their number of permutations. Repeated primes cost $O(x^{1-\rho})$ integers by summing multiples of squares. Replace each prime indicator by $\Lambda(a)/\log a$, with $\Lambda$ the von Mangoldt function.

In a dyadic range $a\asymp B\gg x^\rho$ there are $O(\sqrt B\log x)$ proper prime powers. Their multiples cost $O(x^{1-\rho/2}(\log x)^2)$ integers altogether. The preceding sparse estimate absorbs both errors.

Put $\mu_0:=\mu\mathbf1_{[1,(2x)^{1/20}]}$, let $\mathbf1$ denote the constant one function and $\mathbf e$ the convolution identity. Up to $2x$ the twentieth convolution power of $\mathbf e-\mu_0*\mathbf1$ vanishes by its support. Expand the power and convolve with $\Lambda$.

Since $\mathbf1*\Lambda=\log$, expand the convolution powers.
We have
\[
 \Lambda=\sum_{j=1}^{20}(-1)^{j-1}\binom{20}j
 \mu_0^{*j}*\mathbf1^{*(j-1)}*\log .
\]
The first step follows from the binomial expansion and $\mathbf1*\Lambda=\log$. Partition each variable smoothly on the logarithmic axis at width $\xi:=(\log x)^{-B_0}$ with $B_0$ fixed large. Translates of a nonnegative smooth bump divided by their sum give such a partition with bounded overlap. Retain the truncation on $\mu_0$. Use the scale one at the left endpoint. The product boxes meeting the support have total scale $\asymp x$.

Evaluate constant tests exactly. Discard boxes meeting any other boundary, including the product and roughness endpoints. In a strip of width $O(\xi)$ about a boundary, fix all original position variables but one with nonzero normal component. For product $v$ of the others the remaining interval contains $O(1+x\xi/v)$ integers and $v\ll x^{1-\rho}$. Harmonic summation and divisor moments give $E\ll (x\xi+x^{1-\rho})(\log x)^{O(1)}$. Internal multiplicities are bounded by a fixed divisor power since the partitions sum to one. Freeze the reciprocal logarithms and $g_i$ on the remaining boxes. This costs $O(\xi)$ times a fixed divisor and logarithm bound. The exponents in both errors are independent of $B_0$. Choose $B_0$ first to absorb the errors by the sparse estimate, then increase the saving in Lemma~\ref{lem:short_products_factor_grouping} for the $(\log x)^{O_{B_0}(1)}$ localized products.
\end{proof}

\begin{definition}[Retained sums]\label{def:short_products_retained_sums}
Put $\lambda_p(a):=(1-p\mathbf1_{p\mid a})/(p-1)$ and $\lambda_{\mathbf r}:=\prod_{j\in K}\prod_{p\mid r_j}\lambda_p(n+h_j)$. For uniformly bounded real arrays on Definition~\ref{def:short_products_roots} use $D_i(U):=b_1^{-33}\sum_{\mathbf r}U(\mathbf r)\lambda_{\mathbf r}$ and $(U,V)_x:=b_1^{-33}\sum_{\mathbf r}U(\mathbf r)V(\mathbf r)/\varphi(r_\circ)$ and $\|U\|_x^2:=(U,U)_x$.
\end{definition}

\begin{definition}[List measure]\label{def:short_products_list_measure}
Give $(1)$ mass one. For $a\ge2$ use $u_j\ge\rho$, $\sum_{j=1}^a u_j=1$ with measure $du_1\cdots du_{a-1}/(a!\prod_{j=1}^a u_j)$ on labelled positions. Denote the sum of these measures by $\nu_\rho$. Call a box test regular if its walls are null on the composite slices and it has a specified limiting prime value.
\end{definition}

\begin{lemma}[Unweighted lists]\label{lem:short_products_unweighted_lists}
For fixed regular box tests $P$, $(\log x)x^{-1}\sum_m g_i(m)P(m)\to\int P d\nu_\rho$.
\end{lemma}
\begin{proof}
At the atom use the limiting value at sample primes and the prime number theorem. For $a\ge2$ label the primes. Fix the first $a-1$ with product $v$. The last prime lies at scale $x/v$, and its length differs from $1-t(v)$ by $O(1/\log x)$. Away from the walls and the roughness endpoint the test is therefore constant in this last variable. On the contributing region $x/v\gg x^\rho$. Apply partial summation to the prime number theorem.
We have
\[
 \sum_p g_i(vp)=\frac{x}{v\log x}(1/(1-t(v))+o(1))
\]
The first step follows from partial summation with the prime number theorem and $\int g=1$, uniformly on this range. For each of the other variables the harmonic prime measures converge on fixed intervals in $[\rho,1]$ to $du/u$ by partial summation. Their product has bounded mass. The last-prime upper bound $O_\rho(x/(v\log x))$ makes the contribution from shrinking neighborhoods of the null walls arbitrarily small. Repeated primes are negligible as in Lemma~\ref{lem:short_products_sharp_cuts}. Division by $a!$ gives Definition~\ref{def:short_products_list_measure}, including zero for a degenerate slice. The same estimates give $O_\rho(x/\log x)$ integers on the list support.
\end{proof}

\begin{lemma}[Diagonal]\label{lem:short_products_diagonal}
If all pairs of roots of $U,V$ are short, then every fixed regular box test satisfies $\langle P(m)D_i(U)D_i(V)\rangle_x=(U,V)_x\int P d\nu_\rho+o(1)$.
\end{lemma}
\begin{proof}
Expand Definition~\ref{def:short_products_retained_sums} using the divisibility indicators. At a selected prime at site $j$ we require $m\equiv h_i-h_j\bmod p$. By Lemma~\ref{lem:short_products_unit_classes_and_transfer} inconsistent site choices give zero.

For each of the 66 coordinates bound the reciprocal totient mass of the unselected parts by an Euler product.
We have
\[
 \prod_{w<p\le x^{0.14825}}(1+1/(p-1))\ll b_1
\]
The first step follows from Mertens' product theorem. This cancels the normalization. At a selected prime there are at most $33\cdot3$ consistent choices of site and nonempty subset of the two roots using the indicator. Each selected factor has size at most $p/(p-1)$. Thus the sum of absolute coefficients per modulus is bounded by a fixed divisor power. Lemma~\ref{lem:short_products_sharp_cuts} absorbs $W_0b_1^{34}$ and gives total error $o(1)$ in replacing the progression sums by their unit means.

For a fixed $m$ on the list support the mean at $W_0$ contributes $1/\varphi(W_0)$. At $p\nmid W_0m$ average over the $p-1$ units. One occurrence, two on the same site and two on distinct sites give, respectively, $-\frac1{(p-1)^2}, \frac1{p-1}+\frac{p-2}{(p-1)^3}, -\frac{p+1}{(p-1)^3}$.
Indeed each site is hit by one unit and distinct sites cannot both be hit. At $p\mid m$ any selected indicator has zero mean contribution, leaving $1/(p-1)$ per occurrence.

Replace these local averages by one for no occurrence, $1/(p-1)$ for a same-site pair and zero otherwise. Let $E_m$ denote the total absolute error before normalization.
We have
\[
 E_m\ll b_1^{33}(\sum_{p>w}p^{-2}+\sum_{p\mid m}p^{-1})=o(b_1^{33}).
\]
The first step follows from telescoping the product. In fact the sum of absolute local masses outside $m$ is $1+33/(p-1)+O(p^{-2})$. The last step follows since $w\to\infty$ and $m$ has at most $\lfloor1/\rho\rfloor$ prime divisors, each at least $x^\rho$. Dropping support restrictions in this absolute bound also gives $\|U\|_x^2=O(1)$. The replacement forces identical roots and gives exactly the totient weights in Definition~\ref{def:short_products_retained_sums}. Since $W_0b_1/\varphi(W_0)=\log x$, Lemma~\ref{lem:short_products_unweighted_lists} proves the formula.
\end{proof}

\begin{definition}[List limits]\label{def:short_products_list_limits}
A uniformly bounded symmetric test $F_x$ on Definition~\ref{def:short_products_prime_lists}, extended by zero, has list limit $F$ if it tends to $F(u)$ along every sequence of lists tending to $u$ off finitely many null affine walls of Definition~\ref{def:short_products_list_measure}. Require convergence at the prime and continuity of $F$ off the walls.
\end{definition}

\begin{lemma}[Longer sum]\label{lem:short_products_a_bound_for_the_longer_sum}
For any $V$ of Definition~\ref{def:short_products_retained_sums}, $\langle\mathbf1_{P^-(m)\ge x^\rho}D_i(V)^2\rangle_x=O_\rho(1)$, where $P^-$ denotes the least prime factor.
\end{lemma}
\begin{proof}
Fix $y:=\min(\rho/2,0.05)$. Use the following auxiliary sum.
We have
\[
 R(m):=\frac1{b_1}\sum_{\substack{a\le x^y,\ (a,W_0)=1\\a\ {\mathrm{squarefree}}}}
 \prod_{p\mid a}\lambda_p(m).
\]
The first step follows from expanding the squarefree divisor sum.
On the indicated rough integers $R(m)=y+o(1)$ by the harmonic estimate of Lemma~\ref{lem:exterior_harmonic_mass}. It suffices to bound the average of $R(m)^2D_i(V)^2$.

Expanding both squares gives at most $x^{2(0.2866+y)+o(1)}$ terms by the divisor bound. For each tuple expand at each prime into a constant and divisibility indicators, with total absolute coefficients $x^{o(1)}$. Each consistent congruence contributes its independent residue probability outside $W_0$, with error $O_g(W_0/x)$ after normalization by $W_0/x$, by summing the smooth cutoff along that progression. Thus even with logarithmic weights the total error is $o(1)$.

At a prime $p>w$ each of the two copies has at most one retained site and possibly the erased site. The expectation of a single factor is zero, that of a matching pair is $1/(p-1)$, and any pattern with at least two distinct sites has absolute expectation $O(p^{-2})$. For the last assertion split according to the unique site hit, if any. A hit has probability $1/p$ and at least one other factor is $1/(p-1)$. Off all hits at least two such factors occur. The sum of absolute local expectations is therefore $1+34/(p-1)+O(p^{-2})$. By Mertens' theorem the product is $O(b_1^{34})$, which cancels $b_1^{34-2-66}$. Positivity proves the claim.
\end{proof}

\begin{theorem}[Short products]\label{thm:short_products_average}
For inner arrays $U,V$ whose paired lengths sum to at most $T$, every test of Definition~\ref{def:short_products_list_limits} satisfies $\langle F_x(m)D_i(U)D_i(V)\rangle_x=(U,V)_x\int F d\nu_\rho+o(1)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:short_products_two_inner_roots} the pairs are short. At least one array, say $U$, has all lengths at most $T/2$. Otherwise one pair violates the hypothesis. Thus Lemma~\ref{lem:short_products_diagonal} applies both to $U,V$ and to $U,U$.

Cover the null walls on each composite slice by a finite union of regular boxes of total measure below $\epsilon$. Include the boundary faces of zero mass and treat the atom separately. On the complement use a fixed fine partition by regular boxes. By compactness and Definition~\ref{def:short_products_list_limits} its step values approximate $F_x$ within $2\epsilon$ for large $x$ away from the cover, including the actual lists of total $1+O(1/\log x)$. Indeed a violating subsequence would have a limit outside the open cover and contradict convergence there. Choose the boxes with sufficiently small oscillation also on their closures outside the cover.

Apply Lemma~\ref{lem:short_products_diagonal} to the step values. Off the cover the error is $O(\epsilon)$ by Lemma~\ref{lem:short_products_a_bound_for_the_longer_sum} and Cauchy--Schwarz. On the cover it is $O(\sqrt\epsilon)+o(1)$ by Lemma~\ref{lem:short_products_diagonal} for $U,U$ and Lemma~\ref{lem:short_products_a_bound_for_the_longer_sum} for $V$. The integral error is $O(\epsilon)$ since the tests are bounded and $\nu_\rho$ has finite mass. Let $\epsilon$ decrease to zero. This proves the formula at each $i$. A further factor $\log(m-h_i)/\log x$ in the average changes it by $o(1)$ by Lemma~\ref{lem:short_products_a_bound_for_the_longer_sum} and uniform convergence on the sample.
\end{proof}

\begin{definition}[Weights]\label{def:short_products_weights}
Take the 339 nonnegative weights $B_j$, shares $s_j$, marked lists $P_j$ and cutoffs $y_j$ of Definitions~\ref{def:exterior_auxiliary_square}, \ref{def:exterior_positive_weights} and~\ref{def:exterior_the_339_weights}--\ref{def:exterior_shares_and_centers}, with their specified values on all integers. Put $B':=\sum_j s_jB_j$, $b_j:=B_j(m)$ at a sample prime, $p_x:=\sum_j s_jb_j$ and $r_x:=\sum_j s_jb_j^2$.
\end{definition}

\begin{definition}[List weights]\label{def:short_products_list_weights}
Put $T_y(u):=\sum_S(-1)^{|S|}(y-\sum_{j\in S}u_j)_+$, summing over all subsets. For row $j$ sum $(\prod_{a\in P_j}a)T_{y_j}(u')^2/y_j$ over ordered assignments of slots to distinct positions with matching bins $\lfloor200u_i\rfloor$. Here $u'$ omits these positions. Denote this sum by $K_j$ and put $K':=\sum_js_jK_j$.
\end{definition}

\begin{lemma}[Weight limits]\label{lem:short_products_weight_limits}
On the lists of Definition~\ref{def:short_products_prime_lists} with $\rho=0.07$, $B_j=K_j+o(1)$ uniformly, and $B'\ge(0.0699+o(1))/125$.
\end{lemma}
\begin{proof}
Use the shares of Definition~\ref{def:short_products_weights}. Write $H_x(v):=\sum_{a\le x^v,\ (a,W_0)=1}\mu(a)^2/\varphi(a)$. The estimate $H_x(v)/b_1=v+o(1)$ for $0\le v\le0.276$ follows from Lemma~\ref{lem:exterior_harmonic_mass} by monotonicity using a fixed fine subdivision. For the residual product of primes after any ordered assignment, split the divisor sum in Definition~\ref{def:exterior_auxiliary_square} according to its common primes with that product. Each common prime gives $-1$. The remaining harmonic sum omits at most 14 primes of size at least $x^{0.07}$, costing $o(b_1)$ uniformly by factoring off each excluded prime. Thus the sum divided by $b_1$ is $T_{y_j}(u')+o(1)$, including zero for negative residual lengths. Squaring, dividing by $y_j$ and summing the bounded number of assignments gives Definition~\ref{def:short_products_list_weights}. Only the empty subset contributes to $T_{0.0699}$, and $s_0=1/125$. This proves the lower bound.
\end{proof}

\begin{definition}[Larger family]\label{def:short_products_larger_family}
Use an inner root of Definition~\ref{def:short_products_inner_support} and a second root of length at most $0.2866$. For $s_2>0.23698$ impose the second tail test of Definitions~\ref{def:transfer_small_lengths} and~\ref{def:transfer_larger_lengths}, including $C(0.049)\le0.2$. Require $s_1+s_2\le T_0:=0.525858$. Use Definitions~\ref{def:short_products_original_moduli}--\ref{def:short_products_enlargement} with these pairs and $T_+:=0.525863$.
\end{definition}

\begin{definition}[Five smooth factors]\label{def:short_products_five_smooth_factors}
For Definition~\ref{def:short_products_localized_products} write $t_j:=\log_X N_j$, $a:=0.40352$ and $b_0:=1-2a$. In a product with five distinguished smooth factors put $w_*:=1-\sum_{j=1}^5t_j$ after relabelling. The exceptional products have $t_j>b_0$ and $t_j+t_l+w_*<a$ for all distinct $j,l\le5$.
\end{definition}

\begin{lemma}[Residual length]\label{lem:short_products_residual_length}
For Definition~\ref{def:short_products_five_smooth_factors}, $0\le w_*<11/1875$ and $0.19296<t_j<0.204694$ for $1\le j\le5$.
\end{lemma}
\begin{proof}
Adding the ten pair inequalities gives $4(1-w_*)+10w_*<10a$. Rearranging gives $w_*<(10a-4)/6=11/1875$. Adding the four inequalities containing $j$ gives $3t_j+1+3w_*<4a$. Since all lengths are nonnegative, $t_j<(4a-1)/3<0.204694$. The lower bound is $b_0=0.19296$.
\end{proof}

\begin{lemma}[Larger moduli]\label{lem:short_products_larger_moduli}
For Definition~\ref{def:short_products_larger_family} the bilinear estimate of Lemma~\ref{lem:short_products_bilinear_estimate} holds with lower endpoint $0.403519$. The enlarged moduli are singly $x^{3\eta}$-densely divisible.
\end{lemma}
\begin{proof}
A small side gives $s_1+s_2\le\max(0.2133+0.2866,3189d+0.23698)\le0.4999$, so only two nonsmall sides need enlargement. Write $L_b$ as in Definition~\ref{def:short_products_enlargement}. The large-prime argument of Lemma~\ref{lem:short_products_large_primes} is unchanged. For $2\eta<y<0.049$ suppose first that both tails exceed their thresholds. Then $A+C+3y\le T_0$ by Definition~\ref{def:short_products_inner_support} and Definitions~\ref{def:transfer_small_lengths} and~\ref{def:transfer_larger_lengths}. Indeed below $0.007$ the sum of the two maxima is at most $T_0$ since $s_1\le0.26292$, $s_2\le0.2866$ and $s_1+s_2\le T_0$. Above or at $0.007$ use $0.25292+0.272938=T_0$.

If at most one threshold is exceeded and $y<0.007$, then $A+C+3y\le\max(0.26292+0.2,0.1798+0.2866)+0.021<T_0$. Otherwise, for $0.007\le y<0.049$ and at most one excess, the fourth residual capacity is at most $d_4\le0.025872$. A first failure in Lemma~\ref{lem:short_products_splitting_and_density} would give $\theta<L_b(y)+2y+d_4$.
We have
\[
 L_b(y)+2y\le\max(0.3798+2y,0.25292+0.2+0.5y,0.1798+0.272938+0.5y).
\]
The first step follows from separating the two thresholds before adding the tail estimates. The first term covers no excess. The other two follow by subtracting $1.5y$ on the side exceeding its threshold. All three terms are at most $0.4778$, and $0.4778+0.025872<T_0$. This rules out failure and gives $L_b(y)+y<\theta$ for density. For $y\ge0.049$ use the large-prime bounds of Lemma~\ref{lem:short_products_splitting_and_density}. This proves both placement and density. The transfer in Lemma~\ref{lem:short_products_unit_classes_and_transfer} still has $t(Y)>4\eta$.

For Lemma~\ref{lem:short_products_bilinear_estimate} use $0.5258629\le\theta\le0.525863$ and $\gamma\ge0.403519$. The bounds for $t(Q),t(RQ^2)$ become $0.122358,0.648221$. At $h\le0.051740$, $v\le0.051756$ and the same endpoints of $z$ the five upper bounds in millionths are $-38,-4,-54,-100042,-31$. The second again uses $e_0\le14\eta$ and $v-\lambda\ge18\eta$. Hence Lemma~\ref{lem:pre_bilinear} gives the claimed estimate.
\end{proof}

\begin{theorem}[Higher cutoff]\label{thm:short_products_higher_cutoff}
Every nonexceptional localized product of Definitions~\ref{def:short_products_localized_products} and~\ref{def:short_products_five_smooth_factors} has $\mathcal E$ for Definition~\ref{def:short_products_larger_family}.
\end{theorem}
\begin{proof}
The classical range is covered by Lemma~\ref{lem:short_products_factor_grouping}. Enlarge the other moduli as in Lemma~\ref{lem:short_products_larger_moduli}. Use $\omega:=0.01294$, $\delta:=3\eta$, $\epsilon:=10\eta$. The upper level $1/2+2\omega-\epsilon=0.52587$ exceeds $T_+$. A subsum in $[a,1-a]$ gives Lemma~\ref{lem:short_products_larger_moduli} on the smaller side, allowing the change of base as in Lemma~\ref{lem:short_products_factor_grouping}. A term above $1-a$ gives the direct count there since $a+0.525863<1$. A term in $[0.342,a)$ is smooth and satisfies the bound in Lemma~\ref{lem:pre_smooth_factor} with $\sigma=0.159$. Indeed $1/2-\sigma=0.341$ and $4\sigma+28\omega+8\delta=0.998344<1$. These applications use the dense divisibility of Lemma~\ref{lem:short_products_larger_moduli} and the weight transfer of Lemma~\ref{lem:short_products_bilinear_estimate}.

It remains to consider terms below $0.342$ with no subsum in $[a,1-a]$. Choose the largest subsum $t<a$. Each term of its complement exceeds $1-a-t>b_0$ since adjoining it to $t$ crosses the excluded interval. Every term is at most $t$, so $t>(1-a)/2$. The complement has two or three terms since $1-t>1-a$ and $1-t<(1+a)/2<4b_0$.

If there are two, each exceeds $1-a-0.342$. Start with one of them and add terms from the chosen subsum until the sum reaches $a$. This happens since the omitted term is below $0.342$. The crossing term exceeds $b_0$ and forms a sum above $a$ with either original term. Thus all three pair sums exceed $1-a$. Apply Lemma~\ref{lem:pre_three_factors} with $\sigma=0.09647$. The threshold is $1/18+28\omega/9+2\delta/9=47907/500000<\sigma$. The three factors are smooth, their lengths exceed $2\sigma$ and are below $1/2-\sigma$, and the pair sums exceed $1/2+\sigma$. These strict margins absorb the change from base $X$ to $x$.

If there are three, each pair sums to less than $a$. Otherwise a pair exceeds $1-a$ and, with the third term, exceeds $(1+a)/2$. Each of the three is therefore smaller than $a-b_0=0.21056$. Start with one and add terms of $t$ until reaching $a$, which is possible since $t+b_0>a$. The crossing term exceeds $b_0$. It forms a pair below $1-a$ with each of the three since $0.342+0.21056<1-a$. Each such pair is therefore below $a$, and all four terms are below $0.21056$.

Start with two of the original three and add the unused terms of $t$. The available total is one minus the other two distinguished terms, hence greater than $1-a$. A fifth crossing term exceeds $b_0$ and the same pair argument applies. All five are smooth since truncated M\"obius factors have exponent at most $0.05+o(1)$. For any pair, the other three sum to more than $3b_0>a$, hence more than $1-a$. Taking complements gives exactly Definition~\ref{def:short_products_five_smooth_factors}. This proves the assertion by Lemma~\ref{lem:short_products_unit_classes_and_transfer}.
\end{proof}

\subsection{A difference of squares for the prime indicator}\label{sec:signed_square}

\begin{definition}[Shifts]\label{def:signed_square_shifts}
Fix distinct admissible integers $h_1,\ldots,h_{34}$. As $x\to\infty$ put $t(v):=\log_x v$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$, $b_1:=\varphi(W_0)\log x/W_0$ and $d:=0.2866/3477$. Choose $c$ with $(c+h_j,W_0)=1$ for every $j$.
\end{definition}

\begin{definition}[Averages]\label{def:signed_square_averages}
Take $0\le g\in C_c^\infty(1,2)$ of integral one. Set $\pi:=\mathbf1_{\mathbb P}$, $m_i:=n+h_i$ and $g_i(m):=g((m-h_i)/x)$. On $n\equiv c\bmod W_0$ use $\langle J\rangle_x:=(W_0 b_1^{34}/x)\sum_n g(n/x)J(n)$.
\end{definition}

\begin{definition}[Roots]\label{def:signed_square_roots}
At site $i$ retain the indices $j\ne i$. A root $\mathbf r$ on these indices has squarefree product $r_\circ$ coprime to $W_0$, $s:=t(r_\circ)\le0.2866$ and $t(p)\le0.14825$ for $p\mid r_\circ$. Write $C(y):=\sum_{p\mid r_\circ,\ t(p)\ge y}t(p)$ and $\eta:=10^{-6}$.
\end{definition}

\begin{definition}[Inner support]\label{def:signed_square_inner_support}
Require $s\le3189d$. For $s>0.2133$ require $C(0.049)\le0.1798$. In this range, if $2\eta\le y<0.049$ and $C(y)>0.1798$, require $C(y)+1.5y\le\max(s,0.239258)$ below $0.007$ and $\le0.25292$ otherwise.
\end{definition}

\begin{definition}[Second support]\label{def:signed_square_second_support}
Require $s\le3190d$. For $s>0.23698$ require $C(0.049)\le0.2$. In this range, if $2\eta\le y<0.049$ and $C(y)>0.2$, require $C(y)+1.5y\le\max(s,0.262938)$ below $0.007$ and $\le0.272938$ otherwise.
\end{definition}

\begin{definition}[Arrays]\label{def:signed_square_arrays}
For arrays $R=(R_i)$ and $S=(S_i)$ uniformly bounded and real on Definition~\ref{def:signed_square_roots}, put $(R,S)_x:=b_1^{-33}\sum_{i,\mathbf r}R_i(\mathbf r)S_i(\mathbf r)/\varphi(r_\circ)$ and $\|R\|_x^2:=(R,R)_x$. Use $U,V$ on Definitions~\ref{def:signed_square_inner_support} and~\ref{def:signed_square_second_support}, respectively.
\end{definition}

\begin{definition}[Divisor sums]\label{def:signed_square_divisor_sums}
Set $\lambda_p(v):=(1-p\mathbf1_{p\mid v})/(p-1)$. For a root at the erased index $i$ use the sum $D_i(R):=b_1^{-33}\sum_{\mathbf r}R_i(\mathbf r)\prod_{j\ne i}\prod_{p\mid r_j}\lambda_p(n+h_j)$. For a test $F$ on integers sum over all 34 sites to define $[R,S]_F:=\sum_i\langle F(m_i)D_i(R)D_i(S)\rangle_x$.
\end{definition}

\begin{definition}[Cutoffs]\label{def:signed_square_cutoffs}
Interval $j$ is $[(j-1)d,jd)$, including the last endpoint at $j=3477$. Subscript $h$ retains intervals from $2875$ onward. Write $U_h=U_0+U_1$ with $U_1$ on intervals $3185$ through $3189$ and $U_0$ on the rest of this range.
\end{definition}

\begin{definition}[Comparison]\label{def:signed_square_comparison}
Put $Q_F(R,S):=2[R,S]_F-[R,R]_F$ and $Q(R,S):=2(R,S)_x-\|R\|_x^2$. Use $a:=0.40352$, $b:=1-2a$, $r:=5a-2$ and $\rho:=0.19$. In a proof at one site write $m:=m_i$.
\end{definition}

\begin{lemma}[Support]\label{lem:signed_square_support}
Every inner root satisfies Definition~\ref{def:signed_square_second_support}. A pair with one inner root meets Definition~\ref{def:short_products_larger_family} if the other satisfies Definition~\ref{def:signed_square_second_support}.
\end{lemma}
\begin{proof}
For the first claim compare the two thresholds and the two maxima in Definitions~\ref{def:signed_square_inner_support} and~\ref{def:signed_square_second_support}. For the second, $6379d<0.525858$. The extra bound $C(y)+3y\le0.525858-0.1798$ of Definitions~\ref{def:transfer_small_lengths} and~\ref{def:transfer_larger_lengths} when $C(y)>0.2$ reduces to an endpoint check.
We have
\[
 \max(0.262944+1.5(0.007),2(0.272938)-0.2)<0.346058 .
\]
The first step follows from checking the endpoint of each linear bound.
Below $0.007$ use $3190d<0.262944$. Above or at $0.007$ use $C(y)+3y=2(C(y)+1.5y)-C(y)$ and $C(y)>0.2$. This verifies the second support in Definition~\ref{def:short_products_larger_family}.
\end{proof}

\begin{lemma}[Low intervals]\label{lem:signed_square_low_intervals}
We have $Q_\pi(U,V)-Q_\pi(U_h,V_h)=Q(U,V)-Q(U_h,V_h)+o(1)$.
\end{lemma}
\begin{proof}
Use the averages, arrays and sums of Definitions~\ref{def:signed_square_averages}, \ref{def:signed_square_arrays} and~\ref{def:signed_square_divisor_sums}. Each remaining pair has total length at most $6064d<0.4999$ by Definition~\ref{def:signed_square_cutoffs}. For these pairs Definitions~\ref{def:short_products_pairs} and~\ref{def:short_products_prime_lists} admit the prime test, with mass one. Apply Lemma~\ref{lem:short_products_diagonal} to each of the low by low and low by high terms of Definition~\ref{def:signed_square_comparison}, interchanging the sides where necessary. There are only 34 sites.
\end{proof}

\begin{definition}[Lists]\label{def:signed_square_lists}
On the support of $g_i$, take squarefree $m$ with all prime factors at least $x^\rho$. Use positions of lengths $\log_m p$. A subset is low if its sum is below $a$ and high if above $1-a$. Retain lists on which every subset is low or high.
\end{definition}

\begin{definition}[Counts]\label{def:signed_square_counts}
On the retained lists let $H$ be the sum of $(-1)^{|I|}$ over low subsets $I$, including the empty set. Let $J$ count unordered partitions into three nonempty low blocks and $K$ count high triples with all pairs low. Extend the counts by zero.
\end{definition}

\begin{definition}[Signs]\label{def:signed_square_signs}
On Definition~\ref{def:signed_square_lists} let $\chi_j$ indicate a retained list of order $j$ with all singletons low, extended by zero. Put $F_-:=H+2J-6K$, $F_+:=H+2J-(18/5)K$ and $E:=24\chi_5$. Evaluate all tests only on the support of the average.
\end{definition}

\begin{lemma}[Pointwise identities]\label{lem:signed_square_pointwise_identities}
We have $F_-=\pi-E$ and $F_+=\pi+(12/5)\chi_4$ for sufficiently large $x$.
\end{lemma}
\begin{proof}
Use the sign calculation in Lemma~\ref{lem:pre_signs}. There are at most five positions since $6\rho>1$. Three lengths sum to at least $3\rho-o(1)>a$. A high singleton leaves all subsets of its complement low, giving $H=0$ unless the singleton is the entire list. Both other counts vanish in this case. A prime contributes one.

If all singletons are low, there are at least three. For three, every pair is high. For four, exactly one edge in each complementary pair of edges is high. The three high edges intersect pairwise. A triangle would leave a singleton below $1-3(1-a)/2<\rho-o(1)$. Thus the three high edges have a common vertex. Each low edge supplies one partition and the three other vertices give the unique marked triple. For five, all pairs are low by complementation. Choose a singleton and one of the three pairings of the remaining four.
We have
\[
\begin{array}{c|rrr|rr}
 \text{order}&H&J&K&F_-&F_+\\ \hline
 3&-2&1&0&0&0\\
 4&0&3&1&0&12/5\\
 5&6&15&10&-24&0
\end{array}
\]
The first step follows from the subset and partition counts of Definition~\ref{def:signed_square_counts}. The last two follow by substitution in Definition~\ref{def:signed_square_signs}. Off the retained lists all terms vanish.
\end{proof}

\begin{definition}[Masses]\label{def:signed_square_masses}
For $v_j\ge\rho$ of sum one use $dv_1\cdots dv_{k-1}/(k!\prod_{j=1}^k v_j)$ at order $k\ge2$. Write $m_k$ for the mass of $\chi_k$. Give the prime mass one. Put $e:=24m_5$ and $f:=(12/5)m_4$.
\end{definition}

\begin{lemma}[Means]\label{lem:signed_square_means}
The normalized means $(\log x)x^{-1}\sum_m g_i(m)F_\pm(m)$ tend to $1-e$ for the minus sign and $1+f$ for the plus sign.
\end{lemma}
\begin{proof}
Each nontrivial subset test of Definition~\ref{def:signed_square_lists} is an affine comparison in the lengths $t(p)$ after multiplying through by $t(m)$. The limiting walls on the composite slices have measure zero. The limiting value at a prime is one by Lemma~\ref{lem:signed_square_pointwise_identities}. Apply Lemma~\ref{lem:short_products_unweighted_lists} to the prime and the two rows of Lemma~\ref{lem:signed_square_pointwise_identities} with the measure of Definition~\ref{def:signed_square_masses}.
\end{proof}

\begin{lemma}[Mass bounds]\label{lem:signed_square_mass_bounds}
We have $0\le e<0.000000417$ and $0\le f<0.000064081$.
\end{lemma}
\begin{proof}
We evaluate the five-factor volumes in Lemma~\ref{lem:pre_five_volume} at the cutoffs of Definition~\ref{def:signed_square_comparison}. On the five-prime row let the largest two lengths be $y\ge z$. Write the other three as $z-u_j$. Put $v:=a-y-z$ and $w':=y-z$. All these differences are nonnegative.
We have
\[
 5v+3w'+2(u_1+u_2+u_3)=r,
 \operatorname{vol}\le \frac{20r^4}{2\cdot4!\cdot5\cdot3\cdot2^2}=\frac{r^4}{144}.
\]
The first step follows from the constraint that the lengths sum to one. In the coordinates $y,z,z-u_1,z-u_2$ the change from $v,w',u_1,u_2$ has absolute determinant $1/2$. There are 20 choices for the largest two positions. Dropping the lower cutoffs gives the indicated simplex. The logarithm of the coordinate product is concave there. The three possible vertex products are $5^{-5}$, $(4a-1)(1-a)^4/3^5$ and $b(a/2)^4$. The last is smallest by rational comparison.

For four, the common vertex in Lemma~\ref{lem:signed_square_pointwise_identities} has length at least $1-3a/2$ since the three leaf pairs are low. Each leaf exceeds $b$ since its edge to the common vertex is high. Write the leaves as $b+r v_j$. Their pair sums in the new variables are below one and the total exceeds one. The region is the tetrahedron with vertices the three coordinate vectors and $(1/2,1/2,1/2)$, of volume $1/12$. There are four choices of the common vertex.
We have
\[
 e\le\frac{24r^4}{144\cdot5! b(a/2)^4}<0.000000417,
 f\le\frac{12}{5}\frac{4r^3}{4! 12 b^3(1-3a/2)}<0.000064081 .
\]
The first step follows from dividing the labelled volumes by the factorials and the lower bounds for the products.
\end{proof}

\begin{definition}[Moduli]\label{def:signed_square_moduli}
For a pair of roots take $q=W_0l$ with $l$ any squarefree divisor of their product. At primes of $W_0$ use $c+h_i$ and at other primes allow $h_i-h_j$ for $j\ne i$. Write $\mathcal Q$ for the family from Definitions~\ref{def:signed_square_inner_support} and~\ref{def:signed_square_second_support} and $\mathcal R$ for that from two roots of Definition~\ref{def:signed_square_second_support}.
\end{definition}

\begin{definition}[Discrepancy]\label{def:signed_square_discrepancy}
Use $\Delta(P;q,u)$ for the progression sum of $P$ at $u\bmod q$ minus the average of the sums over units. Write $\mathcal E$ for $\sum_q\tau(q)^D\max_u|\Delta(P;q,u)|\ll_{D,L}x(\log x)^{-L}$ for all fixed $D,L>0$, with the allowed units. Here $\tau$ counts divisors.
\end{definition}

\begin{definition}[Factors]\label{def:signed_square_factors}
Use coefficients, smooth factors and property $S$ as in Definitions~\ref{def:short_products_coefficients} and~\ref{def:short_products_auxiliary_cancellation}. In a convolution of total scale $X\asymp x$ the length of a factor of scale $N$ is $\log_X N$. Smooth factors have compact rescaled support in $(0,\infty)$ with derivatives bounded by fixed powers of $\log x$.
\end{definition}

\begin{definition}[Splits]\label{def:signed_square_splits}
Require $S$ on every group of length at least $0.39$. Allow a group of length in $[a,1-a]$, a smooth factor of length at least $0.342$, or three smooth factors of lengths in $[b,a]$ with pair sums at least $1-a$. Allow $o(1)$ perturbations of the endpoints.
\end{definition}

\begin{lemma}[Three estimates]\label{lem:signed_square_three_estimates}
A convolution of Definition~\ref{def:signed_square_factors} admitting one of the splits of Definition~\ref{def:signed_square_splits} satisfies $\mathcal E$ on $\mathcal Q$.
\end{lemma}
\begin{proof}
Use the moduli and discrepancy in Definitions~\ref{def:signed_square_moduli} and~\ref{def:signed_square_discrepancy}. For original pairs of length at most $0.4999$, use Lemma~\ref{lem:pre_classical} with the weights of Definition~\ref{def:pre_distribution}. In the second case use a direct count if the smooth length exceeds $1-a$. In all other smooth cases one can take a smooth factor of length at least $b$ with complement of length at least $a$. Smooth factors at a fixed positive length have $S$ by summing in progressions and using inclusion and exclusion for the auxiliary coprimality.

For larger pairs use Lemma~\ref{lem:signed_square_support} and Lemma~\ref{lem:short_products_larger_moduli}. The enlarged level is $0.525863$ with single $x^{3\eta}$-dense divisibility. The first condition gives the bilinear estimate there since $a>0.403519$, changing the scale by a constant at the square root if necessary. Its input is Lemma~\ref{lem:pre_bilinear}. For the second condition above $1-a$ sum the smooth factor first. The progression and unit mean errors per complementary tuple are bounded by $\tau(q)$ times a logarithmic power by bounded variation. The total suffices since $a+0.525863<1$. From $1/2$ through $1-a$ use the first condition with the complementary group having $S$.

For the other cases put $\omega:=0.01294$, $\delta:=3\eta$ and $\epsilon:=10\eta$. For the smooth factor through $1/2$ take $\sigma:=0.159$ in the bound in Lemma~\ref{lem:pre_smooth_factor}. For the three smooth factors take $\sigma:=0.09647$ in Lemma~\ref{lem:pre_three_factors}.
We have
\[
\begin{aligned}
 1/2+2\omega-\epsilon&=0.52587, &
 4(0.159)+28\omega+8\delta&=0.998344,\\
 1/18+28\omega/9+2\delta/9&=0.095814, &
 2(0.09647)&=0.19294 .
\end{aligned}
\]
The first step follows from substitution of the parameters. In the last case $a<0.5-0.09647$ and $1-a>0.5+0.09647$. All margins allow the change from base $X$ to $x$. The remaining convolution is a coefficient sequence, with the identity at one allowed. Use Lemma~\ref{lem:pre_transfer} for weights and the bounded lists of units. Transfer back by Lemma~\ref{lem:short_products_unit_classes_and_transfer} with the enlargement in Lemma~\ref{lem:short_products_larger_moduli}.
\end{proof}

\begin{definition}[Rough factors]\label{def:signed_square_rough_factors}
Put $R(v):=\mathbf1_{p\mid v\Rightarrow p\ge x^\rho}$, including $R(1)=1$. Set $C_*(p^j):=-1/j$ for $p<x^\rho$, $j\ge1$, and zero elsewhere. Write $\exp_*(C_*):=\sum_{l\ge0}C_*^{*l}/l!$ using Dirichlet convolution.
\end{definition}

\begin{definition}[Unrestricted counts]\label{def:signed_square_unrestricted_counts}
Use ordered prime marks above or at $x^\rho$. For $H$ take $0\le j\le2$ marks of low total with weight $(-1)^j/j!$. For $K$ use a high triple with low pair sums and weight $1/6$. Leave one factor $R$ in either case. For $J$ use three ordered low factors $R$ above one with weight $1/6$.
\end{definition}

\begin{lemma}[Localization]\label{lem:signed_square_localization}
In $g_i(H,J,K)$ one may use Definition~\ref{def:signed_square_unrestricted_counts} and separate the cuts into boxes, modulo $\mathcal E$ on $\mathcal Q$.
\end{lemma}
\begin{proof}
Expand the rough factors of Definition~\ref{def:signed_square_rough_factors}. As in the separation in Lemma~\ref{lem:pre_central}, first remove the requirement that there be no subset of length in $[a,1-a]$. On the removed lists choose one witnessing subset. There are at most five primes. Use multiplicative boxes of relative width $\xi:=(\log x)^{-B}$ with $B$ sufficiently large. Outside boundary strips, all decisions on the labelled prime positions are fixed. The witnessing group and its complement have lengths at least $a-o(1)$. Both have $S$ by Lemmas~\ref{lem:pre_prime_interval_distribution} and~\ref{lem:pre_convolution}. The bilinear estimate in Lemma~\ref{lem:signed_square_three_estimates} applies since the fixed margin $10^{-6}$ absorbs the changes of scale. The number of boxes is a fixed power of $\log x$.

The strip argument of Lemma~\ref{lem:short_products_sharp_cuts} on original moduli works also on $\mathcal Q$. A contributing modulus divides $W_0\prod_{j\ne i}(m+h_j-h_i)$. Summing divisor weights first and using Cauchy--Schwarz and fixed divisor moments as in Lemma~\ref{lem:transfer_sparse_errors} bounds the discrepancy of a divisor-bounded error on $N$ integers by $\sqrt{xN}(\log x)^{O(1)}$. The unit means use the harmonic sum of $\tau(q)^D/\varphi(q)$. For each nonconstant wall fix all positions except one with nonzero coefficient. For product $v$ of the others the last interval has $O(1+x\xi/v)$ integers with $v\ll x^{1-\rho}$. The strip thus costs $O((x\xi+x^{1-\rho})(\log x)^{O(1)})$ integers. Repeated primes cost $O(x^{1-\rho})$ by summing multiples of squares.

After removing the exclusion use Definition~\ref{def:signed_square_unrestricted_counts} with every prime mark at least $x^\rho$. No low subset can contain three positions. The ordered representations of a subset or partition on squarefree integers cancel the indicated factorials by Definition~\ref{def:signed_square_counts}. The preceding bounds remove the repeated primes.

Use smooth partitions of unity of relative width $\xi$ on each original variable, retaining all boxes off the strips. A nonempty rough factor has size at least $x^\rho$. A remainder allowed to be one occurs only in $H,K$ and its size can instead be inferred from the marks and $m$. Localize the total $m$ on the same mesh for these counts. A nonconstant wall in the marks and $t(m)$ becomes a linear wall on the prime list. If all its coefficients cancel, evaluate the comparison exactly. Freeze $g_i$ at cost $O(\xi)$ times a divisor bound. The absolute error estimates use bounded overlap before expansion and their logarithmic powers are independent of $B$. This proves the reductions.
\end{proof}

\begin{lemma}[Expansion]\label{lem:signed_square_expansion}
Each rough factor of Lemma~\ref{lem:signed_square_localization} reduces to one free smooth factor and factors of length at most $\rho+o(1)$. Groups of length at least $0.39$ have $S$.
\end{lemma}
\begin{proof}
Use the expansion of Lemma~\ref{lem:transfer_rough_expansion} with upper cutoff $\rho$ and unchanged block threshold $0.02$. The constant function one convolved with $\exp_*(C_*)$ gives $R$ by the prime power series. The exponential with absolute coefficients has local series $(1-z)^{-1}$ for $p<x^\rho$, so its coefficients are at most one. A label above $x^\rho$ has a prime power divisor with exponent at least two and size between $x^\rho$ and $x^{2\rho}$ by first crossing. There are $O(\sqrt Y\log x)$ such powers on a dyadic interval at $Y$. Their multiples cost $O(x^{1-\rho/2}(\log x)^2)$ integers, covered by Lemma~\ref{lem:signed_square_localization}.

Separate the labels of size at least $x^{0.02}$. Among the ordered smaller labels close a block when its product first reaches $x^{0.02}$. A closed block has size below $x^{0.04}$, leaving at most one final block below $x^{0.02}$ per expansion. For fixed counts $l_j$ of smaller labels in the blocks use the internal denominators $l_j!$ and external factor $\prod l_j!/(\sum l_j)!$. The absolute block coefficients are bounded by one. There are boundedly many blocks and a fixed power of $\log x$ choices of counts. Use smooth dyadic partitions on the free variables arising from the constant function and dyadic partitions elsewhere.

The proof of $S$ in Lemma~\ref{lem:transfer_rough_expansion} applies to closed blocks and separated labels. Indeed the block cuts are unchanged. For a separated label at polynomial scale the powers of exponent at least two have negligible mass and the prime term has $S$ by Lemma~\ref{lem:pre_prime_interval_distribution}. For a closed block the same argument marks the first prime base above $\exp(\sqrt{\log x})$. The other labels have total absolute coefficient at most one after using the factorials. All cuts on the marked prime are intervals, including any further interval restriction on the block.

Separate each remaining smooth cutoff on a product, including the total cutoff of Lemma~\ref{lem:signed_square_localization}, by Fourier expansion in the logarithm of the product divided by its dyadic scale. Extend by zero inside a fixed larger period. The derivatives are bounded by fixed powers of $\xi^{-1}$. Two integrations by parts and truncation at a sufficiently high logarithmic power give any prescribed logarithmic saving. The absolute divisor bound and the discrepancy estimate in Lemma~\ref{lem:signed_square_localization} absorb the tails. The resulting twists preserve smoothness and $S$ by partial summation. For at most three expansions the final blocks have combined length at most $0.06+o(1)$. A group of length at least $0.39$ thus contains a factor of polynomial size with $S$. Fixing the other variables coprime to the modulus and the auxiliary integer proves $S$ for the group by Lemma~\ref{lem:pre_convolution}.
\end{proof}

\begin{lemma}[Distribution of the signs]\label{lem:signed_square_distribution_of_the_signs}
The sequences $g_i F_-$ and $g_i F_+$ satisfy $\mathcal E$ on $\mathcal Q$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:signed_square_localization} and~\ref{lem:signed_square_expansion}. We implement the grouping in Lemma~\ref{lem:pre_central} with the three estimates of Lemma~\ref{lem:signed_square_three_estimates}. For $H$ start with all prime marks. For $K$ set aside the smallest mark and start with the other two. The omitted mark has length at most $a/2+o(1)$ since the two smallest have low sum. In either case the initial length is at most $a+o(1)$. Adjoin the small factors of the expansion successively. At the first crossing of $a$ the total is at most $a+\rho+o(1)<1-a$. Both groups have $S$ by Lemma~\ref{lem:signed_square_expansion}. If there is no crossing, the free length is at least $1-3a/2-o(1)>0.342$. Apply Lemma~\ref{lem:signed_square_three_estimates}.

For $J$, a pair of free factors of combined length in $[a,1-a]$ gives the bilinear estimate. If a pair has length below $a$, adjoin the small factors from its two original blocks. Their full length is at least $1-a-o(1)$ since the third block is low. The first crossing again gives the bilinear estimate. Otherwise all free pair sums exceed $1-a$. Each free length is at most $a+o(1)$ since its original block is low. Subtracting this bound from a pair sum puts each length above $b-o(1)$. The three-factor estimate in Lemma~\ref{lem:signed_square_three_estimates} has strict margins for these changes. Every estimate admits an arbitrarily large logarithmic saving, which absorbs all subdivisions.
\end{proof}

\begin{lemma}[Signed averages]\label{lem:signed_square_signed_averages}
For $S$ on Definition~\ref{def:signed_square_second_support} we have $[U,S]_{F_-}=(1-e)(U,S)_x+o(1)$ and $[U,S]_{F_+}=(1+f)(U,S)_x+o(1)$.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{lem:short_products_diagonal} with Lemma~\ref{lem:signed_square_distribution_of_the_signs} here supplying the discrepancy estimate. At a selected prime $p$ the class for $m$ is $h_i-h_j\bmod p$. Admissibility gives $c$ in Definition~\ref{def:signed_square_shifts}. Every prime dividing a nonzero shift difference eventually divides $W_0$. Thus the remaining classes are distinct units. Summing the unselected parts by Lemma~\ref{lem:exterior_harmonic_mass} cancels the coordinate normalizations. At most $33\cdot3$ choices of site and nonempty set of selected sides occur at a prime. The coefficient per modulus is bounded by a fixed divisor power. The unit means therefore replace the progression sums with total error $o(1)$.

For fixed $m$ and $p\nmid mW_0$ the single occurrence, same-site pair and different-site pair have unit averages $-1/(p-1)^2$, $1/(p-1)+(p-2)/(p-1)^3$ and $-(p+1)/(p-1)^3$, respectively. These follow by counting the one unit hitting each site. At $p\mid m$ each occurrence contributes $1/(p-1)$. Keep only same-site pairs with weight $1/(p-1)$ and empty states with weight one. The absolute local sum away from $mW_0$ is $1+33/(p-1)+O(p^{-2})$. Telescoping and Mertens' theorem give total normalized error $O(\sum_{p>w}p^{-2}+\sum_{p\mid m}1/p)=o(1)$, uniformly by Definition~\ref{def:signed_square_lists}. The surviving roots coincide. Since $W_0b_1/\varphi(W_0)=\log x$, Lemma~\ref{lem:signed_square_means} supplies the two factors.
\end{proof}

\begin{definition}[Marked divisors]\label{def:signed_square_marked_divisors}
Put $a':=0.403521$, $b':=1-2a'$, $r':=5a'-2$ and $y:=0.0268$. Use products $l$ of three distinct primes with decreasing lengths $X,Y,Z$ in base $x$. Writing $s':=X+Y+Z$, require $X+Y<a'$, $s'>1-a'$ and $s'-2X>b'$. Denote their set by $\mathcal L$.
\end{definition}

\begin{definition}[Auxiliary square]\label{def:signed_square_auxiliary_square}
Sum over squarefree $u\le x^y$ coprime to $W_0$. Set $H_x(y):=\sum_u1/\varphi(u)$. Use the square $B_y(v):=(\sum_u\prod_{p\mid u}\lambda_p(v))^2/(yb_1^2)$. Define $M(m):=\sum_{l\mid m,\ l\in\mathcal L}B_y(m/l)$.
\end{definition}

\begin{lemma}[Ten triples]\label{lem:signed_square_ten_triples}
We have $E(m)\le(24/(10y)+o(1))M(m)$ uniformly on the support of $g_i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:signed_square_pointwise_identities} it suffices to consider $\chi_5=1$. Use a triple of lengths $X_0>Y_0>Z_0$ in base $m$ with sum $s_0$. Its largest pair is low. The complementary pair is low, so $s_0>1-a$. Each of the two omitted lengths is below $a-X_0$. Thus $s_0-2X_0>b$. Multiplying the lengths by $t(m)=1+O(1/\log x)$ gives all three conditions in Definition~\ref{def:signed_square_marked_divisors} for large $x$.

Each of the ten distinct products leaves a cofactor with both prime factors exceeding $x^y$. On this cofactor the square is $H_x(y)^2/(y b_1^2)=y+o(1)$ by Lemma~\ref{lem:exterior_harmonic_mass}. All other contributions are nonnegative by Definition~\ref{def:signed_square_auxiliary_square}.
\end{proof}

\begin{lemma}[Harmonic bound]\label{lem:signed_square_harmonic_bound}
We have $\sum_{l\in\mathcal L}1/l\le (r')^3/(144(b')^3)+o(1)$.
\end{lemma}
\begin{proof}
Write $D:=Y-Z$, $G:=X-Y$ and $P:=Z-b'-G$. By Definition~\ref{def:signed_square_marked_divisors} all are positive, all three lengths exceed $b'$, and $s'<3a'/2$ by the three pair bounds. Mertens' theorem and approximation by fixed rectangular boxes give limiting measure $dX dY dZ/(XYZ)$ on this bounded region with null boundary. The decreasing order counts each divisor once.

The change of variables has absolute determinant one. The first two inequalities of Definition~\ref{def:signed_square_marked_divisors} become $2P+2D+3G<r'$ and $3P+2D+4G>r'$. The simplex excluded by the second lies in the closure of the first.
We have
\[
 \operatorname{vol}=\frac{(r')^3}{6\cdot2\cdot2\cdot3}
 -\frac{(r')^3}{6\cdot3\cdot2\cdot4}=\frac{(r')^3}{144}.
\]
The first step follows from subtracting the smaller simplex volume from the larger. The second follows by subtraction. Use $XYZ\ge(b')^3$.
\end{proof}

\begin{definition}[Second enlargement]\label{def:signed_square_second_enlargement}
For pairs in $\mathcal R$ above total length $0.49994$ use the enlargement of Definition~\ref{def:short_products_enlargement} to $T_+:=0.525900$. Thus the enlarged squarefree modulus $q'$ lies between $x^{T_+}/2$ and $x^{T_+}$, and added primes have lengths in $[0.6\eta,1.5\eta]$.
\end{definition}

\begin{lemma}[Single dense divisibility]\label{lem:signed_square_single_dense_divisibility}
Every modulus of Definition~\ref{def:signed_square_second_enlargement} is singly $x^{3\eta}$-densely divisible for sufficiently large $x$.
\end{lemma}
\begin{proof}
Both roots have length above $0.23698$ since $0.23698+3190d<0.49994$. Write $L(z)$ for the sum of lengths at least $z$ in $q'$. For $z>3\eta$ these primes come from the roots. We show $L(z)+z<t(q')$ at each such prime length.

For $z<0.049$ with at least one tail at most $0.2$, use $0.2+0.262944+0.049$. If both tails exceed $0.2$ and $z<0.007$, use $0.525888-2z$ by Definition~\ref{def:signed_square_second_support}.

For $0.007\le z<0.049$ with both tails exceeding $0.2$, monotonicity and the limit from below at $0.007$ give a bound of $0.262944-1.5(0.007)=0.252444$ on each tail.
The two tails therefore sum to at most $2(0.252444)=0.504888$. Applying the bound at $z$ directly gives the second estimate $2(0.272938-1.5z)=0.545876-3z$.
After adding $z$, the first bound increases and the second decreases. They agree at $z=(0.545876-0.504888)/3$.
We have
\[
 L(z)+z\le\min(0.504888+z,0.545876-2z)\le0.518551 .
\]
The first step follows from the two bounds in Definition~\ref{def:signed_square_second_support}. The last step follows from $0.504888+0.040988/3<0.518551$. For $0.049\le z\le0.1$ use $0.4+0.1$. Above $0.1$ each root has at most one prime of that size, giving $3(0.14825)$. These bounds are all below $t(q')$ for large $x$.

As in Lemma~\ref{lem:short_products_splitting_and_density}, start with $[0,3\eta]$ and insert the prime lengths in increasing order, taking the union with the translate by each new length. The intervals overlap since a length above $3\eta$ is below the total of the smaller lengths. This covers $[0,t(q')+3\eta]$, as in Definition~\ref{def:pre_dense}.
\end{proof}

\begin{lemma}[One smooth factor]\label{lem:signed_square_one_smooth_factor}
The sequence $g_i M$ has $\mathcal E$ on $\mathcal R$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:signed_square_harmonic_bound} all marked primes have lengths above $b'>y$. Thus $B_y(m/l)=B_y(m)$ for $l\mid m$ in Definition~\ref{def:signed_square_auxiliary_square}. Expand the square as in Lemma~\ref{lem:exterior_divisor_coefficients}. The coefficient of a single divisibility condition at $v$ before squaring and normalization is bounded by $v H_x(y)/\varphi(v)$. In the square each prime of the least common multiple has three possible assignments.
We have
\[
 M(m)=\sum_{u\mid m}\alpha_u,
 |\alpha_u|\ll_y \tau(u)^6, 1-a'<t(u)<3a'/2+2y=0.6588815.
\]
The first step follows from grouping the divisors $u$, counting $l$ and applying Lemma~\ref{lem:exterior_harmonic_mass}. Indeed the least common multiple is at most $x^{2y}$ and the marked divisor has length between $1-a'$ and $3a'/2$. Every $u$ here is squarefree and coprime to $W_0$.

Localize $u$ and $m/u$ dyadically. Apply the Fourier separation of Lemma~\ref{lem:signed_square_expansion} for $g_i$. The free factor has smooth length between $0.3411185-o(1)$ and $0.403521+o(1)$.

For pairs of total length at most $0.49994$ use Lemma~\ref{lem:pre_classical} with the weights of Definition~\ref{def:pre_distribution}, since $q\le x^{0.49995}$ for large $x$.

For the others use Lemma~\ref{lem:signed_square_single_dense_divisibility} with $\omega:=0.01296$, $\delta:=3\eta$, $\epsilon:=10\eta$ and $\sigma:=0.159$.
We have
\[
 1/2+2\omega-\epsilon=0.52591,
 4\sigma+28\omega+8\delta=0.998904 .
\]
The first step follows from substitution of $\omega,\epsilon,\sigma$.

The first value exceeds $T_+$ and the second is below one. Since $1/2-\sigma=0.341$, Lemma~\ref{lem:pre_smooth_factor} applies.

Use Lemma~\ref{lem:pre_transfer} with the enlarged unit lists. The proof of Lemma~\ref{lem:short_products_unit_classes_and_transfer} transfers to $\mathcal R$ because $6380d<0.525887$ leaves more than $4\eta$ after including $W_0$. In this argument the whole convolution is estimated before summing discrepancies.
\end{proof}

\begin{lemma}[Marked square]\label{lem:signed_square_marked_square}
For every array $S$ on Definition~\ref{def:signed_square_second_support}, $[S,S]_M=\|S\|_x^2\sum_{l\in\mathcal L}1/l+o(1)$.
\end{lemma}
\begin{proof}
We adapt Lemma~\ref{lem:exterior_transfer_to_local_averages} and Theorem~\ref{thm:exterior_outer_average} to longer marked divisors via Lemma~\ref{lem:signed_square_one_smooth_factor}. Expand the two retained sums as in Lemma~\ref{lem:signed_square_signed_averages}.

After the coordinate normalizations each modulus again costs at most a fixed divisor power. Lemma~\ref{lem:signed_square_one_smooth_factor} replaces each progression sum by its unit mean at total cost $o(1)$. For the coefficient of $u$ in Lemma~\ref{lem:signed_square_one_smooth_factor} this mean vanishes if $(u,q)>1$.

Now suppose $(u,q)=1$.
We have
\[
 \frac{1}{\varphi(q)}\sum_{\substack{u\mid m\\(m,q)=1}}g_i(m)
 =\frac{x}{uq}+O(\tau(q)/\varphi(q)).
\]
The first step follows from inclusion and exclusion over the divisors of $q$.
Indeed the sum on multiples of $uv$ for $v\mid q$ is $x/(uv)+O(1)$ by bounded variation. The total error before the factor $W_0b_1^{34}/x$ is at most $x^{0.6588815+o(1)}$ by the divisor bound and the harmonic sum over $q$. The main terms are exactly the probabilities of the prescribed classes and divisibilities for independent uniform residues outside $W_0$, times $x/W_0$.

Fix a marked $l$ and condition on $l\mid m$, of probability $1/l$. Its primes exceed both the retained and auxiliary prime cutoffs. In the two retained and two auxiliary sums a prime outside $lW_0$ has mean zero for one occurrence. A pair at one site gives $1/(p-1)$ and a pair at different sites gives $-1/(p-1)^2$. Three or four occurrences have mean $O(p^{-2})$ since at most two factors hit one residue. The absolute local sum is at most $1+34/(p-1)+O(p^{-2})$. Mertens' theorem bounds its product by $O(b_1^{34})$. After normalization the cost of retaining only same-site pairs and empty states is $O_y(\sum_{p>w}p^{-2})=o(1)$. Removing coprimality between the retained and auxiliary pairs costs the same since a shared prime carries weight $1/(p-1)^2$.

The retained roots now coincide and the auxiliary roots coincide. Summing over sites at fixed $l$ gives $\|S\|_x^2 H_x(y)/(yb_1)+o(1)=\|S\|_x^2+o(1)$ by Lemma~\ref{lem:exterior_harmonic_mass}. This is uniform in $l$. Sum with the probabilities $1/l$ using Lemma~\ref{lem:signed_square_harmonic_bound}.
\end{proof}

\begin{lemma}[Second error]\label{lem:signed_square_second_error}
For $S$ as in Definition~\ref{def:signed_square_second_support}, $[S,S]_E\le0.00047232\|S\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:signed_square_ten_triples} applies against a nonnegative square. Lemmas~\ref{lem:signed_square_harmonic_bound} and~\ref{lem:signed_square_marked_square} bound the coefficient by $24(r')^3/(10y\cdot144(b')^3)<0.00047232$ by rational arithmetic. The norms are bounded by Lemma~\ref{lem:exterior_harmonic_mass}.
\end{proof}

\begin{definition}[Error bounds]\label{def:signed_square_error_bounds}
For the inner rows put $A_x:=(\sqrt e\|U_0\|_x+\sqrt{e+f}\|U_1\|_x)^2$ and $C_x(S):=0.00047232\|S\|_x^2$. Use $\Delta_x:=Q(U_h,V_h)$.
\end{definition}

\begin{lemma}[Inner error]\label{lem:signed_square_inner_error}
We have $[U_h,U_h]_E\le A_x+o(1)$.
\end{lemma}
\begin{proof}
Since $6368d<0.52498$, Theorem~\ref{thm:short_products_average} gives $[U_0,U_0]_E=e\|U_0\|_x^2+o(1)$. The test in Definition~\ref{def:signed_square_signs} is bounded and has the prescribed list limit since its walls have measure zero. By Lemma~\ref{lem:signed_square_pointwise_identities}, $0\le E\le F_+-F_-$. Lemmas~\ref{lem:signed_square_support} and~\ref{lem:signed_square_signed_averages} therefore give $[U_1,U_1]_E\le(e+f)\|U_1\|_x^2+o(1)$. The triangle inequality in the nonnegative measure of $E$ proves the claim, including the cross term.
\end{proof}

\begin{theorem}[Prime block]\label{thm:signed_square_prime_block}
For any fixed $z>0$ we have $Q_\pi(U,V)\ge Q(U,V)-e\Delta_x-(1+z)A_x-C_x(V_h)/z+o(1)$.
\end{theorem}
\begin{proof}
At site $i$ put $u:=D_i(U_h)$ and $v:=D_i(V_h)$.
We have
\[
 \begin{aligned}
 \pi(m)(2uv-u^2)
 &= F_-(m)(2uv-u^2)+E(m)(v^2-(v-u)^2)\\
 &= F_-(m)(2uv-u^2)+E(m)((zu+v)^2/z-(1+z)u^2-v^2/z).
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:signed_square_pointwise_identities} and $2uv-u^2=v^2-(v-u)^2$.
The last step follows from expanding the square. Drop $E(m)(zu+v)^2/z$ by nonnegativity. The two terms with $F_-$ each contain the inner sum. Lemma~\ref{lem:signed_square_signed_averages} gives their combined average $(1-e)\Delta_x+o(1)$. Apply Lemmas~\ref{lem:signed_square_inner_error} and~\ref{lem:signed_square_second_error} to the other squares. Adding Lemma~\ref{lem:signed_square_low_intervals} proves the inequality.
\end{proof}

\begin{definition}[Coordinate functions]\label{def:signed_square_coordinate_functions}
Put $Y_*:=0.2866$, $z(t):=(t-0.01)/(t+0.01)$ and $p(z):=(1,z,(3z^2-1)/2,(5z^3-3z)/2)$. Set $c_*:=23.680632001327476$ and $\gamma_*:=12.950966720631120$.
\end{definition}

\begin{definition}[Profile factors]\label{def:signed_square_profile_factors}
Write $g_*(t):=c_*\exp(-\gamma_*t/2)(0.982/(1+164t/Y_*)+0.018/(1+0.1t/Y_*))$. For $1\le j\le13$ put $P_j(t):=g_*(t) c_j\cdot p(z(t))$, using the thirteen rows $c_j$ of Table~\ref{tab:values_factors}.
\end{definition}

\begin{definition}[Interpolation]\label{def:signed_square_interpolation}
Take the knots $s_k:=0.0599995+0.0021581k$ for $0\le k\le N$. Use $N=94$ for the inner profile and $N=105$ for the second. Take $a_{jk}$ from Table~\ref{tab:values_knots} for the corresponding profile. Write $A_j$ for their linear interpolant on $[s_0,s_N]$, zero elsewhere.
\end{definition}

\begin{definition}[Full profiles]\label{def:signed_square_full_profiles}
For $\mathbf t\ge0$ in 34 dimensions set $s:=\sum_jt_j$ and $\Phi_N(\mathbf t):=\sum_{l=1}^{13} A_l(s)\prod_{j=1}^{34}P_l(t_j)$. Take the entries of $c_j$ and $a_{jk}$ in units of $10^{-15}$. For the full squared mass put $I_N(T):=\int_{s\ge T}\Phi_N(\mathbf t)^2 d\mathbf t$.
\end{definition}

\begin{definition}[Allowable restrictions]\label{def:signed_square_allowable_restrictions}
Take full roots as in Definition~\ref{def:signed_square_roots} on all 34 sites. Evaluate Definition~\ref{def:signed_square_full_profiles} at $t_j=t(r_j)$ and multiply by any real mask of absolute value at most one. Set the mask to zero if any single deletion fails Definition~\ref{def:signed_square_inner_support} for $N=94$ or the tail tests of Definition~\ref{def:signed_square_second_support} for $N=105$.
\end{definition}

\begin{definition}[Erasure]\label{def:signed_square_erasure}
For each retained root sum the masked full values with $r_i=v$ against $1/(b_1\varphi(v))$. Write $U$ for these erasures at $N=94$ and $V$ for those at $N=105$ restricted through interval $3190$. Put $T_0:=2874d$ and $T_1:=3184d$.
\end{definition}

\begin{lemma}[Cauchy bound]\label{lem:signed_square_cauchy_bound}
For retained $s\ge T$ with $0<T<s_N$ the squared norm is at most $\min(34(s_N-T),(s_N+34c')\log(1+(s_N-T)/c'))I_N(T)+o(1)$ for fixed $c'>0$.
\end{lemma}
\begin{proof}
Use the interpolant of Definition~\ref{def:signed_square_interpolation}. In the insertion sum of Definition~\ref{def:signed_square_erasure} the inserted length is at most $s_N-T$. Write $\mu_x$ for the measure on $[0,Y_*]$ with mass $1/(b_1\varphi(v))$ at $t(v)$ for squarefree $v$ coprime to $W_0$. By Lemma~\ref{lem:exterior_harmonic_mass} it tends weakly to Lebesgue measure, including at zero by monotonicity. The erasures are uniformly bounded by this mass and boundedness of the profiles.

Apply Cauchy--Schwarz with factors $(t(v)+c')^{-1/2}$ and $(t(v)+c')^{1/2}$ in the insertion measure. The first squared factor integrates to at most $\log(1+(s_N-T)/c')+o(1)$. In the second squared factor discard the mask, the joint restrictions and the retained cutoff except for $s\ge T$ on the full root. These operations bound nonnegative integrands. The remaining measures are products of 34 copies of $\mu_x$. They converge on the bounded piecewise continuous integrands because all boundary hyperplanes are Lebesgue null. Summing the factors $t_i+c'$ over sites gives $s+34c'\le s_N+34c'$. This proves the claim. With the constant weight one the same proof gives $34(s_N-T)I_N(T)+o(1)$.
\end{proof}

\begin{definition}[Cells]\label{def:signed_square_cells}
Put $h:=10^{-5}$, $n_*:=28660$, $J_r:=[rh,(r+1)h]$ for $0\le r<n_*$, and $Z_{ij}(z):=\sum_{r<n_*}z^r\int_{J_r}P_i(t)P_j(t) dt$. Write $G_{ij}(r)$ for the coefficient of $z^r$ in $Z_{ij}(z)^{34}$.
\end{definition}

\begin{definition}[Knot weights]\label{def:signed_square_knot_weights}
For $T$ put $T^-:=10^{-7}\lfloor10^7T\rfloor$. On $[rh,(r+34)h]\cap[T^-,s_N]\cap[s_0,s_N]$ let $w_{kr}$ be the maximum of $(1-|s-s_k|/0.0021581)_+$, taking zero on the empty set. Set $D_{Nk}(r):=\sum_{i,j}a_{ik}a_{jk}G_{ij}(r)$.
\end{definition}

\begin{lemma}[Positive cells]\label{lem:signed_square_positive_cells}
We have $D_{Nk}(r)\ge0$ and $I_N(T)\le\sum_{r<n_*}\sum_{k=0}^N w_{kr}D_{Nk}(r)$.
\end{lemma}
\begin{proof}
Partition the positive cube $[0,Y_*]^{34}$ by the coordinate cells of Definition~\ref{def:signed_square_cells}, ignoring common boundaries. It contains the entire nonzero domain of the profile. For a fixed sum $r$ of the coordinate indices, $D_{Nk}(r)$ integrates the square of $\sum_i a_{ik}\prod_jP_i(t_j)$ over the union of these boxes. This follows by expanding the square and using the coefficient product in Definition~\ref{def:signed_square_cells}.

The total length is between $rh$ and $(r+34)h$. At $s$ in the support, the value of the profile is the convex interpolation of the neighboring knot values for the same $\mathbf t$. Convexity of the square bounds its square by the corresponding interpolation of the two squares. Bound the two hat functions by Definition~\ref{def:signed_square_knot_weights} and integrate over the boxes. Boxes with $r\ge n_*$ have zero contribution up to a null set. The positive square is bounded before expanding into signed coefficients.
\end{proof}

\begin{definition}[Quadrature]\label{def:signed_square_quadrature}
Use nine equally spaced nodes including the endpoints. Give them symmetric weights in units of $h/28350$, starting at either end with $989$, $5888$, $-928$, $10496$ and central weight $-4540$. Write $Z^*_{ij}$ for the polynomial of Definition~\ref{def:signed_square_cells} with these quadrature coefficients.
\end{definition}

\begin{lemma}[Cell error]\label{lem:signed_square_cell_error}
Each coefficient of $Z_{ij}-Z^*_{ij}$ has absolute value below $10^{-16}h$.
\end{lemma}
\begin{proof}
For each $0\le k\le9$, summing the nine integer weights times $(j/8)^k$ for $0\le j\le8$ gives $28350/(k+1)$. Their absolute sum is $41142<2(28350)$. Hence the rule of Definition~\ref{def:signed_square_quadrature} integrates polynomials through degree nine exactly.

On the complex disk of radius $0.001$ about any cell midpoint, $|z(t)|\le11/9$. Indeed $\Re t\ge-0.001$ and the real ratio at $-0.001$ gives this upper bound after squaring. Each component of $p$ has modulus less than $6.4$ by Definition~\ref{def:signed_square_coordinate_functions}. The row sums of absolute coefficients in Definition~\ref{def:signed_square_profile_factors} are below $1.37$ by addition. The two rational denominators in $g_*$ have moduli greater than $0.427$ and $0.999$, respectively. The squared exponential has modulus below $1.014$. Thus $|P_i P_j|<400000$ by substitution, and the functions are analytic on these disks.

Cauchy's coefficient estimate bounds the Taylor remainder beyond degree nine on each cell by $400000(1/200)^{10}/(1-1/200)$. Multiplying by the cell length and by three for integration and the absolute quadrature weights gives a bound below $10^{-16}h$.
\end{proof}

\begin{lemma}[Full masses]\label{lem:signed_square_full_masses}
For the fixed coefficient rows, $I_{94}(T_0)<0.171572$, $I_{105}(T_0)<0.242983$ and $I_{94}(T_1)<0.00038235$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:signed_square_positive_cells}. Use the 52 integers in rows C of Table~\ref{tab:values_factors}, then the 1378 outer and 1235 inner entries of Table~\ref{tab:values_knots} in row order, divided by $10^{15}$. In each cell of Definition~\ref{def:signed_square_quadrature} first sum the nine weighted values of $g_*^2 z(t)^j$ for $0\le j\le6$. Contract with the coefficients of the product of the two cubic polynomials in Definition~\ref{def:signed_square_profile_factors}. Enlarge each resulting interval by $10^{-16}h$ at each end by Lemma~\ref{lem:signed_square_cell_error}.

For each $1\le j\le i\le13$ square the polynomial of intervals successively through powers $2,4,8,16,32$, then multiply the powers 32 and 2, discarding degrees at least $28660$ at every step. All degrees are nonnegative, so this retains every coefficient used in Lemma~\ref{lem:signed_square_positive_cells}. For each knot, take the interval sum over $r$ with multipliers $21581 w_{kr}$, which are nonnegative integers by Definition~\ref{def:signed_square_knot_weights}. Multiply by $a_{ik}a_{jk}/21581$, doubling for $i\ne j$. Sum over knots and pairs with outward interval arithmetic at 112 bits.

Independently, evaluate the factors on the nodes $t=j/800000$ with integer rounding. Put $q:=\gamma_*/1600000$. Round the seventh Taylor sum for $\exp(-q)$ down on the grid $2^{-128}$. Starting at one, multiply by this value at each step, rounding down on the same grid. The step error before multiplication is below $2\cdot2^{-128}$ since $q^8/8!<2^{-128}$. After $j\le229280$ steps the error is at most $3j\cdot2^{-128}$ by induction. Evaluate the rational parts exactly and round each resulting $P_i$ down to the grid $2^{-96}$. Its error is below $10^{-26}$ since the rational factor is below $40$ in absolute value on the positive axis.

Form each cell coefficient with the integer weights of Definition~\ref{def:signed_square_quadrature} and round down on the grid $2^{-96}$. Use radius $10^{-16}h$ rounded up on this grid. Indeed the Taylor bound in Lemma~\ref{lem:signed_square_cell_error} is below $1.2\cdot10^{-17}h$ after integration and quadrature. The additional error is at most $162\cdot10^{-26}h+2^{-96}$. All lower coefficients are positive by direct comparison. Convolve lower and upper endpoints separately, rounding in the appropriate direction on the same grid after each multiplication. Each scaled input is below $2^{118}$ by comparison, so a product coefficient is below $28660\cdot2^{236}<2^{256}$. For each cell and pair sum the signed knot multipliers first and select the endpoints according to the sign.
We have
\[
\begin{array}{c|c|cc}
 N&T&\text{lower endpoint for the sum}&\text{upper endpoint for the sum}\\ \hline
 94&T_0&0.17157118742&0.17157118743\\
 105&T_0&0.24298243783&0.24298243784\\
 94&T_1&0.00038234607&0.00038234608
\end{array}
\]
The first step follows from the two directed evaluations of the sums in Lemma~\ref{lem:signed_square_positive_cells}. Only their upper endpoints bound the integrals in the required direction. Rounding these endpoints up proves the three claims.
\end{proof}

\begin{lemma}[Erased norms]\label{lem:signed_square_erased_norms}
For Definition~\ref{def:signed_square_erasure} we have $\|U_h\|_x^2\le0.133+o(1)$, $\|V_h\|_x^2\le0.266+o(1)$ and $\|U_1\|_x^2\le0.00000536+o(1)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:signed_square_cauchy_bound} at $T_0$ with $c'=0.008$ and $0.005$ for the inner and second profiles, respectively. The logarithms are below $1.446$ and $2.393$ since the exponential series through degree 20 at each proposed bound already exceeds the corresponding argument. At $T_1$ use the constant weight form of Lemma~\ref{lem:signed_square_cauchy_bound}.
We have
\[
\begin{aligned}
 (0.2628609+34(0.008))1.446(0.171572)&<0.133,\\
 (0.2866+34(0.005))2.393(0.242983)&<0.266,\\
 34(0.2628609-T_1)0.00038235&<0.00000536 .
\end{aligned}
\]
The first step follows from Lemma~\ref{lem:signed_square_full_masses} at $T_0$.
The last step follows from it at $T_1$. The erasure restriction in Definition~\ref{def:signed_square_erasure} can only decrease a squared norm.
\end{proof}

\begin{theorem}[Restricted prime estimate]\label{thm:signed_square_restricted_prime_estimate}
For every fixed admissible tuple in Definition~\ref{def:signed_square_shifts} and the erasures of Definition~\ref{def:signed_square_erasure}, $Q_\pi(U,V)\ge Q(U,V)-0.000005874+o(1)$.
\end{theorem}
\begin{proof}
By Definitions~\ref{def:signed_square_cutoffs} and~\ref{def:signed_square_comparison}, $\Delta_x=\|V_h\|_x^2-\|V_h-U_h\|_x^2\le\|V_h\|_x^2$ and $\|U_0\|_x^2\le\|U_h\|_x^2$. The coefficient $e$ is nonnegative by Lemma~\ref{lem:signed_square_mass_bounds}. Use Lemmas~\ref{lem:signed_square_mass_bounds} and~\ref{lem:signed_square_erased_norms} in Definition~\ref{def:signed_square_error_bounds}.
We have
\[
\begin{aligned}
 A_x&\le(0.00023551+0.00001860)^2+o(1)\le0.0000000646+o(1),\\
 C_x(V_h)&\le0.00047232(0.266)+o(1)\le0.00012564+o(1).
\end{aligned}
\]
The first step follows from squaring the two rounded roots. They dominate the respective roots of $0.000000417(0.133)$ and $0.000064498(0.00000536)$. The second line is multiplication. Take $z=44$ in Theorem~\ref{thm:signed_square_prime_block}.
We have
\[
 0.000000417(0.266)+45(0.0000000646)+0.00012564/44<0.000005874 .
\]
The first step follows from adding the signed mean correction and the bounds on the two squares. This proves the result with the sum over all erased sites already included.
\end{proof}

\subsection{Nested tests on prime factorizations}\label{sec:prime_lists}

\begin{definition}[Shifts]\label{def:prime_lists_shifts}
Fix an admissible set of distinct integers $h_1,\ldots,h_{34}$. As $x\to\infty$ put $t(v):=\log_x v$, $\eta:=10^{-6}$, $d:=0.2866/3477$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$ and $b_1:=\varphi(W_0)\log x/W_0$. Choose $c$ with $(c+h_j,W_0)=1$ for every $j$.
\end{definition}

\begin{definition}[Averages]\label{def:prime_lists_averages}
Fix $0\le g\in C_c^\infty(1,2)$ of integral one. Write $m_i:=n+h_i$, $g_i(m):=g((m-h_i)/x)$ and $\pi:=\mathbf1_{\mathbb P}$. Use $\langle J\rangle_x:=(W_0b_1^{34}/x)\sum_{n\equiv c\bmod W_0}g(n/x)J(n)$. At a single site put $m:=m_i$.
\end{definition}

\begin{definition}[Roots]\label{def:prime_lists_roots}
At site $i$ use integers $r_j\ge1$ for $j\ne i$ with squarefree product $r_\circ$ coprime to $W_0$. Require $s:=t(r_\circ)\le0.2866$ and $t(p)\le0.14825$ for $p\mid r_\circ$. Write $C(y):=\sum_{p\mid r_\circ,\ t(p)\ge y}t(p)$. Interval $l$ is $[(l-1)d,ld)$, including $3477d$ in the last.
\end{definition}

\begin{definition}[Inner roots]\label{def:prime_lists_inner_roots}
Take $s<3189d$. For $s>0.2133$ require $C(0.049)\le0.1798$. In this range, if $2\eta\le y<0.049$ and $C(y)>0.1798$, require $C(y)+1.5y\le\max(s,0.239258)$ below $0.007$ and $\le0.25292$ otherwise.
\end{definition}

\begin{definition}[Outer roots]\label{def:prime_lists_outer_roots}
For $s>0.23698$ require $C(0.049)\le0.2$. In this range, if $2\eta\le y<0.049$ and $C(y)>0.2$, require $C(y)+1.5y\le\max(s,0.262938)$ below $0.007$ and $\le0.272938$ otherwise. A mixed pair has an inner and an outer root.
\end{definition}

\begin{definition}[Arrays]\label{def:prime_lists_arrays}
Use uniformly bounded real arrays $R=(R_i)$ on Definition~\ref{def:prime_lists_roots}. Write $R(l)$ for restriction to interval $l$. Set $(R,S)_x:=b_1^{-33}\sum_{i,\mathbf r} R_i(\mathbf r)S_i(\mathbf r)/\varphi(r_\circ)$ and $\|R\|_x^2:=(R,R)_x$. Put $\lambda_p(v):=(1-p\mathbf1_{p\mid v})/(p-1)$.
\end{definition}

\begin{definition}[Forms]\label{def:prime_lists_forms}
With Definition~\ref{def:prime_lists_averages} use $D_i(R):=b_1^{-33}\sum_{\mathbf r}R_i(\mathbf r)\prod_{j\ne i}\prod_{p\mid r_j}\lambda_p(n+h_j)$. Set $[R,S]_F:=\sum_i\langle F(m_i) D_i(R)D_i(S)\rangle_x$, $Q_F(R,S):=2[R,S]_F-[R,R]_F$ and $Q(R,S):=2(R,S)_x-\|R\|_x^2$.
\end{definition}

\begin{definition}[Moduli]\label{def:prime_lists_moduli}
For mixed pairs with length sum at most $T$, take the union of $q_0=W_0v$ where $v$ is any squarefree divisor of the product of the two roots. At $p\mid W_0$ use $c+h_i$. Elsewhere allow $h_i-h_j$ for $j\ne i$. A coherent choice fixes one unit per prime.
\end{definition}

\begin{definition}[Errors]\label{def:prime_lists_errors}
Denote a progression sum minus its average over unit classes by $\Delta(F;q,u)$. Write $\mathcal E$ for $\sum_q\tau(q)^D\max_u|\Delta(F;q,u)|\ll_{A,D}x(\log x)^{-A}$ for all fixed $A,D>0$ on the given family and units. Write $\preceq$ for a bound allowing $x^\epsilon$ for every fixed $\epsilon>0$.
\end{definition}

\begin{definition}[Levels]\label{def:prime_lists_levels}
Use $T_0:=0.525858$ and $a_0:=0.40352$. For $1\le j\le69$ take $T_j:=\eta\lceil(6379+j)d/\eta\rceil$, $a_j:=4T_j-1.7+110\eta$. Put $b_j:=1-2a_j$, $z_j:=a_j/2$ and $h_j^*:=(3a_j-1)/2$ for $0\le j\le69$.
\end{definition}

\begin{definition}[Further levels]\label{def:prime_lists_further_levels}
For $C=86,87,88,89,90,93$ take $a=C/200$, $b=1-2a$, $T=(a+1.7)/4-30\eta$. In this order put $200z=51,49,48,46,45,28$ and $200r=55,52,48,44,40,0$. For $C\ne93$ set $h^*:=r+2a-1$. At one level suppress subscripts.
\end{definition}

\begin{definition}[Enlargement]\label{def:prime_lists_enlargement}
Above $0.4999$ take squarefree $B=q_0 e\in[x^{T+5\eta}/2,x^{T+5\eta}]$ with $0.6\eta\le t(p)\le1.5\eta$ for $p\mid e$. Allow one extra unit per prime. Put $\theta:=t(B)$, $\lambda:=2\theta-1$, $L(y):=\sum_{p\mid B,\ t(p)\ge y}t(p)$.
\end{definition}

\begin{lemma}[Tails]\label{lem:prime_lists_tails}
For $2\eta<y<0.049$, either $L(y)\le0.3798$ or $L(y)+2y\le T-y$ or $L(y)+2y\le0.47742$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:prime_lists_roots}--\ref{def:prime_lists_outer_roots} the larger length sums in Definition~\ref{def:prime_lists_enlargement} activate both tests since $0.2133+0.2866=0.4999$ and $3189d+0.23698<0.4999$. Added primes and primes dividing $W_0$ are smaller than $y$. Count a common prime once. If neither threshold is exceeded, add $0.1798$ and $0.2$.

With two excesses below $0.007$ the maxima sum to at most $\max(T,T_0)$ since $3189d<0.26292$ and $0.239258+0.2866=0.26292+0.262938=T_0$. At larger cuts use $0.25292+0.272938=T_0$. In both cases $L(y)+3y\le T$. With just one excess below $0.007$ use $L(y)+2y\le\max(0.26292+0.2,0.1798+0.2866)+0.5y$. Otherwise the two possible bounds are $0.25292+0.2+0.5y$ and $0.1798+0.272938+0.5y$. These prove the last alternative.
\end{proof}

\begin{definition}[Capacities]\label{def:prime_lists_capacities}
At levels other than $T_0$, let $a-\eta\le\gamma\le1/2$. Put $d_1:=0.300020$, $d_2:=\gamma-0.300030$, $d_3:=0.5-\gamma+\eta$ and $d_4:=\lambda/2+9\eta$.
\end{definition}

\begin{lemma}[Large primes]\label{lem:prime_lists_large_primes}
The primes of length at least $0.049$ in Definition~\ref{def:prime_lists_enlargement} fit into the first three parts of Definition~\ref{def:prime_lists_capacities}.
\end{lemma}
\begin{proof}
Assign each prime to a parent root. The two totals are at most $0.1798,0.2$. Each length is at most $0.14825$. Two fit in part one, and a third smallest among three fits in part two since its size is at most $0.1<d_2$.

For at least four primes, if the smallest fits in part three, put the next smallest in part two. Its size is at most $0.1$ since at most two lengths can exceed $0.1$. The rest have total at most $0.3798-2(0.049)<d_1$.

Suppose instead that every length exceeds $d_3$. If the inner parent has at most one prime, the outer parent has at least three. Put the smallest outer prime in part two. The rest have total at most $0.14825+0.2-0.049<d_1$. For two inner primes put the larger in part two. Its length is at most $0.1798-d_3<d_2$, leaving at most $0.0899+0.2$ for part one.

For at least three inner primes we have $d_3<0.1798/3$. The two smallest have total at most $2(0.1798)/3<0.199971-d_3=d_2$. The rest fit in part one as above.
\end{proof}

\begin{lemma}[Placement]\label{lem:prime_lists_placement}
Write $B=\prod_{\ell=1}^4B_\ell$ with $0\le d_\ell-t(B_\ell)\le2\eta$ for $\ell\le3$ and $0\le t(B_4)-d_4\le6\eta$.
\end{lemma}
\begin{proof}
Begin with Lemma~\ref{lem:prime_lists_large_primes}. The capacities in Definition~\ref{def:prime_lists_capacities} sum to $\theta$. Insert smaller primes of length $y>2\eta$ in decreasing order. At a failure the four residual capacities are each less than $y$, and the amount already inserted is at most $L(y)-y$. Hence $\theta<L(y)+3y$ and $\theta<L(y)+2y+d_4$. The second alternative of Lemma~\ref{lem:prime_lists_tails} contradicts the first inequality. In the other two alternatives $L(y)+2y\le0.4778$, whereas $\theta-d_4=0.499991$. Fill the first three parts successively with remaining primes, passing to the next part just before overflow. The three deficits are each at most $2\eta$. Their sum is the excess in part four.
\end{proof}

\begin{lemma}[Individual divisors]\label{lem:prime_lists_individual_divisors}
Each $B$ of Definition~\ref{def:prime_lists_enlargement} has a divisor of length in $[u-2\eta,u]$ for every $0\le u\le\theta$.
\end{lemma}
\begin{proof}
For $y\ge0.049$ occurring in $B$ we have $L(y)+y\le0.3798+0.1$ if $y\le0.1$. Otherwise there is at most one such prime per parent and $L(y)+y\le3(0.14825)$. For $2\eta<y<0.049$ use Lemma~\ref{lem:prime_lists_tails}. Thus every length above $2\eta$ has at least that much total length in strictly smaller primes. Start with $[0,2\eta]$ and adjoin its successive translates by the prime lengths in increasing order, translating the entire current union each time. The intervals overlap and cover $[0,\theta+2\eta]$.
\end{proof}

\begin{definition}[Convolutions]\label{def:prime_lists_convolutions}
At scale $N$ take coefficients supported on $[c_1 N,c_2 N]$ for fixed $0<c_1<c_2$ and bounded by fixed powers of $\tau$ and $\log x$. A smooth factor has a smooth rescaled profile with each derivative bounded by a fixed logarithmic power. Total scales are $\asymp x$.
\end{definition}

\begin{definition}[Cancellation]\label{def:prime_lists_cancellation}
For $\beta$ at scale $N$ put $\beta_v(n):=\beta(n)\mathbf1_{(n,v)=1}$. In property $S$ we require the bound $|\Delta(\beta_v;q,u)|\ll_A\tau(qv)^D N(\log x)^{-A}$ for all $q,v\ge1$, all units $u$ and every fixed $A>0$, with $D$ independent of $A$. Use Dirichlet convolution.
\end{definition}

\begin{lemma}[Transfer]\label{lem:prime_lists_transfer}
For the larger length sums, $\mathcal E$ on Definition~\ref{def:prime_lists_enlargement} implies $\mathcal E$ on Definition~\ref{def:prime_lists_moduli} for coefficients of Definition~\ref{def:prime_lists_convolutions}.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:transfer_enlargement} and~\ref{lem:transfer_choice_of_units}. For clarity, $Y:=x^{T+5\eta}/q_0\ge x^{4\eta}$ for large $x$. Take $j:=\lceil t(Y)/(1.5\eta)\rceil$ distinct primes coprime to $q_0$ between $(1-1/(2j))Y^{1/j}$ and $Y^{1/j}$. Their products give $\gg Y/(\log x)^{400000}$ admissible enlargements by the prime number theorem, since $j\le400000$. Summing the unit lifts of a class gives its discrepancy restricted to $(m,e)=1$. Omitting this restriction costs $\preceq(x/q_0)x^{-0.6\eta}$ by counting multiples of each added prime in the class and mean.

Append an independent uniform unit at each prime. The sum of absolute discrepancies over the lifts is at most $\varphi(e)$ times the expected maximum on the augmented lists. Average over $e$ and use $\varphi(e)\le Y$. Each $B$ has at most $\tau(B)$ possible $q_0$. All losses are absorbed by Definition~\ref{def:prime_lists_errors}. For coherent estimates select a uniform entry independently from each list. A maximizing class is selected with probability at least $35^{-\omega(B)}$, where $\omega$ counts distinct prime factors. A power saving absorbs this loss and all fixed divisor weights. For logarithmic savings split at $\tau(B)=(\log x)^K$. Above this cutoff use the progression bound $(x/B)\tau(B)^{O(1)}(\log x)^{O(1)}$ of Lemma~\ref{lem:pre_moments}, inserting $\tau(B)(\log x)^{-K}$ and summing by divisor moments. Choose $K$ first, then the logarithmic saving below the cutoff.
\end{proof}

\begin{lemma}[Two factors]\label{lem:prime_lists_two_factors}
For the larger sums, a convolution with shorter scale $N\ge x^{a-\eta}$ and property $S$ on that factor has $\mathcal E$.
\end{lemma}
\begin{proof}
Use the cancellation condition of Definition~\ref{def:prime_lists_cancellation}. At $T_0$ use Lemma~\ref{lem:short_products_larger_moduli}. Its second tail requirement holds by Definition~\ref{def:prime_lists_outer_roots}. Indeed below $0.007$ an excess gives $C(y)+3y\le0.2866+1.5(0.007)$, and above or at $0.007$ it gives $C(y)+3y<2(0.272938)-0.2$. Both bounds are below $T_0-0.1798$.

At the other levels use Lemma~\ref{lem:pre_bilinear}. Take $\gamma=t(N)$ in Lemma~\ref{lem:prime_lists_placement}. Split $B$ as $B_1B_2$ times $B_3B_4$ at dyadic scales $R,Q$. Use a divisor of the first modulus of size $B_1$ and twice the same divisor of the second of size $B_4$. Within each dyadic block fix one available choice per modulus. Put $e_0:=\gamma-t(R)$, $u:=t(B_1)$, $v:=2t(B_4)$, $h:=\lambda+e_0$ and $k:=1-\gamma+h+v-u$.

Ignoring $O(1/\log x)$ at dyadic endpoints, Lemma~\ref{lem:prime_lists_placement} gives $10\eta\le e_0\le14\eta$, $0.300018\le u\le0.300020$ and $18\eta\le v-\lambda\le30\eta$. Thus $R\le Nx^{-9\eta}$, $t(Q)<0.125$, $t(RQ^2)<0.65$ and $t(RQ)>0.52$ for large $x$. In Definition~\ref{def:pre_inequalities} $h,k$ are the exponents of $H_0,K$.
We have
\[
\begin{aligned}
 h+v+u-\gamma&\le-25\eta,& h-v&\le-4\eta,\\
 u+2h-\gamma&\le-41\eta,& k/2+2h-\gamma&\le-100092\eta,\\
 3k/2+2h-\gamma-u&\le-173\eta .
\end{aligned}
\]
The first step follows from $\lambda\le2T-1+10\eta$ and $\gamma\ge4T-1.7+109\eta$. In the second bound cancel $\lambda$ first. For the last two use $u\ge0.300018$, giving $k\le0.399937$. The first bound keeps $J$ bounded. All four remaining tests allow $c=10^{-7}$ including scale errors. Apply Lemma~\ref{lem:pre_bilinear} to coherent units, allowing extra logarithmic powers for the blocks, then Lemma~\ref{lem:prime_lists_transfer}.
\end{proof}

\begin{definition}[Dirichlet characters]\label{def:prime_lists_dirichlet_characters}
Write $L(s,\chi)$ for the Dirichlet $L$-function, with $\chi$ of any modulus $q\ge1$. Use $\tau_f(\chi):=\sum_{v\bmod f}\chi(v)\exp(2\pi\mathrm{i} v/f)$ for the Gauss sum modulo $f$.
\end{definition}

\begin{lemma}[Character sums]\label{lem:prime_lists_character_sums}
For nonprincipal $\chi$, a smooth factor at $N$ has character sum $\preceq\sqrt N$ even with $(n,v)=1$, for polynomially bounded $q,v$.
\end{lemma}
\begin{proof}
Use the characters of Definition~\ref{def:prime_lists_dirichlet_characters}. By Lemma~\ref{lem:pre_nonvanishing}, for $\Re s>1/2$, $L(s,\chi)\ne0$ for every nonprincipal character, including the imprimitive ones. We prove the bound in Lemma~\ref{lem:pre_smooth_sum} for $t=0$ and nonprincipal $\chi$ with the additional restriction $(n,v)=1$.

Fix $0<\delta<1/4$. Partial summation over periods bounds $|L(s,\chi)|$ by $q|s|/\Re s$ for $\Re s>0$. On disks centered at $2+\mathrm{i}t$ of radius $3/2-\delta/4$ choose the logarithm agreeing with the Euler product at the center. Borel--Carath\'eodory gives $|\log L|\ll_\delta\log(2q(2+|t|))$ on the concentric disks of radius $3/2-\delta/2$. The branch is consistent by analytic continuation. On $\Re s=1+\delta$ it is bounded independently of $q,t$. Apply the three-lines theorem on $[1/2+\delta/2,1+\delta]$ to $\log L(s,\chi)\exp((s-\mathrm{i}t)^2)$. The exponential gives bounded boundary suprema with the same respective bounds. At $1/2+\delta+\mathrm{i}t$ the logarithm is bounded by $O_\delta((\log(2q(2+|t|)))^{1-\epsilon_\delta})$ for some $\epsilon_\delta>0$.

Mellin inversion and a shift to $1/2+\delta$ now give $\preceq N^{1/2+\delta}$ by rapid decay. The restriction at $v$ costs at most $2^{\omega(v)}$ from the missing Euler factors. Let $\delta$ be arbitrarily small.
\end{proof}

\begin{lemma}[One smooth factor]\label{lem:prime_lists_one_smooth_factor}
For the larger sums a smooth factor of length at least $1-a-z-o(1)$ suffices for $\mathcal E$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pre_smooth} with parameter $6\eta$. Lemma~\ref{lem:pre_nonvanishing} gives the required nonvanishing, also for conductor one away from the pole. The moduli are squarefree, $0.52\le\theta\le0.592$, and Lemma~\ref{lem:prime_lists_individual_divisors} with $u=\lambda+18\eta$ gives a divisor between $\lambda+12\eta$ and $\lambda+18\eta$ in length.

For Definition~\ref{def:prime_lists_levels}, $1-3a/2>0.36$ while $2\theta-0.75+30\eta<0.314$. In Definition~\ref{def:prime_lists_further_levels} subtracting $2(T+5\eta)-0.75+30\eta$ from $1-a-z$ gives, in units of $\eta$, the values $20,2520,20,2520,20,62520$. Thus the required scale inequality holds with room for localization. The coefficient on the complementary product is divisor bounded by Definition~\ref{def:prime_lists_convolutions}. The theorem gives a fixed power saving for bounded lists of units. Apply Lemma~\ref{lem:prime_lists_transfer}.
\end{proof}

\begin{definition}[Three smooth factors]\label{def:prime_lists_three_smooth_factors}
Outside $C=93$, take a coefficient $\alpha$ at $M=x^\mu$ and three smooth factors $\psi_i(n/N_i)$, with $\mu\le h^*+o(1)$, $N_i\le x^{a+o(1)}$ and $MN_1N_2N_3\asymp x$. In a character modulo $B=Df$ let $f>1$ be the conductor. Set $\nu:=t(f)$ and $U_0:=\theta-\nu$.
\end{definition}

\begin{lemma}[Small conductors]\label{lem:prime_lists_small_conductors}
In Definition~\ref{def:prime_lists_three_smooth_factors} the conductors $f\le x^{0.4998}$ cost $\preceq x^{0.9998}$ in the discrepancy sum for coherent units.
\end{lemma}
\begin{proof}
The principal term cancels. Fix $D$ and $f\asymp F_0$. Insert $(n,D)=1$ in each factor and use the inducing primitive character. Lemma~\ref{lem:prime_lists_character_sums} bounds the three smooth sums together by $\preceq\sqrt{x/M}$. Set $\alpha_D(n):=\alpha(n)\mathbf1_{(n,D)=1}$.
We have
\[
 \sum_{f\asymp F_0}\frac1{\varphi(f)}\sum_{\chi\bmod f}^{\mathrm{prim}}
 |\sum_n\alpha_D(n)\chi(n)|^2
 \preceq (F_0^2+M)M/F_0 .
\]
The first step follows from the multiplicative large sieve.
Indeed the primitive Gauss sum has modulus $\sqrt f$. Character orthogonality reduces the result to Lemma~\ref{lem:pre_spaced_points} for reduced fractions spaced by $\gg F_0^{-2}$. The sum of the character weights is $O(F_0)$. Cauchy--Schwarz gives $\preceq\sqrt{x(F_0^2+M)}/\varphi(D)$. Use $\mu\le0.14+o(1)$ and $\sum_{D\le x}1/\varphi(D)\preceq1$.
\end{proof}

\begin{definition}[Conductor split]\label{def:prime_lists_conductor_split}
For $\nu>0.4998$ choose $B'\mid B$ with length in $[\lambda-2U_0/3+38\eta,\lambda-2U_0/3+40\eta]$. Put $r_0:=(B',f)$, $q:=f/r_0$, $s':=t(r_0)$ and take dyadic scales $r_0\asymp R,q\asymp Q,f\asymp F_0$.
\end{definition}

\begin{lemma}[Margins]\label{lem:prime_lists_margins}
Definition~\ref{def:prime_lists_conductor_split} is possible. We have $s'\ge2\nu-1+38\eta$, $5s'+\mu<\nu$ and $3s'+\nu+3U_0+2\mu<0.9998$.
\end{lemma}
\begin{proof}
Since $0\le U_0<0.038$ and $0.0517<\lambda<0.075$, the target lies between zero and $\theta$. Apply Lemma~\ref{lem:prime_lists_individual_divisors}. Intersection loses at most $U_0$ in length, so $s'\ge\lambda-5U_0/3+38\eta$. This is positive since $U_0<\lambda/2+0.0002$ and $\lambda>0.0517$. Use $2\nu-1=\lambda-2U_0$ for the first claim.

For Definition~\ref{def:prime_lists_levels} the maxima of $5(\lambda+42\eta)+h^*$ and $7\theta-3+2h^*$ occur at $j=69$ with $\theta=T_{69}+5\eta$ as upper endpoint. For the other five levels substitute Definition~\ref{def:prime_lists_further_levels}.
We have
\[
 5(\lambda+42\eta)+h^*\le0.4995,
 7\theta-3+2h^*\le0.9995 .
\]
The first step follows from evaluating the two increasing expressions at their maximal endpoints. The first bound gives $5s'+\mu<0.4998$. The second applies since $3s'+\nu+3U_0\le7\theta-3+120\eta$.
\end{proof}

\begin{lemma}[Large conductors]\label{lem:prime_lists_large_conductors}
In Definition~\ref{def:prime_lists_three_smooth_factors} the conductors $f>x^{0.4998}$ cost $\preceq x^{1-16\eta}$ for coherent units.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:pre_cubic} with a new conductor split.

Fix $D$ and the dyadic scales in Definition~\ref{def:prime_lists_conductor_split}. Remove $(n_i,D)=1$ by inclusion and exclusion with $l_i\mid D$.

Set $l:=l_1l_2l_3$. For primitive $\chi$ modulo $f$ write $E_i$ for the sum on multiples of $l_i$.
We have
\[
 E_i=\frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h\ne0}\overline{\chi(h)}\widehat\psi_i(hN_i/(l_i f)).
\]
The first step follows from Poisson summation on multiples of $l_i$ and the Gauss sum of a primitive character.
The Fourier transform uses the phase $\exp(-2\pi\mathrm{i}t u)$. Separate signs with product $\sigma$. Rapid decay permits smooth dyadic pieces at $1\le H_i\ll x^\eta l_i F_0/N_i$, with an arbitrary power saving in the tail. Put $Z:=MH_1H_2H_3$. Then $Z\ll x^{3\eta}F_0^3 l M^2/x$.

Separate $f/F_0$ from the three weights by the fundamental theorem of calculus as in the proof of Song and Yue~\cite[Lemma~4.31]{sy26_158}.

Each transformed weight on its dyadic interval has all fixed derivatives $\preceq1$ even after one derivative in $f/F_0$, by rapid decay. The resulting restriction on $f$ selects a subfamily.

Let $w_*$ be the convolution of the three separated weights on positive indices.
We have
\[
 \mathcal K_f(y):=\frac{\sum_{\chi\bmod f}^{\mathrm{prim}}\tau_f(\chi)^3\overline{\chi(y)}}{f\varphi(f)},
 T_{r_0,q}:=\sum_{h,n}w_*(h)\alpha_D(n)\mathcal K_f(\sigma u_f h/(ln)).
\]
The first step follows from the expansion of the three Gauss sums in the character average.
The fraction requires unit numerator and denominator and contributes zero otherwise. The class $u_f$ is the reduction of the coherent unit. Thus $\sigma u_f/l$ is fixed modulo $r_0$ at fixed $r_0$. This gives the sums of Definition~\ref{def:pre_cubic_reciprocal}. Lemma~\ref{lem:prime_lists_margins} gives $R^4M\le Q$ and $RZ\le Q^2$ once we check the second exponent.
Substituting $Z,R,Q$ and $t(l)\le3U_0$ gives $t(RZ/Q^2)\le3s'+\nu+t(l)+2\mu-1+3\eta+o(1)<0$.
The product of the three Poisson prefactors and the character average leaves $O(x/(\varphi(D)Ml F_0^2))$ before summing $|T_{r_0,q}|$. Let $E$ denote the square of this contribution divided by $(x/\varphi(D))^2$.
We have
\[
 E\preceq\frac{F_0 RQ^2 Z}{M^2l^2 F_0^4}
 \ll\frac{x^{3\eta}F_0^2}{xRl}\ll x^{-35\eta}.
\]
The first step follows from Cauchy--Schwarz over $O(F_0)$ moduli and Lemma~\ref{lem:pre_cubic}.
The second step follows from the bound on $Z$ and $RQ\asymp F_0$.
The last step follows from $s'\ge2\nu-1+38\eta$. Sum over divisors of $D$ and scales at subpower cost, then sum $1/\varphi(D)$ as in Lemma~\ref{lem:prime_lists_small_conductors}.
\end{proof}

\begin{lemma}[Three factors]\label{lem:prime_lists_three_factors}
The convolution of Definition~\ref{def:prime_lists_three_smooth_factors} has $\mathcal E$ for the larger length sums.
\end{lemma}
\begin{proof}
Every nonprincipal character occurs in Lemma~\ref{lem:prime_lists_small_conductors} or Lemma~\ref{lem:prime_lists_large_conductors}. Their power savings absorb the choices and weights in Lemma~\ref{lem:prime_lists_transfer}. This proves the assertion.
\end{proof}

\begin{definition}[Lists]\label{def:prime_lists_factor_measure}
For fixed $\rho\ge0.07$ take squarefree $m$ with prime lengths $u_j=t(p_j)\ge\rho$. Give a prime mass one. At order $n\ge2$ take labelled lengths of sum one with measure $d\nu_\rho:=du_1\cdots du_{n-1}/(n!\prod_j u_j)$. Use symmetric functions, extended by zero outside the lists.
\end{definition}

\begin{definition}[Tests]\label{def:prime_lists_tests}
Use bounded tests given by finitely many affine cuts in the lengths and continuous functions on the closures of the resulting pieces. Require null walls on the composite slices after evaluating constant comparisons. Use the limit at the prime. Write $m(P):=\int P d\nu_\rho$ for the limiting mean.
\end{definition}

\begin{definition}[Five primes]\label{def:prime_lists_five_primes}
In Definition~\ref{def:prime_lists_levels} let $S_j$ denote squarefree products of five primes for which every pair has sum below $a_j$ in lengths $\log_m p$. Set $E_j:=24\mathbf1_{S_j}$, $E_{-1}:=0$, $\epsilon_0:=417\cdot10^{-9}$ and $\epsilon_1:=64081\cdot10^{-9}$.
\end{definition}

\begin{definition}[Merging positions]\label{def:prime_lists_merging_positions}
On $S_0$ let $u_{\mathcal P}$ be the sums of lengths in base $x$ over the blocks of a partition $\mathcal P$ of the five positions. Set $\Phi_P:=\sum_{\mathcal P}(-1)^{5-|\mathcal P|}\prod_{A\in\mathcal P}(|A|-1)! P(u_{\mathcal P})$. At a one-block partition use the length $t(m)$ as a single prime length.
\end{definition}

\begin{lemma}[Local means]\label{lem:prime_lists_local_means}
For pairs in Definition~\ref{def:prime_lists_moduli}, $\mathcal E$ for $g_i P$ at all sites implies $[R,S]_P=m(P)(R,S)_x+o(1)$ for a test of Definition~\ref{def:prime_lists_tests}.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:short_products_unweighted_lists}--\ref{lem:short_products_diagonal} with the moduli of Definition~\ref{def:prime_lists_moduli}. Admissibility gives $c$ and every prime dividing a nonzero shift difference eventually divides $W_0$. The allowed classes are thus units and distinct outside $W_0$. In Definition~\ref{def:prime_lists_forms} the total absolute coefficient at a selected modulus is bounded by a fixed divisor power. Indeed there are at most $3\cdot33$ selections per prime and the unselected constants sum to $O(b_1)$ per coordinate by Lemma~\ref{lem:exterior_harmonic_mass}. The latter cancel the coordinate normalizations. This permits the substitution of unit means by Definition~\ref{def:prime_lists_errors}, since $W_0b_1^{34}$ is bounded by a logarithmic power.

At $p\nmid mW_0$ a uniformly chosen unit gives averages $-1/(p-1)^2$, $1/(p-1)+(p-2)/(p-1)^3$ and $-(p+1)/(p-1)^3$ for single occurrences, coinciding pairs and distinct pairs, respectively. Count the unit hitting each site. For $p\mid m$ only the constant terms remain. Keep the empty state and matching pairs with weight $1/(p-1)$. The sum of absolute local contributions off $mW_0$ is $1+33/(p-1)+O(p^{-2})$. By telescoping and Mertens' theorem the normalized error is $O(\sum_{p>w}p^{-2}+\sum_{p\mid m}1/p)=o(1)$. The remaining roots agree, with the weights of Definition~\ref{def:prime_lists_arrays}. Finally $W_0 b_1/\varphi(W_0)=\log x$. Approximation by boxes in Lemma~\ref{lem:short_products_unweighted_lists} gives the stated mean.
\end{proof}

\begin{definition}[Rough factors]\label{def:prime_lists_rough_factors}
Write $R_\rho(n):=\mathbf1_{p\mid n\Rightarrow p\ge x^\rho}$ and $R_\rho^+:=R_\rho-\mathbf1_{\{1\}}$. Put $C_\rho(p^j):=-1/j$ for $p<x^\rho$ and $j\ge1$, zero otherwise. A free factor is a smooth localization of the constant function one.
\end{definition}

\begin{lemma}[Expansion]\label{lem:prime_lists_expansion}
For $0.07\le\rho\le0.193$, up to four localized rough factors reduce to one free factor each and factors of lengths $\le\rho+o(1)$. Groups of length at least $0.39$ have $S$.
\end{lemma}
\begin{proof}
Use the rough cutoff in Definition~\ref{def:prime_lists_rough_factors}. We use the expansion in Lemma~\ref{lem:transfer_rough_expansion} and Lemmas~\ref{lem:signed_square_localization}--\ref{lem:signed_square_expansion} with other variables allowed to be prime marks of fixed positive length. For localized products use lengths to base the product of their scales. The change from $t$ is $O(1/\log x)$. Work on original moduli and localize before expansion. For a divisor-bounded error on $N$ integers, summing selected divisor powers first and using Cauchy--Schwarz costs $\ll\sqrt{xN}(\log x)^{O(1)}$ in Definition~\ref{def:prime_lists_errors}. Indeed the selected modulus divides $W_0\prod_{j\ne i}(m+h_j-h_i)$, whose fixed divisor moments follow by H\"older. Use the harmonic divisor sum for the means.

Use smooth multiplicative boxes of relative width $\xi:=(\log x)^{-K}$. Repeated primes and nonconstant boundary strips cost $O((x^{1-\rho}+x\xi)(\log x)^{O(1)})$ integers before expansion. For a strip fix all other prime positions of product $v$. The remaining interval contains $O(1+x\xi/v)$ integers with $v\ll x^{1-\rho}$. Freezing $g_i$ costs $O(\xi)$ times a divisor bound. The powers here are independent of $K$ by bounded overlap. A remainder allowed to equal one needs no separate cuts. This proves the reductions for sufficiently large $K$.

Use $R_\rho=\mathbf1*\sum_{l\ge0}C_\rho^{*l}/l!$, where $\mathbf1$ denotes the constant function. The prime power series proves the identity and the exponential with absolute coefficients has coefficients at most one. A label above $x^\rho$ forces a prime power of exponent at least two in $[x^\rho,x^{2\rho}]$ by first crossing. Summing multiples dyadically costs $O(x^{1-\rho/2}(\log x)^2)$ integers.

Separate labels at least $x^{0.02}$. Close a block of smaller labels at the first crossing of $x^{0.02}$. Its length is at most $0.04$, with at most one final block below $0.02$ per factor. For counts $l_i$ in successive blocks take $1/l_i!$ internally and $\prod l_i!/(\sum l_i)!$ outside. Absolute coefficients are bounded by one. There are boundedly many blocks and logarithmically many choices per count. Closed blocks have $S$ by the marked-prime argument of Lemma~\ref{lem:transfer_rough_expansion}. It uses the first prime base above $\exp(\sqrt{\log x})$ and the factorials just specified. Single large labels and prime marks have $S$ by the prime estimate there. Smooth factors of polynomial size have $S$ by progression summation.

Separate the smooth product cutoffs by Fourier series on a fixed larger interval in logarithmic coordinates. Two integrations by parts give an arbitrarily small logarithmic error at a sufficiently large logarithmic frequency cutoff. The resulting twists preserve $S$ by partial summation. The final blocks have combined length at most $0.08+o(1)$. Every group in the assertion therefore has a polynomial-sized factor with $S$. Fix the coprime remaining variables and apply Lemma~\ref{lem:pre_convolution}.
\end{proof}

\begin{lemma}[Few rough factors]\label{lem:prime_lists_few_rough_factors}
At $T_0$ a product of at most four nonempty factors $R_{0.19}^+$ with affine cuts on their lengths and weight $g_i$ has $\mathcal E$.
\end{lemma}
\begin{proof}
For length sum at most $0.4999$ expand into the finitely many underlying prime lists and apply Lemma~\ref{lem:short_products_sharp_cuts}, discarding repeated primes as in Lemma~\ref{lem:prime_lists_expansion}. For larger sums apply Lemma~\ref{lem:prime_lists_expansion}. We give the size argument of Theorem~\ref{thm:short_products_higher_cutoff} since here the factors outside the smooth ones can reach $0.19$.

Write $a=a_0$, $b=1-2a$. A subsum in $[a,1-a]$ gives Lemma~\ref{lem:prime_lists_two_factors} on the shorter group. A term of length at least $0.342$ is smooth and suffices by the scale test of Lemma~\ref{lem:prime_lists_one_smooth_factor} since $2(T_0+5\eta)-0.75+30\eta<0.342$. Otherwise take a largest subsum $v<a$. Every term outside it exceeds $1-a-v>b$. Every individual term is at most $v$, so $v>(1-a)/2$. There are two or three outside terms since $1-v<(1+a)/2<4b$.

With two, each exceeds $1-a-0.342$. Add terms of $v$ to one until crossing $a$. The crossing term exceeds $b$ since it jumps past $1-a$. It forms a pair above $a$ with either outside term. Thus all three pair sums exceed $1-a$. The three terms are smooth and their residual length is at most $1-3(1-a)/2=h_0^*$. Apply Lemma~\ref{lem:prime_lists_three_factors}.

With three outside terms every pair is below $a$, since a pair above $1-a$ together with a third above $b$ exceeds $(1+a)/2$. Hence each is below $a-b$. Add terms of $v$ to one until crossing $a$, possible since $v+b>a$. The crossing term exceeds $b$ and forms pairs below $1-a$ with all three, since $0.342+a-b<1-a$. Those pairs are below $a$, so the fourth term is also below $a-b$. Start now with two outside terms and add unused terms of $v$. The available total exceeds $1-a$ by the complementary pair. This forces a fifth term above $b$. All five would be smooth, impossible with four free factors. This exhausts the cases.
\end{proof}

\begin{theorem}[Five-prime remainder]\label{thm:prime_lists_five_prime_remainder}
For Definition~\ref{def:prime_lists_tests} at $T_0$ set $P^\circ:=P-\mathbf1_{S_0}\Phi_P$. Then $[R,S]_{P^\circ}=(R,S)_x\int P^\circ d\nu_{0.07}+o(1)$.
\end{theorem}
\begin{proof}
Use zero extension to the common cutoff $0.07$. Start with box indicators. The part with an original prime length below $0.19$ has $\mathcal E$ by the localization of Lemma~\ref{lem:short_products_sharp_cuts} and Theorem~\ref{thm:short_products_higher_cutoff}. Indeed the identity for each prime there produces factors whose lengths sum to its original length up to $o(1)$. In an exceptional product the five smooth lengths all exceed $0.19296$ and the rest sum to less than $11/1875$ by Lemma~\ref{lem:short_products_residual_length}. A position between $0.07$ and $0.19$ can contain none of the five and cannot fit in the rest. The required larger support is Definition~\ref{def:short_products_larger_family} by the tail check in Lemma~\ref{lem:prime_lists_two_factors}.

On squarefree integers write $\pi_*$ for the indicator of primes at least $x^{0.19}$.
We have
\[
 \pi_*=\sum_{j\ge1}\frac{(-1)^{j-1}}j (R_{0.19}^+)^{*j}.
\]
The first step follows from the convolution logarithm of the rough indicator on squarefree integers.
This is the convolution logarithm of the Euler product for $R_{0.19}$, supported on prime powers. Use this identity separately in each position of the ordered prime sum divided by the factorial of its order. Impose the original comparisons on the products in those positions. Terms with at most four new factors are covered by Lemma~\ref{lem:prime_lists_few_rough_factors}. Dropping squarefreeness there costs only repeated large primes. Six factors are impossible. With five factors each must be a prime since six primes have product at least $x^{1.14}$. Each partition into original positions contributes the coefficient of Definition~\ref{def:prime_lists_merging_positions}. Indeed the ordering of the blocks cancels the original factorial and $j!$ orderings in a block give $(-1)^{j-1}(j-1)!$.

Every five-prime list outside $S_0$ has a pair of length at least $a_0$ in base $m$ and at most $1-3(0.19)+o(1)$. Localize these prime variables, selecting the first witnessing pair in a fixed ordering. Lemma~\ref{lem:prime_lists_two_factors} applies to the pair by the prime cancellation in Lemma~\ref{lem:prime_lists_expansion}. Small moduli use Lemma~\ref{lem:short_products_sharp_cuts}. All five-prime lists in $S_0$ are present since each length exceeds $1-2a_0>0.19$. This proves $\mathcal E$ for $g_iP^\circ$ for boxes, hence the result by Lemma~\ref{lem:prime_lists_local_means}.

Approximate each continuous piece uniformly by step functions on boxes retaining its cuts, including one-sided values at walls. A nonconstant subset of a partition pulls a null affine wall back to a null wall on the five-prime slice. At one block use the prime convention. The error in the merged test is at most $5!$ times the original uniform error by counting permutations by their cycles. The rough square bounds of Lemma~\ref{lem:short_products_a_bound_for_the_longer_sum} and Cauchy--Schwarz bound the errors in both forms uniformly. Take the limit in $x$ and then let the approximation error tend to zero.
\end{proof}

\begin{lemma}[Positive bound]\label{lem:prime_lists_positive_bound}
For every inner $R$, $0\le[R,R]_{E_0}\le(\epsilon_0+\epsilon_1)\|R\|_x^2+o(1)$. Also $m(E_0)\le\epsilon_0$.
\end{lemma}
\begin{proof}
An inner root is outer by Definitions~\ref{def:prime_lists_inner_roots} and~\ref{def:prime_lists_outer_roots}, and $6378d<T_0$. Theorem~\ref{thm:prime_lists_five_prime_remainder} for $\pi$ gives the average of $\pi-E_0$ since a single block has weight $24$. On $S_0$ all prime lengths exceed $0.19296$ in base $m$. Therefore $E_0$ agrees with the five-prime weight in Lemma~\ref{lem:signed_square_pointwise_identities}. By Lemmas~\ref{lem:signed_square_mass_bounds} and~\ref{lem:signed_square_signed_averages} the upper weight $\pi+(12/5)\chi_4$ has mean at most $1+\epsilon_1$ on the inner square, where $\chi_4$ is the nonnegative four-prime indicator of Definition~\ref{def:signed_square_signs}, and $m(E_0)\le\epsilon_0$. Subtract the lower identity from the upper estimate and discard the four-prime contribution.
\end{proof}

\begin{definition}[Mass bounds]\label{def:prime_lists_mass_bounds}
Set $\delta_j:=a_j-0.4$, $J:=10^{20}$ and $m_0:=\epsilon_0$. For $1\le j\le69$ let $m_j$ be $625(\delta_j^4-\delta_{j-1}^4)/(720b_j(a_j/2)^4)$ rounded up in units $J^{-1}$.
\end{definition}

\begin{lemma}[Successive differences]\label{lem:prime_lists_successive_differences}
On inner pairs, $[R,S]_{E_j-E_{j-1}}=m(E_j-E_{j-1})(R,S)_x+o(1)$ and $0\le m(E_j-E_{j-1})\le m_j$ for $1\le j\le69$.
\end{lemma}
\begin{proof}
The sets increase. Any list in their difference has some pair of length at least $a_0$. All five lengths exceed $b_j$ by taking out two pairs. Thus the one possible merged list of order five on $S_0$ contributes zero and every shorter list also contributes zero. Apply Theorem~\ref{thm:prime_lists_five_prime_remainder}.

For the mass take the largest two coordinates $y\ge z$ on the labelled unit slice. Write $v:=a_j-y-z$, $t':=y-z$ and $u_i:=z-v_i$ for the other three coordinates $v_i$. All these variables are nonnegative.
We have
\[
 5v+3t'+2\sum_{i=1}^3 u_i=5\delta_j,
 \operatorname{vol}(S_j)=\frac{20(5\delta_j)^4}{2\cdot4!\cdot5\cdot3\cdot2^2}.
\]
The first step follows from the unit sum of the lengths. The volume uses the determinant $1/2$ in $v,t',u_1,u_2$ and the 20 choices of the ordered largest two positions. Conversely the simplex gives positive coordinates since the sum of any four is at most $2a_j$. Subtract the corresponding volume for $j-1$. Concavity of the logarithm reduces the minimum product to the vertices. Their products are $5^{-5}$, $(4a_j-1)(1-a_j)^4/3^5$ and $b_j(a_j/2)^4$. The last is least by substituting the 69 rational cutoffs. Multiply the volume difference by $24/5!$ and divide by this lower product as in Lemma~\ref{lem:signed_square_mass_bounds}.
\end{proof}

\begin{definition}[Retained lists]\label{def:prime_lists_retained_lists}
At a level in Definition~\ref{def:prime_lists_levels} use lengths $\log_m p$ and prime cutoff $x^b$. Call a subset low at sum below $a$, high at sum above $1-a$. Retain squarefree lists in which every subset is low or high. All counts vanish off these lists.
\end{definition}

\begin{definition}[Counts]\label{def:prime_lists_counts}
For Definition~\ref{def:prime_lists_levels} let $H$ sum $(-1)^{|I|}$ over low subsets, including the empty set. Let $P_3$ count unordered partitions into three nonempty low blocks, and $K$ count high triples all of whose pairs are low.
\end{definition}

\begin{lemma}[Identity]\label{lem:prime_lists_five_prime_identity}
In Definition~\ref{def:prime_lists_levels}, $H+2P_3-6K=\pi-E_j$ on the sample for large $x$.
\end{lemma}
\begin{proof}
Apply the counts of Definition~\ref{def:prime_lists_counts} to the lists of Definition~\ref{def:prime_lists_retained_lists}. Since $a\le0.426078<3/7$, we have $3b>a$. Every triple on a retained list is high, so six positions would give two disjoint high triples. A high singleton leaves all subsets of its complement low, giving zero by cancellation unless the singleton is the whole list, in which case the value is one.

With only low singletons there are three, four or five. For three, all pairs are high. For four, the three high edges from complementary pairs meet pairwise. A triangle would leave the fourth length below $(3a-1)/2<b$, impossible. Thus they form a star and the three other vertices give the single triple counted by $K$. For five, all pairs are low. Conversely the condition in Definition~\ref{def:prime_lists_five_primes} forces each length above $b$, so every such list occurs. In the three cases the counts $(H,P_3,K)$ are $(-2,1,0)$, $(0,3,1)$ and $(6,15,10)$. The last partition count chooses a singleton and pairs the four remaining positions. Substitution proves the identity.
\end{proof}

\begin{lemma}[Mixed replacement]\label{lem:prime_lists_mixed_replacement}
For disjoint mixed arrays at a level of Definition~\ref{def:prime_lists_levels}, $[R,S]_\pi=[R,S]_{E_j}+o(1)$.
\end{lemma}
\begin{proof}
At $T_0$ use Theorem~\ref{thm:prime_lists_five_prime_remainder} on $\pi$. Elsewhere take $g_i(\pi-E_j)$. In applying Lemma~\ref{lem:prime_lists_two_factors}, a shorter scale within a constant factor of $\sqrt x$ can be taken equal to $\sqrt x$ by adjusting its support constants. At length sums at most $0.4999$ use Lemma~\ref{lem:short_products_sharp_cuts}. For larger sums use Lemma~\ref{lem:prime_lists_five_prime_identity}. Remove the no-intermediate-subset requirement from each count. On the subtracted lists localize the prime positions and use the first witnessing subset. Both groups have length at least $a-o(1)$ and satisfy $S$ by the prime argument of Lemma~\ref{lem:prime_lists_expansion}. Apply Lemma~\ref{lem:prime_lists_two_factors}. The strip and repeated-prime errors are those of Lemma~\ref{lem:prime_lists_expansion}.

For the unrestricted subset and triple counts mark the selected primes in order with the reciprocal factorial and leave one factor $R_b$. In $K$ put aside the smallest mark, of length at most $a/2+o(1)$. Starting with the remaining marks, adjoin successively the small factors from Lemma~\ref{lem:prime_lists_expansion}. At the first crossing of $a$ the total is at most $a+b+o(1)=1-a+o(1)$. Apply Lemma~\ref{lem:prime_lists_two_factors} on the shorter side. Without a crossing the free length is at least $1-a-z-o(1)$, so Lemma~\ref{lem:prime_lists_one_smooth_factor} applies.

For partitions use three ordered nonempty factors $R_b^+$ with multiplier $1/6$. These counts are exact on squarefree integers. Expand by Lemma~\ref{lem:prime_lists_expansion}. If a pair of free factors lies in $[a,1-a]$ use Lemma~\ref{lem:prime_lists_two_factors}. If a pair is below $a$, adjoin the small factors of those two blocks. Their full sum is at least $1-a-o(1)$ by the remaining low block, so first crossing suffices.

Otherwise the free lengths $v_i$ have all pair sums at least $1-a-o(1)$. Each is at most $a+o(1)$. For Definition~\ref{def:prime_lists_levels} add the three inequalities to bound the residual by $(3a-1)/2+o(1)$. Apply Lemma~\ref{lem:prime_lists_three_factors}. This gives $\mathcal E$ for the difference. Its main term in Lemma~\ref{lem:prime_lists_local_means} vanishes by disjointness.
\end{proof}

\begin{definition}[Outer weight]\label{def:prime_lists_outer_weight}
Write $B_y^\circ(m):=(\sum_s\prod_{p\mid s}\lambda_p(m))^2/(y b_1^2)$ over squarefree $s\le x^y$ coprime to $W_0$, $0<y\le0.276$. Use $B(m):=\sum_{v\mid m}c_v B_y^\circ(m/v)$ for $0\le c_v\preceq1$ on squarefree $v\le x^{0.6034-2y}$ with boundedly many primes, all above $x^y$, and $\sum c_v/v=O(1)$.
\end{definition}

\begin{lemma}[Outer mean]\label{lem:prime_lists_outer_mean}
For $Y$ on outer intervals of index $\ge3191$, $[Y,Y]_B=\|Y\|_x^2\sum_v c_v/v+o(1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:prime_lists_outer_roots} the roots meet Definition~\ref{def:exterior_outer_support}. We extend the support exponent in Theorem~\ref{thm:exterior_outer_average}. The proof of Lemma~\ref{lem:exterior_divisor_coefficients} gives a divisor expansion up to $x^{0.6034}$ with subpower coefficients. Indeed each marked divisor is coprime to both square divisors, each prime in their least common multiple has three choices, and the constant factors sum to $O(b_1)$ before normalization. At a divisor scale $M\le x^{0.6034}$ the complementary smooth scale is $x/M\ge x^{0.3966}$. Separate $g_i$ by integration in the first argument as in Lemma~\ref{lem:exterior_coherent_units}, or by smooth dyadic partitions and Fourier expansion of the product cutoff.

Use the enlarged moduli in $[x^{0.573210}/2,x^{0.573210}]$ from Lemmas~\ref{lem:exterior_placement}--\ref{lem:exterior_removing_the_added_primes}. The divisor interval argument in Lemma~\ref{lem:prime_lists_individual_divisors} applies with thickness $2\eta$. Above $0.049$ the tail plus the current length is at most $0.4+0.14825$. Below $0.049$ and above $2\eta$ it is at most $\max(0.5732-2y,0.2+0.2866+0.049)$ by Definition~\ref{def:exterior_outer_support}. A divisor therefore has length between $\lambda+12\eta$ and $\lambda+18\eta$. Use Lemma~\ref{lem:pre_smooth} with parameter $6\eta$, since $2\theta-0.75+30\eta\le0.39645$. The power saving survives the transfer of Lemma~\ref{lem:exterior_removing_the_added_primes}. The smooth weights can equally be separated by the fundamental theorem of calculus on a compact dyadic interval, keeping every rescaled derivative bounded.

Apply Lemma~\ref{lem:exterior_transfer_to_local_averages} and Theorem~\ref{thm:exterior_outer_average} to the independent residue mean. The only other size error in that proof costs $\preceq x^{0.6034-1}$ after normalization by inclusion and exclusion at each divisor and summation of $\tau(q_0)^D/\varphi(q_0)$. Conditioned on $v\mid m$, the square on the cofactor equals the original square because every prime of $v$ exceeds $x^y$. The matched terms give $\|Y\|_x^2$ times the harmonic mass, with the remaining normalized errors $o(1)$ as in Lemma~\ref{lem:prime_lists_local_means}.
\end{proof}

\begin{definition}[Bins]\label{def:prime_lists_bins}
For $0\le j\le69$ write $\delta=\delta_j$ and $L=18$. For a prime in $S_j$ use the bin $\lfloor L(\log_m p-0.2)/\delta\rfloor$. For $-36\le i\le h\le23$ let $w_{ih}$ be the nonnegative entries Q of Table~\ref{tab:values_cover} in units of $10^{-9}$, zero if omitted.
\end{definition}

\begin{lemma}[Cover]\label{lem:prime_lists_cover}
On $S_j$ the ten unordered pairs of positions have total weight at least $24$ in Definition~\ref{def:prime_lists_bins}.
\end{lemma}
\begin{proof}
Each length exceeds $1-2a_j$ by complementation. Adding the four pair inequalities through a position gives length below $(4a_j-1)/3$. Thus the normalized displacements from $0.2$ lie in $(-2,4/3)$ and sum to zero. Their five bins sum to an integer between $-4$ and zero. The two largest bins sum to at most $17$.

For the finite check choose $-36\le i_1\le\cdots\le i_4\le23$ and put $t'=\sum_{a=1}^4 i_a$. Enumerate the fifth from $\max(i_4,-4-t')$ through $\min(23,-t',17-i_4)$. This gives $27674$ lists. The minimum of $\sum_{a<b}10^9w_{i_ai_b}$ is $24000000001$ by integer addition over the 322 nonzero entries of the array of covering coefficients. Each possible sorted list occurs, proving the bound.
\end{proof}

\begin{definition}[Pair contributions]\label{def:prime_lists_pair_contributions}
Put $u_i:=0.2+i\delta/L$ and $y_{ih}:=\min(0.139,(0.6033-u_i-u_h-2\delta/L)/2)$. Define $p_j$ by rounding up in units $J^{-1}$ the sum over $i\le h$ of $w_{ih}\delta^2/((1+\mathbf1_{i=h})L^2u_i u_h y_{ih})$.
\end{definition}

\begin{lemma}[Outer bound]\label{lem:prime_lists_outer_bound}
For $Y$ as in Lemma~\ref{lem:prime_lists_outer_mean} we have $[Y,Y]_{E_j}\le p_j\|Y\|_x^2+o(1)$ for $0\le j\le69$.
\end{lemma}
\begin{proof}
For each $i,h$ take the unordered products of distinct primes in the respective intervals $[u_i,u_{i+1}]$ and $[u_h,u_{h+1}]$ of base $x$ lengths, enlarged at both ends by $3/\log x$. A pair of base $m$ bins is then included. Both primes exceed $x^{y_{ih}}$ since $1-2a_j>0.139$. Their combined upper length plus $2y_{ih}$ is at most $0.6033+6/\log x<0.6034$ for large $x$.

Use these products as the marked divisors of Definition~\ref{def:prime_lists_outer_weight}, with multiplier $w_{ih}/y_{ih}$. On $S_j$ all remaining primes exceed $x^{y_{ih}}$. The square on the cofactor is $y_{ih}+o(1)$ uniformly by Lemma~\ref{lem:exterior_harmonic_mass}. Lemma~\ref{lem:prime_lists_cover} supplies the majorization up to a factor $1+o(1)$, all terms being nonnegative. By Mertens' theorem the harmonic sum on a bin is $\log(1+\delta/(L u_i))+o(1)\le\delta/(L u_i)+o(1)$. For equal bins divide the ordered bound by two. Apply Lemma~\ref{lem:prime_lists_outer_mean} and sum to obtain Definition~\ref{def:prime_lists_pair_contributions}.
\end{proof}

\begin{definition}[Nested sums]\label{def:prime_lists_nested_sums}
Let $U_j$, $0\le j\le69$, be inner arrays on disjoint intervals with mixed pairs against $Y$ through level $T_j$. Set $V_l^*:=\sum_{j\ge l}U_j$. Write $R^+$ for an inner array restricted to intervals $3180$ through $3189$.
\end{definition}

\begin{definition}[First coefficients]\label{def:prime_lists_first_coefficients}
Use $H_0\ge\cdots\ge H_{69}>0$, $H_{70}:=0$. Put $p_{-1}:=0$, $P_j:=\sum_{l=0}^j m_l/H_l$, $P^+:=\epsilon_1/H_0$ and $\alpha:=\sum_{j=0}^{69}(p_j-p_{j-1})H_j$.
\end{definition}

\begin{lemma}[First square]\label{lem:prime_lists_first_square}
For Definition~\ref{def:prime_lists_nested_sums} and $Y$ as in Lemma~\ref{lem:prime_lists_outer_mean}, $2[V_0^*,Y]_\pi\ge-\alpha\|Y\|_x^2-\sum_j P_j\|U_j\|_x^2-P^+\|(V_0^*)^+\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:prime_lists_mixed_replacement} and summation over the nested sets give $\sum_{l=0}^{69}[V_l^*,Y]_{E_l-E_{l-1}}$ for the mixed form up to $o(1)$. On each nonnegative difference use $2uv\ge-H_l v^2-u^2/H_l$. Summing the outer terms gives coefficients $H_j-H_{j+1}\ge0$ on $E_j$. Lemma~\ref{lem:prime_lists_outer_bound} and summation by parts give $\alpha$.

For $l\ge1$ apply Lemma~\ref{lem:prime_lists_successive_differences}. For $l=0$ any term involving an index at most $3179$ has index sum at most $6368$. By Theorem~\ref{thm:short_products_average} its mean is exactly the diagonal term up to $o(1)$ since $6368d<0.52498$. On the remaining square use Lemma~\ref{lem:prime_lists_positive_bound}. Thus the bound for $l=0$ is $m_0\|V_0^*\|_x^2+\epsilon_1\|(V_0^*)^+\|_x^2+o(1)$. Disjointness gives $\|V_l^*\|_x^2=\sum_{j\ge l}\|U_j\|_x^2$, proving the coefficients of Definition~\ref{def:prime_lists_first_coefficients}.
\end{proof}

\begin{definition}[Positive squares]\label{def:prime_lists_positive_squares}
Take $B_v$, the bin lists $P_v$, the cutoffs $y_v$ and the shares $s_v$ of Definitions~\ref{def:exterior_auxiliary_square}--\ref{def:exterior_positive_weights} and~\ref{def:exterior_the_339_weights}--\ref{def:exterior_shares_and_centers}. Set $B':=\sum_{v=0}^{338}s_v B_v$, $\kappa:=0.99944584064$. For their values $b_v'$ at sample primes put $p_x:=\sum_v s_v b_v'$ and $r_x:=\sum_v s_v(b_v')^2$.
\end{definition}

\begin{definition}[Prefix]\label{def:prime_lists_prefix}
Let $U,V$ be inner and outer arrays, respectively. Fix $3191\le k\le3477$. Let $Y$ be any outer array on intervals $3191$ through $k$. For each $l\le3189$ use $s'=k+l$. Leave out $s'\le6064$. Assign $6065\le s'\le6379$ to $U_0$ and $6380\le s'\le6448$ to $U_{s'-6379}$.
\end{definition}

\begin{definition}[Profiles]\label{def:prime_lists_profiles}
For $U,V$ take the erased arrays of Definitions~\ref{def:signed_square_coordinate_functions}--\ref{def:signed_square_erasure} with the second array retained through interval $3477$. Use masks allowed there and require the mixed support of Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_outer_roots}.
\end{definition}

\subsection{The mixed terms at each prefix}\label{sec:prefix_terms}

\begin{definition}[Shifts and averages]\label{def:prefix_shifts_and_averages}
Fix an admissible set of distinct shifts $h_1,\ldots,h_{34}$. Use Definitions~\ref{def:prime_lists_shifts}--\ref{def:prime_lists_errors} for the roots, arrays, averages, discrepancy $\mathcal E$ and forms. In particular $d:=0.2866/3477$, $\eta:=10^{-6}$, $t(v):=\log_x v$, $m:=n+h_i$ at site $i$ and $\pi:=\mathbf1_{\mathbb P}$.
\end{definition}

\begin{definition}[Prefixes]\label{def:prefix_inner_outer_intervals}
Use an inner array $U$ and an outer array $V$. For $3191\le k\le3477$ take $Y$ supported on outer intervals $3191$ through $k$. For $1\le l\le3189$ write $U(l)$ for interval $l$ and $s:=k+l$. Put $R^+:=\sum_{l=3180}^{3189}R(l)$ for an inner array $R$.
\end{definition}

\begin{definition}[Cutoffs]\label{def:prefix_cutoffs}
For $171\le c\le186$ take $200z$ in order from $51$, $51$, $50$, $49$, $48$, $48$, $47$, $46$, $45$, $45$, $44$, $43$, $42$, $42$, $41$, $40$. Take $200r$ from $56$, $55$, $53$, $52$, $50$, $49$, $48$, $46$, $45$, $43$, $42$, $40$, $38$, $35$, $33$, $31$ in the same order.
\end{definition}

\begin{definition}[Levels]\label{def:prefix_levels}
For each integer $171\le c\le186$ put $a:=c/400$, $b:=1-2a$ and $T:=(a+1.7)/4-30\eta$. Set $s_c:=\lfloor T/d\rfloor$ and $s_{170}:=6448$. Use $z,r$ from Definition~\ref{def:prefix_cutoffs}. Put $L:=1-a-z$ and $h^*:=r-b$.
\end{definition}

\begin{lemma}[Available estimates]\label{lem:prefix_factor_estimates}
At each level of Definition~\ref{def:prefix_levels}, Lemmas~\ref{lem:prime_lists_two_factors}, \ref{lem:prime_lists_one_smooth_factor} and~\ref{lem:prime_lists_three_factors} apply with $a,L,h^*$, respectively.
\end{lemma}
\begin{proof}
For each $c$ check $s_cd\le T<(s_c+1)d$ by multiplying through by $3477$. This gives $0.2866s_c\le3477T<0.2866(s_c+1)$.
We have
\[
 \begin{array}{c|rr|r|c|rr|r}
 c&200z&200r&s_c&c&200z&200r&s_c\\ \hline
171&51&56&6452&179&45&45&6512\\
172&51&55&6459&180&45&43&6520\\
173&50&53&6467&181&44&42&6528\\
174&49&52&6475&182&43&40&6535\\
175&48&50&6482&183&42&38&6543\\
176&48&49&6490&184&42&35&6550\\
177&47&48&6497&185&41&33&6558\\
178&46&46&6505&186&40&31&6566
\end{array}
\]
The first step follows from integer division in Definition~\ref{def:prefix_levels} with the cutoffs in Definition~\ref{def:prefix_cutoffs}.
We check the size conditions since $T$ and the cutoffs change. Take mixed pairs of total root length at most $T$. Below $0.4999$ and at that endpoint use Lemma~\ref{lem:short_products_sharp_cuts} for localized prime lists. On the larger range use the enlargement and transfer of Definition~\ref{def:prime_lists_enlargement} and Lemma~\ref{lem:prime_lists_transfer}. This fixes the residue lists before the expansion. Every prime dividing a nonzero difference of shifts eventually divides $W_0$. At the remaining primes the shift differences used as residues are units. Admissibility supplies the class at $W_0$.

The tail alternatives of Lemma~\ref{lem:prime_lists_tails} hold since $T\ge0.525858$. For the four capacities of Definition~\ref{def:prime_lists_capacities} the first three still place the primes of length at least $0.049$ by Lemma~\ref{lem:prime_lists_large_primes}, since $a-\eta>0.426$. The proof there for four or more primes uses only $d_2>0.1$, $d_2+d_3=0.199971$ and the two parent bounds. The smaller primes fit by Lemma~\ref{lem:prime_lists_placement}. The total of the first three capacities remains $0.499991$.

In Lemma~\ref{lem:prime_lists_two_factors} the lower bound for the shorter exponent $\gamma$ is $a-\eta=4T-1.7+119\eta$. Thus the five upper bounds there apply. To check them directly, put $\lambda=2\theta-1$, $h=\lambda+e$ and $k'=1-\gamma+h+v-u$ as in that proof. Substitute the endpoints of the five intervals $[10,14]\eta, [0.300018,0.300020], [18,30]\eta, [a-\eta,1/2], T+[4,5]\eta$ for $e,u,v-\lambda,\gamma,\theta$, respectively. The $16\cdot32$ substitutions give bounds $-25$, $-4$, $-41$, $-200185$, $-347$ in units of $\eta$ for $h+v+u-\gamma, h-v, u+2h-\gamma, k'+4h-2\gamma, 3k'+4h-2\gamma-2u$.
The expressions are affine. This verifies the hypotheses of Lemma~\ref{lem:pre_bilinear}.

For the smooth factors write $\theta_0:=T+5\eta$.
We have
\[
 \begin{aligned}
 L&\ge2\theta_0-0.75+31\eta,& 0<h^*&\le0.14,\\
 5(2\theta_0-1+42\eta)+h^*&\le0.4995,&
 7\theta_0-3+2h^*&\le0.9995 .
\end{aligned}
\]
The first step follows from substituting the sixteen pairs in Definition~\ref{def:prefix_cutoffs}.
The first inequality gives the one-factor estimate of Lemma~\ref{lem:pre_smooth} with parameter $6\eta$ by Lemma~\ref{lem:prime_lists_individual_divisors}. The other three inequalities give the small-conductor bound and the two scale tests for Lemma~\ref{lem:pre_cubic} exactly as in Lemmas~\ref{lem:prime_lists_small_conductors}--\ref{lem:prime_lists_large_conductors}. Here $0.0517<2\theta-1<0.083$ and $0\le\theta-\nu<0.042$ on the large conductors of length $\nu>0.4998$. In Definition~\ref{def:prime_lists_conductor_split} the target $2\theta-1-2(\theta-\nu)/3+40\eta$ still lies strictly between zero and $\theta$. The lower bound after intersecting the divisor with the conductor is unchanged. The smooth estimates use the Dirichlet zero-free theorem as in Lemmas~\ref{lem:prime_lists_character_sums}--\ref{lem:prime_lists_three_factors}.
\end{proof}

\begin{definition}[Lists]\label{def:prefix_lists}
Retain squarefree $m$ with prime lengths $u_i:=t(p_i)\ge b$ such that each subset of positions has sum below $a$ or above $1-a$. Call these subsets low or high, respectively. Write $q_i:=\lfloor200u_i\rfloor$. All counts below vanish off the retained lists.
\end{definition}

\begin{definition}[Subsets]\label{def:prefix_subsets}
Count once each low subset $I$ and each high $I$ that becomes low on deleting some position of length below $z$. For $|I|\le3$ its key is $0$ followed by its sorted bins $q_i$. For $|I|>3$ its key is $(2,|I|)$. Include the empty set.
\end{definition}

\begin{definition}[Partitions]\label{def:prefix_partitions}
In each unordered partition into three nonempty low blocks distinguish in turn each singleton of length $u_i<r$. Its key is $(1,q_i)$. Use $F:=\pi$ minus the sum of the coefficients of all keys of Definitions~\ref{def:prefix_subsets} and~\ref{def:prefix_partitions}, with multiplicities.
\end{definition}

\begin{lemma}[Composite blocks]\label{lem:prefix_composite_blocks}
With $g_i$ and any fixed weight on its sum bin, a distinguished two-prime block of sum below $r$ in Definition~\ref{def:prefix_partitions} gives $\mathcal E$ at $T$.
\end{lemma}
\begin{proof}
Work on the lists in Definition~\ref{def:prefix_lists}. Use the localization of Lemmas~\ref{lem:prime_lists_expansion} and~\ref{lem:prime_lists_mixed_replacement}. The part with an intermediate subset is treated before expansion, using Lemma~\ref{lem:prefix_factor_estimates} on the first witnessing subset and its complement. On the unrestricted count take two ordered prime marks with multiplier $1/2$ and two nonempty rough factors with multiplier $1/2$. Keep the cuts on the block sums. Expand the two rough factors by Lemma~\ref{lem:prime_lists_expansion}. Each has one smooth factor. All its other pieces have length at most $b+o(1)$. The two marked lengths $p,q$ satisfy $p,q\le r-b+o(1)$.

Let $v,w$ be the smooth lengths. A length at least $L-o(1)$ suffices by Lemma~\ref{lem:prefix_factor_estimates}. Consider the remaining case.
We have
\[
 v+p,\ w+q\le L+r-b+o(1)<1-a .
\]
The first step follows from the no-crossing bounds.
The last step follows from $r-b<z$ in Lemma~\ref{lem:prefix_factor_estimates} and $L=1-a-z$.
If either sum is at least $a$ up to the localization error, both sides of that split have length at least $a-o(1)$. If both are low, start with $v+p$ and adjoin all remaining small pieces in order. The available total is $1-w-q+o(1)>1-a-o(1)$. At the first crossing the sum is at most $a+b+o(1)=1-a+o(1)$. In either split the shorter group has property $S$ by Lemma~\ref{lem:prime_lists_expansion}, since its length exceeds $0.39$. Use Lemma~\ref{lem:prefix_factor_estimates}. The errors at repeated primes and cut boundaries are absorbed by the localization estimate there.
\end{proof}

\begin{lemma}[Mixed replacement]\label{lem:prefix_mixed_replacement}
With fixed coefficients in Definition~\ref{def:prefix_partitions} and disjoint mixed arrays $R,Y$ through $T$, we have $[R,Y]_\pi=[R,Y]_F+o(1)$.
\end{lemma}
\begin{proof}
For the subsets of Definition~\ref{def:prefix_subsets}, order the marked positions and divide by their factorial. If the subset is high, put aside one mark of length below $z$ leaving a low subset, making the choice deterministically. Expand the remaining rough cofactor by Lemma~\ref{lem:prime_lists_expansion}. A first crossing of $a$ starting with the low subset gives Lemma~\ref{lem:prefix_factor_estimates}, since the added pieces have length at most $b+o(1)$. If there is no crossing, the smooth cofactor has length at least $1-a-z-o(1)$. Lemma~\ref{lem:prefix_factor_estimates} again applies.

For the partitions first allow any distinguished block of sum below $r$. Use three nonempty rough factors, with the first distinguished and multiplier $1/2$. Since $r<3b$ by the array in Lemma~\ref{lem:prefix_factor_estimates}, Lemma~\ref{lem:prefix_composite_blocks} removes every additional term. The difference counts precisely the distinguished singletons of Definition~\ref{def:prefix_partitions}.

After expansion write $v_1,v_2,v_3$ for the smooth lengths. A pair in $[a,1-a]$ suffices. For a low pair adjoin its own two blocks' pieces until the first crossing, possible since the third block is low. Otherwise all pairs are high, up to the localization error.
We have
\[
 1-v_1-v_2-v_3\le v_1+2a-1+o(1)\le h^*+o(1).
\]
The first step follows from the two pair sums.
The last step follows from $v_1\le r+o(1)$. Apply the three-factor estimate in Lemma~\ref{lem:prefix_factor_estimates}.

In both counts remove the intermediate subsets as in Lemma~\ref{lem:prefix_composite_blocks}. For length sums at most $0.4999$ use the prime lists directly. This proves $\mathcal E$ for $g_i(\pi-F)$ at each site. The main term of Lemma~\ref{lem:prime_lists_local_means} vanishes since $(R,Y)_x=0$.
\end{proof}

\begin{definition}[Rows]\label{def:prefix_rows}
Use $K_j$ equal to $3331$, $3364$, $3402$, $3438$, $3477$ and $Y_j$ equal to $3250$, $3200$, $3140$, $3080$, $3015$ in order. For $k$ of Definition~\ref{def:prefix_inner_outer_intervals} take the least $j$ with $k\le K_j$. Use the coefficients of Section~\ref{sec:values_subset_partition_coefficients} for $(c,j)$ in Definition~\ref{def:prefix_partitions} to obtain $F_{cj}$. Unlisted keys have coefficient zero.
\end{definition}

\begin{definition}[Base weight]\label{def:prefix_base_weight}
Take $B'$ of Definition~\ref{def:prime_lists_positive_squares} and write $\kappa:=0.99944584064$. Let $b_v'$ be the value of $B_v$ at a prime on the sample. Put $p_x:=\sum_v s_v b_v'$ and $r_x:=\sum_v s_v(b_v')^2$. Denote their limits by $p_*,r_*$.
\end{definition}

\begin{definition}[Additional marks]\label{def:prefix_additional_marks}
For row $j$ and a nonempty sorted bin list $P$ in Table~\ref{tab:values_shares} set
$y_P:=10^{-4}\min(50\min P-1,Y_j-25\sum_{a\in P}(a+1))$.
Put $u(P):=\prod_{a\in P}(1-1/(2a)+1/(3a^2))$.
\end{definition}

\begin{definition}[Assignment weights]\label{def:prefix_assignment_weights}
Assign distinct primes in order to the slots of $P$, using bin $\lfloor200t(p)\rfloor$ at $p$. For each product $v$ let $c_v(P)$ be the sum of $\prod_{a\in P}a$ over its assignments. Use $B_P(m):=\sum_{v\mid m}c_v(P)B_{y_P}^\circ(m/v)$ with Definition~\ref{def:prime_lists_outer_weight}.
\end{definition}

\begin{definition}[Common denominator]\label{def:prefix_common_denominator}
Let $w_P$ be the shares in row $j$ of Table~\ref{tab:values_shares} in billionths, writing $w_0$ for the empty entry. Put
$B:=w_0B'/\kappa+\sum_{P\ne\varnothing} w_P B_P/u(P)$.
All the terms of a prefix use the same row.
\end{definition}

\begin{lemma}[Support]\label{lem:prefix_support}
The shares in each row sum to one and are positive. For every nonempty entry, $[Y,Y]_{B_P}\le u(P)\|Y\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
Take the base and the ordered assignments from Definitions~\ref{def:prefix_base_weight} and~\ref{def:prefix_assignment_weights}. In the array of marked shares the numbers of nonempty entries are $468,555,509,408,303$, with at most four slots each. Their bins are at least 20 and below 200. The five empty entries in billionths are $12814037$, $196624006$, $401853549$, $738667672$ and $980022395$. Adding each column of shares gives $10^9$ in these units. The respective minimum and maximum values of $10^4 y_P$ are $(175,2075)$, $(125,2025)$, $(115,1990)$, $(80,1930)$ and $(90,1690)$.
Every marked prime exceeds $x^{y_P}$. Thus the divisor expansion in Lemma~\ref{lem:exterior_divisor_coefficients} has subpower coefficients and length at most $2Y_j/10^4$ by Definition~\ref{def:prefix_additional_marks}. The support in Lemma~\ref{lem:prime_lists_outer_mean} must be increased for some of these terms.

Enlarge the two-root moduli to the dyadic interval ending at $x^{\theta_j}$ with $\theta_j:=2K_jd+10\eta$. Both roots have length at most $K_jd$ and $W_0=x^{o(1)}$. The transfer of Lemma~\ref{lem:prime_lists_transfer} thus has at least $x^{9\eta}$ available for large $x$. For a length $v>2\eta$ let $A(v)$ be the total length of primes at least $x^v$ in the enlarged modulus.

For $v\ge0.049$ occurring in it, $A(v)+v\le0.4+0.14825<\theta_j-2\eta$. For $2\eta<v<0.049$ with at most one parent tail above $0.2$, the upper bound is $0.2+0.2866+0.049$. With both tails above $0.2$, use Definition~\ref{def:prime_lists_outer_roots} to give $A(v)+v\le2K_jd-2v$ below $0.007$ and $A(v)+v\le0.545876-2v$ otherwise. Hence the divisor intervals of Lemma~\ref{lem:prime_lists_individual_divisors} cover every required length to within $2\eta$.

Writing $\theta$ for the actual exponent and $\lambda:=2\theta-1$, choose a divisor of length in $[\lambda+12\eta,\lambda+18\eta]$.
We have
\[
 0.52<\theta\le\theta_j<0.592,
 1-2Y_j/10^4>2\theta_j-0.75+31\eta .
\]
The first step follows from substituting all five pairs $(K_j,Y_j)$ into the two scale conditions.
Therefore the complementary smooth variable satisfies the hypotheses of Lemma~\ref{lem:pre_smooth} with parameter $6\eta$. The discrepancy has a power saving after the transfer. The elementary divisor summation error of Lemma~\ref{lem:prime_lists_outer_mean} is at most $x^{2Y_j/10^4-1+o(1)}$.

The independent residue calculation of Theorem~\ref{thm:exterior_outer_average} now gives $\|Y\|_x^2\sum_v c_v(P)/v+o(1)$. Dropping distinctness bounds the sum by $\prod_{a\in P}a\log(1+1/a)+o(1)$ by partial summation as in Lemma~\ref{lem:exterior_marked_and_unmarked_weights}. The first three terms of the alternating series give $u(P)$.
\end{proof}

\begin{lemma}[Base coefficients]\label{lem:prefix_base_coefficients}
We have $\kappa(p_*-r_*)/p_*^2<2.69868$, $\kappa/(4r_*)<3.37977$ and $[Y,Y]_B\le\|Y\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
The prime values of the four unmarked components tend to $0.0699,0.0999,0.2199,0.276$ by Lemma~\ref{lem:exterior_marked_and_unmarked_weights}. The other components vanish at primes. Multiplication by the four shares in Definition~\ref{def:exterior_shares_and_centers} and summation of the first and second powers give the two moments. Substituting these fractions gives upper bounds $2698675722440$ and $3379762407978$ in units of $10^{-12}$ for the two expressions in the statement.

For the 335 marked base components use the five-term upper bound $1-1/(2a)+1/(3a^2)-1/(4a^3)+1/(5a^4)$ per slot as in Lemma~\ref{lem:exterior_marked_mass}. Summing the shares times one minus the respective products gives $554159368518$ in units of $10^{-15}$ after rounding down. Thus the base coefficient is at most $\kappa$. Combine Definition~\ref{def:prefix_common_denominator} and Lemma~\ref{lem:prefix_support}.
\end{proof}

\begin{definition}[List denominator]\label{def:prefix_list_denominator}
For lengths $\ge0.07$ set $T_y:=\sum_I(-1)^{|I|}(y-\sum_{i\in I}u_i)_+$. Define $K$ from $B$ by replacing each square $B_y^\circ$ by $T_y^2/y$ and each assignment by the corresponding match of positions. Put $I_{cj}:=\int F_{cj}^2/K d\nu_{0.07}$ with Definition~\ref{def:prime_lists_factor_measure}.
\end{definition}

\begin{lemma}[List limit]\label{lem:prefix_list_limit}
For the squarefree lists of Definition~\ref{def:prefix_list_denominator}, $B=K+o(1)$ uniformly and $K\ge w_0(0.0699)/(125\kappa)>0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:short_products_weight_limits} deleting marked positions leaves $T_y$ unchanged since each deleted length exceeds $y$.

Summing over the finitely many assignments gives the first assertion. The unmarked base component with share $1/125$ has $T_{0.0699}=0.0699$. Retain that term in the nonnegative sum.
\end{proof}

\begin{definition}[Cells]\label{def:prefix_cells}
Put $A_c:=\lceil c/2\rceil$. On the unit slice of order $n\ge2$ sort the bins $q_i\ge200-c$ and set $v_i:=200u_i-q_i$, $h:=200-\sum_i q_i$. Use $1\le h<n$. Discard cells with complementary bin sums both at least $A_c$ or a $k$-position sum in $[A_c,200-A_c-k]$.
\end{definition}

\begin{definition}[Volumes]\label{def:prefix_volumes}
Write $V:=(n-1)!\operatorname{vol}\{v\in[0,1]^n:\sum v_i=h\}$ in the first $n-1$ coordinates. For a proper nonempty subset of bin sum $A_c-1$ impose $\sum_{i\in I}v_i<\xi$, with $\xi:=1$ for even $c$ and $1/2$ otherwise. Let $V_*$ be the minimum of $V$ and the individual restricted volumes in the same units.
\end{definition}

\begin{definition}[Cell masses]\label{def:prefix_cell_masses}
Write $a_i':=h/(n(1+q_i))$, $H:=1-\sum_i a_i'+\sum_{i<l}a_i'a_l'$ and $m_v:=\#\{i:q_i=v\}$. Put
$W:=200\min(V_*,VH-(V-V_*)(1-h/q_1))/((n-1)!\prod_i q_i\prod_v m_v!)$.
Use mass one for the prime.
\end{definition}

\begin{lemma}[Cell bounds]\label{lem:prefix_cell_bounds}
Up to null sets the retained lists are covered by Definition~\ref{def:prefix_cells} and the prime. On the retained part of each cell $F_{cj}$ is constant and its measure is at most $W$.
\end{lemma}
\begin{proof}
The order is at most $\lfloor199/(200-c)\rfloor$. The exclusions force an intermediate sum. If a bin sum is below $A_c$, its actual sum in bin units is below $A_c-1+n<200(1-a)$ by the array in Lemma~\ref{lem:prefix_factor_estimates}. Thus it is low on the retained lists. Conversely a low sum has bin sum below $A_c$. Tests on a single position are on bin boundaries. The distinguished positions in Definition~\ref{def:prefix_partitions} are singletons.

For a subset of bin sum $A_c-1$ the low condition is exactly the extra cut of Definition~\ref{def:prefix_volumes}. The unrestricted volume is $V=\sum_{i<h}(-1)^i\binom ni(h-i)^{n-1}$ by inclusion and exclusion.

For a subset of size $k$ let $V_k$ be the restricted volume in these units.
For fixed sum $t\le\xi$ the $k$ chosen coordinates have density $t^{k-1}/(k-1)!$. The other $n-k$ coordinates have sum $h-t$ and each is at most one.
We have
\[
 V_k=\frac{(n-1)!}{(k-1)!(n-k-1)!}
 \int_0^\xi t^{k-1}\sum_{i=0}^{h-1}(-1)^i\binom{n-k}i(h-i-t)^{n-k-1} dt .
\]
The first step follows from integrating the two slice densities at complementary fractional sums.
Indeed the first sum of $k$ fractional parts is below one and the same inclusion and exclusion applies to the other $n-k$ parts. Only proper subsets occur since $200-h>A_c$.

On the full slice $\prod_i q_i/(q_i+v_i)$ lies between $1-h/q_1$ and $\prod_i(1-v_i/(1+q_i))$. The lower bound follows by the union bound and the upper bound by $v_i\le1$. Truncate the upper product after its quadratic terms by Bonferroni. Different fractional parts have nonpositive covariance by exchangeability and their fixed sum. Thus the mean is at most $H$. Subtract at least $(V-V_*)(1-h/q_1)$ and also use the bound one on the retained part. The change of coordinates and the multiplicities of equal bins give Definition~\ref{def:prefix_cell_masses}.
\end{proof}

\begin{definition}[Affine bounds]\label{def:prefix_affine_bounds}
For a cutoff $y$ and a cell of Definition~\ref{def:prefix_cells}, take $I$ with $1\le k:=|I|\le3$. Set $d':=10^4y-50\sum_{i\in I}q_i$ and $t':=\sum_{i\in I}v_i$. For $(d'-50t')_+$ use $d'-50t'$ if $d'\ge50k$ and zero if $d'\le0$.
\end{definition}

\begin{definition}[Extrema on the slice]\label{def:prefix_extrema}
For $0<d'<50k$ take upper bound $d'(1-t'/k)$ and lower bound $\max(0,d'-50t')$ with the affine branch chosen at $t'=kh/n$ (take the sloping branch at equality). Include the empty term, reversing bounds for negative signs in $10^4T_y$. Write $l,u$ for the minimum lower sum and maximum upper sum. Set $t_y:=\max(l,-u,0)^2/10^8$.
\end{definition}

\begin{lemma}[Square on a cell]\label{lem:prefix_affine_square}
For $0<y\le0.276$ on the cells in Definition~\ref{def:prefix_cells}, the quantity in Definition~\ref{def:prefix_extrema} satisfies $0\le t_y\le T_y^2$.
\end{lemma}
\begin{proof}
Any four lengths sum to at least $0.28$. In Definition~\ref{def:prefix_affine_bounds} the extreme cases are exact.

In the remaining case convexity gives the upper chord and either affine piece is a lower bound. Including the signs in Definition~\ref{def:prefix_list_denominator} gives $l\le10^4T_y\le u$.

At any vertex of the slice at most one coordinate is nonintegral. The sum is integral, so the vertices have exactly $h$ ones.

Put those ones at the smallest slopes for $l$ and the largest for $u$. Squaring the distance from zero to $[l,u]$ and dividing by $10^8$ proves the bounds.
\end{proof}

\begin{definition}[Lower denominators]\label{def:prefix_lower_denominators}
Set $J:=10^{20}$. Use $t_y$ of Lemma~\ref{lem:prefix_affine_square} as a lower bound for $T_y^2$. Use $K_0$ for the resulting lower bound on the base list denominator, rounded down per cutoff in units $1/J$. At the prime round its full base value down.
\end{definition}

\begin{definition}[Cell denominator]\label{def:prefix_cell_denominator}
Put $K_q$ equal to $w_0 K_0/\kappa$ rounded down in units $1/J$, plus the sum of the rounded contributions over matched position subsets. Round down each term
$w_P t_{y_P}(\prod_{v\in P}v)(\prod_v m_v(P)!)/(u(P)y_P)$.
Here $m_v(P)$ is the multiplicity of $v$ in $P$.
\end{definition}

\begin{lemma}[Rational evaluation]\label{lem:prefix_rational_evaluation}
On each retained cell $0<K_q\le K$. The corresponding entry of the array in the proof bounds $10^8 I_{cj}$ from above.
\end{lemma}
\begin{proof}
Use the downward rounding of Definition~\ref{def:prefix_lower_denominators}. By Lemma~\ref{lem:prefix_affine_square} each lower square is valid. The factorials in Definition~\ref{def:prefix_cell_denominator} count ordered matches. The base contribution at $0.0699$ remains positive after both roundings by the empty shares in Lemma~\ref{lem:prefix_support}. These facts give the asserted denominator bounds.

The intermediate sums are in Table~\ref{tab:values_rates}. Enumerate nondecreasing bins of sum $200-h$ with Definition~\ref{def:prefix_cells}. Add the prime. In Definition~\ref{def:prefix_partitions} after deleting the distinguished position, count the splits by placing the first remaining position in the first part and testing both sums against $A_c$.
Since $W\ge0$ and $F_{cj}$ enters as a square, replacing $K$ by $K_q$ gives an upper bound for the contribution of that cell.
We have
\[
 H_{cj}:=\sum_q\lceil10^{18}W F_{cj}^2/K_q\rceil,
 D_{cj}:=10^{-8}\lceil H_{cj}/10^{10}\rceil .
\]
The first step follows from rounding each cell contribution up before summation and then rounding the total up to a multiple of $10^{-8}$.
We have
\[
 \begin{array}{r|r|rrrrr}
c&\#q&1&2&3&4&5\\ \hline
171&2883&14975548&18900185&22976251&30808586&40678641\\
172&2990&18068428&22598146&27236627&35683525&45790330\\
173&4363&25998646&30844076&36361896&45691633&55386736\\
174&4607&31747499&36159495&42006018&51467158&60531021\\
175&6983&45779167&48506583&54104612&62484863&69614384\\
176&7480&54473316&55967598&61167700&68733280&74829495\\
177&11812&65730214&64935819&69377216&75909558&80949160\\
178&12702&83549194&78969432&81620983&85393624&87864017\\
179&20265&98086692&89731237&90548069&92036170&92940255\\
180&21963&105001201&94988901&94827382&95305011&95762469\\
181&36873&&108744329&105374403&102356754&100862918\\
182&40368&&121134322&114525785&108242349&105094321\\
183&70354&&142159135&127988895&115752361&109949387\\
184&78326&&&135569979&119889422&113045680\\
185&147397&&&153003253&127833868&118351849\\
186&168233&&&166531610&134228319&123104066\\
\end{array}
\]
The first step follows from summing the preceding integers over nondecreasing bin lists. The first two columns give $c$ and the cell count. The other columns give $10^8D_{cj}$.
The $16$ counts sum to $637599$. At $a=0.435$ the smallest $H_{174,j}$ is $317474985218657629$ and the largest is $605310205666630939$. Lemma~\ref{lem:prefix_cell_bounds} and the two downward roundings give $I_{cj}\le D_{cj}$ wherever the table has an entry.
\end{proof}

\begin{definition}[Merging]\label{def:prefix_merging}
On $S_0$ of Definition~\ref{def:prime_lists_five_primes} merge by Definition~\ref{def:prime_lists_merging_positions}. For $171\le c\le180$ let $W_c^+$ and $W_c^-$ sum the suprema of $F_{c1}^2/K$ on the merged lists with the absolute weights, for odd and even block counts respectively. Take $e_c$ from the last column in the proof of Lemma~\ref{lem:prefix_corrections} in units of $10^{-8}$.
\end{definition}

\begin{lemma}[Corrections]\label{lem:prefix_corrections}
Under Definition~\ref{def:prefix_merging} we have $3(64498W_c^++417W_c^-)/(24\cdot10^9)\le e_c$.
\end{lemma}
\begin{proof}
For each block type $s$ the absolute weights sum to $120/(\prod_i s_i\prod_v m_v(s)!)$ by Definition~\ref{def:prime_lists_merging_positions}, since each block factorial cancels all but the factor $s_i$ in the denominator. Lemma~\ref{lem:prime_lists_cover} gives singleton lengths between $0.19295$ and $0.20470$ in base $x$ and pair lengths between $0.38592$ and $0.40352+o(1)$. Taking complements as well gives bins $38$--$40$, $77$--$80$, $119$--$122$, $159$--$161$ and $200$ for block sizes one through five.

For $n$ blocks require $201-n\le\sum q_i\le200$ since $1<t(m)=1+o(1)$. Every merged list is retained since a union of at most two original positions is low and its complement high.

For $l=0,1,2,3,5$ singletons, $10^6|T_{0.276}|$ is at least $276000$, $192950$, $109900$, $26850$ and $80000$, respectively. Indeed $T_{0.276}=0.276-\sum_{\text{singletons}}(0.276-u_i)$ since every pair exceeds the cutoff. Substitute the two singleton endpoints. For five singletons use $\sum u_i=1+o(1)$.

Denote the corresponding real numbers by $d_l$. Use the lower bound $0.96w_0d_l^2/(0.276\kappa)$ for the unmarked contribution.

For singleton positions with bins $i\le h$ let $E_{ih}$ be their added contribution.
We have
\[
 E_{ih}=\frac{w_{(i,h)}}{u((i,h))}(1+\mathbf1_{i=h})ih y_{(i,h)} .
\]
The first step follows from the two possible orders when the bins coincide and the lower square for the remaining positions.
Indeed each such cutoff is at most $0.13$ and every merged position exceeds $0.19$. Thus the matched square has limiting value $y_{(i,h)}$.

Divide the squared test by the combined lower denominator. For each type maximize over the indicated bins, multiply by $10^6$ and round up. Multiply by the absolute weight sum of the type. Let $O_c,N_c$ be the sums for odd and even block counts.

Use $5,311,221,11111$ for the first and $41,32,2111$ for the second, with one digit per block.
We have
\[
 \begin{array}{r|rr|r}
 c&O_c&N_c&10^8 e_c\\ \hline
 171&148920553&64692250&120401\\
 172&138478135&72327390&112022\\
 173&121751412&91210690&98635\\
 174&110512109&108175110&89662\\
 175&92698057&157859900&75559\\
 176&78794384&198800630&64563\\
 177&85169422&250790290&69973\\
 178&116339933&317486440&95452\\
 179&161163420&404309800&132042\\
 180&220249699&425011430&179787
\end{array}
\]
The first step follows from summing the rounded maxima with their partition multiplicities for each parity.
Thus $W_c^+\le O_c/10^6$ and $W_c^-\le N_c/10^6$. Substitution bounds the left side by $3(64498O_c+417N_c)/(24\cdot10^{15})$. Rounding up to $10^{-8}$ gives the last column.
\end{proof}

\begin{definition}[Assignment]\label{def:prefix_assignment}
Keep Definition~\ref{def:prime_lists_prefix} through $s=6448$. For $k\ge3332$ first put $l\ge3180$ in $T_*$. Assign the remaining $s_{c-1}<s\le s_c$ to $X_c$, and $s>6566$ to $A$. Use each symbol also for the sum of the corresponding $U(l)$.
\end{definition}

\begin{definition}[Second square]\label{def:prefix_second_square}
At a site write an array for its divisor sum and put $Z:=\sum_c F_{cj} X_c+\pi(A+T_*)$. For $\beta>0$ put $\lambda:=w_0/\kappa$ and $C_v:=b_v'(A/p_x+T_* /(2r_x))/(\beta\lambda)$ on the base components. On the additional components put $C_v:=0$.
\end{definition}

\begin{definition}[Prices]\label{def:prefix_prices}
Put $D_{Aj}:=2.69868/w_0$ and $D_{Tj}:=3.37977/w_0$. Use $D_{cj}$ from the proof of Lemma~\ref{lem:prefix_rational_evaluation}. Set $\mathcal D:=\sum_c D_{cj}\|X_c\|_x^2+D_{Aj}\|A\|_x^2+D_{Tj}\|T_*\|_x^2$ and in row one add $\sum_{c=171}^{180}e_c\|X_c^+\|_x^2$.
\end{definition}

\begin{lemma}[Quadratic bound]\label{lem:prefix_quadratic_bound}
For Definitions~\ref{def:prefix_assignment}--\ref{def:prefix_prices}, $2\sum_i\langle Y Z\rangle_x\ge-\beta\|Y\|_x^2-\mathcal D/\beta+o(1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:prefix_assignment} row one ends at $s=6520$. Its ten final intervals meet at most three of the new ranges since two successive full ranges have total width at least 14. In row two the unassigned indices satisfy $s\le3364+3179=6543$.

In the other rows the last level ends at $6566$. This accounts for the blank entries of Lemma~\ref{lem:prefix_rational_evaluation}.

Write $B=\sum_v t_v B_v$ for the component expansion of Definition~\ref{def:prefix_common_denominator}, so $t_v=\lambda s_v$ on the base.
We have
\[
 \begin{aligned}
 0&\le \sum_v t_v B_v(\sqrt\beta(Y-C_v)+Z/(\sqrt\beta B))^2\\
 &=\beta\sum_v t_vB_v(Y-C_v)^2+2YZ+
 \frac{Z^2}{\beta B}-2Z\frac{\sum_v t_vB_v C_v}{B}.
\end{aligned}
\]
The first step follows from nonnegativity of every $t_v B_v$.
The last step follows from expanding the squares and using $\sum_v t_v B_v=B$.
At a zero denominator $Z=0$ by Lemma~\ref{lem:prefix_list_limit} for large $x$. Set the quotients to zero there. The arrays $Y,A,T_*$ are disjoint. The last two have lengths above $0.23698$ and meet Definition~\ref{def:exterior_outer_support} by Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_outer_roots}. Apply Theorem~\ref{thm:exterior_outer_inequality} and Lemma~\ref{lem:exterior_marked_mass} to the base part, using the hybrid large sieve in Lemma~\ref{lem:exterior_hybrid_large_sieve}. Apply Lemma~\ref{lem:prefix_support} to the additional terms. Let $E$ denote the average of the first term summed over the sites.
We have
\[
 E\le \beta\|Y\|_x^2+
 \frac{r_x}{\beta\lambda p_x^2}\|A\|_x^2+
 \frac{1}{4\beta\lambda r_x}\|T_*\|_x^2+o(1).
\]
The first step follows from the exterior square estimates of Lemmas~\ref{lem:prefix_support} and~\ref{lem:prefix_base_coefficients} and disjointness of the three arrays.
At primes $B=\lambda p_x$ and $\sum_v t_vB_v C_v=(r_x A/p_x+T_*/2)/\beta$. Thus the pure $T_*^2$ terms in the last two terms of the expansion cancel exactly. The pure $A^2$ coefficient there is $\pi(1/p_x-2r_x/p_x^2)/(\beta\lambda)$. The remaining terms involving either array have zero mean up to $o(1)$ by Theorem~\ref{thm:short_products_average} and disjointness, since an index outside $T_*$ is at most $3179$ when $T_*$ occurs. Lemma~\ref{lem:prefix_base_coefficients} supplies the combined coefficients on $A,T_*$.

On the products of $X_c$ use Lemma~\ref{lem:prefix_list_limit} and Lemma~\ref{lem:short_products_a_bound_for_the_longer_sum} to replace $B$ by $K$. For any index at most $3179$ use Theorem~\ref{thm:short_products_average} since $6368d<0.52498$. On the square of the remaining ten intervals in row one apply Theorem~\ref{thm:prime_lists_five_prime_remainder} with Lemma~\ref{lem:prefix_corrections}. This includes all 45 ordered pairs with index sum at least $6370$. The tests have finitely many affine cuts with constant comparisons evaluated and a positive limiting denominator. Use the prime value at the atom.

In the merged correction of Theorem~\ref{thm:prime_lists_five_prime_remainder} keep the actual forms for odd block counts and the subtracted means for even counts.

Each discarded term is nonpositive since the list coefficients form a square divided by the positive common denominator. Bound a square of at most three summands by three times the sum of their squares.

By Lemma~\ref{lem:prime_lists_positive_bound} the form on $S_0$ costs at most $64498\cdot10^{-9}/24$ times the norm squared up to $o(1)$, and the mass is at most $417\cdot10^{-9}/24$. This gives exactly the left side of Lemma~\ref{lem:prefix_corrections} per squared norm. The uncorrected means give $I_{cj}\|X_c\|_x^2$ by disjointness. Use Lemma~\ref{lem:prefix_rational_evaluation} and add the corrections. Rearranging the square proves the claim.
\end{proof}

\begin{definition}[First square]\label{def:prefix_first_square}
Use Definitions~\ref{def:prime_lists_five_primes}, \ref{def:prime_lists_mass_bounds}, \ref{def:prime_lists_pair_contributions}--\ref{def:prime_lists_first_coefficients} for the increasing five-prime tests $E_i$, masses $m_i$, outer bounds $p_i$ and heights $H_i$ for $0\le i\le69$. Use $p_{-1}:=0$ and $\beta:=1-\sum_{i=0}^{69}(p_i-p_{i-1})H_i>0$. The heights are positive and nonincreasing.
\end{definition}

\begin{definition}[Interval charges]\label{def:prefix_interval_charges}
Put $P_{kl}:=0$ at $s\le6064$. On a first-square group $U_j$ use $\sum_{i=0}^j m_i/H_i+\mathbf1_{l\ge3180}(0.000064081)/H_0$. Elsewhere take the coefficient of $\|U(l)\|_x^2$ in $\mathcal D/\beta$.
\end{definition}

\begin{definition}[Summation]\label{def:prefix_summation}
Choose positive nondecreasing $\gamma_k$ and put $1/\gamma_{3478}:=0$, $\omega_k:=1/\gamma_k-1/\gamma_{k+1}$. Write $a_l':=\sum_k\omega_k P_{kl}$ and $\mathcal C_x:=\sum_{l\le3189}a_l'\|U(l)\|_x^2+\sum_{k\ge3191}\gamma_k\|V(k)\|_x^2$. Use the ranges of Definition~\ref{def:prefix_inner_outer_intervals}.
\end{definition}

\begin{theorem}[Prime inequality]\label{thm:prefix_prime_inequality}
For any fixed admissible 34-tuple and the profiles of Definition~\ref{def:prime_lists_profiles}, $Q_\pi(U,V)\ge Q(U,V)-0.000005874-\mathcal C_x+o(1)$.
\end{theorem}
\begin{proof}
At fixed $k$ the omitted pairs have $s d<0.4999$. The prime mean gives zero up to $o(1)$ by Lemmas~\ref{lem:short_products_sharp_cuts}--\ref{lem:short_products_diagonal}. The terms through $s=6448$ use Lemma~\ref{lem:prime_lists_first_square}, including its correction on $U_j^+$.

On $X_c$ use Lemma~\ref{lem:prefix_mixed_replacement} since $s_cd\le T$ and every interval of $Y$ is at most $k$. Keep the prime on $A,T_*$.
We have
\[
 2[U,Y]_\pi\ge-\|Y\|_x^2-\sum_lP_{kl}\|U(l)\|_x^2+o(1).
\]
The first step follows from Lemma~\ref{lem:prefix_quadratic_bound} with the first square of Definition~\ref{def:prefix_first_square}.
Use $Y=\sum_{i=3191}^k\gamma_iV(i)$ and sum with nonnegative multipliers $\omega_k$. The identity $\sum_{k\ge i}\omega_k=1/\gamma_i$ gives the mixed term with $V-V_{\mathrm{i}n}$, where $V_{\mathrm{i}n}:=\sum_{i\le3190}V(i)$. Orthogonality of disjoint intervals gives the coefficient $\gamma_i$ on each outer squared norm. This gives the deduction $\mathcal C_x$ in Definition~\ref{def:prefix_summation}. By Theorem~\ref{thm:signed_square_restricted_prime_estimate} the remaining expression $Q_\pi(U,V_{\mathrm{i}n})$ is at least $Q(U,V)-0.000005874+o(1)$ since $U$ ends at $3189$. Add the two inequalities.
\end{proof}

\begin{definition}[Fixed weights]\label{def:prefix_fixed_weights}
Use Table~\ref{tab:values_heights} with row $(k,t_*,h_0,\ldots,h_{69})$. Put $N_*:=t_*+\sum_i(p_i-p_{i-1})h_i$ and take $H_i:=h_i/N_*$, $\beta:=t_*/N_*$. In Table~\ref{tab:values_prices} the two prices give $\widehat a_l$ and $\gamma_k$ in units of $J^{-1}$ on their respective ranges.
\end{definition}

\begin{definition}[Comparison numbers]\label{def:prefix_comparison_numbers}
Use the interval pairs of Section~\ref{sec:values_integrals}. For $l\le3189$ let $q_l^\pm$ be the endpoints of the fourth pair. For $3191\le k\le3477$ take $q_k^\pm$ from the third pair. Set $C_*:=\sum_l\widehat a_l q_l^++\sum_k\gamma_k q_k^+$.
\end{definition}

\begin{lemma}[Fixed table]\label{lem:prefix_fixed_table}
Definition~\ref{def:prefix_fixed_weights} gives admissible weights with $a_l'\le\widehat a_l$. The table sum satisfies $0.008094397060914397<C_*<0.008094397060914398$.
\end{lemma}
\begin{proof}
The $70$ values $p_i$ from Definition~\ref{def:prime_lists_pair_contributions} increase strictly. Each of the $287$ rows of the array of prefix heights has $t_*>0$ and $h_0\ge\cdots\ge h_{69}>0$. The sequence of outer prices for $3191$ through $3477$ is positive and nondecreasing. These comparisons give Definitions~\ref{def:prefix_first_square} and~\ref{def:prefix_summation}.

Use $N:=JN_*$ and round the two prices for $A,T_*$ up to $10^{-8}$ before use. On a first group round $(Jm_i)N/(Jh_i)$ up separately for each $i$ and do the same for the additional term with numerator $J(0.000064081)$. On a second group add the correction when applicable and round up the product of the resulting price with $N/t_*$. These integers bound $JP_{kl}$ above. Round up their products with $\omega_k$ and sum in $k$ to give $J\widehat a_l$. Nonnegativity of $\omega_k$ justifies both roundings.

Counting each $l$ by Definition~\ref{def:prefix_assignment} and summing the rows in Table~\ref{tab:values_counts} gives $287\cdot3189=915243$ assignments, including $1460$ to $T_*$.
We have
\[
 \begin{aligned}
 10^{45}\sum_l\widehat a_l q_l^+&=4047198530457198662972301044743826671643700,\\
 10^{45}\sum_k\gamma_k q_k^+&=4047198530457198544514863010659433211861250.
\end{aligned}
\]
The first step follows from multiplication of the integer columns of Definitions~\ref{def:prefix_fixed_weights} and~\ref{def:prefix_comparison_numbers}.
The factor is $J\cdot10^{25}$. Levels $173$ and $174$ together contribute less than $0.000715630271364911$ by summing the rounded products at $6460\le s\le6475$. Adding the two full dot products gives the stated interval.
\end{proof}

\subsection{Profile integrals and the common restriction}\label{sec:profile_integrals}

\begin{definition}[Shifts]\label{def:profiles_shifts}
Fix distinct admissible integers $h_1,\ldots,h_{34}$. Put $L:=\log x$, $t(v):=(\log v)/L$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$ and $b_1:=L\varphi(W_0)/W_0$. Take $c$ with $(c+h_j,W_0)=1$ for every $j$.
\end{definition}

\begin{definition}[Measure]\label{def:profiles_measure}
Set $Y:=0.2866$, $X:=0.2628609$, $d:=Y/3477$ and $a:=0.14825$. Put $D(t):=1-\log\max(1,t/a)$ for $t\ge0$. On $n$ coordinates use squarefree products of roots coprime to $W_0$ with prime lengths at most $a$. Give a tuple of product $r$ mass $1/(b_1^n\varphi(r))$ and put $s:=t(r)$.
\end{definition}

\begin{definition}[Rows]\label{def:profiles_rows}
Use Definitions~\ref{def:signed_square_coordinate_functions}--\ref{def:signed_square_full_profiles}. Write $P_i$ for the thirteen coordinate factors. Write $A_i^V,A_i^U$ for the linear interpolants at $s_j:=0.0599995+0.0021581j$ through indices 105 and 94, respectively. Extend them by zero.
\end{definition}

\begin{definition}[Unrestricted profiles]\label{def:profiles_unrestricted_functions}
For $D=V,U$ put $F_D:=\sum_i A_i^D(s)\prod_j P_i(t(r_j))$ on 34 coordinates of Definition~\ref{def:profiles_measure}. At each deletion sum over the inserted coordinate $v$ with weight $1/(b_1\varphi(v))$ to give the erasure $\widetilde D$.
\end{definition}

\begin{definition}[Forms]\label{def:profiles_forms}
Use the inner product of Definition~\ref{def:profiles_measure} on 33 coordinates summed over the 34 deletions. Use Definition~\ref{def:prefix_fixed_weights} for the inner and outer charges $a_l:=\widehat a_l$, $\gamma_l$ in units $10^{-20}$, extended by zero. Interval $l$ runs from $(l-1)d$ to $ld$ with the right endpoint excluded except at $Y$.
\end{definition}

\begin{definition}[Charged expression]\label{def:profiles_charged_expression}
Write $A(s):=a_l$, $G(s):=\gamma_l$ on interval $l$ and $Q(R,S):=2(R,S)_x-((1+A)R,R)_x-(GS,S)_x$. Use $Q_\pi$ with the normalization of Definitions~\ref{def:prefix_shifts_and_averages}--\ref{def:prefix_inner_outer_intervals}.
\end{definition}

\begin{lemma}[One coordinate]\label{lem:profiles_one_coordinate}
On $[0,Y]$ the one-coordinate measures converge weakly to $D(t) dt$.
\end{lemma}
\begin{proof}
Without the prime cap the limiting measure is Lebesgue measure by Lemma~\ref{lem:exterior_harmonic_mass}. The prime measures $\sum_{p>w}\delta_{t(p)}/(p-1)$ tend to $du/u$ on compact subintervals of $(0,\infty)$. Indeed the factorial identity $\log(N!)=\sum_{p^m\le N}\lfloor N/p^m\rfloor\log p$ gives $\sum_{p\le N}(\log p)/p=\log N+O(1)$. The integer parts cost $O(N)$ by the bound $\sum_{p\le N}\log p=O(N)$ obtained by dyadic summation from the central binomial coefficient. Higher powers cost $O(N)$ by summability of $(\log p)/p^2$. Partial summation gives the prime assertion.

Since $2a>Y$, at most one removed prime occurs. Its length $u$ leaves unrestricted mass $dt$ at length $t-u$. Subtracting $\int_a^tdu/u$ when $t>a$ gives the result. Any repeated prime in two factors costs $O(\sum_{p>w}(p-1)^{-2})=o(1)$ on bounded intervals by Lemma~\ref{lem:exterior_harmonic_mass}. The same argument applies to any fixed number of independent coordinates.
\end{proof}

\begin{definition}[Densities]\label{def:profiles_densities}
For $t\ge0$ put $f_{ij}(t):=P_i(t)P_j(t)D(t)$, $g_{ij,n}:=f_{ij}^{*n}$ with additive convolution and $E_i^B(s):=\int_0^\infty P_i(u)D(u)A_i^B(s+u) du$ for $B=U,V$. Use the same formula for $D$ beyond $Y$.
\end{definition}

\begin{definition}[Four integrals]\label{def:profiles_four_integrals}
Write $[R,S]_n:=\sum_{i,j}R_i(s)S_j(s)g_{ij,n}(s)$. On each interval take the integrals of $[A^V,A^V]_{34}$, $68[E^U,E^V]_{33}$, $34[E^V,E^V]_{33}$ and $34[E^U,E^U]_{33}$ in order.
\end{definition}

\begin{lemma}[Erased products]\label{lem:profiles_erased_products}
Definition~\ref{def:profiles_four_integrals} gives the limits of the outer full square, twice the erased product and the two erased squares on each interval.
\end{lemma}
\begin{proof}
In the full square expand the two sums over rows of Definition~\ref{def:profiles_unrestricted_functions}. Apply Lemma~\ref{lem:profiles_one_coordinate} to the 34 coordinates. Grouping by total length gives the first convolution of Definition~\ref{def:profiles_four_integrals}. In a product of erasures the two insertions are independent conditional on the retained root. The coprimality errors are $o(1)$ by Lemma~\ref{lem:profiles_one_coordinate}. Integrating both inserted coordinates gives the two factors in Definition~\ref{def:profiles_densities}. The remaining 33 lengths give the second convolution. The boundaries of the intervals and the knots have measure zero. Each deletion gives the same integral. This gives the factors 34 for the squares and 68 for twice the product.
\end{proof}

\begin{definition}[Transform]\label{def:profiles_transform}
Put $T:=2Y$, $\alpha:=147$, $q_m:=\alpha+2\pi im/T$, $M:=5600$ and $b_m:=\int_0^\infty e^{-q_mt}f_{ij}(t) dt$ for a fixed pair of rows. Set $S_n(s):=T^{-1}\sum_{|m|\le M}b_m^n e^{q_ms}$.
\end{definition}

\begin{lemma}[Coordinate bounds]\label{lem:profiles_coordinate_bounds}
Every $P_i$ decreases from a value less than 30 to zero and $\int_0^\infty P_i^2<1.04$.
\end{lemma}
\begin{proof}
Put $b:=Y/164$, $c_0:=0.01$, $e:=10Y$, $\lambda:=12.950966720631120$ and $D_0(t):=(t+b)(t+c_0)^3(t+e)$. Form $N_i:=P_i e^{\lambda t/2}D_0$ using Definitions~\ref{def:signed_square_coordinate_functions}--\ref{def:signed_square_profile_factors}. In the monomial basis the coefficients of both $N_i$ and $N_i D_0'-N_i'D_0+\lambda N_iD_0/2$ are strictly positive in all thirteen rows. These tests use integer multiplication after clearing denominators. Substitution gives $N_i(0)^2<900D_0(0)^2$. Differentiation proves the first assertion.

For the integral expand the proper fraction $N_i^2/D_0^2$ at $-u$ for $u=b,c_0,e$ in powers of $(t+u)/u$. Use the negative powers through orders $2,6,2$ respectively. For $q=\lambda$ integrate the basis $(u/(t+u))^j$ against $e^{-qt}$. The first integral is $I_1=u e^{qu}\int_1^\infty e^{-quv}dv/v$ and $I_{j+1}=u(1-q I_j)/j$ by parts. The largest of the thirteen sums lies between $1.03525$ and $1.03527$ by outward evaluation.
\end{proof}

\begin{definition}[Grids]\label{def:profiles_grids}
Put $R:=0.0012$, $N:=16384$ and $p:=32$. On a periodic grid of $N$ points use the $p/2$ neighboring points on each side for interpolation. In the integral split each interval at the knots, their translates by $-a$ and $0.2133$. Use 18 Gauss--Legendre nodes on each piece.
\end{definition}

\begin{lemma}[Transform evaluation]\label{lem:profiles_transform_evaluation}
For $n=33,34$ the sums of Definition~\ref{def:profiles_transform} satisfy $\sup |S_n|\le10^{16}$ on the complex $R$-neighborhood of $[0,Y]$.
\end{lemma}
\begin{proof}
For the part without the logarithm use the partial fractions in Lemma~\ref{lem:profiles_coordinate_bounds} with $q=\lambda+q_m$. For $|qu|>140$ expand $(qu+x)^{-1}$ to 131 terms in the integral of $e^{-x}/(qu+x)$ on $x\ge0$. The remainder has modulus at most $131!/140^{132}<10^{-60}$ since $|qu+x|\ge|qu|$. This integral equals $I_1/u$ by exchanging two decaying exponentials. For all other arguments use the first integral of Lemma~\ref{lem:profiles_coordinate_bounds} directly.

For the subtracted part let $z(t):=(t-0.01)/(t+0.01)$ and $B(t):=0.982/(1+164t/Y)+0.018/(1+0.1t/Y)$. For each power $0\le j\le6$ let $I_j$ be the corresponding integral.
We have
\[
 I_j=\frac{e^{-qa}}{q}\int_0^\infty e^{-v}
 B(a+v/q)^2 z(a+v/q)^j\log(1+v/(qa)) dv .
\]
The first step follows from the substitution $v=q(t-a)$ in the part supported on $t\ge a$.
This substitution follows first for positive real $q$ and then throughout the right half-plane by analytic continuation. Expand the two cubics of Definition~\ref{def:signed_square_profile_factors} and multiply by the square of their common constant.

Use 40 Gauss--Legendre nodes between successive entries of $0$, $4$, $9$, $15$, $22$, $30$, $40$, $52$, $66$, $83$, $103$, $127$, $155$, $187$.
At midpoint $c$ use radius $(c+22)/2$. The half-length is less than one fifth of this radius.

On every disk $|qa+v|\ge a\Re q+c-(c+22)/2>12+c/2$. For $b'>0$ the same lower bound holds for $|q(a+b')+v|$.

Since $|v|\le1.5c+11$, the triangle inequality gives $|q|(a+b')/|q(a+b')+v|\le1+(1.5c+11)/(12+c/2)<4$. Thus $|B|\le4$, $|z|\le1+0.08/(a+0.01)<1.51$, the logarithm has modulus below 7 and $|e^{-v}|\le e^{11}$. Let $E$ denote the integrated quadrature error.
We have
\[
 |E|\le 2(187)e^{11}4^2(1.51)^6(7)5^{-80}/(1-1/5).
\]
The first step follows from Taylor expansion through degree 79 and positivity of the quadrature weights.
The tail beyond 187 is bounded by $\int_{187}^\infty e^{-v}(2+v) dv$ on the real axis. Their sum is below $10^{-45}$ before the prefactor.

Using outward intervals, sum $T^{-1}e^{\alpha(Y+R)}\sum_{|m|\le M}|b_m|^n e^{2\pi|m|R/T}$. The 182 results for $n=33,34$ are below $10^{16}$. The triangle inequality gives the claim.
\end{proof}

\begin{lemma}[Convolution error]\label{lem:profiles_convolution_error}
Interpolating $e^{-\alpha s}S_n(s)$ and restoring the exponential gives $g_{ij,n}$ within $10^{-29}$ for $0\le s\le Y$, $n=33,34$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:profiles_coordinate_bounds} gives $\int|f_{ij}|<1.06$. Indeed $|D|\le1$ through $2a$ and thereafter the rational factor of $P_i$ before the exponential is at most $23.681(1.37)(0.006+0.018)<1$. Bound the excess by $\int_{2a}^\infty e^{-\lambda t}t dt/a<0.02$. Also $\sup |f_{ij}|\le900$. Integration by parts gives $|b_m|\le1820T/(2\pi|m|)$.

For the variation of $P_iP_j e^{-\alpha t}$ times $D$ through $2a$ use the unweighted variation of the decreasing factor, with the jump at zero. The derivative of $D$ costs at most $1.04/a$. Beyond $2a$ the extra variation from the decreasing factor is bounded by integrating $t/a$ against its negative derivative, at most $2e^{-2a\lambda}+e^{-2a\lambda}/(a\lambda)$.

Periodize the damped convolution on $[0,T]$. Its Fourier coefficients are $b_m^n/T$ by Fubini. The series converges absolutely by the variation estimate. For $r:=e^{-\alpha T}$, the translated copies after undamping cost at most $900(1.06)^{n-1}r/(1-r)$.

Write $E_M$ for the omitted frequencies.
We have
\[
 |E_M|\le \frac{2e^{\alpha Y} M}{T(n-1)}
 (\frac{1820T}{2\pi M})^n .
\]
The first step follows from convolution with $n-1$ integrable factors.
The last step follows from integrating $t^{-n}$ from $M$ to infinity.

For interpolation the product of distances in mesh units divided by $p!$ is at most $((p/2)!)^2/p!\le(p+1)2^{-p}$. Differentiate the damped sum $p$ times.

Let $E_p$ denote the interpolation error.
We have
\[
 |E_p|\le \frac{(p+1)e^{\alpha Y}}{T}
 \sum_{|m|\le M}|b_m|^n(\pi |m|/N)^p .
\]
The first step follows from the derivative bound on each retained frequency and the preceding product estimate.
Adding the three bounds with the evaluations of Lemma~\ref{lem:profiles_transform_evaluation} gives less than $10^{-29}$ in each of the 182 cases.
\end{proof}

\begin{definition}[Erasure primitives]\label{def:profiles_erasure_primitives}
For $B=U,V$ write $m_j^B$ for the slopes of $A_i^B$ on the knot intervals and zero on either exterior interval. Let $H(u):=\int_0^{u_+}P_i(t)D(t) dt$ and $K(u):=\int_0^{u_+}H(t) dt$.
\end{definition}

\begin{lemma}[Erasure formula]\label{lem:profiles_erasure_formula}
With $n$ the last knot index, $E_i^B$ equals the sum of the endpoint terms $A_i^B(s_n)H(s_n-s)-A_i^B(s_0)H(s_0-s)$ and $\sum_j(m_j^B-m_{j-1}^B)K(s_j-s)$.
\end{lemma}
\begin{proof}
At argument $v$ sum the slope changes times $(s_j-v)_+$. Its derivative on each open interval is $m_j^B$ by telescoping. Add $A_i^B(s_n)\mathbf1_{v<s_n}-A_i^B(s_0)\mathbf1_{v<s_0}$ to restore both jumps. This gives the interpolant except possibly at endpoints. Integrate at $v=s+t$ against $P_i(t)D(t)$ and use Definition~\ref{def:profiles_erasure_primitives}.
\end{proof}

\begin{lemma}[Profile enclosures]\label{lem:profiles_integral_enclosures}
The four limiting integrals on each of the $3477$ intervals lie in the corresponding pairs of Definition~\ref{def:prefix_comparison_numbers}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:profiles_erasure_formula} separately for the part with $D=1$ and the logarithmic subtraction starting at $a$.

For each of the four monomials with factors $23.680632001327476e^{-\lambda t/2} B(t)z(t)^j$ use mesh $h:=0.0021581/16$ starting at the respective lower limit.

At each midpoint expand through degree 31. The functions including the separate logarithmic factor are bounded by 500 on the disks of radius $0.001$ by substitution in Lemma~\ref{lem:profiles_transform_evaluation}. In the logarithmic part all centers are at least $a$, so there $|B|<0.031$. The error in either primitive over one segment is at most $500h(500h)^{32}/(1-500h)<10^{-33}$. Carry both endpoint intervals forward including this error, integrating the series twice. Use the same bound within the last segment. This encloses all node values.

For the Gauss error on Definition~\ref{def:profiles_grids} continue each erasure using the integration variable $v=s+t$ through its fixed knot intervals. Only the lower endpoint $s$ or $s+a$ can move.

On each disk the corresponding integrals use the real intervals with a straight segment to the new endpoint. There $|P_i|<2000$ by Definition~\ref{def:signed_square_profile_factors} and $|A_i^B|<20$ by linear continuation. The logarithmic part has argument of positive real part and logarithm of modulus below 2. The total length in each part is below $0.29$. Thus $|E_i^B|<40000$.

Put $\theta:=d/(2R)$. The error for each convolution times two coefficient functions per unit length is at most $2(40000)^2 10^{16}\theta^{36}/(1-\theta)$ by Lemma~\ref{lem:profiles_transform_evaluation} and exactness through degree 35. The convolution error of Lemma~\ref{lem:profiles_convolution_error} at real nodes costs at most $10^{-29}(9\sqrt{1.04Y})^2$ for two erasure factors by Lemma~\ref{lem:profiles_coordinate_bounds} and at most $81\cdot10^{-29}$ for two hats. Multiply the sum of the applicable bounds by $68\cdot169d$. This is below $10^{-24}$ per interval.

Evaluate the sums of Definition~\ref{def:profiles_four_integrals} with outward intervals, add $10^{-24}$ at each end and round outward to multiples of $10^{-26}$.

For all $13908$ pairs the resulting integer interval has width below $205$ in these units. The parity test in Section~\ref{sec:values_integrals} puts this interval strictly between the corresponding comparison endpoints. The same calculation with the two additional products of full profiles gives the last two rows of Table~\ref{tab:values_totals}.
\end{proof}

\begin{lemma}[Unrestricted comparison]\label{lem:profiles_unrestricted_comparison}
We have $Q(\widetilde U,\widetilde V)>0.9555153625858655+o(1)$.
\end{lemma}
\begin{proof}
We have
\[
 \begin{array}{c|rr}
 &\text{lower}&\text{upper}\\ \hline
1&999999664309128072&999999664309128073\\
2&2094547830320568215&2094547830320568216\\
3&1004420411563409463&1004420411563409464\\
4&1130936808521753393&1130936808521753394
\end{array}
\]
The first step follows from outward addition over the intervals in Definition~\ref{def:profiles_four_integrals}, in units of $10^{-18}$.
Divide the first four rows of Table~\ref{tab:values_totals} by $10^7$ and round outward. By Lemma~\ref{lem:prefix_fixed_table} the sum of the two charges is less than $0.008094397060914398$. Subtract this number and the fourth upper sum from the second lower sum. Lemma~\ref{lem:profiles_erased_products} gives the claimed bound.
\end{proof}

\begin{definition}[Low thresholds]\label{def:profiles_low_thresholds}
For each deletion use the retained total $s'$ and the sum $C(y)$ of retained prime lengths at least $y$. At $2\cdot10^{-6}\le y<0.007$ impose Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_outer_roots}, using the inner test when $s\le X$ and the outer test for either value of $s$ relative to $X$.
\end{definition}

\begin{definition}[Rounded sums]\label{def:profiles_rounded_sums}
Set $\epsilon:=1/2000$, $y_j:=0.007+0.0015j$ for $0\le j\le28$. On all 34 sites let $m_j$ be the sum of $\lceil t(p)/\epsilon\rceil$ over primes of lengths at least $y_j$. Use $(b,c,e)=(0.1798,0.25292,0.325858)$ or $(0.2,0.272938,0.346058)$ on the inner or outer range, respectively.
\end{definition}

\begin{definition}[Cutoffs]\label{def:profiles_cutoffs}
On $0.2133<s\le X$ use the inner range and on $X<s\le Y$ use the outer range. For $0\le j<28$ put $B_j:=\lfloor\max(b,\min(c-1.5y_{j+1},e-3y_{j+1}))/\epsilon\rfloor$. Require $m_j\le B_j$ on the indicated range.
\end{definition}

\begin{definition}[Discarded roots]\label{def:profiles_discarded_roots}
Write $\mathcal R$ for failure of Definition~\ref{def:profiles_low_thresholds} or~\ref{def:profiles_cutoffs}. For $B=U,V$ put $T_B:=\mathbf1_{\mathcal R} F_B$. Write $B$ for the erasure of $F_B-T_B$ and $\Delta_B:=\widetilde B-B$. Let $\delta_V,\delta_U,\delta_-$ be the full squared norms of $T_V,T_U,T_V-T_U$.
\end{definition}

\begin{lemma}[Supports]\label{lem:profiles_supports}
The erasures of Definition~\ref{def:profiles_discarded_roots} satisfy the support conditions of Theorem~\ref{thm:prefix_prime_inequality}.
\end{lemma}
\begin{proof}
We have $X<3189d$ and $Y=3477d$. On a test interval $[y_j,y_{j+1})$ any retained sum is at most $\epsilon m_j$, and the threshold decreases with $y$. At and above $0.049$ use $B_{27}\epsilon\le b$ and monotonicity. The inner thresholds imply the outer thresholds. Below $0.007$ use Definition~\ref{def:profiles_low_thresholds} directly. For a retained total above $0.2133$ or $0.23698$, respectively, the full total is above that threshold as well. Thus Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_outer_roots} hold. Boundedness follows from Lemma~\ref{lem:profiles_one_coordinate} and the bounded profiles.
\end{proof}

\begin{definition}[Projection]\label{def:profiles_projection}
On a retained root put $H_V:=\widetilde U-G\widetilde V$ and $H_U:=\widetilde V-(1+A)\widetilde U$. Let $P_V^*,P_U^*$ be the integrals over discarded full roots of the sum over deletions of these squares, restricting the second integral to $s\le X$.
\end{definition}

\begin{lemma}[Five bounds]\label{lem:profiles_projection_limits}
The quantities in Definitions~\ref{def:profiles_discarded_roots} and~\ref{def:profiles_projection} have limits. In a projection one may use the coefficient rows $h_V:=E^U-GE^V$, $h_U:=E^V-(1+A)E^U$.
\end{lemma}
\begin{proof}
Fix a positive threshold $y$. Split each coordinate into lengths $u$ from primes below $y$ and a list of prime lengths in $[y,a]$. The measure of the first part converges to a density $\rho_y(u)$ with $0\le\rho_y\le1$. Indeed inclusion and exclusion of primes above $y$ from the unbounded prime range terminates after $\lfloor Y/y\rfloor$ primes. Each limiting term is a convolution of Lebesgue measure with the prime measures of Lemma~\ref{lem:profiles_one_coordinate}, divided by the factorial of the number selected. Domination by Lebesgue measure follows before taking limits. The lists in $[y,a]$ then have measure $\prod dv_i/v_i$ divided by their factorial, independently of the first part, with the restriction on the total retained. Repetitions cost $o(1)$ by Lemma~\ref{lem:profiles_one_coordinate}.

Take $y=2\cdot10^{-6}$. The tests of Definition~\ref{def:profiles_low_thresholds} need only the endpoints, the one-sided limits and the finitely many listed lengths because the tail is constant between jumps. On fixing list sizes and their order, the boundaries of the nonconstant comparisons are contained in finitely many null hyperplanes. Constant comparisons such as rounded sums are fixed inside the associated cells. This proves convergence of all three full norms.

For the erasures of Definition~\ref{def:profiles_unrestricted_functions} insert the capped measure of Lemma~\ref{lem:profiles_one_coordinate}. Exclusion of primes of a retained root changes the insertion mass by at most a constant times $\sum_{p\mid r}1/(p-1)$, whose average is $o(1)$ by the repeated prime estimate of Lemma~\ref{lem:profiles_one_coordinate}. Convergence of distribution functions to the continuous limiting distribution is uniform on $[0,Y]$. The translated hats times $P_i$ have uniformly bounded variation, so the one-coordinate integrals converge uniformly before coprimality. The two bounded charge functions have finitely many jumps. This proves the last assertion and both remaining limits.
\end{proof}

\begin{definition}[Lower range]\label{def:profiles_lower_range}
Put $y=0.007(25/27)^j$ for $1\le j\le107$ and $\sigma:=15/y$. Define
\[
 M_i(y):=\int_0^Y e^{-\sigma t}P_i(t)^2 dt+\frac1{15}\int_y^Y P_i(t)^2 dt .
\]
\end{definition}

\begin{lemma}[Small primes]\label{lem:profiles_small_primes}
With $u$ the sum of lengths below $y$ in one coordinate, its limiting integral of $e^{-\sigma u}P_i(t)^2$ for $t\le Y$ is at most $M_i(y)$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:profiles_projection_limits} drop the cap on listed primes. Their sum has an atom of mass one at zero and a density $v(t)$ on $t\ge y$. Multiplying a list density by its total length and distinguishing one member gives $tv(t)=1+\int_y^{t-y}v(r) dr$, interpreting an empty integral as zero. Thus $v(t)\le1/y$ by induction in intervals of length $y$. For the atom use $\rho_y\le1$. For the rest bound the tilted density at total $t\ge y$ by $\int_0^\infty e^{-\sigma u}du/y=1/15$. These are the two terms of Definition~\ref{def:profiles_lower_range}.
\end{proof}

\begin{definition}[Row bounds]\label{def:profiles_row_bounds}
Let $v_i,u_i$ be the maxima of the absolute knot entries for $V,U$. Use the five rows $v,u,v+u,0.55u+1.84v,0.55v+1.41u$ in the order $\delta_V,\delta_U,\delta_-,P_V^*,P_U^*$.
\end{definition}

\begin{lemma}[Low losses]\label{lem:profiles_low_losses}
Failures in Definition~\ref{def:profiles_low_thresholds} cost at most $(14,12,51,264,159)10^{-9}$ in the order of Definition~\ref{def:profiles_row_bounds}, up to $o(1)$.
\end{lemma}
\begin{proof}
At a violation in $[y,27y/25]$ the sum below $y$ after some deletion is below $1.5(27/25)y$ by the maximum involving $s'$ in Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_outer_roots}. The 107 intervals cover the range since $0.007(25/27)^{107}<2\cdot10^{-6}$. Bound the indicator for that deletion by $e^{24.3}$ times the product of the 33 tilts in Lemma~\ref{lem:profiles_small_primes}.

The first three rows of Definition~\ref{def:profiles_row_bounds} bound the relevant coefficients directly. By Lemma~\ref{lem:profiles_coordinate_bounds}, $\int_0^Y P_i\le\sqrt{1.04Y}<0.55$. On the positive supports the charge integers give $A(s)(X-s)<0.02850$ and $G(s)(Y-s)<0.06102$ by using the left endpoints. With $P_i<30$ these imply the other two rows.

For any of the five rows $b$ write $R_j:=\sum_i b_i M_i(y)^j$. For fixed $y$ write $E$ for the bound summed over possible failing deletions.
We have
\[
 E\le 34e^{24.3}
 \begin{cases}
 1.04R_{16.5}^2 &\text{for the first three},\\
 Y R_{16.5}^2+33(1.04)(y+Y)R_{16}^2/15 &\text{for the other two}.
 \end{cases}
\]
The first step follows from counting the 34 choices of deleted site and applying the corresponding row bounds.
The first bound uses the triangle inequality in the tilted square norm with Lemmas~\ref{lem:profiles_coordinate_bounds} and~\ref{lem:profiles_small_primes}. For the second, the projection may omit the failing coordinate, giving mass at most $Y$. Otherwise there are 32 tilted profile coordinates, one untilted profile coordinate and the omitted tilted coordinate of mass at most $(y+Y)/15$ by the proof of Lemma~\ref{lem:profiles_small_primes}.

Evaluate the first integral of Definition~\ref{def:profiles_lower_range} on intervals of length $y/1500$ through $1000y/1500$. Use the left value of $P_i^2$ and integrate the exponential exactly. Bound the rest by $900e^{-10}/\sigma$. For the second use left endpoints $y(1.005)^l$ below $Y$ and the full lengths to the next points. Lemma~\ref{lem:profiles_coordinate_bounds} justifies the upper sums. Adding the 107 estimates and rounding upward in units of $10^{-9}$ gives the claimed integers.
\end{proof}

\begin{definition}[First failure]\label{def:profiles_first_failure}
Put $B_{-1}:=615$, $I_j:=\{B_j+1,\ldots,B_{j-1}\}$ and $l:=15+3j$. Set $\beta_{mk}:=[z^m](\sum_{r=l}^{297}z^r\log(r/(r-1)))^k/k!$.
\end{definition}

\begin{lemma}[Positive majorization]\label{lem:profiles_positive_majorization}
A first failure at $j$ has $m_j\in I_j$. In coordinates of mark $m$ the limiting measure is bounded above by $\sum_k\beta_{mk}\mathbf1_{t\ge(m-k)\epsilon} dt$.
\end{lemma}
\begin{proof}
The sequence $m_j$ is nonincreasing. Every prime counted has length at least $14\epsilon$, so $m_j\epsilon\le(15/14)Y<615\epsilon$. This proves the first assertion. For the second use Lemma~\ref{lem:profiles_projection_limits} with threshold $y_j$. Drop the small-part density to its upper bound one. A list of $k$ rounded indices summing to $m$ has total at least $(m-k)\epsilon$. In a bin indexed by $r$ the measure is at most $\log(r/(r-1))$, including the last partial bin. Integrating the list in its bins yields Definition~\ref{def:profiles_first_failure}. Apply this domination to a nonnegative square before expanding in the rows.
\end{proof}

\begin{definition}[Marked transform]\label{def:profiles_marked_transform}
Put $\nu:=177$, $\tau:=0.16$, $\omega:=2\pi/\tau$, $z_p:=\nu+ip\omega$ and $b_{mk}:=\beta_{mk}e^{\nu k\epsilon}$. Use $0\le m\le615$ and $r:=(m-k)\epsilon<0.287$. For rows $i,i'$ put
\[
 Z_p(m):=\sum_k b_{mk}e^{-ip\omega r}
 \int_r^{0.287}e^{-z_p(t-r)}P_i(t)P_{i'}(t) dt .
\]
\end{definition}

\begin{definition}[Coefficient sums]\label{def:profiles_coefficient_sums}
Put $W(m):=\sum_k b_{mk}/\nu$ with the same ranges. For $E=X,Y$ use the respective cutoffs. For each $p$ let $C_{p,E},D_{p,E}$ be the sums over $j$ and $m\in I_j$ of $e^{\nu(E-m\epsilon)}$ times coefficient $m$ of $Z_p^{34},W Z_p^{33}$ respectively, modulo $z^{1024}-1$.
\end{definition}

\begin{definition}[Periodic sums]\label{def:profiles_periodic_sums}
Let $C_E(s):=\tau^{-1}\sum_p C_{p,E}e^{ip\omega s}$ and define $D_E(s)$ in the same way. For a row $b$ use $\langle b,C_E b\rangle:=\sum_{i,i'}b_i b_{i'}(C_E)_{ii'}$ and the analogous convention for $D_E$.
\end{definition}

\begin{definition}[Full bounds]\label{def:profiles_full_bounds}
Take the two intervals $J_X:=(0.2133,X]$, $J_Y:=(X,Y]$. Write $L(b):=\sum_E\int_{J_E}e^{\nu(s-E)}\langle b,C_E b\rangle ds$.
\end{definition}

\begin{lemma}[Fourier tails]\label{lem:profiles_fourier_tails}
Truncating either series of Definition~\ref{def:profiles_periodic_sums} to $|p|\le256$ costs less than $1.82\cdot10^{-16}$ per entry.
\end{lemma}
\begin{proof}
In each of the 28 rows of Definition~\ref{def:profiles_first_failure} compute the powers by multiplication, dividing by $k$ at the $k$th step and stopping when $kl>615$.
We have
\[
 \sum_{m,k} b_{mk}<27,
 \max_i\sum_{m,k} b_{mk} P_i((m-k)\epsilon)^2<750.
\]
The first step follows from outward summation of the nonnegative coefficients with the stated stopping rule.
The sums use the ranges of Definition~\ref{def:profiles_marked_transform}. By Lemma~\ref{lem:profiles_coordinate_bounds} the weighted integrand in that definition is decreasing. Its endpoints and total variation give $\sum_m|Z_p(m)|\le1500/(|p|\omega)$ for $p\ne0$ by Cauchy--Schwarz on the rows. Also $\sum_m W(m)<27/177$. At most 160 marks occur in each $I_j$, and $E-m\epsilon<0.087$ for every selected mark. Let $E_n$ denote the contribution of the tail.
We have
\[
 |E_n|\le \frac{2\cdot28\cdot160}{\tau}e^{0.087\nu}
 \frac{256}{n-1}(\frac{1500}{256\omega})^n
 \begin{cases}1&n=34,\\27/177&n=33.\end{cases}
\]
The first step follows from taking absolute values before cyclic convolution and inserting the bounds on the marked transforms.
For the sum over frequencies use the integral from 256 to infinity. Both values are below the claimed bound.
\end{proof}

\begin{lemma}[Full majorant]\label{lem:profiles_full_majorant}
For $b=A^V,A^U,A^V-A^U$, the corresponding rounded loss is at most $L(b)+o(1)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:profiles_full_bounds}. Multiply the single-site bound in Lemma~\ref{lem:profiles_positive_majorization} by $e^{-\nu(t-m\epsilon)}$ and restrict $t\le0.287$, which removes no relevant coordinate. Its transform against $P_iP_{i'}$ is Definition~\ref{def:profiles_marked_transform}. For each mark and length the matrix of integrands is a nonnegative multiple of a column times its transpose. Products entry by entry have the same property after integrating, since the columns multiply entry by entry before integration. Thus the matrix densities after convolution are positive semidefinite at every total.

Periodize the total length with period $\tau$ and the total mark with period 1024. The resulting densities include the desired densities and all added translates give nonnegative squares at the given row $b(s)$. The Fourier representation follows by integrating the 34 independent coordinates, with absolute convergence by Lemma~\ref{lem:profiles_fourier_tails}. Undo the tilt for the desired term with $e^{\nu(s-m\epsilon)}$. Its factor $e^{\nu(E-m\epsilon)}$ occurs in Definition~\ref{def:profiles_coefficient_sums}. Sum over the first failures of Lemma~\ref{lem:profiles_positive_majorization} and use Lemma~\ref{lem:profiles_projection_limits}.
\end{proof}

\begin{definition}[Projection bounds]\label{def:profiles_projection_bounds}
For the two rows set $L_V:=34\sum_E\int_0^E\langle h_V,D_Eh_V\rangle ds$ and $L_U:=34\int_0^X\langle h_U,D_Xh_U\rangle ds$.
\end{definition}

\begin{lemma}[Projected majorant]\label{lem:profiles_projected_majorant}
The two projected rounded losses are at most $L_V/\exp(1)+o(1)$ and $L_U/\exp(1)+o(1)$, respectively.
\end{lemma}
\begin{proof}
Use the integrals in Definition~\ref{def:profiles_projection_bounds}. At a projection write $s$ for the retained total and $t$ for the omitted length. Keep $s\le E$. For each $r=(m-k)\epsilon$ integrate the omitted coordinate of Lemma~\ref{lem:profiles_positive_majorization} first. Its available length is at most $(E-s-r)_+$. For any real $u$, $u_+\le e^{\nu u}/(\nu\exp(1))$ by maximizing $u e^{-\nu u}$ for $u\ge0$. Apply this at $u=E-s-r$. With the factors $e^{\nu m\epsilon}$ on the individual marks the omitted coordinate contributes $W(m)/\exp(1)$. The remaining 33 coordinates give $Z_p^{33}$. Periodization and positivity apply as in Lemma~\ref{lem:profiles_full_majorant}. There is no exponential left in $s$ because the length bound supplies the tilt. Use both ranges for $V$ and only the inner range for $U$, then sum the 34 equal bounds.
\end{proof}

\begin{lemma}[Grid calculation]\label{lem:profiles_grid_calculation}
The rounded losses, with the projected two multiplied by $\exp(1)$, are bounded above by $(3179.2,1116.8,2677.1,76331.8,5839.4)10^{-9}+o(1)$.
\end{lemma}
\begin{proof}
On each cell of length $\epsilon$ between zero and $0.287$ use 32 Gauss--Legendre nodes for the seven monomials of Lemma~\ref{lem:profiles_transform_evaluation} with $B^2$, the squared common constant and the exponential $e^{-\lambda t}$. Include $e^{-z_p(t-t_0)}$ at left endpoint $t_0$. On the disk of radius $R$ the absolute value of each resulting function is below $10^{13}$ by substitution of $|p|\le256$. Thus the integration error on the cell is below $10^{11}(0.00025/R)^{64}<10^{-32}$ by exactness through degree 63. Sum the cells backwards with ratio $e^{-z_p\epsilon}$ and insert the phase and coefficients of Definition~\ref{def:profiles_marked_transform}. Use the 1024 roots of unity to multiply the mark polynomials of Definition~\ref{def:profiles_coefficient_sums}. For each row pair the absolute coefficient sum after division by $\tau$ is below 1000 for each of $C_X,C_Y,D_X,D_X+D_Y$ through frequency 256.

Evaluate the truncated series on the periodic grid of 4096 points. Interpolate as in Lemma~\ref{lem:profiles_convolution_error} with 32 nodes. The error per entry is at most $33000(\pi/16)^{32}<10^{-18}$. Apply Definition~\ref{def:profiles_grids} to Lemmas~\ref{lem:profiles_full_majorant} and~\ref{lem:profiles_projected_majorant}. On the complex disks the series are bounded by $1000e^{256\omega R}$ and each row entry by $4\cdot10^7$ by Lemma~\ref{lem:profiles_integral_enclosures} and the maximum charge below 741. The additional exponential is bounded by $e^{\nu R}$. The Gauss error in each total is below $10^{-16}$ by the degree 35 bound of Lemma~\ref{lem:profiles_integral_enclosures}.

The finite sums before the three analytic allowances, rounded up to multiples of $10^{-12}$, are $10^{-12}(3179083,1116604,2676954,76331618,5839239)$.
Here the two $D$ contributions for $V$ use $D_X+D_Y$ on $[0,X]$. Extending the $D_X$ integral to $Y$ also gives an upper bound by positivity of the full series. The knot maxima in Definition~\ref{def:profiles_row_bounds} satisfy $\sum_i v_i<47$, $\sum_i u_i<35$. Each of its five rows sums to less than 110. Let $E$ denote the total analytic error in a column.
We have
\[
 |E|\le 2\cdot34Y(110)^2(1.82\cdot10^{-16}+10^{-18})+10^{-16}<10^{-10}.
\]
The first step follows from summing the error bounds with the two row sums and 34 choices of deletion.
Use Lemma~\ref{lem:profiles_fourier_tails} for the two series and add the interpolation and Gauss errors. The asserted upper bounds follow.
\end{proof}

\begin{lemma}[Discarded mass]\label{lem:profiles_discarded_mass}
In billionths the five quantities in Definition~\ref{def:profiles_row_bounds} are bounded by $3194$, $1129$, $2729$, $28360$ and $2310$, respectively, up to $o(1)$.
\end{lemma}
\begin{proof}
The two contributions to each bound are given in Table~\ref{tab:values_bounds}.
Split the integrals of nonnegative squares over the union in Definition~\ref{def:profiles_discarded_roots}. Use $1/\exp(1)<0.368$ for the last two entries of Lemma~\ref{lem:profiles_grid_calculation} by the exponential series. Add Lemma~\ref{lem:profiles_low_losses} and round up in billionths.
\end{proof}

\begin{lemma}[Restriction loss]\label{lem:profiles_restriction_loss}
We have $Q(\widetilde U,\widetilde V)-Q(U,V)\le0.000142361+o(1)$.
\end{lemma}
\begin{proof}
Expand Definition~\ref{def:profiles_charged_expression}. The linear part is $2(\Delta_V,H_V)_x+2(\Delta_U,H_U)_x$. Write each as an integral on the full root by Definition~\ref{def:profiles_unrestricted_functions}, summing over the omitted coordinate. Apply Cauchy--Schwarz on the discarded roots separately at full totals through $Y,X$, respectively. The squared norm of the repeated full profile is 34 times its discarded mass. The other squared norm is the corresponding projection in Definition~\ref{def:profiles_projection}. Write $E$ for the linear part.
We have
\[
 |E|\le 2\sqrt{34\delta_V P_V^*}+2\sqrt{34\delta_U P_U^*}
 \le0.000129824704 .
\]
The first step follows from Lemma~\ref{lem:profiles_discarded_mass} and Cauchy--Schwarz on the two projected rows.
The quadratic part is $\|\Delta_V-\Delta_U\|_x^2+(A\Delta_U,\Delta_U)_x+((G-1)\Delta_V,\Delta_V)_x$. For the first term apply insertion Cauchy--Schwarz with weights $t+0.002$ and its reciprocal as in Lemma~\ref{lem:signed_square_cauchy_bound}. The sum over the 34 sites gives a bound $(Y+34(0.002))\log(1+Y/0.002)\delta_-+o(1)<1.764\delta_-+o(1)$. For the other terms drop the negative square. At each retained total, insertion Cauchy--Schwarz costs at most $X-s$ or $Y-s$, respectively, up to $o(1)$ by Lemma~\ref{lem:profiles_one_coordinate}. The charge integers give $34A(s)(X-s)<0.969$ and $34G(s)(Y-s)<2.075$. Thus the quadratic part is at most $0.000012535507+o(1)$ by Lemma~\ref{lem:profiles_discarded_mass}. Adding the linear bound gives the conclusion.
\end{proof}

\begin{theorem}[Restricted prime sum]\label{thm:profiles_restricted_prime_sum}
For fixed admissible shifts, $Q_\pi(U,V)\ge0.9553671+o(1)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:profiles_supports}, Theorem~\ref{thm:prefix_prime_inequality} and Lemma~\ref{lem:prefix_fixed_table} apply with the upper charges of Definition~\ref{def:profiles_forms}.
We have
\[
 Q_\pi(U,V)\ge0.9555153625858655-0.000142361-0.000005874+o(1)
 \ge0.9553671+o(1).
\]
The first step follows from Lemmas~\ref{lem:profiles_unrestricted_comparison} and~\ref{lem:profiles_restriction_loss} and Theorem~\ref{thm:prefix_prime_inequality}. The last step is subtraction.
\end{proof}

\begin{definition}[Average]\label{def:profiles_average}
Use nonnegative smooth $g$ supported in $(1,2)$ of integral one. Let $\langle f\rangle_x$ be $W_0 b_1^{34}/x$ times the sum of $g(n/x)f(n)$ for $n\equiv c\bmod W_0$. Write $\lambda_{p,j}:=(1-p\mathbf1_{p\mid n+h_j})/(p-1)$.
\end{definition}

\begin{definition}[Full sums]\label{def:profiles_full_sums}
Put $D(F):=b_1^{-34}\sum_{\mathbf r} F(\mathbf r)\prod_j\prod_{p\mid r_j}\lambda_{p,j}$. For the two blocks take $y:=(D(F_V),D(F_V-F_U))^\top$ and $v:=(D(T_V),D(T_V-T_U))^\top$.
\end{definition}

\begin{definition}[Auxiliary divisors]\label{def:profiles_auxiliary_divisors}
Put $a_k:=(15,29,45,63,87,113,148)_k/1000$ starting at zero. For site $j$ put $K_j(a_k):=\sum_{d\mid n+h_j,\ (d,W_0)=1}\mu(d)(a_k-t(d))_+$. Use $B_j(k):=(K_j(a_k)-c_k)/(0.4a_k)$ with the centers in Table~\ref{tab:values_lists} in units of $10^{-12}$.
\end{definition}

\begin{definition}[Assignments]\label{def:profiles_assignments}
For each list $\ell=(k_1,\ldots,k_m)$ in Table~\ref{tab:values_lists} let $b_\ell$ be the sum of $\prod_{r=1}^m B_{j_r}(k_r)$ over ordered distinct sites, divided by the listed normalizer $g_m$ in units $10^{-15}$. The first list is empty with $g_0=1$.
\end{definition}

\begin{definition}[Weight]\label{def:profiles_weight}
In units $10^{-14}$ use the symmetric $M$ and skew $S$ of Tables~\ref{tab:values_symmetric_matrix} and~\ref{tab:values_skew_symmetric_matrix}, of orders 98 and 48. Put $Z:=y\otimes b$, $w_x:=(Z,v)^\top M(Z,v)$ with stacked columns, $w_x^0:=(Z,0)^\top M(Z,0)$ and $J_x^0:=\langle w_x^0\rangle_x$.
\end{definition}

\begin{lemma}[Pointwise inequalities]\label{lem:profiles_pointwise_inequalities}
We have $w_x\ge0$ and $w_x\ge(y_1-v_1)^2-(y_2-v_2)^2$.
\end{lemma}
\begin{proof}
Let $e_i$ be coordinate columns numbered from one and $S_*$ the matrix with blocks $S,-S$ at $(1,2),(2,1)$ in the first 96 positions and zeros elsewhere. Put $d_1=e_1-e_{97}$ and $d_2=e_{49}-e_{98}$. Test the integer matrices $10^{14}M$ and $10^{14}(M-S_*-d_1d_1^\top+d_2d_2^\top)$. For each matrix use $d=1$ initially. At pivot $k$ replace each trailing entry $a_{ij}$ by $(a_{kk}a_{ij}-a_{ik}a_{kj})/d$, then replace $d$ by the old pivot. These are the successive bordered minors by the determinant identity for a Schur complement. All divisions are exact and the numbers of strictly positive pivots are 98 and 98. Thus both matrices are positive definite. The term with $S_*$ vanishes since $b^\top S b=0$. The two first coordinates of the blocks are $y_1,y_2$ by Definition~\ref{def:profiles_assignments}. This proves both claims.
\end{proof}

\begin{lemma}[Ordinary sampling]\label{lem:profiles_ordinary_sampling}
In $\langle w_x\rangle_x$ and $J_x^0$ one may use independent uniform residues at primes $w<p\le x^a$, with the factor $b_1^{34}$ and error $o(1)$.
\end{lemma}
\begin{proof}
Each list has length at most five and total truncation at most $0.213$ by summing its lengths. Expand the finite sums of Definitions~\ref{def:profiles_full_sums}--\ref{def:profiles_weight} and each prime numerator. Two full roots and two lists use moduli with least common multiple at most $x^{2Y+2(0.213)}=x^{0.9992}$. Each nonzero congruence term has mean its local probability plus $O_g(W_0/x)$ before the normalization $b_1^{34}$ by summation on an arithmetic progression. For large $x$ the shifts are distinct at all remaining primes.

There are at most $x^{0.9992+o(1)}$ terms counted with the absolute coefficients. Indeed factor assignments to a fixed number of sites and expansions of the local numerators cost bounded powers of divisor functions. The products of the two roots and the auxiliary divisors have the indicated size bounds. Each factor $p/(p-1)$ costs at most 2. The elementary bound $\tau(n)^C\ll_\epsilon n^\epsilon$ for fixed $C$ follows by separating the finitely many primes below $2^{C/\epsilon}$ and bounding their local ratios. Since $W_0b_1^{34}=x^{o(1)}$, the total discrepancy tends to zero.
\end{proof}

\begin{lemma}[Bare sums]\label{lem:profiles_bare_sums}
For $F,H$ among the four full profiles in Definitions~\ref{def:profiles_unrestricted_functions} and~\ref{def:profiles_discarded_roots} we have $\langle D(F)D(H)\rangle_x=\int FH+o(1)$ in the measure of Definition~\ref{def:profiles_measure}.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{lem:profiles_ordinary_sampling} without auxiliary divisors. At a prime appearing once the mean is zero. With identical assignments on both sides the local mean is $1/(p-1)$. With different sites the mean is $-1/(p-1)^2$ by distinctness of the shifts. The sum with any disagreement is $o(1)$ after normalization by $b_1^{34}$, by bounding the matched factors with Lemma~\ref{lem:profiles_one_coordinate} and summing the remaining absolute local factors with $\prod_{p>w}(1+34^2/(p-1)^2)-1=o(1)$. The matched assignments give the stated integral.
\end{proof}

\begin{theorem}[Ordinary correction]\label{thm:profiles_ordinary_correction}
The difference $\langle w_x\rangle_x-J_x^0$ has a limit in $[0,0.000356444]$.
\end{theorem}
\begin{proof}
In the last two columns the first 96 entries vanish outside rows 1 and 49. Let $R$ be the two rows of that rectangular block and $N$ the lower square of order two. On the discarded set the full column for $v$ equals that for $y$ because the mask is common. Elsewhere it vanishes. Thus Lemma~\ref{lem:profiles_bare_sums} gives the integral on the discarded set for the matrix $N+R+R^\top$ acting on $(F_V,F_V-F_U)^\top$. In the order of Definition~\ref{def:profiles_discarded_roots} the coefficients of the three squares are $10^{-14}(4741397767397687,6392829712585109,4867273075863209)$.
Indeed if the off-diagonal entry is $b$ and the diagonal entries are $d,e$, the coefficients are $d+b,-b,e+b$. Lemma~\ref{lem:profiles_projection_limits} gives the limits and the dot product with Lemma~\ref{lem:profiles_discarded_mass} is below $0.000356443175$. All coefficients are positive.
\end{proof}

\begin{definition}[Local factors]\label{def:profiles_local_factors}
In the residue model of Lemma~\ref{lem:profiles_ordinary_sampling} take products over $w<p\le x^a$, and write $t_p:=t(p)$. At one site put
\[
 Z_j(r):=b_1^{-1/2}\prod_p(1+e^{irt_p}\lambda_{p,j}),
 V_j(z):=\prod_{p\mid n+h_j}(1-e^{-zt_p}).
\]
\end{definition}

\begin{definition}[Local size]\label{def:profiles_local_size}
Put $N_x(r,u):=\|Z_j(r)V_j(1+iu)\|_2$ in the residue model. Use $m(t):=\min(1+|t|,L)$ and $d_x(t):=b_1^{-1}\exp(\sum_p \cos(tt_p)/p)$ over the primes of Definition~\ref{def:profiles_local_factors}.
\end{definition}

\begin{lemma}[Frequency estimates]\label{lem:profiles_frequency_estimates}
For fixed $C>0$ and $|t|\le L^C$ the quantity $d_x(t)m(t)$ and its reciprocal are $O((\log L)^{O_C(1)})$. For $|t|\le L^{1/2}$ they are bounded.
\end{lemma}
\begin{proof}
For $|t|\le L^{1/2}$ replace $\cos(tt_p)$ by 1 at primes up to $w$, with bounded total error. In the unrestricted prime sum one may insert $p^{-1/L}$ and extend to infinity for bounded error by the prime estimate of Lemma~\ref{lem:profiles_one_coordinate}, summing over intervals of length one in $t_p$ beyond $a$. Higher prime powers in the Euler product cost $O(1)$. Since $\sum_{p\le w}1/p=-\log(\varphi(W_0)/W_0)+O(1)$, the resulting comparison for $d_x(t)$ is $|\zeta(1+(1+it)/L)|/L$ up to constant factors. Without the small frequency condition the omitted primes cost factors at most $\exp(O(\sum_{p\le w}1/p))\ll(\log L)^{O(1)}$.

For completeness, summing $n^{-s}$ against the integer part function gives $\zeta(s)=1/(s-1)+O(1)$ near 1. Away from the pole, for $1<\sigma\le2$ and $|v|$ bounded below by a fixed positive constant, truncation at $H=(2+|v|)^2$ gives $|\zeta(\sigma+iv)|\ll\log H$ and $|\zeta'(\sigma+iv)|\ll(\log H)^2$. Indeed the integral after $H$ is $H^{1-s}/(s-1)$ and the floor error is $O((1+|s|)H^{-\sigma})$. Differentiation costs $O(\log H)$ more.

The inequality $3+4\cos t+\cos(2t)\ge0$ in the Euler product gives $|\zeta(\sigma+iv)|^4\ge\zeta(\sigma)^{-3}/|\zeta(\sigma+2iv)|$. Use $\sigma-1\ge c_1(\log H)^{-12}$ to get a lower bound $\gg c_1^{3/4}(\log H)^{-37/4}$ for the modulus. For smaller $\sigma-1$ transfer the boundary value by the derivative bound. The cost is $O(c_1(\log H)^{-10})$, absorbed by taking $c_1$ sufficiently small. Substitution of $v=t/L$ proves the lemma.
\end{proof}

\begin{lemma}[Triangular factors]\label{lem:profiles_triangular_factors}
For $|r|\le L^C$, $\int N_x(r,u)/(1+u^2)du\ll(\log L)^{O_C(1)}$. For $|r|\le L^{1/4}$ the integral is $O(\log(2+|r|))$.
\end{lemma}
\begin{proof}
At $p\mid n+h_j$ the root factor equals $1-e^{irt_p}$. The local change in its squared expectation from including $V_j$ is $\frac{(2-2\cos(rt_p))(e^{-2t_p}-2e^{-t_p}\cos(ut_p))}{p}$.
Dropping the two decays in this change costs $O(\sum_p t_p/p)=O(1)$ in the logarithm by Lemma~\ref{lem:profiles_one_coordinate}. The quadratic errors in taking logarithms are summable.
We have
\[
 N_x(r,u)\ll\frac{d_x(u+r)d_x(u-r)}{d_x(r)d_x(u)^2}.
\]
The first step follows from expanding the cosines and using the bounded unmodified norm.
Here $d_x(0)\asymp1$ by Lemma~\ref{lem:profiles_frequency_estimates}. The unmodified squared norm is $\prod_p(1+1/(p-1))/b_1\asymp1$ by the same estimate. The trivial bound from the local products is $N_x(r,u)\ll L^{10}$ uniformly. Thus $|u|>L^{C+20}$ is negligible.

On the remaining range use Lemma~\ref{lem:profiles_frequency_estimates}. Let $E$ denote the integrand.
We have
\[
 |E|\ll (\log L)^{O(1)}\frac{m(r)}{m(u+r)m(u-r)}\min(4,4L^2/(1+u^2)).
\]
The first step follows from the preceding frequency estimate, allowing powers of $\log L$.
For $|u|\le4L$, at least one denominator is at least $m(r)$. Integrating the other reciprocal costs $O(\log L)$. Beyond $4L$ the same conclusion holds on the two intervals $|u\pm r|\le L$. Elsewhere both denominators equal $L$ and the decay is integrable with total $O(1)$.

For $|r|\le L^{1/4}$ use the uniform part of Lemma~\ref{lem:profiles_frequency_estimates} through $|u|\le L^{1/2}/2$. Up to $2+2|r|$ the same reciprocal integral costs $O(\log(2+|r|))$. Beyond this point use $O((1+|r|)/u^2)$, with the logarithmic loss only above $L^{1/2}/2$. This gives the result and uniform integrability in $u$ for bounded $r$.
\end{proof}

\begin{definition}[Capped density]\label{def:profiles_capped_density}
Let $\rho_a$ be the density without primes above length $a$ as in Lemma~\ref{lem:profiles_projection_limits}, on each bounded interval. Put $D_0(h):=\int_0^\infty e^{iht}\rho_a(t) dt$.
\end{definition}

\begin{definition}[Single-site functional]\label{def:profiles_single_site_functional}
For at most two variables of real part one put
\[
 \mathcal L(r,s;\mathcal Z):=D_0(r+s)
 \exp(\int_0^a
 \frac{(1-e^{irt})(1-e^{ist})}{t}
 (\prod_{z\in\mathcal Z}(1-e^{-zt})-1)dt).
\]
\end{definition}

\begin{definition}[Probe evaluation]\label{def:profiles_probe_evaluation}
To evaluate a site with uncentered factors at lengths $u$, use one variable $z=1+iv$ for each factor in Definition~\ref{def:profiles_single_site_functional} and integrate with $e^{uz}dv/(2\pi z^2)$. For centered factors extend by linearity according to Definition~\ref{def:profiles_auxiliary_divisors}.
\end{definition}

\begin{lemma}[Local limit]\label{lem:profiles_local_limit}
For fixed root frequencies the joint expectations of the two local root factors per site with any two assigned lists converge to the product of Definitions~\ref{def:profiles_single_site_functional}--\ref{def:profiles_probe_evaluation}.
\end{lemma}
\begin{proof}
Take the density in Definition~\ref{def:profiles_capped_density}. First keep the auxiliary frequencies fixed. For one prime the two unmodified root factors have mean $1+e^{i(r+s)t_p}/(p-1)$. Including the auxiliary products adds $\frac{(1-e^{irt_p})(1-e^{ist_p})}{p} (\prod_{z\in\mathcal Z}(1-e^{-zt_p})-1)$.
After dividing by the unmodified factor, taking logarithms has total error $O(\sum_{p>w}p^{-2})=o(1)$ beyond this addition. Lemma~\ref{lem:profiles_one_coordinate} gives the exponent in Definition~\ref{def:profiles_single_site_functional}. Near zero the numerator has at least two powers of $t_p$ and the bound of Lemma~\ref{lem:profiles_one_coordinate} applies. For the unmodified product, expansion gives the one-coordinate transform. Its tails are uniformly small since $\prod_p(1+e^{t_p}/(p-1))/b_1\ll1$ by Lemmas~\ref{lem:profiles_one_coordinate} and~\ref{lem:profiles_frequency_estimates}. This proves the asserted integral for $D_0$ by Lemma~\ref{lem:profiles_projection_limits} on increasing compact intervals.

For simultaneous sites, an unnormalized prime factor takes its generic value $1+O(1/p)$ away from at most 34 distinct residues and is bounded on those residues. The simultaneous expectation and the product of site expectations differ by $O(1/p^2)$, by expanding in indicators of the distinct residues. Each expectation is $1+O(1/p)$, so the product incurs relative error $O(\sum_{p>w}p^{-2})$ uniformly in the frequencies. The same comparison permits expansion over roots independently at the sites. Restoring squarefree product across sites removes local terms containing two root primes on the same side. Their expectation is $O(1/p^2)$ since at most one site is exceptional at a time.

Finally $\int_{\mathbb R} e^{(u-t)(1+iv)}dv/(2\pi(1+iv)^2)=(u-t)_+$ by Fourier inversion of $x_+e^{-x}$. Expanding $V_j$ gives Definition~\ref{def:profiles_auxiliary_divisors}, since $a_k<a$. At a site with two auxiliary variables use Cauchy--Schwarz with one root and one variable on each side. With one variable use the bounded unmodified norm on the other side. Lemma~\ref{lem:profiles_triangular_factors} permits both integrations by uniform tail control. This proves the claim.
\end{proof}

\begin{definition}[Two frequencies]\label{def:profiles_two_frequencies}
Put $\xi:=-ir$, $\eta:=-is$, $h:=\xi+\eta$, $C_u:=\int_0^u e^{-\xi t-\eta(u-t)} dt$ and $F_u:=C_u+h\int_0^u C_t dt$. For lengths $u,v$ set
\[
 F_{u,v}:=F_u F_v+\xi\eta\int_0^{\min(u,v)}
 F_{u-t}F_{v-t}\int_0^t e^{-h l} dl dt .
\]
\end{definition}

\begin{lemma}[Coincident sites]\label{lem:profiles_coincident_sites}
With no auxiliary factor, one factor or two uncentered factors, the site values are $D_0(r+s)$ times $1,F_u,F_{u,v}$, respectively.
\end{lemma}
\begin{proof}
In the exponential of Definition~\ref{def:profiles_single_site_functional} extend the upper endpoint to infinity. This leaves the integrals of Definition~\ref{def:profiles_probe_evaluation} unchanged. Indeed, expand the exponential of the added part into its absolutely convergent series. Each nonconstant product shifts at least one length down by more than $a$. Such an integral vanishes by the inversion in Lemma~\ref{lem:profiles_local_limit}. For this last assertion expand the original exponential too. Its terms have only nonnegative shifts. Termwise integration is allowed since the absolute integrals at fixed $r,s$ are dominated by the exponential of $3\int_0^\infty |1-e^{irt}||1-e^{ist}|e^{-t}dt/t$ times the integrable probe denominators.

For a single variable the extended multiplier is $R(z):=z(z+h)/((z+\xi)(z+\eta))$. This follows by differentiating the integral of a difference of two decaying exponentials divided by $t$, or integrating $1/u$ between their parameters. For two variables the expansion of the product inside Definition~\ref{def:profiles_single_site_functional} gives $R(z)R(z')/R(z+z')$.
We have
\[
 \frac{R(z)}{z^2}=\frac{1+h/z}{(z+\xi)(z+\eta)},
 \frac1{R(z+z')}=1+\frac{\xi\eta}{(z+z')(z+z'+h)} .
\]
The first step follows from the expression for $R$ and $h=\xi+\eta$.
The first identity gives $F_u$ by convolution of the two exponentials. The second adds a common shift $t$ with density $\xi\eta\int_0^t e^{-hl} dl$. Substitution gives Definition~\ref{def:profiles_two_frequencies}, including $h=0$ by continuity.
\end{proof}

\begin{definition}[Radial terms]\label{def:profiles_radial_terms}
Take a smooth compactly supported extension $\mathcal P_i$ agreeing with $P_i$ on $[0,Y+1]$. Use $\widehat f(t):=\int f(u)e^{-itu} du$. A radial row for the first block is $R=A_i^V$ and for the second is $R=A_i^V-A_i^U$.
\end{definition}

\begin{definition}[Site entries]\label{def:profiles_site_entries}
For rows $i,j$ integrate the centered value of Lemma~\ref{lem:profiles_coincident_sites} at $r+t,s+u$ with density $\widehat{\mathcal P}_i(t)\widehat{\mathcal P}_j(u) dt du/(2\pi)^2$. Denote the result by $B_{\ell,\ell'}(r,s)$ with each site label empty or a single index.
\end{definition}

\begin{definition}[Ordinary matrix]\label{def:profiles_ordinary_matrix}
For two entries of $Z$ take their assigned lists as in Definition~\ref{def:profiles_assignments}. For each pair of radial rows $R,S$ sum the products of the 34 site entries over the two assignments, dividing by both normalizers. Integrate against $\widehat R(r)\widehat S(s) dr ds/(2\pi)^2$ and sum over row pairs to give the entry of $\mathcal M$.
\end{definition}

\begin{lemma}[Counting assignments]\label{lem:profiles_counting_assignments}
For a partial matching of the two lists of lengths $m,n$ with $j$ matched pairs the multiplicity is $34!/(34-m-n+j)!$.
\end{lemma}
\begin{proof}
Match two positions precisely when their site indices agree. Since each list is injective on its positions, the union after identification has $m+n-j$ elements. Label the elements by distinct sites in order. The resulting falling factorial counts each assignment once, including repeated auxiliary labels. This applies without change to the empty lists.
\end{proof}

\begin{lemma}[Endpoint approximation]\label{lem:profiles_endpoint_approximation}
Smoothing the radial rows on scale $L^{-D}$ for sufficiently large fixed $D$ changes the residue mean of $w_x^0$ by $o(1)$.
\end{lemma}
\begin{proof}
Use convolution with a smooth probability density on $[-1,1]$ rescaled to the indicated width. Expand both roots and all auxiliary divisors.

At a prime used by any of them the absolute local expected product is at most $C/p$ for an absolute constant $C$. Indeed on a generic residue a lone root costs $1/(p-1)$, and the exceptional residues have total probability at most $34/p$.

Each triangular coefficient is bounded. Including the finitely many choices of membership per prime, the absolute sum is at most $L^{C_1}$ for a fixed $C_1$, by Lemma~\ref{lem:profiles_one_coordinate}. Away from the finitely many jumps the change in the hats is $O(L^{-D})$ by their bounded slopes.

Near a jump at $t_0>0$ group by the product $n$ on that side. The remaining absolute sum per $n$ is at most $L^{C_2}\tau_k(n)/n$ for some fixed integer $k$, since $n$ is squarefree and $k$ can dominate all local membership choices.
We have
\[
 \sum_{|t(n)-t_0|\le L^{-D}}\frac{\tau_k(n)}n
 \ll_k L^{k-1}(L^{1-D}+x^{-t_0/(2k)}).
\]
The first step follows from separating one large factor in the ordered $k$-fold divisor count.
Indeed one factor is at least $x^{t_0/(2k)}$. After fixing the others its harmonic sum is at most $2L^{1-D}+O(x^{-t_0/(2k)})$ by comparison with the logarithm. The other factors cost $O(L^{k-1})$. Choosing $D>C_1+C_2+k+3$ gives the assertion.
\end{proof}

\begin{lemma}[Integrability]\label{lem:profiles_integrability}
The matrix integrals of Definition~\ref{def:profiles_ordinary_matrix} converge absolutely. They give the limits of the corresponding ordinary products in $J_x^0$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:profiles_endpoint_approximation} and Fourier inversion in all rows. In each term there are at least 24 sites with no auxiliary divisor. For one such site the absolute expectation before coordinate integration is $O(d_x(r+s+t+u))$ by the local product in Lemma~\ref{lem:profiles_local_limit}. The other sites are bounded by the unmodified norm or by Lemma~\ref{lem:profiles_triangular_factors} after integration of their auxiliary variables. The relative comparison of Lemma~\ref{lem:profiles_local_limit} is uniform, so these bounds apply to the joint expectation as well.

Write $R_0:=1+\max(|r|,|s|)$. The factors $\widehat{\mathcal P}_i$ decrease faster than any inverse power by integration by parts. The smoothed radial transforms are bounded by $C_N(1+|r|)^{-1}(1+|r|L^{-D})^{-N}$ and the corresponding expression in $s$, by bounded variation and the fixed smooth density. All frequency ranges beyond $L^{2D+20}$ in the radial variables or $L^{1/8}$ in any coordinate increment have integral $o(1)$. To see this, before using any decay the local products cost at most a fixed power of $L$ uniformly in all frequencies, by $1+O(1/p)$ at each prime. Use arbitrary $N$ on the indicated tails and the $O(\log L)$ norms of the smoothed radial transforms.

In the remaining range, keep one unmodified site for decay and use the bounded norms at the other unmodified sites.

For $R_0\le L^{1/8}$ denote the integrand after integrating the coordinate increments by $E$.
We have
\[
 |E|\ll \frac{\log^{10}(2+R_0)}
 {(1+|r|)(1+|s|)(1+|r+s|)} .
\]
The first step follows from Lemmas~\ref{lem:profiles_frequency_estimates} and~\ref{lem:profiles_triangular_factors}.
Here $1+|r+s|\le(1+|r+s+t+u|)(1+|t|+|u|)$ absorbs the increments by rapid decay. At most ten auxiliary factors occur. For $R_0>L^{1/8}$ replace the numerator by $(\log L)^{C_3}$ and the last denominator by $m(r+s)$ using the general bounds of Lemmas~\ref{lem:profiles_frequency_estimates} and~\ref{lem:profiles_triangular_factors}. For $B\ge2$ the integral of the three reciprocal factors on $B\le R_0<2B$ is $O(\log(2B)/B+\log^2(2B)/L)$. Indeed take the larger radial variable of size comparable to $B$. Either the other variable or their sum has modulus at least a quarter of $B$, and the remaining reciprocal integrates logarithmically. For the saturated part use $1/m(t)\le1/(1+|t|)+1/L$.

The small-frequency majorant is integrable by dyadic summation with the unsaturated denominator. The large-frequency range through $L^{2D+20}$ has integral $o(1)$. Thus Lemma~\ref{lem:profiles_local_limit} and dominated convergence on increasing compact ranges give Definition~\ref{def:profiles_ordinary_matrix}. The extension in Definition~\ref{def:profiles_radial_terms} has no effect since the smoothed support has total at most $Y+1$.
\end{proof}

\begin{theorem}[Ordinary limit]\label{thm:profiles_ordinary_limit}
With $M_0$ the leading block of order 96, $J_x^0\to\operatorname{tr}(M_0\mathcal M)$ and $\lim\langle w_x\rangle_x\le\operatorname{tr}(M_0\mathcal M)+0.000356444$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:profiles_ordinary_sampling} to the two products of Definition~\ref{def:profiles_full_sums} multiplied by their assignments in Definition~\ref{def:profiles_assignments}. The normalization leaves one $b_1^{-1/2}$ per root factor per site as in Definition~\ref{def:profiles_local_factors}. Lemmas~\ref{lem:profiles_coincident_sites}--\ref{lem:profiles_integrability} evaluate all the entries with their multiplicities. Summing with the symmetric matrix of Definition~\ref{def:profiles_weight} gives the trace. Theorem~\ref{thm:profiles_ordinary_correction} supplies the remaining limit and its upper bound.
\end{proof}

\begin{definition}[Diagonal measures]\label{def:profiles_diagonal_measures}
Work on the nonnegative quadrant with additive convolution. Let $\Delta_t$ be the unit point mass at $(t,t)$, $D_*:=\int_0^\infty\Delta_t dt$ and $C_*:=\Delta_0-\int_a^Y\Delta_t dt/t$. Restrict the output of convolutions to $[0,Y]^2$.
\end{definition}

\begin{definition}[One length]\label{def:profiles_one_length}
Write $K_u$ for the measure of density $(\mathbf1_{x+y\le u}+\mathbf1_{|x-y|\le u})/2$. Write $R_u$ for the measure
\[
 \int_0^u(\delta_{(0,t)}-\tfrac12\delta_{(t,u-t)})dt
 +\tfrac12\int_0^\infty(\delta_{(t,t+u)}-\delta_{(t+u,t)})dt .
\]
\end{definition}

\begin{definition}[Two lengths]\label{def:profiles_two_lengths}
Denote reflection across the diagonal by a superscript $\top$. For $b=\min(u,v)$ set
\[
 K_{u,v}:=(R_u+R_u^\top)*K_v+
 \int_0^b(\Delta_0-\Delta_t)*R_{u-t}*R_{v-t}^\top dt .
\]
\end{definition}

\begin{lemma}[Real kernels]\label{lem:profiles_real_kernels}
The uncentered site measures on the square for zero, one and two lengths are $C_* * D_*$, $C_* * K_u$ and $C_* * K_{u,v}$, respectively.
\end{lemma}
\begin{proof}
For positive Laplace variables $\xi,\eta$ use $h,C_u,F_u,F_{u,v}$ of Definition~\ref{def:profiles_two_frequencies}. First take transforms on the whole quadrant, before the final restriction. The triangle $x+y\le u$ has transform $\int_0^u C_t dt$. In the remaining strip $|x-y|\le u\le x+y$ use $x=l+t$, $y=l+u-t$ with $l\ge0$ and $0\le t\le u$. The Jacobian is two and the density is one half. Thus the transform of $K_u$ is $F_u/h$. At fixed $y$, taking the derivative in $x$ of the two interval indicators, extended by zero, gives exactly $R_u$ including the boundary $x=0$. Its transform is $\xi F_u/h$ by integration by parts. The transpose has transform $\eta F_u/h$.

For the transform of Definition~\ref{def:profiles_two_lengths} use the preceding identities.
We have
\[
 \frac{F_u F_v}{h}+
 \frac{\xi\eta}{h^2}\int_0^b(1-e^{-ht})F_{u-t}F_{v-t} dt
 =\frac{F_{u,v}}h.
\]
The first step follows from $\xi+\eta=h$ and the point mass at $(t,t)$.
The last step follows from Definition~\ref{def:profiles_two_frequencies}.

For the cap, the diagonal measure of density $\rho_a$ coincides on the square with $C_* * D_*$ by Lemma~\ref{lem:profiles_one_coordinate}. The transforms for a single and a double factor are the diagonal transform times $F_u$ and $F_{u,v}$ by Lemma~\ref{lem:profiles_coincident_sites}. To justify the replacement locally, the multipliers $F_u,F_{u,v}$ are transforms of finite sums of derivatives of compactly supported measures on the quadrant by Definition~\ref{def:profiles_two_frequencies}. Multiplication convolves with those derivatives, which cannot bring any mass from a coordinate larger than $Y$ back into the square. The diagonal identity holds through every total below $2a$ if the integral in $C_*$ is extended to that total. Truncate after convolution. Equality of the transforms implies equality on smooth tests by Fourier inversion after exponential damping. All resulting measures on the square are finite by Definitions~\ref{def:profiles_diagonal_measures}--\ref{def:profiles_two_lengths}.
\end{proof}

\begin{definition}[Centered measures]\label{def:profiles_centered_measures}
Put $K_\varnothing:=D_*$. For a site having one or two indices first center $K_{a_k}$ or $K_{a_k,a_l}$ in each index by Definition~\ref{def:profiles_auxiliary_divisors}, deleting the index in the constant term. Convolve with $C_*$ and multiply the resulting measure by $P_i(x)P_j(y)$.
\end{definition}

\begin{definition}[Remaining integral]\label{def:profiles_remaining_integral}
Write $\mathcal T$ for the sum in $\operatorname{tr}(M_0\mathcal M)$ with at least one nonempty list. Group together identical multisets of single indices and unordered pairs. For each group let $r$ count sites with an index and $\mu$ be the convolution of its $r$ measures in Definition~\ref{def:profiles_centered_measures} for the fixed rows $i,j$.
\end{definition}

\begin{lemma}[Integral reduction]\label{lem:profiles_integral_reduction}
For radial rows $R,S$ each group uses the integral of $R(t+x)S(t+y)g_{ij,34-r}(t)$ against $dt d\mu(x,y)$ on $[0,Y]^3$.
\end{lemma}
\begin{proof}
Group the terms of Definition~\ref{def:profiles_remaining_integral} by the occupied sites. For smoothed rows integrating the coordinate increments in Definition~\ref{def:profiles_site_entries} multiplies each site measure by the two profile factors. This is Fourier inversion for the extensions of Definition~\ref{def:profiles_radial_terms}. Use Lemma~\ref{lem:profiles_real_kernels} on a slightly larger square for the smoothing and then decrease its size to $Y$. The convolutions are supported in the nonnegative quadrant. The $34-r$ untouched sites give the common diagonal shift $t$ with density $g_{ij,34-r}$ by Definitions~\ref{def:profiles_densities} and~\ref{def:profiles_diagonal_measures}. Since $34-r\ge24$, this density is bounded and the jumps of the two radial rows occur on sets of zero measure for the $t$ integral. Bounded convergence against the total variations and Lemma~\ref{lem:profiles_integrability} give the formula.

For each pair of lists, remove the first position on the left. Either append its index as a single, or pair it in turn with each remaining position on the right and remove that position as well. When the left list is empty, all remaining right positions give singles. This counts $\sum_j\binom mj\binom nj j!$ patterns for lengths $m,n$. Multiply each by the multiplicity of Lemma~\ref{lem:profiles_counting_assignments} and divide by $g_m g_n$. Weight the four radial block choices by the corresponding four matrix entries of Definition~\ref{def:profiles_weight}.

Across all ordered lists the number of patterns is 158625. Sorting singles and sorting both the entries and the list of pairs gives the following numbers of distinct groups, in increasing order of $r=0,\ldots,10$, $1,\ 20,\ 132,\ 1101,\ 4814,\ 6795,\ 4353,\ 1593,\ 360,\ 47,\ 3$.
The single group at $r=0$ has no auxiliary index. This leaves 19218 groups in $\mathcal T$.
\end{proof}

\subsection{The ordinary mean of the scaled weight}\label{sec:ordinary_mean}

\begin{definition}[Fixed data]\label{def:ordinary_fixed_data}
Fix an admissible tuple of 34 distinct integers. Use the measure, two arrays, ordinary average, probes and assignments of Definitions~\ref{def:profiles_shifts}--\ref{def:profiles_unrestricted_functions} and~\ref{def:profiles_average}--\ref{def:profiles_assignments}. Write $a:=0.14825$, $Y:=0.2866$, $s_j:=0.0599995+0.0021581j$ and $\delta:=s_1-s_0$.
\end{definition}

\begin{definition}[List scales]\label{def:ordinary_list_scales}
In the order of Table~\ref{tab:values_lists} let $(e_\ell)$ be the concatenation of the following two rows.
\[
\begin{aligned}
 &0,1,1,1,0,0,1,3,2,2,3,2,2,2,4,3,3,3,3,3,3,4,3,4,\\
 &4,4,4,4,4,3,6,5,5,5,5,5,5,6,6,6,6,6,6,5,5,6,8,7.
\end{aligned}
\]
\end{definition}

\begin{definition}[Ordinary weight]\label{def:ordinary_scaled_weight}
In Definition~\ref{def:profiles_weight} use $2^{-e_\ell}b_\ell$ in both blocks in place of $b_\ell$. Retain the integer matrices in units of $10^{-14}$. Denote the resulting quantities by $w_x,w_x^0,J_x^0$ and put $J^0:=\lim_{x\to\infty}J_x^0$.
\end{definition}

\begin{lemma}[Normalization]\label{lem:ordinary_normalization}
The limit $J^0$ exists. The pointwise bounds of Lemma~\ref{lem:profiles_pointwise_inequalities} hold and the ordinary correction has limit at most $0.000356444$.
\end{lemma}
\begin{proof}
Use the fixed data of Definition~\ref{def:ordinary_fixed_data}. Let $D$ be diagonal with entries $2^{-e_\ell}$, repeated in both blocks and followed by two ones. The forms in Lemma~\ref{lem:profiles_pointwise_inequalities} undergo congruence by $D$. Indeed $D$ fixes coordinates $1,49,97,98$, and the skew term still vanishes for two copies of the same list vector. The two integer elimination tests give 98 positive pivots each. The matrices tested before congruence are exactly those of Lemma~\ref{lem:profiles_pointwise_inequalities}.

The last two rows of the symmetric matrix vanish on the first 96 columns outside columns 1 and 49. Hence $w_x-w_x^0$ is unchanged.

Apply Theorem~\ref{thm:profiles_ordinary_correction} to this difference. For existence apply Lemmas~\ref{lem:profiles_ordinary_sampling} and~\ref{lem:profiles_integrability} entry by entry and sum with the fixed scaled coefficients as in Theorem~\ref{thm:profiles_ordinary_limit}.
\end{proof}

\begin{definition}[Radial rows]\label{def:ordinary_radial_rows}
For $1\le i\le13$ let $R_{i0}:=A_i^V$ and $R_{i1}:=A_i^V-A_i^U$ with zero extension. Use $P_i$ from Definition~\ref{def:profiles_rows}. Write $u$ for one of the seven probe lengths, $c_u$ for its center and $n_u:=1/(0.4u)$.
\end{definition}

\begin{definition}[Site variables]\label{def:ordinary_site_variables}
Use $b$ for an untouched site, $U_u$ for one uncentered probe and $U_{uv}$ for a pair, $u\le v$. Include one $n_u$ for each occurrence. For centered variables use
\[
 U_u-d_ub, U_{uv}-d_uU_v-d_vU_u+d_ud_vb, d_u:=n_uc_u.
\]
\end{definition}

\begin{definition}[Polynomial]\label{def:ordinary_polynomial}
Let $P_{jk}$, $0\le j,k\le1$, be the homogeneous site polynomial of degree 34 for block $(j,k)$ in Definition~\ref{def:ordinary_scaled_weight}. For each matching use one variable per site from Definition~\ref{def:ordinary_site_variables}. Sum with the matrix entry, assignment multiplicity and both list divisors.
\end{definition}

\begin{lemma}[Collection]\label{lem:ordinary_monomial_counts}
There are 19219 centered monomials, including $b^{34}$. Expanding the centers gives 30596 monomials. Both representations have $P_{01}=P_{10}$.
\end{lemma}
\begin{proof}
For the radial rows in Definition~\ref{def:ordinary_radial_rows} expand the polynomial of Definition~\ref{def:ordinary_polynomial}.

Take lists $\ell,\ell'$ of lengths $m,m'$ with $t$ matches and set $r:=m+m'-t$. Let $M_{jk}(\ell,\ell')$ denote the entry in the unscaled block, including the factor $10^{-14}$.

By Lemma~\ref{lem:profiles_counting_assignments} the union has $r$ sites.
We have
\[
 \text{coefficient before collection}=\frac{34!M_{jk}(\ell,\ell')}{(34-r)!2^{e_\ell+e_{\ell'}}g_mg_{m'}} .
\]
The first step follows from counting ordered assignments and their matching permutations. The numerator counts assignments together with the matrix entry. Here $g_m$ is the normalizer of Definition~\ref{def:profiles_assignments}. For each first position on the left, either leave it single or pair it with one remaining right position and delete that position. At the end leave all remaining right positions single. This gives $\binom mt\binom{m'}t t!$ choices and 158625 choices in total. The unmarked sites supply $b^{34-r}$.

Sort the singles, the entries within pairs and the pairs. Add coefficients of equal multisets. In order $r=0,\ldots,10$ this gives $1,20,132,1101,4814,6795,4353,1593,360,47,3$.
Apply the substitutions of Definition~\ref{def:ordinary_site_variables} to each marked site and collect again by the same rule. One may clear the denominators of the $d_u$ with the tenth power of their common denominator. The resulting count is 30596. Interchanging the lists transposes the block indices and preserves the sorted multisets, proving the symmetry.

For an independent count, retain a subset of $k$ positions in each list before matching. A fixed injection of the retained positions has $(34-k)!/(34-m)!$ completions. Multiply this number by the product of $-d_u$ over the removed positions and divide by $2^{e_\ell}g_m$. Collecting yields 88 retained lists. For each pair choose equally sized subsets and enumerate all bijections between them. Multiply by the falling factorial for the union of the retained sites. Comparing numerators after clearing denominators gives equality in all $3(30596)$ entries. Taking every position as retained and using the centered variables gives equality in all $3(19219)$ entries as well.
\end{proof}

\begin{definition}[Diagonal convolution]\label{def:ordinary_diagonal_convolution}
Take $D_*,K_u,R_u,K_{u,v}$ from Definitions~\ref{def:profiles_diagonal_measures}--\ref{def:profiles_two_lengths} on $[0,\infty)^2$. Use $\Delta_t$ for unit mass at $(t,t)$. Put $C:=\sum_{j\ge0}(-1)^j(\int_a^\infty\Delta_t dt/t)^{*j}/j!$ with zeroth term $\Delta_0$.
\end{definition}

\begin{definition}[Bilinear forms]\label{def:ordinary_bilinear_forms}
For the three types of site use the measures $C*D_*$, $n_u C*K_u$ and $n_un_v C*K_{u,v}$, respectively. Pair a measure with $f(x)g(y)$ by integration. For $h$ in the right half-plane put $W(h):=\exp(-\int_a^\infty e^{-ht}dt/t)$.
\end{definition}

\begin{lemma}[Extension]\label{lem:ordinary_extension}
The site measures of Definition~\ref{def:ordinary_bilinear_forms} give the limiting products for every fixed compact radial support in the independent residue model.
\end{lemma}
\begin{proof}
Without the cap the one-site diagonal density is one by Lemma~\ref{lem:profiles_one_coordinate} and its unrestricted measure argument. For total at most $H$, exclude all primes of length greater than $a$ by inclusion and exclusion. There are at most $\lfloor H/a\rfloor$ such factors. For each number $j$ of exclusions use the limiting measure $dt/t$ on $[a,H]$, divide by $j!$ for ordering and remove repetitions with error $o(1)$ as in Lemma~\ref{lem:profiles_one_coordinate}. This gives $C*D_*$. In particular its density lies between zero and one and is nonincreasing. To see the latter, the Laplace transform is $W(h)/h$. Differentiating gives $t\rho'(t)=-\mathbf1_{t>a}\rho(t-a)$ for the density $\rho$ by Laplace inversion, with $\rho=1$ below $a$.

The uncentered multipliers in Lemma~\ref{lem:profiles_coincident_sites} are unchanged since every length is below $a$. Apply the transform calculation of Lemma~\ref{lem:profiles_real_kernels} with $C$ in place of the truncated exclusion. On the original square these agree since $Y<2a$. For a larger compact support the proof of Lemma~\ref{lem:profiles_integrability} uses only fixed endpoints and bounded piecewise linear radial rows. In its smoothing step take the smooth extension through $H+1$ and use Lemma~\ref{lem:profiles_endpoint_approximation} at the translated positive endpoints. There remain at least 24 untouched sites, so the final common diagonal convolution assigns zero mass to each endpoint as in Lemma~\ref{lem:profiles_integral_reduction}. No progression estimate is needed for the independent residue model.
\end{proof}

\begin{lemma}[Absolute integrals]\label{lem:ordinary_absolute_integrals}
After multiplication by $e^{-5(x+y)}$, the three total variation measures have bilinear $L^2$ bounds $1,3.3,400$, respectively.
\end{lemma}
\begin{proof}
Use the bound one for the diagonal from Lemma~\ref{lem:ordinary_extension}. If both marginals of a positive measure have density at most $B$, Cauchy--Schwarz bounds its integral of $|f(x)g(y)|$ by $B\|f\|_2\|g\|_2$. The damped total variation of $C$ is at most $\exp(e^{-10a}/(10a))<1.17$. Each marginal of $K_u$ has density $u$, by the triangle and strip in Definition~\ref{def:profiles_one_length}. Thus the single bound is at most $1.17/0.4$.

Suppose $u\le v$. The two infinite rays cancel in $R_u+R_u^\top$, leaving total variation at most $3u$. In $e^{-5(x+y)}|R_u|$ the first marginal has mass at most $1.5u+0.1$ and the second has density at most $2.5$. Indeed the rays have combined mass at most $\int_0^\infty e^{-10t}dt$ and each contributes density at most $1/2$. For each convolution in Definition~\ref{def:profiles_two_lengths}, bound one projected factor by mass and the other by density. The same argument in the other coordinate uses $v$ in place of $u$. Write $E$ for the larger of the two bounds.
We have
\[
 E\le \frac{1.17(3uv+5u(1.5v+0.1))}{0.16uv}<400 .
\]
The first step follows from inserting both translates and dividing by the two probe normalizers.
The last step follows from $v\ge0.015$.
This uses $v\ge0.015$ and includes both translates in the difference of point masses.
\end{proof}

\begin{definition}[Exponential variables]\label{def:ordinary_exponential_variables}
For $\Re s,\Re t>0$, $s\ne t$, put $h:=s+t$, $d:=s-t$ and $L(s,t):=t/(hsd)$. Set $A(s,t):=t^2(2s+t)/(2h^3s^2d)$ and $B(s,t):=t^2(2s-t)/(2hs^2d^3)$.
\end{definition}

\begin{definition}[Pair coefficients]\label{def:ordinary_pair_coefficients}
Put $C_1(s,t):=-2st^2/(h^3d^3)$ and $E(s,t):=st/(h^2d^2)$. Write $\sum_{\mathrm{sym}}$ for addition of the indicated term at $(s,t)$ and $(t,s)$.
\end{definition}

\begin{lemma}[Laplace values]\label{lem:ordinary_laplace_values}
Against $e^{-sx-ty}$ with $s\ne t$, the single and pair transforms are finite sums of at most three and seven exponentials times rational functions and $W(h)$.
\end{lemma}
\begin{proof}
Divide out $W(h)$ and first omit the $n_u$. The untouched value is $1/h$. For a single probe Lemma~\ref{lem:profiles_coincident_sites} gives $G_u:=\frac1{st}+\sum_{\mathrm{sym}}L(s,t)e^{-su}$.
Indeed this is $F_u/h$ there after integrating the two exponentials. For $u\le v$ denote the pair value before restoring the probe factors by $J_{uv}$.
We have
\[
 J_{uv}=hG_uG_v+st\int_0^u(1-e^{-hw})G_{u-w}G_{v-w}dw .
\]
The first step follows from the single-probe formula in each coordinate and the common integral for the two probes.
For each pair $i,j$ in $\{0,s,t\}$ take coefficients $b_0:=1/(st)$, $b_s:=L(s,t)$ and $b_t:=L(t,s)$. The coefficient multiplying $b_i b_j e^{-iu-jv}$ is $h+st(\Psi(i+j)-\Psi(i+j-h)), \Psi(l):=(e^{lu}-1)/l, \Psi(0):=u$.
For $j=0$ the combined terms give $u/(st)$. For $j=s$, the coefficients of $e^{su}, e^{-su}, e^{-tu}$ after taking out $e^{-sv}$ are respectively $A,B,C_1+uE$ from Definitions~\ref{def:ordinary_exponential_variables} and~\ref{def:ordinary_pair_coefficients}. For example the first is $st b_s\sum_i b_i/(i+s)$, and the linear coefficient of the third is $-st b_sb_t$. The case $j=t$ interchanges $s,t$. Collect equal exponential factors.
We have
\[
 J_{uv}=\frac{u}{st}+\sum_{\mathrm{sym}}
 (Ae^{-s(v-u)}+Be^{-s(v+u)}+(C_1+uE)e^{-sv-tu}).
\]
The first step follows from the preceding coefficients and their images under interchange of $s$ and $t$.
Multiplication by $W(h)$ and the indicated $n_u$ gives all three values.
\end{proof}

\begin{definition}[Frequencies]\label{def:ordinary_frequencies}
Set $D:=0.8$, $T:=0.656$, $\beta:=\pi p/D$, $\tau:=2\pi(q+1/2)/T$ for $p,q\in\mathbb Z$, and $z_\pm:=5+\mathrm{i}(\beta\pm\tau)$. Write $H_{ij}(z):=\int R_{ij}(s)e^{zs}ds$.
\end{definition}

\begin{definition}[Summands]\label{def:ordinary_summands}
Let $V_{il}$ be the values of Definition~\ref{def:ordinary_bilinear_forms} for $P_i(x)e^{-z_+x}$ and $P_l(y)e^{-z_-y}$. Put
\[
 S_{pq}:=\sum_{i,l=1}^{13}\sum_{j,k=0}^1 H_{ij}(z_+)H_{lk}(z_-)P_{jk}(V_{il}).
\]
\end{definition}

\begin{lemma}[Two decay estimates]\label{lem:ordinary_two_decay_estimates}
For $p>0$ the untouched value has modulus $\le230/p$. For each $p$, $\sum_i\|H_{ij}(z_\pm)\|_{\ell^2(q)}$ is at most $27\sqrt T$ for $j=0$ and $51\sqrt T$ for $j=1$.
\end{lemma}
\begin{proof}
Use the two frequencies in Definition~\ref{def:ordinary_frequencies}. The diagonal transform is the Fourier integral at $2\beta$ of $\rho(t)P_i(t)P_l(t)e^{-10t}$. This function decreases from at most 900 to zero by Lemma~\ref{lem:ordinary_extension} and Lemma~\ref{lem:profiles_coordinate_bounds}. Integration by parts bounds the modulus by $900/\beta<230/p$.

On an interval of length $T$ containing the supports, Parseval gives $T\int R_{ij}^2 e^{10s}ds$ for each squared sequence norm. On each knot interval use the linear interpolant of the two squared values as an upper bound for the square, and bound the exponential by its right endpoint. For each of $A^V,A^U$ sum the square roots of the resulting integrals over the rows. The sums are below $26.554$ and $23.399$, respectively. For these comparisons use the exponential series through degree 28 plus twice the next term and round square roots up to multiples of $10^{-30}$ by integer squaring. The triangle inequality gives the second bound.
\end{proof}

\begin{definition}[Periodized sum]\label{def:ordinary_periodized_sum}
For $p\ge0$ put $\sigma_p:=(4-2\mathbf1_{p=0})/(DT)$. Define $\mathcal S:=\sum_{p,q\ge0}\sigma_p\Re S_{pq}$.
\end{definition}

\begin{lemma}[Positive translates]\label{lem:ordinary_positive_translates}
The series for $\mathcal S$ converges absolutely and $J^0\le\mathcal S$.
\end{lemma}
\begin{proof}
The normalized single and double values have moduli below $3.5$ and $480$ by Lemma~\ref{lem:ordinary_absolute_integrals} and Lemma~\ref{lem:profiles_coordinate_bounds}. Every monomial has at least 24 untouched sites. Lemma~\ref{lem:ordinary_two_decay_estimates} and Cauchy--Schwarz in $q$ therefore give absolute convergence. Interchanging the coordinate rows and transposing the blocks replaces $q$ by $-1-q$. Conjugation also reverses $p$. Thus $\mathcal S=(DT)^{-1}\sum_{p,q\in\mathbb Z}S_{pq}$.

Let $X_1,X_2$ be the two total coordinate lengths. Use variables $(X_1+X_2)/2$ and $X_1-X_2$, with Jacobian of absolute value one. Extend the product of the radial rows times $e^{5(X_1+X_2)}$ periodically with period $D$ in the first variable and with sign change at period $T$ in the second. Its Fourier coefficients, with negative frequencies in the reconstruction, are the two $H$ factors divided by $DT$. Pair with the convolutions of the site measures multiplied by the coordinate factors and $e^{-5(X_1+X_2)}$. This gives precisely Definition~\ref{def:ordinary_periodized_sum}.

For justification take rectangular Ces\`aro sums, using the ordinary period $2T$ in the second variable. The averaging kernels are normalized squares of finite geometric sums. They have integral one and mass tending to zero off each neighborhood of the origin. The sums are bounded by the supremum of the extended product and converge at every continuity point. Lemma~\ref{lem:ordinary_absolute_integrals} bounds the absolute integrals and the common untouched diagonal gives zero mass to the countably many jump lines. Thus bounded convergence applies.

A site with lengths $u,v$ has $|x-y|\le u+v$ by Definition~\ref{def:ordinary_diagonal_convolution}, with the missing lengths set to zero. The two lists have total at most $0.426$ by the fixed length table. Since $0.426+Y-s_0<T$, only the original difference interval can contribute. Both totals therefore translate by the same $nD$, where $n\ge0$ since $D>Y$. The factor left by the exponentials is $e^{-10nD}$. The term $n=0$ is $J^0$ by Lemma~\ref{lem:profiles_integral_reduction}.

For each $n>0$ Lemma~\ref{lem:ordinary_extension} identifies the translated contribution before this factor with the limiting residue average of the same nonnegative quadratic form with all radial rows translated by $nD$. The positivity follows from Lemma~\ref{lem:ordinary_normalization}. This proves the inequality.
\end{proof}

\begin{definition}[Coordinate basis]\label{def:ordinary_coordinate_basis}
Set $b_0:=Y/164$, $b_1:=0.01$ and $b_2:=10Y$. Fix $c:=23.680632001327476$ and $\lambda:=11.47548336031556$. Set $B(t):=0.982b_0/(t+b_0)+0.018b_2/(t+b_2)$ and $z(t):=(t-b_1)/(t+b_1)$.
\end{definition}

\begin{definition}[Basis functions]\label{def:ordinary_basis_functions}
Write $f_k(t):=c e^{-\lambda t} B(t) z(t)^k$ for $0\le k\le3$. Let $a_{ik}$ be the coefficients of $e^{-5t}P_i(t)$ in this basis. A Legendre row $(a,b,c',d)$ gives $(a-c'/2,b-3d/2,3c'/2,5d/2)$.
\end{definition}

\begin{definition}[Partial fractions]\label{def:ordinary_partial_fractions}
For $m=1,2$ decompose $B^m z^k$ for $0\le k\le3m$ in the powers $(b_j/(t+b_j))^l$ with maximal orders $(m,3m,m)$. Write $d_{kjl}$ for the coefficients when $m=1$.
\end{definition}

\begin{definition}[Nodes]\label{def:ordinary_nodes}
In order $r=0,1,2,3$ take the Gauss--Legendre nodes $y$ and weights $w$ on $[-1,1]$ of orders $36,32,32,32$. For node $\nu=(r,y)$ put $\lambda_\nu:=\lambda e^{2r+1+y}$ and $v_\nu:=\lambda_\nu-\lambda$.
\end{definition}

\begin{definition}[Approximation]\label{def:ordinary_approximation}
Set $\widetilde f_k(t):=\sum_\nu q_{\nu k}e^{-\lambda_\nu t}$ with
\[
 q_{\nu k}:=cw\lambda_\nu\sum_{j,l} d_{kjl} b_j e^{-b_jv_\nu}
 (b_j v_\nu)^{l-1}/(l-1)! .
\]
\end{definition}

\begin{lemma}[Squared residuals]\label{lem:ordinary_squared_residuals}
Each $\|f_k-\widetilde f_k\|_2^2$ is below $1.1\cdot10^{-53}$ and each $\sum_\nu |q_{\nu k}|<30$.
\end{lemma}
\begin{proof}
For the expansion in Definition~\ref{def:ordinary_partial_fractions} multiply by the highest power of $(t+b_j)/b_j$ at each pole and take the coefficients through one less than that order in this variable. The difference after subtracting the principal parts has no pole and tends to zero at infinity. Integration of $v^{l-1}e^{-(t+b_j)v}$ gives $(l-1)!/(t+b_j)^l$. Substitution $v=\lambda(e^s-1)$ and quadrature on the four intervals of length two starting at zero give Definition~\ref{def:ordinary_approximation}.

To bound the error directly let $I_{mk}(h):=\int_0^\infty B(t)^mz(t)^ke^{-ht}dt$.
We have
\[
\begin{aligned}
 \|f_k-\widetilde f_k\|_2^2
 ={}&c^2 I_{2,2k}(2\lambda)
 -2c\sum_\nu q_{\nu k}I_{1k}(\lambda+\lambda_\nu)\\
 &+\sum_{\nu,\mu}\frac{q_{\nu k}q_{\mu k}}{\lambda_\nu+\lambda_\mu}.
\end{aligned}
\]
The first step follows from expanding the squared norm and integrating each term. For a pole $b_j$ put $u=b_j h$. The first power integrates to $b_j\int_0^\infty e^{-v}dv/(u+v)$ by interchanging the two exponential integrals. The successive integrals satisfy $I_{l+1}=b_j(1-h I_l)/l$ by parts. For $u>380$ use the geometric expansion of $1/(u+v)$ through degree 370 with integrated error at most $371!/380^{372}<10^{-162}$. Otherwise use $e^u\int_u^\infty e^{-v}dv/v$ for the integral after removing $b_j$.

Use the following upper endpoints.
We have
\[
 10^{-54}(2.692,3.928,5.638,10.179),
 (23.681,26.082,27.922,29.508).
\]
The first step follows from outward interval evaluation with 648 binary digits and 1850 digits for the exponential integral, in increasing order of $k$.
The first row bounds the squared residuals and the second bounds the absolute coefficient sums.
\end{proof}

\begin{definition}[Approximate sites]\label{def:ordinary_approximate_sites}
In Definition~\ref{def:ordinary_summands} replace $e^{-5t}P_i(t)$ by $\sum_k a_{ik}\widetilde f_k(t)$. Use Lemma~\ref{lem:ordinary_laplace_values} at $s=\lambda_\nu+\mathrm{i}(\beta+\tau)$, $t=\lambda_\mu+\mathrm{i}(\beta-\tau)$ and sum with the two row coefficients of the exponentials.
\end{definition}

\begin{lemma}[Site error]\label{lem:ordinary_site_error}
Each entry of Definition~\ref{def:ordinary_site_variables} changes by less than $10^{-20}$ under Definition~\ref{def:ordinary_approximate_sites}, uniformly in both frequencies.
\end{lemma}
\begin{proof}
The sums of the absolute monomial coefficients in Definition~\ref{def:ordinary_basis_functions} are less than $1.8$.

On $[0,6]$ multiply the error bound of Lemma~\ref{lem:ordinary_squared_residuals} after taking square roots by $1.8e^3$. Beyond 6 the absolute difference is at most $100e^{-11.4t}$ by Definitions~\ref{def:ordinary_coordinate_basis}--\ref{def:ordinary_approximation} and Lemma~\ref{lem:ordinary_squared_residuals}. Thus after multiplication by $e^{t/2}$ the error has norm less than $1.4\cdot10^{-25}$. The two weighted row norms are below $1.03$ by Lemma~\ref{lem:profiles_coordinate_bounds}.

In Lemma~\ref{lem:ordinary_absolute_integrals} use damping $1/2$ per coordinate. The cap factor is at most $\exp(\log(1/a)+e^{-1})<10$.

In the proof for $R_u$ replace $0.1$ by one. The resulting three bounds are at most $1,25,22000$ since $10(3+5(1.5+1/0.015))/0.16<22000$. Expand the product difference one factor at a time. The uncentered double error is at most $2(1.03)22000(1.4\cdot10^{-25})$. The single and untouched errors use 25 and 1 in place of 22000. Since every $|d_u|<1.7$, Definition~\ref{def:ordinary_site_variables} gives the claim also after centering.
\end{proof}

\begin{definition}[Tail parameters]\label{def:ordinary_tail_parameters}
Put $Q:=1968$, $\Omega:=2\pi Q/T$ and $x:=\Omega/\tau$. For $q\ge Q$ write $q=Q+r+656m$ with $0\le r<656$ and $m\ge0$. Let $x_l$ run over $(1,9,24,40,55,63)/64$ and let $\ell_l$ be the six Lagrange polynomials at these nodes.
\end{definition}

\begin{definition}[Knot data]\label{def:ordinary_knot_data}
For each radial row $R$ let $e_j$ be its left value minus its right value at $s_j$ and $f_j$ its right slope minus its left slope. Use zero values and slopes outside the support. Put $c_p:=5+\mathrm{i}\beta$.
\end{definition}

\begin{lemma}[Separation of phases]\label{lem:ordinary_separation_of_phases}
For fixed $p,r$ the approximate $S_{pq}$ is a sum of $\tau^{-2}e^{\mathrm{i}\tau n\delta}$ times smooth functions of $x$ on $[0,1]$, $|n|\le105$.
\end{lemma}
\begin{proof}
Use the jumps at the knots in Definition~\ref{def:ordinary_knot_data}. At every probe length $u$ the factor $e^{\pm\mathrm{i}\tau u}$ is constant on the residue class since $656u/T$ is integral.

In Lemma~\ref{lem:ordinary_laplace_values} retain these phases and vary only the rational factors. The denominators after multiplying $s,t,d$ by $x$ have nonzero imaginary parts at zero, and $h$ is independent of $x$.
On each knot interval the row is affine. Its second derivative vanishes there, so two integrations by parts leave only endpoint terms. At an interior knot the contributions from the two sides have opposite signs.
We have
\[
 H(z_\pm)=\tau^{-1}\sum_{j=0}^{105}e^{\pm\mathrm{i}\tau s_j}e^{c_p s_j}
 (\frac{e_j}{\pm\mathrm{i}+c_p x/\Omega}
 +\frac{f_j x/\Omega}{(\pm\mathrm{i}+c_p x/\Omega)^2}).
\]
The first step follows from integration by parts on each linear piece of the radial transform.
The first term results from jumps of the row and the second from jumps of its slope. Multiply the two expansions. The common first knot cancels in the phase and the index difference gives $n$.
\end{proof}

\begin{definition}[Derivative bounds]\label{def:ordinary_derivative_bounds}
Use polynomials in $y$ through degree six with nonnegative coefficients. Coefficient $k$ bounds the absolute $k$th derivative in $x$ divided by $k!$ on $[0,1]$. Add and multiply bounds, dropping degrees above six.
\end{definition}

\begin{definition}[Reciprocals]\label{def:ordinary_reciprocals}
For $\omega>b\ge0$ put $v:=1/(\omega-b)$ and define
\[
 \mathcal D(\omega,a',b):=v+\omega v^2\sum_{k=1}^6(a'v)^{k-1}y^k.
\]
\end{definition}

\begin{lemma}[Rational bounds]\label{lem:ordinary_rational_bounds}
For $\beta<\Omega$, bounds for $1/s$ and $1/d$ are $\mathcal D(\Omega,|\lambda_\nu+\mathrm{i}\beta|,\beta)$ and $\mathcal D(2\Omega,|\lambda_\nu-\lambda_\mu|,0)$, respectively.
\end{lemma}
\begin{proof}
Apply the reciprocal bounds of Definition~\ref{def:ordinary_reciprocals}. For $x/(\mathrm{i}\omega+zx)$ the denominator has modulus at least $\omega-b$ when $|\Im z|\le b$. The $k$th Taylor coefficient for $k\ge1$ at $x$ is $\mathrm{i}\omega(-z)^{k-1}/(\mathrm{i}\omega+zx)^{k+1}$. This proves both assertions, including the opposite sign of the imaginary unit. The multiplication rule in Definition~\ref{def:ordinary_derivative_bounds} follows from Leibniz's formula.
\end{proof}

\begin{definition}[Row bound]\label{def:ordinary_row_bound}
Let $m_\nu:=\max_i\sum_k|a_{ik}q_{\nu k}|$. Use $m_\nu m_\mu$ to bound the two exponential coefficients. For the untouched site take the maximum modulus of the approximate value over row pairs.
\end{definition}

\begin{lemma}[Site majorants]\label{lem:ordinary_site_majorants}
For $\beta<\Omega$ the following expansions and Lemma~\ref{lem:ordinary_rational_bounds} give derivative bounds for all uncentered sites, uniformly over the residues.
\end{lemma}
\begin{proof}
Put $S:=1/s$ and $D':=1/d$.
We have
\[
 \begin{aligned}
 1/(st)&=(1/s+1/t)/h, L=(D'-S)/h,\\
 A&=1/(4h^3)-S/(2h^2)-S^2/(2h)+3D'/(4h^2),\\
 B&=S^2/(2h)+S/(2h^2)-D'/h^2-(D')^2/(4h)+(D')^3/4,\\
 C_1&=-(D')^3/4+(D')^2/(4h)+D'/(4h^2)-1/(4h^3),\\
 E&=(D')^2/4-1/(4h^2).
\end{aligned}
\]
The first step follows from putting $t=h-s$ and $d=2s-h$ in Definitions~\ref{def:ordinary_exponential_variables} and~\ref{def:ordinary_pair_coefficients}.
For instance multiplying the second line by $4h^3s^2d$ gives $2(h-s)^2(h+s)$. The other identities follow by clearing the displayed denominators. Replace coefficients by absolute values and $S,D'$ by the two bounds of Lemma~\ref{lem:ordinary_rational_bounds}. Retain the real decays in Lemma~\ref{lem:ordinary_laplace_values}. Sum with $m_\nu m_\mu|W(h)|$ and the normalizers in Definition~\ref{def:ordinary_bilinear_forms}. For the untouched term only degree zero is needed by Definition~\ref{def:ordinary_row_bound}. This gives the asserted bounds since all retained phases are constant in $x$.
\end{proof}

\begin{definition}[Majorant of the sum]\label{def:ordinary_majorant_of_the_sum}
Denote by $P^+_{jk}$ the polynomial of absolute coefficients in uncentered variables. For each radial family let $Y_j$ be the sum over rows and knots of the bounds in Definition~\ref{def:ordinary_derivative_bounds} for the factors in Lemma~\ref{lem:ordinary_separation_of_phases} after removal of $\tau^{-1}$ and the knot phases.
\end{definition}

\begin{definition}[Two tail bounds]\label{def:ordinary_two_tail_bounds}
Use $V^+$ of Lemma~\ref{lem:ordinary_site_majorants}. For these bounds put $Z_p(y):=\sum_{j,k}Y_jY_k P^+_{jk}(V^+)$. Set $B_p:=\sigma_p Q Z_p(0)/\Omega^2$ and $E_p:=\sigma_p Q [y^6]Z_p/(2048\Omega^2)$.
\end{definition}

\begin{lemma}[Interpolation]\label{lem:ordinary_interpolation}
The absolute tail at fixed $0\le p<126$ is bounded by $B_p$ for the approximate sites. The interpolation error is at most $1.106 E_p$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ordinary_separation_of_phases} use $g:=1/(1-|c_p|/\Omega)$ and bound the reciprocal of the radial denominator by $\sum_{k=0}^6g^{k+1}(|c_p|y/\Omega)^k$. This follows by differentiation. Use $1+y$ for $x$, add the two families for the difference, and sum as in Definition~\ref{def:ordinary_majorant_of_the_sum}. Thus $Z_p$ bounds the sum of the absolute Taylor coefficients before the phases, by Lemma~\ref{lem:ordinary_site_majorants}.

For interpolation of a real function at $x$ apply Rolle's theorem six times after subtracting its interpolant and a multiple of $\prod_l(x-x_l)$ chosen to give zero at $x$. For a complex function rotate its error to the real axis and apply the same argument to the real part. On each of the 8192 equal subintervals of $[0,1]$ take the larger endpoint distance to each node and multiply the six distances. The maximum is less than $0.00054<1.106/2048$ by integer comparison. Finally $\sum_{q\ge Q}\tau^{-2}\le Q/\Omega^2$ by the midpoint inequality for $t^{-2}$. These estimates give both conclusions of Definition~\ref{def:ordinary_two_tail_bounds}.
\end{proof}

\begin{definition}[Residue moments]\label{def:ordinary_residue_moments}
For $|n|\le105$ put $\zeta_n:=e^{2\pi\mathrm{i} n1581/10000}$ and $x_m:=3/(m+3+(r+1/2)/656)$. Define $M_{rnl}:=\sum_{m\ge0}\zeta_n^m x_m^2\ell_l(x_m)$.
\end{definition}

\begin{lemma}[Summation]\label{lem:ordinary_summation}
For $r,n,l$ the multiplier in Lemma~\ref{lem:ordinary_separation_of_phases} at $x_l$ is $\Omega^{-2}e^{\mathrm{i}\tau_r n\delta}M_{rnl}$, where $\tau_r:=2\pi(Q+r+1/2)/T$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:ordinary_tail_parameters}, $Q/656=3$ and $656\delta/T=2.1581$. These identities give $x=x_m$ and the phase factor $\zeta_n^m$ in Lemma~\ref{lem:ordinary_separation_of_phases}. Substitute the interpolation formula and sum separately for each $l$. Absolute convergence follows from the quadratic denominator in Definition~\ref{def:ordinary_residue_moments}.
\end{proof}

\begin{definition}[Power sums]\label{def:ordinary_power_sums}
Put $a_m:=3/(m+7/2)$, $v:=(r+1/2)/656-1/2$ and $T_{nk}:=\sum_{m\ge0}\zeta_n^m a_m^k$ for $2\le k\le39$.
\end{definition}

\begin{lemma}[Moment evaluation]\label{lem:ordinary_moment_evaluation}
The moments in Definition~\ref{def:ordinary_residue_moments} admit absolute error less than $10^{-14}$ before rounding to binary64.
\end{lemma}
\begin{proof}
Expand the sums of Definition~\ref{def:ordinary_power_sums}. Expand $\ell_l$ by multiplying the five factors $(x-x_j)/(x_l-x_j)$ for $j\ne l$. For $2\le k\le7$ let $A_k$ approximate the sum of $x_m^k$ with phases through degree 32.
We have
\[
 A_k:=\sum_{j=0}^{32}\binom{k+j-1}{j}(-v/3)^j T_{n,k+j}.
\]
The first step follows from the binomial expansion through degree 32 and the definition of the moments.
Indeed $x_m=a_m/(1+va_m/3)$ and $|va_m/3|\le1/7$. The omitted absolute sum is at most $4(2)\binom{39}{6}/7^{33}$ by the successive ratios and $\sum_m a_m^2<4$. The sum of the absolute coefficients of each $\ell_l$ is less than $10^4$ by multiplication.

At $n=0$ evaluate the positive sum $3^k\sum_{m\ge0}(m+7/2)^{-k}$ by the Hurwitz zeta function. For $n\ne0$ set $\zeta:=\zeta_n$, $N$ equal to the ceiling of $440/|1-\zeta|$ evaluated to 15 significant digits and $b_m:=a_m^k$. Sum below $N$ directly. With $\Delta b_m:=b_{m+1}-b_m$, let $E$ be the sum of the next 40 boundary terms.
We have
\[
 E=\frac{\zeta^N}{1-\zeta}\sum_{i=0}^{39}
 (\frac{\zeta}{1-\zeta})^i\Delta^i b_N .
\]
The first step follows from iterating summation by parts forty times.
Subtracting the shifted series gives one step. The remainder is bounded by $|1-\zeta|^{-40}|\Delta^{39}b_N|$ since the differences have alternating signs, by repeated integration of the derivative. This is the modulus of the last displayed summand including its prefactor. It is below $2^{-104}$ in all $105\cdot38$ positive-index tests. Negative indices follow by conjugation.

Use outward interval arithmetic with 440 binary digits for the power sums and coefficients, then 130 digits for evaluation in $v$. The final real and imaginary radii are below $2^{-66}$ before rounding. The discarded sums above, even after multiplication by the absolute interpolation coefficients, give the assertion.
\end{proof}

\begin{definition}[Site error sums]\label{def:ordinary_site_error_sums}
For each summand of Lemma~\ref{lem:ordinary_laplace_values} multiply its modulus by $m_\nu m_\mu$, retaining $|W|$, decays and normalizers. For active sites split $1/(st)=(1/s+1/t)/h$ and separate $C_1,uE$. Use $|\Re z|+|\Im z|$ for the rational factors including $W$ in these sums.
\end{definition}

\begin{definition}[Site radii]\label{def:ordinary_site_radii}
Use $6\cdot10^{-14}$ times the untouched sum with Euclidean modulus. For active sums use $1.6\cdot10^{-12}$ throughout. Apply centering with absolute coefficients when needed. Add $10^{-20}$ per active entry.
\end{definition}

\begin{definition}[Arithmetic]\label{def:ordinary_arithmetic}
Use binary64 with rounding to nearest and separate products and sums. For elementary constants take midpoints of enclosing intervals of radius below $2^{-66}$, rounded to nearest. For phases use the nearest multiple of $2\pi/4096$ and the sine and cosine series through degree five in the remainder.
\end{definition}

\begin{definition}[Outer ranges]\label{def:ordinary_outer_ranges}
For $126\le p<630$ put $Q_p:=2p+40$ if $p<176$ and $Q_p:=\lfloor3p/4\rfloor+30$ otherwise. For $126\le p<2304$ let $g_p$ be the untouched maximum of Definition~\ref{def:ordinary_row_bound} increased by $10^{-12}$ times its absolute sum of Definition~\ref{def:ordinary_site_error_sums} and $10^{-18}$.
\end{definition}

\begin{lemma}[Site arithmetic]\label{lem:ordinary_site_arithmetic}
For $p<126$ the site errors are bounded by Definition~\ref{def:ordinary_site_radii}. For $126\le p<630$ one may use twelve times the active radii for $q<Q_p$ of Definition~\ref{def:ordinary_outer_ranges}.
\end{lemma}
\begin{proof}
Put $\epsilon:=2^{-53}$. Each basic operation has relative error at most $\epsilon$ with an additional absolute $2^{-1074}$ for underflow. A complex product has norm error at most $4\epsilon$ times the two norms by expanding its four products. Inversion by conjugation and the squared norm costs at most $6\epsilon$. For a sum of $N$ terms charge $N\epsilon/(1-N\epsilon)$ times their absolute sum by successive substitution. Products of relative bounds are included below. The sampled frequencies used in the rational factors are below $1.3\cdot10^6$, all inverse denominators have modulus below one and coefficients and intermediate products are below $10^{60}$. Dropping underflow errors costs less than $10^{-100}$ by the same rules.

For phases reduce the integer numerator modulo $656000000$ using the multiplier $41p\pm50(2q+1)$ on lengths in units of $10^{-7}$. The Taylor remainder is bounded by $(\pi/4096)^6/720$. Including the table, evaluation and complex product costs less than $2\cdot10^{-15}$. For real decays $e^{-\lambda_\nu u}$, compute length differences by subtraction. Nonzero differences are at least $0.014$. For products above 100 set the decay to zero. The omitted terms cost less than $10^{-29}$ per normalized entry by Lemma~\ref{lem:ordinary_site_majorants} with $|1/d|\le1/9$, $|1/s|\le1/11$, $|1/h|\le1/22$ and $\sum m_\nu<80$. Otherwise the relative cost is at most $4\cdot10^{-13}$, or $7\cdot10^{-14}$ for a single length. For a difference the ratio $(u+v)/(v-u)$ is below 8 in the length table, so this cost is below $1.25\cdot10^{-13}$ even at the largest retained exponent.

For $z=ah$, $\Re z>3.4$. Use $W=1$ for $\Re z>46$. For $|z|>52$ otherwise expand $\int_0^\infty e^{-v}dv/(z+v)$ through degree 38 with error at most $39!/52^{40}$. Multiply by $-e^{-z}$ and use the exponential series through degree seven, whose argument has modulus below $0.001$. For the remaining values use the integral of Definition~\ref{def:ordinary_bilinear_forms} with 320 binary digits before exponentiation. The relative cost for $W$ is below $5\cdot10^{-15}$. Indeed the logarithmic derivative in $z$ is $e^{-z}/z$, and the absolute series for the integral in the second case is bounded by $\sum_{j=0}^{38}j!/52^{j+1}<0.020$.

The spacings satisfy $(\lambda_\nu+\lambda_\mu)/|\lambda_\nu-\lambda_\mu|<500$ for distinct nodes by Definition~\ref{def:ordinary_nodes}. Thus $d$ has relative error below $6\cdot10^{-14}$, reduced to $4\cdot10^{-15}$ for $\tau\ge1500$ since $\lambda_\nu<35000$. Write $E$ for the larger relative error of $s,t$.
We have
\[
 E\le 4\epsilon(1+(\beta+\tau)/\max(11,|\beta\pm\tau|)).
\]
The first step follows from the absolute input errors divided by the lower bound on each modulus.
The common sum $h$ is formed directly. In $h+s$ use $6\epsilon(1+(3\beta+\tau)/\max(34,|3\beta\pm\tau|))$. In $2s-t$ the absolute error from the two inputs and the subtraction is at most $10\epsilon(|s|+|t|)$, since $\beta+\tau\le|s|+|t|$. If $|2s-t|<(|s|+|t|)/10$, then $|d|>0.72|s|$, $|h|<3.34|s|$ and $|2s+t|>3.66|s|$. The factor multiplying the absolute error, times $2|s|+|t|$, is at most $26|A|$ and its decay is no larger than the decay of $A$. Otherwise the relative error is below $100\epsilon$.

Take the sum over $\mu$, then over $\nu$, then the two four-term row products. The addition cost is at most $280\epsilon$ times the absolute sums. In Lemma~\ref{lem:ordinary_laplace_values} the powers of $d^{-1},s^{-1},h^{-1}$ are at most $3,2,3$, respectively. For $p<126$ the relative errors of $s,t$ are below $4.1\cdot10^{-14}$ and that of $h+s$ is below $6.1\cdot10^{-14}$. In units of $10^{-14}$ allow 20 for the powers of $d$, 21 for $s,t$, 7 for the two sums or differences in the numerators, 42 for the real decays, 12 for the phases, cap, row coefficients and normalizers, and 9 for additions and the remaining products and inversions. This is below 160 even with products of these errors included. For $126\le p<630$ use $\beta<2471$ in the same calculation. For the untouched entry, $W/h$ costs at most $8\cdot10^{-15}$, the row coefficients and products at most $5\cdot10^{-15}$ and the two sums at most $280\epsilon$. Lemma~\ref{lem:ordinary_site_error} covers the approximation error, with room for the discarded decays.
\end{proof}

\begin{definition}[Radial radii]\label{def:ordinary_radial_radii}
For each original family in Lemma~\ref{lem:ordinary_separation_of_phases} set the radius of $H(z)$ to $2.8\cdot10^{-14}\sum_j e^{5s_j}(|e_j|/|z|+|f_j|/|z|^2)$ in absolute value. Add radii for the difference.
\end{definition}

\begin{definition}[Positive evaluation]\label{def:ordinary_positive_evaluation}
Let $A$ be the polynomial of absolute coefficients in the representation used. For computed site moduli $v$ and radii $e$ use $A(v+e)$ for size and $\sum_i e_i\partial_i A(v+e)$ for error. Use the same rule separately in each block.
\end{definition}

\begin{lemma}[Finite sum]\label{lem:ordinary_finite_sum}
For $p<126,q<Q$ the terms of $\mathcal S$ total at most $10^{-6}(954960.14+1.25(30.61+0.99+0.48))$.
\end{lemma}
\begin{proof}
The sums at individual longitudinal indices are in Table~\ref{tab:values_finite}.
For $q<10$ use centered variables, and for $10\le q<Q$ use the expanded polynomial of Lemma~\ref{lem:ordinary_monomial_counts}. Use Definition~\ref{def:ordinary_approximate_sites} and Lemma~\ref{lem:ordinary_site_arithmetic}. Compute slope jumps by integer second differences, using zero slopes outside each support. The phase error in Lemma~\ref{lem:ordinary_site_arithmetic} and at most 106 additions give Definition~\ref{def:ordinary_radial_radii}. The positive evaluation of Definition~\ref{def:ordinary_positive_evaluation} bounds the error by telescoping each monomial. It can be made by multiplying pairs $(a,b)$ with rule $(a,b)(c,d)=(ac,ad+bc)$ starting with $(v_i+e_i,e_i)$.

For the site error multiply this derivative bound by the two absolute radial values enlarged by their radii. For the radial error use the polynomial size times the increase in the product of the two absolute radial values under the same enlargement. Use the individual site moduli for $p<24,q<32$. Elsewhere first maximize each site modulus over row pairs and then sum the radial products. All entries below include $\sigma_p$.
We have
\[
 \begin{array}{c|r|r|r|r}
 q&\text{signed sum}&\text{site error}&\text{radial error}&\text{arithmetic}\\ \hline
 0,\ldots,9&953429.466&17.740&0.859&0.2725\\
 10,\ldots,1967&1530.669&12.865&0.123&0.2071
\end{array}
\]
The first step follows from outward evaluation of the indicated ranges, in millionths.

To reproduce the arithmetic column, sort the factors in each monomial with singles first. Split the product into two subproducts and group equal left subproducts within each degree. Use at most 3102 terms in any inner sum and at most 640 groups. For a precise split, visit monomials in increasing degree and then lexicographically. Count all proper prefix and suffix occurrences beforehand. Prefer splits with most factors already stored, then largest sum of counts, then lexicographically largest pair. Initially store unity and the single variables. Recursively store missing factors in order. Put the factor with the greater count first, retaining the order in a tie. For degrees zero and one use unity on the left. Combine by descending powers of the untouched variable and a final factor $b^{24}$.

Expanding each stored product back into its sorted variables recovers every monomial and each of its three coefficients to relative error at most $2^{-53}$. The arithmetic column uses $8\cdot10^{-13}$ times the positive sum including enlarged radial values. The two positive sums are below $340578$ and $258778$. Indeed the addition depths are bounded by $3102+640+11+169+1968$, with fewer than 50 products along a monomial including repeated powers. Use Lemma~\ref{lem:ordinary_site_arithmetic} and round the exact rational coefficients to relative error at most $2^{-53}$. The positive comparisons themselves involve fewer than $10^8$ successive rounding errors per expanded term, including the absolute sums in Lemma~\ref{lem:ordinary_site_arithmetic}. Their relative inflation is below $10^{-6}$ by the product estimate there. The factor $1.25$ covers this inflation and final decimal conversion. Summing the two rows proves the claim.
\end{proof}

\begin{definition}[Tail evaluation]\label{def:ordinary_tail_evaluation}
For $p<46$ and each residue evaluate Definition~\ref{def:ordinary_approximate_sites} six times as prescribed in Lemma~\ref{lem:ordinary_separation_of_phases}. At $x_l$ use $\tau=\Omega/x_l$ in the rational factors and $\tau_r$ in the phases. Weight the knot pairs by Lemma~\ref{lem:ordinary_summation}.
\end{definition}

\begin{lemma}[Tail arithmetic]\label{lem:ordinary_tail_arithmetic}
For $p<46$ the arithmetic and site errors of Definition~\ref{def:ordinary_tail_evaluation} contribute less than $10^{-9}$ in total.
\end{lemma}
\begin{proof}
At fixed $p,l$ form the two arrays in Lemma~\ref{lem:ordinary_separation_of_phases} without their knot phases and without $\tau^{-1}$. Multiply for each pair of rows and sum along each knot difference $n$. Multiply by $e^{\mathrm{i}\tau_r n\delta}M_{rnl}/\Omega^2$ and add over $n$. This order needs at most 106 products in each correlation and 211 terms in the next sum.

For each $l$ the maximum of $|\ell_l|$ is below two. Use the endpoint products of Lemma~\ref{lem:ordinary_interpolation} with the $l$th distance omitted and divide by the product of the five node differences. Thus $|M_{rnl}|<8$ by Definition~\ref{def:ordinary_residue_moments} and $\sum_m x_m^2<4$. For knot products in block $j,k$ bound the sum of their weighted moduli, before division by $\Omega^2$, by $10Y_j(0)Y_k(0)$. The arithmetic error in these weights is bounded by $2\cdot10^{-10}Y_j(0)Y_k(0)$. Indeed the two additions along knot differences cost at most $320\epsilon$ times the absolute product sum. In each denominator $|c_p|/\Omega<0.01$, so the reciprocal and multiplication cost less than $100\epsilon$ per product by Lemma~\ref{lem:ordinary_site_arithmetic}. Include the moment errors of Lemma~\ref{lem:ordinary_moment_evaluation} and the phase and conversion errors of Definition~\ref{def:ordinary_arithmetic}.

At fixed $p,l$ maximize the site moduli over all residues and row pairs. Apply Definition~\ref{def:ordinary_positive_evaluation} with the errors of Lemma~\ref{lem:ordinary_site_arithmetic} and the two weight bounds just given. Multiply by $656\sigma_p/\Omega^2$ and sum. The enlarged absolute sum is below $5.08$. The contributions from the site radii and the weights are below $3\cdot10^{-10}$ and $1.1\cdot10^{-10}$, respectively. The remaining arithmetic costs at most $1.2\cdot10^{-12}$ times the enlarged sum, using the addition depths in Lemma~\ref{lem:ordinary_finite_sum} with $3936$ in place of $1968$. Their sum gives the bound.
\end{proof}

\begin{lemma}[Transverse remainder]\label{lem:ordinary_transverse_remainder}
The terms for $p<126,q\ge Q$ total at most $10^{-6}(1.53+1.25(0.001+0.110+0.510))$.
\end{lemma}
\begin{proof}
The separate transverse bounds are in Table~\ref{tab:values_transverse_tail}.
The signed sum in Definition~\ref{def:ordinary_tail_evaluation}, including $\sigma_p$, lies between $1.51$ and $1.53$ in millionths.
We have
\[
 \sum_{p<46}E_p<9.68\cdot10^{-8},
 \sum_{46\le p<126}B_p<5.08\cdot10^{-7}.
\]
The first step follows from Definitions~\ref{def:ordinary_derivative_bounds}--\ref{def:ordinary_two_tail_bounds} and summation over the indicated frequencies.
Here and below sums over $p$ start at zero. Use the absolute polynomial of Lemma~\ref{lem:ordinary_monomial_counts} in the uncentered variables and keep coefficients through degree six in each multiplication. For the first sum use Lemma~\ref{lem:ordinary_interpolation} with factor $1.106$. For the second use its degree-zero estimate.

The error from replacing the true sites by Definition~\ref{def:ordinary_approximate_sites} throughout the tail can also be bounded before interpolation. For each active variable the two terms of $1/(st)$ in Lemma~\ref{lem:ordinary_site_majorants} alone give a majorant greater than $10^{-7}$, since $|h|<80000$, $\Omega<19000$, $|W|>0.98$ and $\sum m_\nu>20$. The untouched maximum exceeds $0.4$ by evaluating it at the 126 indices. Enlarge every input by $10^{-20}$ using Lemma~\ref{lem:ordinary_site_error}. Homogeneity gives an increase below $4\cdot10^{-12}\sum_{p<126} B_p$ and this last sum before multiplication is below $1.382$. The excess is absorbed by the rounding in $0.110$ and $0.510$.

Now apply Lemma~\ref{lem:ordinary_tail_arithmetic} and use the same inflation for positive evaluations as in Lemma~\ref{lem:ordinary_finite_sum}.
\end{proof}

\begin{definition}[Absolute polynomial bound]\label{def:ordinary_absolute_polynomial_bound}
For a nonnegative site vector $v$ in the uncentered representation define
\[
 \mathcal C(v):=5(27^2P^+_{00}(v)+2(27)(51)P^+_{01}(v)+51^2P^+_{11}(v)).
\]
\end{definition}

\begin{lemma}[Longitudinal majorant]\label{lem:ordinary_longitudinal_majorant}
If $v$ bounds the site moduli at a fixed $p$ for a subset of $q\ge0$, the absolute contribution there is at most $\mathcal C(v)$.
\end{lemma}
\begin{proof}
Bound each polynomial by Definition~\ref{def:ordinary_majorant_of_the_sum}. For each pair of radial families apply Cauchy--Schwarz in $q$ to their transforms and sum over rows. Use Lemma~\ref{lem:ordinary_two_decay_estimates} and $T\sigma_p\le4/D=5$. Symmetry in Lemma~\ref{lem:ordinary_monomial_counts} combines the two cross terms.
\end{proof}

\begin{lemma}[Longitudinal remainder]\label{lem:ordinary_longitudinal_remainder}
The terms for $p\ge126$ total at most $1.25\cdot10^{-6}(1.43+0.031+0.000025)$.
\end{lemma}
\begin{proof}
Table~\ref{tab:values_longitudinal_bounds} gives the bound used at each index through $2303$.
In Definition~\ref{def:ordinary_outer_ranges} the untouched site has the asserted upper bound by the direct evaluation of $W/h$ in Lemma~\ref{lem:ordinary_site_arithmetic}. For $126\le p<630$ and $q<Q_p$ maximize each active modulus over row pairs and enlarge by the second bound in Lemma~\ref{lem:ordinary_site_arithmetic}.

For $p<176$ multiply the absolute polynomials at each $q$ by the corresponding sums of absolute radial products enlarged by Definition~\ref{def:ordinary_radial_radii}, including $\sigma_p$.

For $p\ge176$ maximize the resulting site bounds over $q<Q_p$ and use Lemma~\ref{lem:ordinary_longitudinal_majorant} once.

Above this cutoff take the constant coefficients of Lemma~\ref{lem:ordinary_site_majorants} with $2\pi Q_p/T$ in place of $\Omega$, since $\beta<2\pi Q_p/T$. Include $10^{-18}$ in each active bound and use Lemma~\ref{lem:ordinary_longitudinal_majorant}.

For $630\le p<2304$ use $g_p,3.5,480$ for the three types by Lemmas~\ref{lem:ordinary_absolute_integrals} and~\ref{lem:ordinary_two_decay_estimates}.
We have
\[
 \begin{array}{c|r}
 p & \text{upper bound in millionths}\\ \hline
 126,\ldots,629 &1.4250\\
 630,\ldots,2303&0.0305
\end{array}
\]
The first step follows from adding the positive bounds on each range before rounding upward.
For all larger $p$ put $N:=2304$ and replace the untouched value by $230/p$ by Lemma~\ref{lem:ordinary_two_decay_estimates}. In Definition~\ref{def:ordinary_absolute_polynomial_bound} a monomial with $j$ singles and $k$ pairs has $l:=34-j-k\ge24$ untouched sites.

Let $E$ be its sum before multiplication by its coefficient.
We have
\[
 |E|\le 3.5^j480^k(230/N)^l(1+N/(l-1)).
\]
The first step follows from the bound per site and the integral estimate for the remaining power sum.
This follows by adding the first term to the integral from $N$ to infinity.

The sum with the rational coefficients of Definition~\ref{def:ordinary_absolute_polynomial_bound} is below $2.477\cdot10^{-11}$. Adding the three bounds with the inflation of Lemma~\ref{lem:ordinary_finite_sum} proves the assertion.
\end{proof}

\begin{theorem}[Ordinary upper bound]\label{thm:ordinary_mean_upper_bound}
For every fixed admissible 34-tuple the ordinary limit of Definition~\ref{def:ordinary_scaled_weight} satisfies $J^0<0.955005$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:ordinary_positive_translates} bounds the limit by the discrete sum. Lemmas~\ref{lem:ordinary_finite_sum}, \ref{lem:ordinary_transverse_remainder} and~\ref{lem:ordinary_longitudinal_remainder} give the finite part and the two disjoint remainders.
We have
\[
\begin{aligned}
 10^6 J^0
 &\le 954960.14+1.53\\
 &{}+1.25(30.61+0.99+0.48+0.001+0.110+0.510\\
 &{}+1.43+0.031+0.000025)\\
 &=955004.37253125<955005.
\end{aligned}
\]
The first step follows from adding the two signed sums and the upper bounds for the errors and tails. The first two terms bound the two signed sums. The positive terms in parentheses bound the errors and omitted ranges. Division by $10^6$ proves the theorem.
\end{proof}

\begin{theorem}[Common restriction]\label{thm:ordinary_common_restriction}
For the weight of Definition~\ref{def:ordinary_scaled_weight}, $\lim_{x\to\infty}\langle w_x\rangle_x<0.955361444$.
\end{theorem}
\begin{proof}
Add the correction of Lemma~\ref{lem:ordinary_normalization} to Theorem~\ref{thm:ordinary_mean_upper_bound}. The upper endpoints sum to $0.955005+0.000356444=0.955361444$.
\end{proof}

\subsection{The prime score for the scaled weight}\label{sec:score_comparison}

\begin{definition}[Two divisors]\label{def:comparison_two_divisors}
Use Definitions~\ref{def:pre_coefficients}--\ref{def:pre_inequalities}. Take $MN\asymp x$, $x^c\le N\le\sqrt x$, and one split $rq$ per squarefree modulus, at scales $R,Q$. Require $R\le Nx^{-c}$, $Q\le N$, $RQ^2\le x^{1-c}$ and $RQ\ge x^{1/2+c}$ for fixed $c>0$.
\end{definition}

\begin{definition}[Scale tests]\label{def:comparison_scale_tests}
Use one divisor of $r$ at scale $\Delta_*$ and two possibly equal divisors of $q$ with product at scale $S_*$. Put $H:=RQ^2/M$, $K:=MHS_*/\Delta_*$ and $J:=1+HS_*\Delta_*/N$. Require $H/S_*$, $\Delta_*H^2/N$, $J\sqrt K H^2/N$ and $JK^{3/2}H^2/(N\Delta_*)$ at most $x^{-c}$.
\end{definition}

\begin{definition}[Smooth factor]\label{def:comparison_smooth_factor}
Put $\eta:=10^{-6}$ and $t(v):=\log_x v$. For squarefree $q$ of length $\theta:=t(q)\in[0.52,0.592]$ require a divisor of length in $2\theta-1+[12,18]\eta$. Take a coefficient and a smooth sequence at scales $M,N$ with $MN\asymp x$ and $t(N)\ge2\theta-0.75+30\eta$.
\end{definition}

\begin{definition}[Three smooth factors]\label{def:comparison_three_smooth_factors}
Use the normalized cubic character sum and reciprocal sums $T_{r,q}$ of Definitions~\ref{def:pre_cubic}--\ref{def:pre_cubic_reciprocal}. Take $rq$ squarefree, $1<r\asymp R$, $q\asymp Q$, with the unit fixed modulo $r$ for each $r$. Use common weights at $M,H_1,H_2,H_3$ and put $Z:=MH_1H_2H_3$.
\end{definition}

\begin{definition}[Progression]\label{def:comparison_progression}
Fix admissible distinct integers $h_1,\ldots,h_{34}$. Put $m_j:=n+h_j$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$ and $b_1:=\varphi(W_0)\log x/W_0$. Choose $c\bmod W_0$ with $(c+h_j,W_0)=1$ for all $j$. Write $\pi$ for the prime indicator.
\end{definition}

\begin{definition}[Normalization]\label{def:comparison_normalization}
Fix $0\le g\in C_c^\infty(1,2)$ of integral one. For $p>w$ let $\lambda_{p,j}:=(1-p\mathbf1_{p\mid m_j})/(p-1)$. Set $\langle f\rangle_x:=(W_0b_1^{34}/x)\sum_{n\equiv c\bmod W_0}g(n/x)f(n)$.
\end{definition}

\begin{definition}[Profiles]\label{def:comparison_profiles}
Use Definitions~\ref{def:profiles_measure}--\ref{def:profiles_forms} and~\ref{def:profiles_low_thresholds}--\ref{def:profiles_discarded_roots} with $X:=0.2628609$, $Y:=0.2866$, $d:=Y/3477$ and prime cap $a:=0.14825$. Write $F_U,F_V$ for the two full profiles. Write $T_D:=F_D\mathbf1_{\mathcal R}$ for $D=U,V$ with the same discarded set $\mathcal R$ on full roots.
\end{definition}

\begin{definition}[Full sums]\label{def:comparison_full_sums}
For full $\mathbf r$ of squarefree product coprime to $W_0$ set $\Lambda(\mathbf r):=\prod_j\prod_{p\mid r_j}\lambda_{p,j}$ and $D(F):=b_1^{-34}\sum_{\mathbf r}F(\mathbf r)\Lambda(\mathbf r)$. Use the columns $y:=(D(F_V),D(F_V-F_U))^\top$ and $v:=(D(T_V),D(T_V-T_U))^\top$.
\end{definition}

\begin{definition}[List normalization]\label{def:comparison_list_normalization}
Use the probes, 48 lists and ordered distinct assignments in Definitions~\ref{def:profiles_auxiliary_divisors}--\ref{def:profiles_assignments}. Put $\widehat b_\ell:=2^{-e_\ell}b_\ell$ with the 48 integers of Definition~\ref{def:ordinary_list_scales}. Use $\widehat b$ once in each block, leaving both matrices unchanged. In particular $\widehat b_1=1$ for the empty list.
\end{definition}

\begin{definition}[Weight]\label{def:comparison_weight}
Use the symmetric $M$ and skew $S$ of Definition~\ref{def:profiles_weight}, including the factor $10^{-14}$. Let $z$ be the column obtained by stacking $y\otimes\widehat b$ over $v$. Put $w_x:=z^\top Mz$, $\mathcal D_x:=\langle w_x\rangle_x$ and $\mathcal A_x:=\sum_i\langle\pi(m_i)w_x\rangle_x$.
\end{definition}

\begin{lemma}[Quadratic comparisons]\label{lem:comparison_pointwise_weight_bounds}
There is a fixed $\delta>0$ with $w_x\ge\delta y_1^2$ and $w_x\ge(y_1-v_1)^2-(y_2-v_2)^2$ pointwise.
\end{lemma}
\begin{proof}
Take $y,v$ from Definition~\ref{def:comparison_full_sums}. Let $d_1,d_2$ be the differences of unit vectors at positions $(1,97)$ and $(49,98)$, respectively.

Put $S_*$ equal to the symmetric matrix with upper off-diagonal block $S$ and lower block $-S$ in the first 96 positions, zero elsewhere.

Use the two matrices of Lemma~\ref{lem:profiles_pointwise_inequalities}.
We have
\[
 M>0, M-S_*-d_1d_1^\top+d_2d_2^\top>0 .
\]
The first step follows from the criterion of positive trailing principal minors for the two symmetric forms. For a direct check, multiply entry $ij$ in either matrix by $10^{14}2^{16-f_i-f_j}$ where $f$ is the concatenation of the two exponent lists and two zeros. This is a positive scalar times a diagonal congruence. In decreasing order of $k$, replace each remaining entry by $(a_{kk}a_{ij}-a_{ik}a_{kj})/b$, with $b$ initially one and thereafter the preceding pivot. The bordered determinant identity gives the trailing principal minors. All 98 pivots in each calculation are positive. The final integers lie in $[2^{2867},2^{2868})$ and $[2^{2868},2^{2869})$, respectively.

Take $\delta$ equal to the least eigenvalue of $M$. Since $z_1=y_1$, the first bound follows. The skew term is $2y_1y_2\widehat b^\top S\widehat b=0$. Also $d_j^\top z=y_j-v_j$ by Definition~\ref{def:comparison_list_normalization}. The second matrix therefore gives the second bound.
\end{proof}

\begin{definition}[Erasure]\label{def:comparison_erasure}
Let $E_iF$ insert $r_i=u$ and sum against $1/(b_1\varphi(u))$ subject to all full-root conditions. Write $U_i:=E_i(F_U-T_U)$, $V_i:=E_i(F_V-T_V)$. For retained arrays use $D_i$, $(R,S)_x$, $[R,S]_f$, $Q_f$ and $Q$ of Definitions~\ref{def:prime_lists_arrays}--\ref{def:prime_lists_forms}, with the sum over all deletions.
\end{definition}

\begin{lemma}[Prime evaluation]\label{lem:comparison_prime_evaluation}
We have $\mathcal A_x\ge Q_\pi(U,V)$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
Use the average of Definition~\ref{def:comparison_normalization} and the erasure in Definition~\ref{def:transfer_erasure}. On $\pi(m_i)=1$ we have $m_i>x^a$, so every $\lambda_{p,i}$ in the full sum is $1/(p-1)$. Their product on a squarefree inserted coordinate is $1/\varphi(u)$. Combining this with one factor $b_1^{-1}$ gives exactly Definition~\ref{def:comparison_erasure}.
We have
\[
 \begin{aligned}
 \mathcal A_x
 &\ge\sum_i\langle\pi(m_i)(D_i(V)^2-D_i(V-U)^2)\rangle_x\\
 &=2[U,V]_\pi-[U,U]_\pi=Q_\pi(U,V).
 \end{aligned}
\]
The first step follows from Lemma~\ref{lem:comparison_pointwise_weight_bounds} and linearity of erasure. The second step expands the difference of squares. The last step is Definition~\ref{def:comparison_erasure}. The bound holds for every value of the nonempty list coordinates.
\end{proof}

\begin{lemma}[Retained supports]\label{lem:comparison_retained_supports}
The arrays of Definition~\ref{def:comparison_erasure} satisfy Definitions~\ref{def:prime_lists_inner_roots}--\ref{def:prime_lists_arrays} and~\ref{def:prime_lists_profiles}. Truncating $V$ through 3190 gives Definition~\ref{def:signed_square_erasure}.
\end{lemma}
\begin{proof}
The three coefficient arrays in Definition~\ref{def:profiles_rows} are the same 52, 1378 and 1235 integers as in Definitions~\ref{def:signed_square_coordinate_functions}--\ref{def:signed_square_full_profiles}. The two last knots are $X<3189d$ and $Y=3477d$. The insertion masses are bounded by Lemma~\ref{lem:exterior_harmonic_mass}. Thus all the retained arrays are uniformly bounded. The mask in Definition~\ref{def:comparison_profiles} is imposed before insertion is summed.

Write $s'$ for the retained total and $C(y)$ for the retained sum of prime lengths at least $y$. For the inner test put $(s_*,b,c_*,e_*):=(0.2133,0.1798,0.25292,0.325858)$. For the outer test use $(0.23698,0.2,0.272938,0.346058)$.
When $s'>s_*$ the full total exceeds $s_*$. For $2\eta\le y<0.007$ the test is imposed for this deletion by Definition~\ref{def:profiles_low_thresholds}. At the other cuts take $y_j:=0.007+0.0015j$, $0\le j<28$. Take $y_j\le y<y_{j+1}$.
We have
\[
 C(y)\le 0.0005m_j
 \le\max(b,\min(c_*-1.5y_{j+1},e_*-3y_{j+1})).
\]
The first step follows from rounding up the full sum prime by prime.
The second step follows from the integer threshold of Definitions~\ref{def:profiles_rounded_sums}--\ref{def:profiles_cutoffs}. If the full total is at most $X$, the stronger inner threshold implies the outer one. In the last interval the bound is $b$, hence $C(0.049)\le b$ by monotonicity. This also gives the additional linear cut of Definitions~\ref{def:transfer_small_lengths}--\ref{def:transfer_larger_lengths} on the larger lengths. Below $0.007$ the respective bounds for $C(y)+3y$ on an excess are $0.26292+0.0105$ and $0.2866+0.0105$. This proves the support assertions, including the truncation of $V$ through interval 3190.
\end{proof}

\begin{lemma}[Progressions]\label{lem:comparison_progressions}
The supports in Lemma~\ref{lem:comparison_retained_supports} admit the short, nested and mixed estimates of Theorem~\ref{thm:short_products_average}, Theorem~\ref{thm:prime_lists_five_prime_remainder} and Lemma~\ref{lem:prime_lists_mixed_replacement} and Lemma~\ref{lem:prefix_mixed_replacement}, respectively.
\end{lemma}
\begin{proof}
Choose the class in Definition~\ref{def:comparison_progression} by the Chinese remainder theorem. Every prime dividing a nonzero difference $h_i-h_j$ eventually divides $W_0$. Thus for $p>w$ the selected residues $h_i-h_j$ at the erased site are distinct units. Expand the two retained products at such primes. At a selected prime there are at most $3\cdot33$ consistent choices of site and sides. The unselected reciprocal totients sum to $O(b_1)$ per coordinate by Lemma~\ref{lem:exterior_harmonic_mass}. This cancels the 66 inverse factors in the two sums. The resulting divisor weights are allowed by Definition~\ref{def:transfer_saving}.

Through total length $0.4999$ use Lemmas~\ref{lem:short_products_factor_grouping}--\ref{lem:short_products_sharp_cuts} with Lemma~\ref{lem:pre_classical}. Above it, Lemmas~\ref{lem:short_products_unit_classes_and_transfer}--\ref{lem:short_products_bilinear_estimate} and~\ref{lem:short_products_larger_moduli}, Lemmas~\ref{lem:prime_lists_tails}--\ref{lem:prime_lists_two_factors} and Lemma~\ref{lem:prefix_factor_estimates} give the enlargements and divisor placements. In the short range two inner roots meet the extra sum condition by Lemma~\ref{lem:short_products_two_inner_roots}. On the larger range Lemma~\ref{lem:comparison_retained_supports} gives the separate parent conditions. The added primes have lengths at most $1.5\eta$. Averaging over the products in Lemma~\ref{lem:prime_lists_transfer} costs a fixed logarithmic power and one more divisor weight. Excluding their prime factors costs $O(x^{1-0.5\eta})$ after summation.

For the scale check let $T$ run over $0.52498$, the 70 levels of Definition~\ref{def:prime_lists_levels} and the 16 of Definition~\ref{def:prefix_levels}.

Let $a'$ be the corresponding split threshold, starting with $0.4$. Take $\theta\in T+[4,5]\eta$, $\gamma\in[a'-\eta,1/2]$ and $u_0=0.299985$ at the first two levels, $0.300020$ thereafter. The placements give the following lengths up to dyadic errors.
We have
\[
 \begin{aligned}
 f&\in[10,14]\eta,& u&\in u_0+[-2,0]\eta,& v&\in 2\theta-1+[18,30]\eta,\\
 t(R)&=\gamma-f,&t(Q)&=\theta-\gamma+f,&h&=2\theta-1+f,\\
 t(\Delta_*)&=u,&t(S_*)&=v,&k&=1-\gamma+h+v-u .
 \end{aligned}
\]
The first step follows from the three placement deficits. The remaining lines give the two modulus lengths and $h=t(H)$, $k=t(K)$ in Definition~\ref{def:comparison_scale_tests}. In each dyadic block choose one split per modulus, one available divisor per first factor and the same available divisor twice per second factor. The four bounds in Definition~\ref{def:comparison_two_divisors} hold with $c=10^{-7}$ since $t(Q)<\gamma$, $t(RQ^2)<0.65$ and $t(RQ)>0.52$.

Substitute the two endpoints for each of $\theta,\gamma,f,u,v-2\theta+1$. Use units $\eta$ and take the maximum of each expression over all $87\cdot32$ vertices.
We have
\[
 \begin{array}{c|r}
 h+v+u-\gamma&-25\\
 h-v&-4\\
 u+2h-\gamma&-41\\
 k+4h-2\gamma&-200060\\
 3k+4h-2\gamma-2u&-22
 \end{array}
\]
The first step follows from taking the endpoint maximum separately for each affine expression.
Each expression is affine, so the bounds hold throughout the boxes. The first keeps $J$ bounded and the last two use twice the respective exponents. The margins absorb dyadic errors. Property $S$ follows from Lemma~\ref{lem:short_products_factor_grouping} for the truncated convolutions and Lemma~\ref{lem:prime_lists_expansion} for the rough expansions. Thus Lemma~\ref{lem:pre_bilinear} gives the bilinear estimate. The passage from coherent classes to bounded lists uses Lemma~\ref{lem:prime_lists_transfer}.

For the short three-factor case, Lemma~\ref{lem:short_products_splitting_and_density} gives single dense divisibility at $3\eta$. In Lemma~\ref{lem:pre_three_factors} the threshold $1/18+28(0.0125)/9+2(3\eta)/9$ is below $0.1$, and $0.524985<0.52499$. At $T=0.525858$ use $0.01294$ and $0.09647$ instead, as in the unconditional part of Theorem~\ref{thm:short_products_higher_cutoff}. The threshold is $0.095814$ and $0.525863<0.52587$.

For the other smooth applications use Lemmas~\ref{lem:prime_lists_individual_divisors} and~\ref{lem:prime_lists_character_sums}--\ref{lem:prime_lists_three_factors} and Lemma~\ref{lem:prefix_factor_estimates}. Lemma~\ref{lem:pre_smooth} applies since the divisor mesh in Definition~\ref{def:comparison_smooth_factor} is at most $2\eta$ and the smooth length is at least $2\theta-0.75+31\eta$ before localization. This includes length $0.342$ at $T=0.525858$. For the three factors in Definition~\ref{def:comparison_three_smooth_factors}, let $h^*$ be the residual exponent bound in the corresponding level. Substitution gives $5(2\theta-1+42\eta)+h^*\le0.4995$ and $7\theta-3+2h^*\le0.9995$. The first implies $R^4M\le Q$ for the conductor split of Definition~\ref{def:prime_lists_conductor_split}. The second gives $t(RZ/Q^2)\le0.9995+123\eta-1+o(1)<0$ after the three Poisson summations. The unit reduced modulo $r$ is fixed there and the weights after separation are common to the moduli. Thus Lemma~\ref{lem:pre_cubic} applies. Conductors through $x^{0.4998}$ use Lemma~\ref{lem:prime_lists_character_sums} as in Lemma~\ref{lem:prime_lists_small_conductors}.

For the local means fix $m_i$ on a prime list and a prime $p\nmid W_0m_i$. Among the $p-1$ units, one hits each retained site.

Denote the means of a single factor, a same-site pair and a distinct-site pair by $l_1,l_2,l_3$ in that order.
We have
\[
 l_1=-\frac1{(p-1)^2},
 l_2=\frac1{p-1}+\frac{p-2}{(p-1)^3},
 l_3=-\frac{p+1}{(p-1)^3}.
\]
The first step follows from using $-1$ on a hit and $1/(p-1)$ otherwise. At $p\mid m_i$ only the constant terms survive. As in Lemma~\ref{lem:prime_lists_local_means}, retain just the empty state and the matching pair of mass $1/(p-1)$. The product of the absolute local sums is $O(b_1^{33})$ by the bound $1+33/(p-1)+O(p^{-2})$ away from $W_0m_i$. The normalized error is $O(\sum_{p>w}p^{-2}+\sum_{p\mid m_i}1/p)=o(1)$ because the lists have bounded length and all their primes exceed a fixed power of $x$. At $W_0$ the factor is $1/\varphi(W_0)$. The remaining normalization is $W_0b_1/\varphi(W_0)=\log x$, so the prime atom has mass one by Lemma~\ref{lem:short_products_unweighted_lists}.
\end{proof}

\begin{lemma}[Exterior squares]\label{lem:comparison_exterior_squares}
The bounds of Lemma~\ref{lem:prime_lists_outer_bound} and Lemmas~\ref{lem:prefix_support}--\ref{lem:prefix_base_coefficients} apply to every exterior prefix of the arrays in Definition~\ref{def:comparison_erasure}.
\end{lemma}
\begin{proof}
For a prefix ending at $k$, write $Y_k:=\sum_{i=3191}^k\gamma_i V(i)$ with Definition~\ref{def:prefix_fixed_weights}. Its retained lengths exceed $0.23698$. The same holds for the prime terms $A,T_*$ of Definition~\ref{def:prefix_assignment} since $3089d>0.23698$. All three arrays meet Definition~\ref{def:exterior_outer_support} by Lemma~\ref{lem:comparison_retained_supports}. In particular, whenever $C(y)>0.2$ the bound $C(y)+1.5y\le0.2866$ holds.

For the 339 base weights use Theorems~\ref{thm:exterior_outer_average} and~\ref{thm:exterior_outer_inequality} and Lemma~\ref{lem:exterior_marked_mass}. In Lemma~\ref{lem:exterior_reduced_pairs} divide both entries by their greatest common divisor before using Lemma~\ref{lem:exterior_hybrid_large_sieve} with $k=1$. The common divisor imposes a coprimality condition on the varying modulus that can be dropped after squaring. In Lemma~\ref{lem:exterior_averaging_the_fixed_characters} the denominator is one and $k$ is the fixed conductor. The varying characters are primitive and their moduli are coprime to $k$. Translation from $[-V,V]$ to $[2V,4V]$ multiplies the coefficients by phases of modulus one. This verifies both hybrid sieve applications.

One can also derive the needed smooth estimates together. For the base weights and the five-prime cover the divisor lengths are at most $0.552$ and $0.6034$, respectively. Enlarge to exponent $0.573210$ as in Lemma~\ref{lem:prime_lists_outer_mean}. The smooth length is at least $0.3966-o(1)>2(0.573210)-0.75+30\eta$. For the additional marks of Definitions~\ref{def:prefix_rows}--\ref{def:prefix_common_denominator} use instead $\theta_j:=2K_jd+10\eta$ for the enclosing prefix. Take the five pairs $(K_j,Y_j)$ there.
We have
\[
 0.548252<\theta_j<0.592,
 1-2Y_j/10^4>2\theta_j-0.75+31\eta .
\]
The first step follows from substituting the five integer pairs. The divisor length bound is $2Y_j/10^4$. If a prime length $u\ge0.049$ occurs in an enlarged modulus, its tail plus $u$ is at most $0.54825$. Below that cutoff and above $2\eta$, use $0.2+0.2866+0.049$ when one parent is below threshold. With two excesses use $2K_jd-2u$ below $0.007$ and $0.545876-2u$ above it. The bounds give the required divisor by Lemma~\ref{lem:prime_lists_individual_divisors}. Lemma~\ref{lem:pre_smooth} now applies to each expansion.

For the separate marked triples of Lemma~\ref{lem:signed_square_one_smooth_factor} the divisor length is below $0.6588815$ and the enlarged exponent is at most $0.525900$. Here $0.3411185>2(0.525900)-0.75+30\eta$ and Lemma~\ref{lem:signed_square_single_dense_divisibility} gives mesh $3\eta$. This also supplies the smooth estimate for the signed block.

For each such expansion the unit mean on a divisor $u$ coprime to the modulus $q$ is $x/(uq)+O(\tau(q)/\varphi(q))$, by inclusion and exclusion. Otherwise it is zero. The summed normalized error is at most $x^{0.6588815-1+o(1)}$. Under the resulting independent prime averages, the only single-prime terms of order $1/p$ apart from the empty term are matching pairs, as in Theorem~\ref{thm:exterior_outer_average}. At a marked divisor the error is bounded by a constant times the sum of reciprocals of its prime factors. This tends to zero uniformly. Thus the harmonic costs of Lemmas~\ref{lem:prime_lists_outer_mean}--\ref{lem:prime_lists_outer_bound} and Lemmas~\ref{lem:prefix_support}--\ref{lem:prefix_base_coefficients} apply.
\end{proof}

\begin{lemma}[Five-prime contribution]\label{lem:comparison_five_prime_contribution}
For the last ten inner intervals the first square costs at most Definition~\ref{def:prefix_interval_charges} and the second at most Definition~\ref{def:prefix_prices}, with the stated corrections.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:comparison_progressions} and Theorem~\ref{thm:short_products_average}, a product of two inner intervals through index sum 6369 has its diagonal mean, since $6369d<0.52498$. Above this bound write the indices as $3189-u,3189-v$. The exception is $u+v\le8$ with $u,v\ge0$, giving $9\cdot10/2=45$ ordered pairs. Both indices are among the last ten. We keep the entire square on those intervals.

Let $S_0$ be the five-prime set of Definition~\ref{def:prime_lists_five_primes}. For each list test $P$ used here, Theorem~\ref{thm:prime_lists_five_prime_remainder} gives the diagonal mean for $P-\mathbf1_{S_0}\Phi_P$.
We have
\[
 \Phi_P=\sum_{\mathcal P}(-1)^{5-|\mathcal P|}
 \prod_{A\in\mathcal P}(|A|-1)! P(u_{\mathcal P}).
\]
The first step follows from the merged coefficient formula in Theorem~\ref{thm:prime_lists_five_prime_remainder}.
Here $\mathcal P$ partitions the five positions and $u_{\mathcal P}$ lists the block sums. Indeed the convolution logarithm of the rough indicator gives a block of size $j$ the coefficient $(-1)^{j-1}j!/j$. At most four rough factors are handled by Lemmas~\ref{lem:prime_lists_expansion}--\ref{lem:prime_lists_few_rough_factors}. An original position of length between $0.07$ and $0.19$ can contain none of the five exceptional smooth factors of Definition~\ref{def:short_products_five_smooth_factors}. It cannot fit in their remainder of length below $11/1875$ either. For five primes outside $S_0$ a witnessing pair has length at least $0.40352$ in base $m_i$ and at most $0.43+o(1)$. This is the bilinear range of Lemma~\ref{lem:comparison_progressions}. This argument uses only the nonexceptional assertion of Theorem~\ref{thm:short_products_higher_cutoff}.

For the prime indicator the one-block term has weight $24$. The two identities of Lemma~\ref{lem:signed_square_pointwise_identities} and their means in Lemma~\ref{lem:signed_square_signed_averages} apply on the whole inner square.
We have
\[
 0\le[R,R]_{24\mathbf1_{S_0}}\le(417+64081)10^{-9}\|R\|_x^2+o(1).
\]
The first step follows from positivity of the square and the indicator.
The last step follows from subtracting the identities and dropping the nonnegative four-prime term. The constants follow from Lemma~\ref{lem:signed_square_mass_bounds}. In the first square the diagonal allowance is already $417\cdot10^{-9}$. Thus only $64081\cdot10^{-9}/H_0$ is added on these intervals, as in Lemma~\ref{lem:prime_lists_first_square}. The higher nested differences have zero merged test by Lemma~\ref{lem:prime_lists_successive_differences}.

For the second square at $k\le3331$ apply the merged formula to the products $F_{c1}F_{c'1}/K$ of Definition~\ref{def:prefix_list_denominator}. The base share at cutoff $0.0699$ bounds the denominator away from zero by Lemma~\ref{lem:prefix_list_limit}. On merging, the terms combine into a square for each partition.

For an upper bound keep the actual form at odd block counts and the subtracted diagonal mean with its sign at even block counts. Each omitted term is nonpositive. At most three level ranges meet the ten intervals because two successive full widths total at least 14.

Write $e_c$ for the price in Definition~\ref{def:prefix_merging}.
We have
\[
 \frac{3(64498W_c^++417W_c^-)}{24\cdot10^9}\le e_c
\]
The first step follows from Lemma~\ref{lem:prefix_corrections}. The factor three comes from Cauchy--Schwarz. The two weights multiply the respective upper bounds for the actual mass and the diagonal mass of $S_0$. This charge precedes division by the second allocation. For $k\ge3332$ all ten are assigned to $T_*$. Its pure prime square cancels pointwise by Lemma~\ref{lem:prefix_quadratic_bound}, and every remaining mixed product with $T_*$ has sum at most $3189+3179=6368$. The only cost on $T_*$ is then its exterior center in Definition~\ref{def:prefix_prices}.
\end{proof}

\begin{lemma}[Charged inequality]\label{lem:comparison_charged_inequality}
With $Q_c$ the charged form of Definition~\ref{def:profiles_charged_expression}, $Q_\pi(U,V)\ge Q_c-0.000005874+o(1)$.
\end{lemma}
\begin{proof}
Restrict $V$ through 3190. The mask meets Definition~\ref{def:signed_square_allowable_restrictions} by Lemma~\ref{lem:comparison_retained_supports}. The signed identities use a pair with one inner array and total length at most $6379d<0.525858$. Lemma~\ref{lem:comparison_progressions} supplies the required ranges and Lemma~\ref{lem:comparison_exterior_squares} gives the marked square. The norm bounds of Lemma~\ref{lem:signed_square_erased_norms} hold after the mask by insertion Cauchy--Schwarz. In Theorem~\ref{thm:signed_square_prime_block} the omitted term is a nonnegative square.

Set the parameter to 44.
We have
\[
 0.000000417(0.266)+45(0.0000000646)+0.00012564/44
 <0.000005874 .
\]
The first step follows from inserting the three upper bounds in the signed comparison. The first term bounds the mean correction using $2(u,v)-\|u\|^2\le\|v\|^2$. The second bounds the inner square by Lemma~\ref{lem:signed_square_inner_error} and the third bounds the outer one by Lemma~\ref{lem:signed_square_second_error}. The diagonal mixed product is unchanged by this truncation because $U$ ends at 3189.

For each prefix $3191\le k\le3477$ use Definitions~\ref{def:prefix_assignment}--\ref{def:prefix_fixed_weights}. Assign in order of priority over $1\le l\le3189$.
We have
\[
 \begin{array}{lr}
 k+l\le6064 &783510\\
 6065\le k+l\le6448 &107862\\
 k\ge3332,\ l\ge3180 &1460\\
 6449\le k+l\le6566\ \text{among the rest}&18316\\
 k+l>6566\ \text{among the rest}&4095 .
 \end{array}
\]
The first step follows from intersecting the index ranges with $1\le l\le3189$ at each prefix.
Count by intersecting each range in $l$ with $[1,3189]$ after removing the earlier ones. The first range gives zero diagonal product since $6064d<0.4999$.

In the second, Lemmas~\ref{lem:prime_lists_five_prime_identity}--\ref{lem:prime_lists_mixed_replacement} and~\ref{lem:prime_lists_first_square} give the nested square. The fourth range uses Lemmas~\ref{lem:prefix_factor_estimates}--\ref{lem:prefix_mixed_replacement} through $6566d<0.54122$. The other two retain $\pi$. The same denominator is used for every term of a prefix.

For the second square take $B,Z,\beta,C_v$ and $t_v$ of Definitions~\ref{def:prefix_common_denominator} and~\ref{def:prefix_second_square} and Lemma~\ref{lem:prefix_quadratic_bound}, so $B=\sum_v t_v B_v$.

At one site write $Y_k$ for its divisor sum. Expand the square with the same $Z$ in every component.
We have
\[
 \begin{aligned}
 0&\le\sum_v t_v B_v(\sqrt\beta(Y_k-C_v)+Z/(\sqrt\beta B))^2\\
 &=\beta\sum_v t_vB_v(Y_k-C_v)^2+2Y_kZ
 +\frac{Z^2}{\beta B}-\frac{2Z}{B}\sum_v t_vB_vC_v .
 \end{aligned}
\]
The first step follows from $t_vB_v\ge0$.
The last step follows from the sum of these weights. At $B=0$ the numerator vanishes by Lemma~\ref{lem:prefix_list_limit} and we set the quotients to zero.

At a prime put $\lambda:=w_0/\kappa$ as in Definition~\ref{def:prefix_second_square}. Then $B=\lambda p_x$ and $\sum_v t_vB_vC_v=(r_x A/p_x+T_*/2)/\beta$. Thus the coefficient of $T_*^2$ in the last two terms is zero. Including the exterior centers gives the coefficients $\kappa(p_*-r_*)/p_*^2$ and $\kappa/(4r_*)$ divided by $w_0\beta$ for $A$ and $T_*$ in the limit. The numerators are below $2.69868$ and $3.37977$ by Lemma~\ref{lem:prefix_base_coefficients}.

For the remaining diagonal coefficients the affine lower denominators and upper cell masses in Lemmas~\ref{lem:prefix_cell_bounds}--\ref{lem:prefix_rational_evaluation} give the entries $D_{cj}$. The 16 counts, including the prime at each level, total 637599. Each cell contributes at most its upper mass times the squared test divided by the positive lower denominator. Lemmas~\ref{lem:comparison_exterior_squares} and~\ref{lem:comparison_five_prime_contribution} justify both squares including the merged terms.

Use $P_{kl}$ from Definition~\ref{def:prefix_interval_charges} and the prefix $Y_k$ in Lemma~\ref{lem:comparison_exterior_squares}.
We have
\[
 2[U,Y_k]_\pi\ge-\|Y_k\|_x^2-\sum_lP_{kl}\|U(l)\|_x^2+o(1).
\]
The first step follows from adding Lemma~\ref{lem:prefix_quadratic_bound} to the first square. The 70 positive heights in each row are nonincreasing, so their successive differences in the first square are nonnegative. Their allocation and the second allocation sum to one.

Multiply by $\omega_k:=1/\gamma_k-1/\gamma_{k+1}$ with $1/\gamma_{3478}:=0$. These numbers are nonnegative by Lemma~\ref{lem:prefix_fixed_table}. Their tail from $i$ equals $1/\gamma_i$. Thus each $V(i)$ occurs once on the left and each squared norm has coefficient $\gamma_i$ on the right by disjointness. For each $l$, Lemma~\ref{lem:prefix_fixed_table} gives $\sum_k\omega_k P_{kl}\le a_l$ with the same integers as in Definition~\ref{def:profiles_forms}. These weights include the corrections of Lemma~\ref{lem:comparison_five_prime_contribution}. Adding the truncated estimate proves the claim.
\end{proof}

\begin{lemma}[Bounds]\label{lem:comparison_quadratic_lower_bounds}
We have $\liminf Q_\pi(U,V)\ge0.9553671275858655$ and $\liminf Q(U,V)\ge0.9553730015858655$.
\end{lemma}
\begin{proof}
For interval $l$ write $b_l^-$ for the lower endpoint of the twice mixed integral and $u_l^+,v_l^+$ for the upper inner and outer squared integrals in Lemma~\ref{lem:profiles_integral_enclosures}. Use the endpoints in Section~\ref{sec:values_integrals} in units of $10^{-25}$. Use $a_l,\gamma_l$ of Definition~\ref{def:profiles_forms}.
We have
\[
 \sum_l(b_l^--u_l^+)\ge0.963611021798814822,
 \sum_l(a_lu_l^++\gamma_lv_l^+)\le0.008094397060914398.
\]
The first step follows from subtracting upper endpoints from lower endpoints.
The second step follows from Lemma~\ref{lem:prefix_fixed_table}. The difference of these two bounds is $0.955516624737900424$. We use the weaker lower bound $0.9555153625858655$ in the remaining estimates.

For the mask take $(v,u,f,p,q):=10^{-9}(3194,1129,2729,28360,2310)$ from Lemma~\ref{lem:profiles_discarded_mass}.

Apply Lemma~\ref{lem:profiles_restriction_loss}.
We have
\[
 \begin{aligned}
 2\sqrt{34vp}+2\sqrt{34uq}&\le0.000129824704,\\
 1.764f+0.969u+2.075v&\le0.000012535507.
 \end{aligned}
\]
The first step follows from Cauchy--Schwarz on the two projections, with the repeated profile counted 34 times.
The second step follows from the insertion bounds for the difference and the two charged squares. Their sum is below $0.000142361$.
We have
\[
 \begin{aligned}
 \liminf Q_c&\ge0.9555153625858655-0.000142361=0.9553730015858655,\\
 \liminf Q_\pi(U,V)&\ge0.9553730015858655-0.000005874=0.9553671275858655 .
 \end{aligned}
\]
The first step follows from subtraction for the same mask as in Theorem~\ref{thm:profiles_restricted_prime_sum}.
The second step follows from Lemma~\ref{lem:comparison_charged_inequality}.

Since the two charges in Definitions~\ref{def:profiles_forms}--\ref{def:profiles_charged_expression} are nonnegative, $Q(U,V)\ge Q_c$.
\end{proof}

\begin{lemma}[Ordinary mass]\label{lem:comparison_ordinary_mass}
We have $\mathcal D_x\to\mathcal D$ with $0<\mathcal D\le0.95536081653125$.
\end{lemma}
\begin{proof}
Theorem~\ref{thm:ordinary_common_restriction} gives existence of the limit for this weight. The first coordinate of Definition~\ref{def:comparison_weight} is the unrestricted outer divisor sum. By Lemmas~\ref{lem:profiles_unrestricted_comparison} and~\ref{lem:profiles_bare_sums} its square has limiting average above $0.999999664$. Lemma~\ref{lem:comparison_pointwise_weight_bounds} therefore gives strict positivity of the lower limit.

For the first 96 coordinates use Lemmas~\ref{lem:ordinary_normalization}--\ref{lem:ordinary_monomial_counts} and Theorem~\ref{thm:ordinary_mean_upper_bound}. The list normalization in Definition~\ref{def:comparison_list_normalization} is applied once per list. Let $J^0$ denote the ordinary limit with the last two coordinates set to zero as in Definition~\ref{def:ordinary_scaled_weight}.
We have
\[
 \begin{aligned}
 10^6J^0&\le954960.14+1.53+1.25(30.61+0.99+0.48\\
 &{}+0.001+0.110+0.510+1.43+0.031+0.000025)\\
 &=955004.37253125 .
 \end{aligned}
\]
The first step follows from the finite sum, the two tails and the error bounds of Theorem~\ref{thm:ordinary_mean_upper_bound}.
The last step follows from adding the exact terms before rounding. The only nonzero entries of the last two columns above the last two rows occur in rows 1 and 49. They are unchanged by the two list factors. The common restriction therefore has the limit in Theorem~\ref{thm:profiles_ordinary_correction}, at most $0.000356444$. Addition gives $0.95500437253125+0.000356444=0.95536081653125$.
\end{proof}

\begin{definition}[Residue laws]\label{def:comparison_residue_laws}
For $w<p\le x^a$ take independent uniform residues of $n$ modulo $p$. Write $\mathbb E$ for expectation. In a second law, denoted by $\mathbb E_*$, use mutually independent Bernoulli indicators of mean $1/p$ for the events $p\mid m_j$ over all pairs $(p,j)$. Keep every squarefree root constraint in both laws.
\end{definition}

\begin{definition}[Erased weight]\label{def:comparison_erased_weight}
Put $w_x^{(i)}$ equal to $w_x$ with all indicators at site $i$ set to zero, including those of the probes. Define $\mathcal N_x:=b_1^{33}\sum_i\mathbb E[w_x^{(i)}]$. Write $\mathcal N_x^*$ for the same sum under $\mathbb E_*$ and $\mathcal D_x^*:=b_1^{34}\mathbb E_*[w_x]$.
\end{definition}

\begin{lemma}[Convergence]\label{lem:comparison_erased_limits}
We have $\mathcal D_x^*-\mathcal D_x=o(1)$, and $\mathcal N_x,\mathcal N_x^*$ have a common finite limit $\mathcal N$.
\end{lemma}
\begin{proof}
Compare the laws in Definition~\ref{def:comparison_residue_laws} for the weight in Definition~\ref{def:comparison_erased_weight}. By Lemma~\ref{lem:profiles_ordinary_sampling} the progression mean in Definition~\ref{def:comparison_weight} equals $b_1^{34}\mathbb E[w_x]+o(1)$. In both laws a probe at the erased site has $K_i(u)=u$ since only divisor one survives. Thus it gives the same fixed constant in every assignment. The root factors there give $E_i$ exactly. The progression version $b_1^{-1}\sum_i\langle w_x^{(i)}\rangle_x$ differs from $\mathcal N_x$ by $o(1)$ by the same counting argument. Indeed two roots and two lists use total length at most $2(0.2866+0.213)=0.9992$ even before removing any conditions.

First consider products containing a last-block entry. By the vanishing entries in Lemma~\ref{lem:comparison_ordinary_mass} they have no probes. At a retained prime, a lone root has mean zero and a matching pair has mean $1/(p-1)$. A pair at distinct sites has mean $-1/(p-1)^2$ under $\mathbb E$ and zero under $\mathbb E_*$.

Summing the absolute errors as in Lemma~\ref{lem:profiles_bare_sums} gives $O(\sum_{p>w}p^{-2})=o(1)$ after normalization. The matched-root integrals have limits by Lemma~\ref{lem:profiles_projection_limits}. In the erased case insert two coordinates separately at the retained root. Each is constrained against that root. Removing collisions costs $O(\sum_{p>w}p^{-2})$ by Lemma~\ref{lem:profiles_one_coordinate}. Splitting each coordinate at $2\eta$ gives the same finite lists and absolutely continuous residual lengths as in Lemma~\ref{lem:profiles_projection_limits}. Both full masks have only null boundaries after the constant cell tests are evaluated. This proves convergence for these terms.

For the other entries use the radial Fourier expansion of Definitions~\ref{def:profiles_local_factors}--\ref{def:profiles_ordinary_matrix}. We detail the effect of erasure on that argument. At an unerased site the single-site laws agree.

At fixed frequencies the generic local factor is $1+O(1/p)$ and the value at a hit is bounded. Expanding in the hit indicators shows that the two joint expectations differ by $O(1/p^2)$ locally. Indeed the constant and single-hit terms agree and any two distinct hits have probability zero or $1/p^2$. Removing a repeated root prime on the same side also costs $O(1/p^2)$ locally. If two different sites use it, either neither is hit, just one is hit, or both are hit with probability at most $1/p^2$. Each unhit occurrence contributes a factor $1/(p-1)$. The same estimate holds when one of the sites is erased. Thus the factorization has relative error $O(\sum_{p>w}p^{-2})$ uniformly before Fourier integration, since each expected local factor is $1+O(1/p)$.

Without erasure, Lemmas~\ref{lem:profiles_triangular_factors}--\ref{lem:profiles_local_limit} and~\ref{lem:profiles_endpoint_approximation}--\ref{lem:profiles_integrability} give the same limit for both laws. With erasure the two factors at the deleted site are separate.
We have
\[
 H_x(r):=\frac1{b_1}\prod_{w<p\le x^a}(1+e^{irt(p)}/(p-1)).
\]
The first step follows from the two choices at each prime of the inserted coordinate.
Here the 33 other sites use $b_1^{-1}$ per pair, leaving $b_1^{-1}$ per inserted coordinate. For fixed $r$, expansion gives the one-coordinate transform of Lemma~\ref{lem:profiles_local_limit}. Its mass outside $[0,A]$ is $O(e^{-A})$ by weighting the product with $e^{t(p)}$. The endpoint smoothing of Lemma~\ref{lem:profiles_endpoint_approximation} still applies, since each inserted occurrence costs $O(1/p)$ and the same divisor bound holds.

To justify integration, $|H_x(r)|\ll d_x(r)$ by taking logarithms, where $d_x$ is Definition~\ref{def:profiles_local_size}. Write $L_x:=\log x$. After integrating against the rapidly decreasing transform of the coordinate factor, Lemma~\ref{lem:profiles_frequency_estimates} gives $O((1+|r|)^{-1})$ through $L_x^{1/4}$ and $O((\log L_x)^C/L_x^{1/4})$ from there to any fixed power of $L_x$. For the latter split the coordinate frequency at $|r|/2$. The part beyond that point is negligible by rapid decay and the bounded mass. The remaining sites cost at most powers of $\log(2+|r|)\log(2+|s|)$ in the small range and $(\log L_x)^{O(1)}$ in the larger range by Lemma~\ref{lem:profiles_triangular_factors} and Cauchy--Schwarz, with $s$ the second radial frequency.

Each smoothed radial transform supplies another factor $O((1+|r|)^{-1})$ and rapid decay beyond the inverse smoothing scale. Thus both small-frequency integrals have integrable majorants, and a frequency above $L_x^{1/4}$ costs $O(L_x^{-1/4}(\log L_x)^{O(1)})$ through a sufficiently high fixed power. The remaining tails tend to zero by the smoothing bound of Lemma~\ref{lem:profiles_integrability} and the uniform polynomial bound of Lemma~\ref{lem:profiles_triangular_factors}. The fixed-frequency limits therefore pass through the integrals. There are finitely many rows and assignments. This proves both assertions.
\end{proof}

\begin{lemma}[Erased lower bound]\label{lem:comparison_erased_lower_bound}
We have $\mathcal N\ge0.9553730015858655$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:comparison_pointwise_weight_bounds} after setting the indicators at $i$ to zero. Under $\mathbb E_*$ the retained prime factors in different sites are independent and centered.

Take $R,S$ as in Definition~\ref{def:comparison_erasure}.
We have
\[
 b_1^{33}\sum_i\mathbb E_*[D_i(R)D_i(S)]
 =b_1^{-33}\sum_{i,\mathbf r}\frac{R_i(\mathbf r)S_i(\mathbf r)}{\varphi(r_\circ)}
 =(R,S)_x .
\]
The first step follows from the second moment $1/(p-1)$ at each matched prime and zero for any unmatched occurrence.
The last step follows from the retained norm. The difference of squares now gives $\mathcal N_x^*\ge Q(U,V)$. Apply Lemmas~\ref{lem:comparison_erased_limits} and~\ref{lem:comparison_quadratic_lower_bounds}.
\end{proof}

\begin{definition}[Orthogonal coordinates]\label{def:comparison_orthogonal_coordinates}
Put $H:=0.4996$. In the law $\mathbb E_*$ index products of $\lambda_{p,j}$ by tuples $\mathbf r$ of squarefree coordinates, allowing a prime at several sites. Put $s_j:=t(r_j)$, $s:=\sum_j s_j$ and $\mu_x(u):=1/(b_1\varphi(u))$ for squarefree $u$ coprime to $W_0$ with prime lengths at most $a$.
\end{definition}

\begin{lemma}[Erased upper bound]\label{lem:comparison_erased_upper_bound}
We have $\mathcal N\le(34H\log(34)/33)\mathcal D$.
\end{lemma}
\begin{proof}
Factor $M=C^\top C$ using Lemma~\ref{lem:comparison_pointwise_weight_bounds}. Take any coordinate $f$ of $Cz$.

Each root uses total length at most $Y$. The largest sum of probe lengths in a list is $0.213$ by Definition~\ref{def:comparison_list_normalization}.

Replace each divisibility indicator by $(1-(p-1)\lambda_{p,j})/p$. At a single pair $(p,j)$ a power of $\lambda_{p,j}$ reduces to an affine function because it takes only two values. These operations can only remove primes from a monomial. Hence $f$ has an expansion $b_1^{-34}\sum_{s\le H}c(\mathbf r)\Lambda(\mathbf r)$ in Definition~\ref{def:comparison_orthogonal_coordinates}.

Put $h:=H-\sum_{j\ne i}s_j$. Use $\mu_x^{34}$ for the product of the coordinate masses and $f^{(i)}$ for the erased function.
We have
\[
 \begin{aligned}
 b_1^{34}\mathbb E_*[f^2]&=\int c(\mathbf r)^2 d\mu_x^{34},\\
 b_1^{33}\mathbb E_*[(f^{(i)})^2]
 &=\int (\sum_{t(u)\le h}c(\mathbf r_{\ne i},u)\mu_x(u))^2 d\mu_x^{33},
 \end{aligned}
\]
The first step follows from the matched second moments in Lemma~\ref{lem:comparison_erased_lower_bound}. The second step follows from setting the erased factors to $1/(p-1)$ before using the same identity. A negative $h$ gives an empty sum.

Fix $\epsilon>0$. Apply Cauchy--Schwarz to the inner sum with weight $h+\epsilon+33t(u)$ and its reciprocal.

Take $0\le h\le H$. The first factor in the Cauchy bound is the sum of $c(\mathbf r_{\ne i},u)^2\mu_x(u)(h+\epsilon+33t(u))$ over $t(u)\le h$. The second factor is independent of $c$. We estimate it uniformly in $h$.
We have
\[
 \sum_{t(u)\le h}\frac{\mu_x(u)}{h+\epsilon+33t(u)}
 \le\int_0^h\frac{dt}{h+\epsilon+33t}+o(1)
 \le\frac{\log 34}{33}+o(1).
\]
The first step follows from removing the prime cap from a nonnegative sum. The uncapped distribution functions converge uniformly to $t$ on $[0,H]$ by the convolution proof of Lemma~\ref{lem:exterior_harmonic_mass}, valid on any fixed compact interval. Partial summation against the decreasing reciprocal costs at most twice their uniform error divided by $\epsilon$. The last step integrates the reciprocal and uses $(34h+\epsilon)/(h+\epsilon)\le34$.

In the first factor fix $\mathbf r$ and take $u=r_i$. Since $h=H-s+s_i$, the weight is $H+\epsilon-s+34s_i$. Its sum over $i$ is $34(H+\epsilon)$ by $\sum_i s_i=s$. Integrating in the other coordinates restores the product measure $\mu_x^{34}$. Sum over all coordinates of $Cz$.
We have
\[
 \mathcal N_x^*\le34(H+\epsilon)(\log(34)/33+o(1))\mathcal D_x^* .
\]
The first step follows from the norm identities and the two Cauchy bounds. Apply Lemma~\ref{lem:comparison_erased_limits} first and then let $\epsilon$ decrease to zero.
\end{proof}

\begin{definition}[Budget and loss]\label{def:comparison_budget_and_loss}
For all large $x$ put $P_x:=\mathcal A_x/\mathcal D_x$, $P:=\liminf_{x\to\infty}P_x$ and $G:=\mathcal N/\mathcal D$. Put $B:=G-1$ and $L:=G-P$.
\end{definition}

\begin{lemma}[Score and budget]\label{lem:comparison_score_and_budget}
For the weight of Definition~\ref{def:comparison_weight}, $P>1.000006605$ and $0<B<0.8152$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:comparison_pointwise_weight_bounds} the weight is nonnegative. Each of the 34 prime indicators in Definition~\ref{def:comparison_weight} lies in $[0,1]$. Thus $0\le\mathcal A_x\le34\mathcal D_x$. Lemma~\ref{lem:comparison_ordinary_mass} gives $\mathcal D_x>0$ for all sufficiently large $x$, so $0\le P_x\le34$.

Since $\mathcal D_x\to\mathcal D>0$, we have $\mathcal A_x-\mathcal D P_x=(\mathcal D_x-\mathcal D)P_x=o(1)$. Taking lower limits gives $\liminf_{x\to\infty}\mathcal A_x=\mathcal D P$. Both bounds below refer to the same $w_x$ and the same progression average $\langle\cdot\rangle_x$.
We have
\[
 P\ge\frac{0.9553671275858655}{0.95536081653125}>1.000006605 .
\]
The first step follows from the upper bound for $\mathcal D$ in Lemma~\ref{lem:comparison_ordinary_mass} and the lower bound for $\mathcal D P$ in Lemmas~\ref{lem:comparison_prime_evaluation} and~\ref{lem:comparison_quadratic_lower_bounds}.
The last step follows by cross multiplication. The difference between the endpoints is $0.0000063110546155$. Subtracting $0.000006605\cdot0.95536081653125$ leaves $8.9642231109375\cdot10^{-10}>0$.

Lemma~\ref{lem:comparison_erased_lower_bound} gives $\mathcal N>\mathcal D$ by Lemma~\ref{lem:comparison_ordinary_mass}. To bound the logarithm, $\sum_{j=0}^{18}3.5264^j/j!>34$, so $\log 34<3.5264$.
We have
\[
 0<B\le34(0.4996)\log(34)/33-1<0.8152 .
\]
The first step follows from $\mathcal N>\mathcal D>0$.
The second step follows from Lemma~\ref{lem:comparison_erased_upper_bound}.
The last step follows from the logarithm bound.
\end{proof}

\begin{theorem}[Two prime entries]\label{thm:two_primes_in_translates}
For every fixed admissible set of 34 distinct integers, infinitely many translates contain at least two primes.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:comparison_score_and_budget} and Definition~\ref{def:comparison_budget_and_loss}, $\mathcal A_x-\mathcal D_x>0$ for all sufficiently large $x$.
We have
\[
 \mathcal A_x-\mathcal D_x=\frac{W_0b_1^{34}}{x}
 \sum_{n\equiv c\bmod W_0}g(n/x)w_x(n)(\sum_{i=1}^{34}\pi(n+h_i)-1).
\]
The first step follows from Definition~\ref{def:comparison_weight}. Every weight is nonnegative by Lemma~\ref{lem:comparison_pointwise_weight_bounds} and the choice of $g$. Thus some $x<n<2x$ has at least two prime entries. These entries are distinct by Definition~\ref{def:comparison_progression}. Taking $x$ through successive powers of two gives infinitely many different translates.
\end{proof}

%% file: 30_proof.tex
\begin{lemma}[Unconditional ratio]\label{lem:unconditional_ratio}
For every fixed admissible $34$-tuple, $B>0$ and $L/B<0.9999919$ for the weight of Definition~\ref{def:comparison_weight}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:comparison_score_and_budget} the budget is positive, $P-1>0.000006605$ and $B<0.8152$.
We have
\[
 \frac LB=1-\frac{P-1}{B}<1-\frac{0.000006605}{0.8152}<0.9999919 .
\]
The first step follows from Definition~\ref{def:comparison_budget_and_loss}.
The second step follows from the lower bound on $P-1$ and the upper bound on $B>0$.
The last step follows from $0.8152(0.0000081)=0.00000660312$.
\end{proof}

\begin{corollary}[Consecutive prime gaps]\label{cor:gap_156}
We have $H_1\le156$.
\end{corollary}
\begin{proof}
Let $\mathcal H$ consist of the following $34$ integers.
\[
\begin{array}{rrrrrrrrrrrr}
0&2&6&12&14&20&24&30&32&42&44&54\\
56&62&66&72&74&80&84&90&96&102&104&110\\
116&122&126&132&140&144&146&150&152&156
\end{array}
\]
For the primes in the first row below, reduction of $\mathcal H$ modulo $p$ omits the residue in the second row.
\[
\begin{array}{c|rrrrrrrrrrr}
p&2&3&5&7&11&13&17&19&23&29&31\\
\text{omitted residue}&1&1&3&1&4&8&1&3&13&18&5
\end{array}
\]
For every prime $p>34$ there are at most $34$ occupied classes. Negation preserves the number of occupied classes, so $\mathcal H$ is admissible by Definition~\ref{def:shifts}. By Theorem~\ref{thm:two_primes_in_translates}, infinitely many translates contain two primes. The interval between them contains a consecutive pair at distance at most $\max\mathcal H-\min\mathcal H=156$. The translating integers are unbounded above, so $H_1\le156$.
\end{proof}

%% file: _3_app.tex
\input{40_proof}
\input{50_proof}

%% file: 40_proof.tex
\counterwithin{table}{section}
\section{Numerical tables for the sieve weight}\label{sec:values}

The two means in Lemmas~\ref{lem:comparison_quadratic_lower_bounds} and~\ref{lem:comparison_score_and_budget} use the same profiles, lists and matrix. We give their entries first. The auxiliary coefficients in the prime estimate are specified by a finite recurrence. Table~\ref{tab:values_index} gives the first page of each table.

\subsection{The common weight}\label{sec:values_common_weight}

\paragraph{Profiles.}
Use Table~\ref{tab:values_factors} for the thirteen coordinate polynomials, in the order of Definition~\ref{def:signed_square_coordinate_functions}. Each row of Table~\ref{tab:values_knots} begins at knot zero. There are $106$ values per row for $V$ and $95$ for $U$. Both profiles use the same first knot and step. The final knots are $0.2866$ and $0.2628609$, respectively. The first $94$ intervals in the two interpolants have the same endpoints.

\paragraph{Lists and matrices.}
Read each list in Table~\ref{tab:values_lists} in its indicated order. For a list of length $m$ at position $\ell$, divide the ordered sum by $g_m$ and multiply by $2^{-e_\ell}$. The first coordinate of $y\otimes\widehat b$ in Definition~\ref{def:comparison_weight} is $D(F_V)$. The second block starts with $D(F_V-F_U)$. The common restriction acts before summation over the inserted coordinate. Complete the matrices in Tables~\ref{tab:values_symmetric_matrix} and~\ref{tab:values_skew_symmetric_matrix} by $M_{ji}=M_{ij}$, $S_{ji}=-S_{ij}$ and $S_{ii}=0$. Only the comparison of quadratic forms uses $S$.

\paragraph{Determinants.}
In the order of Lemma~\ref{lem:profiles_pointwise_inequalities}, the final pivots of the two integer matrices have residues $887263344$ and $410608159$ modulo $1000000007$. In Lemma~\ref{lem:comparison_pointwise_weight_bounds} the powers of two multiply each determinant by $2^{16\cdot98-4\sum_\ell e_\ell}=2^{852}$. The final residues in reverse order of elimination are $883569984$ and $117330093$, respectively. Each of the four tests uses $98$ positive pivots.

\paragraph{Prime estimate.}
The base weights, pair cover, layer prices and marked shares determine the cell calculation in Section~\ref{sec:values_subset_partition_coefficients}. Table~\ref{tab:values_levels} specifies its iteration counts. After rounding, the coefficients are integers in units of $10^{-9}$. The proof of Lemma~\ref{lem:prefix_rational_evaluation} uses these integers in rational arithmetic. The same integers give the corrections of Lemma~\ref{lem:prefix_corrections}. Tables~\ref{tab:values_heights}--\ref{tab:values_prices} give the prefix weights, assignment counts and prices.

\paragraph{Integral estimates.}
Section~\ref{sec:values_integrals} specifies the endpoints for all $3477$ intervals. In particular, the charges in the two dot products of Lemma~\ref{lem:prefix_fixed_table} are the charges in Lemma~\ref{lem:comparison_quadratic_lower_bounds}. Table~\ref{tab:values_bounds} gives the mass and restriction bounds for these profiles. The last three tables give the separate sums in the ordinary estimate.

\clearpage

\begin{table}[p]
\centering
\caption{Index of the numerical tables.}\label{tab:values_index}
\begin{tabular}{@{}lllr@{}}
\toprule
Table & Data & Reference & Page\\
\midrule
\ref{tab:values_factors}&\hyperref[tab:values_factors]{Cubic coefficients and grid}&Definition~\ref{def:signed_square_profile_factors}&\pageref{tab:values_factors}\\
\ref{tab:values_bounds}&\hyperref[tab:values_bounds]{Mass and restriction bounds}&Lemma~\ref{lem:signed_square_full_masses}&\pageref{tab:values_bounds}\\
\ref{tab:values_lists}&\hyperref[tab:values_lists]{Centers and ordered lists}&Definition~\ref{def:profiles_auxiliary_divisors}&\pageref{tab:values_lists}\\
\ref{tab:values_knots}&\hyperref[tab:values_knots]{Knot coefficients for both profiles}&Definition~\ref{def:signed_square_interpolation}&\pageref{tab:values_knots}\\
\ref{tab:values_symmetric_matrix}&\hyperref[tab:values_symmetric_matrix]{Symmetric matrix $M$}&Definition~\ref{def:profiles_weight}&\pageref{tab:values_symmetric_matrix}\\
\ref{tab:values_skew_symmetric_matrix}&\hyperref[tab:values_skew_symmetric_matrix]{Skew-symmetric matrix $S$}&Lemma~\ref{lem:profiles_pointwise_inequalities}&\pageref{tab:values_skew_symmetric_matrix}\\
\midrule
\ref{tab:values_base}&\hyperref[tab:values_base]{Base weights and marked bins}&Definition~\ref{def:exterior_the_339_weights}&\pageref{tab:values_base}\\
\ref{tab:values_cover}&\hyperref[tab:values_cover]{Pair cover}&Lemma~\ref{lem:prime_lists_cover}&\pageref{tab:values_cover}\\
\ref{tab:values_layers}&\hyperref[tab:values_layers]{Layer prices}&Definition~\ref{def:prefix_first_square}&\pageref{tab:values_layers}\\
\ref{tab:values_shares}&\hyperref[tab:values_shares]{Marked shares}&Definition~\ref{def:prefix_additional_marks}&\pageref{tab:values_shares}\\
\ref{tab:values_integer_coefficients}&\hyperref[tab:values_integer_coefficients]{Coefficient checks by group}&Section~\ref{sec:values_subset_partition_coefficients}&\pageref{tab:values_integer_coefficients}\\
\ref{tab:values_rates}&\hyperref[tab:values_rates]{Cell counts, sums and rates}&Lemma~\ref{lem:prefix_rational_evaluation}&\pageref{tab:values_rates}\\
\ref{tab:values_heights}&\hyperref[tab:values_heights]{Prefix heights}&Definition~\ref{def:prefix_fixed_weights}&\pageref{tab:values_heights}\\
\ref{tab:values_counts}&\hyperref[tab:values_counts]{Assignment counts}&Lemma~\ref{lem:prefix_fixed_table}&\pageref{tab:values_counts}\\
\ref{tab:values_prices}&\hyperref[tab:values_prices]{Interval prices}&Definition~\ref{def:prefix_fixed_weights}&\pageref{tab:values_prices}\\
\ref{tab:values_grid}&\hyperref[tab:values_grid]{Parity of the integral centers}&Section~\ref{sec:values_integrals}&\pageref{tab:values_grid}\\
\ref{tab:values_totals}&\hyperref[tab:values_totals]{Integral sums}&Lemma~\ref{lem:profiles_integral_enclosures}&\pageref{tab:values_totals}\\
\midrule
\ref{tab:values_finite}&\hyperref[tab:values_finite]{Finite frequency sums}&Lemma~\ref{lem:ordinary_finite_sum}&\pageref{tab:values_finite}\\
\ref{tab:values_transverse_tail}&\hyperref[tab:values_transverse_tail]{Transverse tail}&Lemma~\ref{lem:ordinary_transverse_remainder}&\pageref{tab:values_transverse_tail}\\
\ref{tab:values_longitudinal_bounds}&\hyperref[tab:values_longitudinal_bounds]{Longitudinal tail}&Lemma~\ref{lem:ordinary_longitudinal_remainder}&\pageref{tab:values_longitudinal_bounds}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Levels for the subset and partition coefficients of Section~\ref{sec:values_subset_partition_coefficients}.}\label{tab:values_levels}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$c$ & Groups $j$ & Keys & Coefficients & Steps & Residue\\
\midrule
171&$1,\ldots,5$&1115&5575&2300&818370892\\
172&$1,\ldots,5$&1180&5900&2300&731813090\\
173&$1,\ldots,5$&1527&7635&2300&13859286\\
174&$1,\ldots,5$&1600&8000&2300&423961832\\
175&$1,\ldots,5$&2070&10350&2300&881382671\\
176&$1,\ldots,5$&2224&11120&2300&515096562\\
177&$1,\ldots,5$&2886&14430&2300&345225634\\
178&$1,\ldots,5$&3097&15485&1250&26976425\\
179&$1,\ldots,5$&3978&19890&1250&862156478\\
180&$1,\ldots,5$&4334&21670&1250&96191167\\
181&$2,\ldots,5$&5519&22076&700&915155031\\
182&$2,\ldots,5$&5957&23828&700&480796330\\
183&$2,\ldots,5$&7442&29768&700&978497617\\
184&$3,\ldots,5$&8123&24369&440&706604014\\
185&$3,\ldots,5$&10012&30036&440&55527859\\
186&$3,\ldots,5$&10743&32229&440&564930765\\
\midrule
Total && 71807 & 282361 &&\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\subsection{The subset and partition coefficients}\label{sec:values_subset_partition_coefficients}

We specify the coefficients of Definition~\ref{def:prefix_rows}. For each pair $(c,j)$ the calculation has two parts. First we choose one rational vector by a prescribed number of conjugate gradient steps. Then we evaluate the resulting square with integer rounding. Only the second part supplies upper bounds.

\paragraph{Rows.}
At level $c$, start with the prime, represented by the empty tuple. For $2\le n\le\lfloor199/(200-c)\rfloor$ enumerate the nondecreasing $n$-tuples of integers at least $200-c$ whose sum lies between $201-n$ and $199$. Apply both exclusions in Definition~\ref{def:prefix_cells}. Use increasing $n$ and within each $n$ use lexicographic order on the tuples, irrespective of their sums. Discard any row of zero upper mass. Write $b$ for the column which is one at the prime and zero elsewhere.

\paragraph{Columns.}
For a tuple $q$ and a subset $I$ of its positions, write $s_I:=\sum_{i\in I}q_i$. The entry $A_{q,t}$ counts the occurrences of key $t$ as follows.
\begin{itemize}
\item Count $I$ once if $s_I<A_c$ or if some $i\in I$ satisfies $q_i<200z$ and $s_I-q_i<A_c$. The key is $(0,q_{i_1},\ldots,q_{i_m})$ for $m:=|I|\le3$ in increasing order of positions, and $(2,m)$ otherwise. In particular the empty subset gives $(0)$ on every row.
\item For each $i$ with $q_i<200r$, split the remaining positions into two nonempty parts. Keep the first remaining position in the first part. For each split with both sums below $A_c$ count $(1,q_i)$ once.
\end{itemize}
Here $z,r$ are from Definition~\ref{def:prefix_cutoffs}. The prime row has just the key $(0)$. Take the union of the keys with positive counts and sort it lexicographically, with a proper prefix first. All absent keys have coefficient zero. These counts implement Definitions~\ref{def:prefix_subsets} and~\ref{def:prefix_partitions} by Lemma~\ref{lem:prefix_cell_bounds}.

\paragraph{Cell weights.}
For the selected group $j$ compute $W_q$ and $K_q$ from Definitions~\ref{def:prefix_cell_masses} and~\ref{def:prefix_cell_denominator} as rationals. In computing $K_0$ combine equal cutoffs before rounding down. For the additional marks round down once for each matched position subset, including repetitions separately. In the affine lower bound at equality use the sloping branch. At the prime use $W_q=1$ and only the base term of the denominator.
\clearpage
\paragraph{Arithmetic of the recurrence.}
Let $\operatorname{fl}$ round to the nearest binary64 number, resolving a tie by an even last bit. This is base two with $53$ significant bits, normal exponents $-1022$ through $1023$ and spacing $2^{-1074}$ below the normal range. Use this rounding after each scalar operation in this paragraph and in the recurrence below. In particular round a product before adding it. Start every sum at zero and add in increasing index order, using row order for $A^\top$ and column order for $A$. Zero summands may be skipped. Set
\[
 w_q:=\operatorname{fl}(W_q/K_q),\qquad
 \lambda:=\operatorname{fl}(10^{-10}),\qquad
 d_t:=\sum_q w_q(A_{q,t}^2)+\lambda .
\]
Round the exact ratio once. In $d_t$ first square the integer count, then multiply by $w_q$, and add $\lambda$ after the sum. Write $\odot$ for entrywise multiplication and use entrywise division by $d$.

\paragraph{Iteration.}
Start anew at each $(c,j)$ with $x=0$ and $r=b$. Use the number of steps in Table~\ref{tab:values_levels}. In each step form
\[
 g:=A^\top(w\odot r)-\lambda x,\qquad h:=g/d,\qquad
 \rho:=\sum_t g_t h_t .
\]
If $\rho=0$ stop. At the first step take $p:=h$. Thereafter set $p:=h+(\rho/\rho_{\rm prev})p_{\rm prev}$, using the values from the preceding step. Next form
\[
 v:=Ap,\qquad
 \alpha:=\frac{\rho}{\sum_q v_q(w_qv_q)+\lambda\sum_t p_t^2}.
\]
Use separate sums in the denominator. Replace $x$ by $x+\alpha p$ and $r$ by $r-\alpha v$. Retain $\rho,p$ for the next step. In particular $r$ is updated by subtraction throughout. All $71$ runs complete their prescribed steps with positive $\rho$ and positive denominators.

\paragraph{Rational coefficients.}
Let $a_t$ be the nearest integer to $\operatorname{fl}(10^9x_t)$, with ties to even. The coefficient of key $t$ is $a_t/10^9$. For example, when $c=171$ and $j=1$, the entries for $(0)$ and $(0,29)$ are $999484850$ and $-999484836$ in billionths. Thus $10^9F_{171,1}$ is $515150$ at the prime and $-14$ on $(29,170)$. No assertion about convergence of the iteration is needed.
\clearpage
\paragraph{Exact evaluation.}
For the integers just obtained, let $D_q:=10^{20}K_q$ and write $W_q=u_q/v_q$ with integers $u_q\ge0$ and $v_q>0$. On a cell $q$ take
\[
 R_q:=10^9 b_q-\sum_t A_{q,t}a_t,\qquad
 H_{cj}:=\sum_q\left\lceil\frac{10^{20}u_q R_q^2}{v_qD_q}\right\rceil .
\]
Indeed $R_q=10^9F_{cj}$ on that cell, so the factor $10^{18}$ in Lemma~\ref{lem:prefix_rational_evaluation} cancels. This calculation uses integers throughout. Apply the same counting rule to the merged lists in Lemma~\ref{lem:prefix_corrections}, taking zero for a key outside the column set. For a single merged block use the prime row. Table~\ref{tab:values_rates} gives both computations.

\paragraph{A second enumeration.}
For a check, fix $n$ and $h$ first. Starting with $B_0=\{0\}$ and the other $B_k$ empty, adjoin a bin $v$ by replacing $B_k$ by $B_k\cup(v+B_{k-1})$ in decreasing order of $k$. Reject a branch when a new sum $s$ satisfies
\[
 A_c\le s\le200-A_c-k
 \quad\text{or}\quad
 A_c\le s\le200-h-A_c .
\]
The second test uses the fixed total $200-h$. At a leaf the sets $B_k$ also specify the cuts used for $V_*$. Given a multiset of selected bins with counts $d_v$ in a tuple of multiplicities $m_v$, count it with factor $\prod_v\binom{m_v}{d_v}$. For a distinguished position $i$ put $L:=200-h-q_i$. Its partition count is
\[
 \frac12\sum_{\max(1,L+1-A_c)\le s\le\min(L-1,A_c-1)}
 [X^s]\prod_{a\ne i}(1+X^{q_a}).
\]
The two complementary parts account for the factor $1/2$. This gives the same integer sums and the same odd and even maxima after grouping by partition type.

\paragraph{Residues.}
For a sequence of integers start at $r=0$. At each entry $a$ replace $r$ by the least nonnegative residue of $1009r+a$ modulo $1000000007$. In Table~\ref{tab:values_levels} start at zero for each level, taking the groups $j$ in increasing order and the integers $a_t$ in column order within each group. Table~\ref{tab:values_integer_coefficients} restarts the residue at each group. The residues check the order and the signs of the coefficients. The inequalities follow from the full integer sums.
\clearpage

\begin{table}[p]
\centering
\caption{Coordinate polynomials and interpolation grid.}\label{tab:values_factors}
\pdfbookmark[2]{Coordinate polynomials and interpolation grid.}{num_factors}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&First&Second&Third&Fourth\\
\midrule
C 1&1000000000000000&0&0&0\\
C 2&1080983298964849&129717995875782&0&0\\
C 3&928689014579567&-111442681749548&0&0\\
C 4&964399183449498&0&115727902013940&0\\
C 5&1034752895539841&0&-124170347464781&0\\
C 6&1015395403634868&0&0&121847448436184\\
C 7&982270325338418&0&0&-117872439040610\\
C 8&1041842292467241&125021075096069&125021075096069&0\\
C 9&960587313159684&-115270477579162&-115270477579162&0\\
C 10&1097382650327899&131685918039348&0&131685918039348\\
C 11&912641901141535&-109517028136984&0&-109517028136984\\
C 12&981064679917272&0&117727761590073&117727761590073\\
C 13&1018365220181825&0&-122203826421819&-122203826421819\\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{@{}lrr@{}}
\toprule
Grid&First knot&Step\\
\midrule
G&599995&21581\\
\bottomrule
\end{tabular}
\par\medskip\normalfont\raggedright In Definitions~\ref{def:signed_square_profile_factors}--\ref{def:signed_square_full_profiles} the first knot and the step are $10^{-7}$ times the two entries in row G. Row C gives $i$ and the four entries of $10^{15}c_i$ in the basis of Definition~\ref{def:signed_square_coordinate_functions}. The first vector is $(1,0,0,0)$. The last inner and outer knots are $0.2628609$ and $0.2866$. Use the same rows in Definition~\ref{def:profiles_rows} and Lemma~\ref{lem:signed_square_full_masses}.
\end{table}

\begin{table}[p]
\centering
\caption{Mass estimates and restriction estimates.}\label{tab:values_bounds}
\pdfbookmark[2]{Mass estimates and restriction estimates.}{num_bounds}
\ttfamily
\begin{tabular}{@{}l@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{}}
\toprule
Row&Center&Radius&Lower&Upper\\
\midrule
D 1&0.1715711874253&6.33e-14&171571187425236&171571187425297\\
D 2&0.2429824378359&7.99e-14&242982437835861&242982437835980\\
D 3&0.000382346076892&7.40e-16&382346076891&382346076893\\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{@{}l@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{}}
\toprule
Row&Lower cuts&Radius&Grid&Radius\\
\midrule
R 1&1.3920799074421e-8&2.35e-22&3.179082236814162e-6&3.70e-22\\
R 2&1.1215416271536e-8&1.99e-22&1.116603051823082e-6&3.81e-22\\
R 3&5.0126413728808e-8&3.98e-22&2.676953845395120e-6&4.32e-22\\
R 4&2.6317547634863e-7&3.85e-22&7.633161720952156e-5&1.30e-21\\
R 5&1.5876768853743e-7&4.85e-22&5.839238654233363e-6&3.70e-22\\
\bottomrule
\end{tabular}
\par\medskip\normalfont\raggedright In Lemma~\ref{lem:signed_square_full_masses}, rows D correspond to $(94,T_0)$, $(105,T_0)$ and $(94,T_1)$. The two integer endpoints have unit $10^{-15}$. Rows R give centers and radii for the 107 lower cuts and the grid in the order $\delta_V,\delta_U,\delta_-,P_V^*,P_U^*$ of Definition~\ref{def:profiles_row_bounds}. The notation \texttt{e} denotes a power of ten. The last two grid entries include $\exp(1)$. Add $10^{-10}$ to each upper grid endpoint and multiply the last two enlarged endpoints by $0.368$. Add the corresponding upper endpoint for the lower cuts to obtain the estimates in Lemma~\ref{lem:profiles_discarded_mass}.
\end{table}

\clearpage
\begin{table}[p]
\centering
\caption{Centers, normalizers and ordered lists.}\label{tab:values_lists}
\pdfbookmark[2]{Centers, normalizers and ordered lists.}{num_lists}
\ttfamily
\begin{tabular}{@{}lrr@{\qquad}lr@{}}
\toprule
$k$&$10^3a_k$&$10^{12}c_k$&$m$&$10^{15}g_m$\\
\midrule
B 0&15&9941666667&Gm 0&1000000000000000\\
B 1&29&15890000000&Gm 1&5830951894845300\\
B 2&45&20312857143&Gm 2&47370877129308045\\
B 3&63&23584666667&Gm 3&464137910539529188\\
B 4&87&26186250000&Gm 4&5168421035480758895\\
B 5&113&27747200000&Gm 5&63299971563974655549\\
B 6&148&28690000000&&\\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{@{}lrrl@{\qquad}lrrl@{}}
\toprule
$\ell$&$e_\ell$&$m$&Indices&$\ell$&$e_\ell$&$m$&Indices\\
\midrule
L 1&0&0&&L 25&4&3&2 2 4\\
L 2&1&1&0&L 26&4&3&2 2 5\\
L 3&1&1&3&L 27&4&3&2 3 3\\
L 4&1&1&4&L 28&4&3&2 3 4\\
L 5&0&1&5&L 29&4&3&3 3 3\\
L 6&0&1&6&L 30&3&3&3 3 4\\
L 7&1&2&0 6&L 31&6&4&0 0 0 1\\
L 8&3&2&1 1&L 32&5&4&0 0 2 3\\
L 9&2&2&1 5&L 33&5&4&0 1 2 3\\
L 10&2&2&1 6&L 34&5&4&0 1 2 5\\
L 11&3&2&2 2&L 35&5&4&0 2 2 3\\
L 12&2&2&3 3&L 36&5&4&0 2 2 4\\
L 13&2&2&3 5&L 37&5&4&0 2 3 3\\
L 14&2&2&4 5&L 38&6&4&1 1 1 4\\
L 15&4&3&0 1 1&L 39&6&4&1 1 2 3\\
L 16&3&3&0 1 5&L 40&6&4&1 1 2 4\\
L 17&3&3&0 1 6&L 41&6&4&1 1 3 3\\
L 18&3&3&0 2 4&L 42&6&4&1 2 2 2\\
L 19&3&3&0 2 6&L 43&6&4&1 2 2 3\\
L 20&3&3&0 4 4&L 44&5&4&1 2 2 4\\
L 21&3&3&1 1 6&L 45&5&4&1 2 3 3\\
L 22&4&3&1 2 5&L 46&6&4&2 2 2 3\\
L 23&3&3&1 3 5&L 47&8&5&0 0 0 0 2\\
L 24&4&3&2 2 3&L 48&7&5&1 1 1 2 3\\
\bottomrule
\end{tabular}
\par\medskip\normalfont\raggedright Use B and Gm in Definitions~\ref{def:profiles_auxiliary_divisors}--\ref{def:profiles_assignments}. Each row L gives $\ell,e_\ell,m$ and the list in assignment order. The probe indices start at zero. Divide each ordered sum by $g_m$ and multiply by $2^{-e_\ell}$ in both blocks of Definition~\ref{def:comparison_weight}. Since $g_0=1$ and $e_1=0$, positions $1$, $49$, $97$ and $98$ have scale one. The matrices in Tables~\ref{tab:values_symmetric_matrix} and~\ref{tab:values_skew_symmetric_matrix} stay fixed. The extra powers in Lemma~\ref{lem:comparison_pointwise_weight_bounds} clear denominators only for the pivot test.
\end{table}

\clearpage

\begin{table}[p]
\centering
\caption{Knot coefficients, rows V1--V2. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}\label{tab:values_knots}
\pdfbookmark[2]{Knot coefficients}{num_knots}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 1&0&-191196697025191&-589772505303308&-103383192752743&-153229947939487\\
V 1&4&-411000511999480&-525211333551340&-554169381129275&-697503401730251\\
V 1&8&-872090256529764&-864032097111569&-705746960956903&-608864073897125\\
V 1&12&-529324073831009&-482626698996937&-462152097092805&-389351586228749\\
V 1&16&-283376041973161&-188289708617639&-93895414458120&-13255449192699\\
V 1&20&56031263058317&139234900983350&236625364652542&320063108510446\\
V 1&24&421271439821938&530846701943823&635002302128498&738965570622750\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V2--V3. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 2&48&-3110984449308980&-3098659826513689&-3083409540815747&-3064540064779077\\
V 2&52&-3043856723164009&-3017042260971445&-2988998416188593&-2951940970171845\\
V 2&56&-2907918310732701&-2857352075323524&-2803323085374862&-2743245619050515\\
V 2&60&-2681423027100751&-2616549235092964&-2550906665438438&-2489276880452160\\
V 2&64&-2427840592267317&-2372272326055876&-2318312431041178&-2273923032737220\\
V 2&68&-2233341138082708&-2194834102035970&-2150692631343465&-2098069558671617\\
V 2&72&-2030448873372729&-1938105588641217&-1822307909617162&-1687892895017452\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V3--V5. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 3&96&2642864368764550&2425130703115387&1950058138906049&1271876987705374\\
V 3&100&444837361846727&-226446243057839&-831227807630537&-1034314800661707\\
V 3&104&-914290623734368&-583873031180859&&\\
V 4&0&204843527324952&304761566839663&-349725492586301&14836145418778\\
V 4&4&315761719928074&297510328642963&195847843867095&121662443318266\\
V 4&8&202139217109149&226194502617012&293386691549576&280951702871504\\
V 4&12&198106291685436&74795103950722&-52395885180529&-144395884848123\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V5--V6. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 5&36&2165187793846711&2230370325023515&2281289301844789&2330126255200692\\
V 5&40&2375379331339556&2419487853862621&2462441242615172&2506186758969217\\
V 5&44&2549076248208713&2586560202283960&2625971840439060&2662712976464293\\
V 5&48&2701050262629768&2739392823252429&2777061371418212&2811444899873746\\
V 5&52&2842031068230215&2879433283572616&2906442344449464&2938598082172553\\
V 5&56&2963751507526618&2987680697742999&3007864153248627&3028136091556318\\
V 5&60&3045383846253410&3062297668553526&3081394829891601&3091068397643192\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V6--V8. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 6&84&-252735729154346&-348515618631174&-353241023110410&-364637910520607\\
V 6&88&-222875761962251&-7567651827004&176248252334953&281030644789975\\
V 6&92&129389928869067&-40567357171760&-543686544033370&-29452087296680\\
V 6&96&-755953901690271&-1282327809385997&-1916251379749898&-2476178885797038\\
V 6&100&-2926127572234821&-3105591984691348&-3086373565909116&-2690727459909974\\
V 6&104&-1982548758674637&-1081427389054856&&\\
V 7&0&-187847431394777&282469914411713&303145218771610&277017957612709\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V8--V9. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 8&24&53236144216386&28864597080650&5589765066688&-16365272685920\\
V 8&28&-38534189553889&-61811926576614&-93519535803301&-113535587330686\\
V 8&32&-139857414846231&-166037070940637&-197777234129061&-231918160686457\\
V 8&36&-261202548345858&-300660802685560&-325279952356512&-347270312261195\\
V 8&40&-364659312255037&-381793538449710&-399333676347864&-417050287452336\\
V 8&44&-435979392647968&-451220839051338&-469242418757769&-485302132294833\\
V 8&48&-504329918645312&-525081459507817&-547933595836874&-569800777292855\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V9--V11. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 9&72&-3639925849332700&-3652032074670279&-3666813074217036&-3664040462566506\\
V 9&76&-3681477131484537&-3636142910426807&-3589341226390138&-3463089661016276\\
V 9&80&-3337389989343453&-3118722540825291&-2917377681699658&-2708470964995762\\
V 9&84&-2599147648705303&-2517254919258385&-2629734766281123&-2736044843864796\\
V 9&88&-2961112300702073&-3145699862795883&-3079809397581546&-2712643876743422\\
V 9&92&-1904536684129797&-952733863631234&452337194142779&208235338171956\\
V 9&96&2697061200416287&4724125664348670&6648931938101131&7970467780892961\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V11--V12. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 11&12&-406437110140128&-363100747701666&-295773990643759&-241881349339913\\
V 11&16&-213989941519513&-198565033826979&-194130114779262&-193326735596080\\
V 11&20&-191391543649794&-190297514374279&-190325036945459&-190307671064145\\
V 11&24&-191743405570641&-194461362262752&-197024720983747&-200015861054535\\
V 11&28&-204135699634958&-209557991410135&-216137649785783&-223135651532279\\
V 11&32&-230838770006013&-238235476626861&-248847457759230&-262228449143008\\
V 11&36&-273960142518275&-294987296254561&-309348715624402&-324836815315588\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows V12--V13. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
V 12&60&652577173437849&649746519364635&640705847995229&640700284160446\\
V 12&64&628818689542014&640494815723309&639475606985960&644291076773527\\
V 12&68&649129648901020&653451558695306&663097368893171&670760905621658\\
V 12&72&683917065950748&689496193776501&682290329798749&671760402165566\\
V 12&76&632960764006023&608538418157383&564470401386518&555156217521456\\
V 12&80&544012237318242&613951873465091&691015629860356&808359361896434\\
V 12&84&919912113928989&1059409167103249&1146647783367985&1265315320884817\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U1--U2. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 1&0&230919834972753&-603370892984541&-1349683112691626&-581938775336629\\
U 1&4&15481701991477&41203730442477&14464922957321&-123481556582125\\
U 1&8&-330834108053322&-270262980167769&-40433863483366&193267782290893\\
U 1&12&421915068906369&611012064069027&768489795552027&972459201449748\\
U 1&16&1191049274475275&1421384032366049&1637472945130234&1855671526841000\\
U 1&20&2051772357948998&2227728256528167&2395521935862952&2528007982430893\\
U 1&24&2648217554653321&2751272321091989&2839321989725207&2913938011222257\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U2--U4. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 2&60&-2200006002904534&-2082754077770026&-1963748721378849&-1839581035229031\\
U 2&64&-1717656073081558&-1596203901604401&-1473636496413683&-1345061596853293\\
U 2&68&-1213803725055957&-1077262113498001&-948220585112308&-825753323529330\\
U 2&72&-703520622667030&-596417746465960&-493393837678488&-379494916078853\\
U 2&76&-294357355862724&-167179412825216&-92168485445513&36232208673843\\
U 2&80&109706470023301&199364723610945&246579577724801&308046132295161\\
U 2&84&370231228121690&438552380777470&553661025470518&732898141693550\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U4--U5. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 4&24&-126934328520138&-128708026273941&-131026750366756&-130451352252734\\
U 4&28&-140481470187325&-158619198262819&-177228494936171&-200179709428017\\
U 4&32&-227389231674199&-256386597600688&-288982634720508&-327880071942570\\
U 4&36&-360227671273433&-411110483605043&-449166586359949&-485378384280395\\
U 4&40&-518442977361952&-548990396157571&-584621438365605&-608805302200729\\
U 4&44&-634791939506517&-652898353693189&-670630381895274&-680189932832704\\
U 4&48&-687032827998527&-690682119119220&-689165948359044&-679941283194612\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U5--U7. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 5&84&1960570606629176&1835669028964228&1642882774907493&1368358365715469\\
U 5&88&1194444945919324&1010270749045706&911227627352658&865562855016439\\
U 5&92&837352653917848&817623651328502&670567457191230&\\
U 6&0&46821449332465&979346731377373&-915655502069907&-382484017204888\\
U 6&4&-137656725454243&-731406980123&175035864758997&144153413001707\\
U 6&8&-65080838121395&-164001824927184&-197490616222467&-215602056504664\\
U 6&12&-211437558894605&-191375046426026&-200512743839827&-173966854148221\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U7--U9. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 7&48&315723871147940&358325353910669&404545216781338&458706242259101\\
U 7&52&525800515047915&572958331518008&656190954602735&710879543968915\\
U 7&56&783536169718661&855563332581916&936762316579599&1018041352981401\\
U 7&60&1106588561086793&1196042898771770&1279889062924796&1380165250918925\\
U 7&64&1461407387214372&1557861359235181&1679574329019434&1784801944365524\\
U 7&68&1895815480538177&2005731050010202&2128419386166446&2199566534964746\\
U 7&72&2289609432295176&2376819063206739&2462356864523025&2569874235376786\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U9--U10. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 9&12&553307863166598&400042388020635&227165571762761&73332805765972\\
U 9&16&-58035639370651&-159865049905775&-254821309510419&-360112865273130\\
U 9&20&-476824095392033&-585789063175561&-679624970520301&-775482567219541\\
U 9&24&-869559685629930&-978165982460087&-1073133925254666&-1167178150069198\\
U 9&28&-1257187869473761&-1342609495053566&-1421629900423135&-1501210796617087\\
U 9&32&-1560886237864374&-1640051043061817&-1702104814888223&-1749234941960921\\
U 9&36&-1839205921668977&-1846465057385025&-1922211188161427&-1973077567115290\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U10--U12. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 10&72&-475412084417012&-476197483728108&-468214065829691&-468893277975855\\
U 10&76&-444974156623489&-443331655120854&-418714052957150&-420600978415290\\
U 10&80&-397946492406895&-400522694466371&-382203249513316&-376883839305180\\
U 10&84&-363678245019139&-350891631731044&-316550036423661&-272365580318198\\
U 10&88&-246149803149266&-211924672359888&-214022997821540&-226103206987797\\
U 10&92&-313928550344102&-324025340098808&-428081185190195&\\
U 11&0&-487156660677913&-391840858166702&-537934781548345&20479855034563\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_knots}: Knot coefficients, rows U12--U13. After the row $i$ and first knot $k$, read consecutive values of $10^{15}a_{ik}$ in Definition~\ref{def:signed_square_interpolation}. The final index is $105$ for V and $94$ for U.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$k$&$k+1$&$k+2$&$k+3$\\
\midrule
U 12&36&573155621671830&607921281396814&628841380136318&654197309421643\\
U 12&40&680660349291213&704719254724864&733961639092823&757842594551361\\
U 12&44&784373100728583&802768094784980&826309280163478&845413035306484\\
U 12&48&867780108525434&891144603307563&913044536724088&933151577542366\\
U 12&52&941649247096480&974314093655257&976990736231886&1004164366385954\\
U 12&56&1016907227336347&1036029719476209&1045453431915182&1059806480778043\\
U 12&60&1065720504544482&1072897507975741&1088284396125986&1089710176837222\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Upper triangle of the symmetric matrix $M$, rows M1--M2. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}\label{tab:values_symmetric_matrix}
\pdfbookmark[2]{Symmetric matrix M}{num_sym}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 1&1&100578952165182&190425229414&-100315716787&-430932945311\\
M 1&5&-281944704203&-449987012064&103164306046&-1051253135863\\
M 1&9&-735662633162&1024172386954&-473590561525&-757788614721\\
M 1&13&1027673173586&-477796031060&1014654408615&849881523595\\
M 1&17&-2027552332112&-2109970824272&1898248018587&648479772189\\
M 1&21&1177736339453&-4026035364035&1261652595153&-10006345870564\\
M 1&25&16920976675918&1981866902554&22109691003610&-29949612569562\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M2--M4. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 2&58&164946426260&72763418660&-44784711060&87869583394\\
M 2&62&87237959149&105421233445&53161115084&-192643344346\\
M 2&66&-62949273508&192070912151&-54165891893&105106046895\\
M 2&70&-651199822433&249810044879&-1873315976716&1491678086362\\
M 2&74&339739452439&3062553978509&-2440874602988&-1701497467213\\
M 2&78&839777636417&-245917123901&-308041851236&675004807909\\
M 2&82&63934353941&-67195244159&-222987919180&-21302856041\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M4--M5. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 4&20&-614162217232&-927267375716&2888581645174&-860790429671\\
M 4&24&6930610990195&-13318264282326&-1408612639705&-16319176826141\\
M 4&28&23758479890021&8180568199490&-6311936277845&-585667867372\\
M 4&32&-554089837213&1065023241890&-925130299538&-1241855777134\\
M 4&36&1619659671103&764991964626&-2828602710371&-11461013992325\\
M 4&40&10271978792000&5310907725675&-3949594691834&25991892192413\\
M 4&44&-5789955322312&-7522607852250&-4022311121660&-563618476582\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M5--M7. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 5&81&-873405892130&-96828907886&40901862604&322754709857\\
M 5&85&62364716319&-1081343194896&-4089217357023&3097627119729\\
M 5&89&1250945979742&-28657742793&4783653092689&-1599673437096\\
M 5&93&-1020040413806&-454327246944&345180157411&-999167140285\\
M 5&97&0&0&&\\
M 6&6&367644882827&-97667161412&894592688356&594171058332\\
M 6&10&-785673605765&439982432622&620008959471&-827811531206\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M7--M9. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 7&47&223758014662&-104761402279&36911586683&476236392\\
M 7&51&-443767306&3836088371&-6821946192&-15186572415\\
M 7&55&-13084612496&18267825371&-30003389042&98434434022\\
M 7&59&60736332673&-23524026737&46637566829&59933404696\\
M 7&63&68835131451&26344442942&-111732045722&-18728335898\\
M 7&67&115218940101&-43666742843&57743373195&-428576924034\\
M 7&71&171060882479&-1277225875924&881173842876&210929661885\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M9--M10. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 9&21&-1541650816856&5058312630128&-1555063913154&12367965006803\\
M 9&25&-22109708852138&-2496406839913&-27925553917303&39212745910464\\
M 9&29&14111783289066&-10564986094780&-796155815771&-682932396390\\
M 9&33&1265204788162&-1507565184657&-1986896202828&2723324770167\\
M 9&37&1272019280353&-5026357768276&-19976158732907&17870160709467\\
M 9&41&8983497629886&-6207803606026&43282023785377&-10002842317976\\
M 9&45&-12397431602473&-6447394001952&-742427087334&-891608514025\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M10--M12. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 10&86&3221759010369&11636618511404&-9735688701296&-3787370005217\\
M 10&90&498423947099&-15521564514121&5158818655293&3611748798320\\
M 10&94&1257190694601&-742908905024&2493867285729&0\\
M 10&98&0&&&\\
M 11&11&708435410679&746911480848&-962638299747&723646116981\\
M 11&15&-885490043203&-833819913352&1832480327024&2229561021321\\
M 11&19&-1684901705953&-846489184970&-1085529845412&2992668004532\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M12--M14. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 12&64&-211521863057&746186774912&269739873938&-740057079480\\
M 12&68&200460057088&-412788384625&2473949118291&-945561858753\\
M 12&72&7055627271135&-5810938089613&-1309285479992&-11468631937108\\
M 12&76&9485627186918&6341286739407&-3221257578260&801634334438\\
M 12&80&1047435844082&-2289771668416&-262520658252&98354127584\\
M 12&84&864566725893&162456568080&-2858719294768&-10872899126641\\
M 12&88&8203903598777&3320748368430&-111167024675&12800640215474\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M14--M16. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 14&46&-4883927539956&-1068732746000&549584600812&-168223976208\\
M 14&50&-2466587573&2072897554&-15860950014&32437746808\\
M 14&54&71205164718&60047181535&-86846325821&139179716723\\
M 14&58&-455358371050&-276999398644&110101665141&-214967156357\\
M 14&62&-274525505962&-317339198031&-124662667691&521488781093\\
M 14&66&91778606164&-535823096134&196271185895&-269860296785\\
M 14&70&1974799365867&-783979463401&5875037602016&-4078496843047\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M16--M18. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 16&32&809796561289&-1500000313896&1755218028815&2266029721508\\
M 16&36&-3153658754218&-1442345405809&5781137098419&23264870838491\\
M 16&40&-20556481798984&-10440939742562&7287942742407&-50391725635194\\
M 16&44&11509455781470&14392854695746&7646337993192&856004989690\\
M 16&48&1029649783906&279595792863&23226111810&7967486215\\
M 16&52&-3531315444&-56754330933&-119770742142&-89520658425\\
M 16&56&-29782790645&-275197317006&719068557612&288464002196\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M18--M19. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 18&22&14274536411353&-4303674201483&34479351528618&-64573812225081\\
M 18&26&-6996468477682&-79914419372001&114937458583445&40167665472568\\
M 18&30&-30683941626428&-2687843239745&-2467644942318&4702288377294\\
M 18&34&-4457854990062&-5980726968975&7889092686249&3731843399476\\
M 18&38&-14039801138289&-56369080688952&50643684597229&25892746981957\\
M 18&42&-18795579502335&126068199287393&-28482671664819&-36396707056157\\
M 18&46&-19203831311762&-2565952756175&-1712825553906&-698751964791\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M19--M21. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 19&95&-1817464353564&5617072848591&0&0\\
M 20&20&1049672269742&1438585610933&-4221182885522&1211623848208\\
M 20&24&-9877590870602&20653396213954&2044378104473&24334754954142\\
M 20&28&-37026273515724&-12072970874137&9687543514595&1144002526905\\
M 20&32&1146104514733&-2271324181556&1466528316432&2081533815063\\
M 20&36&-2481144533285&-1226920591897&4023853026882&16450086144534\\
M 20&40&-15109981990013&-7997335167536&6479340472177&-39968533479096\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M21--M23. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 21&93&4209478560481&1773150718013&-1248584965554&3737096409611\\
M 21&97&0&0&&\\
M 22&22&28518466887815&-9056036467740&71548002768130&-116852161501681\\
M 22&26&-14048989210853&-155588894793334&206367495608855&79604099969247\\
M 22&30&-56679820598526&-2012489943690&-1155010261172&1327420882249\\
M 22&34&-7715222969373&-8708102943144&14585633470966&6042935781053\\
M 22&38&-29365657898488&-118223459141779&100145199327397&49750739321670\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M23--M25. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 23&91&-17812097755578&6033387333933&4478884250558&1117682423647\\
M 23&95&-534105757363&2264232653590&0&0\\
M 24&24&180894258411349&-287179149343963&-35231712272960&-388804592393920\\
M 24&28&506401884903040&199662474539630&-139966294684412&-3219264366911\\
M 24&32&-883223771878&-1010581605382&-18756044055257&-20015085054490\\
M 24&36&36002341823691&14350500073196&-74447245929406&-300489012187682\\
M 24&40&250830865110996&124079629132773&-72413336020708&575985694610365\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M25--M28. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 25&97&0&0&&\\
M 26&26&6955077342417&76310093006454&-101307123455559&-39042129300607\\
M 26&30&27840330761977&1054779902876&618050319293&-783015212663\\
M 26&34&3793997363931&4396894205267&-7180639071616&-3026538132219\\
M 26&38&14404574034498&57655970236725&-49261842870714&-24345316997364\\
M 26&42&14874976586773&-114251238163611&27228356108350&31696552391539\\
M 26&46&16821610388660&820681559213&4671357382946&634990299774\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M28--M30. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 28&32&-24230939528786&43505007705629&-60920076161546&-76433553122344\\
M 28&36&110592737971223&49484373416431&-207005186866075&-833965941160412\\
M 28&40&729006462502067&368892456986448&-250395310129851&1768600969020953\\
M 28&44&-406868308991441&-501733242728032&-267708707379423&-26033799872729\\
M 28&48&-44348289943737&-9840941855257&-877619446002&-322090512322\\
M 28&52&202717924660&1980596036534&4179144133281&3100970542164\\
M 28&56&1715480433940&9782915177439&-25015729147520&-9516516625639\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M30--M32. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 30&50&257215500147&99644832114&-79132957687&-535436566490\\
M 30&54&-1128721190258&-830404337070&-663594119812&-2694190724242\\
M 30&58&6730868611886&2407093171701&-1914678849864&3851063278853\\
M 30&62&3335976263728&4098038885930&2290848203249&-7821425674744\\
M 30&66&-3153124909165&7702305562662&-1953171192541&4394395353661\\
M 30&70&-25226183973994&9573168541723&-71144786397618&61121077108135\\
M 30&74&13590922933322&115124165059959&-99666533440733&-63319650925088\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M32--M34. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 32&68&-252211779793&234658628326&-2411077725147&954856462390\\
M 32&72&-7658504595443&3811415125074&1035267128121&13488234104703\\
M 32&76&-6607654829028&-7888899689024&2779884946881&-2595389176253\\
M 32&80&-2681122778780&5928027396944&3120774102&-2235416011877\\
M 32&84&-623123879356&980163644596&3648284445324&19471148296573\\
M 32&88&-7879780683839&-4336852897674&-1128334110027&-14010647771573\\
M 32&92&3533131419970&784681989372&3495952494041&-2854688106650\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M34--M37. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 34&90&147346884399&-19365749791950&6360423450994&4035140715763\\
M 34&94&1959715068870&-1433143128819&4085217108197&0\\
M 34&98&0&&&\\
M 35&35&5719425433010&-5181169245231&-3343017234491&7763807338562\\
M 35&39&27259549395423&-31279107531225&-15481128116165&13683120219581\\
M 35&43&-79493317144160&18137170593693&25128012439135&10850117078073\\
M 35&47&3609401480398&-2683580930200&422934956947&12086244435\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M37--M39. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 37&53&68122245594&137425987145&96188971849&-102896459833\\
M 37&57&272499939734&-791505596065&-362058686043&215560877644\\
M 37&61&-393979714585&-416173420765&-514835492204&-264705341560\\
M 37&65&967213865211&294097469351&-961789328651&237204336330\\
M 37&69&-516341484896&3168877095715&-1181604382620&9153444052725\\
M 37&73&-7184920008079&-1647282326327&-15481220320218&12022832886805\\
M 37&77&8711748176773&-4175713696695&1607127714175&1803889590394\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M39--M42. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 39&83&12090047943925&-16957149619722&-10460169502452&46162285639477\\
M 39&87&137727100319234&-149280897148990&-52675892999826&9540440648724\\
M 39&91&-219258506384275&80652174590253&61141227827485&6900047598648\\
M 39&95&-3615630761957&23749076335659&0&0\\
M 40&40&352275927956424&175155663350924&-107667693708299&821414886296506\\
M 40&44&-194630108601678&-228309123498407&-122173210698960&-6167890338489\\
M 40&48&-32981135798791&-4602905243707&-512114120158&-218005937464\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M42--M45. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 42&62&2143998192040&2574751494094&1263578772996&-4641988568287\\
M 42&66&-1426422429013&4641348661511&-1359151263156&2518182745205\\
M 42&70&-15936462034447&6148524149770&-46058094829945&35950980756078\\
M 42&74&8233258424713&75325953786357&-58805828024254&-41914922490093\\
M 42&78&20379818293358&-6312583282518&-7870051916521&17294121173183\\
M 42&82&1498750628992&-2048405311852&-5366951959844&-382560446987\\
M 42&86&19063755856427&75248085474076&-52988958234986&-22039700519505\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M45--M47. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 45&49&3080244124521&261033630852&92092734614&-59576413306\\
M 45&53&-628942043063&-1321769174194&-976428352940&-354072745798\\
M 45&57&-3038854930548&7887802644322&3083129582539&-2203775817675\\
M 45&61&4371384366810&4008615174492&4901097509800&2637278006734\\
M 45&65&-9219888043310&-3424967345574&9122604154480&-2388236441516\\
M 45&69&5111692877673&-30202638399950&11479720038398&-85886884063361\\
M 45&73&71552731909219&16067907367201&139970428632661&-117052848807810\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M47--M50. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 47&95&-2931309110233&6391165616978&0&0\\
M 48&48&13967510764205&387970086783&116299898350&68677831449\\
M 48&52&-82671596016&-40460448275&-97931666426&-63929600635\\
M 48&56&-1056976070457&-513987999368&581930374038&-417925405783\\
M 48&60&-254724657295&672076093090&55921098968&120448626219\\
M 48&64&305091684780&-550147813405&-910820447664&447260894753\\
M 48&68&58006740427&466538618281&-654715245367&192825352191\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M50--M54. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 50&98&0&&&\\
M 51&51&21512157910&88951824713&55356463818&86681373346\\
M 51&55&-26407476542&212973317873&136224348701&-172238439356\\
M 51&59&112111934053&145781519627&-189798858128&119010674835\\
M 51&63&-186320348329&-162657168865&374302164871&418499941039\\
M 51&67&-348229595484&-146244784036&-218120802270&686114043449\\
M 51&71&-205053143860&1656852054868&-3145940878632&-330210595588\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M54--M57. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 54&62&456224967869&-818268891104&-705405504977&1648039768317\\
M 54&66&1786275244334&-1536194187957&-587613813648&-961157448490\\
M 54&70&3126828064089&-954317150614&7631527253466&-13800528201241\\
M 54&74&-1531850210876&-17435502902097&24536000123799&8810475678446\\
M 54&78&-6597249181808&-470599055478&-415340892116&761659488217\\
M 54&82&-942027030702&-1190595154378&1694836011449&759887634028\\
M 54&86&-3120788993203&-12644740769844&11055954540505&5635626661480\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M57--M61. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 57&85&1277289453542&-5097174989086&-20339947015665&18103110279567\\
M 57&89&9119203661864&-6301306150021&43943904264683&-10131305359808\\
M 57&93&-12560387934569&-6578064569209&-738247953448&-929550840738\\
M 57&97&0&0&&\\
M 58&58&1872908414355&-796920791009&-1344432373170&1841391771122\\
M 58&62&-786734938772&1816483591785&1510695019106&-3631908911576\\
M 58&66&-3717327056483&3403633370963&1104226285088&2109250113719\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M61--M65. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 61&77&-20046098071121&14955803630825&1075094989333&916734056846\\
M 61&81&-1681635991255&2127881586318&2757631729057&-3852645430390\\
M 61&85&-1771933716846&7150068445050&28543813228797&-25328691620093\\
M 61&89&-12751823791282&8747098075435&-61329914920447&14162323244181\\
M 61&93&17501706783564&9179386130105&994550428564&1370754603582\\
M 61&97&0&0&&\\
M 62&62&770410042988&-918309273336&-859348748685&1886532174458\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M65--M70. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 65&85&3313448770916&-14329428462696&-57995714542864&50173647591416\\
M 65&89&25365093534826&-16969733806872&121299887702155&-27958011636546\\
M 65&93&-34192412999414&-18403581996873&-1594140916796&-3409565960265\\
M 65&97&0&0&&\\
M 66&66&8634201241664&-7264330101633&-2911708519698&-4569257588980\\
M 66&70&14489346128168&-4363996729569&34992906281954&-65555634741576\\
M 66&74&-7101957036292&-81174619435863&116718712189572&40814286105682\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M70--M75. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 70&78&-57510232894208&-1961276521322&-1119106682042&1240100387102\\
M 70&82&-7827208101994&-8731212077884&14793278513247&6051601363085\\
M 70&86&-29772679435516&-120358765025888&101426712573470&50495208340246\\
M 70&90&-30765779625664&236602824343962&-55984447694144&-65323139991169\\
M 70&94&-35409715400836&-1457637814002&-10074824029181&0\\
M 70&98&0&&&\\
M 71&71&2949695033083&-23219170044349&36547917372069&4517833092463\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M75--M82. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 75&95&9084473174903&53261538032702&0&0\\
M 76&76&1617942610237798&588552989219095&-436734377261981&-28469649230507\\
M 76&80&-24247231275404&43462537997910&-61846570930900&-76974895914041\\
M 76&84&112271769648129&49750505964872&-210081583008069&-849452104643195\\
M 76&88&739179643345152&374675280963895&-254342045596208&1796880890646239\\
M 76&92&-412495821958480&-508713611412678&-273114385156698&-25870257129026\\
M 76&96&-45956057284921&0&0&\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_symmetric_matrix}: Upper triangle of the symmetric matrix $M$, rows M83--M98. Use $M_{ji}=M_{ij}$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}M$ in Definition~\ref{def:profiles_weight}. The last column is $98$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
M 83&83&5729238329279&-5209746705632&-3341531323825&7782284727961\\
M 83&87&27486911654994&-31365275984992&-15582396247397&13812506530220\\
M 83&91&-80070952463736&18190511184956&25277497727597&11013978432329\\
M 83&95&3624760270397&-2696807266923&0&0\\
M 84&84&7834911854803&3413850285833&-14927532220713&-60288507812799\\
M 84&88&52107915609085&26253667585778&-17361529376252&125239779870560\\
M 84&92&-29006440654617&-35239242465926&-18906715477752&-1554544498393\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Strict upper triangle of the skew-symmetric matrix $S$, rows S1--S4. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}\label{tab:values_skew_symmetric_matrix}
\pdfbookmark[2]{Skew-symmetric matrix S}{num_skew}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 1&2&2578662122966&-1396715206830&-5953934690811&-3739969008229\\
S 1&6&-5890065090616&1666553122006&-14549604061324&-9450368887684\\
S 1&10&12197975372294&-7413115690846&-9934970547254&13154071316940\\
S 1&14&-7625653670195&12753418528787&11112648707110&-25726713403320\\
S 1&18&-28401290411442&23942287995100&9602702880937&15027023916228\\
S 1&22&-47851842151398&14438876053875&-115849881985809&215976334527471\\
S 1&26&23351067420922&268836524837947&-384674413029263&-135292980838786\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S4--S7. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 4&9&132316031171&-360730751809&-160578333474&99099124334\\
S 4&13&-193854881826&-188798267340&-234313571041&-116252173989\\
S 4&17&421966460541&139435758488&-421761459039&119162443257\\
S 4&21&-229921383613&1437666781792&-554561704171&4143388166265\\
S 4&25&-3296868420970&-744717084903&-6767564706431&5384528241735\\
S 4&29&3752328443535&-1850467342455&531507752316&674600300860\\
S 4&33&-1484527197038&-140470959359&141567600948&489558922804\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S7--S11. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 7&32&-201139088860&468232274368&150410087521&46671373035\\
S 7&36&-350458621002&-89357668495&944280095138&3815670392828\\
S 7&40&-2868681600134&-1344467846832&435999284107&-5655394122732\\
S 7&44&1515072498186&1387065555661&793925754903&-179587884337\\
S 7&48&684535409714&&&\\
S 8&9&298507033164&-803673374663&-341941155130&221005147156\\
S 8&13&-433275080303&-418105902496&-511156465122&-262942208724\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S11--S15. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 11&20&-129717416676&-643641655017&2900340401685&-1015254933412\\
S 11&24&7860586666023&-9354934003800&-1423110335536&-15187685371643\\
S 11&28&16208425351511&8088039883290&-4825119411899&580790978546\\
S 11&32&742559893627&-1716130413219&-531606322406&-97541327042\\
S 11&36&1234368031665&260946018795&-3312112626795&-13729794403409\\
S 11&40&9989706410893&4749981571194&-1558176274262&20068876673135\\
S 11&44&-5267808529537&-4815304369635&-2950502983025&690132279683\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S15--S19. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 15&28&3071793000789&-2519771394288&31102140334&-1191555675208\\
S 15&32&-1492381487251&3154003863409&-236903706877&-685240871748\\
S 15&36&-72771382404&170142732435&1668674800336&5345217394646\\
S 15&40&-3688788768332&-624508943966&-2256055175012&772706036402\\
S 15&44&1667832527831&-1235205014303&-1274627820147&-1297542568542\\
S 15&48&2743705547341&&&\\
S 16&17&-267815916715&284392151915&296458186128&-402427871997\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S19--S25. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 19&48&5090097606252&&&\\
S 20&21&659602962448&-3308580379166&1203048362210&-9175857345684\\
S 20&25&9593993075867&1649524405698&16715341601678&-16343575412102\\
S 20&29&-9012372453241&5062621470533&-845973332649&-1087609679069\\
S 20&33&2461239454720&506082390166&-32887906845&-1306650905575\\
S 20&37&-255300607260&3842479900365&15465454701170&-11315075165224\\
S 20&41&-5129114526639&1144601419809&-20850818203348&5903805403106\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S25--S32. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 25&38&31354548203629&107505271957613&-73562312446688&-17970670058769\\
S 25&42&-31820890114056&-23919296114960&34484729246019&-10891117846671\\
S 25&46&-13657237842420&-21415254669794&46978728063899&\\
S 26&27&-10518900805102&27586811609137&4210707201694&-5996005269232\\
S 26&31&-2175512653073&-2639648725352&5385697016750&-1225008287283\\
S 26&35&-1874784492664&1390740529776&838654849401&-289016651031\\
S 26&39&-4196829849761&4183381092398&4500416493029&-7228944989032\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_skew_symmetric_matrix}: Strict upper triangle of the skew-symmetric matrix $S$, rows S32--S47. Use $S_{ji}=-S_{ij}$ and $S_{ii}=0$. After the row $i$ and first column $j$, read consecutive entries of $10^{14}S$ in Definition~\ref{def:profiles_weight}. The last column is $48$.}
\ttfamily
\begin{tabular}{@{}l@{\ }r@{\ }r@{\ }r@{\ }r@{\ }r@{}}
\toprule
Row&No.&$j$&$j+1$&$j+2$&$j+3$\\
\midrule
S 32&41&-10832266477374&6691417769363&-50625539762023&10885192509719\\
S 32&45&13234841337570&8899624583783&-142940454588&2827068535261\\
S 33&34&-3461459947207&-2444216693977&6301216357954&1677634345135\\
S 33&38&-12365982010610&-57083498810208&41102465837142&22780551702538\\
S 33&42&-14674710341132&107334295494402&-22554699015885&-28188088982003\\
S 33&46&-19272262739877&70224351374&-5458088713817&\\
S 34&35&-596455854320&-542626690403&74270019889&2741405549710\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Base weights and marked bins, entries 1--67. The columns give $j,v_j$, the length $m$ and the list $P_j$ in Definitions~\ref{def:exterior_the_339_weights} and~\ref{def:exterior_shares_and_centers}. For $j=0$ take the empty list and $s_0=1/125$.}\label{tab:values_base}
\pdfbookmark[2]{Base weights and marked bins}{num_base}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_base}: Base weights and marked bins, entries 68--135. The columns give $j,v_j$, the length $m$ and the list $P_j$ in Definitions~\ref{def:exterior_the_339_weights} and~\ref{def:exterior_shares_and_centers}. For $j=0$ take the empty list and $s_0=1/125$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_base}: Base weights and marked bins, entries 136--202. The columns give $j,v_j$, the length $m$ and the list $P_j$ in Definitions~\ref{def:exterior_the_339_weights} and~\ref{def:exterior_shares_and_centers}. For $j=0$ take the empty list and $s_0=1/125$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_base}: Base weights and marked bins, entries 203--270. The columns give $j,v_j$, the length $m$ and the list $P_j$ in Definitions~\ref{def:exterior_the_339_weights} and~\ref{def:exterior_shares_and_centers}. For $j=0$ take the empty list and $s_0=1/125$.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\addtocounter{table}{-1}
\caption{Base weights and marked bins. Rows Y give the 81 earlier price thresholds in millionths from the stated index. Only the rows J determine the shares.}
\label{tab:values_thresholds}
\ttfamily
\begin{tabular}{@{}lrrr@{}}
\toprule
Index&Threshold&Next value&Next value\\
\midrule
Y 1&400074&400406&400734\\
Y 4&401062&401394&401722\\
Y 7&402054&402382&402714\\
Y 10&403042&403370&403702\\
Y 13&404030&404362&404690\\
Y 16&405022&405350&405691\\
Y 19&406052&406408&406768\\
Y 22&407124&407484&407840\\
Y 25&408196&408556&408912\\
Y 28&409272&409628&409989\\
Y 31&410344&410700&411061\\
Y 34&411417&411777&412133\\
Y 37&412493&412849&413205\\
Y 40&413565&413921&414281\\
Y 43&414637&414997&415353\\
Y 46&415709&416069&416425\\
Y 49&416786&417142&417502\\
Y 52&417858&418214&418574\\
Y 55&418930&419290&419646\\
Y 58&420006&420362&420718\\
Y 61&421078&421434&421794\\
Y 64&422150&422511&422867\\
Y 67&423222&423583&423939\\
Y 70&424299&424655&425015\\
Y 73&425371&425727&426087\\
Y 76&426443&426803&427159\\
Y 79&427519&427875&428231\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Covering coefficients, pairs 1--107. Each row gives $i,h,10^9w_{ih}$ in Definition~\ref{def:prime_lists_bins}. All omitted coefficients vanish. There are 322 nonzero pairs.}\label{tab:values_cover}
\pdfbookmark[2]{Covering coefficients and layer prices}{num_cover}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_cover}: Covering coefficients, pairs 108--214. Each row gives $i,h,10^9w_{ih}$ in Definition~\ref{def:prime_lists_bins}. All omitted coefficients vanish. There are 322 nonzero pairs.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_cover}: Covering coefficients, pairs 215--322. Each row gives $i,h,10^9w_{ih}$ in Definition~\ref{def:prime_lists_bins}. All omitted coefficients vanish. There are 322 nonzero pairs.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Layer prices, layers 0--34 in Definition~\ref{def:prefix_first_square}.}\label{tab:values_layers}
\pdfbookmark[2]{Layer prices}{num_layers}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_layers}: Layer prices, layers 35--69 in Definition~\ref{def:prefix_first_square}.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Marked shares, entries 1--74. For each prefix group $j$, read $10^9w_P$, the length $m$ and the sorted list $P$. The empty list denotes the base share. The integers sum to $10^9$ for each group in Definitions~\ref{def:prefix_additional_marks}--\ref{def:prefix_common_denominator}.}\label{tab:values_shares}
\pdfbookmark[2]{Marked shares}{num_shares}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_shares}: Marked shares, entries 75--149. For each prefix group $j$, read $10^9w_P$, the length $m$ and the sorted list $P$. The empty list denotes the base share. The integers sum to $10^9$ for each group in Definitions~\ref{def:prefix_additional_marks}--\ref{def:prefix_common_denominator}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_shares}: Marked shares, entries 150--224. For each prefix group $j$, read $10^9w_P$, the length $m$ and the sorted list $P$. The empty list denotes the base share. The integers sum to $10^9$ for each group in Definitions~\ref{def:prefix_additional_marks}--\ref{def:prefix_common_denominator}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_shares}: Marked shares, entries 225--299. For each prefix group $j$, read $10^9w_P$, the length $m$ and the sorted list $P$. The empty list denotes the base share. The integers sum to $10^9$ for each group in Definitions~\ref{def:prefix_additional_marks}--\ref{def:prefix_common_denominator}.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Integer coefficients for $(c,j)$ in Section~\ref{sec:values_subset_partition_coefficients}, entries 1--35. The first two columns after $j$ give $a_t$ at the keys $(0)$ and $(0,200-c)$. Take the minimum, maximum and residue over the entire row.}\label{tab:values_integer_coefficients}
\pdfbookmark[2]{Coefficients by group}{num_fit}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_integer_coefficients}: Integer coefficients for $(c,j)$ in Section~\ref{sec:values_subset_partition_coefficients}, entries 36--71. The first two columns after $j$ give $a_t$ at the keys $(0)$ and $(0,200-c)$. Take the minimum, maximum and residue over the entire row.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Cell sums and mixed rates, entries 1--35. Read the cell count, the number with positive mass, $H_{cj}$, $10^8D_{cj}$, the odd and even sums in millionths and the correction in units of $10^{-8}$. Three final zeros denote an unused correction in Lemma~\ref{lem:prefix_rational_evaluation}.}\label{tab:values_rates}
\pdfbookmark[2]{Cell sums and mixed rates}{num_rates}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_rates}: Cell sums and mixed rates, entries 36--71. Read the cell count, the number with positive mass, $H_{cj}$, $10^8D_{cj}$, the odd and even sums in millionths and the correction in units of $10^{-8}$. Three final zeros denote an unused correction in Lemma~\ref{lem:prefix_rational_evaluation}.}
\ttfamily
%
\end{table}
\clearpage

%% file: 50_proof.tex
\subsection{Prefix weights and interval endpoints}\label{sec:values_integrals}

\paragraph{Heights.}
For each $k$ in Table~\ref{tab:values_heights}, first read $t_*$ and start with $e=-1$. A pair $(b,h)$ gives $h_i=h$ for $e<i\le b$. Replace $e$ by $b$ and continue across the row and then down the block. The last endpoint is $69$. For instance, at $k=3191$ one has $t_*=1$ and
\[
 h_0=122414882269477135,\qquad h_1=26547218166435,\qquad
 h_2=\cdots=h_{69}=1 .
\]
The $6336$ pairs specify all $20090$ integer heights. Use Definition~\ref{def:prefix_fixed_weights} separately for each block.

\paragraph{Assignment counts.}
For each $1\le l\le3189$ start with $s=k+l$. Count $s\le6064$ as omitted. Count $6065\le s\le6448$ at layer $\max(0,s-6379)$. Among the remaining indices first assign $l\ge3180$ to $T_*$ if $k\ge3332$. For each other index take the least $c\ge171$ with $s\le s_c$, or assign it to $A$ if $s>s_{186}$. These are Definitions~\ref{def:prime_lists_prefix} and~\ref{def:prefix_assignment}. Table~\ref{tab:values_counts} gives the five subtotals and a residue of all $89$ counts for each $k$. Their column sums are
\[
 783510,\quad107862,\quad18316,\quad4095,\quad1460 .
\]
Use the residue rule of Section~\ref{sec:values_subset_partition_coefficients} in the order omitted, layers $0$ through $69$, levels $171$ through $186$, $A$, $T_*$.

\paragraph{Prices.}
Extend the inner and outer prices by zero outside their respective ranges in Table~\ref{tab:values_prices}. Write $G_k:=J\gamma_k$. To check the inner column, first form the integer upper bound $B_{kl}$ on $JP_{kl}$ as in Lemma~\ref{lem:prefix_fixed_table}. In particular round each summand separately on a first-square group. Then $J\widehat a_l$ is
\[
 \sum_{k=3191}^{3476}
 \left\lceil\frac{JB_{kl}(G_{k+1}-G_k)}{G_k G_{k+1}}\right\rceil
 +\left\lceil\frac{JB_{3477,l}}{G_{3477}}\right\rceil .
\]
This follows from $\omega_k=1/\gamma_k-1/\gamma_{k+1}$, with the last reciprocal zero. There are $602$ nonzero inner prices and $287$ nonzero outer prices.

\clearpage
\paragraph{The six integrals.}
For interval $l$ let $I_{l,1},\ldots,I_{l,4}$ be the four integrals of Definition~\ref{def:profiles_four_integrals} in the given order. Take $I_{l,5}$ and $I_{l,6}$ to be the integrals of $[A^V,A^U]_{34}$ and $[A^U,A^U]_{34}$ over the same interval. The two extra products use the same knots, the same $34$-fold convolution and the same error estimate as the first one.

\paragraph{Choice of endpoints.}
Write $\tau:=5\cdot10^{-24}$. Table~\ref{tab:values_grid} chooses between the even and odd multiples of $\tau$. In a row with first index $L$, last index $R$ and integer $B$, for $L\le l\le R$ and $1\le j\le6$ set
\[
 k:=6(l-L)+j-1,\qquad \epsilon_{l,j}:=\lfloor B/2^k\rfloor\bmod 2 .
\]
Take $m_{l,j}$ to be the integer of parity $\epsilon_{l,j}$ nearest to $I_{l,j}/\tau$, taking the smaller integer in a tie. The comparison pair in units of $10^{-25}$ is
\[
 \big(50(m_{l,j}-1),\,50(m_{l,j}+1)\big).
\]
This choice lets us specify the same endpoints at any precision sufficient to separate the two nearest candidates.

\paragraph{Finite sums.}
Apply Lemma~\ref{lem:profiles_integral_enclosures} with the $10^{-24}$ allowance on both sides. Round outward in units of $10^{-26}$ to obtain the integers $a,b$. For each pair take the least integer $m$ of the required parity strictly greater than $b/500-1$. Test
\[
 500(m-1)<a\le b<500(m+1).
\]
The test implies $m=m_{l,j}$, since consecutive allowed centers differ by two. Across the $20862$ pairs the smaller of the two integer margins is at least $149$. Thus the computation never uses the tie convention. For example, at $l=68$ the six centers in units of $\tau$ are $(0,1,1,0,0,0)$.

For an independent check on the ordering, restart the residue in Section~\ref{sec:values_subset_partition_coefficients} at zero on each row of Table~\ref{tab:values_grid}. Use the six integers $m_{l,1},\ldots,m_{l,6}$ for each successive $l$. The last column gives the final residue. Table~\ref{tab:values_totals} gives the sums of the endpoints in the six columns.

\paragraph{Restriction estimates.}
For $s\in[(l-1)d,ld)$ the two prices are constant and nonnegative. The maxima of $A(s)(X-s)$ and $G(s)(Y-s)$ on their positive supports therefore occur at left endpoints. Substitution of the integers in Table~\ref{tab:values_prices} gives the maxima at $l=3180$ and $3477$, respectively. The values are less than $0.028487899$ and $0.061007317$. Multiplying by $34$ gives the bounds $0.969$ and $2.075$ used in Lemma~\ref{lem:profiles_restriction_loss}.

\clearpage

\begin{table}[p]
\centering
\caption{Prefix heights for $k=3191$--$3200$. Each block starts with $k$ and $t_*$. Read the pairs $(b,h)$ from left to right. Each height continues through index $b$, starting at zero or one past the preceding endpoint. See Definition~\ref{def:prefix_fixed_weights}.}\label{tab:values_heights}
\pdfbookmark[2]{Prefix heights}{num_heights}
\ttfamily

\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_heights}: Prefix heights for $k=3201$--$3206$. Each block starts with $k$ and $t_*$. Read the pairs $(b,h)$ from left to right. Each height continues through index $b$, starting at zero or one past the preceding endpoint. See Definition~\ref{def:prefix_fixed_weights}.}
\ttfamily
\begin{tabular}{@{}r@{\ }r@{\quad}r@{\ }r@{\quad}r@{\ }r@{}}
\toprule
$b$&$h$&$b$&$h$&$b$&$h$\\
\midrule
\multicolumn{6}{@{}l}{H 3201\qquad $t_*=$ 1}\\
0&127499652156978958&1&1090796600066274&2&996662989703362\\
3&913566215846647&4&816338752262559&5&708859825741580\\
6&593914957258752&7&475035079194081&8&356054479791299\\
9&241460969012999&10&136824956368061&11&50209463167522\\
69&1&&&&\\
\multicolumn{6}{@{}l}{H 3202\qquad $t_*=$ 1}\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_heights}: Prefix heights for $k=3207$--$3210$. Each block starts with $k$ and $t_*$. Read the pairs $(b,h)$ from left to right. Each height continues through index $b$, starting at zero or one past the preceding endpoint. See Definition~\ref{def:prefix_fixed_weights}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_heights}: Prefix heights for $k=3211$--$3214$. Each block starts with $k$ and $t_*$. Read the pairs $(b,h)$ from left to right. Each height continues through index $b$, starting at zero or one past the preceding endpoint. See Definition~\ref{def:prefix_fixed_weights}.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Assignment counts for $k=3191$--$3225$. The first two group totals count layers $0$--$69$ and levels $171$--$186$. Each row sums to $3189$ before the residue. Section~\ref{sec:values_integrals} specifies the order of the individual counts.}\label{tab:values_counts}
\pdfbookmark[2]{Assignment counts}{num_counts}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_counts}: Assignment counts for $k=3226$--$3261$. The first two group totals count layers $0$--$69$ and levels $171$--$186$. Each row sums to $3189$ before the residue. Section~\ref{sec:values_integrals} specifies the order of the individual counts.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_counts}: Assignment counts for $k=3262$--$3297$. The first two group totals count layers $0$--$69$ and levels $171$--$186$. Each row sums to $3189$ before the residue. Section~\ref{sec:values_integrals} specifies the order of the individual counts.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_counts}: Assignment counts for $k=3298$--$3333$. The first two group totals count layers $0$--$69$ and levels $171$--$186$. Each row sums to $3189$ before the residue. Section~\ref{sec:values_integrals} specifies the order of the individual counts.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Nonzero prices on intervals 2588--2661 in Definition~\ref{def:prefix_fixed_weights}. The entry at $l$ is $10^{20}\widehat a_l$ for $2588\le l\le3189$ and $10^{20}\gamma_l$ for $3191\le l\le3477$. Both prices are zero at $3190$. All unlisted entries vanish.}\label{tab:values_prices}
\pdfbookmark[2]{Interval prices}{num_prices}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_prices}: Nonzero prices on intervals 2662--2735 in Definition~\ref{def:prefix_fixed_weights}. The entry at $l$ is $10^{20}\widehat a_l$ for $2588\le l\le3189$ and $10^{20}\gamma_l$ for $3191\le l\le3477$. Both prices are zero at $3190$. All unlisted entries vanish.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_prices}: Nonzero prices on intervals 2736--2809 in Definition~\ref{def:prefix_fixed_weights}. The entry at $l$ is $10^{20}\widehat a_l$ for $2588\le l\le3189$ and $10^{20}\gamma_l$ for $3191\le l\le3477$. Both prices are zero at $3190$. All unlisted entries vanish.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_prices}: Nonzero prices on intervals 2810--2883 in Definition~\ref{def:prefix_fixed_weights}. The entry at $l$ is $10^{20}\widehat a_l$ for $2588\le l\le3189$ and $10^{20}\gamma_l$ for $3191\le l\le3477$. Both prices are zero at $3190$. All unlisted entries vanish.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Intervals 1--576. For each block of at most $16$ intervals use the successive binary digits of $B$, beginning with the least significant digit. Take six digits per interval, extending by zeros. The residue uses the centers in Section~\ref{sec:values_integrals}.}\label{tab:values_grid}
\pdfbookmark[2]{Parity of the integral centers}{num_grid}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_grid}: Intervals 577--1152. For each block of at most $16$ intervals use the successive binary digits of $B$, beginning with the least significant digit. Take six digits per interval, extending by zeros. The residue uses the centers in Section~\ref{sec:values_integrals}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_grid}: Intervals 1153--1744. For each block of at most $16$ intervals use the successive binary digits of $B$, beginning with the least significant digit. Take six digits per interval, extending by zeros. The residue uses the centers in Section~\ref{sec:values_integrals}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_grid}: Intervals 1745--2320. For each block of at most $16$ intervals use the successive binary digits of $B$, beginning with the least significant digit. Take six digits per interval, extending by zeros. The residue uses the centers in Section~\ref{sec:values_integrals}.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption{Sums of the six pairs of integral endpoints.}\label{tab:values_totals}
\pdfbookmark[2]{Sums of the six pairs of integral endpoints.}{num_totals}
\ttfamily
%
\par\medskip\normalfont\raggedright Each entry in the first panel has unit $10^{-25}$. The second panel gives the inner and outer contributions in Lemma~\ref{lem:prefix_fixed_table} in units of $10^{-45}$. Here $k$ runs through the indicated outer indices. Each entry in the inner column sums the contributions of these indices to $J\widehat a_l$ before multiplying by the fourth upper endpoint and summing in $l$. The outer column uses the third upper endpoint. Both columns use integer rounding as in Section~\ref{sec:values_integrals}.
\end{table}

\clearpage

\begin{table}[p]
\centering
\caption{Finite sums for $p=0$--$17$ in Lemma~\ref{lem:ordinary_finite_sum}. The X1 and X2 rows cover $0\le q<10$ and $10\le q<1968$, respectively. Read the signed sum, site and radial errors on row a, then the arithmetic error and enlarged absolute sum on row b. All terms include $\sigma_p$.}\label{tab:values_finite}
\pdfbookmark[2]{Finite frequency sums}{num_finite}
\ttfamily

\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_finite}: Finite sums for $p=18$--$35$ in Lemma~\ref{lem:ordinary_finite_sum}. The X1 and X2 rows cover $0\le q<10$ and $10\le q<1968$, respectively. Read the signed sum, site and radial errors on row a, then the arithmetic error and enlarged absolute sum on row b. All terms include $\sigma_p$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_finite}: Finite sums for $p=36$--$53$ in Lemma~\ref{lem:ordinary_finite_sum}. The X1 and X2 rows cover $0\le q<10$ and $10\le q<1968$, respectively. Read the signed sum, site and radial errors on row a, then the arithmetic error and enlarged absolute sum on row b. All terms include $\sigma_p$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_finite}: Finite sums for $p=54$--$71$ in Lemma~\ref{lem:ordinary_finite_sum}. The X1 and X2 rows cover $0\le q<10$ and $10\le q<1968$, respectively. Read the signed sum, site and radial errors on row a, then the arithmetic error and enlarged absolute sum on row b. All terms include $\sigma_p$.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Transverse tail for $p=0$--$10$ in Lemma~\ref{lem:ordinary_transverse_remainder}. Line a gives the signed sum, site and radial errors. Line b gives the arithmetic error, absolute sum and $B_p$. Line c gives $E_p$. For $p\ge46$ use only $B_p$. The first five entries then denote unused terms.}\label{tab:values_transverse_tail}
\pdfbookmark[2]{Transverse tail}{num_trans}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_transverse_tail}: Transverse tail for $p=11$--$21$ in Lemma~\ref{lem:ordinary_transverse_remainder}. Line a gives the signed sum, site and radial errors. Line b gives the arithmetic error, absolute sum and $B_p$. Line c gives $E_p$. For $p\ge46$ use only $B_p$. The first five entries then denote unused terms.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_transverse_tail}: Transverse tail for $p=22$--$33$ in Lemma~\ref{lem:ordinary_transverse_remainder}. Line a gives the signed sum, site and radial errors. Line b gives the arithmetic error, absolute sum and $B_p$. Line c gives $E_p$. For $p\ge46$ use only $B_p$. The first five entries then denote unused terms.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_transverse_tail}: Transverse tail for $p=34$--$44$ in Lemma~\ref{lem:ordinary_transverse_remainder}. Line a gives the signed sum, site and radial errors. Line b gives the arithmetic error, absolute sum and $B_p$. Line c gives $E_p$. For $p\ge46$ use only $B_p$. The first five entries then denote unused terms.}
\ttfamily
%
\end{table}
\clearpage

\begin{table}[p]
\centering
\caption{Longitudinal bounds for $p=126$--$239$ in Lemma~\ref{lem:ordinary_longitudinal_remainder}. For $126\le p<630$ take the combined bound including its high frequencies. For $630\le p<2304$ use the crude bound. Entries are rounded upward in units of $10^{-24}$.}\label{tab:values_longitudinal_bounds}
\pdfbookmark[2]{Longitudinal tail}{num_long}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_longitudinal_bounds}: Longitudinal bounds for $p=240$--$354$ in Lemma~\ref{lem:ordinary_longitudinal_remainder}. For $126\le p<630$ take the combined bound including its high frequencies. For $630\le p<2304$ use the crude bound. Entries are rounded upward in units of $10^{-24}$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_longitudinal_bounds}: Longitudinal bounds for $p=355$--$468$ in Lemma~\ref{lem:ordinary_longitudinal_remainder}. For $126\le p<630$ take the combined bound including its high frequencies. For $630\le p<2304$ use the crude bound. Entries are rounded upward in units of $10^{-24}$.}
\ttfamily
%
\end{table}
\clearpage
\begin{table}[p]
\centering
\caption*{Table~\ref*{tab:values_longitudinal_bounds}: Longitudinal bounds for $p=469$--$583$ in Lemma~\ref{lem:ordinary_longitudinal_remainder}. For $126\le p<630$ take the combined bound including its high frequencies. For $630\le p<2304$ use the crude bound. Entries are rounded upward in units of $10^{-24}$.}
\ttfamily
%
\end{table}
\clearpage

%% file: ref.bib
@misc{alp26,
  author = {Alp{\"o}ge, Levent},
  title = {Announcement of the proof of the {Riemann} hypothesis for {Dirichlet} {$L$}-functions},
  url = {https://alpo.ge/remark.pdf},
  year = {2026},
  month = nov
}

@misc{sli26,
  author = {Slijep{\v c}evi{\'c}, Sini{\v s}a},
  title = {Alp{\"o}ge's proof of the {Riemann} hypothesis for {Dirichlet} {$L$}-functions},
  url = {https://www.pmf.unizg.hr/_news/82685/grh.pdf},
  year = {2026},
  month = {November 27}
}

@misc{sy26_158,
  title={Bounded Gaps Between Primes: An Upper Bound of 158},
  author={Zhao Song and Song Yue},
  key={hexagon:2612.02650v1},
  howpublished={Hexagon preprint hexagon:2612.02650v1},
  year={December 14, 2026},
  url={https://hexagonmath.org/2612.02650v1}
}

@article{ste69,
  author = {Stepanov, S. A.},
  title = {On the number of points of a hyperelliptic curve over a finite prime field},
  url = {https://www.mathnet.ru/eng/im2197},
  journal = {Mathematics of the USSR-Izvestiya},
  year = {1969},
  volume = {3},
  number = {5},
  pages = {1103--1114}
}

@article{wei48,
  author = {Weil, Andr{\'e}},
  title = {On some exponential sums},
  url = {https://doi.org/10.1073/pnas.34.5.204},
  journal = {Proceedings of the National Academy of Sciences},
  year = {1948},
  volume = {34},
  number = {5},
  pages = {204--207}
}

@article{you24,
  author = {Young, Matthew P.},
  title = {The large sieve for self-dual {Eisenstein} series of varying levels},
  url = {https://doi.org/10.4064/aa230213-1-1},
  journal = {Acta Arithmetica},
  year = {2024},
  volume = {214},
  pages = {39--88}
}

@misc{oai26,
  author = {{OpenAI}},
  title = {Improved Short Gaps Between Primes},
  year = {2026},
  url = {https://cdn.openai.com/pdf/51126fac-1b68-4128-9666-c908bcc16033/short_gaps.pdf},
  note = {Preprint, August 30, 2026}
}

@misc{sy26_236,
  author = {Song, Zhao and Yue, Song},
  title = {Bounded Gaps Between Primes: An Upper Bound of 236},
  year = {2026},
  month = sep,
  howpublished = {Cryptology {ePrint} Archive, Paper 2026/1893},
  url = {https://eprint.iacr.org/2026/1893}
}

@misc{sy26_176,
  author = {Song, Zhao and Yue, Song},
  title = {Bounded Gaps Between Primes: An Upper Bound of 176},
  year = {December 02, 2026},
  eprint = {2612.03693},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2612.03693},
  note = {arXiv:2612.03693}
}

@article{pol14,
  author = {Polymath, D. H. J.},
  title = {New equidistribution estimates of {Zhang} type},
  journal = {Algebra \& Number Theory},
  volume = {8},
  number = {9},
  pages = {2067--2199},
  year = {2014},
  doi = {10.2140/ant.2014.8.2067}
}

@misc{sta26,
  author = {Stadlmann, Julia},
  title = {Bounded gaps between primes},
  year = {2026},
  eprint = {2608.31126},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2608.31126},
  note = {arXiv:2608.31126}
}

@article{may15,
  author = {Maynard, James},
  title = {Small gaps between primes},
  journal = {Annals of Mathematics},
  volume = {181},
  number = {1},
  pages = {383--413},
  year = {2015},
  doi = {10.4007/annals.2015.181.1.7}
}

@article{zha14,
 author={Zhang, Yitang}, title={Bounded gaps between primes},
 journal={Annals of Mathematics}, volume={179}, number={3},
 pages={1121--1174}, year={2014}, doi={10.4007/annals.2014.179.3.7}}

@article{polb14,
  author = {Polymath, D. H. J.},
  title = {Variants of the {Selberg} sieve, and bounded intervals containing many primes},
  journal = {Research in the Mathematical Sciences},
  volume = {1},
  pages = {12},
  year = {2014},
  doi = {10.1186/s40687-014-0012-7},
  eprint = {1407.4897},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1407.4897v4}
}

@misc{axi26,
  author = {Charton, Fran{\c c}ois and Hong, Letong and Lau, Kenny and
            Ono, Ken and Remy, Guillaume and Siu, Ho Chung and
            Swaminathan, Ashvin A. and Thorner, Jesse and Xie, Yunzhou},
  title = {A New Bound for Small Gaps Between Primes},
  year = {2026},
  month = sep,
  note = {Preliminary draft, September 3, 2026},
  url = {https://primegaps.axiommath.ai/bgp212.pdf}
}

@misc{g26,
  author={Sharifi, Romyar},
  title={A fixed-profile proof for prime gaps of at most 182},
  year={2026},
  note={Edition of September 18, 2026, with companion papers; repository references updated October 3, 2026},
  url={https://math.ucla.edu/~sharifi/AI/prime_gaps_182_expository_bundle.pdf}
}

@article{hl23,
  author = {Hardy, G. H. and Littlewood, J. E.},
  title = {Some problems of `{Partitio numerorum}'; {III}: On the expression of a number as a sum of primes},
  journal = {Acta Mathematica},
  volume = {44},
  pages = {1--70},
  year = {1923},
  doi = {10.1007/BF02403921}
}

@article{gpy09,
  author = {Goldston, Daniel A. and Pintz, J{\'a}nos and Y{\i}ld{\i}r{\i}m, Cem Y.},
  title = {Primes in tuples {I}},
  journal = {Annals of Mathematics},
  volume = {170},
  number = {2},
  pages = {819--862},
  year = {2009},
  doi = {10.4007/annals.2009.170.819}
}

@misc{sy26_168,
      author = {Zhao Song and Song Yue},
      title = {Bounded Gaps Between Primes: An Upper Bound of 168},
      howpublished = {Cryptology {ePrint} Archive, Paper 2026/3342},
      year = {December 12, 2026},
      url = {https://eprint.iacr.org/2026/3342}
}

@misc{sy26_162,
  title={Bounded Gaps Between Primes: An Upper Bound of 162},
  author={Zhao Song and Song Yue},
  key={hexagon:2612.02215v1},
  howpublished={Hexagon preprint hexagon:2612.02215v1},
  year={December 13, 2026},
  url={https://hexagonmath.org/2612.02215v1}
}

@misc{sut26,
  author = {Sutherland, Andrew},
  title = {Verification files for the {Lean} proof of the {Riemann Hypothesis}},
  howpublished = {Massachusetts Institute of Technology},
  year = {2026},
  url = {https://math.mit.edu/~drew/grh/}
}

@phdthesis{tre11,
  author = {Trevi{\~n}o, Enrique},
  title = {Numerically Explicit Estimates for Character Sums},
  school = {Dartmouth College},
  year = {2011},
  url = {https://campus.lakeforest.edu/trevino/Thesis.pdf}
}
